\documentclass[11pt]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools,enumitem,microtype}
\usepackage[dvipsnames]{xcolor}
\definecolor{eink}{RGB}{18,65,102}
\usepackage[colorlinks=true,linkcolor=eink,citecolor=eink,urlcolor=eink,
 bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Crystallization of hard spheres in dimension eight},pdfauthor={}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks
\makeatletter
\newcommand{\guidedcontents}{%
  \clearpage\begingroup\small\setlength{\baselineskip}{10.9pt}
  \renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.3em}}%
  \tableofcontents\endgroup\clearpage}
\newcommand{\guide}[1]{%
  \addtocontents{toc}{\protect\par\protect\addvspace{.38em}%
      \noindent\textbf{#1}\protect\par\protect\nopagebreak}}
\makeatother
\title{Translation symmetry breaking in a gas of hard spheres in dimension $8$}
\author{\normalsize Revised research draft, December 2026}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We propose a proof of crystallization for hard spheres in
$\mathbb R^8$ at every sufficiently large activity $e^t$.
For minimum separation $\sqrt2$ the period lattice of the
Gibbs state we construct is $\ell E_8$, where
$\ell=1+(1+o(1))/t$. For each fixed $0<\epsilon<1$ the
probability that a given site has no particle within
$t^{-1+\epsilon}$ is at most $\exp(-t^\nu)$ for some $\nu>0$.
We also treat the canonical ensemble at densities sufficiently
close to one, on suitable periodic boxes.

The proof uses Viazovska's packing function to localize
the loss of volume. We derive an elastic energy from the
volume of the allowed displacements and integrate isolated
defects on successively larger scales. To recover the position
of the crystal we follow a function of pair separations through
these integrations. A separate short argument gives the pressure
expansion $p(t)=t-8\log t+\gamma-8+o(1)$, where $\gamma$ is
the entropy per site of the linearized contact constraints.
\end{abstract}

\section{Introduction}\label{intro:sec}

The $E_8$ lattice gives a densest packing of spheres in
dimension eight \cite{pk:Via}. How much of this structure
survives when one allows the particles to move? Two large regions
can each look like a slightly dilated copy of $E_8$ and still
disagree about where the lattice sites are. We ask whether, in
an infinite system at finite activity, one choice of origin and
orientation can describe the particle positions throughout space.

\subsection{The model}

Write $\Lambda=E_8$, with covolume one and shortest vectors of
length $\sqrt2$. The configuration space consists of locally
finite subsets of $\mathbb R^8$ with mutual distances at least
$\sqrt2$. In a bounded Borel set $D$, given the configuration
outside $D$, put weight
\[
       \frac{e^{tN}}{N!}\,dx_1\cdots dx_N
\]
on ordered lists in $D^N$ satisfying the exclusions within $D$
and across its boundary. Include the empty list with weight one,
sum over $N$ and normalize. A Gibbs law has these conditional
distributions, viewed as laws of point sets. A stationary law
is invariant under all translations. The intensity measure of
$\nu$ is $\rho_\nu(B)=\mathbb E_\nu\#(X\cap B)$, with its constant
density denoted by the same symbol for a stationary law.
For the Gibbs formalism for point processes see \cite{intro:Der}.
Our normalization makes the maximal density of centers one.
The corresponding fraction of space occupied by the balls is
$\pi^4/384$.

The physical parameter $t$ is the logarithm of the activity.
The only interaction is hard exclusion. Scaling all coordinates
by $t$ in parts of the proof resolves the space available for
fluctuations about a tight packing.

\subsection{Statement and scope}

For a law $\nu$, its period group consists of all $v\in\mathbb R^8$
for which the translate of $\nu$ by $v$ equals $\nu$. The reciprocal
lattice convention is $\Lambda^*=\{b:b\cdot v\in\mathbb Z\,
\text{for all }v\in\Lambda\}$. In this normalization
$\Lambda^*=\Lambda$.

\begin{theorem}[Positional order]\label{intro:order}
Fix a basis
$b_1,\ldots,b_8$ of the reciprocal lattice $\Lambda^*$.
For every $0<\eta<1/16$ and sufficiently large $t$, there is
a Gibbs law $\nu$ ergodic under $\ell\Lambda$ whose period group is $\ell\Lambda$, with
$\ell=1+(1+o(1))/t$ as $t\to\infty$. For a half-open fundamental
cell $D$ of $\ell\Lambda$,
\begin{equation}\label{intro:fourier}
  \frac1{|D|}\operatorname{Re}\int_D
            e^{2\pi\mathrm i b_j\cdot x/\ell}\,d\rho_\nu(x)
     \ \ge\ 1-\eta,\qquad j=1,\ldots,8 .
\end{equation}

The translates of $\nu$ give uncountably many Gibbs laws.
There is an extremal Gibbs law whose periods are all in
$\ell\Lambda$. In both laws the eight Fourier averages of
\eqref{eg:bohr} exist almost surely with real parts at least
$1-\eta$. There also exists a stationary ergodic Gibbs law with diffraction
atoms of mass at least $(1-\eta)^2$ at all eight frequencies.
\end{theorem}

Why test an entire basis in \eqref{intro:fourier}?
A period must pair integrally with every frequency having
nonzero amplitude. One such frequency still allows a
seven-dimensional space of translations. The eight in the
theorem restrict the period group to $\ell\Lambda$.
Ergodicity under this lattice and extremality among all
Gibbs laws may refer to different states. We do not classify
all Gibbs laws.

Theorem~\ref{lc:site} gives a more precise description.
For each $0<\epsilon<1$ we can choose the lattice-ergodic
law so that, for some $\nu_1>0$,
\[
  \mathbb P_\nu\{\xi\cap B(v,t^{-1+\epsilon})=\varnothing\}
               \le e^{-t^{\nu_1}}\qquad(v\in\ell\Lambda).
\]
Theorem~\ref{wh:theorem} gives a corresponding statement
about the fraction of occupied sites in a large periodic
sample. At fixed $t$ the probability that some translate and
rotation of the lattice works tends to one along the indicated
sequences of tori.

By Theorem~\ref{dy:density} we can prescribe the limiting
density $\rho$ at any value sufficiently close to one from
below. Then $t\sim8/(1-\rho)$ and
$\ell=\rho^{-1/8}+o(1-\rho)$. In Theorem~\ref{can:theorem}
we prescribe both the number of particles $k$ and the volume
$k/\rho$. For every sufficiently large $k$ we can choose a
torus approaching a cube in shape and fix the orientation
before sampling. Corollary~\ref{can:exact} treats exact cubes
at fixed activity and, for counts within $O(m^4)$ of
$\rho(2m\ell)^8$, at fixed density as $m\to\infty$.

\subsection{From packing to a Gibbs state}

For perspective, G\"obel et al.\ \cite[Corollary 1.3]{intro:spectral}
give a repulsive pair potential with a unique Gibbs point process
at every activity, for which the $E_8$ lattice is an energy
minimizer at every prescribed density after rescaling.

This illustrates the gap between a packing result and a
statement at positive temperature. For hard spheres the
boundary of the set of allowed displacements plays a central
role. Moving one particle changes the volume available to
its neighbors. The curvature of the logarithm of this volume
is the source of stiffness in our proof.

We adapt arguments and parts of the exposition from the
manuscripts on hard disks and parallel hard rhombic
dodecahedra \cite{disk,rhombic}. We give the proofs here for
spheres in dimension eight. The following are the principal
steps.

\paragraph{The local packing estimate.}
In a torus of volume $V$ with $N$ particles the loss in
log activity weight relative to close packing is $t(V-N)$.
Even a small relative error in the bulk free energy can exceed
the entire cost of a few defects. Proposition~\ref{pk:halo}
retains the exact signed volume excess of regular cells
outside a fixed neighborhood of the irregular ones. Its proof
uses both sides of Viazovska's linear programming bound
\cite{pk:Via} and the simple zero of the auxiliary function
at contact.

Sections~\ref{rf:sec} and~\ref{pr8:sec} give two consequences
that can be read independently of the rest of the proof.
The pressure expansion implies $t(1-\rho_\mu)\to8$ uniformly
over stationary Gibbs laws. A local observation can be
predicted from a shell at distance $R$ with mean square error
$O(R/t)$. For crystallization we must let $R$ grow without
bound at \emph{fixed} $t$.

\paragraph{The variables of integration.}
The cross polytopes in the Delaunay tessellation of $E_8$
can change triangulation under arbitrarily small displacements.
Section~\ref{ca:sec} sums out these choices and adds auxiliary
sites of normalized law in poorly covered regions. We retain
an abstract cell complex with a marking of its periods, called
a carrier. Later in the proof a term in a signed sum need not
have a physical realization. For this reason we establish
geometric bounds that persist under changes of filling
(Proposition~\ref{pu:transfer}) and count the resulting
complexes by nested nets (Proposition~\ref{agc:count}).

\paragraph{Fluctuations on the regular part.}
We add small independent errors to the positions and integrate
the original variables at fixed observations. For linearized
contacts, Theorem~\ref{st:main} gives a lower bound on the
stiffness uniform in the smoothing scale. This step uses
the dimension-independent Poincar\'e inequality for log-concave
laws \cite{st:SZ,st:BKL}. Sections~\ref{he:regularitysection}
through~\ref{ga:section} compare the linear problem with the
hard-sphere constraints and control the effect of distant
contacts. Section~\ref{gr:sec} partitions the integration
into pieces while retaining the contacts between them.

The regular energy can be continued to a convex function of
independent cell gradients after adding a multiple of the
determinant. On a map of fixed periods the added integral is
constant. A global quadratic error cannot absorb an eighth
power of an arbitrary gradient. This is why we need both
the local continuation in Section~\ref{hx:section} and the
truncation of large gradients in Section~\ref{ge:truncsec}.

\paragraph{Defects and pressure.}
The identity in Proposition~\ref{io:identity} separates the
regular density from signed corrections. We pin some positions
near geometric defects. On the rest of the complex the
preferred rotation can vary from cell to cell.
Section~\ref{en:section} compares the resulting pressure
with that of a single crystal, and Section~\ref{ca:calibration}
chooses the pressure and dilation together. Proposition~\ref{fx:integral}
bounds the cost of defects and of failed annular tests at
fixed discrete data.

\subsection{How the induction closes}

A mark records a correction to the regular formula. After $j$
steps we use the pressure $\mathsf p_j$ of the current regular
formula to divide the integral by $\exp(\mathsf p_j V)$.
Write $R_j$ for the isolation radius for the next step.
The target for the absolute mass of terms still carrying
marks on a torus of linear size comparable to $R_j$ is
\[
       \exp(-1.15m_j),\qquad m_j=m_0+P_0\log(R_j/R_0).
\]
The constant $P_0$ can be chosen large enough to allow the
fixed polynomial factors needed for the observable. The
input to this bound is the estimate at fixed discrete data
in Proposition~\ref{fx:integral}. In particular a surviving
isolated mark incurs a cost from a failed annular test.
Proposition~\ref{fo:sum} sums these costs over all scales
up to $j$ and gives the target.

The next operation uses the same bound in a smaller region
of a possibly much larger torus. Suppose the annular test
passes. In the annulus compare the old and regular interior
integrals with identical exterior data. By transferring the
comparison to the torus just considered, the logarithm of
the ratio with the old integral taken in absolute value is
bounded above by
\[
       -1.15m_j+C(1+d_j^2)+C\log(2+t+R_j)\le -m_j ,
\]
where $d_j$ is the tolerance of the test. This is
Proposition~\ref{cl:insertion}. The exterior
data here are fixed. The uniform bound allows the change
of filling to be summed into a smooth correction to the
regular energy and new marks, with the estimates
\eqref{cl:hyp} required at step $j+1$. The pressure for
that new energy is used only after these estimates are proved.

\paragraph{Locating the crystal.}
Section~\ref{eg:sectors} uses the calibrated stress to rule
out residual shear. In Section~\ref{ded:sec} a slight shear
of the \emph{box} selects a single orientation by an arithmetic
argument. We then use only second moments, summed over the
reciprocal lattice with absolutely summable coefficients.
The pair test \eqref{lc:pair} locates a translate of the
lattice without pinning particles in advance. On cubes several
orientations can survive. Section~\ref{wh:sec} uses higher
moments to sum the test over all compatible lattices.
Lemma~\ref{eg:transfer} explains how to follow these observables
through the signed integrations.

\subsection{Conventions}

The letters $c,C$ denote positive constants which may change
between occurrences. A polynomial bound has fixed degree, with
the degree allowed to depend on a fixed requested accuracy.
Statements that a bound is fixed before a parameter is chosen
mean that its constants and exponents are independent of that
parameter. The following notation recurs across the comparisons.
\begin{center}
\begin{tabular}{@{}p{.21\linewidth}p{.74\linewidth}@{}}
$t,\sigma$ & Log activity and the scale of the added errors
in thermal units.\\[2pt]
$V,L$ & Volume and linear size of a physical torus, $V\asymp L^8$.
Letters for length scales used only within a local estimate may
also be denoted by $L$.\\[2pt]
$C,T$ & An original material cell and a simplex of its coned
subdivision. They coincide on a simplex cell.\\[2pt]
$X,Y$ & Original and observed positions in thermal units from
Section~\ref{sp:sec} onward. In fluctuation estimates $X$ is also
used for the reference field.\\[2pt]
$m,\tau,H$ & The coefficient $\sigma^{-2}$ of the displacement
penalty, the weak curvature, and the cutoff for geometric defects.
In the final estimates $\tau=c_*/H$.\\[2pt]
$b,\ell,p$ & The thermal spacing factor $b=t+a$, physical factor
$\ell=b/t$, and a trial pressure per unit physical volume.\\[2pt]
$r_i,R_i,m_i$ & Radius of the annular comparison, radius required
for isolation, and logarithmic cost assigned to terms born at
step $i$.
\end{tabular}
\end{center}
\guidedcontents

\guide{Packing and local order}

\section{A local packing deficit in dimension eight}\label{pk:sec}

Write $X$ for the periodic lift of a packing of $N$ points on a flat
torus of volume $V$, with minimum distance at least $\sqrt 2$.
Points of $X$ have mass one. We assume the injectivity radius exceeds
a sufficiently large absolute constant. In sums involving a base
point and its neighbors we count the base point in one period and
all lifts of its neighbors. Our normalization gives $E_8$ covolume
one. Relative to unordered Lebesgue measure, the weight at activity
$e^t$ divided by $e^{tV}$ is $\exp[-t(V-N)]$.

Our aim is to keep the \emph{exact} volume excess of each regular
cell outside a fixed neighborhood of the irregular part.
We use Viazovska's packing function \cite{pk:Via}. For another
quantitative application to nearly optimal packings, see \cite{pk:BRR}.

\subsection{The regular cells}\label{pk:cells}

We use the realization
\[
  D_8=\{x\in\mathbb Z^8:\textstyle\sum_i x_i\in2\mathbb Z\},
  \qquad h=(1/2,\ldots,1/2),\qquad
  \Lambda=E_8=D_8\cup(D_8+h).
\]
This is an even integral lattice of covolume one, since $D_8$
has index two in $\mathbb Z^8$, $2h\in D_8$, $h\cdot D_8$
is integral and $|h|^2=2$. In particular it is self-dual.
The roots are the 112 vectors $\pm e_i\pm e_j$ with $i<j$
and the 128 vectors $(\pm 1/2,\ldots,\pm 1/2)$ having an even
number of minus signs. One root basis consists of $-h$,
$e_i-e_{i+1}$ for $2\le i\le7$, and $e_7+e_8$.
Indeed expanding along the first coordinate gives absolute
determinant $(1/2)\cdot2=1$. We use physical distance
$\sqrt2$ for a contact and count each undirected lattice edge
once, giving 120 edges per site.

The Delaunay cells of $E_8$ are regular simplices and regular cross
polytopes of edge length $\sqrt 2$ \cite[p.~4 of the preprint]{pk:SV}.
The latter have vertices $\{\pm e_i:1\le i\le 8\}$ in suitable
orthonormal coordinates. For either cell $C^0$ let $v_C$ be its
volume, $n_C$ its number of vertices and $m_C$ its number of edges.
The triples $(v_C,n_C,m_C)$ are respectively
\[
 (3/8!,9,36),\qquad (2^8/8!,16,112).
\]
We give each corner the mass $a_C=v_C/n_C$. The sum of these masses
at a lattice site equals one. Indeed it is the same at every site,
and summing in one period counts precisely the volume of that period.

For two sets $Y,Z$ write
\[
 h_r(Y,Z;y)=\sup_{p\in Y\cap B_r(y)}\operatorname{dist}(p,Z),
\]
where an empty supremum is zero. The nearest point can lie
outside the ball. For an isometric copy $L$ of $E_8$ put
\[
 d_r(X,L;y)=\min\{1,\max\{h_r(X,L;y),h_r(L,X;y)\}\}.
\]
Denote the infimum over such copies by $D_r(y)$.

Fix $r_0=50$ and a sufficiently small absolute $\eta>0$.
Take all Delaunay cells $C^0$ of all such $L$ for which
$d_{r_0}(X,L;y)<\eta$ at the barycenter $y$ of $C^0$.
Match their vertices to the nearest particles and take the convex
hulls $C$ of the matched vertices, counting each hull once.
These are the regular cells. The test is local. For example, one
may enumerate candidate vertex lists in a bounded ball and test
for a witnessing copy of the lattice. Only a finite part of the
lattice is used, so the tests can be written using real polynomial
equalities and inequalities with existential quantifiers.
On each cross polytope cone all facets to the arithmetic mean of
the vertices, both before and after deformation. This adds no
particle or integration variable. The resulting piecewise affine
map has gradient $F_T$ on a reference simplex $T$. Use the same
notation on a simplex cell with no subdivision. Choose reference
orientations so that the maps preserve orientation. Set
\begin{equation}\label{pk:regdef}
 s_C=\sum_{e\text{ edge of }C}(|e|-\sqrt 2),\qquad
 W_C=|C|-v_C=\sum_{T\subset C^0}|T|(\det F_T-1).
\end{equation}
The edges used for $s_C$ are the original edges of the polytope.

\begin{lemma}\label{pk:rigidity}
The regular cells meet face to face. The cells at any vertex
correspond to a subset of the cells in a single $E_8$ star. Each
point of $X$ in a regular cell is one of its vertices. Uniformly
on all regular cells,
\begin{equation}\label{pk:rigid}
 c s_C\le W_C\le C_1 s_C,\qquad
 \max_{T\subset C^0}\operatorname{dist}(F_T,SO(8))\le C_1 s_C.
\end{equation}
There is a rigid motion matching all the reference vertices of
the cell to within $C_1s_C$ of their physical positions.
\end{lemma}

\begin{proof}
Two witnessing lattices whose centers are within ten of one
another can be identified by an isometry moving points by
$O(\eta)$ throughout the central ball of radius twenty. Take
a site of the first lattice within one of the first center and
a basis of eight roots based there.
The site exists by the covering radius one, also seen from the
Delaunay cells. Match these nine points through $X$ to the second
lattice. Their squared distances are even integers and differ by
$O(\eta)$, so they agree. The new basis also has covolume one,
so the resulting isometry identifies the entire lattices.
The displacement bound follows from the fixed basis, and separation
makes the identifications agree with all the matches in the central
ball. This also proves consistency when three charts overlap there.

Within one such chart perturb the lattice vertices by their matched
displacements on the ball of radius fifteen and by zero elsewhere.
Interpolate on the coned subdivision. The resulting map differs
from the identity by a function of Lipschitz constant $O(\eta)$,
so it is a homeomorphism of Euclidean space. A sufficiently small
perturbation preserves the face structure of these polytopes.
Indeed their facets are simplices and all remaining vertices are
strictly on the inner side of each supporting plane. These facets
exhaust the boundary since every ridge already has both incident
facets and the facet adjacency graph is connected. The cones from
the perturbed barycenter therefore fill the convex hull. All
incident or intersecting regular cells occur in this same chart,
which proves the assertions about the cells and their vertices.

For the metric estimate the edge lengths have injective differential
modulo rigid motions at each reference cell. This is immediate
for a simplex by its Gram matrix. At the vertices $\pm e_i$ write
an infinitesimal motion as $u_{\pm i}=b_i\pm h_i$. Vanishing of
the first variations gives, for every $i\ne j$ and
$\sigma,\tau\in\{-1,1\}$,
\[
 (\sigma e_i-\tau e_j)\cdot(b_i-b_j+\sigma h_i-\tau h_j)=0.
\]
The coefficients of $\sigma,\tau$ show that all $b_i$ agree.
The other two coefficients show that the matrix of columns $h_i$
is skew-symmetric. In particular its diagonal entries have pairwise
sums zero, hence all vanish. After a best least-squares rigid fit,
the error vector is perpendicular to the infinitesimal rigid motions.
Taylor expansion of the edge lengths now bounds the norm of this
error by a constant times $s_C$, since every edge excess is
nonnegative. Applying affine interpolation gives the gradient bound.

At the reference cell the differentials of volume and total edge
length are proportional. For each, the gradient at any vertex is
radial by the stabilizer of that vertex, and the proportionality
factor is common by symmetry. A dilation determines the factor, so
\[
 W_C=\frac{8v_C}{m_C\sqrt2}s_C+O(s_C^2).
\]
This proves \eqref{pk:rigid} on decreasing $\eta$.
\end{proof}

Let $A$ be the closure of the complement of the regular cells.
For every particle $p$ put
\[
 a_A(p)=1-\sum_{C\ni p}a_C,\qquad
 \Delta_A=|A|-\sum_p a_A(p).
\]
The star property shows that $a_A(p)\ge0$, and this mass vanishes
off $A$. The boundaries of the cells have zero volume. Hence
\begin{equation}\label{pk:partition}
 V-N=\Delta_A+\sum_C W_C.
\end{equation}
If the complement has been subdivided further, its volume and
remaining masses can be distributed among the pieces. Only their
totals occur below.

Let $b$ be the largest size of a subset of $A$ with pairwise
distances at least one. For a regular cell
let $x_C$ be its vertex barycenter and
$d_C=\operatorname{dist}(x_C,A)$, with $d_C=\infty$ for $A=\varnothing$.
The following is the main estimate.

\begin{proposition}\label{pk:halo}
There are fixed $H<\infty$ and $c>0$ such that
\begin{equation}\label{pk:claim}
 V-N\ \ge\ \sum_{d_C\ge H} W_C+
          c\left(b+\sum_{d_C<H}s_C\right).
\end{equation}
The same constants work on increasing $H$, after decreasing $c$
once if needed. The estimate for $\Delta_A+\sum_{d_C<H} W_C$
uses only a fixed-radius neighborhood of $A$ in the sense specified
at the end of the proof.
\end{proposition}

\subsection{A nonnegative measure of the packing deficit}

Use the Fourier transform with exponent $-2\pi i x\cdot\xi$.
Write $f$ for the real radial Schwartz function of
\cite[Theorems 3 and 4 of the preprint]{pk:Via}.
Thus $f(0)=\widehat f(0)=1$, $\widehat f\ge0$, and $f(r)\le0$
for $r\ge\sqrt2$, strictly unless $r^2$ is an even integer.
In the Poisson identity for $E_8$ the two origin terms agree,
and the remaining summands are nonpositive on the left and
nonnegative on the right. Hence both functions vanish on the
nonzero lattice vectors. Differentiating
$\sum_{p\in E_8}f(\lambda p)=\lambda^{-8}
\sum_{q\in E_8}\widehat f(q/\lambda)$ at one gives
\begin{equation}\label{pk:slope}
 240\sqrt2 f'(\sqrt2)=-8,
\end{equation}
since all the other radial derivatives at nonzero lattice vectors
vanish by the sign conditions.

\begin{lemma}\label{pk:root}
There is a real radial Schwartz function $g$ with $g*g=f$,
$\int g=1$, and $\sum_{p\in L}g(x-p)=1$ for every isometric copy
$L$ of $E_8$.
\end{lemma}
\begin{proof}
Equation (70) and the proof of Theorem 4 in the preprint
\cite{pk:Via} give, for $s>0$,
\[
 \widehat f(\sqrt{s})=\sin^2(\pi s/2) P(s),\quad
 P(s)=\frac{\pi}{2160}\int_0^\infty B(u)e^{-\pi su}\,du,
 \qquad B(u)>0 .
\]
Take $\widehat g(\xi)=\sin(\pi|\xi|^2/2)\sqrt{P(|\xi|^2)}$.
Near zero this agrees with the smooth positive square root of
$\widehat f$. The decreasing function $P$ decays faster than any
power by evaluation at odd integers. For $s\ge2$ each ratio
$|P^{(j)}(s)|/P(s)$ is bounded, since it is the moment of
$(\pi u)^j$ under exponential tilting and decreases with $s$.
This follows by differentiating and using the nonnegative covariance
of two increasing functions of one variable. Consequently every
derivative of $\sqrt P$ is bounded there by a constant times
$\sqrt P$. This proves the Schwartz property. Poisson summation
and self-duality of $E_8$ give the last assertion.
\end{proof}

With $G_X(y)=\sum_{p\in X}g(y-p)$ define the nonnegative measure
\begin{equation}\label{pk:LP}
 d\mathcal E_X(y)=(G_X(y)-1)^2\,dy
     +\sum_{p\in X}\left(\sum_{q\in X\setminus\{p\}}-f(p-q)\right)
       \delta_p(dy).
\end{equation}
On the torus $\mathbb T$, unfolding one copy of the sum gives
\[
 \int_{\mathbb T} G_X^2\,dy
  =\sum_{p\ \text{in one period}}\sum_{q\in X} f(p-q).
\]
The atoms in \eqref{pk:LP} cancel all off-diagonal terms. Since
$\int_{\mathbb T}G_X\,dy=N$, we have $\mathcal E_X(\mathbb T)=V-N$.

\begin{lemma}\label{pk:compact}
For each fixed $r$ there are $S_r$ and $M_r$ such that every
packing in Euclidean space satisfies
\[
 D_r(y)\le M_r\mathcal E_X(B_{S_r}(y)).
\]
There are fixed $S$ and $c_0>0$ such that
$\mathcal E_X(B_S(y))\ge c_0$ for every $y\in A$.
\end{lemma}

\begin{proof}
First suppose the energy tends to zero on balls about the origin
with radii tending to infinity. By the separation bound we may
pass to a locally convergent subsequence. The Schwartz tails are
uniformly summable, and the limit $Y$ satisfies $G_Y=1$ everywhere
and $|p-q|^2\in2\mathbb Z$ for every pair in $Y$.
Also $f*Y=1$, by convolution with $g$, where $Y$ denotes the
counting measure. Thus every point is within distance strictly less
than $\sqrt2$ of $Y$, by the sign of $f$.
Translate a site to zero. Polarization gives integral scalar
products between all generators of the additive group generated
by $Y$. The group is full rank by the covering property and
discrete because its nonzero squared norms are positive even
integers. Every site of this lattice belongs to $Y$, again by
the covering property. Averaging $G_Y=1$ in a fundamental cell
shows its covolume is one. The classification of even unimodular
lattices of rank eight gives $Y\cong E_8$ \cite{pk:Griess}.

Thus, for every fixed $a$ and $\delta>0$, sufficiently small
energy in a sufficiently large ball forces $D_a(0)<\delta$.
Otherwise the preceding subsequence would converge locally to
a copy of $E_8$, contradicting $D_a(0)\ge\delta$ since matches
are allowed outside $B_a(0)$. Take $a=r+10$ and use a patch of
the approximating lattice covering $B_{r+3}(0)$, connected through
facets and contained in $B_{a-1}(0)$. A patch of bounded size
suffices, by following generic segments in $B_{r+4}(0)$.
The individual infinitesimal rigidity proofs in
Lemma~\ref{pk:rigidity} apply to their union. Two infinitesimal
rigid motions agreeing on a facet agree everywhere, since a
skew-symmetric matrix of rank at most one is zero. The same
least-squares argument therefore bounds the matching error by
a constant times the sum of edge excesses in the patch. There are
only finitely many such patches up to lattice translations. By
\eqref{pk:slope} the excesses are bounded by a constant times
the energy in the larger ball. For energy above the fixed small
threshold one uses $D_r\le1$. Finally a sufficiently close match
on $B_{r_0+10}(y)$ fills a neighborhood of $y$ with regular cells
by the interpolation argument in Lemma~\ref{pk:rigidity}.
This proves the second assertion.
\end{proof}

\subsection{The difference between the two local deficits}

To keep the estimates local, fix a large number $R$ and a smooth
radial cutoff $\chi$ taking values in $[0,1]$, equal to one on the
unit ball and zero outside the ball of radius two. Put
$g_R(x)=g(x)\chi(x/R)$ and $f_R(x)=f(x)\chi(x/R)$.
Use these kernels in \eqref{pk:LP} to define $\mathcal E_{X,R}$
and write $G_{X,R}=g_R*X$. The measure is still nonnegative.
All errors in the kernels, including $g_R*g_R-f_R$, are
$O_m(R^{-m})$ in every fixed Schwartz seminorm, for every $m$.
By separation the second assertion of Lemma~\ref{pk:compact}
holds with $c_0/2$ for $\mathcal E_{X,R}$, once $R$ is large.
On regular edges the linear bound from \eqref{pk:slope} is
unchanged.

For $k$ a sufficiently large integer let $\Omega_k$ consist of
$A$ and the regular cells with $d_C<k$. The other cells are
called exterior. In volume integrals we use the ordinary indicator
of $\Omega_k$. At a particle $p$ use instead
\[
 \psi_k(p)=1-\sum_{C\ni p,\ d_C\ge k}a_C .
\]
This lies in $[0,1]$. Write $E_k$ for the sum of the volume and
atomic terms of $\mathcal E_{X,R}$ with these weights, and put
\[
 \Delta_k=|\Omega_k|-\sum_p\psi_k(p)
          =\Delta_A+\sum_{d_C<k} W_C.
\]
Throughout the proof constants are independent of $k,R$.
The number of particles in the support of $\psi_k$ and the
volume of the $k$-neighborhood of $A$ are at most
$C b(1+k)^8$, by a covering with balls about a maximal separated
set in $A$. The same bound holds for the number of regular cells
with $d_C<k$, by their lower volume bound.

We compare $E_k$ and $\Delta_k$ by a flux across the boundary.
Set
\[
 h_p(y)=g_R(y-p)(G_{X,R}(y)-2), \qquad H_p=\int h_p(y)\,dy.
\]
Single-particle integrals use the lift based at that particle.
Since $H_p=\sum_q(g_R*g_R)(p-q)-2\int g_R$,
\[
 H_p=-1+\sum_{q\ne p}f_R(p-q)+O_m(R^{-m}).
\]
Expanding $E_k$ now gives
\begin{align}
 E_k-\Delta_k
 &= T_k+O_m\big(R^{-m}b(1+k)^8\big),\label{pk:comparison}\\
 T_k&=\sum_p\int
       (\mathbf 1_{\Omega_k}(y)-\psi_k(p))h_p(y)\,dy .
 \label{pk:T}
\end{align}

Fix a nonnegative smooth radial probability density $\kappa$
supported on a sufficiently small ball about zero. For regular
cells $C$ its translate about $p\in X$ can meet $C$ only if
$p$ is a vertex of $C$. This follows from the uniform closeness
to the ideal patch. Write
$\kappa_C(p)=\int_C\kappa(r-p)\,dr$.
Define the vector field
\begin{equation}\label{pk:J}
 J_X(z)=-\sum_p\int_0^1\iint
 \kappa(r-p)h_p(y)(y-r)\,
 \delta_{(1-u)r+uy}(z)\,dr\,dy\,du .
\end{equation}
This is a smooth field. On $u\le1/2$ one can eliminate $r$,
and on $u\ge1/2$ one can eliminate $y$, with the Jacobians
bounded by $2^8$. Testing its divergence against a smooth
function and integrating along the segments gives
\[
 \operatorname{div} J_X(z)=
 \sum_p\big(h_p(z)-H_p\kappa(z-p)\big).
\]
For a regular cell and one of its corners define
\begin{equation}\label{pk:corner}
 B_X(C,p)=
 \frac18\sum_{F\ni p}\int_F J_X\cdot n_{C,F}\,dS
       + H_p(\kappa_C(p)-a_C),
\end{equation}
where the sum runs over the facets of $C$ containing $p$
and $n_{C,F}$ is the outward unit normal. Each facet has
eight vertices. By the divergence theorem and \eqref{pk:T},
\begin{equation}\label{pk:boundary}
 T_k=-\sum_{p\in P_k}\ \sum_{C\ni p,\ d_C\ge k} B_X(C,p).
\end{equation}
Here $P_k$ consists of the vertices incident to both an exterior
cell and a cell of $\Omega_k$. Integration over an exterior cell
gives
\[
 \sum_{p\in C\cap X} B_X(C,p)
 =\int_C\sum_{q\in X} h_q(y)\,dy
     -\sum_{p\in C\cap X}a_C H_p .
\]
Subtracting the exterior cells from the full torus, where $T=0$,
gives the minus sign. At each vertex surrounded by exterior cells
the opposite fluxes cancel and both sums of corner fractions are one.

The essential cancellation is pointwise in the ideal cell.
Use the untruncated kernels $g,f$ for an ideal lattice $L$
and denote the corresponding expression by $B_L^\infty$.
Then
\begin{equation}\label{pk:zero}
 B_L^\infty(C^0,p^0)=0
 \quad\text{for every ideal cell and every corner.}
\end{equation}
In fact $G_L=1$, so $h_p(y)=-g(y-p)$ and $H_p=-1$.
The sum of \eqref{pk:corner} over the corners is
$-|C^0|+n_C a_C=0$, by integration of the divergence.
All the corner terms are equal. To see this, reflection in
the perpendicular bisector of any edge interchanges its endpoints
and preserves the lattice. Indeed the edge vector is a root,
so the reflection based at the origin preserves the lattice by
integrality, and the affine correction is a lattice translation
in lattice coordinates. It preserves the cell, interchanging
the corresponding vertices of a simplex or interchanging the
two corresponding signed axes of a cross polytope. Since the
edge graph is connected, these reflections act transitively on
the corners. The kernels are invariant under orthogonal changes
of coordinates. This proves \eqref{pk:zero}.

\subsection{Estimating the boundary terms}

Choose a maximal one-separated set $U\subset A$ of cardinality
$b$ and form the finite measure
\[
 \nu=\sum_{a\in U}\delta_a+\sum_C s_C\delta_{x_C}.
\]
For $p\in P_k$ and an incident exterior cell, we claim that
for every $m$,
\begin{equation}\label{pk:bound}
 |B_X(C,p)|\le C_m\left(R^{-m}+
     \int_{B_{10R}(p)} (1+|x-p|)^{-m}\,d\nu(x)\right).
\end{equation}
We first prove a propagation estimate independent of the kernel
cutoff $R$.
Take any regular cell $C$ and one of its vertices $p$.
Use the rigid fit of $C$ in Lemma~\ref{pk:rigidity} to place
its ideal patch in physical space, and let $L$ be the associated
full lattice. For any $l\ge1$ with $l+30$ smaller than the
injectivity radius one has
\begin{equation}\label{pk:propagate}
 d_l(X,L;p)\le C_2(1+l)^2\nu(B_{l+30}(p)).
\end{equation}
If $A$ meets $B_{l+20}(p)$ the right side is at least one after
increasing $C_2$. Otherwise that ball is tiled by regular cells.
For any target in $B_l(p)$ follow a path from $C$ to a cell
containing the target, crossing facets in the slightly larger
ball and visiting no cell twice. A generic segment and a limiting
choice for a target on a face give such a path. Successive reference
charts are identified using the matches of Lemma~\ref{pk:rigidity}.
In these common coordinates the rigid fits at two successive
cells differ by $O(s_C+s_{C'})$ on the shared facet, using the
local notation $C,C'$ for the pair. The orthogonal parts differ
by the same order, since they agree to this order on seven
independent directions and have the same determinant. One can
also compare the inverse fits, which carry physical space to
the reference lattice. Evaluated at the target, their difference
is at most $C(1+l)(s_C+s_{C'})$, by the distance to the shared
facet. Summing along the path bounds the discrepancy of the
inverse fits there. If the target is a particle it is a vertex
of the last cell. If it is an ideal site, and the bound is small,
the last inverse fit puts the target close to that lattice site
in the developed coordinates. The site must be a vertex of the
last reference cell, since all other lattice sites are a fixed
positive distance from that cell. Its matched particle is therefore
within the asserted error. Large bounds are automatic by truncation.
This proves \eqref{pk:propagate} without requiring a global chart.

The field $J_X(z)$ is a sum of one-particle
kernels in $z-q$ and two-particle kernels in $(z-q,z-q')$,
with uniformly bounded Schwartz seminorms independent of $R$.
In \eqref{pk:J}, $r$ is within a fixed distance of $q$,
$|z-q|\le |y-q|+O(1)$, and
$|z-q'|\le |z-q|+|y-q|+|y-q'|$. This gives the assertion,
including derivatives, by eliminating one variable on each half
of the $u$ integral and using the rapid decay of $g_R$ and its
derivatives. The terms involving $q'$ have the second factor
$g_R(y-q')$. The formula for $H_p$ gives the same bounds directly.

For $z\in B_4(p)$ restrict these kernels
by a smooth partition of unity in the largest distance of their
arguments from the base point, on shells of bounded width and
bounded overlap. One can use products of nested smooth ball
cutoffs and take consecutive differences. On the shell of radius
$j$ there are at most $C(1+j)^{16}$ pairs of particles in the
relevant ball. Their contribution to a difference between $X$
and $L$ is bounded by
$C_M(1+j)^{-M}d_{j+10}(X,L;p)$ for any $M$,
by increasing the seminorm order. When this distance is small,
match in the enlarged ball and use the first derivative estimate.
When it is bounded below, use the bounds on the kernels themselves.
For $H_p$ one also includes the displacement of the base vertex,
which is $O(s_C)$. The kernels vanish beyond $4R+O(1)$.
The change in the facet integrals and corner volumes from moving
the vertices by $O(s_C)$ is $O(s_C)$ by the affine parametrizations
on the coned cells and the uniform first derivative estimates.
Replacing the truncated kernels on $L$ by the full ones costs
$O_m(R^{-m})$. Apply \eqref{pk:propagate}, sum over shells with
$M$ sufficiently large, and use \eqref{pk:zero}.
This proves \eqref{pk:bound}.

\subsection{Choice of a fixed neighborhood}

\begin{proof}[Proof of Proposition~\ref{pk:halo}]
Assume $b>0$, since otherwise \eqref{pk:partition} is the claim.
Let $w_j=\nu(\{x:j\le\operatorname{dist}(x,A)<j+1\})$ for
integers $j\ge0$. We have
\begin{equation}\label{pk:growth}
 w_0\ge b,\qquad w_j\le C b(1+j)^8.
\end{equation}
All $p\in P_k$ are at distance $k+O(1)$ from $A$. The number
of incidences at each is bounded by a constant. For fixed $x$,
sum the kernel in \eqref{pk:bound} over these particles using
separation and $|x-p|\ge |\operatorname{dist}(x,A)-k|-O(1)$.
Taking $m$ sufficiently large gives, by \eqref{pk:comparison}
and \eqref{pk:boundary},
\begin{equation}\label{pk:convolution}
 |E_k-\Delta_k|\le C\sum_{j\ge0}(1+|j-k|)^{-12} w_j
                       + C R^{-12} b(1+k)^8 .
\end{equation}
On the other hand for some fixed integer $L_0$ and $c_1>0$,
\begin{equation}\label{pk:ek}
 E_k\ge c_1\sum_{0\le j\le k-L_0}w_j
 \quad (k\ge L_0).
\end{equation}
Indeed the balls of radius $S$ from Lemma~\ref{pk:compact}
about $U$ have bounded overlap. For the indicated cells all their
vertices and these balls have weight one on taking $L_0$ large.
Each regular edge is counted a bounded number of times and
$-f_R$ controls its excess by \eqref{pk:slope}. Adding the two
lower bounds with a factor $1/2$ proves \eqref{pk:ek}.

Choose a large fixed integer $K>2L_0$ and put $H=K^8$.
For $K\le k\le H$ average with weights $k^{-12}$.
For $j\le H/2$, putting $q_j=\max(K,j+1)$, we have
\begin{align*}
 \sum_{k=K}^H k^{-12}\mathbf1_{\{j\le k-L_0\}}
     &\ge c q_j^{-11},&
 \sum_{k=K}^H k^{-12}\mathbf1_{\{j<k\}}
     &\le C q_j^{-11},\\
 \sum_{k=K}^H k^{-12}(1+|k-j|)^{-12}
     &\le C q_j^{-12}.
\end{align*}
The last estimate follows by splitting at $k=j/2$ and summing
the two integrable tails. The two upper estimates hold also for
$j>H/2$. By \eqref{pk:growth} the contribution from $j>H/2$
to either upper bound after multiplication by $w_j$ and summation
is $O(bH^{-2})$. The averaged cutoff error in
\eqref{pk:convolution} is $O(bR^{-12}K^{-3})$. The lower bound
from $w_0$ alone is at least $c bK^{-11}$.
Thus, choosing $K$ large and then $R\ge H$ sufficiently large,
\eqref{pk:convolution} and \eqref{pk:ek} imply for some fixed
$c_2>0$ that
\[
 \sum_{k=K}^H k^{-12}
 \left(\Delta_k-c_2\sum_{j<k}w_j\right)\ge0.
\]
At least one $k$ satisfies the corresponding inequality without
averaging. Add the regular cell excesses with $k\le d_C<H$,
using \eqref{pk:rigid}. Since $\sum_{j<k}w_j=b+\sum_{d_C<k}s_C$,
this gives \eqref{pk:claim}. The same addition proves the
assertion for larger neighborhoods.

\paragraph{Local form.}
All radii have been fixed. One may use only $A$, the cells and
particles within distance $H+30R+2S+200$ of $A$, and their
volume and mass assignments. In particular no Euclidean embedding
of a more distant exterior is needed. More precisely, the proof
still applies on a region with compatible isometric Euclidean
charts containing the full balls used above, provided that the
particle separation, regular-cell tests, and definition of $A$
hold in those charts. Use the intrinsic distance there. For
Lemma~\ref{pk:compact},
extend the finite packing in a chart to Euclidean space by taking
no particles outside the chart, then use the cutoff estimate.
For \eqref{pk:boundary} integrate $\operatorname{div} J_X$ over
$\Omega_k$. The uncancelled fluxes are the negatives of the
exterior fluxes at the interface. The remaining term is
$\sum_p H_p(\int_{\Omega_k}\kappa(y-p)\,dy-\psi_k(p))$,
the negative of the exterior corner correction. All boundary
stars are regular, and \eqref{pk:zero} applies to each corner.
In \eqref{pk:convolution} one may restrict the sum to
$j\le H+12R$, since \eqref{pk:bound} has that range.
The growth bound \eqref{pk:growth} is then needed only up to
this fixed distance and follows from the balls about $U$.
Thus the same argument works for a selected portion of $A$
when its stated neighborhood is disjoint from the rest of $A$.
\end{proof}

\section{The constant in the high-activity pressure}\label{rf:sec}

Let $p(t)$ be the pressure per unit volume at activity $e^t$
and $\rho_\mu$ the intensity of a stationary Gibbs law $\mu$.
We integrate the fluctuations in small boxes of a nearly perfect
lattice. The sum of the longitudinal edge displacements in a box
depends only on its boundary values. By lattice symmetry and
concavity, this sum alone yields a sharp upper bound on the
volume of the allowed fluctuations.

Salsburg and Wood \cite{rf:SW} studied the free-volume limit
for finite systems under hypotheses on the limiting packing.
For simulations and cell-cluster calculations in dimensions three
through ten see Charbonneau et al.\ \cite{rf:CMPZ}. In our
normalization a dilation by $1+a/t$ loses $8a+o(1)$ per unit
volume in log activity weight. Scaling the displacements by
$a/t$ contributes $8\log a-8\log t+o(1)$ from the Jacobian.
The maximum of $8\log a-8a$ is $-8$ at $a=1$. The upper bound
below recovers this constant for arbitrary packings with the
thermodynamic limit taken first.

\subsection{Pressure and mean number of particles}

For a cube of side $L$ with empty exterior let $Z_L(t)$ denote
the grand partition function. Then
\[
 p(t)=\lim_{L\to\infty}L^{-8}\log Z_L(t)
     =\inf_{l>0} l^{-8}\log Z_l(t).
\]
Indeed, tile by cubes of side $l$, drop the exclusions across
their boundaries and bound the contribution of the remaining
volume $v=O_l(L^7)$ by $e^{e^t v}$. This bounds the upper limit
by every term in the infimum. For an arbitrary admissible exterior
or periodic boundary conditions the partition function lies
between $Z_{L-4}(t)$ and $Z_L(t)$, so convergence is uniform.

At any fixed $t$ the normalized logarithm in a finite cube with a
fixed exterior is convex in $t$, with derivative the conditional
mean number of particles per unit volume. Bound this derivative
by secant slopes, take the expectation over $\mu$ and use the
uniform pressure limit. Stationarity and the Gibbs equations give
the same bounds on $\rho_\mu$ with $p$ in place of the finite
pressure.

\subsection{The linear contact volume}

Write $\Lambda=E_8$ and use $d=8$. On the $N=n^8$ sites of
$\Lambda/n\Lambda$ take all unordered root edges $e=ij$, with
$j=i+r$ for a root $r$. Their number is $120N$. For a field
of vectors $y_i\in\mathbb R^8$ write
\[
 B_e y=(r/\sqrt2)\cdot (y_j-y_i).
\]
The fields in this definition are periodic. For any real array
$q$ set
\[
 K_n[q]=\{y:\ \textstyle\sum_i y_i=0,\quad q_e+B_e y\ge0
                                      \text{ for every }e\}.
\]
Write $K_n(a)=K_n[\sqrt2 a\,\mathbf1]$ and
$\gamma_n=N^{-1}\log |K_n(1)|$, using Euclidean volume
in the subspace of zero mean. We take $n$ larger than a fixed
constant in these definitions.

\begin{lemma}\label{ca:gamma}
There is a finite $\gamma$ such that
\[
       |\gamma_n-\gamma|\le C\,\frac{\log n}{n}.
\]
Moreover, if $K_n[q]$ has positive volume, then
$\bar a=(120\sqrt2 N)^{-1}\sum_e q_e>0$ and
\begin{equation}\label{rf:jensen}
     |K_n[q]|\le \exp(N\gamma_n)\,\bar a^{8(N-1)} .
\end{equation}
\end{lemma}

\begin{proof}
Choose a lattice basis $d_1,\ldots,d_8$ of roots. We first
record elementary bounds on displacements. Given the values
at $i,i+d_1,\ldots,i+d_8$, extrapolate affinely to the
neighboring sites. At any specified site a bounded distance
away the error is at most
\begin{equation}\label{rf:aff}
                   C\sum_{e\in E_i}|B_e y|
\end{equation}
for a fixed finite set of nearby edges. Indeed, use a fixed
connected collection of ideal Delaunay cells, joined through
facets, containing these sites. In the kernel of the indicated
edge differentials the displacement is infinitesimally rigid
on each cell by the proof of Lemma~\ref{pk:rigidity}. The
motions agree on shared facets and hence agree everywhere.
This proves the bound by finite-dimensional linear algebra.
The set $E_i$ can be chosen to work for all sites in any
fixed finite neighborhood.

On every periodic root line the sum of $B_e y$ vanishes.
Consequently $|B_e y|\le Cn$ on $K_n(1)$. The linear parts
of the affine fits just used differ by at most $Cn$ across
a basis step by \eqref{rf:aff}. They sum to zero over all
sites, by summing each basis difference. Hence they have
norm at most $Cn^2$. Summing along paths gives
$\max_i |y_i|\le C n^3$. The same argument with constants
depending on $q$ proves boundedness of any nonempty $K_n[q]$.
The set $K_n(1)$ has interior in its subspace.

The volume of $K_n[q]$ is log concave in $q$ by the
Brunn--Minkowski inequality \cite{rf:BM}, since interpolating
two fields interpolates their slacks. Lattice translations
and the lattice point group act transitively on the edges
and preserve this volume, transforming the vector components
as well as the sites. For transitivity, if two roots have
inner product one their difference is a root and reflection
in it exchanges them. Opposite roots are interchanged by
negation, and the graph joining nonorthogonal roots is
connected. Indeed the roots $\pm e_i\pm e_j$ already form
a connected spanning set, so every other root meets this set
in a nonzero scalar product.
Averaging $q$ over this group of permutations gives the
constant offset $\sqrt2\bar a$. It is positive by the line
sums and positive volume. Scaling proves \eqref{rf:jensen}.

For the convergence assertion use coordinates in the chosen
basis. Fix an integer $w$ greater than twice the maximum
absolute coordinate of any root. In the lattice box
$\{0,\ldots,k-1\}^8$ call a site interior when all its
coordinates lie in $[w,k-1-w]$. The other sites form the
boundary strip. Let $V_k$ be the volume in the interior
variables for the constraints at offset $\sqrt2$, with the
strip set to zero. Periodic extension and extension by zero
give the same constraints. Put $v_k=k^{-8}\log V_k$. We
show, uniformly for multiples $n$ of $k$ with $k$ sufficiently
large, that
\begin{equation}\label{rf:boxes}
                   |\gamma_n-v_k|\le C(\log k)/k .
\end{equation}
Use the periodic volume with the value at site zero fixed
to zero. This volume is $N^4$ times the mean-zero volume,
since orthogonal projection onto the latter subspace has
Jacobian $N^{-4}$ on the former, by the angle of the normals
in each of the eight components.

Tile the torus in lattice coordinates by the $k$-boxes, with
site zero in the boundary strip. For a lower bound take
independent copies of the zero-strip interiors multiplied
by $1-1/k$, and choose every strip variable except the origin
in a ball of radius $1/(4k)$ about zero. Every inequality
holds by the slack created by the contraction and no root
edge joins two distinct interiors. The log loss is at most
$CN(\log k)/k$. This gives the lower bound in
\eqref{rf:boxes}.

For the other bound use the uniform law in this pinned
periodic body, obtained by subtracting the value at zero
under the uniform mean-zero law. All sites have expectation
zero by translation invariance of the latter law. In particular
$\mathbb E |B_e y|\le 2\sqrt2$, since $B_e y\ge-\sqrt2$.
Expose the union $S$ of the boundary strips first. Conditional
on the strip values the interior volume factors over the
boxes. The logarithm of each section volume is concave in
the strip coordinates by Brunn--Minkowski, so its expectation
is at most $\log V_k$. It suffices by the chain rule for
differential entropy to bound the entropy of the exposed
variables by $C N/k+C\log n$.

Here the polynomial range alone would introduce an unwanted
factor $\log n$ per strip site. Use all centers $i$ in the
strips of width $w-1$ instead of $w$. They form a connected
set under basis steps, since these are unions of intersecting
families of coordinate slabs. Visit the centers along a rooted
spanning tree starting at zero, exposing at each center the
values at $i,i+d_1,\ldots,i+d_8$ not previously exposed. All
these sites are in $S$. At the start the eight free values
have joint entropy at most $C\log n$ by the range bound. At every
later step subtract the affine extrapolation from the parent
center. The residual has bounded first absolute moment by
\eqref{rf:aff}. The same argument exposes any remaining
strip site using a neighboring center. These subtractions
are triangular changes of variables of determinant one.
Each residual has entropy at most a fixed constant by
comparison with a density proportional to $e^{-|x|}$.
Subadditivity proves the desired entropy bound since
$|S|\le C N/k$. All entropies used here are finite for fixed
$n$, by bounded support and bounded marginal densities of a
uniform law on a bounded body with interior. Thus, with
$\mathscr H$ denoting differential entropy,
\[
 N\gamma_n+4\log N
 \le \mathscr H(y_{S\setminus\{0\}})+(n/k)^8\log V_k
 \le C N/k+C\log n+N v_k .
\]
Since $(\log n)/N\le(\log k)/k^8$ for $n\ge k\ge2$, this proves
\eqref{rf:boxes}. Comparing two values of $k$ through a
common multiple proves convergence of $v_k$ with the stated
error, and setting $k=n$ gives the result for $\gamma_n$.
\end{proof}
\subsection{Integrating boxes of regular sites}

\begin{theorem}\label{rf:pressure}
Uniformly over stationary Gibbs laws as $t\to\infty$,
\begin{align}
 p(t)&=t-8\log t+\gamma-8+O(t^{-1/48}\log t),\label{rf:p}\\
 t(1-\rho_\mu)&=8+O(t^{-1/96}\sqrt{\log t}).\label{rf:rho}
\end{align}
\end{theorem}

\begin{proof}
Put $k=\lfloor t^{1/48}\rfloor$ and $B=k^2$.
For the lower bound use all complete lattice $k$-boxes of
$(1+1/t)\Lambda$ inside a large cube and at least distance
two from its boundary. At each site add a displacement $y_i/t$,
using exactly the contracted interiors and the small strip balls
in the lower bound of \eqref{rf:boxes}, now with no site fixed.
For every root edge the component of the new step along its
root direction is at least $\sqrt2$ by the linear inequalities.
All the displacements have size at most $C k^3/t$ by the bound
in the proof of Lemma~\ref{ca:gamma}, applied to the periodic
box with the original strip fixed at zero. Thus all other
pairs are separated by more than $\sqrt2$, since the next
lattice distance is two. The assignments are unique, so the
permutations cancel the particle factorial. Letting the cube
grow at fixed $t$ gives
\[
 p(t)\ge (1+1/t)^{-8}
       \big(t-8\log t+v_k-C(\log k)/k\big).
\]
Together with \eqref{rf:boxes} this is the required lower bound.

For the upper bound take large cubic tori with side divisible
by $B$, and write $V$ for volume, $N$ for the particle count
and $\Delta=V-N\ge0$. We may restrict to
\begin{equation}\label{rf:near}
                  \Delta\le 20 V(\log t)/t .
\end{equation}
In fact the remaining terms have total weight at most
$\exp((t-20\log t+1)V)$, by bounding the activity factor
and using the ideal gas at activity one.

Divide into cubes $Q$ of side $B$. In the ball of radius
$20B$ about the center of $Q$, require that $A$ from
Section~\ref{pk:cells} be absent and that the sum of $s_C$
over cells with barycenters in the ball be at most $t^{-3/5}$.
Call such cubes good. The number of other cubes is at most
$C t^{3/5}\Delta$ by Proposition~\ref{pk:halo} and
Lemma~\ref{pk:rigidity}, since the balls have bounded overlap
and we can cover $A$ by the unit balls in that proposition.
Their total volume is at most
\[
       C B^8 t^{3/5}\Delta
          \le C V t^{-1/15}\log t=o(V/k).
\]

In a good cube there is an isometric copy $U\Lambda+c$ with
two-sided matching error at most
\begin{equation}\label{rf:error}
                     \delta_t=C B^2 t^{-3/5}
\end{equation}
on the cube and its fixed-width enlargement. Indeed take a
cell containing the center, a vertex $p$ of this cell and
use \eqref{pk:propagate} to radius $5B$ about $p$. The
measure in that estimate has no contribution there from $A$.
Take $c$ within a bounded distance of the center and use a
fixed $t^{-2}$-net for $U,c$, with at most $t^C$ choices per
cube. A nearest net point retains the estimate with an enlarged
constant. From now on use that net point. All the sites used
below have unambiguous matches by separation. Every ideal
cell meeting one of these sites is regular with its full
set of matches, by the defining test with fixed $r_0$.
Their barycenters are within $3B$ of the cube center, so
$d_C\ge H$ in Proposition~\ref{pk:halo} for large $t$.

Tile the lattice of the chosen net point by translates of
the lattice $k$-box in its basis coordinates, retaining boxes
all of whose sites are in $Q$ at distance at least three
from the boundary. The number of retained sites per good
cube is $B^8+O(k B^7)$, by the unit covolume and diameter
$O(k)$ of the tiled parallelepipeds. Denote by $M$ the number
of retained boxes in all cubes and by $n_*=Mk^8$ their total
number of sites. The matches are distinct, and
\begin{equation}\label{rf:total}
             V-CV/k\le n_*\le N\le V .
\end{equation}
Recording the good cubes and their net points costs
$O(V\log t/B^8)$ in the logarithm. For each choice and count
keep only configurations satisfying its conditions. Label the $n_*$
particles at the specified matches, writing their coordinates
as
\[
                     X_i=c+U(i+y_i/t).
\]
Here $i\in\Lambda$ denotes the site in the chosen copy.
The Jacobian is $t^{-8n_*}$. For the remaining $h=N-n_*$
particles we can bound the unordered volume by $V^h/h!$.
Indeed there are $N!/h!$ choices of the ordered matches
among $N$ integration variables, canceling the original
factorial except for $h!$. This volume has logarithm at most
$C V(\log k)/k$ by \eqref{rf:total}. The boundary strips of
the retained boxes cost at most $C V(\log t)/k$ in log volume
in the $y$ coordinates, by \eqref{rf:error} and their number
of sites. We now hold these strip values and the remaining
particles fixed.

\paragraph{Accounting for the normal displacements.}
For a root edge with an endpoint in the interior of a retained
box let $g_e=|X_j-X_i|-\sqrt2$. All such edges lie entirely
in that box, and they are distinct. The hard inequalities give
\[
       -C t\delta_t^2\le B_e y\le t g_e .
\]
For the first inequality expand the squared length, and for
the second project the length on the ideal direction.
Every cell incident to any such edge is regular with
$s_C\le t^{-3/5}$ and is outside the fixed halo. Keeping the
full coefficient in Proposition~\ref{pk:halo} gives
\begin{equation}\label{rf:flux}
 \frac{8}{120\sqrt2}\sum_{e\text{ touching interiors}}g_e
                    \le (1+C t^{-3/5})\Delta .
\end{equation}
Indeed the expansion in Lemma~\ref{pk:rigidity} gives the
weight $8v_C/(m_C\sqrt2)$ to each edge in a regular cell,
up to a relative error $O(t^{-3/5})$ on the cells in question.
For a given edge the sum of $v_C/m_C$ over its incident
cells is $1/120$. It is constant on ideal edges by symmetry,
and its sum over one lattice period is precisely the volume
of the period, with $120$ edges per unit volume. The full
incidence is present here. Summing over the union of the
incident cells and dropping unused nonnegative gaps proves
\eqref{rf:flux}.

View the sites of each box as a copy of $\Lambda/k\Lambda$.
Write $a_i=y_i$ on its strip, $a_i=0$ on its interior. Put
$\epsilon=C t\delta_t^2+2/k$ with $C$ sufficiently large.
Since $t\delta_t^2=O(t^{-1/30})$, we have $\epsilon=O(1/k)$.
Assign offsets
\[
 q_e=
 \begin{cases}
      \epsilon+B_e a,&e\text{ touching the interior},\\
      \epsilon,&\text{otherwise}.
 \end{cases}
\]
No edge touching the interior crosses the periodic seam.
These offsets are fixed once the strip values have been
specified. In each box,
\[
       \sum_e q_e=120 k^8\epsilon+
                            \sum_{e\text{ touching the interior}} B_e y .
\]
In fact $B_e(y-a)=0$ for an edge with both ends in the
strip, and the sum of $B_e(y-a)$ over the whole torus
vanishes by balance at each site. Thus the sum on the right
is the same for all fillings. Write $\bar a_D$ for the
normalized offset sum of \eqref{rf:jensen} in box $D$.
Whenever a joint filling exists, \eqref{rf:flux} gives
\begin{equation}\label{rf:budget}
 \sum_D k^8\bar a_D\le
           Cn_*/k+(1+C t^{-3/5})t\Delta/8 .
\end{equation}

\paragraph{Bounding the volume of the fillings.}
Use the field $u=y-a$ on each box, and allow its zero strip
coordinates to vary independently in balls of radius $1/(4k)$.
Then $q_e+B_e u\ge 1/k$ still holds throughout the resulting
set of fields by the slack in $\epsilon$. In particular
$\bar a_D\ge 1/(\sqrt2 k)$. Orthogonally project off the
constant vectors. The projected set lies in $K_k[q]$,
and the eight orthonormal constant coordinates have norm
at most $C t k^4$ by the initial displacement bound.
Fubini and \eqref{rf:jensen} bound the log volume available
to the interior variables of this box by
\[
 k^8\gamma_k +8(k^8-1)\log\bar a_D
                         + C k^7\log k+C\log t .
\]
Indeed the additional strip balls cost at most $C k^7\log k$
when dividing by their product volume. This reasoning can be
applied to the product of all boxes, retaining only the given
bounds on the displacements and on the slacks. If the joint
fiber is empty there is nothing to bound.

Use $\log s\le s-1$ and \eqref{rf:budget}. At fixed $N$
in \eqref{rf:near}, including the activity, the Jacobian and all
the preceding costs bounds the log weight by
\begin{align*}
 &tN-8n_*\log t+n_*\gamma_k
        +8(1-k^{-8})\sum_D k^8\log\bar a_D
                                   +O(V(\log t)/k)\\
 &\qquad\le tV-8n_*\log t+n_*(\gamma_k-8)
               +C t^{-3/5}t\Delta+O(V(\log t)/k)\\
 &\qquad\le V\big(t-8\log t+\gamma-8+O((\log t)/k)\big).
\end{align*}
The bounds are uniform in the discrete choices. We used
\eqref{rf:total}, \eqref{rf:near} and Lemma~\ref{ca:gamma}
in the last line. Summing over the at most $V+1$ counts
and taking the thermodynamic limit proves \eqref{rf:p}.

Finally bound $\rho_\mu$ by the two secants of the pressure
as above, using the endpoints
$t(1\pm h)$ with $h=t^{-1/96}\sqrt{\log t}$. The logarithm
term has secant slope differing from $-8/t$ by $O(h/t)$
and the remainder costs $O(t^{-1/48}\log t/(th))=O(h/t)$.
This proves \eqref{rf:rho}.
\end{proof}

\subsection{The cost of deficient stars and large gaps}\label{dt:sub}

A particle is deficient if its incident regular cells do not
comprise a full lattice star. For a regular cell $C$ write
$g_e=|e|-\sqrt2$ for each of its original edge excesses. Set
\[
 T_t(Y)=t\,\#\{\text{deficient particles in }Y\}
       +\sum_{C:\,x_C\in Y}\sum_{e\subset C}(t g_e-U)_+,
 \qquad U=C_0\log t ,
\]
where the inner sum is over original edges. This is a random
measure evaluated on the region $Y$, with the configuration
implicit. Its local definition makes sense in infinite volume.
The pressure estimate allows a positive multiple of this cost
in the exponent with the same order of remainder.

\begin{proposition}\label{dt:estimate}
For $C_0$ sufficiently large there is an absolute $\theta>0$ such
that, on cubic tori of volume $V$ and side divisible by
$B=\lfloor t^{1/48}\rfloor^2$, the partition function $Z_\theta$
with the additional factor $\exp(\theta T_t(\mathbb T))$ satisfies
\[
 \limsup_{V\to\infty} V^{-1}\log Z_\theta
       \le t-8\log t+\gamma-8+C t^{-1/48}\log t .
\]
For all sufficiently large $t$, every stationary Gibbs law of
the original gas satisfies on a unit cube $Q$
\begin{equation}\label{dt:bound}
       \mathbb E_\mu T_t(Q)\le C t^{-1/48}\log t .
\end{equation}
In particular the intensity of deficient particles is at most
$C t^{-1-1/48}\log t$.
\end{proposition}

\begin{proof}
A deficient particle lies in $A$ since a missing incident cell
leaves an open sector in the chart of Lemma~\ref{pk:rigidity}.
By separation there are at most $Cb$ such particles.
By Proposition~\ref{pk:halo} and \eqref{pk:rigid} we have
$T_t(\mathbb T)\le C t\Delta$ on the whole torus.
Choose $\theta$ so small that $\theta T_t(\mathbb T)\le t\Delta/4$.
Then the contribution violating \eqref{rf:near} is at most
$\exp((t-15\log t+1)V)$.

For the remaining terms keep the same choices of cubes, lattice
boxes, labels and boundary strips. Let $I$ be the set of physical
edges touching retained interiors, identified with their ideal
labels. Write $k=\lfloor t^{1/48}\rfloor$,
$\lambda=8/(120\sqrt2)$ and $\lambda_k=\lambda(1-k^{-8})$.
The proof of \eqref{rf:flux} also gives
\begin{equation}\label{dt:flux}
 \lambda\sum_{e\in I}t g_e+
 c\left(t\,\#\{\text{deficient particles}\}
              +\sum_C\sum_{e\subset C,\,e\notin I}t g_e\right)
           \le (1+C t^{-3/5})t\Delta .
\end{equation}
Indeed on cells incident to $I$ retain all unused edge terms in
the linear expansion of $W_C$, with coefficients bounded below by
a positive constant. On all other cells use \eqref{pk:rigid}
and Proposition~\ref{pk:halo}.

Recall $q_e$, $a$, $\epsilon$ and the field $u=y-a$ with its
extra strip variables from the proof of Theorem~\ref{rf:pressure}.
For $e\in I$ the slack $h_e=q_e+B_eu$ satisfies
$h_e\ge t g_e$, including after perturbation of the strip.
Indeed
\[
            0\le t g_e-B_e y\le C t\delta_t^2
\]
by Taylor expansion of the norm about the ideal step. Take the
constant in $\epsilon$ to cover this error. Each physical edge
has bounded multiplicity in $T_t$. Decreasing $\theta$ if necessary,
\eqref{dt:flux} gives
\begin{equation}\label{dt:subtraction}
 \theta T_t(\mathbb T)\le
   (1+C t^{-3/5})t\Delta-\lambda_k\sum_{e\in I} B_e y
                  +\alpha\sum_{e\in I}(h_e-U)_+
\end{equation}
with $\alpha=C_1\theta<\lambda/4$. Here
$\lambda_k B_e y\le\lambda t g_e$ by projection and $g_e\ge0$.
The first two terms on the right depend only on the strips and
the particle count, since
$\sum_{e\in I}B_e y=\sum_D\sum_{e\in D} q_e-120n_*\epsilon$,
where the inner sum counts all periodic edges of a retained box.

The last term of \eqref{dt:subtraction} is unchanged by removing
constant translations. On a box $D$ we need an upper bound on
\[
   \int_{K_k[q]}\exp\left(\alpha
               \sum_{e\in I\cap D}(q_e+B_eu-U)_+\right)\,du .
\]
Expand the product using
\[
 e^{\alpha(h-U)_+}
    =1+\int_U^\infty\alpha e^{\alpha(v-U)}
                                \mathbf 1_{\{h\ge v\}}\,dv .
\]
For a subset $F$ of edges chosen from the integral terms, write
$v_e=0$ off $F$. The volume with the extra inequalities equals
$|K_k[q-v]|$. By \eqref{rf:jensen} and $\log s\le s-1$ it is at
most
\[
 \exp\left(k^8\gamma_k-8(k^8-1)
                        +\lambda_k\sum_{e\in D}(q_e-v_e)\right)
\]
also when the volume vanishes. Integrating and summing, the same
bound with $v=0$ suffices up to the factor
\[
       \left(1+\frac{\alpha e^{-\lambda_k U}}
                             {\lambda_k-\alpha}\right)^{120k^8}.
\]
Its log is $O(k^8/k)$ for $C_0$ sufficiently large.

Combining these bounds over boxes, the sum of the offsets cancels
against the strip term of \eqref{dt:subtraction} up to
$O(n_*\epsilon)$. The activity $tN$ together with the first term
of \eqref{dt:subtraction} costs $tV+O(t^{-3/5}t\Delta)$ in the
logarithm. The extra strip balls, the constant coordinates, and
all other volumes have exactly the previous upper bounds, since
\eqref{dt:subtraction} holds for every choice of the extra strip
variables. The asserted upper bound on $Z_\theta$ follows.

Finally apply the Gibbs equations in a cube of side $L$. Let
$Q'$ be its concentric cube of side $L-2w$, where $w$ exceeds
the range of the tests defining $T_t$, and set
$L'=B\lceil(L+4)/B\rceil$. For any exterior, drop the exterior
exclusions in the numerator, leave the added margin empty and
periodize on the torus $\mathbb T_{L'}$. This preserves $T_t(Q')$.
In the denominator leave an inner strip of width two empty.
Jensen's inequality and stationarity now give
\[
 \theta |Q'|\mathbb E_\mu T_t(Q)
 \le \log\mathbb E_\mu e^{\theta T_t(Q')}
 \le \log Z_\theta(\mathbb T_{L'})-\log Z_{L-4}(t).
\]
Divide by $L^8$, let $L\to\infty$ at fixed $t$, and use
\eqref{rf:p} to obtain \eqref{dt:bound}.
\end{proof}

\section{Prediction from a distant shell}\label{pr8:sec}

Let $\mu$ be any stationary packing law of minimum separation
$\sqrt2$ and intensity $\rho$. For $R\ge1$ let $\mathcal F_R$ be
the sigma field generated by the points outside $B_R(0)$.

\begin{theorem}\label{pr8:theorem}
There is a bounded local real function $H$, the difference of a
function and one of its translates, and constants $c,C>0$ such
that for every stationary packing law $\mu$ with $1-\rho\le c$
and $R\ge1$,
\begin{equation}\label{pr8:prediction}
  \operatorname{Var}_\mu H\ge c,\qquad
  0\le \operatorname{Var}_\mu H-
     \operatorname{Var}_\mu \mathbb E_\mu(H\mid\mathcal F_R)
                     \le C R(1-\rho).
\end{equation}
The upper bound still holds if the observation is restricted to
the shell $R\le |x|\le R+C$. In particular for stationary Gibbs
laws at activity $e^t$ and all sufficiently large $t$ the bound
is $C R/t$.
\end{theorem}

The loss of variance is small for $R=o(t)$. At fixed $t$ the
estimate deteriorates as $R$ grows. We read the directions of
local Fourier waves from neighboring pairs. Differentiating the
direction along a path of length $R$ could cost another factor
of $R$. To avoid this loss, we average the Helmholtz equation
against a complex Gaussian moving along a straight segment.

\subsection{A propagation estimate for stationary fields}

Let $f$ be a complex scalar field and $v$ a unit vector field
on $\mathbb R^8$, jointly stationary with bounded $C^2$ norms
and $|f|\le1$. Fix $\lambda>0$, and put
\begin{align}
 e(x)&=|\nabla v(x)|+
       |\nabla f(x)-\mathrm i\lambda v(x)f(x)|
                +|(\Delta+\lambda^2)f(x)|,\notag\\
 \epsilon&=\mathbb E e(0),\qquad T_s(x)=x+s v(x).
                                                    \label{pr8:field}
\end{align}
The constants below can depend on $\lambda$.

\begin{lemma}\label{pr8:wave}
For every $R\ge1$ and every compactly supported continuous
function $h$,
\begin{equation}\label{pr8:prop}
 \mathbb E\left|\int h(x)f(x)\,dx
  -e^{\mathrm i\lambda R}\int h(T_R(x)) f(x)\,dx\right|
                     \le C R\epsilon\|h\|_1 .
\end{equation}
\end{lemma}
\begin{proof}
We start by finding a set on which all the maps $T_s$, $0\le s\le R$, are injective.
Use the maximal average
\[
       g(x)=\sup_{0<a\le 8R}\frac{1}{|B_a|}
                     \int_{B_a(x)}|\nabla v(y)|\,dy
\]
and let $G=\{x:g(x)\le c_0/R\}$ with $c_0$ a small fixed constant.
Then
\begin{equation}\label{pr8:good}
        \mathbb P(0\notin G)\le C R\epsilon .
\end{equation}
Indeed, on a cube of side $L$ the measure of its bad set is at
most $C R$ times the integral of $|\nabla v|$ on its enlargement
by $8R$. To see this, cover a compact subset of the bad set by
finitely many witnessing balls, and select disjoint balls in
decreasing order of radius. Their triples cover the compact
set. Sum their volumes and use inner regularity. Take expectations,
divide by $L^8$ and send $L$ to infinity.

For $|x-y|\le4R$ we use the local version of the
pointwise Sobolev estimate of Haj{\l}asz \cite{ge:Hajlasz},
\[
           |v(x)-v(y)|\le C |x-y|(g(x)+g(y)).
\]
This follows by telescoping the averages on the concentric balls
of dyadic radii down from $|x-y|$ at each point and comparing
the first two averages on $B_{2|x-y|}(x)$. The mean oscillation
on a ball of radius $a$ is bounded by $C a$ times the mean
of $|\nabla v|$ there. This last estimate follows by integrating
the segment formula between two points of the ball, changing
variables in the first endpoint on the first half of the
segment and in the second on the other half. For $|x-y|>4R$
use $|v(x)-v(y)|\le2$. Thus on $G$, uniformly for $0\le s\le R$,
\[
   |T_s(x)-T_s(y)-(x-y)|\le |x-y|/2 .
\]
In particular $T_s$ is injective on $G$. There its Jacobian
$J_s=\det(I+s\nabla v)$ is bounded below by a positive constant
and $|J_s-1|\le C R|\nabla v|$.

For any nonnegative field $a$ jointly stationary with the data,
\begin{equation}\label{pr8:sample}
  \mathbb E\big[\mathbf1_G(0)J_s(0)a(T_s(0))\big]
                         \le \mathbb E a(0).
\end{equation}
Indeed, for a mark $b$ jointly stationary with $v$ and a
deterministic nonnegative integrable $k$, Tonelli's theorem
gives
\begin{equation}\label{pr8:fubini}
       \mathbb E\int k(T_s(x)) b(x)\,dx
                  =\|k\|_1\mathbb E b(0),
\end{equation}
first for nonnegative marks, then for integrable marks by
linearity. The left side equals
$\int \mathbb E[k(x+s v(0))b(0)]\,dx$.
Take $k$ of integral one and $b=\mathbf1_G J_s(a\circ T_s)$,
and change variables on $G$ using injectivity. This gives
\eqref{pr8:sample}. Ordinary change of variables applies on
a countable cover by neighborhoods of local invertibility,
partitioning $G$ along that cover. We will also use
\eqref{pr8:sample} without $J_s$ at the cost of a fixed factor.
For example, for every fixed $z$,
\begin{equation}\label{pr8:path}
       \mathbb E[\mathbf1_G(0)e(T_s(0)+z)]\le C\epsilon .
\end{equation}

\paragraph{A transport formula.}
For $0\le s\le R$ let $\phi_s$ be the integrable complex Gaussian
with
\begin{equation}\label{pr8:gauss}
   \int \phi_s(z)e^{\mathrm i\xi\cdot z}\,dz
       =\exp\left(-\tfrac12(R-\mathrm i s/\lambda)|\xi|^2\right).
\end{equation}
Explicitly, with $a_s=R-\mathrm i s/\lambda$,
\[
   \phi_s(z)=(2\pi a_s)^{-4}
              \exp(-|z|^2/(2a_s)),\quad
   |\phi_s(z)|\le C R^{-4}e^{-c|z|^2/R},\quad
   \partial_s\phi_s=-\frac{\mathrm i}{2\lambda}\Delta\phi_s .
\]
The transform identity follows from the real Gaussian identity
by analytic continuation in the right half-plane. For a fixed
starting point $x$ freeze the unit vector $u=v(x)$ and set
$F(y)=e^{-\mathrm i\lambda u\cdot(y-x)} f(y)$. Then
\[
  (\Delta+2\mathrm i\lambda u\cdot\nabla)F(y)
      =e^{-\mathrm i\lambda u\cdot(y-x)}(\Delta+\lambda^2)f(y).
\]
Consequently, for $b_s=\int\phi_s(z) F(x+su+z)\,dz$,
\[
          |b'_s|\le(2\lambda)^{-1}
                    \int|\phi_s(z)|e(T_s(x)+z)\,dz .
\]
Indeed, after integration by parts,
\[
 b'_s=-\frac{\mathrm i}{2\lambda}\int\phi_s(z)
 (\Delta+2\mathrm i\lambda u\cdot\nabla)F(x+su+z)\,dz.
\]
All differentiations are justified by bounded derivatives and
Gaussian decay. At $x=0$, integration and \eqref{pr8:path}
give
\begin{equation}\label{pr8:transport}
         \mathbb E[\mathbf1_G(0)|b_R-b_0|]\le C R\epsilon .
\end{equation}

At either endpoint we can use the local plane wave, since
\begin{equation}\label{pr8:taylor}
  |f(y+z)-f(y)e^{\mathrm i\lambda v(y)\cdot z}|
     \le C (|z|+|z|^2)\int_0^1 e(y+qz)\,dq .
\end{equation}
Indeed integrate the derivative of
$e^{-\mathrm i\lambda q v(y)\cdot z}f(y+qz)$, using
$|v(y+qz)-v(y)|\le |z|\int_0^q e(y+az)\,da$.
The error after integration against $|\phi_s|$ at $y=T_s(0)$
and expectation with $\mathbf1_G(0)$ is at most $C R\epsilon$
by \eqref{pr8:path}. Inserting these plane waves at $s=0,R$
into \eqref{pr8:transport} gives
\begin{align}
 \mathbb E\big[\mathbf1_G(0)
    |f(0)-e^{-\mathrm i\lambda R} M f(T_R(0))|\big]
                          &\le C R\epsilon,\label{pr8:atten}\\
 M&=\exp(-(1-\mathrm i/\lambda)D),\qquad
 D=\tfrac12 R\lambda^2|v(T_R(0))-v(0)|^2 .\notag
\end{align}

\paragraph{Removing the Gaussian factor.}
We have $|M|\le1$ and $|1-M|\le C(1-|M|)$, the latter by
integrating the derivative of the exponential from zero to $D$.
On the other hand \eqref{pr8:sample} for $a=|f|$, and the
Jacobian estimate, give
\[
   \mathbb E[\mathbf1_G(0)|f(T_R(0))|]
           \le \mathbb E|f(0)|+C R\epsilon .
\]
By \eqref{pr8:good} and \eqref{pr8:atten}, the expectation
on the left with the extra factor $|M|$ is at least
$\mathbb E|f(0)|-C R\epsilon$. Subtracting gives
\[
  \mathbb E[\mathbf1_G(0)|1-M|\,|f(T_R(0))|]\le C R\epsilon .
\]
We may therefore replace $M$ by one in \eqref{pr8:atten}.

To finish, restrict the second integral of \eqref{pr8:prop} to
$G$, replace $e^{\mathrm i\lambda R}f(x)$ there by
$f(T_R(x))$, and insert the factor $J_R(x)$. By
\eqref{pr8:fubini} applied with $k=|h|$, the three expected
absolute errors sum to at most $C R\epsilon\|h\|_1$. The
result is the first integral restricted to $T_R(G)$. The expected
$|h|$-mass of the missed part is
\[
    \|h\|_1\big(1-\mathbb E[\mathbf1_G(0)J_R(0)]\big)
                    \le C R\epsilon\|h\|_1
\]
by the same change of variables. This proves the lemma.
\end{proof}

\subsection{The fields from local positions}

For the distance $D_a$ to an isometric copy of $E_8$ used in
Section~\ref{pk:cells}, stationarity implies
\begin{equation}\label{pr8:distance}
          \mathbb E_\mu D_a(0)\le C_a(1-\rho)
\end{equation}
at every fixed $a$. Indeed, restrict a sample to a cube of side
$L$ and periodize with periods $(L+4)\mathbb Z^8$. This is still
a packing. At points farther than $a+2$ from the boundary the
distance is unchanged because of its truncation at one. Integrate
Lemma~\ref{pk:compact} in this region and then use Fubini and
\eqref{pk:LP}. The integral is at most the volume of $B_{S_a}$
times $M_a((L+4)^8-N)$, where $N$ is the number of retained
points. Take expectations, divide by $L^8$ and send $L$ to
infinity. This proof also gives $\rho\le1$.

Put $\Lambda=E_8$, write $\Phi$ for its set of roots and
take $\lambda=2\pi\sqrt2$. Use a finite smooth nonnegative
partition of unity $\chi_j$ on the unit sphere by caps
$|w-b_j|<1/20$ about unit vectors $b_j$. Choose smooth
$0\le\widetilde\chi_j\le1$, equal to one on the support of
$\chi_j$ and supported on $|w-b_j|<1/10$. At each site $p$
of the packing $X$ use all $q\in X\setminus\{p\}$, with
\[
    w_{pq}=(q-p)/|q-p|,\qquad a_{pq}=\zeta(|q-p|),
\]
where $\zeta$ is a smooth function between zero and one,
one near $\sqrt2$ and zero outside
$(\sqrt2-1/20,\sqrt2+1/20)$. For a fixed $p,j$ there is at
most one $q$ with $a_{pq}\widetilde\chi_j(w_{pq})\ne0$,
since two would violate minimum separation.

Choose a smooth nonnegative bump $k$ supported on $B_2(0)$ and
at least one on $B_{3/2}(0)$. Set
\[
   Z(x)=\sum_{p\in X}k(x-p),\qquad
   c_p(x)=k(x-p)\,\theta(Z(x)),
\]
with $\theta$ smooth on $[0,\infty)$, equal to $1/s$ for
$s\ge1$ and satisfying $0\le s\theta(s)\le1$. Define
\begin{align*}
 f_j(x)&=\sum_p c_p(x)\sum_{q\ne p}
       a_{pq}\chi_j(w_{pq})e^{\mathrm i\lambda w_{pq}\cdot(x-p)},\\
 V_j(x)&=b_j+\sum_p c_p(x)\sum_{q\ne p}
       a_{pq}\widetilde\chi_j(w_{pq})(w_{pq}-b_j),\qquad
 v_j(x)=V_j(x)/|V_j(x)|.
\end{align*}
We have $|V_j-b_j|\le1/10$ and $|f_j|\le1$. These are
translation covariant fields of uniformly bounded $C^2$ norms,
read within distance four. Their sums contain bounded numbers
of terms by separation.

For $X=p_0+U\Lambda$ with $U$ orthogonal, $Z\ge1$ by the
covering radius. The vector fields are constant and
\begin{equation}\label{pr8:waves}
  f_j(x)=\sum_{r\in\Phi}\chi_j(Ur/\sqrt2)
                e^{2\pi\mathrm i(Ur)\cdot(x-p_0)} .
\end{equation}
Indeed all the phases at different sites agree by integrality
of $\Lambda$, and the radial cutoff selects precisely its roots.
In the sum there is at most one nonzero term, and in that case
$v_j=Ur/\sqrt2$ for the corresponding $r$. Hence all three
errors in \eqref{pr8:field} vanish, also if the sum is empty.

For a general packing each of the three errors for $f_j,v_j$
at $x$ is at most $C D_{10}(x)$. In fact when this distance
is small we can match to a lattice on $B_6(x)$ with displacement
at most the distance plus an arbitrarily small excess. The
matching is one-to-one by separation and uses the larger ball
to include all potentially relevant sites. Differentiating the
formulas above in $x$ through order two gives smooth functions
of these finitely many positions with uniformly bounded first
derivatives in the positions. The denominator $|V_j|$ stays
bounded below and the pairs stay separated on the short segment
of interpolation between the positions. Compare to the zero
errors on the lattice. For larger distances the uniform bounds
suffice. Therefore each pair $f_j,v_j$ satisfies the hypotheses
of Lemma~\ref{pr8:wave} with $\epsilon\le C(1-\rho)$ by
\eqref{pr8:distance}.

\subsection{The local test and the shell}

Let $k_0$ be a smooth even nonnegative bump of integral one
supported in $B_{1/16}(0)$. Its Fourier transform is strictly
positive at $|\xi|=\sqrt2$ in the convention of
Section~\ref{pk:sec}. Fix $a$ with $0<|a|<1/\sqrt2$ and put
\[
       h(x)=k_0(x)-k_0(x-a),\qquad
       H(X)=\operatorname{Re}\int h(x)\sum_j f_j(x)\,dx .
\]
This function is bounded, local and centered by stationarity.
For the estimator take $r=R+6$ and use
\[
   \operatorname{Re}\sum_j e^{\mathrm i\lambda r}
       \int h(x+r v_j(x)) f_j(x)\,dx .
\]
The support in $x$ lies in $r-1\le |x|\le r+1$ since the
vectors have unit length. As the fields have range four,
only particles in $R+1\le |x|\le R+11$ are needed.
By Lemma~\ref{pr8:wave} the expected absolute error is at most
$C R(1-\rho)$. Clipping the estimator
to $[-\|H\|_\infty,\|H\|_\infty]$ gives the same order of
upper bound for its expected squared error. Conditional
expectation minimizes the expected squared error, proving the
upper bound in \eqref{pr8:prediction} for either observation.

It remains to check that the local signal has positive variance.
On the crystal $p_0+U\Lambda$, summing \eqref{pr8:waves} over
$j$ gives the real sum of the root characters. Thus the mean
square of $H$ over translates modulo $U\Lambda$ is
\[
  \sum_{r\in\Phi}|\widehat k_0(Ur)|^2
                   |1-e^{2\pi\mathrm i Ur\cdot a}|^2 .
\]
It has a positive minimum over $U$. Indeed the roots span, so
some $Ur\cdot a$ is nonzero, and all have magnitude below one.
Use compactness and continuity. The ball $B_2(0)$ contains a
fundamental Voronoi cell of $U\Lambda$ centered at zero, so
$\int_{B_2(0)}H(X-y)^2\,dy$ on any such crystal is at least
this positive constant. The same lower bound with a factor
$1/2$ holds whenever $D_{20}(0)$ is sufficiently small by
the uniform local comparison of the fields. This event has
probability at least $1/2$ by \eqref{pr8:distance} when
$1-\rho$ is small. Take expectations and use stationarity.
This proves the lower bound in \eqref{pr8:prediction}. Finally
\eqref{rf:rho} gives $1-\rho\le C/t$ for every stationary
Gibbs law at large $t$, proving Theorem~\ref{pr8:theorem}.

\guide{Material complexes}

\section{An exact sum over completed cell complexes}
\label{ca:sec}

The regular cells of Section~\ref{pk:cells} may leave arbitrarily
large holes. We fill them with auxiliary points and use the Delaunay
tessellation to complete the complex, keeping its degree bounded.
Both the normalization for the auxiliary points and the volume
estimate for an exceptional region depend only on that region
and a fixed number of neighboring layers.

Write $\mathbb T=\mathbb R^8/\Gamma$, $V=|\mathbb T|$, and assume
the injectivity radius exceeds a sufficiently large fixed constant.
The real particles $X$ have mutual distances at least $\sqrt2$.
We use physical units in this section.

\subsection{Adding auxiliary points}
\label{ca:ghosts}

Call a finite auxiliary set $G$ admissible for $X$ if
\begin{align}
  &d(g,X)>1.2\quad(g\in G),\qquad
      |g-g'|>0.5\quad(g,g'\in G,\ g\ne g'), \label{ca:sep}\\
  &d(y,X)>1.3\quad\Longrightarrow\quad d(y,G)\le0.9
                          \quad(y\in\mathbb T). \label{ca:cover}
\end{align}
Here and below distance to the empty set is infinite. We call the
members of $G$ ghosts. Write $I_X(G)$ for this indicator and put
\begin{equation}\label{ca:normalizer}
 Z_X^{\rm g}=\sum_{m\ge0}\frac1{m!}\int_{\mathbb T^m}
           I_X(\{g_1,\ldots,g_m\})\,dg_1\cdots dg_m .
\end{equation}
Repeated points can be ignored in such Lebesgue integrals.
The conditional density $I_X(G)/Z_X^{\rm g}$ relative to the
same unordered measure has mass one.

\begin{lemma}\label{ca:uniform}
The normalizer in \eqref{ca:normalizer} is finite and positive.
On every admissible list of $m$ ghosts,
\[
                    (Z_X^{\rm g})^{-1}\le C^m .
\]
The completed packing $X\cup G$ has separation at least $0.5$
and covering radius at most $1.3$. Every point of every regular
cell is within $1+C\eta<1.2$ of a real particle.
\end{lemma}

\begin{proof}
Dropping all conditions gives $Z_X^{\rm g}\le e^V$.
Take a maximal $0.7$-separated set in
$\{d(\cdot,X)>1.3\}$ and call its size $k$. The set is finite by
packing. Allow one ghost to move independently in each ball of
radius $0.04$ around its members. The separations in
\eqref{ca:sep} hold and \eqref{ca:cover} follows from maximality.
The balls are disjoint, so the $k!$ assignments cancel the
factorial in \eqref{ca:normalizer}. This gives a lower bound
$|B_{0.04}|^k$, including the case $k=0$. Each member of the
separated set lies within $0.9$ of a ghost of any admissible list.
Packing in these balls gives $k\le C m$. The separation and covering
assertions follow from the two conditions. For a point in a regular
cell use the witnessing lattice in Section~\ref{pk:cells} and its
covering radius one. Every needed lattice site is within the
witnessing ball and has a matched real particle.
\end{proof}

\subsection{The geometric complex}
\label{ca:complex}

Use all periodic lifts of the completed packing. Under the joint
measure on particles and ghosts, almost surely no
ten distinct sites in a ball of radius $4$ are cospherical, and no
nine in such a ball are affinely dependent. Indeed these are proper
algebraic conditions on distinct particle and ghost coordinates.
The local lifts do not repeat a site, and the conditional ghost
law is absolutely continuous. There are only countably many choices
of the lifts.

For each $y\in\mathbb R^8$ take the convex hull of all sites
nearest to $y$. These hulls form the Delaunay tessellation.
For a prescribed $x$ maximize
\[
       d(y,X\cup G)^2-|x-y|^2
       =\min_{p\in X\cup G}\bigl(|p|^2-|x|^2-2y\cdot(p-x)\bigr)
\]
over $y$, with the periodic convention on the right.
The covering bound gives existence. At a maximizer $x$ lies
in the hull of the nearest sites, since otherwise a separating
direction strictly increases all active terms. Only finitely many
sites are relevant locally. Conversely a convex representation of
$x$ by nearest sites gives a weighted average constant in $y$,
and hence maximality. For two maximizing centers each site used
with positive coefficient for one must be nearest for the other.
It follows that the hulls meet in the hull of their common sites,
which is a face by subtracting the two sphere equations. The
diameter bound gives local finiteness. Thus the full cells tile,
and outside the indicated null set they are simplices. Their
diameters are at most $2.6$. They project face to face to the torus,
since any two intersecting cells have a unique relative lift.
For the lifting description of Delaunay subdivisions see
\cite[Chapter~2]{ca:DRS}.

\begin{lemma}\label{ca:merge}
For a generic admissible completion, every regular cell of
Section~\ref{pk:cells} is a union of completed Delaunay simplices
on its own vertices. Replacing each
such union by its regular cell gives a face-to-face complex with
regular simplices, regular cross polytopes and the remaining
simplices, called exceptional. The union of the closed exceptional
simplices is $A$ of Section~\ref{pk:cells}.
\end{lemma}

\begin{proof}
Fix a witnessing lattice. Throughout the ball of radius $40$
about the ideal cell center there are no ghosts, by the argument
of Lemma~\ref{ca:uniform}. At the ideal cell the empty circumsphere
has radius at most one and every other lattice site has a positive
gap from it. There are finitely many possibilities up to lattice
translation, and the gap is uniform.

Take the Delaunay triangulation of the perturbed vertices of
this one cell in their convex hull. Every full simplex in it has
circumcenter tending to the ideal center as $\eta\downarrow0$,
uniformly over the perturbations. Indeed, pass to a subsequence
with the same nine vertex labels. Unbounded centers, after
normalization, would give a supporting direction exposing at
least nine ideal vertices, by the nearest-site inequalities.
Every proper face of either polytope has at most eight vertices.
A bounded limiting center other than the ideal one also exposes
at least nine vertices, since all the ideal vertices have equal
distance to the ideal center. This proves the assertion even when
the nine limiting vertices are affinely dependent. The radii
converge to the ideal radius. Thus every such sphere stays empty
of the remaining completed sites by the uniform gap and the
witnessing condition. Each simplex is a completed Delaunay simplex.

The regular cells meet as asserted by Lemma~\ref{pk:rigidity}.
Their facets are simplices, so merging leaves no subdivision on
a facet. More explicitly, the intersection of a remaining simplex
with a merged cell is convex and contained in a supporting face.
It is a union of faces of the original triangulation on that
simplicial face, and hence a face. This proves the complex assertion
and the description of $A$.
\end{proof}

Use the graph on the original vertices with the edges of the
merged cells. The maximum degree and the number of cells at
each vertex are bounded by constants, by separation and the
diameter bound. In a periodic lift a segment of length $l$ meets
cells whose vertices lie in its $2.6$-neighborhood. The number
of such vertices is at most $C(1+l)$ by packing, and the cells
met have connected union of edge graphs. In particular, two
vertices at the ends of the segment can be joined in the graph
by at most $C(1+l)$ edges with the prescribed relative lift.
For a point in a cell one can start the search from any of its
vertices at the cost of a bounded number of further steps. These
bounds will always be used after merging.

\subsection{Periods and local tests}
\label{ca:tests}

A \emph{carrier} $K$ is a finite oriented cell complex homeomorphic
to the eight-dimensional torus. Its closed cells are embedded and
meet face to face, with the cell types just described. Vertices
are real or ghosts, with only real vertices on regular cells.
Assume uniform degree and incidence bounds large enough for the
geometric construction. The \emph{material metric} gives every
cell its ideal regular shape with edge length $\sqrt2$, including
the exceptional simplices.

At each vertex identify its incident regular cells with a subset
of a lattice star, using the full star when no exceptional cell
is incident. Record this identification modulo orientation
preserving lattice isometries. Use oriented charts, composing with
a root reflection if necessary. There are finitely many choices
at each star. On a packing the identifications are unique by
Lemma~\ref{pk:rigidity}. We check them with the regular-cell test
below. Require agreement on intersections, with a single change
of coordinates wherever two stars overlap on a full cell.

Thus the material metric has ordinary lattice charts off the
closed exceptional simplices. Indeed if the relative interior of
a face meets no exception, all cells through that face are
regular and are identified in the star of any one of its vertices.
Across each facet through the face the second cell is present,
since the carrier has no boundary. This gives the entire lattice
star of the face by facet connectivity around it. All these
requirements are local, and the labels on an ordinary patch are
the standard ones.

Choose an orientation preserving isomorphism
$h:H_1(K;\mathbb Z)\to\Gamma$. Choose a closed antisymmetric
edge cochain $\omega$ in $\Gamma$ representing its periods.
For example, set it to zero on a spanning tree and use the
periods of the corresponding fundamental cycles on the other
edges. For positions $Y_v\in\mathbb R^8$ use the increments
\begin{equation}\label{ca:inc}
                     L_{uv}=Y_v-Y_u+\omega_{uv}.
\end{equation}
Choose one root vertex and take its position in a half-open
fundamental cell of $\Gamma$. All remaining positions range over
$\mathbb R^8$. Denote the resulting product Lebesgue measure by
$dY_{K,h}$. Positions include ghosts. Each cell lifts by the
increments, uniquely up to common translation. For cross polytopes
use the coned interpolation of Section~\ref{pk:cells}.
The resulting continuous map into $\mathbb T$ has degree one.
Indeed its action on first homology is $h$ and the product of a
positive basis of the dual integral classes generates top
cohomology on the torus \cite[Section~3.2]{ca:Hatcher}.
Writing $V_C(Y)$ for the signed volume, summed on the coned
subdivision if necessary, we obtain
\begin{equation}\label{ca:vol}
                          \sum_C V_C(Y)=V .
\end{equation}
One can count preimages with their signs off the images of the
codimension-one faces and degenerate simplices and integrate.
This proof applies to folded positions as well.

For a lifted geometric cell $C$ with corner set $P_C$ define
\begin{equation}\label{ca:lower}
 q_C(x)=\min\left\{\sum_{p\in P_C}\lambda_p|p|^2:
       \lambda_p\ge0,\quad \sum_p\lambda_p=1,\quad
                            \sum_p\lambda_p p=x\right\}.
\end{equation}
This is convex and piecewise affine. Its restriction to every
simplicial facet is affine. In a common lift at a facet, the
two pieces therefore agree on that facet. Changing the common lift
adds the same affine correction to each piece in the translated
coordinates.

We use the following tests. A bounded search from a vertex uses
increments along all paths of a fixed maximum number of edges.
It can use several lifted copies of a vertex. Equal copies of the
same vertex in the same lift are counted just once. Fix the search
radius large enough to recover all sites at distance at most $100$
in the prescribed lift of an actual packing, as justified after
Lemma~\ref{ca:merge}. Enlarge it by a fixed number of steps to
read all incidences there.
\begin{enumerate}
\item Each lifted cell is convex with its stated faces, has diameter
at most $2.6$ and has positive oriented volume on every simplex
of its interpolation. All pairs of its distinct vertices have
distance at least $0.5$. Across each common facet the pieces
\eqref{ca:lower} make a convex bend, meaning that the joint
function is convex locally at relative interior points of
the facet.
\item Apply the three distance restrictions for pairs found by
the bounded searches. Real pairs have distance at least $\sqrt2$,
and the other two restrictions are \eqref{ca:sep}. On each lifted
cell check \eqref{ca:cover} using the searches from its corners.
\item At every real vertex check that the incident regular cells
are exactly those from the matching rule of Section~\ref{pk:cells}
on the real particles in the search, including their reference
identifications. In this test a prospective ideal cell containing
a match to the vertex has center within $3$ of it, so all searches
for a witnessing match, including the sites just outside the
radius-$50$ ball, fit in the specified range.
\end{enumerate}
Write $I_{K,h}(Y)$ for the product of the local indicators.
These tests use a bounded graph neighborhood of each center and
are invariant under common translations and orthogonal changes of
physical coordinates with the corresponding change of orientation.
For the matching test one may enumerate the finite lists of
possible labels as in Section~\ref{pk:cells}. The other geometric
tests can also be written using finite systems of equalities
and inequalities and quantification over real variables, including
the coverage test on a cell. In particular the indicators are
measurable.

\begin{proposition}\label{ca:embed}
The tests hold on the geometric complex of every generic completed
packing. Conversely, when they hold on an abstract carrier, the
map to the physical torus is a homeomorphism and the sites give
an admissible completion of a hard packing. Off the null set of
Delaunay ties its geometric complex is the given carrier.
\end{proposition}

\begin{proof}
On a generic completed packing each empty circumsphere gives
an affine function agreeing with $|p|^2$ at its sites and bounded
above by $|p|^2$ at all sites. Thus the affine interpolation on
the Delaunay simplices is convex, and on each merged cell it is
\eqref{ca:lower}. Lemma~\ref{ca:merge} and the search bound prove
all three tests.

For the converse each point of $\mathbb T$ has a finite inverse
image since each interpolating simplex maps injectively in a lift.
At every preimage the local degree is positive. In fact take
a neighborhood isolating the preimage whose boundary misses the
given value. Nearby values off the image of the lower dimensional
faces and in the image of an incident open simplex have at least
one preimage in this neighborhood, all with positive sign. The
local degree is constant in a small ball of values avoiding the
boundary image. The local degrees sum to one. Indeed excision at the preimages
splits the fundamental class into their local orientation classes,
as in the degree formula of \cite[Sections~2.2 and~3.3]{ca:Hatcher}.
There is therefore exactly one preimage everywhere. Compactness
gives a homeomorphism.

In the Euclidean lift the pieces \eqref{ca:lower} now give a
continuous convex function $q$. Indeed it is convex on all
lines crossing facets transversely off the smaller faces, hence
on every line by approximation. For any affine function $a$
satisfying $a(p)\le |p|^2$ at the lifted sites, \eqref{ca:lower}
gives $a\le q$. Conversely, every supporting affine function
of $q$ has this site inequality. In particular the Delaunay
description applies to its affine pieces.

We must establish separation before using the search bound.
Take a closest pair of distinct lifted sites.
The sphere with this pair as diameter has every other site
strictly outside. The affine function of this sphere is equal
to $|p|^2$ at the pair and strictly below at the other sites.
By convexity and the preceding paragraph, $q$ agrees with that
function throughout the segment between the pair. At the midpoint
any minimizing convex combination in \eqref{ca:lower} must therefore
use the two endpoints. They are vertices of a common cell,
so the first test gives separation at least $0.5$. Now the tube
argument after Lemma~\ref{ca:merge} applies to every segment.
Consequently the second test gives all hard exclusions and
\eqref{ca:cover}, and the third test gives precisely the required
regular cells. Every full affine piece of $q$ is the hull of the sites at which
its supporting plane meets the lifted data. Indeed, equality with
the plane requires equality at all sites used in a minimizing
combination in \eqref{ca:lower}. These sites lie on a common
empty sphere. Its radius is at most $1.3$ by coverage, so for
generic data the hull is a simplex.
Merging those in each prescribed regular cell therefore recovers
the carrier. Genericity can be used in the integral because in
each lift the finite sets of tie conditions have Lebesgue measure
zero.
\end{proof}

\paragraph{Tests inside an ordinary patch.}
On an ordinary patch containing the fixed searches with a buffer,
the local tests at its center are automatic apart from the real
root inequalities if all edge increments are within a fixed
small tolerance of the same rotation of the ideal increments.
No diagonal of a cross polytope has to be chosen. To check this, summing errors
along the finitely many edges puts every searched site within
$\eta/10$ of its rigid reference, on decreasing the tolerance.
There is then a witnessing match for each modeled cell using that
reference, and any second match gives the same cells near the
center by Lemma~\ref{pk:rigidity}. Coverage follows from the lattice
covering radius. Distinct nonroot sites have distance at least two
before perturbation. The convex bend across a common facet of two
distinct lattice cells is strict in the ideal tessellation. Each
supporting sphere of a full lower face of either perturbed cell
has center and radius close to those for that cell by the same
compactness argument as in Lemma~\ref{ca:merge}. Thus the affine
pieces at the facet still bend in the required direction. The
argument allows ties internal to a cross polytope. Also, if all
coned simplex gradients in the patch are sufficiently close to
$SO(8)$, they are close to a common rotation on the fixed search.
One first compares across each common facet, where the two
gradients agree on seven independent directions and the nearby
rotations have positive determinant. One then follows a bounded
number of facets. These assertions concern gradients on the fixed
patch only.

\subsection{Weights supported near exceptional components}
\label{ca:components}

Let $\mathcal I$ be the list of exceptional simplices. Distance
between cells in the following searches means minimum graph distance
between their vertices. In particular two cells sharing a vertex
have distance zero. Fix a large integer $D$ as follows. Let $H$
and the larger fixed neighborhood radius in the local conclusion
of Proposition~\ref{pk:halo} be given. Choose $D$ by the segment
bound after Lemma~\ref{ca:merge} so that the $D$-layer neighborhood
of any exception contains that physical neighborhood, including
all its incident cells and the searches needed there. We can
increase $D$ further. Join two exceptional simplices if their
distance is at most $10D$ and use the connected components $I$
of this relation. Write $A_I$ for the union of their closed
simplices, $\mathcal U_I$ for the regular cells of graph distance
at most $D$ from $I$, and $\mathcal P_I$ for the subcomplex
of all cells within $2D$ of $I$, including their faces.
We take $D$ larger than the diameter of the edge graph of any
one cell. The $\mathcal P_I$ are disjoint. In an embedded packing
the sets $A_I$ of distinct components have disjoint physical
neighborhoods of the required fixed radius, by our choice of $D$.
The number of vertices in $\mathcal P_I$ is at most $C|I|$, where
$|I|$ denotes the number of its exceptional simplices.

\begin{lemma}\label{ca:localnorm}
There are nonnegative functions $w_I$ of the data on
$\mathcal P_I$ such that on the support of $I_{K,h}$
\[
               (Z_X^{\rm g})^{-1}=\prod_I w_I .
\]
They can be chosen on all position data with
$0\le w_I\le C^{m_I}$, where $m_I$ is the number of ghosts
on the simplices in $I$.
\end{lemma}

\begin{proof}
All points with distance greater than $1.2$ from $X$ are in
the interiors of the exceptional regions, by
Lemma~\ref{ca:uniform}. This includes all possible ghost positions
and the entire set that needs covering. For each $I$ form the
normalizer \eqref{ca:normalizer} restricting the integration
and the coverage requirements to $A_I$, with real particles in
$\mathcal P_I$ as obstacles. Use the physical piecewise Euclidean
length metric on $\mathcal P_I$ obtained by gluing the individual
cells with the lengths given by their current positions. Here
lengths refer to the interpolation on the simplices, including
the cones, and the volume measure is the sum over cell interiors.
Distances between disconnected pieces are infinite.

In a geometric realization every distance comparison needed in
these integrals gives the same answer as in the physical torus.
Indeed a segment of length at most $1.3$ from $A_I$ and all
cells it meets lie in $\mathcal P_I$ by construction. Conversely
a path there cannot shorten the torus distance. Searches do not
connect distinct $A_I$ at this range. Thus the integration splits
over the $A_I$, with the multinomial coefficient canceling the
global factorial. Changing the candidate ghosts may change the exceptional
triangulation. The region $A$ itself depends only on the real
particles, and the fixed partition used in this integration
separates all relevant distance tests.

Each restricted normalizer is bounded below by
$C^{-m_I}$ by the separated-set proof of Lemma~\ref{ca:uniform}.
Indeed the perturbation balls about sites at distance greater than
$1.3$ from $X$ lie in the region at distance greater than $1.2$
and remain in the same $A_I$. This proves the factorization with
$w_I$ equal to the reciprocal. For arbitrary data set the factor
to zero if the individual cell metrics fail to be nondegenerate,
and otherwise cap the reciprocal at $C^{m_I}$, including when
the denominator vanishes. These operations give measurable
functions. For example, on the nondegenerate pieces intrinsic
distances are infima of lengths of polygonal paths through finite
lists of simplices with rational barycentric break points at
interfaces. This follows by approximating paths in the glued
simplices and moving their break points within the common faces.
Equivalently the gluing metric is the infimum over finite chains
of segments in the constituent simplices. The coverage condition
can be checked on countable dense sets in each cell by continuity
of distances. Volume integrals in fixed barycentric coordinates
now give the claimed measurability.
\end{proof}

For every real vertex $p$ let
\[
       a_A(p)=1-\sum_{C\ni p,\ C\ {\rm regular}} a_C
\]
as in Section~\ref{pk:cells}. This is zero at a vertex having no
incident exceptional simplex. Write $V_{\rm r}(I)$ for the real
vertices incident to simplices of $I$. No vertex is incident to
two components. On all assignments define
\begin{equation}\label{ca:delta}
 \Delta_I(Y)=\sum_{T\in I} V_T(Y)-\sum_{p\in V_{\rm r}(I)}a_A(p),
 \qquad W_C(Y)=V_C(Y)-v_C \quad(C\ {\rm regular}).
\end{equation}
Every regular cell gives total mass $v_C$ to its corners.
It follows from \eqref{ca:vol} that for $N$ real vertices
\begin{equation}\label{ca:deficit}
           V-N=\sum_I\Delta_I(Y)+\sum_{C\ {\rm regular}}W_C(Y).
\end{equation}

\begin{lemma}\label{ca:price}
For some fixed $\gamma>0$ every embedded completed packing
satisfies the following test on $\mathcal P_I$. With $s_C$ as in
\eqref{pk:regdef},
\begin{equation}\label{ca:charge}
 \Delta_I(Y)+\sum_{C\in\mathcal U_I}W_C(Y)
 \ \ge\ \gamma\left(|I|+\sum_{C\in\mathcal U_I}s_C(Y)\right).
\end{equation}
The corners and edges in this expression are those of the
original regular cells.
\end{lemma}

\begin{proof}
Let $b_I$ be the maximum size of a one-separated subset of $A_I$
in the physical metric. A maximal such subset covers $A_I$ by
unit balls, and each ball meets only a bounded number of simplices.
Indeed their vertices are within $3.6$ of its center and the
completed packing has separation at least $0.5$. Thus
$|I|\le C b_I$. The local conclusion of
Proposition~\ref{pk:halo} applies to $A_I$ by the separation of
components. It gives the asserted bound first with $b_I$ in
place of $|I|$ and with the regular cells whose barycenters
have physical distance less than $H$ from $A_I$. Every such cell
is in $\mathcal U_I$. Add the remaining cells there, using
$W_C\ge c s_C$ from Lemma~\ref{pk:rigidity}.
\end{proof}

We include \eqref{ca:charge} as a redundant indicator $J_I$ in
the original weight, together with \eqref{pk:rigid} and the regular
edge lower bounds on $\mathcal U_I$. We retain these tests at the
original positions even when other tests are removed and the map
elsewhere folds. The graph specifies $\mathcal U_I$. By the last
step of the proof, the same $\gamma$ works on increasing $D$
after a fixed decrease if necessary.

\subsection{The sum and the measure at a replacement}
\label{ca:sumsec}

Let $Z_{\mathbb T}(t)$ be the grand partition function with
weight $e^{tN}/N!$ on ordered real positions. Sum over isomorphism
classes of the oriented carriers with vertex and cell types and
reference data, with automorphisms preserving these data.
Then the exact identity is
\begin{multline}\label{ca:sum}
 e^{-tV} Z_{\mathbb T}(t)=
 \sum_K\frac1{|\operatorname{Aut}K|}\sum_h
 \int I_{K,h}(Y)\prod_I\bigl(w_I J_I\bigr)\\
       {}\times\exp\left\{-t\sum_I\Delta_I(Y)
                    -t\sum_{C\ {\rm regular}}W_C(Y)\right\}
          \,dY_{K,h}.
\end{multline}
Here $w_I,J_I$ have the arguments defined above. In particular
for a carrier with no exceptional simplex the product equals one.
With pressure normalization $e^{-pV}$ replace the exponent by
$(t-p)N-p\sum_I\Delta_I-p\sum_C W_C$. Changing to thermal positions
$tY$ adds the measure factor $t^{-8n}$ for $n$ total vertices and
multiplies all periods by $t$.

\begin{proof}[Proof of \eqref{ca:sum}]
Insert the conditional probability from \eqref{ca:normalizer}
into the original integral. By Lemma~\ref{ca:merge} and
Proposition~\ref{ca:embed} the carrier of a generic completed
packing is unique up to isomorphism and is precisely the one
selected by the tests. An identification with a fixed representative
defines $h$ by the short edge lifts. Their period cochain differs
from the chosen representative by a coboundary. Indeed the
difference sums to zero on every cycle, so integrating it from
one vertex defines a primitive. Once the root position is chosen
in the fundamental parallelepiped, all lifts in \eqref{ca:inc}
are unique. The coordinate change is piecewise a translation.
The $N!m!$ permutations of the two lists of sites cancel the
factorials of the unordered measures. For an unordered geometric
complex there are exactly $|\operatorname{Aut}K|$ identifications
with its representative, with periods summed as in \eqref{ca:sum}.
This gives the divisor. Apply Lemmas~\ref{ca:localnorm}
and~\ref{ca:price} and the identity \eqref{ca:deficit}.
\end{proof}

\paragraph{Replacing balls.}
The measure in \eqref{ca:sum}, including the period sum and
automorphism divisor, has a useful gluing rule independent of
the position tests. Suppose disjoint embedded eight-balls have
ordinary annular collars, and fill them with other eight-balls
having the same identified collars. Work in the material complex.
It is enough to have agreement through a fixed band of cells at
the cut. The separating sphere can cross cells there. For example,
interpolate $|v|^2$ on the coned subdivision in material coordinates,
using the squared norm also at a cone center. Its gradient on a
simplex is $2v+O(1)$, by the bounded shapes and Taylor's formula.
At large radii it is strictly increasing along each ray. A level
near $r^2$ avoiding all subdivision vertices is an embedded sphere,
by radial projection, contained within a bounded distance of
radius $r$. The common band determines all cells it cuts. Refining
this band at the sphere for the topological identification adds
no variables to the measure. Retain all vertices in a collar of
the sphere on both sides and integrate only the open interior
vertices beyond the retained collar.

Removing and reattaching these balls preserves the homeomorphism
type, since a homeomorphism of boundary spheres extends across
the ball by coning. Inclusion of the common exterior induces an
isomorphism on first homology by Mayer--Vietoris, since each
sphere has dimension seven. The same marking $h$ can therefore
be used before and after the change. Choose its representative
cochain zero in each ball and through its collar. Take a primitive
there, since every period vanishes. Extend the primitive to the exterior
arbitrarily and subtract its coboundary.
The cochain so obtained on the exterior extends by zero through
both fillings. Changing a cochain translates the vertex positions
by periods, simultaneously for all fields with the same periods.
The root of the lift convention may be chosen on the exterior
by a common period translation. All these changes preserve the
product Lebesgue measures. The resulting measure is the common
exterior measure times ordinary Euclidean measure on the open
interior vertices in each filling. With the trace fixed, the
total signed volume on the interior side is the same by
\eqref{ca:vol}, also for folded positions.

For the discrete factor, summing marked versions of a carrier
with divisor $|\operatorname{Aut}K|$ is equivalent by orbit and
stabilizer counting to using one representative of each decorated
isomorphism class with reciprocal stabilizer order. Register the
cuts, both fillings, the collar identifications and all decorations.
In either direction the stabilizer is the group of symmetries of
the exterior preserving the registration and extending across
both recorded fillings. Two extensions of the same symmetry differ
by an automorphism fixing a full collar cell pointwise. It then
fixes every adjacent cell pointwise. Indeed a simplex has just
one vertex off the shared facet, and a cross polytope has just
one opposite vertex for each facet vertex. Continue through the
facet adjacency graph of the filled torus. This graph is connected
since the top cells in each component sum to a cycle modulo two,
these cycles are independent in top homology, and that homology
has rank one. Thus the extension is unique if it exists.
Permutations of identically decorated balls are included on
both sides. Thus a single filling summed at a pointwise fixed
collar has no additional automorphism divisor.

Finally, the searches for a component, its weight $w_I$ and
indicator $J_I$ are supported on the union of a fixed enlargement
of the neighborhoods of its exceptional simplices. This union
can be taken connected by including the paths of length at most
$10D$ in the definition of a component. Absence of another member
is decided by these bounded searches at its simplices. A collar
free of exceptional simplices and wider than all these ranges
therefore separates the component weights. The same statement
applies to all local indicators with their defining neighborhoods.
It continues to hold if ordinary indicators are removed, with the
remaining component weights and tests evaluated only on their
own variables.

\section{Geometry under changes of a filling}\label{ge:sec}

We prove a graph Poincar\'e inequality and a bound on periods
that persist through arbitrarily many changes of filling. They
allow us to truncate large gradients even when the position map
ceases to be an embedding. Throughout this section $d=8$.

\subsection{The metric estimates}

Use the graph $G$ on the original vertices of the cells, with unit
edge lengths and uniformly bounded degree. Write $B_G(x,R)$ for
a closed graph ball and
\[
 E_G(f,U)=\sum_{\{x,y\}\subset U,\ x\sim y}|f(x)-f(y)|^2,
 \qquad
 J_G(f,U)=\inf_{a\in\mathbb R}\bigg(\sum_{x\in U}|f(x)-a|^2\bigg)^{1/2}.
\]
The graph is finite and connected. The physical period matrix
and its inverse have norms at most $C L$ and $C/L$, respectively.
The estimates we need are, for $R\ge1$,
\begin{align}
 c_V\min(R,L)^d\le |B_G(x,R)|&\le C_V\min(R,L)^d,
                                      \label{ge:vol}\\
 J_G(f,B_G(x,R))&\le C_P R\,
       E_G(f,B_G(x,\lambda R))^{1/2},\qquad \lambda\ge 1 .
                                      \label{ge:pi}
\end{align}
The second bound is a Poincar\'e inequality with one fixed
enlargement factor $\lambda$.
Write $p(\gamma)\in\mathbb R^d$ for the period of a closed walk,
specified by the marking of the graph. The last metric bound is
\begin{equation}\label{ge:period}
                 |p(\gamma)|_\infty\le C_B\,\ell(\gamma)
                 \quad\text{for every closed walk }\gamma .
\end{equation}
A map on the period cover is called compatible if its increments
under deck transformations are the prescribed periods. In this
section its values are in physical units.

\begin{lemma}\label{ge:map}
Bound \eqref{ge:period} is equivalent to the existence of a compatible
map $B$ whose increments on edges have maximum norm at most $C_B$.
\end{lemma}
\begin{proof}
One implication follows by adding increments. For the converse, on
the connected cover determined by the kernel of the period marking,
fix a lift $o$ of one vertex and prescribe $B(go)=p(g)$ on its
orbit. A path from $go$ to $ho$ projects to a closed walk of period
$p(h)-p(g)$, so the prescription is $C_B$-Lipschitz. Extend each
coordinate separately by the McShane formula \cite{ge:McShane}
\[
 B_k(x)=\inf_g\{p_k(g)+C_B\operatorname{dist}(go,x)\}.
\]
The Lipschitz bound on the orbit makes the infimum finite. Changing
the index shows equivariance.
\end{proof}

Here is an initial condition for \eqref{ge:vol}--\eqref{ge:period}.
In a geometric realization suppose each physical ball of radius one
contains at most $C$ vertices, each point is within distance $C$
of a vertex and all physical cell diameters are bounded by $C$.
Each cell has a bounded number of vertices joined by bounded edge
paths in that cell. Then vertices at bounded physical distance can
be joined by a bounded number of steps. Indeed, follow a segment
using the incident cells. Their vertices lie in a tube of bounded
volume, and one can erase loops. This applies to the completed
packing even if some of its physical simplices are very thin.

Use a periodic grid in period coordinates with $\lceil L\rceil$
divisions in each direction. Select a graph representative at bounded
distance from each grid point and assign each vertex to a nearest
grid point. Multiplicities are bounded. The short paths from each
vertex to its representative and between the representatives of
adjacent grid points have bounded overlap, by the bounds on edge
lengths and local counts. Thus the graph and grid distances agree
up to constant factors and an additive constant, giving
\eqref{ge:vol}. For \eqref{ge:pi} use the values of $f$ at the
representatives. A grid box of side at most $C R$ covers the
assignments of $B_G(x,R)$, using the whole grid if necessary.
Squared deviations on the box from their mean sum to at most
$C R^2$ times the grid energy there. Indeed the one-dimensional
estimate follows by telescoping and Cauchy--Schwarz, and one
successively takes coordinate averages. Use the same mean as test
constant in $J_G$ and the paths of bounded overlap to get
\eqref{ge:pi}. Finally use the geometric map in Lemma~\ref{ge:map}.

\subsection{Passing through one or several replacements}

Write $G$ for the source graph and $G'$ for the target. They have
the same physical periods. The radius parameter of the cuts is $s$
and the size of the surrounding charts is $K s$. Here $s$ exceeds
a fixed constant, $K$ is sufficiently large, and $K s\le c L$.
We impose the following conditions at each passage.
\begin{enumerate}
\item The graphs coincide off a family of disjoint interiors.
At each interior there is a common material annulus
$c_0s\le |v|\le c_1 K s$ with fixed $c_0,c_1>0$, made of
ordinary lattice cells and edges, including all incidences away
from its two rims. A rim includes the vertices of cells
meeting the corresponding sphere and a bounded number of
adjacent layers. We can place these layers in the common
region by moving the radii inward by a bounded amount.
Here $v$ denotes lattice coordinates relative
to the center. The interior side, including the inner rim, has
intrinsic diameter at most $C s$ in either version. There are no
edges bypassing the annulus. The annuli are disjoint, and in either
graph different interiors are at distance at least $c K s$.
In using this condition one may shrink the outer radii by a
fixed factor.
\item Periods agree on the common exterior and every walk contained
in an interior together with its surrounding annulus has period zero.
These conditions hold for replacements of balls with the same
period marking outside.
\item On the target $G'$ assume local versions of
\eqref{ge:vol} and \eqref{ge:pi}, with fixed constants, on balls
of radius at most $\eta K s$ whose fixed enlargement meets a changed
interior. Here $\eta>0$ may be a sufficiently small fixed number,
and the enlargement is larger than twice the intended upper bound
on $\lambda$ in \eqref{ge:pi}. For a flat replacement these bounds
follow in the complete lattice chart by the grid argument above.
For the reverse passage they are local hypotheses on the old filling
and its neighborhood.
\end{enumerate}
Write $D_a$ for the portion inside radius $a$ including the
interior in the appropriate graph. We take $a$ well inside
the common annulus and use $D'_a$ for the target when needed.

\begin{proposition}\label{ge:pass}
Suppose \eqref{ge:vol}--\eqref{ge:period} hold initially.
At level $i\ge0$ take $K=K_i=K_*(1+i)^D$. For sufficiently
large $D$ and then $K_*$, the three estimates hold after any
number of passages in increasing or decreasing order, using each
level once. The constants are independent of $L$ and of the
number and sizes of the cuts.
\end{proposition}
\begin{proof}
We track the change of the constants at one step. Provisionally
bound $C_V,C_P,\lambda,C_B$ and $1/c_V$ by twice the larger of
their initial and local bounds, taking those bounds at least one.
All constants below may depend on these provisional bounds.
For a flat replacement take $\eta$ small enough to accommodate
the provisional enlargement in the chart.

\paragraph{Distances and periods.}
For exterior points the distances $d_G,d_{G'}$ satisfy
\begin{equation}\label{ge:dist}
 d_G(x,y)\le (1+C/K)d_{G'}(x,y)+Cs
\end{equation}
and the reverse inequality. In a path, group consecutive visits
to the same interior until the next distinct interior is reached.
Join the first entrance to the last exit of each group by a path
in the collar, of length at most $Cs$. This length bound follows
by routing on a fixed-ratio annulus of the lattice. Successive
groups are separated by at least $c K s$ steps.

For periods the additive error $Cs$ must be avoided. Around each inner
rim use the enlarged portion $D_{c_2 K s}$ with $0<c_2<c_1$
sufficiently small. A walk entirely inside one such portion has
period zero. Otherwise each excursion into the portion that
reaches the inner rim has length at least $c K s$. From its first
to last visit at the inner rim replace the intervening path by a
collar path of length at most $Cs$. The resulting difference is
a loop in the enlarged portion, so the period is unchanged. For a walk
of length $\ell$ there are at most $C\ell/(Ks)$ substitutions.
This proves \eqref{ge:period} with multiplier $1+C/K$ in either
direction.

\paragraph{Volumes.}
For $R<\eta Ks$, use the local bounds if the enlarged ball touches
a change. Otherwise the balls agree exactly, since paths first
reach a changed interior through its common rim.
For $R\ge\eta Ks$ put $S=K^{1/2}s$ and, if the center is inside an
interior, choose a corresponding center on its rim in the other
graph. Thus distances to exterior points change by at most
$C(s+R/K)$ up to scale $R$, by \eqref{ge:dist}. Each changed
interior has at most $C s^d$ vertices in either version by its
diameter and the local or old upper bound. The unaltered ring
$S/2<|v|<S$ has at least $c S^d$ vertices. Charge an interior
meeting the ball to this ring. The rings are disjoint and belong
to the corresponding ball of radius $(1+C K^{-1/2})R$ in the
other graph. Hence
\[
 |B_{G'}(x,R)|\le (1+C K^{-d/2})
               |B_G(x_0,(1+C K^{-1/2})R)| ,
\]
with $x_0$ the corresponding center. For the reverse inequality
apply the same argument with the roles exchanged to the ball of
radius $(1-C' K^{-1/2})R$ in $G$, taking $C'$ sufficiently large.
The argument for these radii only requires $R\ge\eta Ks/2$.
It gives the lower bound even if the original center was moved,
by allowing the extra $Cs$ to reach it. The upper volume constant
and the reciprocal lower constant therefore increase by a factor at
most $1+C K^{-1/2}$.

\paragraph{Transferring the energy.}
Given $f$ on $G'$, construct $\tilde f$ on $G$. We must avoid
losing a fixed factor in the energy at each passage. About one
interior put $E(a)=E_{G'}(f,D'_a)$. Consider radii $h$ in a
geometric progression of ratio $16$ from a sufficiently large
constant times $s$ to $K^{1/4}s$. Keep $f$ outside $D_{2h}$,
replace it inside $D_h$ by a constant and interpolate by a cutoff
with Lipschitz constant $C/h$ between the two radii. There is a
choice of constant for which the cost in the new function on all
edges meeting the changed part is at most
\begin{equation}\label{ge:shell}
               C_0\{E(4h)-E(h/2)\}.
\end{equation}
Indeed an average on the annulus gives squared deviations on
$0.9h\le |v|\le 2.1h$ bounded by $C h^2$ times the energy between
$h/2$ and $4h$. To see this, cover the indicated annulus by a
fixed connected family of overlapping grid boxes with side comparable
to $h$, each enlarged box in the larger annulus and each overlap
along a connecting chain of size at least $c h^d$. Use box
Poincar\'e and compare the means on overlaps. The fixed lattice
steps can be replaced by bounded paths in the boxes enlarged by a
fixed layer. The product rule for differences gives \eqref{ge:shell}.
The constant fills the old interior regardless of its geometry.

If the right side of \eqref{ge:shell} is at most $E(h/2)$,
the change costs no net energy. Otherwise
$E(4h)\ge (1+1/C_0)E(h/2)$. If this happens at all
$(\log K)/(4\log16)+O(1)$ radii, then at the smallest radius $h_0$,
\[
 E(4h_0)\le C K^{-\alpha} E(4K^{1/4}s)
\]
with $\alpha=\log(1+1/C_0)/(4\log16)>0$, since
$E(4h)\le E((16h)/2)$.
Use $h_0$ in that case. This construction is independent at
different interiors. For any ball in $G$ of radius $R'\ge\eta Ks$,
the energy of $\tilde f$ in that ball is at most
\begin{equation}\label{ge:trans}
 (1+C K^{-\alpha})\,
 E_{G'}\big(f,B_{G'}(x',(1+C K^{-1/2})R')\big),
\end{equation}
where $x'$ is the corresponding center. In fact the unchanged
edges are counted once, and at a modified patch meeting the ball
we include the entire patch through $4K^{1/4}s$ on the right.
The energy removed inside $D'_{h/2}$ is available even if the original
ball included only part of that patch. All enlarged patches are
disjoint and lie within the stated radius by \eqref{ge:dist}.

\paragraph{Transferring the oscillation.}
For $R\ge\eta Ks$, consider $B'=B_{G'}(x,R)$. For a modified patch
meeting $B'$ and any constant $a$,
\begin{align*}
 \sum_{D'_{2h}}|f-a|^2
 &\le C S^2 E_{G'}(f,B_{G'}(x_h,C S))\\
 &\quad+C(h/S)^d\sum_{S/2<|v|<S}|\tilde f-a|^2 ,
\end{align*}
where $x_h$ is a point of the inner rim. Indeed the ball about
$x_h$ of radius $C S$ contains the patch and the ring. Apply
the local Poincar\'e bound on the smaller such ball, enlarging $C$
in the energy, and compare its mean with the mean on the ring.
Use $|D'_{2h}|\le C h^d$, the lower bound on the size of the ring
and $f=\tilde f$ there. The energy balls are disjoint for large
$K$, and the rings and all unchanged vertices of $B'$ lie in
$B=B_G(x_0,(1+C K^{-1/2})R)$. Taking the mean of $\tilde f$
on $B$ for $a$ gives
\[
 J_{G'}(f,B')\le (1+C K^{-d/4}) J_G(\tilde f,B)
       +C K^{-1/2}R\,
         E_{G'}(f,B_{G'}(x,(1+C K^{-1/2})R))^{1/2}.
\]
Use \eqref{ge:pi} on $G$ followed by \eqref{ge:trans}.
The enlargement factor increases by at most $1+C K^{-1/2}$
multiplicatively. The new Poincar\'e constant is bounded by
$(1+C K^{-\beta})C_P+C K^{-\beta}$, with
$\beta=\min(\alpha,1/2)$. Smaller balls were covered by the local
assumption or by equality of their enlarged neighborhoods.

Take $D\beta>1$ and then $K_*$ so large that
$\sum_i K_i^{-\beta}$ is sufficiently small. The one-step
multipliers have product arbitrarily close to one, and the sum
of the additive errors is arbitrarily small. This verifies the
provisional bounds in the proof by induction. The argument is
unchanged in reverse, since it uses only these products and sums.
\end{proof}

In particular, starting with a geometric realization one can keep
the local conditions on all balls of radii through $A K_i s_i$,
for a fixed large $A$, before each change. They follow from the
forward estimates and are tests on the graph alone. Starting with
a flat terminal torus and inserting old fillings that pass these
local tests, the reverse estimates give the same conclusions with
possibly larger fixed constants. In this application one first
fixes the forward constants, then the reverse provisional constants,
and increases $K_*$ for both applications.

\subsection{Truncating large slopes}\label{ge:truncsec}

Use a fixed finite list of nondegenerate reference simplex
shapes for computing material gradients. On ordinary cells we use the
regular simplex or the subdivision of the regular cross polytope
by coning to its center. The value at the center is the average
of the values at the vertices. Use a regular reference simplex for every
exceptional simplex, irrespective of its physical shape.
Write $v_T$ for the material volume of an oriented simplex $T$.
For a compatible map $M$, let $A_T=D_TM$ denote the matrix of
affine interpolation in a lift. The sum of $|A_T|^2$ within a cell
is comparable to the sum of squared increments on its edges. Both
seminorms have the same kernel of constants in a fixed finite
dimensional space. In particular $c\le v_T\le C$.

On a completed oriented carrier of degree one, with target torus
$\mathbb T$, one has for bounded measurable $\phi$
\begin{equation}\label{ge:degree}
 \sum_T\int_T \phi(M(x))\det A_T\,dx
                =\int_{\mathbb T}\phi(y)\,dy .
\end{equation}
Indeed compatible maps with the given periods are homotopic by
straight interpolation of their lifts. Outside the images of
simplex boundaries and singular simplices the signed number of
preimages is the degree, since each preimage has local degree
$\operatorname{sgn}\det A_T$. Change variables on each nonsingular
simplex, using periodic copies of a fundamental domain. This gives
\eqref{ge:degree} even when simplices overlap. In particular
$\sum_T v_T\det A_T$ is independent of $M$.

\begin{lemma}\label{ge:trunc}
Suppose \eqref{ge:vol}--\eqref{ge:period} hold. There are constants
$C,c>0$ and $H_0$ depending only on these bounds and the cell data
such that for every compatible $M$ and $H\ge H_0$ one can choose
a compatible $\widetilde M$ with $\widetilde A_T=D_T\widetilde M$
satisfying
\begin{equation}\label{ge:truncbound}
 |\widetilde A_T|\le CH,\qquad
 |\mathcal J|\le C H^{-2}
                 \sum_{T:\,|A_T|>cH}|A_T|^2.
\end{equation}
Here $\mathcal J$ consists of all simplices in cells with any changed
vertex.
\end{lemma}
\begin{proof}
Use $B$ from Lemma~\ref{ge:map}. The difference $u=M-B$ is a
single-valued vector function on the graph. Put
\[
 g(x)=\sum_{y\sim x}|u(y)-u(x)|^2,\qquad
 g^*(x)=\sup_{r\ge 0}\frac{1}{|B_G(x,r)|}
                   \sum_{y\in B_G(x,r)}g(y).
\]
At $g^*(x)\le H^2$, the difference of the averages of $u$ on
concentric balls of radii $r$ and $2r$, $r\ge1$, has norm at most
$C H r$. Apply \eqref{ge:pi} to the larger ball and use
\eqref{ge:vol} to compare its enlarged volume to that of the
smaller ball. At radius one the same argument compares to $u(x)$.
Summing along dyadic radii gives
$|u(x)-\bar u_{B_G(x,r)}|\le C H r$ for $r\ge 1$.
For two such vertices $x,y$ take $r=d_G(x,y)$ and compare both
averages to that on $B_G(x,2r)$ by the same inequality.
Thus $u$ is $C H$-Lipschitz on the retained vertices. This is
the pointwise argument for Sobolev functions of Haj{\l}asz
\cite{ge:Hajlasz}.
Extend coordinatewise by the formula in Lemma~\ref{ge:map} on
the base graph, taking zero if the retained set is empty. Add $B$
to this extension. The edge bound gives the asserted gradient bound.

At every discarded vertex there is a ball on which
$g\mathbf 1_{\{g>H^2/2\}}$ has mean above $H^2/2$. Select disjoint
such balls in decreasing order of radius, so their triples cover the
discarded vertices. By \eqref{ge:vol} the number discarded is at
most $C H^{-2}\sum_{g>H^2/2}g$. For $H_0$ large compared with $C_B$
each summand in this last sum is controlled by a constant times
the squared largest incident increment of $M$, of magnitude at
least $cH$. On one incident cell this is at most a constant times
the largest squared gradient. Bounded incidence now gives
\eqref{ge:truncbound}.
\end{proof}

\begin{proposition}\label{ge:det}
Under the hypotheses of Lemma~\ref{ge:trunc} and the degree
identity \eqref{ge:degree}, let $\mathcal P$ be any set of
simplices on which $|A_T|\le B_0$,
and put $\mathcal U=\{T:T\notin\mathcal P\}$. Choose $H$ sufficiently
large depending on $B_0$ and the constants in Lemma~\ref{ge:trunc}.
For $|X_T|\le B_1$ on $\mathcal U$, with $H$ large also compared
to $B_1$, write
\[
 q_X(A)=\det A-\det X-\operatorname{cof}(X):(A-X).
\]
Then
\begin{align}
 \left|\sum_{\mathcal U}v_T q_{X_T}(A_T)\right|
   &\le C H^6\sum_{\mathcal U}|A_T-X_T|^2,\label{ge:rem}\\
 \left|\sum_{\mathcal U}v_T\det A_T
       -\sum_{\mathcal U\setminus\mathcal J}v_T\det A_T\right|
   &\le C H^6 \sum_{T\in\mathcal U:\, |A_T|>cH}|A_T|^2.
                                                  \label{ge:pin}
\end{align}
Here $\mathcal J$ is the changed set from Lemma~\ref{ge:trunc}.
Neither bound incurs an error proportional to the number of pinned
simplices in $\mathcal P$.
\end{proposition}
\begin{proof}
Take $\widetilde M$ from Lemma~\ref{ge:trunc}. The sum of the
signed volumes over $\mathcal J$ is unchanged by \eqref{ge:degree}.
Consequently
\[
 \sum_{\mathcal U\cap\mathcal J}v_T\det A_T
 =\sum_{\mathcal J}v_T\det\widetilde A_T
      -\sum_{\mathcal P\cap\mathcal J}v_T\det A_T .
\]
The right side is bounded by $CH^8|\mathcal J|$ in absolute value.
In \eqref{ge:truncbound} all the large gradients lie in $\mathcal U$,
proving \eqref{ge:pin}. The affine terms in $q_X$ on changed
simplices are bounded in absolute sum by
$C H^8|\mathcal J|+C H^6\sum_{T\in\mathcal U:\, |A_T|>cH}|A_T|^2$
by splitting at $cH$. These errors are bounded by the right side
of \eqref{ge:rem} since $|A_T-X_T|\ge |A_T|/2$ at the large
gradients. Elsewhere on $\mathcal U\setminus\mathcal J$ use
Taylor's theorem and $|D^2\det(A)|\le C|A|^6$ at bounded slopes.
\end{proof}

For unbounded prescribed slopes on $\mathcal P$, the same proof
adds $C\sum_{T\in\mathcal P:\,|A_T|>cH}|A_T|^8$ on the right of
both estimates. If only the boundary values of the pinned region
are relevant and these admit a bounded extension over the pinned
region with the same periods, apply the proposition after making
that extension. The left sides involve only the unchanged free
gradients, using the set $\mathcal J$ for the extension.

\section{Ordinary charts on the modified complexes}\label{ch:sec}

Give the completed carrier its intrinsic length metric $\rho$, using
the material simplex shapes. Across common faces these metrics agree.
At ordinary cells use the Euclidean metric of the $E_8$ tessellation.
All simplex shapes belong to a fixed finite list, and incidence is
bounded. The carrier is a topological torus. Let $S$ be a set of
marked vertices such that outside a fixed neighborhood of $S$
the complex is locally the Euclidean tessellation. An ordinary
chart is an injective local isometry in lattice coordinates,
respecting the cells and their incidences.
Its transitions on connected overlaps are lattice isometries.
We allow additional marks.

On vertices the graph distance and $\rho$ are comparable.
One inequality follows from the edge lengths. For the other,
extend graph distance from a vertex affinely over each simplex,
using averages at centers of cross polytopes. Its gradient is
bounded since its oscillation on the vertices of any cell is
bounded. Thus \eqref{ge:vol} implies that intrinsic balls of radius
$R$ greater than a fixed constant contain between
$c\min(R,L)^8$ and $C\min(R,L)^8$ vertices. Balls of bounded radius
have bounded counts. Also the diameter is at most $CL$, by placing
disjoint balls of radius $L/4$ along a shortest path and using the
total vertex count. These assertions apply in both directions of
Proposition~\ref{ge:pass}.

\subsection{A ball without nearby singularities}

\begin{lemma}\label{ch:ball}
Assume \eqref{ge:vol}. There are constants $c>0,C<\infty$ such
that the ball about $x$ of radius $c\min(\rho(x,S),L)$ is an
ordinary lattice chart whenever this radius exceeds $C$. The
minimum with $\rho(x,\varnothing)$ is understood as $L$.
\end{lemma}
\begin{proof}
Put $R=\min(\rho(x,S),L)/2$ and suppose $R$ is large. Starting
with a local inverse chart about $x$ in Euclidean coordinates,
continue along radial segments to get a map
\[
        F:B_R(0)\longrightarrow M,\qquad F(0)=x ,
\]
where $M$ is the material torus. The initial chart may require a
translation of the lattice in these coordinates. The continuation
exists because each segment has length less than $R$, so remains
a positive distance from the exceptional region. It is locally a
Euclidean isometry. Indeed a segment can be covered by finitely
many successive charts whose overlaps also contain the crossings
of all sufficiently close segments. In common developed axes
the nearby segments are straight. Every point of the intrinsic
ball of radius $R$ is attained by following a shortest path from
$x$, which is locally straight in these charts.

Suppose $F(y)=F(z)$ for distinct $y,z$ of norm at most $\epsilon R$.
There is an isometry $T$ preserving the translated tessellation,
taking $y$ to $z$, with $F\circ T=F$ near $y$. The same identity
holds on $B_R(0)\cap T^{-1}B_R(0)$ by uniqueness of continuation
on this convex intersection. The linear part of $T$ has order
$m$ bounded by the size of the lattice point group. The translation
part has length at most $2\epsilon R$. If $T^m$ is the identity,
the average of the first $m$ iterates of the origin is a fixed
point of $T$ of norm at most $2m\epsilon R$. This contradicts local
injectivity of $F$ there, since $T$ is nonidentity.

Otherwise $T^m$ is translation by $h\ne0$ with
$|h|\le 2m\epsilon R$. For $|w|\le R/2$ and $|k|\le m$ we have
$|T^k w|\le R/2+2m\epsilon R<R$. Hence
$F(w+h)=F(w-h)=F(w)$.
Every vertex in the image of $B_{R/4}(0)$ therefore has a
representative in a strip of width $|h|$ perpendicular to $h$
in $B_{R/2}(0)$. Translate toward the central hyperplane until the
signed coordinate is in $[-|h|/2,|h|/2]$. The translated lattice
has at most $C R^7(1+|h|)$ points there, by separation. This
contradicts the lower count $cR^8$ for small $\epsilon$ and large
$R$. Consequently $F$ is injective on $B_{\epsilon R}(0)$, whose
image is the intrinsic ball of this radius. A fixed smaller ball
has distances given by its Euclidean coordinates, since a shortest
path between two of its points cannot leave the injective chart.
\end{proof}

When there are no singular vertices, the torus is an ordinary
quotient by a sublattice of translations. Indeed its universal
cover develops onto all of $\mathbb R^8$ by lifting straight
segments, using completeness. The resulting local isometry is a
covering by the radial lifting argument in Lemma~\ref{ch:one},
hence an isometry. The deck group acts by lattice isometries. Its translation
subgroup has finite index by finiteness of the point group, and
spans $\mathbb R^8$ by cocompactness. The full group is abelian
since the carrier is a torus. Commutation with a spanning set of
translations forces the linear part of each element to be the
identity. Finally Lemma~\ref{ch:ball} bounds the shortest nonzero
translation below by $cL$, and the covolume is at most $CL^8$
by \eqref{ge:vol}. The quotient therefore has bounded aspect ratio.
For a direct choice of basis, the Voronoi cell is contained in
a ball of radius $CL$ by the diameter bound. Its facet neighbors
generate the lattice, by following generic paths through the cells.
Choose eight independent neighbor translations, each of length
at most $CL$. Their index is bounded since the covolume is at least
$cL^8$. In their coordinates the lattice lies between $\mathbb Z^8$
and $m^{-1}\mathbb Z^8$ for a bounded integer $m$. There are only
finitely many such intermediate lattices, giving the required basis.

\subsection{The comparison to the initial torus}

For the annulus assertion we consider carriers obtained by successive
replacements of balls by ordinary lattice balls as in
Proposition~\ref{ge:pass}. The initial torus has a homeomorphism
to a physical flat torus satisfying, with $d_{\rm ph}$ the physical
distance,
\begin{equation}\label{ch:initial}
 C^{-1}\rho(x,y)-C\le d_{\rm ph}(h(x),h(y))\le C\rho(x,y)+C .
\end{equation}
This holds for the geometric realization in Section~\ref{ge:sec},
by the bounded diameters and the comparison to a grid. It requires
no lower bound on the thickness of a physical simplex. Each
replacement is along a sphere in the common ordinary collar.
The retained exterior is unchanged, and in the new ball the
ordinary chart extends to intrinsic radius at least $c K_i s_i$.
Both old and new inner pieces have diameter at most $C s_i$.
Take $s_{i+1}\ge 2s_i$.

\begin{lemma}\label{ch:coarse}
After any initial sequence of replacements through level $j$ there
is a homeomorphism to the physical torus satisfying
\begin{equation}\label{ch:compare}
 C^{-1}\rho(x,y)-C(1+s_j)
 \le d_{\rm ph}(h(x),h(y))\le C\rho(x,y)+C(1+s_j).
\end{equation}
The constants are uniform when $K_*$ in Proposition~\ref{ge:pass}
is sufficiently large.
\end{lemma}
\begin{proof}
Across one step identify the exteriors and extend the boundary
homeomorphism over each ball by coning in topological ball
coordinates. For lengths in either direction, the distance argument
in \eqref{ge:dist} applies directly to continuous paths. A shortcut
between points of an inner rim can be made with length $C s_i$,
and distinct interiors are separated by at least $c K_i s_i$.
For endpoints in changed balls add at most $C s_i$ by the diameter
hypothesis. Thus the distance comparison at each step has multiplier
$1+C/K_i$ and additive error $C s_i$. Compose the homeomorphisms.
The product of multipliers is bounded and
$\sum_{i\le j}s_i\le 2s_j$. Now apply \eqref{ch:initial}.
\end{proof}

A consequence used below concerns a sequence of scale parameters
$r\to\infty$, $L/r\to\infty$, with $K_*\to\infty$. Around any
specified point $z$, on the scale $r$ there is a homeomorphic
comparison with Euclidean space on balls whose radii tend to infinity
in these units. More precisely, after dividing distances by $r$, we
can use coordinates $y$ about $z$ taking values on increasing
Euclidean balls about zero. Their domains contain every fixed
intrinsic ball eventually, and for all points in a fixed coordinate
ball
\begin{equation}\label{ch:dist}
 C^{-1}|y-y'|-o(1)\le d_r(y,y')\le C|y-y'|+o(1),
\end{equation}
where $d_r$ is the intrinsic distance divided by $r$ pulled back to
these coordinates. Moreover every bounded intrinsic ball about
$z$ in scaled units has uniformly bounded coordinates.

To check this consequence, undo in reverse order all levels with
$s_i\ge r/\sqrt{K_*}$. Their new flat collars have radii at least
$c\sqrt{K_*}r$. If the intrinsic ball of radius $10K_*^{1/4}r$
about $z$ meets a changed interior at the first such encounter,
then the ball of radius $K_*^{1/4}r$ already lies in a complete
ordinary chart. Otherwise keep identifying the unchanged ball with
the preceding one. Indeed a first entrance into a changed interior
must meet its common boundary. Distances on a smaller concentric
ball are preserved because shortest paths stay in the larger ball.
The same larger ball is retained until the first encounter, so no
successive shrinking is needed. If there is no encounter, apply
Lemma~\ref{ch:coarse} at the last remaining level, or
\eqref{ch:initial} if there is none. The additive error divided
by $r$ tends to zero. Use a lift of a physical ball about $h(z)$
of radius $o(L)$ that tends to infinity in scaled units, small
enough that its inverse image lies in the retained ball. This proves
\eqref{ch:dist} and the two domain assertions.

\subsection{A single scale around an isolated set}

For nonempty $P\subset S$ choose $z\in P$ and write
\[
        a=1+\operatorname{diam}_\rho P,\qquad
        b=\min(L,\rho(P,S\setminus P)),\qquad
        l(x)=\rho(x,z).
\]

\begin{lemma}\label{ch:one}
Fix $0<\epsilon<10^{-3}$. There are constants $q$ and $K_0$ such
that if $K_*\ge K_0$ and $qa\le r\le b/q$, there is an ordinary
chart $v$ on a neighborhood of the entire closed region
$r/100\le l(x)\le100r$, and $o\in\mathbb R^8$, with
\begin{equation}\label{ch:radial}
                \big||v(x)-o|-l(x)\big|\le\epsilon r .
\end{equation}
The image of this region contains the Euclidean annulus
$r/50\le |v-o|\le50r$. The inverse image there of the Euclidean
sphere of radius $r$ about $o$ bounds a closed topological ball
containing $\{l\le (1-2\epsilon)r\}$ and contained in
$\{l\le (1+2\epsilon)r\}$. Its intrinsic diameter measured within
the ball is at most $5r$.
\end{lemma}
\begin{proof}
Suppose the assertion fails. Choose a sequence with
$K_*\to\infty$, $r/a\to\infty$,
$b/r\to\infty$ on which it fails. Use \eqref{ch:dist} on this
sequence, writing $d_n$ for the scaled distances. Passing to a
subsequence they converge locally uniformly on pairs of points to
a metric $d$ on $\mathbb R^8$ that is bi-Lipschitz equivalent to
the Euclidean metric. To see convergence, take a diagonal subsequence
on a countable dense set and use the triangle inequality and
\eqref{ch:dist} to pass to compact sets. Since $a/r\to0$, the set
$P$ shrinks to the origin in these coordinates. The metric is complete,
and shortest paths exist. For the latter assertion take limits of
constant-speed shortest paths for $d_n$. The domain assertions after
\eqref{ch:dist} keep those paths in fixed coordinate balls, and
\eqref{ch:dist} gives equicontinuity along the sequence.

On each compact coordinate annulus about zero, the scaled distance
to $P$ is bounded away from zero, while the other marks escape
every bounded ball. A diagonal choice therefore gives ordinary
local charts throughout open coordinate annuli whose inner radii
tend to zero and outer radii tend to infinity. Each such
annulus is simply connected. Continue a local chart throughout
each annulus, composing the lattice transitions along paths.
The result is independent of the path by subdividing a homotopy
into squares lying in individual charts. It need not yet be
injective. Divide the developed coordinates by $r$, subtract their
value at a fixed coordinate point other than zero, and call the
result $F_n$.

On a fixed compact subannulus there is a $\delta>0$ such that
$F_n$ preserves distances on every $d_n$-ball of radius $\delta$
centered there, for large $n$. Indeed the balls lie in the
developing domain by \eqref{ch:dist}, and the distance to the marks
allows us to apply Lemma~\ref{ch:ball}.
The developed chart and the ball chart agree up to one isometry
there. Consequently the $F_n$ are equicontinuous on compact
subannuli by \eqref{ch:dist}. They are bounded there by connecting
to the normalization point through finitely many neighboring
balls. After another diagonal extraction they converge locally
uniformly to a local isometry
\[
             F:(\mathbb R^8\setminus\{0\},d)
                      \longrightarrow\mathbb R^8.
\]
Indeed small pairwise distances are preserved in the limit, and
the image of a small open ball is open by invariance of domain.
The map extends continuously to $0$. To see this, connect nearby
points of the punctured space by Euclidean paths avoiding zero
whose lengths approach their Euclidean distance. Their $d$-lengths
are at most a fixed multiple of those lengths, and $F$ preserves
length on each such path. Put $p=F(0)$.

We verify that the extension is an isometry onto all of
$\mathbb R^8$. The set $F^{-1}(p)$ is discrete away from zero
and countable. Its complement $Y$ is path connected, since two
points can be joined by a broken line avoiding a countable set in
dimension at least two. Any finite-length path in
$\mathbb R^8\setminus\{p\}$ starting at the image of a point in
$Y$ lifts from that point. A partial lift approaching its endpoint
is Cauchy in $d$, and its limit maps to the given path, hence
remains in $Y$. Thus $F:Y\to\mathbb R^8\setminus\{p\}$ is a
covering. Explicitly, in any open ball whose closure avoids $p$,
lift radial segments from each preimage of its center. Their
endpoints vary continuously by covering any one lifted segment
by finitely many local charts. These sections are disjoint and
exhaust the inverse image by lifting the segments backwards.
The target is simply connected, so the covering is one-to-one.
For $y,y'\in Y$, lifting paths avoiding $p$ of length arbitrarily
close to $|F(y)-F(y')|$ gives
$d(y,y')\le|F(y)-F(y')|$. The reverse follows by mapping a shortest
path. On the portion avoiding zero lengths are preserved, and if
the path passes through zero take limits on its two sides.
By density and completeness this proves the claimed global
isometry.

We now transfer the limit statement to the finite complexes.
On each compact subannulus $F_n$ is eventually injective. A
coinciding pair would have a subsequential limiting pair with
equal images under $F$, hence the same limit point, contradicting
the uniform local injectivity just proved. Choose one bounded open
coordinate annulus $U$ with compact closure away from zero that
contains, with a buffer, all points with
$1/200\le d(y,0)\le 200$. By enlarging it if necessary, the
domain assertions and \eqref{ch:dist} ensure the analogous
inclusion for $d_n$ and the smaller interval $[1/100,100]$.
On $\overline U$,
\[
               |F_n(y)-p|-d_n(y,0)\longrightarrow0
                    \quad\text{uniformly}.
\]
Every point with $1/50\le |w-p|\le 50$ has a preimage in $U$ for
large $n$. For instance, its degree for the homeomorphism $F$ on
$U$ is $\pm1$, and the straight homotopy from $F$ to $F_n$ misses
all these points on the boundary. The preimage lies in the required
smaller region by the displayed convergence. Undo the scaling and
the chart translation, taking $o$ to correspond to $p$.
This gives \eqref{ch:radial} and the image assertion.

In the $y$ coordinates the inverse spheres
$F_n^{-1}(p+\mathbb S^7)$ in $U$ have parametrizations converging
uniformly to that of $F^{-1}(p+\mathbb S^7)$. This follows from
compactness, injectivity and uniform convergence. The spheres are
bicollared since the charts extend to both sides. In Euclidean
coordinate space their bounded sides are closed balls after
adjoining the spheres, by Brown's generalized Schoenflies theorem
\cite[Theorem~5]{ch:Brown} on the one-point compactification.
They lie in a fixed coordinate ball and so give balls in the
original complexes. For the inclusions in the statement, the
limiting sphere has inside $\{d(y,0)<1\}$. On any fixed coordinate
ball the winding numbers about points with $|d(y,0)-1|\ge\epsilon$
are unchanged for large $n$, by the straight homotopy of the
parametrizations. Use uniform convergence of $d_n$ and the domain
assertions to get both inclusions. Finally a point on the inner
side with $l\ge 0.8r$ can be joined in the chart radially to the
sphere of coordinate radius $0.7r$ without leaving the ball. The
latter sphere is inside, and the radial collar crosses the boundary
only at radius $r$. From there an intrinsic shortest path to $z$
stays in the ball by the lower inclusion. Points with $l<0.8r$
can use that shortest path directly. This proves the diameter bound.
\end{proof}

\subsection{One chart throughout the range of isolation}

\begin{proposition}\label{ch:ann}
For all sufficiently large fixed $K_*$, every carrier obtained by
the forward replacements satisfies the annulus assumption of
Section~\ref{agc:sec}. More precisely, there is a fixed $Q$ such
that for $Q^2a<b$ the region
\[
                    Qa<\rho(x,P)<b/Q
\]
is contained in one ordinary chart. With a lattice point as
origin, $|v(x)|\le Q\rho(x,P)$ there. The chart contains all
lattice cells meeting the round annulus
of radii $Qa$ and $b/Q$, with a fixed proportional buffer at
each end. Its inner sphere bounds a ball of internal diameter at
most $C Q a$ containing $P$.
The same assertion holds with any intermediate radius $u$ as
inner radius and diameter bound $Cu$. The constants can be used
uniformly for every choice of the additional marks.
\end{proposition}
\begin{proof}
Take $\epsilon$ sufficiently small in Lemma~\ref{ch:one} and
increase $q$ if necessary. Use its charts on the scales
$r_i=2^i q a$ through the largest $r_N\le b/q$. Denote their
centers by $o_i$. Align each chart with its predecessor by a
lattice isometry. To justify alignment, for a pair of scales
$r,2r$ the first chart contains the round annulus from $r/10$
through $10r$ about its center. Its inverse is connected, lies
in both charts and contains all points with $r/4\le l(x)\le4r$,
by \eqref{ch:radial} and injectivity. Thus one isometry suffices
for the entire latter region. After alignment,
\[
                         |o_{i+1}-o_i|\le C\epsilon r_i .
\]
Indeed points at coordinate distance $r_i$ in every direction
from $o_i$ have distance from $o_{i+1}$ within $3\epsilon r_i$
of $r_i$, by \eqref{ch:radial} at both scales.

Retain the pieces $0.6r_i<l(x)<1.6r_i$. They overlap with
consecutive pieces and cover the radial interval between the
first and last retained radii. Choose a lattice point $o$ within
bounded distance of $o_0$ and increase $q$ so this distance is
at most $\epsilon r_0$. Summing the center shifts gives
$|o_i-o|\le C\epsilon r_i$. On the retained piece of scale $i$
the developed radius about $o$ consequently differs from $l$
by at most $C\epsilon r_i$. Nonconsecutive pieces have disjoint
ranges of this radius. Two consecutive pieces lie in one chart
with the same aligned coordinates. This proves injectivity of
the combined chart. Its image contains the entire annulus from
$r_0$ to $r_N$ about $o$, since each piece contains the round
annulus from $0.7r_i$ to $1.5r_i$. Now use
$0\le l(x)-\rho(x,P)\le a$ and take $Q$ sufficiently large
compared with $q$. There is then room for a fixed proportional
buffer, including every cell meeting the indicated round annulus.

For a radius $u\in[Qa,b/Q]$ choose $r_i$ with
$0.7r_i\le u\le1.5r_i$. In the chart at this scale the sphere
about $o$ of radius $u$ is a radial graph about $o_i$, with
radii in $[0.6r_i,1.6r_i]$. The sphere in Lemma~\ref{ch:one}
bounds a ball with $P$ on its inner side. An increasing piecewise
linear change of radius on every ray, equal to the identity
below $0.4r_i$ and above $2r_i$, takes that sphere to the new
one. This is a homeomorphism supported on the ordinary collar.
The new ball still contains $P$, and has internal diameter at most
$C u$ by first using radial paths in the collar and then shortest
paths near $P$, as in the lemma. A collar of fixed width is
sufficient when the cut is specified by the lattice sites on
either side of this sphere. Paths can be moved to cell edges
with a bounded enlargement of the collar and length at most
$C(1+u)$. To see this, cover each path of length $O(u)$ by
$O(1+u)$ unit balls. All cells meeting it have vertices in a
fixed enlargement of these balls and form a connected chain.
Use the bounded counts and remove loops. This also gives the
inner diameter bound used in Proposition~\ref{ge:pass}.
\end{proof}

\subsection{A local criterion for reverse passages}

The ball lemma uses only volume growth. The annulus proof also
uses the homeomorphisms giving \eqref{ch:dist}. We now retain
local information before each forward change so that the same
argument works in reverse. Write $a_i'=1+s_{i-1}$ for $i>0$,
$a_0'=1$.

\begin{lemma}\label{ch:reverse}
In addition to the local conditions in Proposition~\ref{ge:pass},
the following condition can be retained before a forward change of
level $i$. For each vertex $z$ and each dyadic $W$ with
\[
                   C_1a_i'\le W\le c_1\min(K_i s_i,L)
\]
there is a homeomorphism $h$ of a neighborhood of $z$ onto the
Euclidean ball $B_W(0)$ with $h(z)=0$. The neighborhood contains
the intrinsic ball of radius $W/C_1$ and lies in the one of radius
$C_1 W$. On it the inequalities \eqref{ch:compare} hold with
Euclidean distance and additive error $C_1a_i'$. The constants
$C_1$ sufficiently large and $c_1$ sufficiently small are fixed.
All these tests use neighborhoods of radius at most $A K_i s_i$
for a fixed $A$.

Suppose one starts with an ordinary torus of bounded aspect ratio,
inserts old fillings in descending order of the levels, and keeps
this condition on the target at each level $i$ through $i=0$.
Then Proposition~\ref{ch:ann} holds on the final carrier.
\end{lemma}
\begin{proof}
Restrict the homeomorphism in Lemma~\ref{ch:coarse} at the
preceding level to the inverse image of a lifted Euclidean ball,
using \eqref{ch:initial} at level zero. Let $C_2$ denote the
comparison constant. The inverse image lies within
$C_2(W+C_2 a_i')$ of $z$ and contains the ball of radius
$(W-C_2a_i')/C_2$. Take $C_1$ large compared to $C_2^2$ and
$c_1$ below a fixed multiple of the injectivity radius divided by
$L$. The relevant distances can be read inside the ball of radius
$4C_1 W$ since shortest paths between points in the smaller
neighborhood stay there. Thus the condition is local.

In reverse, it suffices to verify the consequence \eqref{ch:dist}
for a sequence with $r\to\infty$, $L/r\to\infty$ and
$K_*\to\infty$. Transport a vertex $z$ back across the inserted
levels having $s_i<r/\sqrt{K_*}$ using the homeomorphisms of the
proof of Lemma~\ref{ch:coarse}. Their composition has a bounded
distance multiplier and additive error $O(r/\sqrt{K_*})$ in both
directions. If no larger insertion remains we are on the ordinary
torus. Otherwise let $i$ be the last remaining insertion in
chronological order of the reverse operation. For consecutive
levels $a_i'\le 1+r/\sqrt{K_*}$. If a reverse construction omits
levels, include the identity operations there, with their local
conditions. Choose a vertex within bounded distance of the transported
point. At this vertex use the stated property with a dyadic $W$
such that $W/r\to\infty$. This is possible since
$K_i s_i/r\ge\sqrt{K_*}$ and $L/r\to\infty$. Center the resulting
coordinates at the transported point and restrict to a slightly
smaller ball. Its center shifted by at most $O(a_i')$. Composing
the maps now gives \eqref{ch:dist} and its domain assertions.
Lemma~\ref{ch:ball} is available from Proposition~\ref{ge:pass}.
The remainder of the proofs of Lemma~\ref{ch:one} and
Proposition~\ref{ch:ann} is unchanged.
\end{proof}

\section{Counting material complexes with ordinary annuli}
\label{agc:sec}

We count the complex, all face identifications, a marked set and
a period marking. An ordinary patch can be specified by a lattice
chart. Our main task is to record how such charts overlap without
paying separately for the location of each patch on the torus.

Let $K$ be a finite connected complex of diameter at most $C_0L$,
where $L\ge1$. Use the intrinsic length metric $d$ of the cells.
We impose the following uniform assumptions, with fixed constants.
\begin{enumerate}
\item The metric on the vertices is doubling. Unit balls have at
most $C_0$ vertices. Cells have diameter at most $D_0$, their types
and any local labels are from fixed finite lists, and the number
of cells incident to a vertex is bounded. Local labels are the
standard ones within ordinary charts. We count the combinatorial
data only.
\item A set $S$ of marked vertices includes all exceptional vertices
and at least one vertex of each exceptional cell.
A ball about $x$ of radius $c_0\min(d(x,S),L)$ is ordinary, with
$c_0>0$. This means that it has coordinates in the Euclidean
tessellation by Delaunay cells of $\Lambda=E_8$, with all vertices
and cell incidences in its interior. Coordinate changes on connected
overlaps are lattice isometries. We use only inner balls with
buffers. It suffices to require the chart when the indicated
radius exceeds a fixed constant. Here $d(x,\varnothing)=\infty$.
\item For a nonempty $P\subset S$ put
\[
 a(P)=1+\operatorname{diam}P,\qquad
 B(P)=\min\{L,d(P,S\setminus P)\}.
\]
There is a constant $Q\ge 2$ such that, if $Q^2a(P)<B(P)$, the
region
\begin{equation}\label{agc:ann}
          Q a(P)<d(y,P)<B(P)/Q
\end{equation}
has a common system of ordinary coordinates. With an origin $o$
in the coordinate space, the coordinate $v(y)$ satisfies
$|v(y)-o|\le Q d(y,P)$ throughout this region. The constant $Q$
can be increased throughout this assumption.
\end{enumerate}
For instance the last condition holds if standard lattice annuli
surround $P$ out to a fixed fraction of its isolation distance, with
the inner ball of intrinsic diameter at most a fixed multiple of
$a(P)$ and the inner radius at most a fixed multiple of $a(P)$.
Indeed a path to that ball traverses at least the difference of
the material radii in the annulus. In the other direction a radial
segment reaches its inner boundary, from which the diameter bound
applies. A path leaving the outer boundary costs the distance to
that boundary. Increasing $Q$ then gives \eqref{agc:ann} with the
coordinate bound. In this description the annulus and its inner
ball together form an embedded ball containing $P$ in its inner
part.

Write $N_s(S)$ for the minimum number of metric balls of radius $s$
covering $S$, and $J=\lceil\log_2(2+C_0L)\rceil$. A period marking
is a homomorphism from the fundamental group of the edge graph to
$\mathbb Z^8$. Thus periods add under concatenation and are
unchanged by conjugation or deletion of a backtracking pair.
In a period basis of physical lengths comparable to $L$, assume
the marking on each loop of length $\ell$ has norm at most
$C_0\ell/L$. One can also use paths in the complex when periods
are defined on homology.

\begin{proposition}\label{agc:count}
Under the assumptions above there is a prefix code, up to isomorphism,
of length at most
\begin{equation}\label{agc:price}
 C\left(\log(2+L)+\sum_{j=0}^J N_{2^j}(S)\right)
\end{equation}
bits for the complex, the marked set and the period marking.
For nonempty $S$ the logarithmic term can be omitted. One may include
relative windings between marked vertices given by an additive
$\mathbb Z^8$-valued path cocycle extending the loop marking if,
in addition to the loop bound, each such winding has norm
at most $C_0(1+\ell/L)$.
\end{proposition}

\begin{proof}
Record $J$ in unary and one bit for the case $S=\varnothing$.
If there is no mark, distinguish one vertex for this proof.
The ordinary-ball assumption with the original empty set gives
the annulus requirement at this singleton by increasing $Q$.
The extra cost in \eqref{agc:price} is at most $O(\log(2+L))$.
Set $s_j=2^j$. Fix $R>10(1+D_0)$ and choose a much larger constant
$A$. We take $A$ so large that
\[
          c_0 A/\max(1,C_0)>10^4R,\qquad A>100Q .
\]
Other fixed lower bounds on $A$ may be imposed below.
We use $c_0\le 1$ by reducing the chart radius if necessary.
In an oriented complex record the local orientation of each patch
and use orientation preserving identifications throughout.

\paragraph{A tree of centers.}
For $1\le j\le J$ take nested maximal $s_j$-separated vertex
sets $T_j$, extending from coarser to finer scales, and let
$T_0$ consist of all vertices. Each center has as parent a nearest
center of $T_{j+1}$, at distance at most $2s_j$. At the top there
is a single root. The number of children of each node is bounded
by doubling and the unit ball bound. The children may be ordered
arbitrarily. Starting at the root, visit all children of a visited
node $(x,j)$ if $j>0$ and $d(x,S)\le A s_j$. Stop at each other
visited node. By nesting, every node above level zero has a child.

There are at most $C N_{s_j}(S)$ visited centers at level $j$.
Indeed the parent rule places each within $(2A+2)s_j$ of $S$,
so a minimum cover of $S$ and doubling give the bound. The
visited tree with stop types and marks at level zero therefore costs
at most \eqref{agc:price} by recording child counts in tree order.
Every marked vertex is visited at level zero, since all its ancestors
of scale $s$ lie within $2s$ of it.

Denote the scale of a node $i$ at level $j$ by $r_i=2^j$.
At a stopped node $i$ with center $x_i$ and
$d(x_i,S)>A r_i$, we will use an ordinary patch of radius $R r_i$
whose center can be shifted by at most $r_i$ from $x_i$. Indeed
\begin{equation}\label{agc:range}
       A r_i<d(x_i,S)\le (2A+2)r_i,\qquad
       r_i\le C_0 L/A ,
\end{equation}
so there is an ordinary chart of radius $10^4R r_i$ about the
center. Increase $A$ if a lower threshold for ordinary charts
is needed. A patch records all vertices in its closed ball and
the cells supported entirely on those vertices. The chart buffer
gives the standard lattice data. Every other stop at level zero
is a singleton patch with its own vertex only. Every vertex is
within $2r_i$ of a stopped ancestor or is itself a singleton.
In particular, every cell with a vertex descended from an ordinary
patch belongs to that patch even after the shift.

\paragraph{Locating neighboring patches.}
For every pair of visited nodes at the same level record whether
the distance between their centers is at most $100R s_j$.
This takes a bounded number of bits per visited node. At the top
there is one node. A close pair has parents of distance at most
$(100R+4)s_j$, so the possible pairs at the next finer level
are known from the previous list. Each parent has a bounded number
of close neighbors and a bounded number of children.

For each pair of patches satisfying
\begin{equation}\label{agc:near}
                  d(x_i,x_k)\le 2R(r_i+r_k)
\end{equation}
the scale ratio is at most four, by \eqref{agc:range} and the
Lipschitz property of distance to $S$. For a singleton use $r_i=1$
and the upper bound $d(x_i,S)\le A$. Hence all candidates for
\eqref{agc:near} can be listed by going at most two generations
up to the level of the coarser node. At that level the ancestor
and the coarser center are a close pair. The corresponding list
has bounded degree, so deciding \eqref{agc:near} costs a bounded
number of bits per patch. For cells supported entirely on
singletons, record their incidences there. All their vertex
pairs are on the list. For each candidate singleton and ordinary patch,
record whether the former lies in the latter and, if so, its
coordinate relative to the shifted patch center. The scale ratio
bounds this cost too.

For two ordinary patches satisfying \eqref{agc:near}, their union
and a neighborhood of it are contained in one ordinary chart
about either center. Thus there is a single change of lattice
coordinates identifying their common vertices. In particular,
in coordinates in that chart equality of labels is equivalent to
equality of vertices. There is no need for a separate record of
possible connected components of the intersection.

\paragraph{Long annuli.}
It remains to specify the changes of coordinates efficiently.
Choose $M>100QA$ and $0<\zeta<1/(100Q)$. Designate an ordinary
patch $i$ if
\[
     r_i>L/(100QA)
       \quad\text{or}\quad
     \operatorname{diam} P_i\ge \zeta r_i,\qquad
     P_i=S\cap B_{M r_i}(x_i).
\]
The designation is recorded by one bit. If two undesignated
ordinary patches satisfy \eqref{agc:near}, then $P_i=P_k$.
Indeed a closest mark to one center is in both sets by the scale
ratio and \eqref{agc:range}. The two diameter bounds then place
every member of either set in the other search ball.

Take a connected component of undesignated ordinary patches
for \eqref{agc:near}. Write $P$ for this common set of marks
and $u,w$ for the minimum and maximum scales in the component.
Then
\[
     a(P)\le 1+\zeta u,\qquad
     B(P)\ge \min\{L,(M-2A-3)w\}.
\]
Every patch in this component, with a buffer of $20R r_i$, lies
inside \eqref{agc:ann}. Indeed its distance to $P$ is between
$(A-22R)r_i$ and $(2A+2+22R)r_i$. These same bounds show
that short connections of neighboring patches lie inside the
common annulus. Thus the component can use a single coordinate system, even
if it meets many scales. Translate the origin $o$ in the third
assumption to within a fixed distance of zero by a lattice
translation. The coordinate of each center then has size
at most $C r_i$.

Shift $x_i$ in these coordinates to a nearest point
$r_i a_i$ of $r_i\Lambda$. This is a lattice vertex since
$r_i$ is an integer, and the move has length at most $r_i$
by the covering radius of $\Lambda$. The ordinary chart of
the original center contains the entire move and the shifted
patch. Record just $a_i\in\Lambda$ with $|a_i|\le C$, at bounded
cost per patch. We no longer need to identify the original centers
in the complex. For all pairs in this component satisfying
\eqref{agc:near}, common vertices are now identified by equality
in the shared coordinates. The list in \eqref{agc:near} includes
all pairs with a common vertex, even after the shifts.

At each designated patch keep $x_i$ as center with coordinate
zero. On each remaining ordinary pair satisfying \eqref{agc:near},
record the change of coordinates. Its linear part is in the finite
point group of $\Lambda$ and the translation has length $O(r_i)$,
using the scale ratio and the common local chart. This costs
$O(1+\log r_i)$ bits on edges incident to a designated patch.

\paragraph{Cost of the designations.}
Doubling and the diameter bound give a bounded number of
patches with $r_i>L/(100QA)$. For all
other designated patches use nested maximal $2^j$-separated
sets $U_j$ in $S$, chosen by successive extensions from large
scales down. They satisfy $U_{j+1}\subset U_j$ and
$|U_j|\le C N_{2^j}(S)$ for $j\ge0$. Fix an integer $q$ with
$2^{-q}<\zeta/10$ and $2^q>10M$. At a designated patch of
scale $r_i=2^j$ in the second case, two marks certifying its
diameter give two distinct members of $U_{j-q}$ within distance
$(M+1)r_i$ of $x_i$. At most one belongs to $U_{j+q}$.
Charge the patch to a member of $U_{j-q}\setminus U_{j+q}$
within this distance. By doubling and separation of the centers
(or the unit ball bound at $j=0$), each member receives boundedly
many charges at this scale.
The total cost of transitions is at most
\[
 C\log(2+L)+
 C\sum_{j=0}^J(1+j)(|U_{j-q}|-|U_{j+q}|)
 \le C\left(\log(2+L)+\sum_{j=0}^J N_{2^j}(S)\right).
\]
For the last step shift the indices of the two sums in opposite
directions. The first finitely many coefficients are bounded, the
intermediate ones are $2q$, and the terminal ones are nonpositive.
For $j<0$ use $|U_j|\le |S|\le C N_1(S)$.

The decoder identifies vertices and cells of the prescribed patches
using the overlap records. It then adds the cells on singleton
vertices with their incidences. A cell on two lists is identified
by its vertices whenever it lies in an ordinary patch, by the chart
buffer. Every vertex of a cell left over must itself be a singleton
stop, by the $2r_i$ bound for descendants of an ordinary stop.
All cells meeting marks, together with their local labels, are in
the singleton part. The bounded incidence
lists distinguish even repeated occurrences of a vertex set there.

\paragraph{Periods.}
Two vertices at distance $r$ can be joined by an edge path
of length at most $C(1+r)$. A minimizing curve meets cells with
vertices in its $D_0$-neighborhood. This neighborhood has at most
$C(1+r)$ vertices by covering the curve by unit balls and using
doubling. The cells that meet the curve give a connected union
of edge graphs, which proves the assertion. Inside an ordinary
patch there are paths from its center to each vertex of length
$C r_i$ in a fixed enlargement, by the same argument along a
radius. In this latter statement $C$ depends only on $R$ and the lattice.

Fix a base vertex and in the realizing complex use one path of
length $O(L)$ from it to the shifted center of each patch, or to
the vertex of each singleton. At every vertex $v$ belonging to
patch $i$ append a short local path as above to obtain a path
$\gamma_i(v)$ from the base. On an edge $e$ from $v$ to $w$
inside the patch the period of
$\gamma_i(v)e\gamma_i(w)^{-1}$ is zero. After cancellation of
the path to the center this follows from the integer period bound
and $r_i\le C_0 L/A$, choosing $A$ sufficiently large. For
overlapping patches $i,k$, the period of
$\gamma_i(v)\gamma_k(v)^{-1}$ is independent of the common vertex
$v$. Changing $v$ gives, up to conjugation and addition, a loop of
length at most $C(r_i+r_k)$ from the local paths. The same bound
proves that its period is zero.

Record one such difference per overlapping pair. For every
edge $e=vw$ between singleton vertices with singleton patches
$i,k$, record the period of $\gamma_i(v)e\gamma_k(w)^{-1}$.
Each entry is bounded since the paths have length $O(L)$. To read any closed edge path,
follow its edges in their patches and add the recorded differences
on changing patches. Cancellation of the paths to the base gives
its period. For relative windings between marks take one mark
as base and additionally record the winding of each path to a
marked singleton. These entries also have bounded size under
the relative winding assumption. Recording the tree in traversal
order and the remaining fields in deterministic orders, with
lengths fixed by the previously decoded fields, gives a prefix code.
\end{proof}

\section{Restricting the sum over complexes by local tests}
\label{pu:sec}

The metric and counting estimates must survive changes of filling
even when individual terms in a signed expansion lose their
physical realization. We impose a deterministic sequence of tests
on the complex. The tests cover arbitrarily large scales, yet
checking a proposed change of filling will require only the
inserted ball and a surrounding collar.

Let $\rho$ be the material length metric of
Section~\ref{ch:sec}. Call all corners of exceptional simplices
singular and denote their set by $S$. We use only these vertices
for the deterministic rule in this section. The extra marks of an
integration step do not enter that rule. Write
\[
 K_i=K_*(1+i)^D,\quad r_{i+1}=B K_i r_i,\quad R_i=M K_i r_i
                        \qquad(0\le i\le J).
\]
We take $D$ and $K_*$ as in Proposition~\ref{ge:pass}, increasing
them as needed. The fixed factors $M$ and $B$ will be sufficiently
large in that order. The initial radius $r_0$ exceeds a fixed
constant. Assume that the period basis and its inverse are bounded
in norm by $CL$ and $C/L$, and $L$ is at least a sufficiently
large fixed multiple of $R_J$.

\subsection{A deterministic change of the graph}

An \emph{ordinary annulus} $[r,T]$ is an embedded copy of
$r\le |v|\le T$ in an ordinary lattice chart, preserving local
lengths and including all incidences through a fixed extra layer.
Its center in the extended coordinates is a lattice point. Use
oriented charts as in Section~\ref{ca:sec}. We require that the
inner sphere bound a closed topological ball whose union with
the annulus is an embedded ball. We measure the diameter of the
inner ball in its internal length metric. A cut in such an
annulus uses a band of whole cells, as at the end of
Section~\ref{ca:sumsec}. We can use round spheres in the
topological description because the entire band of cells meeting
such a sphere agrees on the two sides.

Fix a small constant $\eta_d>0$, for instance $10^{-3}$. At step
$i$ abbreviate $r=r_i$, $T=K_i r_i$. Consider all nonempty sets
$P\subset S$ satisfying
\begin{equation}\label{pu:candidate}
       \operatorname{diam}_\rho P\le\eta_d r,\qquad
                       \rho(P,S\setminus P)>10T .
\end{equation}
Require in addition that some ordinary annulus $[r,T]$ has an
inner ball of diameter at most $100r$ containing $P$ in its
interior and no other singularities. The annulus is free of
singular vertices. For every such set remove the interior up to
radius $2r$ and put in the ordinary lattice ball with the indicated
coordinates. We retain a common collar at this radius. Denote the
result by $\mathcal D_i K$ and use the unchanged marking on the
exterior. The new complex has exactly the surviving singularities.
In particular no extra vertex is marked to remember a deterministic
change.

\begin{lemma}\label{pu:unique}
The rule is well defined up to a canonical identification fixing
the distant exterior. It can be decided near a proposed set $P$
by reading a neighborhood of radius $C T$ of any of its vertices.
Distinct changes have disjoint collars and satisfy the
separation and diameter hypotheses of Proposition~\ref{ge:pass}.
\end{lemma}

\begin{proof}
Each set satisfying \eqref{pu:candidate} is precisely the set of
singular vertices within distance $10T$ of any of its members.
Distinct such sets have distance greater than $10T$. Fix $p\in P$.
For any chart in the test and any point $y$ of its annulus with
coordinate $v$,
\begin{equation}\label{pu:radial}
                  |v|-r\le\rho(p,y)\le |v|+100r .
\end{equation}
Use the radial segment to the inner rim for the upper bound.
For the lower bound a path either crosses that part of the annulus
or first reaches the outer boundary, which costs at least $T-r$.
A point outside the whole ball is at distance at least $T-r$ from
$p$. These bounds put distinct changes and their collars in
disjoint regions. In the new graph, too, each changed interior
is separated from every other one by collars of width comparable
to $T$. The only singularities removed are those of $P$, and
matching the ordinary collars creates none.

If two charts qualify for the same $P$, the region of the first
at radii $300r$ through $T/2$ lies in the second by
\eqref{pu:radial}. On this connected region the coordinates
differ by one lattice isometry $v\mapsto Uv+b$. Evaluating at
radius $300r$ gives $|b|\le C r$. The sphere of radius $T/4$
in the first chart and a neighborhood of it are thus in both,
far from both cuts. In the second chart this sphere also surrounds
the inner rim and lies inside the outer rim, for large $K_*$.
Both inner sides contain $p$, so they are the same side in the
original complex. After either replacement this side is an ordinary ball.
Indeed in the second coordinates the common sphere has center
$b$ and radius $T/4$, and surrounds the new ball of radius $2r$
since $|b|=O(r)$. Extend the lattice isometry throughout, keeping
the exterior fixed. This identifies the two results, including
periods and all surviving data, uniquely by continuation from
the collar.

For locality, the desired annulus and inner ball lie within
$2T$ of $p$. One can examine all copies in this neighborhood,
checking the prescribed incidences, the inner ball and its
internal diameter by exploring the inner side. Discard a copy if
the exploration would leave the distance bound. The indicator is
a function on a countable list of finite complexes. Its
measurability requires no algorithm for recognizing topological
balls. Shortest paths in the diameter and
separation tests also stay within $C T$. This proves the lemma.
\end{proof}

If the inner ball is free of singularities, its lattice filling
is uniquely determined by the annulus. Indeed the ball with
its collar is simply connected. Develop the local lattice
coordinates throughout by continuation from the collar. The
development is a local isometry at every interior point. On the
boundary it is the given sphere map. The degree off its boundary
is one inside the sphere and zero outside, so every inside point
has one preimage and no outside point has a preimage. No interior
point can map to the boundary, by openness. Thus the development
gives the stated identification. In particular, changing a filling
that carries only auxiliary marks can have no effect on the
underlying complex.

\subsection{The class of complexes used at a fixed terminal scale}

Starting at $K^{(0)}=K$, put
$K^{(i+1)}=\mathcal D_i K^{(i)}$. For a terminating index $J$
impose the following requirements on this deterministic sequence.
They are independent of all particle positions in the integral.
\begin{enumerate}
\item On $K^{(i)}$, $0\le i\le J$, impose the volume and
Poincar\'e estimates \eqref{ge:vol} and \eqref{ge:pi} up to radii
$A_0K_i r_i$ at every vertex. Here $A_0$ is a fixed sufficiently
large constant. Impose also the local homeomorphism condition
of Lemma~\ref{ch:reverse}, with $s_i=r_i$. Each test is decided
on a ball of radius $A_1K_i r_i$ for a fixed $A_1$. This includes
the enlarged balls of the Poincar\'e inequalities.
\item On $K^{(J+1)}$ impose all of \eqref{ge:vol}--\eqref{ge:period}
and the existence of a homeomorphism satisfying \eqref{ch:compare}
with additive error $C(1+r_J)$.
\end{enumerate}
Denote this class, including period markings, by
$\mathfrak C_{L,J}$. Fix the constants in these requirements large
enough for forward changes on all geometric complexes, and also for
ordinary charts and ordinary tori with the bounded shapes and
period identifications used for comparisons. A lower volume
coefficient, or a lower comparison coefficient, is made smaller
if required. For the assertion about ordinary charts it suffices
that the whole determining ball with a fixed extra buffer be
ordinary. Indeed on a smaller concentric ball the intrinsic
distances agree with the Euclidean ones. The full lattice satisfies
the metric estimates by the grid comparison of Section~\ref{ge:sec},
and one uses its Euclidean coordinates for the local homeomorphism.
Increase $A_1$ to include this buffer. Choose $A_0,A_1$
independently of $B,M$ and take $K_*$ sufficiently large for
both the forward and reverse bounds.

\begin{proposition}\label{pu:both}
Every geometric complex in \eqref{ca:sum} belongs to
$\mathfrak C_{L,J}$, up to the null sets in
Proposition~\ref{ca:embed}. Every member of $\mathfrak C_{L,J}$
satisfies the global metric estimates
\eqref{ge:vol}--\eqref{ge:period} and the hypotheses of
Proposition~\ref{agc:count}, with uniform constants.
One can use any extra vertex marks in the latter assertion.
\end{proposition}

\begin{proof}
At the initial geometric complex the segment estimate after
Lemma~\ref{ca:merge}, the bounded physical diameters and the
covering bound give the initial hypotheses of
Section~\ref{ge:sec} and \eqref{ch:initial}. For points other
than vertices compare with a vertex of the cell containing the
point in each metric. Lemma~\ref{pu:unique} verifies the forward
geometric hypotheses of Proposition~\ref{ge:pass}. Its estimates,
Lemma~\ref{ch:coarse} and the forward assertion of
Lemma~\ref{ch:reverse} give the two defining conditions.

For the converse start at the terminal complex and reverse the
deterministic changes. At each step the local estimates needed on
the old filling and its neighboring balls are exactly among the
first set of requirements, with $A_0$ sufficiently large.
The period is zero in each ball with collar. The reverse assertion
of Proposition~\ref{ge:pass} therefore applies. In particular
Lemma~\ref{ch:ball} supplies the ordinary charts and the diameter
bound of Section~\ref{ch:sec} applies. For the annuli use the
proof of Lemma~\ref{ch:reverse}. We spell out the only change to
its starting condition. In the rescaling by $r$ in that proof
one undoes the levels with $r_i<r/\sqrt{K_*}$. If any level
remains, use the local homeomorphism condition on the next
intermediate complex, including an identity change as a level.
If none remains then $r_J<r/\sqrt{K_*}$ and the terminal
homeomorphism has additive error $o(r)$ along the sequence in
that argument. It gives \eqref{ch:dist} by lifting Euclidean
balls with radii tending to infinity in the rescaled units and
small compared with $L/r$. Thus Proposition~\ref{ch:ann} holds
also with this terminal condition. The proof uses only that all
singularities are among the marks. Finally the integer coordinates
of the periods have the required bound by \eqref{ge:period} and
the norm bound on the inverse period matrix.
\end{proof}

\subsection{Locality at a chosen change of filling}
\label{pu:transfersec}

At level $i$ let $O$ be a set of occupied vertices containing
$S$. Consider an ordinary annulus $[r_i,R_i]$ surrounding a
nonempty set $D'\subset O$ with the following properties.
\begin{enumerate}
\item The inner ball has internal diameter at most $20r_i$.
All occupied vertices in the ball through the outer radius are
precisely $D'$. They lie in the inner ball and their distance
from the inner sphere is at least $r_i/4$.
\item The diameter of $D'$ in $\rho$ is at most $\eta_s r_i$,
where $0<\eta_s<\eta_d/10$ is fixed.
\end{enumerate}
We consider changing the filling through radius $2r_i$ to the
ordinary unoccupied ball. Several such changes can be made if
the sets $D'$ have mutual distance at least $R_i/4$. The outer
parts of their annuli need not be disjoint. We refer to the
above data as a frame, modulo the orientation preserving point
group of the lattice.

The frames for one $D'$ form a finite list of size at most
$C r_i^8$. In the first frame fix a full lattice cell at radius
between $100r_i$ and $101r_i$. For any $p\in D'$ it has distance
between $90r_i$ and $130r_i$ from $p$ by the crossing and diameter
bounds. Thus in any other frame for $D'$ it is in the ordinary
annulus with all coordinates of size at most $C r_i$.
Once this cell has been labeled, its inverse chart extends
uniquely along paths in the coordinate annulus, and $p$ specifies
the side of the inner sphere. The number of its possible labels
gives the bound. Thus averaging over all the frames for a set
preserves the symmetries and requires no choice between equivalent
origins.

\begin{proposition}\label{pu:transfer}
Suppose $K'$ is obtained from $K$ by these changes at level $i$.
For $M$ and then $B$ sufficiently large, the following hold.
\begin{enumerate}
\item If $K\in\mathfrak C_{L,J}$, then
$K'\in\mathfrak C_{L,J}$.
\item Given $K'\in\mathfrak C_{L,J}$, checking membership of
$K$ uses only the inserted balls and their ordinary collars through
radius $A_2K_i r_i$, with $A_2$ fixed independently of $M,B$ and
$A_2<M/100$. The check factors over the inserted balls.
\item The test for one insertion in the preceding assertion is
unchanged if its ordinary collar is continued by an ordinary
comparison torus of period scale $L'\ge C R_i$, using
$\mathfrak C_{L',i}$ and an allowed ordinary period marking.
In particular an insertion passing that test on a sufficiently
long ordinary collar gives a member of this comparison class.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $r=r_i$ and $T=K_i r_i$. First compare the deterministic
prefixes of the two complexes through the levels $k<i$.
At a deterministic step, identifying the two exteriors gives
\begin{equation}\label{pu:dist}
 \rho_{\rm new}(x,y)\le (1+C/K_k)\rho_{\rm old}(x,y)+C r_k
\end{equation}
and conversely, also for corresponding points in the interiors
under any extension to homeomorphisms of the balls.
This is the path argument of Lemma~\ref{ch:coarse} and requires
only the collar and diameter bounds in the deterministic rule.
The product of multipliers through $k<i$ is less than two,
and $\sum_{k<i} r_k\le 2r_{i-1}$ if $i>0$, with an empty sum
for $i=0$. Also $K_k r_k\le r/B$ for every $k<i$.
Take $B$ large enough that all fixed multiples below of $r/B$
are smaller than $\eta_d r/10$.

No earlier deterministic change can affect a band at the cut.
In fact inside the original ball through radius $R_i$ the only
possible centers of deterministic changes on $K$ are surviving
singular vertices of $D'$. No new ones are created. Their
neighborhoods of radius $C K_k r_k$ remain strictly inside the
inner sphere of radius $r$ at every earlier step, by the initial
margin $r/4$ and \eqref{pu:dist}. On $K'$ there are none there.
All other singularities start beyond the outer boundary. To
apply the comparison inductively, keep the two separating spheres
of radii $r$ and $R_i/20$ fixed. As long as they have been retained,
\eqref{pu:dist} bounds the distance to either sphere from below by
half its initial value minus $C\sum_{k<i}r_k$. Thus neither sphere
can be reached by an earlier change, so both are retained at the
next step. The tests at the exterior singularities agree on the
two complexes. The collars through $R_i/20$ are disjoint by
the assumed separation, so this applies simultaneously to all
selected balls.

After the earlier steps the surviving singular vertices inside
one hole on $K^{(i)}$ have diameter at most
$2\eta_s r+C\sum_{k<i}r_k<\eta_d r$. All others are farther
than $10T$ from them, by the width of the unchanged collar.
The inner ball still has internal diameter at most $100r$.
Indeed the path comparison in \eqref{pu:dist} for its internal
distances uses detours lying inside that ball, since all earlier
changes there had their entire collars inside the inner sphere.
The same retained annulus through radius $T$ is a witness for
the deterministic step $i$ if the surviving set is nonempty.
When this set is empty use the uniqueness of an ordinary filling
proved after Lemma~\ref{pu:unique}. On $K'^{(i)}$ the entire
corresponding inner region is ordinary. All outside decisions
at step $i$ are again the same since their tests have radius
at most $CT\ll R_i/20$. By Lemma~\ref{pu:unique} the two
deterministic graphs after step $i$ agree, including the periods.
Their entire subsequent deterministic histories can be identified.

It remains to compare the membership tests at levels $k\le i$
before the respective deterministic changes. They have ranges at
most $A_1 T$ in the material metric, on increasing $A_1$ by the
fixed graph comparison factor. The two complexes at any such
level coincide outside the cuts. A center outside a cut whose
determining ball misses the cut has the same test in both
complexes. This follows by stopping each path at its first
entrance into the cut, so even the decision that the ball misses
it is unchanged. For all remaining centers on $K'^{(k)}$ the
tests hold in the ordinary chart through radius $R_i/20$.
Indeed their determining balls, with buffers, lie in that chart,
since $M$ is large compared with $A_1$. Consequently all these
tests hold on $K'$ if they hold on $K$.

Conversely, for $K'$ already in the class, check on $K^{(k)}$
all the local conditions in the inserted interiors and for centers
in the surrounding ordinary annuli through radius $3A_1 T$.
This includes every condition that could change. The tests,
including the earlier deterministic decisions needed to read these
neighborhoods, use only the inserted data and the ordinary annuli
through radius $A_2T$ for a fixed $A_2$ larger than $10A_1$
and the constants in Lemma~\ref{pu:unique}. Indeed all earlier
interior changes stay inside the inner sphere and no exterior
change can approach the determining region through the remaining
width of the collar. Choose $M>100A_2$ so that these neighborhoods
are disjoint. This proves the first two assertions.

The same finite list of tests applies on replacing the remainder
of the collar by a complete ordinary torus. In these tests the
minimum with $L$ in the volume and homeomorphism bounds is
inactive, since all the tested radii are smaller than both $L$
and $L'$. The graph after deterministic step $i$ is now the
ordinary comparison torus. Its terminal tests hold by the choice
of the constants. This proves the third assertion.
\end{proof}

In particular, in a single inverse integral one can require the
local test only after continuing the common ordinary collar
to radius $A_2 K_i r_i$. The computation uses the old interior
and fixed lattice data. There are no conditions on the positions
outside that interior from membership in the class. The additional
requirements for selecting a particular family of frames in the
forward operation can be imposed separately.

\guide{Smoothing the contacts}

\section{Stiffness of the linearized contact constraints}\label{st:sec}

At spacing $(t+a)E_8$ and hard distance $\sqrt 2\,t$, the
linearized inequality along a root $r$ is
\[
 \sqrt 2\,a+\frac{r}{\sqrt 2}\cdot(u_{i+r}-u_i)\ge0 .
\]
We allow a different positive offset at each contact and
bound relative displacements and the pressure Hessian uniformly
as the Gaussian mass vanishes. We follow the centered contact
argument in \cite{disk}. For a related formulation for
three-dimensional sphere stacks see \cite[Section 2]{st:barlow}.

Let $V=E_8/nE_8$, $n\ge5$, and let $E$ be the undirected edges
joining sites at distance $\sqrt 2$. Denote the 240 roots by
$\Phi$. For $e=ij$, $j=i+r$, put $n_e=r/\sqrt 2$ and
\[
 B_eu=n_e\cdot(u_j-u_i),\qquad g_e=s_e+B_eu.
\]
Both quantities are independent of the choice of orientation.
For $0\le m\le1$ define
\begin{equation}\label{st:law}
 Z_m(s,\eta)=\int_{\{g_e\ge0,\ e\in E\}}
           \exp(-m|u|^2/2+\eta\cdot u)\,du,
 \qquad P_m(s)=\inf_\eta\log Z_m(s,\eta).
\end{equation}
For $m>0$ we use the space $(\mathbb R^8)^V$. For $m=0$ both
$u$ and $\eta$ belong to the subspace $\sum_i u_i=0$, with its
Euclidean volume. In either case the minimizing tilt makes
$\mathbb E u=0$. Write $\mu$ for the probability law at this tilt.

\begin{theorem}\label{st:main}
Fix $0<\alpha<\beta<\infty$ and suppose $\alpha\le s_e\le\beta$.
There exist $c,C>0$ and $n_0$ depending only on $\alpha,\beta$
such that, with $M=B^*B+mI$,
\begin{align}
 \operatorname{Var}_\mu f
    &\le C\mathbb E_\mu\langle\nabla f,M^{-1}\nabla f\rangle ,
                                             \label{st:poincare}\\
 c\|q\|_2^2 &\le -D^2P_m(s)[q,q]\le C\|q\|_2^2
           \quad(q\in\mathbb R^E,\ n\ge n_0).\label{st:hessian}
\end{align}
In \eqref{st:poincare} take $f\in W^{1,2}(\mu)$ and the
inverse on the stated space. This bound and $C^2$ regularity
of $P_m$ on the positive orthant hold for all $n\ge5$.
\end{theorem}

A trace estimate at a single contact will control two vector
fields, one for the covariance and one for \eqref{st:hessian}.

\subsection{Rigidity and the centering tilt}

Let $\Delta$ denote the nonnegative vector graph Laplacian, so
$\langle u,\Delta u\rangle=\sum_{ij\in E}|u_j-u_i|^2$.
We have
\begin{equation}\label{st:rigid}
                     c\Delta\le B^*B\le\Delta .
\end{equation}
To check the lower bound, let $\chi$ be any nontrivial character
of $E_8$ into the circle. The roots $r$ with $\chi(r)\ne1$ span
$\mathbb R^8$. Indeed they form a nonempty set since the roots
generate $E_8$. If an inactive root $b$ has $b\cdot r\ne0$ for an
active root $r$, then $b\cdot r=\pm1$ and the reflected root
$b-(b\cdot r)r$ is active. Thus $b$ is in the active span.
Every root outside this span is therefore perpendicular to it,
contrary to irreducibility unless the span is full. For clarity,
the roots $\pm e_i\pm e_j$, $i\ne j$, already span $\mathbb R^8$
and are connected by nonorthogonality. Each half-integral root
is nonorthogonal to one of them. Reflection preserves the lattice
by integrality and hence preserves the roots.

On a character the two symbols in \eqref{st:rigid} are, up to a
common factor,
\[
 \sum_{r\in\Phi}|1-\chi(r)|^2\frac{rr^*}{2},
 \qquad \sum_{r\in\Phi}|1-\chi(r)|^2 I .
\]
Their least eigenvalues have positive ratio off the trivial
character. Near it write $\chi(r)=\exp(\mathrm i k\cdot r)$.
The same span argument applies with $k\cdot r\ne0$ as the
criterion for activity. Taylor expansion and compactness of the
unit sphere give a uniform lower bound near zero. Compactness of
the character torus proves \eqref{st:rigid}.

Along every periodic root line the gaps sum to the sum of the
offsets, so every gap is bounded on the allowed set. By
\eqref{st:rigid} the allowed set modulo translations is bounded.
It contains a ball about the origin. Strict convexity in $\eta$
and coercivity of $\log Z_m$, the latter by integration over this
ball, prove existence and uniqueness of the minimizing tilt.
Differentiation gives the centering condition. For $m>0$ the
orthogonal translation component at this tilt is an independent
Gaussian of covariance $m^{-1}I$. Until the last step take $m>0$.

\subsection{Small gaps and the cost of relaxing constraints}

In this subsection fix the tilt at its minimizing value for $s$.
Write $Z=Z_m$ and $p_e=\partial_{s_e}\log Z(s,\eta)$. This derivative
exists by slicing perpendicular to the indicated hyperplane.
The other constraints have null equality sets on that slice.
The fixed-tilt integral is log concave in the offsets by
Pr\'ekopa's theorem \cite[Theorem~6]{st:Prekopa}. Thus
\[
 \mu(g_e\ge v)=Z(s-v\mathbf e_e,\eta)/Z(s,\eta)\le e^{-vp_e}
 \quad(v\ge0).
\]
Here $\mathbf e_e$ is a unit vector in offset space.
Since $\mathbb E g_e=s_e$, integration gives $0\le p_e\le 1/s_e$.
Translating the integration variable and using $\mathbb E u=0$
gives $\eta=-B^*p$. In particular $|\eta_i|\le C$ and
\begin{equation}\label{st:relax}
 Z(s+h,\eta)\le Z(s,\eta)\exp\big(\alpha^{-1}\textstyle\sum_e h_e\big)
 \qquad(h\ge0).
\end{equation}
The Brascamp--Lieb variance inequality \cite{st:BL} gives
$m\mathbb E |u_i|^2\le8$, by approximation of the half spaces
with convex penalties.

For a forest $S$ of $k$ edges the gaps have joint density
bounded by $C^k$. Root each tree and take at each nonroot
site the displacement coordinate parallel to its incoming edge.
With other coordinates fixed the map to the $k$ gaps is triangular
with absolute determinant one. The bound also holds for any three
distinct edges. The only additional case is a triangle, which
lifts since $n\ge5$. Take a coordinate along the first edge at
its second endpoint and two orthonormal in-plane coordinates at
the third vertex. The absolute determinant is $\sqrt3/2$.

At any feasible point in this fiber move each of the $k$ coordinates
independently by a distance in $[0,1]$ in the sign of the derivative
of the log weight at the point. The weight throughout the box is
at least $e^{-k/2}$ times the original value. Increasing the offsets
of all incident edges by four makes the whole box feasible. It
follows that the original weight is bounded by $e^{k/2}$ times
the integral in the enlarged fiber. Changing variables to the gaps,
integrating over the remaining coordinates and using
\eqref{st:relax} on at most $240k$ edges proves the density bound.
The simplex volume formula now gives
\begin{equation}\label{st:path}
 \mu\left(\sum_{e\in S}g_e\le A\right)
   \le \frac{(CA)^k}{k!}\le (C' A/k)^k
 \quad(A>0).
\end{equation}
For $d_i=\min(1,\min_{e\ni i}g_e)$ we also get
$\mu(d_i\le v)\le Cv$ for $0<v<1$ and $\mathbb E d_i\ge c$.

\subsection{Moving a configuration to one contact facet}

Change variables to $x=M^{1/2}u$ and write
\begin{equation}\label{st:decomp}
 L_e=B_eM^{-1/2},\qquad H=mM^{-1},\qquad
                      \sum_e L_e^*L_e+H=I .
\end{equation}
Keep the notation $\mu$ for the law in these coordinates.
Put $K=\{x:g_e=s_e+L_ex\ge0\text{ for all }e\}$ and
$F_e=K\cap\{g_e=0\}$. Traces on facets are understood locally on
their relative interiors, using ordinary Sobolev traces
\cite{st:Adams}. In this subsection and the next two, gradients
and Sobolev norms are in the $x$ variables.

\begin{lemma}\label{st:trace}
For every $\epsilon>0$, if $n\ge n_0(\alpha,\beta,\epsilon)$,
each $F_e$ is a facet. There exists a measurable $A_e\subset K$
of measure at least $1-\epsilon$ such that
\[
 \int_{A_e}|f|^2\,d\mu\le C_\epsilon
              \int_K |\nabla f|^2\,d\mu
\]
whenever $f\in W^{1,2}(K,\mu)$ has zero trace on $F_e$.
\end{lemma}

\begin{proof}
Take $0<\epsilon<1$. To close one gap without closing others
we bring the endpoints together while expanding a small ball
around them. The expansion tapers off in the distance measured
using the gaps as edge lengths.

Fix $e=ij$ and work in a lift centered at its midpoint. Denote
by $p_y$ the material coordinate of site $y$ in units of
$\sqrt 2$, so $p_i=-n_e/2$, $p_j=n_e/2$ and adjacent sites are at
distance one. Put $S=\{y:|p_y|\le2\}$ in this lift. Choose $A$
large enough that $g_e\le A$ except with probability $\epsilon/4$,
using its mean. The probability of a simple path of length $R$
starting in $S$ with total gap less than $4A$ is at most
\[
                   |S|\,240^R (4C'A/R)^R
\]
by \eqref{st:path}. Fix $R$ so this is at most $\epsilon/4$,
then take $n$ large enough that the graph neighborhood of $S$
of radius $R+3$ lifts without identifications. On this fixed
neighborhood require every gap to exceed $\delta>0$ and
$m|u_y|\le C_\epsilon$ at every site. Choosing $\delta$ small
and $C_\epsilon$ large costs at most $\epsilon/2$ by the
one-gap and second moment bounds. The intersection of these
requirements with the preceding two good events and the interior of $K$ is $A_e$.

Write $d_g(y,S)$ for distance in the graph with edge lengths $g_f$,
and $T$ for metric projection onto the closed Euclidean ball of
radius two centered at zero. Define
\[
 b_y=(g_e-d_g(y,S)/4)_+,\qquad
 D_y=b_yT(p_y)+g_e n_e(\mathbf1_{\{y=i\}}-\mathbf1_{\{y=j\}}).
\]
On $A_e$, $b_y$ vanishes outside the graph neighborhood of radius
$R-1$ of $S$. Indeed a path of total gap less than $4g_e$
can be taken simple, and its first $R$ steps would violate the
path condition. Thus $D_y=0$ wherever no lift was specified.
On $S$, $b_y=g_e$ and $T(p_y)=p_y$. In particular $B_eD=-g_e$.
All other edges incident to $i,j$ have both endpoints in $S$.
The radial term increases each such gap by $g_e$, and the
endpoint term decreases it by at most $g_e/2$ since the scalar
product of two distinct outward unit root directions at a site
is at most $1/2$.

For a remaining edge $f=yz$ with nonzero displacement at one
endpoint, use monotonicity of $T$, namely
$(p_z-p_y)\cdot(T(p_z)-T(p_y))\ge0$. As $|T|\le2$,
\[
 B_fD\ge -2|b_z-b_y|\ge -g_f/2 .
\]
Consequently the segment from $u$ to $u+D$ stays in the allowed
set, and its endpoint belongs to the relative interior of $F_e$,
with all other gaps strictly positive. This also proves the
facet assertion.

For the integral estimate, the directions $D/g_e$ have bounded
norm and fixed finite support in $u$ coordinates. Take a finite
net in this bounded part of the affine hyperplane $B_e v=-1$,
with the same support restriction. For mesh sufficiently small
in terms of $A,\delta$, at least one direction $v$ still leaves
all other gaps strictly positive at $u+g_e v$. In $x$ coordinates
$w=M^{1/2}v$ has $L_ew=-1$ and $|w|\le C_\epsilon$, since
$\|M\|\le C$. Along the segment $x+h w$, $0\le h\le g_e(x)$,
the ratio of the density to its value at $x$ is bounded above
and below by positive constants depending only on
$\alpha,\beta,\epsilon$. This follows in $u$ coordinates from
the support and size of $v$, the bound on $\eta_y$ and the bound
on $m|u_y|$.

Partition $A_e$ by the first successful net direction. For almost
every starting point of each part, absolute continuity on lines
and the zero trace at the endpoint give
\[
 |f(x)|^2\le A |w|^2\int_0^{g_e(x)}
                         |\nabla f(x+h w)|^2\,dh .
\]
Indeed $L_e w=-1$ ensures transversality, so one can apply Fubini
in coordinates given by the exit point and the segment parameter.
Integrate at fixed $h$ by translation, use the density ratio
bound and then integrate over $0\le h\le A$. The number of net
directions is bounded independently of $n,m$, proving the lemma.
\end{proof}

\begin{remark}
The size qualification for facets matters. Take $n=5$ and
the regular hexagon with vertices $\pm r,\pm s,\pm(r-s)$ and
center zero, for roots $r,s$ with $r\cdot s=1$. Let $e$ be
the rim edge from $r$ to $s$. Comparing coefficients at each
vertex shows that the six rim rows and the six spoke rows
have the same sum.
Solve for $B_e$. Replace each negative rim row $-B_f$ by the
other four rows along its periodic root line, whose five rows
sum to zero. None is $B_e$. Indeed the opposite parallel rim
lies on a different line, since $r+s$ has scalar product
$3$ on the first line and $-3$ on the opposite one modulo five.

Thus $B_e$ is a nonnegative combination of other rows. Set
$s_f=1$ for $f\ne e$ and take $s_e$ to be the maximum of
$-B_eu$ under these other constraints. This is positive and
finite, and attained since adding the redundant upper bound
from the combination gives a bounded polytope modulo translations.
Now $F_e$ is nonempty but has codimension at least two, since
no other row is parallel to $B_e$. Increasing $s_e$ further
makes $P_m$ locally constant in that offset.
\end{remark}

\subsection{Two covariance identities}

For $\rho>0$ replace the inequalities by the additional potential
\[
 \sum_e\varphi_\rho(g_e),\qquad
 \varphi_\rho(v)=\frac{(v_-)^2}{2\rho^2},\qquad
 v_-=\max(0,-v).
\]
Again optimize the tilt. Write $P_{m,\rho}$ for the resulting
log integral and $\mu_\rho$ for the centered law in $x$ variables.
For $Z$ a vector field in $W^{1,2}(\mu_\rho)$ and $q\in\mathbb R^E$ put
\begin{align}
 \mathcal A_\rho(Z,q)=\mathbb E_{\mu_\rho}\bigg[
   \|\nabla Z\|_{\mathrm{HS}}^2+Z\cdot HZ
      +\rho^{-2}\sum_e\mathbf1_{\{g_e<0\}}(L_eZ-q_e)^2\bigg].
                                                       \label{st:form}
\end{align}
Here the matrix norm is the Hilbert--Schmidt norm.

\begin{lemma}\label{st:soft}
For each fixed torus and $m>0$, $P_{m,\rho}\to P_m$ in
$C^2$ locally on the positive orthant. For any fixed vector $v$
there is a field $Z_\rho$ with
\begin{equation}\label{st:linear}
 \mathbb E_{\mu_\rho}Z_\rho=\operatorname{Cov}_{\mu_\rho}(x)v,
 \qquad
 \mathcal A_\rho(Z_\rho,0)=\operatorname{Var}_{\mu_\rho}(v\cdot x).
\end{equation}
Also
\begin{equation}\label{st:second}
 -D^2P_{m,\rho}(s)[q,q]
       =\min_{Z:\ \mathbb E_{\mu_\rho}Z=0}\mathcal A_\rho(Z,q).
\end{equation}
\end{lemma}

\begin{proof}
Before optimization, distinct offset derivatives through order
two integrate over the corresponding hyperplane intersections
with constant Jacobian. They are continuous on translated
slices by dominated convergence since every three rows are
independent by the argument preceding \eqref{st:path}.
For a repeated derivative translate the first hyperplane
to a fixed one. The derivative then acts on the Gaussian and the
remaining thresholds, with nonzero normals in this slice.
Tilt derivatives insert polynomials. At fixed $m,n$ Gaussian
integrals over translated affine spaces bound all these quantities
uniformly over all thresholds and bounded tilts.

Write $Z_{m,\rho}$ for the soft integral before optimization.
At fixed tilt it equals the average of the hard
integral at thresholds $s+\rho R$ with independent nonnegative
$R_e$ of survival function $\exp(-v^2/2)$ for $v\ge0$.
It therefore converges in $C^2$ on compact sets. The tilt
Hessian of the log integral is positive definite since the law
has interior support. The implicit function theorem applied
to the centering equation gives convergence of the tilts and
their first derivatives, and hence the asserted $C^2$ convergence.
Gaussian domination also gives convergence of all fixed moments
of the centered laws.

Let $U$ be the soft potential including the linear term.
For fields $Y,Z$ let $\mathcal B(Y,Z)$ be the symmetric bilinear
form with diagonal $\mathcal A_\rho(Z,0)$. It is the sum of the
Dirichlet form and multiplication by
$U''=H+\sum_e\varphi_\rho''(g_e)L_e^*L_e$.
We use the Helffer--Sj\"ostrand covariance formula
\cite{st:HSref,st:Johnsen} in the following weak form for Lipschitz $f$.
There is a field $Z_f$ with
\begin{equation}\label{st:HS}
 \mathcal B(Y,Z_f)=\mathbb E_{\mu_\rho}Y\cdot\nabla f,
 \qquad \operatorname{Cov}_{\mu_\rho}(f,h)
                 =\mathbb E_{\mu_\rho}\nabla h\cdot Z_f .
\end{equation}
To justify this formula at fixed $m,\rho$, note that $U''$
has a positive lower and a finite upper bound almost everywhere. The scalar equation
$(-\Delta_x+\nabla U\cdot\nabla)v_f=f-\mathbb E_{\mu_\rho}f$
has a mean-zero weak solution by the Brascamp--Lieb inequality.
Indeed the inequality passes from smooth strongly convex
potentials to $U$ by mollification, preserving the Hessian lower
bound. Local $W^{2,2}$ regularity for the Laplacian with
locally square integrable right side \cite[Section~6.3]{st:Evans}
and weak differentiation of the locally Lipschitz drift give
an equation for
$Z_f=\nabla v_f$ with form $\mathcal B$ on compactly supported
tests. Testing with $\chi^2 Z_f$ for a smooth cutoff on a ball
of radius $2R$ equal to one up to radius $R$, the cross term
is bounded by half the cutoff Dirichlet integral and
$CR^{-2}\mathbb E_{\mu_\rho}|Z_f|^2$. This gives the global
Sobolev bound, since $Z_f$ is already square integrable.
Approximation yields the first identity in \eqref{st:HS}, and
testing the scalar equation with $h$ gives the second.

Taking $f=v\cdot x$ in \eqref{st:HS} proves \eqref{st:linear}.
Differentiating the centered log integral twice, or taking
the Schur complement of its tilt Hessian, gives
\[
 -D^2P_{m,\rho}[q,q]=
 \mathbb E_{\mu_\rho}\sum_e\varphi_\rho''(g_e)q_e^2
 -\min_\ell\operatorname{Var}_{\mu_\rho}
      \left(\sum_e\varphi_\rho'(g_e)q_e-\ell\cdot x\right).
\]
For the minimizing $\ell$, denote the expression in parentheses
by $f$. It is uncorrelated with $x$, so \eqref{st:HS} gives
$\mathbb E_{\mu_\rho}Z_f=0$. For every centered field $Z$ the
mixed term of \eqref{st:form} is
$-2\mathbb E_{\mu_\rho} Z\cdot\nabla f=-2\mathcal B(Z,Z_f)$.
Completing the square and using
$\mathcal B(Z_f,Z_f)=\operatorname{Var}_{\mu_\rho}(f)$ proves
\eqref{st:second}.
\end{proof}

Suppose $\mathcal A_\rho(Z_\rho,q)$ stays bounded as
$\rho\downarrow0$ at fixed $m>0,n$. Along a subsequence
realizing the lower limit, the fields converge weakly in
$W^{1,2}$ on bounded portions of $K$ to $Z$. The following
trace condition applies to the $F_e$ that are facets.
\begin{align}
 \mathbb E_\mu Z&=\lim_{\rho\downarrow0}\mathbb E_{\mu_\rho}Z_\rho,
       &L_eZ&=q_e\quad\text{on }F_e,\label{st:boundary}\\
 \mathbb E_\mu(\|\nabla Z\|_{\mathrm{HS}}^2+Z\cdot HZ)
       &\le\liminf_{\rho\downarrow0}\mathcal A_\rho(Z_\rho,q).
                                                  \label{st:limit}
\end{align}
Indeed $H>0$ for fixed parameters, and the densities converge
uniformly on compact subsets of $K$ to a strictly positive
density. Weak lower semicontinuity and exhaustion give
\eqref{st:limit}. Uniform second moments of the fields, tightness
of the laws and vanishing probability outside $K$ give convergence
of means. To verify the trace, take any compact portion of the
relative interior of a facet. On its exterior normal strip
$-\rho\le g_e\le0$ the densities have a uniform positive lower
bound for small $\rho$. For $f=L_eZ_\rho-q_e$ the one-dimensional
trace estimate bounds its squared trace integral by a constant
times
\[
 \rho^{-1}\int_{\rm strip}|f|^2\,dx+
             \rho\int_{\rm strip}|\nabla f|^2\,dx=O(\rho)
\]
by \eqref{st:form}. Weak continuity of the trace from inside $K$
proves \eqref{st:boundary}.

\subsection{The covariance bound and lower stiffness}

Let $\Gamma=\|\operatorname{Cov}_\mu(x)\|_{\rm op}$. For the
log-concave law on $K$ the dimension-independent Poincar\'e
theorem of Song and Zhang and of Bizeul, Klartag and Lehec
\cite{st:SZ,st:BKL} gives
\begin{equation}\label{st:kls}
 \operatorname{Var}_\mu f
           \le C_{\rm KLS}\Gamma\,\mathbb E_\mu|\nabla f|^2 .
\end{equation}
This is Theorem~1.1 and (6) of \cite{st:BKL}, which allow
a convex potential taking the value $+\infty$ off $K$.
Cutoff, extension from bounded polyhedral patches and smoothing
give the Sobolev version.
For a field satisfying \eqref{st:boundary} take $f=L_eZ-q_e$.
The identity
\[
 \mu(A_e)\mathbb E_\mu f=\int_{A_e}f\,d\mu+
               \int_{K\setminus A_e}(f-\mathbb E_\mu f)\,d\mu
\]
and Lemma~\ref{st:trace} imply, for $0<\epsilon<1/2$,
\begin{equation}\label{st:split}
 |L_e\mathbb E_\mu Z-q_e|^2\le
 (C_\epsilon+8\epsilon C_{\rm KLS}\Gamma)
                       \mathbb E_\mu|\nabla(L_e Z)|^2 .
\end{equation}

Take $v$ a unit eigenvector for $\Gamma$ and let $Z$ be the
limit field in \eqref{st:linear}. Then $\mathbb E_\mu Z=\Gamma v$,
and \eqref{st:limit} has right side $\Gamma$. Sum \eqref{st:split}
with $q=0$ over all edges, add the quadratic form of $H$ on the
mean, and use Jensen's inequality and \eqref{st:decomp}. We obtain
\[
 \Gamma^2\le(1+C_\epsilon+8\epsilon C_{\rm KLS}\Gamma)\Gamma .
\]
Fix $\epsilon$ so that $8\epsilon C_{\rm KLS}<1/2$. This yields
$\Gamma\le C$ for all sufficiently large $n$. For the remaining
finite set of sizes the line sums bound all gaps and hence the
nontranslation part of $x$ uniformly by \eqref{st:rigid}. The
translation component in $x$ coordinates has identity covariance.
Thus \eqref{st:kls} proves \eqref{st:poincare} throughout.

For the minimizing fields in \eqref{st:second}, the limit has
zero mean. Summing \eqref{st:split} now gives
\[
 \sum_e q_e^2\le C\mathbb E_\mu\|\nabla Z\|_{\mathrm{HS}}^2
                      \le -C D^2P_m(s)[q,q] ,
\]
which proves the lower bound in \eqref{st:hessian}.

\subsection{Upper stiffness}

To construct a competitor in \eqref{st:second}, divide the
displacement between the endpoints of each edge according to the
slack in their other gaps. A singularity then requires three
small gaps.

For distinct $e,f,h$ and $\rho\le v\le1$ we have
\begin{equation}\label{st:triple}
            \mu_\rho(g_e,g_f,g_h\le v)\le C v^3
\end{equation}
for all sufficiently small $\rho$ at fixed $m,n,s$. The constant
in \eqref{st:triple} is uniform. Indeed $Z_{m,\rho}$ is log
concave in the offsets, and at the soft optimizing tilt its
logarithmic offset derivatives are at most $2/\alpha$ for
small $\rho$ by Lemma~\ref{st:soft}. Use the three orthogonal
coordinates from the box argument before \eqref{st:path},
choosing signs from the Gaussian log weight alone. Relax all
incident offsets by five. Throughout the unit box each affected
gap is now at least one larger than its original value. Thus the old soft weight at the starting point is at
most the integral of the relaxed weight over the box times
\[
 e^{3/2}\prod_{j\in\{e,f,h\}}
       \exp\{-\varphi_\rho(g_j)+\varphi_\rho(g_j+1)\}.
\]
Enlarge the box integral to the whole three-coordinate fiber
and integrate the starting point in the three gap coordinates.
Each factor contributes at most
\[
 \int_{-\infty}^v
     e^{-\varphi_\rho(z)+\varphi_\rho(z+1)}\,dz
 \le v+C\rho+\rho^2 e^{-1/(2\rho^2)}\le Cv,
\]
by splitting at $-1$ and zero. The change of variables has
bounded Jacobian, and the relaxation costs a bounded factor at
the original tilt by log concavity. This proves \eqref{st:triple}.

For $e=ij$ and $k=i,j$ let
\[
 d_k^e=\min(1,\min_{f\ni k,\ f\ne e}(g_f)_+),
 \qquad d=\max(d_i^e,d_j^e),\qquad
 \lambda_k=\frac{d_k^e}{d_i^e+d_j^e}\quad(d>0).
\]
Let $\chi$ be a Lipschitz cutoff equal to one for arguments
at most zero and zero for arguments at least one. Let $\theta$
be a Lipschitz cutoff equal to zero up to one and one from two
onwards. Both take values in $[0,1]$. Define a field in the
original displacement space by
\[
 Y_i^e=-\lambda_i n_e\theta(d/\rho)\chi(g_e/d),\qquad
 Y_j^e= \lambda_j n_e\theta(d/\rho)\chi(g_e/d),
\]
with zero at other sites and zero field for $d=0$. For $f\ne e$
with $g_f<0$, every shared endpoint has zero weight, so
$B_fY^e=0$. For $g_e<0$, $B_eY^e=1$ unless $d<2\rho$.
This exception together with $g_e<0$ has probability $O(\rho^3)$
by \eqref{st:triple} and the bounded degree.

Differentiating with respect to $x$ gives
$\|\nabla Y^e\|_{\mathrm{HS}}\le C/d$ on its derivative support,
where $d\ge\rho$ and $g_e\le d$, by $\|L_f\|\le1$.
In a band $\rho\le v\le d<2v\le 1/2$, this support has
probability at most $Cv^3$ by \eqref{st:triple}, using one
other edge at each endpoint. These two other edges are distinct
since the graph is simple. Summing the dyadic bands starting
at $v=\rho$ and using the direct bound on $d\ge1/4$ gives
\[
 \mathbb E_{\mu_\rho}\|\nabla Y^e\|_{\mathrm{HS}}^p\le C_p
                    \qquad(2\le p<3).
\]
Center $Y^e$ by subtracting, at each of its two sites $k$,
\[
  d_k^+\frac{\mathbb E_{\mu_\rho}Y_k^e}{\mathbb E_{\mu_\rho}d_k^+},
  \qquad d_k^+=\min(1,\min_{f\ni k}(g_f)_+).
\]
The denominator stays uniformly positive by convergence and the
one-gap estimate. This correction has bounded derivative and
vanishes at endpoints of negative gaps.

Denote the centered fields by $\widehat Y^e$ and take
$Z=M^{1/2}\sum_e q_e\widehat Y^e$ in \eqref{st:second}.
As $\|M\|\le C$, $H\le I$ and at most 240 summands meet
at any site before multiplication, the first two terms of
\eqref{st:form} have sum at most $C\sum_e q_e^2$.
The penalty term is bounded by
$C\rho^{-2}\rho^3\sum_e q_e^2$. Letting $\rho\downarrow0$
proves the upper bound in \eqref{st:hessian}.

Finally let $m\downarrow0$ at fixed $n$. After removing the
independent translation factor, constant in $s$, the line sums
and \eqref{st:rigid} bound the domain locally uniformly in $s$.
One may thus insert a fixed compactly supported cutoff equal
to one on these domains. All row ranks persist on the mean-zero
space since the rows annihilate translations. The slicing and
centering arguments of Lemma~\ref{st:soft} now give convergence
through two derivatives, and \eqref{st:poincare} passes to
functions on this space by uniform convergence of the restricted
densities on the fixed domain. This proves Theorem~\ref{st:main}.

\subsection{Localization on the fixed contact graph}

\begin{corollary}\label{st:local}
Under the conditions of Theorem~\ref{st:main}, let $\bar u$
be the average displacement. Uniformly in $m,n,i$,
\[
       \mathbb E_\mu |u_i-\bar u|^2\le C,\qquad
       \mu(|u_i-\bar u|>v)\le C e^{-cv}\quad(v\ge0).
\]
\end{corollary}

\begin{proof}
For each component of $u_i-\bar u$, \eqref{st:poincare}
and \eqref{st:rigid} bound the variance by a constant times
the diagonal of the inverse graph Laplacian on functions of
mean zero. In primitive lattice coordinates this diagonal is
at most
\[
  C n^{-8}\sum_{\substack{k\in\mathbb Z^8\cap[-n/2,n/2)^8\\k\ne0}}
                \frac{n^2}{|k|^2}\le C .
\]
The symbol bound follows from the spanning property of the
roots and their generation of $E_8$. Each scalar variable is
centered and log concave. Its two one-sided tail functions are
log concave by Pr\'ekopa's theorem. At $-2$ and $2$ times a
common upper bound on the standard deviation, the upper tail
is at least $3/4$ and at most $1/4$, respectively. Extrapolating
by log concavity gives the exponential bound, also for the
negative variable. A union bound over components concludes.
\end{proof}

\section{Differentiating the massive linearized crystal}
\label{he:regularitysection}

We need estimates for individual derivatives uniform in the
volume. Distinct offset derivatives prescribe a contact surface.
We will show that every set of at most nine rows is independent,
so eight prescribed equalities leave each additional equality
null on that surface. A local integration by parts removes repeated
indices. This argument for linear contacts and its extension to
curved walls follow the approach of \cite{disk}.

Let $G=(V,E)$ be a finite subgraph of the nearest-neighbor graph
of $E_8$, or of its quotient by translations of shortest nonzero
length greater than $9\sqrt 2$. All vertices are free.
Orient an edge $e=xy$ once and set $d_e=(y-x)/\sqrt 2$
in lattice coordinates. Let $n_e\in\mathbb R^8$, with length
allowed to vary, and put
\[
 A_e u=n_e\cdot (u_y-u_x),\qquad g_e(u)=s_e+A_eu,
 \qquad P(s)=\{u\in(\mathbb R^8)^V:g_e(u)\ge0\ \forall e\}.
\]
We often suppress $n=(n_e)_{e\in E}$ in the notation.
Assume that on every connected set of at most nine edges there is
a common rotation $Q$ with $|n_e-Qd_e|<\eta$ on that set.
The constant $\eta>0$ will be absolute. In particular this condition
is open. For $s_e>0$, $\sigma\ge1$ and $b\in(\mathbb R^8)^V$, define
\begin{equation}\label{he:partition}
 \begin{aligned}
 W_b(u)&=\exp\{-|u|^2/(2\sigma^2)+b\cdot u\},&
 Z(s,b)&=\int_{P(s)}W_b(u)\,du,\\
 L(s,b)&=\log Z(s,b),&
 \psi(s)&=\inf_b L(s,b).
 \end{aligned}
\end{equation}
Unless specified, constants below are uniform for $s_e\ge a>0$
and may depend on $a$. We use $\mathbb E_{s,b}$ for expectation under
the normalized integral and $b(s)$ for the tilt making
$\mathbb E_{s,b}u=0$.

\begin{proposition}\label{he:regular}
For sufficiently small absolute $\eta$, the functions $Z,L$ are
$C^8$ jointly in the scalar entries of $s,b,n$.
The centered tilt exists uniquely, is $C^7$ in $s,n$, and
$\psi$ is $C^8$. For every list $I$ of from one to eight scalar
indices, with repetitions allowed, let $k(I)$ count its entries from
$b,n$. Then
\begin{equation}\label{he:derivatives}
 \left.\left(\frac{|\partial_I Z|}{Z}+|\partial_I L|\right)
                   \right|_{b=b(s)}\le C_a\sigma^{k(I)} .
\end{equation}
The derivatives here are taken before substituting the centered tilt.
In particular the constants in this bound do not depend on
$|V|$, even for repeated offset derivatives.
\end{proposition}

\begin{proof}
\emph{Independence of nine contact rows.}
First take $n_e=d_e$. If a collection of at most nine rows were
dependent, choose a connected component of the graph of the
nonzero coefficients in a dependence. It lifts to the lattice,
since every simple cycle has length at most $9\sqrt2$. At every
vertex the incident edge vectors have a linear dependence with
all coefficients nonzero, by equilibrium. The vertices cannot be
collinear, since there would be an endpoint of degree one.
Let $P$ be their convex hull.

For each extreme vertex $v$ let $d$ be its degree in this component
and $p_v$ the probability that a standard Gaussian linear
functional is maximized at $v$ on $P$. We claim that
\begin{equation}\label{he:solid}
                         p_v\le d/18
\end{equation}
with strict inequality for $d>3$. At an extreme vertex there
are no opposite incident directions and hence $d\ge3$.
Inner products of distinct outgoing unit directions belong
to $\{-1/2,0,1/2\}$ by lattice integrality. The probabilities
that two, or three, projections of a standard Gaussian on
unit directions are all nonpositive are respectively
\[
 \frac14+\frac{\arcsin c_{12}}{2\pi},\qquad
 \frac18+\frac{1}{4\pi}\sum_{1\le i<j\le3}\arcsin c_{ij},
\]
where $c_{ij}$ are the inner products. The two-direction formula
follows by uniform angle in the plane. The three-direction formula
follows on expanding the three sign indicators, since odd products
of signs have expectation zero. Both bounds apply also when the
directions span only a plane.

For $d=3$ the directions span a plane by the dependence. They
lie in an open semicircle, with mutual angles at least $60^\circ$.
The outermost two therefore make an angle of $120^\circ$, giving
$p_v\le1/6$. For $d=4$ an obtuse pair suffices for the same bound.
Otherwise an orthogonal pair is present, since a Gram matrix with
all off-diagonal entries $1/2$ is nonsingular. Taking this pair
and any third direction gives $p_v\le 5/24<4/18$. For $d\ge5$
any three give $p_v\le1/4<d/18$. This proves \eqref{he:solid}.

The probabilities sum to one and the sum of all degrees is at
most eighteen. Thus there are exactly six vertices, all extreme,
all of degree three and all attaining equality. In the linear
span of $P-P$ the normal cone at any vertex is then exactly
the intersection of the two half-spaces given by its outermost
incident directions. Indeed both are closed full-dimensional
cones, one included in the other with the same Gaussian measure.
A normal cone in this span contains no line, hence the span has
dimension two. The polygon has interior angles $120^\circ$ at all
vertices and its two extreme incident directions follow the sides.
Since all vertices are extreme, those edges join consecutive
vertices. Thus this is a regular hexagon of side $\sqrt2$.
A third edge of that length is impossible.

For $1\le r\le9$ ideal rows, $2A_S A_S^t$ is integral and
$\operatorname{tr}(A_S A_S^t)=2r$. Hence the smallest squared
singular value of $A_S$ is at least
$2^{-r}(2r)^{1-r}$ by the determinant bound. Disconnected
components use disjoint columns, so one can rotate each separately.
Changing each direction by at most $\eta$ then changes the
operator by at most $\sqrt{2r}\eta$ in norm. Consequently for
sufficiently small $\eta$ the matrix of any set $S$ of at most
nine contact rows has a right inverse
\[
                   V_S=A_S^t(A_S A_S^t)^{-1}
\]
of uniformly bounded norm supported on the incident vertices.

\paragraph{Distinct and repeated derivatives.} For a polynomial $p$
in the vertex coordinates, let
\[
 J_p=\int_{P(s)}p(u)W_b(u)\,du.
\]
We start with derivatives in the sense of distributions in the
parameters. For $S$ a set of distinct edges of cardinality at most
eight, $\partial_S$ denotes the product of their offset derivatives.
The coarea formula \cite{he:EG} gives
\begin{equation}\label{he:coarea}
 \partial_S J_p =
 \frac{1}{\sqrt{\det(A_S A_S^t)}}\!
 \int_{A_S u=-s_S} p(u)W_b(u)
        \prod_{f\notin S}\mathbf 1_{\{g_f(u)\ge0\}}
        \,d\mathcal H^{8|V|-|S|}(u).
\end{equation}
For this formula $p$ is held fixed. The formula follows also by first
integrating the offset variables against a smooth compactly supported
test function. The integral in \eqref{he:coarea} is continuous in all
parameters. Locally choose a smoothly varying orthonormal basis for
$\ker A_S$ and base point $-V_Ss_S$ on the affine integration plane.
Each additional row is independent of the rows in $S$, so its equality
set is null on the plane. Gaussian domination and almost everywhere
convergence now give continuity.

At first order a derivative in $b_{x,i}$ replaces $p$ by $u_{x,i}p$,
and a derivative in $n_{e,i}$ replaces $J_p$ by
$\partial_{s_e}J_{(u_{y,i}-u_{x,i})p}$. These identities are
distributional identities, as is seen by changing variables from the
offsets $s$ to $s+Au$ in test integrals. Mixed derivatives therefore
reduce to offset derivatives of moments. To handle a repeated offset
index $e$ in a multiset $I'$ with support $S$, choose
$v=V_S\mathbf e_e$, where $\mathbf e_e$ is the corresponding unit
coordinate vector. Integration by parts in $u$ along $v$ gives
\begin{equation}\label{he:ibp}
 \partial_{s_e}J_p
  =J_{(\sigma^{-2}v\cdot u-b\cdot v)p-\partial_v p}
       -\sum_{f\notin S}(A_fv)\partial_{s_f}J_p .
\end{equation}
Here $\partial_v p$ is a directional derivative in $u$.
The identity follows by translation of $u$ in the test integral,
so no boundary smoothness is required. Apply the other offset
derivatives of $I'$ to this identity. In the first term the order
has decreased, while in each summand of the second term the order
is unchanged and the support has increased by one. Only a bounded
number of edges can occur because $v$ is supported on the endpoints
of $S$. Iterating ends in \eqref{he:coarea} with at most eight
distinct indices. This proves that all distributional derivatives
through order eight have continuous representatives, hence classical
$C^8$ regularity. The number of terms in this reduction is bounded
independently of the graph.

The ball about zero of some positive radius lies in $P(s)$. Integrating
on this ball proves that $L$ is coercive in $b$, and
$L_{bb}=\operatorname{Cov}_{s,b}(u)$ is positive definite by the same
interior property. This proves existence and uniqueness of the
minimizer. The implicit function theorem and the envelope identity
$D\psi=(D_{s,n} L)(s,b(s))$ prove the asserted differentiability.

\paragraph{Uniform bounds for the slice integrals.}
For fixed $n$,
completing the square and applying Pr\'ekopa's theorem \cite{st:Prekopa} gives joint
concavity in $(s,b)$ of
\[
                   L(s,b)-\tfrac12\sigma^2|b|^2 .
\]
Indeed after the translation the constraints depend affinely on
$(s,b)$ and the weight is a centered Gaussian. In particular each
linear form $v\cdot u$ centered at its mean is subgaussian with
variance proxy $\sigma^2|v|^2$ under every tilted law, by the tangent
inequality in $b$. At $b=b(s)$ put $p_e^*=\partial_{s_e}L(s,b)$. The
survival-function argument of Section~\ref{st:sec} uses
only log concavity in the offsets and $\mathbb E g_e=s_e$.
Thus we again have
\begin{equation}\label{he:pressure}
 0\le p_e^*\le 1/s_e,\qquad b=-\sum_e p_e^* A_e^t,\qquad
                           \max_x |b_x|\le C_a .
\end{equation}
The middle identity follows by translating $u$, or equivalently
by integration by parts with $p=1$ in \eqref{he:ibp}.

Consider first a nonempty $S$ in \eqref{he:coarea}. Let $D$ consist of
its endpoints and enlarge the offsets of all edges incident to $D$ by
a fixed constant $C_0$ large enough that
\[
 u\longmapsto y=u+V_S z,\qquad z\in[0,1]^S,
\]
maps the feasible part of the integration plane times the cube into
$P(s')$ for the enlarged offsets $s'$. This map is injective since
$z=s_S+A_S y$, and its volume element equals the surface measure
times $dz$ divided by $\sqrt{\det(A_S A_S^t)}$.
By \eqref{he:pressure} and concavity,
$Z(s',b)/Z(s,b)\le C_a$ at the old tilt. The old centered law is
the restriction of this enlarged law to an event of probability
at least $1/C_a$. Its mean zero and the subgaussian bound imply
$|\mathbb E_{s',b}u|\le C_a\sigma$ in Euclidean norm. Indeed condition
a centered scalar linear form of unit coefficient norm on the event
and apply Cauchy--Schwarz to bound the change in its expectation.
Moreover
\[
 W_b(u)\le C_a W_b(y)
          \exp\left(C\sigma^{-2}\sum_{x\in D}|y_x|\right).
\]
Consequently the right side of \eqref{he:coarea} with the absolute
value of a product of $m$ coordinates of $u/\sigma$ in place of $p$
is at most $C_{a,m}Z(s,b)$. This follows by integrating over the cube
and using H\"older's inequality and the subgaussian bounds on the
finitely many coordinates involved. The same estimate for $S$ empty
follows directly.

Each $b$ or $n$ derivative introduced at most one coordinate factor
before reduction. In \eqref{he:ibp} each new coordinate factor has
coefficient $O(\sigma^{-2})$, and the other coefficients are bounded
by \eqref{he:pressure}. Thus the preceding moment bounds give
\eqref{he:derivatives} for $Z$. The product rule for derivatives of
$\log Z$ proves the remaining bound.
\end{proof}

\begin{lemma}\label{he:covariance}
The covariance $\Sigma=L_{bb}(s,b(s))$ satisfies
$c_a I\le\Sigma\le\sigma^2 I$.
\end{lemma}

\begin{proof}
The upper bound was just proved. The lower bound follows from
the first part of Proposition~\ref{lh:main} below, whose proof is
independent of this lemma. Indeed the row lengths and the smallest
singular values for pairs are bounded below, and the graph has
degree at most 240.
\end{proof}

The restriction to free vertices in Proposition~\ref{he:regular}
matters. With two opposite fixed neighbors the two rows acting
on the same free vertex can be dependent.

\section{Locality for a massive linear contact law}\label{lh:sec}

Changing a wall affects the centered law both directly and
through the centering tilt, whose derivative involves the inverse
covariance. For the first effect we need a spatial cutoff commuting
with the large Hessians of smooth wall penalties. We construct
it by averaging over random components of nearly closed contacts.
A related averaging bounds the inverse covariance.

Take a finite loopless graph of bounded degree with free vertices $V$ and
possibly additional pinned vertices. Set $u_x\in\mathbb R^8$ on $V$
and $u_x=0$ on the pins. For each edge with a free endpoint write
\[
 A_e u=n_e\cdot(u_y-u_x),\qquad g_e=s_e+A_eu,\qquad
 K(s)=\{u:g_e\ge0\ \forall e\}.
\]
Here $|n_e|=1$ and $s_e\ge a>0$. No upper bound on the offsets
is needed.
Assume each pair of distinct rows is independent with smaller
singular value bounded below uniformly. We will use this condition
in the wall derivatives and their estimates. It holds on simple
graphs without pins, since two rows sharing a vertex have squared
lengths two and mutual inner product at most one in absolute value.
Put $\sigma\ge1$ and
\[
 Z(s,b)=\int_{K(s)} e^{-|u|^2/(2\sigma^2)+b\cdot u}\,du,\qquad
 L=\log Z,\qquad \psi(s)=\min_b L(s,b).
\]
The minimizer $b(s)$ exists uniquely since $K(s)$ contains
a neighborhood of zero, giving coercivity and strict convexity.
Use $\mu$ for the optimally tilted probability law with mean zero,
and $\Sigma$ for its covariance. Use distances in a fixed
ambient metric in which every edge has length at most one.
In particular omitted edges and pins may enter the distance.
Constants depend on $a$, the degree and where relevant the pair
bound. Local comparisons use the same $\sigma$ and the same
ambient distances on the common ball.

\begin{proposition}\label{lh:main}
The centered law has the following uniform estimates.
\begin{enumerate}
\item Writing $p_e=\partial_{s_e}\psi$, one has
\[
 0\le p_e\le a^{-1},\qquad |b_x|\le C,\qquad
 0\le\Sigma^{-1}-\sigma^{-2}I\le C\nabla^*\nabla ,
 \qquad \|\nabla v\|^2=\sum_{xy}|v_x-v_y|^2 .
\]
The last gradient uses all the edges of the law, with $v=0$ at
pins.
\item Suppose a ball of radius $D$ about a set $S$ of bounded
cardinality has at most $C(1+D)^8$ vertices, counting pins.
Constants in this and the next part can depend on that $C$ and
the cardinality bound. If $f$ is Lipschitz
on the variables of $S$ and $q$ is Lipschitz on the variables off
that ball, then for any positive integer $k$,
\[
 |\operatorname{Cov}(f,q)|\le C_k\sigma^{C k+C}
   (1+D)^{-k}\operatorname{Lip}(f)\operatorname{Lip}(q).
\]
The Lipschitz constants use the Euclidean norm. The same decay
holds for the operator norm of the corresponding off-diagonal block
of $\Sigma^{-1}$.
\item If the induced systems on such a ball agree, including pins,
rows and offsets, then the differences of $p_e$ for edges
in $S$, $b_x$ for $x\in S$, and expectations of fixed-degree
polynomials on $S$ with bounded coefficients are bounded by
$C_k\sigma^{C k+C}(1+D)^{-k}$. This also holds for the local
block of $\Sigma^{-1}$. Outside the ball the systems need only
obey the initial degree, row and slack hypotheses.
\end{enumerate}
In both decay statements one may replace
$C_k\sigma^{Ck+C}(1+D)^{-k}$ by
\begin{equation}\label{lh:rate}
 \mathfrak e(D;\sigma)=P(\sigma)\exp\{-cD^{1/5}/P(\sigma)\},
\end{equation}
where $P$ is a fixed positive polynomial. We allow $P,c$ to
change. This form absorbs fixed powers of $1+D$ and $\sigma$
and is preserved by taking a fixed positive power. In particular
the coefficient of $k$ in the exponent of $\sigma$ can be chosen
independent of $k$, using $e^{-w}\le C_j w^{-j}$ with $j=5k$.
\end{proposition}

The same conclusions hold when $\nu\le|n_e|\le\nu^{-1}$ for a
fixed $\nu>0$, with constants also depending on $\nu$. Indeed
divide each inequality by $|n_e|$. This preserves the law, gives
offsets at least $a\nu$, and multiplies an offset derivative of the
normalized-row formula by $|n_e|^{-1}$ when returning to the original
offset. The pair bound changes by at most fixed factors.

\subsection{Small gaps and tangential test fields}

The slicing, survival and translation arguments leading to
\eqref{st:relax} use only pair independence, log concavity and
the centering of the free vertices. Thus
$p_e\in[0,1/s_e]$, $b=-\sum_e p_e A_e^*$, $|b_x|\le C$ and
at this same tilt
\begin{equation}\label{lh:relax}
 \frac{Z(s+r,b)}{Z(s,b)}\le \exp\left(a^{-1}\sum_e r_e\right)
 \qquad(r\ge0).
\end{equation}
As in Section~\ref{he:regularitysection}, completing the square
gives $\Sigma\le\sigma^2 I$ and subgaussian bounds of scale
$\sigma$ about the mean for every unit linear form at every tilt.

\begin{lemma}\label{lh:sparse}
For $0<\epsilon<1$ and any $k$ distinct specified edges,
\[
 \mu\{g_e\le\epsilon\text{ at all the specified edges}\}
       \le C^k \epsilon^{c k}.
\]
Consequently for any $M<\infty$, choosing $\epsilon>0$ small enough,
the component $C_x$ of $x$ formed by edges with $g_e\le2\epsilon$
satisfies $\mu\{|C_x|\ge l\}\le C_M e^{-M l}$.
\end{lemma}

\begin{proof}
Greedy selection gives $r\ge ck$ vertex-disjoint edges.
Choose one scalar coordinate parallel to the edge at one free
endpoint of each of them. The map to those $r$ gaps on the
resulting fiber has absolute determinant one. The unit-box proof
of \eqref{st:path} applies with \eqref{lh:relax}, giving
$(C\epsilon)^r$. A component of size at least $l$ at $x$
contains a tree of $l$ sites rooted there. There are at most
$C^l$ such trees by depth-first traversal, so choosing $\epsilon$
small gives the asserted tail.
\end{proof}

Fix such an $\epsilon$ with a sufficiently large $M$. Independently
retain edges, given $u$, with probabilities $\pi(g_e)$, where the
smooth function $\pi$ equals one on $(-\infty,\epsilon]$ and zero
on $[2\epsilon,\infty)$, and lies in $[0,1]$. For a deterministic
vector $v$ on the free vertices let $P$ average $v$ over each
retained component, setting the result to zero on components
containing a pin. Put $H_v(u)=\mathbb E_{\mathrm{ret}}Pv$.
This is a smooth bounded field tangent to every face of $K(s)$.
There is a constant independent of $\sigma$ such that
\begin{equation}\label{lh:test}
 \mathbb E\big(|H_v-v|^2+\|\partial_u H_v\|_{\mathrm{HS}}^2\big)
       \le C\|\nabla v\|^2 .
\end{equation}
Indeed the deviation at $x$ is bounded by the sum of $|\nabla_e v|$
over edges of $C_x$, using a path to a pin if necessary. For a
derivative, differentiate one retention probability at a time.
The difference between the two averages with this edge present
and absent vanishes unless the edge is within $C_x$ and is at most
twice the same sum of differences. Thus the squared gradient in
all variables at $x$ is bounded by
$C|C_x|^3\sum_{e\subset C_x}|\nabla_e v|^2$. Summing first over
vertices of each component and then taking expectations proves
\eqref{lh:test} by Lemma~\ref{lh:sparse}.

The symmetric operator $Bv=\mathbb E H_v$ satisfies
$\tfrac12 I\le B\le I$ by choosing $\epsilon$ small, since $P$ is
an orthogonal projection. Indeed
$\|(I-P)v\|^2$ is at most the sum of $|v_i|^2$ over nonsingleton
components, and each site belongs to one with probability at
most $C\epsilon^c$. For any desired mean $w$, set $v=B^{-1}w$.
Then
\[
 \|v-w\|\le 2\|(I-B)w\|\le C\|\nabla w\|,\qquad
 \|\nabla v\|\le C\|\nabla w\|.
\]
For $H=H_v$ and
$\delta H=(\sigma^{-2}u-b)\cdot H-\operatorname{div}H$,
Gaussian integration by parts on the polytope gives
\[
 \mathbb E\delta H=0,\quad \mathbb E u\,\delta H=w,\qquad
 \mathbb E(\delta H)^2=
      \sigma^{-2}\mathbb E|H|^2+
      \mathbb E\operatorname{tr}((\partial_u H)^2).
\]
In the last identity one first differentiates $\delta H$ along $H$
and then integrates by parts once more. The additional boundary
term on a flat face of normal $n$ vanishes because
$H\cdot\nabla(n\cdot H)=0$ there. Gaussian tails justify exhaustion
at infinity. Since $\mathbb E H=w$, \eqref{lh:test} also implies
$\mathbb E|H|^2=|w|^2+\mathbb E|H-w|^2
\le |w|^2+C\|\nabla w\|^2$. Projecting $\delta H$ onto the
linear forms in $u$ gives
\[
 w\cdot\Sigma^{-1}w\le\mathbb E(\delta H)^2
       \le\sigma^{-2}|w|^2+C\|\nabla w\|^2 .
\]
This proves the first part of Proposition~\ref{lh:main}.

\subsection{A cutoff that commutes with the contact Hessian}

Replace each hard wall temporarily by a penalty $N\phi(g_e)$
where $\phi$ is smooth convex, vanishes on $[0,\infty)$, is positive
on $(-\infty,0)$ and has bounded second derivative. Keep $b$ fixed.
Let $W$ denote the full negative log density including these penalties.
Use $\mu_N$ for the normalized measure and
$\mathcal L=-\Delta_u+\partial W\cdot\partial_u$.
For smooth Lipschitz $f$ set
\[
 h=(\mathcal L+W'')^{-1}\partial f .
\]
Then
\begin{equation}\label{lh:HS}
 \operatorname{Cov}_{\mu_N}(f,q)=\mathbb E_N h\cdot\partial q,
 \qquad |h(u)|\le \sigma^2\operatorname{Lip}(f)\quad\mu_N\text{-a.e.}
\end{equation}
The covariance identity is the Helffer--Sj\"ostrand formula
\cite{st:Johnsen}, as in \eqref{st:HS}. Here the smooth potential
has uniformly positive Hessian, bounded for each fixed $N$.
For the pointwise estimate put
$A=\sigma^2\operatorname{Lip}(f)$ and test the form equation
with $Z=(1-A/|h|)_+h$, zero at $h=0$. This is a Lipschitz
function of $h$ whose derivative is positive semidefinite,
so $\partial h:\partial Z\ge0$. Since $W''\ge\sigma^{-2}I$,
\[
 \sigma^{-2}\mathbb E_N |h||Z|
     \le\operatorname{Lip}(f)\mathbb E_N|Z|.
\]
Thus $\mathbb E_N(|h|-A)_+^2=0$. Approximation gives the same
conclusion for Lipschitz $f$.

Take a deterministic cutoff $\eta_x\in[0,1]$ of Lipschitz constant
$1/H$ in graph distance, including on the pins. This time let
$\chi_x(u)$ be the conditional expected average of $\eta$ over
the retained component, treating pins just like ordinary vertices.
Thus $\chi_x=\chi_y$ whenever $g_{xy}\le0$. Multiplication by
$\chi$ commutes exactly with $W''$ since each nonzero penalization
Hessian is supported on such a pair. From the same one-edge
differentiation as in \eqref{lh:test},
\begin{equation}\label{lh:cut}
 |\partial_u\chi_x|\le C|C_x|^2/H .
\end{equation}
This derivative vanishes if $\eta$ is constant throughout $C_x$.
Testing the resolvent by $\chi^2h$ and completing squares yields
\begin{equation}\label{lh:agmon}
 \sigma^{-2}\mathbb E_N|\chi h|^2\le
 \mathbb E_N\langle\chi^2h,\partial f\rangle+
 \mathbb E_N\sum_x |\partial_u\chi_x|^2 |h_x|^2 .
\end{equation}
The inequality discards only nonnegative terms, including
$\mathbb E_N\|\partial_u(\chi h)\|_{\mathrm{HS}}^2$.

Normalize $\operatorname{Lip}(f)\le1$. Write $B_t$ for the ball
about $S$ of radius $t$. Set
\[
 T(t)=\limsup_{N\to\infty}\mathbb E_N\sum_{x\notin B_t}|h_x|^2 .
\]
For $H\ge1$ and $r+3H\le D$, let $\eta$ vanish through $B_{r+H}$
and equal one off $B_{r+2H}$, interpolating linearly. On the event
that every near-contact component meeting $B_{r+2H}$ has size at
most $l\le H$, the cutoff $\chi$ vanishes on $S$, equals one off
$B_{r+3H}$, and its derivative is zero on $B_r$. In estimating the
exceptional terms in \eqref{lh:agmon}, use the pointwise bound
\eqref{lh:HS} and the maximum of $|C_x|^4$ over $x\in B_{r+2H}$
for the nonconstant components. For each fixed finite graph,
$\mu_N$ converges in total variation to $\mu$, so Lemma~\ref{lh:sparse}
bounds these exceptional terms in the limit. We obtain
\begin{equation}\label{lh:iterate}
 T(r+3H)\le C\sigma^2 l^4 H^{-2}T(r)+
 C\sigma^6(1+D)^8 e^{-c l}.
\end{equation}
We record the iteration explicitly because we will use it also
for curved walls. Suppose $T(0)\le A$, $A\ge1$, and the right
side in this recursion is bounded by
\[
 A l^4 H^{-2} T(r)+A V_0 e^{-cl},\qquad V_0\ge1.
\]
Assume also $T$ is nonincreasing. Then
\begin{equation}\label{lh:stretch}
 T(D)\le C A V_0 \exp(-c' D^{1/4}/\sqrt A).
\end{equation}
For $D\ge C A^2$, take $H=D^{3/4}$ and $l=\lfloor D^{1/4}\rfloor$.
The coefficient of $T(r)$ is at most $1/2$. There are at least
$cD^{1/4}$ full steps before $D$, so geometric summation gives
even the exponent $-c'D^{1/4}$. Below the threshold use
$T(D)\le A$ and enlarge the constant in \eqref{lh:stretch}.

Apply this with $A=C\sigma^6$ and $V_0=(1+D)^8$. For every
$d\le D$, \eqref{lh:HS} and Cauchy--Schwarz yield the bound
\[
 P(\sigma)(1+D)^4\exp(-c d^{1/4}/P(\sigma))
                  \operatorname{Lip}(f)\operatorname{Lip}(q)
\]
when $q$ is supported off $B_d$. This follows by passage to
the limit on each fixed graph, with Gaussian domination of the
observables. We have kept the larger volume factor to allow
recentering the estimate anywhere with its test ball in $B_D$.

For the inverse take $Q=I-\sigma^{-2}\Sigma$. Part one and bounded
degree give $0\le Q\le(1-c\sigma^{-2})I$. For $D\ge2$ truncate
$\Sigma^{-1}=\sigma^{-2}\sum_{n\ge0}Q^n$ after
$J=\lceil D^{1/5}\rceil$ terms. The tail norm is at most
$Ce^{-cJ/\sigma^2}$. Starting on $S$, project after step $i$ of
each power onto $B_{iD/(2J)}$. The projected output never reaches
the exterior of $B_D$. Each discarded part, for unit input, has
norm at most
\[
 P(\sigma)(1+D)^8\exp\{-c(D/J)^{1/4}/P(\sigma)\}.
\]
Indeed apply the covariance bound column by column at distance
$D/(2J)$ from each site of the preceding ball, and sum the squared
norms over at most $C(1+D)^8$ columns. Since $\|Q\|\le1$, summing
over at most $J^2$ projections proves \eqref{lh:rate} for the
inverse. The proof works also for the inverse of any principal
submatrix with the original distances. Bounded $D$ only requires
the norm bounds.

\subsection{Changing exterior walls}

Write $\mu_e(F)$ for the integral of $F$ against the unnormalized
face law, using Gaussian density divided by $Z$ and surface measure
divided by $|A_e|$. Thus $\mu_e(1)=p_e$. For a width $0<t<1$ let $k_t$
be a nonnegative, smooth, unit-mass function supported in $(0,t)$
obtained by dilating one fixed function. For $F$ Lipschitz in
a bounded number of coordinates or a linear
form in any number of coordinates,
\begin{align}
 |\mu_e(F)|&\le C(|F(0)|+\sigma\operatorname{Lip}(F))
                         e^{-c s_e^2/\sigma^2},\label{lh:facet}\\
 |\mu_e(F)-\mathbb E[F k_t(g_e)]|
       &\le C t(|F(0)|+\sigma\operatorname{Lip}(F)).
                         \label{lh:moll}
\end{align}
For fixed-degree polynomials in
a bounded number of variables with bounded coefficients one may
replace the parentheses by $C\sigma^C$.

To see this, fixing one or two gap coordinates in a bounded
interval costs at most a constant in normalized density, even with
bounded relaxations of the neighboring walls. Indeed take orthonormal
coordinates in the span of the one or two rows and integrate from
the specified point over the unit box in the signs of the Gaussian
log derivatives, just as in Lemma~\ref{lh:sparse}. The coarea
factor is bounded by pair independence. The translated points remain
in a body relaxed on boundedly many rows by a bounded amount.
Its Gaussian integral is at most $C Z$ by \eqref{lh:relax}.
Under that relaxed law all unit linear forms have subgaussian tails
of scale $C\sigma$ about zero. Indeed they have this property about
their own means, and conditioning on the old body, an event of probability
at least $c$, gives mean zero. These tails give the moment bounds
even with additional fixed powers of finitely many unit linear forms.
If $g_e$ is one of the specified gaps then the translated points
satisfy $|A_eu|\ge s_e-C$, proving the exponential factor as well.

For \eqref{lh:moll}, translate the face $g_e=0$ along $A_e^*/|A_e|^2$
to $g_e=z$, $0<z<t$. Only boundedly many other walls can change.
Each such change is confined to a strip of width $Ct$ and so
costs $O(t)$ with the stated moments by the two-row estimate.
The Gaussian density ratio differs from one by at most
\[
 Ct(1+\sigma^{-2}|A_eu|)\exp(Ct(1+\sigma^{-2}|A_eu|))
\]
using the bound on $b$. The translated moment estimates absorb
this additional factor after removing $t$. Translating $F$ costs
the same by its Lipschitz or polynomial bound. Averaging in $z$
gives \eqref{lh:moll}.

For a function $F$ of the central set independent of the exterior
offset $s_e$, differentiate along the minimizing tilt. Fubini,
pair independence and ordinary implicit differentiation give
\begin{align}
 \partial_{s_e}b&=-\Sigma^{-1}\mu_e(u),\notag\\
 \partial_{s_e}\mathbb E F
 &=\mu_e(F)-p_e\mathbb E F
       -\operatorname{Cov}(F,u)\Sigma^{-1}\mu_e(u).
                                      \label{lh:schur}
\end{align}
Take $|F(0)|+\operatorname{Lip}(F)\le1$ on $S$ and a wall off
$B_{D/2}$. We bound \eqref{lh:schur} by \eqref{lh:rate}. Put
$t=\exp\{-c'D^{1/5}/P(\sigma)\}$ for $D$ large. By \eqref{lh:moll}
the first two terms equal
$\operatorname{Cov}(F,k_t(g_e))+O(\sigma t)$. Choose $c'$ small
and $P$ large so that the cost $Ct^{-2}$ of the Lipschitz constant
still leaves the desired decay at distance $D/8$.

Both outer vectors in the last term of \eqref{lh:schur} have norm
at most $C\sigma^2$, by testing unit linear forms in \eqref{lh:facet}
and using $\Sigma\le\sigma^2 I$ and the local moment bounds.
The row $\operatorname{Cov}(F,u)$ has norm at most
$\mathfrak e(D;\sigma)$ off $B_{D/8}$. The vector $\mu_e(u)$
has this norm on $B_{D/4}$ by the same mollification as for $F$,
coordinate by coordinate, since $\mathbb E u=0$.
Between $B_{D/8}$ and the complement of $B_{D/4}$ use the
inverse estimate column by column. The number of columns and
all volume losses are polynomial in $D$. This proves
\eqref{lh:rate} for the derivative of $\mathbb E F$ and for
the central entries of $\partial_{s_e}b$.

By \eqref{lh:facet} the same derivatives are also bounded by
$P(\sigma)e^{-c s_e^2/\sigma^2}$. Take the geometric mean with
the spatial bound. Delete the walls crossing $B_{3D/4}$ one at
a time by increasing each offset to infinity. The Gaussian
factor integrates to $O(\sigma)$ and there are $O((1+D)^8)$
walls. The limiting law is centered on each disconnected part,
by boundedness of the tilts and dominated convergence on the
fixed graph. The two interior laws now agree, proving the
comparison for $b$ and Lipschitz observables.

To compare $p_e$ centrally use \eqref{lh:moll} with $F=1$,
again choosing $t$ so the cost $Ct^{-2}$ is absorbed.
Cut off fixed local polynomials at local norm $\sigma(2+D)$,
paying polynomial Lipschitz constants and a subgaussian error.
This also compares $\Sigma$ entrywise on $U=B_{D/4}$, since
each pair there has comparison radius $D/2$. The resolvent
identity and uniform lower spectral bound therefore compare
the inverses of those principal submatrices. Replacing such
an inverse by the central block of the full inverse costs the
same, since
\[
 (\Sigma^{-1})_{UU}-(\Sigma_{UU})^{-1}
  =-(\Sigma^{-1})_{UU^c}\Sigma_{U^c U}(\Sigma_{UU})^{-1}
\]
has central rows bounded by \eqref{lh:rate}. This proves
Proposition~\ref{lh:main}.

\subsection{A covariant list of local contributions}

Use the free $E_8$ graphs and the regularity hypotheses
of Proposition~\ref{he:regular}. Allow a fixed angular margin
inside those hypotheses. In dimension eight,
agreement on a single common edge does not determine the relative
rotation. We use the common rotation condition on nine-edge sets.
For directions obtained from a regular cell map this follows from
sufficient closeness of all simplex gradients to rotations on the
surrounding full stars. Indeed across a common facet the gradients
agree on seven independent directions, and rotations agreeing to
accuracy $\delta$ there differ by $O(\delta)$ on the last direction
as well. A bounded number of adjacent simplices suffices in the
stars of a connected nine-edge set.

\begin{corollary}\label{lh:list}
The negative centered log partition function relative to the
free Gaussian, $4|V|\log(2\pi\sigma^2)-\psi$, has a covariant list of local
terms indexed by edge and dyadic radius $r\ge1$, invariant under
simultaneous physical rotation. Each uses its radius-$r$ neighborhood
and has $C^6$ norm in individual offsets and angles at most
$C_k\sigma^{Ck+C}(1+r)^{-k}$ for every fixed $k$.
The same formulas apply on the full lattice, finite subgraphs
and large periodic quotients with their actual neighborhoods.
The bounds also hold for Cartesian derivatives of the normals in
the domain of Proposition~\ref{he:regular} with a fixed margin.
\end{corollary}

\begin{proof}
Order edges by independent continuous identically distributed
priorities. Let $E'$ be the set preceding $e$, and write $\psi_H$
for the optimum with only edges from $H$ imposed. Keep all vertex
variables, including isolated ones. The edge contribution
\[
 c_e=\mathbb E_{\rm order}
       \big(\psi_{E'}-\psi_{E'\cup\{e\}}\big)
\]
sums exactly to $4|V|\log(2\pi\sigma^2)-\psi$. In a radius-$r$
neighborhood of $e$ use its induced edges and vertices with
the same relative order, giving $c_{e,r}$. Use ambient lattice
distance. The terms are $c_{e,1}$ and $c_{e,r}-c_{e,r/2}$ for
$r>1$. Equivalently split each term equally between the endpoints
and enlarge its radius by one. The infinite list uses the same
neighborhood formulas.

For fixed predecessors the increment is the integral of centered
$p_e$ as the offset of $e$ increases from $s_e$ to infinity, by
the deletion argument above. Estimate \eqref{lh:facet} gives
$|c_e|\le C\sigma$. Compare the two radii with common priorities.
For $r$ large the systems agree out to $r/3$, uniformly in the
varying offset. Integrating the geometric mean of \eqref{lh:facet}
and \eqref{lh:rate} gives
$|c_{e,r}-c_{e,r/2}|\le\mathfrak e(r;\sigma)$.
At either radius the derivatives through order seven are bounded
by a polynomial in $\sigma,1+r$. Indeed differentiate the
centering equation up to six times using the inverse of $\Sigma$
and \eqref{he:derivatives}, then use the envelope formula. Each
index summed costs at most $C(1+r)^8$.

For subsequent use recall that for any list $I$ of $j$ scalar
indices, possibly repeated,
\begin{equation}\label{lh:diff}
 |\partial_I f|\le 2^j h^{-j}\sup|f|+
                  jh\max_{i\in I}\sup|\partial_i\partial_I f|.
\end{equation}
Successive differences of step $h$, divided by $h^j$, average
$\partial_I f$ on the difference cube, which is the domain of
the suprema. Steps may have either sign. For $j\le6$ take $h$
a sufficiently small multiple of the seventh root of the
exponential in \eqref{lh:rate}, keeping the required margins.
This gives the same form of bound, hence the claimed inverse
powers. Homogeneous derivatives through order six cost only
fixed further powers of $r$ from summing the indices.
For a quotient of shortest period $m$, balls of radius $r<m/5$
lift unchanged, so the negative pressure per site converges
through those derivatives with error
$C_k\sigma^{Ck+C}(1+m)^{-k}$.
\end{proof}

\section{Compact smoothing of the hard-sphere constraints}
\label{hc:sec}

The conditional integral has two new features, curved walls
and compactly supported kernels. The Hessians of the wall
penalties now have negative parts. A deformation toward a
strictly feasible configuration will control these parts and
the concentration near the kernel boundary. We first prove
locality, then compare with the unrestricted Gaussian integral.

\subsection{Statement}

Use the free-vertex graphs, orientations and local condition on
$n_e$ from Section~\ref{he:regularitysection}. All distances are in
the ambient $E_8$ graph or its quotient, including when
some edges have been deleted. Fix constants $a,B>0$, and restrict
the scalar data to $a\le s_e\le B$, $|b_x|\le B$. The variables
$n_e$ obey the local condition of that section with a sufficiently
small absolute constant. Bounds on smooth functions of these
parameters hold in a slightly larger open set, by using $a/2$,
$2B+1$ and a slightly larger angular tolerance in the proof.
Write $P(R)$ for a polynomial bound in $1+R$ with constants and
exponents depending only on these fixed parameters and on the
fixed derivative and decay orders requested. For a spatial bound
of order $k$ the polynomial can be taken to have degree at most
$C(k+1)$ with $C$ independent of $k$. This notation may
denote different bounds on different lines.

Choose a nonnegative convex nondecreasing smooth function $h(q)$ on
$0\le q<1$ vanishing for $q\le1/4$ and agreeing with
$(1-q)^{-1}$ plus an affine function near one. One can prescribe
$h''(q)=2\chi(q)/(1-q)^3$ for a smooth cutoff rising from zero
to one between $1/4$ and $1/2$, and take zero initial data.
Set
\[
 d_x=\sigma^2 b_x,\quad
 U_{R,x}(u_x)=h(|u_x-d_x|^2/R^2),\qquad
 W_R(u)=W_b(u)\exp\{-\textstyle\sum_x U_{R,x}(u_x)\}
\]
on the product $\mathcal O_R$ of the open balls $|u_x-d_x|<R$,
and take this weight to be zero outside. Here $W_b$ is defined
in \eqref{he:partition}. All positions in this section are in
thermal units. We require $R\ge C_B\sigma^2$ with
$C_B$ large enough that $|d_x|\le R/16$ on the larger set of
parameters, and $R\ge1$.

Put $w_e=u_y-u_x$ for $e=xy$, and, for $0\le\lambda\le1$,
\begin{equation}\label{hc:wall}
 g_e=s_e+n_e\cdot w_e+\tfrac{\lambda}{2}|s_e n_e+w_e|^2,
 \qquad Z_R^\lambda=\int_{\{g_e\ge0\ \forall e\}} W_R(u)\,du,
 \qquad L_R^\lambda=\log Z_R^\lambda .
\end{equation}
For unit $n_e$ and $\lambda=1/(\sqrt2\,t)$, the constraint is exactly
$|(\sqrt2\,t+s_e)n_e+w_e|\ge\sqrt2\,t$. If the background positions
are $M_x$ in thermal units with $M_y-M_x=(\sqrt2\,t+s_e)n_e$,
and the observations
are $Y_x=M_x+d_x$, multiplication by
$\exp(-\tfrac12\sigma^2\sum_x|b_x|^2)$ gives the convolution
at $Y$ with the product kernel proportional to
\[
           \exp\{-|z|^2/(2\sigma^2)-h(|z|^2/R^2)\},
                 \qquad |z|<R .
\]
The kernel normalization is a scalar per vertex. The use of
independent $n_e$ and $s_e$ in \eqref{hc:wall} provides an extension
away from compatible backgrounds.

\begin{proposition}\label{hc:main}
There is a polynomial $P_0$ such that for
$0\le\lambda\le1/P_0(R)$ the following assertions hold.
\begin{enumerate}
\item $L_R^\lambda$ is a sum of local functions centered at vertices
or edges, of dyadic radii $l\ge1$. Joint derivatives in the entries
of $s,n,b$ through order six, and the values, have absolute sum
per center at radius $l$ at most
\[
                         P_k(R)(1+l)^{-k}
\]
for every fixed $k$. The local functions for the difference
$L_R^\lambda-L_R^0$ obey the same bound with the additional factor
$\lambda^{1/2}$. They are the same on isomorphic labeled balls and
covariant under rotations. In particular the list can be chosen
independently of the volume on ordinary lattice balls.
\item Let $L$ be the unrestricted Gaussian integral in logarithmic
form from \eqref{he:partition}, at the same values of $s,n,b$.
At $b=b(s)$ from that section, increase $B$ if necessary to bound
this tilt. For $R\ge C_B\sigma^2$, with $C_B$ sufficiently large,
\begin{align}
 |L_R^0-L|&\le C |V|\exp(-cR^2/\sigma^2),\label{hc:value}\\
 |\partial_I(L_R^0-L)|&\le
 C_k\exp(-cR^2/\sigma^2)
       (1+\operatorname{diam} I)^{-k}
                \quad(1\le |I|\le 5).\label{hc:der}
\end{align}
Here $I$ is any list of scalar parameters $s,n,b$, and its
diameter is the diameter of the union of their vertices and edge
endpoints. The derivatives are taken before substituting the tilt.
\end{enumerate}
\end{proposition}

Consequently one can take $R$ a sufficiently large polynomial
in $\sigma$, then $t$ sufficiently large polynomially in $R$, to
make the difference of the two Hessians as small as any prescribed
$\epsilon(1+\sigma)^{-A}$ in weighted absolute row sums of any fixed
order. The first derivatives obey the same bound entrywise.
This includes observation derivatives at fixed $M$ by the chain
rule, since there $\partial_Y=\sigma^{-2}\partial_b$ and the explicit
Gaussian correction is common. The kernel normalization changes
the log integral per vertex by $O(\exp(-cR^2/\sigma^2))$ by Gaussian
tails. The comparison at $b(s)$ concerns derivatives of the
unoptimized integral. It does not require that $u$ have mean zero
under the curved integral.

\subsection{Local changes of variables}

We prove estimates with polynomial constants. They will also hold
when some edges are deleted, for $s_e$ up to $20R+B$ and for
individual wall coefficients $\lambda_e\in[0,1/P_0(R)]$ in place
of the common $\lambda$. For estimates of wall gradients and
curvatures in this case put $\lambda=\max_e\lambda_e$.
Throughout this section we can increase $P_0$ by a fixed polynomial
factor. In particular all gradients of the wall functions in $u$
are within $O(\lambda(R+B))$ of their linear rows on the support.
The wall curvature has norm at most $2\lambda$.

For a set $D$ of vertices put
$\omega_i=\exp(-\gamma\operatorname{dist}(i,D)/R)$, with
$\gamma>0$ fixed small depending on $a,B$. We have
$\sum_i\omega_i\le C R^8|D|$ by the eighth-power bound on graph balls.
For $v_i=\omega_i u_i$, $e=ij$,
\begin{equation}\label{hc:radial}
        Dg_e(u)v\le-c_a\omega_i
                  \quad\text{if }g_e(u)\le a/4 .
\end{equation}
Indeed $n_e\cdot w_e\le-3a/4$ in this case, and
$\omega_j/\omega_i=1+O(\gamma/R)$. The errors from unequal
coefficients and the quadratic term are at most
$C(\gamma+\lambda(R+B)^2)\omega_i$. We impose the estimate
with $a$ decreased as needed on the enlarged parameter set.
Also $DU_{R,i}\cdot u_i\ge0$ since this derivative can be nonzero
only for $|u_i-d_i|>R/2$.

Take $\alpha=c(1+R)^{-11}$ with $c>0$ sufficiently small and
make the change of variables
\begin{equation}\label{hc:shift}
           y_i=(1-\alpha\omega_i)u_i+z_i,
       \qquad z_i=0\ (i\notin D),\quad |z_i|\le c_1\alpha .
\end{equation}
It preserves all satisfied inequalities. For a gap below $a/4$,
convexity of $g_e$ as a function of $u$
and \eqref{hc:radial} give a gain of at least $c_a\alpha\omega_i$
before the shift $z$. An edge meeting $D$ has both weights
at least $1/2$, so the further change $O(c_1\alpha)$ preserves
the gain for small $c_1$. For larger gaps the change is at most
$C\alpha(R+B)$. It also maps the product of balls into itself.
The Jacobian with $z$ held fixed is at least $e^{-C|D|}$.
The Gaussian log weight changes by at most
$C\alpha(R+B)^2\sum_i\omega_i\le C|D|$.
For $i\in D$, if $|u_i-d_i|\ge R/2$ the radius relative to
$d_i$ decreases by at least $c\alpha R$. At the other vertices
the barrier cannot increase, and the inner half radius is preserved.
From the formula for $h$ near one it follows that
\begin{equation}\label{hc:weight}
 W_R(u)\le W_R(y)\exp\left(C|D|-c\alpha
                      \sum_{i\in D}U_{R,i}(u_i)\right).
\end{equation}
Indeed reducing $q$ by $c\alpha$ reduces $(1-q)^{-1}$ by at
least $c'\alpha(1-q)^{-1}$ where both arguments are in the final
interval. Else the assertion follows by monotonicity if the new
argument is in the inner interval and the old value is large, and
by a constant bound for the remaining values.

Write $\mu$ for the normalized hard law in \eqref{hc:wall}.
Formula \eqref{hc:weight} with $z=0$ gives
\begin{equation}\label{hc:umoment}
 \mathbb E_\mu\exp\left(c\alpha\sum_{i\in D}U_{R,i}(u_i)\right)
                                  \le e^{C|D|}.
\end{equation}
In particular every fixed moment of every fixed-order derivative of
$U_{R,i}$ in its argument, center, or $R$ is polynomially bounded.
These derivatives grow at most polynomially in $R$ and $1+U_{R,i}$.

Here are two small-interval estimates. For any matching of $j$
edges, the probability that the corresponding gaps all belong to
prescribed intervals of length $\delta$ is at most
$(C\delta/\alpha)^j$, including for omitted edges. Use their
endpoints as $D$, and let $z$ vary independently in one scalar
direction parallel to $n_e$ at one endpoint per edge in
\eqref{hc:shift}. For fixed output $y$ the set of scalar parameters
giving those intervals has volume at most $(C\delta)^j$, since each
input gap has slope bounded below in absolute value in its own
parameter, independent of the others. Integrate first in $u$ using
\eqref{hc:weight} and the Jacobian, then in these parameters, and
divide by the parameter box volume. Selecting a matching and counting
rooted trees as in Lemma~\ref{lh:sparse} shows that one can choose
$\epsilon>0$ with $1/\epsilon\le P(R)$ such that components $C_x$
of edges having gaps at most $2\epsilon$ satisfy
\begin{equation}\label{hc:clusters}
                 \mu\{|C_x|\ge l\}\le C e^{-10l}.
\end{equation}
Only present edges enter these components.

For a set $S$ of at most seven distinct edges, use instead
$z=V_S r$ for the right inverse in Section~\ref{he:regularitysection},
with $r\in[-c_2\alpha,c_2\alpha]^S$. Take $D$ to include all
endpoints, and any bounded number of other specified sites.
At fixed output the differential of the vector of input gaps with
respect to $r$ is within $1/2$ in operator norm of $-I$, by
\eqref{hc:shift}, the rank bound and the choice of $P_0$.
The map is injective on the relevant parameter set, since the
condition that the input belongs to $\mathcal O_R$ cuts out a convex
subset of the box and the same differential bound holds there.
Thus the probability for independent interval tests of lengths
$\delta_e$ is bounded by $P(R)\prod_{e\in S}\delta_e$.
This bound remains valid with a fixed product of polynomial powers
of $1+U_{R,i}$ for $i\in D$ in the integrand by \eqref{hc:weight}.
In particular it applies to normalized coarea integrals
\cite{he:EG} at the equalities on $S$. To see this take intervals $[0,\delta_e]$,
divide by $\prod_e\delta_e$ and let the lengths decrease to zero.
On the interiors of these intervals the selected inequalities are
automatic. The coarea integrals with the selected indicators removed
are continuous up to the equalities as justified next.

\paragraph{Differentiation.}
For later use $L_R^\lambda$ and expectations of local smooth
observables have joint scalar derivatives through order seven
bounded by $P(R)$ for positive derivative orders. Each derivative
acts on one scalar input, including a single $\lambda_e$. A
derivative in the common coefficient would sum such derivatives
over the graph.
For a local observable the order zero bound holds as well.
A local observable uses only the variables and parameters on
a bounded set of sites, including both endpoints of every
parameter edge. Its value and all derivatives through order
seven in variables and parameters are bounded by fixed powers
of $1+R$ and the $1+U_{R,i}$ there. This includes
$H_i=\partial_R U_{R,i}$, with the derivative taken at fixed $d_i$.

To verify the assertion introduce extra additive parameters $r_e$
in the walls, so the tests are $g_e+r_e\ge0$, and set $r=0$
after differentiation. The argument for
\eqref{he:coarea}--\eqref{he:ibp} applies with the following
modifications. Rows $Dg_e(u)$ on any set of at most eight edges have
uniformly bounded right inverse by perturbation. On a neighborhood
of the closed product of balls they are smooth and the right inverse
formula has bounded derivatives through every fixed order with
polynomial constants. A parameter derivative of a wall contributes
its scalar derivative as a multiplier and a derivative in $r_e$.
For a repeated $r_e$ derivative use the $e$ column $v(u)$ of the
right inverse for the support of the remaining derivatives including
$e$. Integration by parts on a density $pW_R$ replaces that
derivative by the multiplier
$-W_R^{-1}\operatorname{div}(v p W_R)$ in place of $p$, and by
terms with an extra derivative on an edge $f$ outside this support
and multiplier $-p Dg_f v$. As before only boundedly many neighbors
occur. All differentiated weights extend by zero at the ball
boundaries since the exponential beats every power of the barrier.
For distinct derivatives, the coarea integrals are continuous by
the implicit function theorem in finitely many local charts on the
compact support. An additional equality has surface measure zero
there by independence of one additional row. The same argument
gives continuity when unused walls vary. These are joint
continuity assertions in the extra shifts and the ordinary
parameters. Indeed test the distributional identities in
all the parameters at once, using the translation
$r_e\mapsto r_e+g_e$ at fixed $u$ in the shift integrals.
The rank condition and the compact supports allow a small
open neighborhood of each fixed parameter vector, also at
an endpoint of the curvature interval. Only after obtaining
continuous representatives do we restrict to $r=0$.
Thus the distributional identities give classical derivatives, each
bounded after normalization by the preceding coarea estimate. The
product rule gives the claimed log and expectation bounds.

\subsection{Covariances in the presence of curvature}

We claim that for observables $f,q$ depending on sets at distance
$D$ and with $f$ supported on a bounded number of vertices,
\begin{equation}\label{hc:cov}
 |\operatorname{Cov}_\mu(f,q)|
 \le P_k(R)(1+D)^{-k}
 \|\partial_u f\|_{L^4(\mu)}\|\partial_u q\|_{L^2(\mu)}
\end{equation}
for every fixed $k$. We use smooth observables of the type just
described, or smooth functions with bounded first derivatives.
When no spatial decay is needed the bound also holds with the
first $L^4$ norm replaced by $L^2$, up to a polynomial constant.

As in the proof of Proposition~\ref{lh:main}, first use soft penalties
$N\phi(g_e)$, where $\phi$ is smooth convex, vanishes for nonnegative
arguments and is positive for negative arguments. Write $W$ for
the resulting negative log density on $\mathcal O_R$,
$\mu_N$ for its normalized law and $\mathbb E_N$ for expectation.
In particular $W$ includes the one-site barriers. The only
possibly negative Hessian contributions are
$N\phi'(g_e)D^2g_e$. We control them by the following estimate for
a scalar smooth function $F$ of compact support in $\mathcal O_R$,
uniformly in $N$,
\begin{equation}\label{hc:trace}
 \mathbb E_N\left[N|\phi'(g_e)| F^2\right]
       \le P(R)\mathbb E_N(F^2+|\partial_u F|^2).
\end{equation}
Indeed take $D$ in \eqref{hc:radial} to consist of the two endpoints
of $e$. Each wall gives a nonnegative contribution to $v\cdot\nabla W$
and the one from $e$ is at least $c_aN|\phi'(g_e)|$. The one-site
barrier contributes nonnegatively as well. The Gaussian contribution
is bounded below by $-P(R)$, and $|v|+|\operatorname{div}v|\le P(R)$.
Integrate by parts using
$\mathbb E_N[F^2 v\cdot\nabla W]=\mathbb E_N\operatorname{div}(F^2v)$
to obtain \eqref{hc:trace}.

Consider the vector-field form
\[
 \mathcal A(Y,Z)=\mathbb E_N[
           \partial_u Y:\partial_u Z+Y\cdot W'' Z].
\]
Using \eqref{hc:trace} for each endpoint component of $Y$, the
negative part from the curved walls in $\mathcal A(Y,Y)$ is
bounded in absolute value by
\[
 \lambda P(R)\mathbb E_N(|Y|^2+|\partial_uY|^2).
\]
All other Hessian contributions have sum at least $\sigma^{-2}I$.
Hence, taking $P_0$ sufficiently large, this form controls
$\tfrac12\mathbb E_N(|\partial_uY|^2+\sigma^{-2}|Y|^2)$.
The same trace estimate holds by closure on the weighted first
Sobolev space with zero boundary approximation, meaning the closure
of compactly supported smooth functions in the weighted first
Sobolev norm.

We use the covariance field $Y$ solving
\begin{equation}\label{hc:HS}
 \mathcal A(Y,Z)=\mathbb E_N\,\partial_u f\cdot Z,
 \qquad
 \operatorname{Cov}_{\mu_N}(f,q)=\mathbb E_N Y\cdot\partial_u q.
\end{equation}
We justify the identities at the compact kernel boundary. The
following argument is for each fixed finite system and $N$, with
constants in this paragraph allowed to depend on both.
The product law before the penalties satisfies a Poincar\'e
inequality by the Gaussian mass and convexity of the barrier, for
instance by Brascamp--Lieb \cite{st:BL} with convex exhaustion. The penalties are
bounded for fixed $N$ on this bounded domain, hence the penalized
law has a finite Poincar\'e constant by density comparison. Constants
belong to the above Sobolev closure by cutoffs at the ball boundaries.
Thus the weak scalar equation
$(-\Delta+\partial W\cdot\partial)v=f-\mathbb E_N f$
has a solution there, by the coercive form on functions of mean zero.
Interior elliptic regularity \cite{st:Evans} and differentiation
show that
$Y=\partial v$ satisfies the first identity in \eqref{hc:HS} on
compactly supported tests. The second follows from the scalar
equation. All test observables used here belong to the scalar
Sobolev closure by the rapid decay at the ball boundaries.

Here are details allowing noncompact tests of the differentiated
equation. Let $d$ be distance to the boundary of $\mathcal O_R$.
For compactly supported scalar $z$,
\[
 \mathbb E_N d^{-4} z^2\le C\mathbb E_N(|\partial z|^2+z^2).
\]
Indeed $|\partial W|^2/4-\Delta W/2\ge c d^{-4}-C$.
In the one-site coordinate closest to its boundary the barrier
gradient has size comparable to $d^{-2}$, whereas the sum of
all second derivatives is $O(1+d^{-3})$ on this fixed graph.
The other contributions to the gradient in this one coordinate
block are bounded for fixed $N$. The squared norm of the full
gradient dominates that of this block even when several sites
are close to their respective boundaries.
The inequality follows by expanding
$\int|\partial(ze^{-W/2})|^2\ge0$ and integrating by parts.
Choose a cutoff $\theta$ equal to one on $d>2\delta$, zero
on $d<\delta$, with derivative bounded by $C/\delta$. Testing
the differentiated equation by $\theta^2Y$ and using $W''\ge-C I$
gives
\[
 \mathbb E_N\big[|\partial(\theta Y)|^2+d^{-4}|\theta Y|^2\big]
       \le C+C\delta^{-2}\mathbb E_N[
                        |Y|^2\mathbf1_{\{\delta<d<2\delta\}}].
\]
Here $\mathbb E_N|Y|^2<\infty$ from the scalar equation. First use
the crude $O(\delta^{-2})$ bound at scale $\delta/3$ on the left.
It makes the right side at scale $\delta$ bounded, since the
strip integral is then $O(\delta^2)$. Passing to the limit gives
finite $\mathbb E_N(|\partial Y|^2+d^{-4}|Y|^2)$. Cutoffs now
approximate $Y$ in the first Sobolev norm and also in the Hessian
term since $|W''|\le C(1+d^{-3})$. The same scalar estimate controls
the Hessian term on the entire Sobolev closure. This proves the
claimed test extension. In particular no regularity assumption at
intersections of hard contact boundaries is being made.

The replacement for a pointwise field bound is
\begin{equation}\label{hc:L4}
       \|Y\|_{L^4(\mu_N)}
                 \le C\sigma^2\|\partial f\|_{L^4(\mu_N)} .
\end{equation}
In \eqref{hc:HS} take $Z=\vartheta^2Y$ with
$\vartheta=\min(|Y|,M)$, using Lipschitz truncation. The gradient
part is at least $\mathbb E_N\vartheta^2|\partial Y|^2$ and
$|\partial(\vartheta Y)|^2\le4\vartheta^2|\partial Y|^2$.
Apply \eqref{hc:trace} to each component of $\vartheta Y$,
increasing $P_0$ to absorb the resulting factor four. This gives
\[
 \tfrac12\sigma^{-2}\mathbb E_N\vartheta^2|Y|^2
     \le\mathbb E_N |\partial f|\vartheta^2|Y|
     \le\|\partial f\|_4
                     (\mathbb E_N\vartheta^2|Y|^2)^{3/4}.
\]
Let $M$ tend to infinity. Testing with $Y$ alone gives the
corresponding $L^2$ bound.

For completeness, apply the retained-component construction of
\eqref{lh:cut} to the present gaps with the threshold in
\eqref{hc:clusters}. For a scalar spatial cutoff $\eta$ in $[0,1]$
of Lipschitz constant $1/H$, denote the averaged cutoff by $\chi_x$.
It has $|\partial_u\chi_x|\le P(R)|C_x|^2/H$, by differentiating
the individual retention probabilities. The derivative vanishes
if $\eta$ is constant on $C_x$. On the support of either penalty derivative at $xy$,
$\chi_x=\chi_y$. Thus multiplication by $\chi$ commutes with
$W''$, including the term $N\phi'(g_e)D^2g_e$. The identity for
$\mathcal A(Y,\chi^2Y)$ and the form lower bound give
\[
 \tfrac12\sigma^{-2}\mathbb E_N|\chi Y|^2
 \le \mathbb E_N\langle\chi^2Y,\partial f\rangle
       +\mathbb E_N\sum_x|\partial\chi_x|^2 |Y_x|^2 .
\]
Let $T(r)=\limsup_{N\to\infty}\mathbb E_N\sum_{x\notin B_r}|Y_x|^2$,
where $B_r$ is the radius $r$ ball about the support of $f$.
Normalize $\|\partial f\|_{L^4(\mu)}=1$.
Choose $\eta$ zero through $B_{r+H}$ and one outside $B_{r+2H}$.
When each component intersecting $B_{r+2H}$ has size at most
$l\le H$, the first term vanishes, the second uses only
$x\notin B_r$, and $\chi=1$ off $B_{r+3H}$. In the exceptional
event use Cauchy--Schwarz, \eqref{hc:L4} and the fourth power of
the largest component meeting $B_{r+2H}$ in the derivative bound
squared. Its eighth moment restricted to that event is at most
$C(1+D)^8 e^{-c l}$ in the limit, by \eqref{hc:clusters} and a
union bound for $r+3H\le D$. For this passage $\mu_N$ tends in
total variation to $\mu$ on each fixed graph and all moments of
the fixed observables converge by domination. We obtain
\[
       T(r+3H)\le P(R)\{l^4H^{-2}T(r)+(1+D)^8 e^{-c l}\}.
\]
Apply \eqref{lh:stretch} at radius $D/2$, with $A=P(R)$ large
enough for $T(0)\le C\sigma^4$ and $V_0=(1+D)^8$. Thus
\[
  T(D/2)^{1/2}\le P(R)\exp\{-cD^{1/4}/P(R)\}
\]
after increasing the polynomial to absorb $1+D$. By
\eqref{hc:HS} and Cauchy--Schwarz this proves \eqref{hc:cov},
including the stronger decay just displayed. Bounded $D$ use
the $L^2$ estimate. If $\partial f$ vanishes in the hard law, the limiting
$L^2$ estimate also proves the claim directly.

\subsection{From covariances to local logarithms}

To remove a wall increase its scalar offset from $s_e$ to
$20R+B$, when the constraint is automatic on $\mathcal O_R$.
The gap derivative in this parameter is between $1/2$ and $2$.
Use steps of size at most $c\alpha$ so that the law at the smaller
offset is obtained by conditioning the one at the larger offset on
an event of probability at least $1/2$. Indeed the lost strip has
width at most twice the step in the new gap, and the matching
estimate applies. Taking equal steps except possibly the last, their number is
polynomial in $R$.

One step changes an expectation by a covariance with the indicator
of the stricter constraint divided by its probability. Suppose
the observable is supported at distance $D$ and is smooth as
above, or is itself a wall indicator. Write
$\epsilon=\exp(-cD^{1/4}/P(R))$ for the exponential in the proof
of \eqref{hc:cov}. Smooth each indicator in a strip of width
$\epsilon^{1/4}$ in its gap. Cauchy--Schwarz and the one-edge
interval estimate bound the error by $P(R)\epsilon^{1/8}$,
including for an omitted test edge. The two gradient norms in
\eqref{hc:cov} cost at most $P(R)\epsilon^{-1/2}$ together.
Thus the effect of one deletion has the same form of stretched
exponential bound with changed constants. Deleting all walls
crossing a ball of radius $D$ about the observable has the
same cost, as there are at most $C(1+D)^8$ such walls, at
distance at least $D-1$. This leaves exactly the marginal on
the induced ball.

For a prescribed edge and any predecessor set the log insertion
is a sum of logarithms of the above conditioning probabilities.
Each probability is an expectation of one wall indicator and
is at least $1/2$. Hence restriction to a ball at that edge
has the same error estimate for its log insertion. Average over
uniform edge orders, using the induced order on every ball.
Telescoping in dyadic radii as in Corollary~\ref{lh:list} gives
the desired list, with the one-site no-edge integrals included
at radius one. The latter logs have polynomial bounds by integration
in a unit ball about the kernel center and by the full Gaussian
integral. The construction respects labeled isomorphisms.

Each log ratio is independent of the choice of steps and has
the crude individual derivative bounds through order seven proved
above. Apply \eqref{lh:diff} to the restriction error with step a
small multiple of the seventh root of its exponential factor.
For an individual $\lambda_e$, further divide by $1+P_0(R)$
and step toward the more distant endpoint of $[0,1/P_0(R)]$.
This gives the same stretched exponential form through order six
for the log ratios and local smooth expectations. To compare
curved and linear terms at radius $l$, the mean value theorem
in the wall coefficients also gives
$P(R)(1+l)^8\lambda$ through order six in the remaining inputs.
Take the geometric mean with the spatial bound. Conversion to
inverse powers uses $e^{-w}\le C_jw^{-j}$ with $j=4k$, so the
polynomial degrees are at most linear in $k+1$. This proves
Proposition~\ref{hc:main}(1).

In particular, put $H_i=\partial_R U_{R,i}$, differentiating
the barrier at $i$ alone. If the list $I$ of one to six scalar
inputs has a vertex or endpoint at distance $D$ from $i$, then
\begin{equation}\label{hc:Hlocal}
 |\partial_I\mathbb E_\mu H_i|\le P_k(R)(1+D)^{-k}.
\end{equation}
Indeed for $D$ large restriction to the ball of radius $D/2$
omits that parameter. We prove Proposition~\ref{hc:main}(2)
after treating variable radii.

\subsection{Boundary constraints at fixed particles}

The following variant uses positive slack only at one jointly
feasible choice of the free positions. The positions of the pinned
particles need not be close to a lattice configuration.

\begin{corollary}\label{hc:pins}
Consider a finite collection of free vertices $V$ and fixed sites
$P$ with a graph of bounded degree in an ambient metric with
at most $C(1+r)^8$ sites in balls of radius $r$. Each edge joins
distinct vertices at ambient distance at most one and has at
least one free endpoint. Multiple constraints at the same free
vertex are allowed within the degree bound. In thermal
coordinates let $X_i$ be integrated for $i\in V$, and fixed for
$i\in P$. Give the free coordinates the product of the compact
Gaussian kernels at observations $Y_i$ from this section.
Impose constraints $|X_j-X_i|\ge\sqrt2\,t$ on the specified edges.
Fixed additive shifts in the edge differences are allowed, for
example period changes in the lifts.

Suppose one can choose positions $M_i$, equal to $X_i$ on $P$,
such that
\begin{equation}\label{hc:feasible}
       |M_i-Y_i|\le 3R/8\quad(i\in V),\qquad
       |M_j-M_i|\ge\sqrt2\,t+a\quad(ij\in E)
\end{equation}
with the same shifts understood. Take $R\ge C\sigma^2$ and
$t\ge P_0(R)$ for a sufficiently large polynomial depending
only on $a$ and the degree and growth bounds.
Let $E_0$ be any subset of the constraints and $Z_E,Z_{E_0}$
the two integrals. Then
\begin{equation}\label{hc:delete}
       0\le\log Z_{E_0}-\log Z_E\le P(R)|E\setminus E_0|.
\end{equation}
Moreover $\log Z_E-\log Z_{E_0}$ is a sum of local terms centered on
$E\setminus E_0$, of dyadic radii $l\ge1$. At any one center and
radius their absolute values and those of any partial derivatives
through order six in observation coordinates sum to at most
$P_k(R)(1+l)^{-k}$ for each fixed $k$. The terms and these
derivatives are continuous in the pin positions on the feasible
domain. Their definitions are independent of the choice
of $M$ in \eqref{hc:feasible}.
\end{corollary}

\begin{proof}
Use $u=X-M$, zero at the pins, for the estimates only. In
\eqref{hc:wall} take $d_i=Y_i-M_i$, $b_i=\sigma^{-2}d_i$,
and the actual unit directions and gaps of $M$. Edges with
$s_e>20R$ impose no constraint on the support and can be dropped
in estimates. The product of kernels in this representation has
the extra constant $\exp(-\sum_i|d_i|^2/(2\sigma^2))$, which cancels
in all ratios. The estimates below are uniform also for
$|d_i|\le 7R/16$, so sufficiently small independent perturbations of
observations are permitted with the same background.

In \eqref{hc:radial} and \eqref{hc:shift} set $u_i=v_i=z_i=0$
at pins. The radial estimate still holds and
$\sum_i\omega_i\le CR^8|D|$. On the active part of a barrier
$|u_i-d_i|>R/2>|d_i|$, hence $DU_{R,i}\cdot u_i\ge0$.
At a free vertex of $D$ the contraction decreases an active
radius by at least $\alpha R/16$ before the added shift, by
$|(1-\alpha)u_i-d_i|\le(1-\alpha)|u_i-d_i|+\alpha|d_i|$.
The Gaussian change has the same bound since $|b_i|\le R$.
Thus \eqref{hc:weight}--\eqref{hc:clusters} hold using free
endpoints on a matching. These estimates suffice for
\eqref{hc:cov} without any rank hypothesis. Include pins in
averaging the spatial cutoff but use only free coordinates in
the field equation. Each pin constraint contributes a one-site
Hessian and so commutes with the cutoff.

Insert $E\setminus E_0$ after $E_0$ in uniform order.
The same conditioning steps give \eqref{hc:delete} and the
same spatial estimates for the local log ratios. The ratios are
defined in the $X$ coordinates independently of $M$. Observation
derivatives act only on the kernels. The crude bounds through
order seven follow from \eqref{hc:umoment}, and continuity in
pin positions follows by dominated convergence since every
wall equality with a free endpoint is null for Lebesgue measure.
The denominators are positive by \eqref{hc:feasible}. Now use
\eqref{lh:diff} as above.
\end{proof}

In a chart where one uses independent normal and offset parameters,
the same bounds apply to mixed derivatives through order six
including those parameters when every differentiated edge is
at distance at least ten from all nonregular rows. Here every
connected set of at most eight regular edges must satisfy the
rank hypothesis of Section~\ref{he:regularitysection}, with all
their endpoints free. Indeed the integrations by parts for
repeated indices add only adjacent edges at each step. The
differentiated rows therefore remain regular, and every nonregular
row uses disjoint free coordinates from the final coarea rows.
Consequently it cuts a null equality on the integration plane or
smooth surface. This observation permits the same order-seven
crude bounds followed by the finite-difference argument in fixed
background coordinates. The independent-parameter version uses
$s_e\ge a$ and the formulas \eqref{hc:wall} on the enlarged
parameter domain. Constraints between two pinned sites, if
present in an application, must be retained separately as
indicators.

\subsection{Different kernel radii and the rate of localization}
\label{hc:manyradii}

Give each free site its own radius $R_i$, with
$R_-\le R_i\le R_+$, $R_-\ge C\sigma^2$ and
$R_+\le C R_-^C$. The fixed powers in the polynomial bounds
below may depend on this last constant. Write $U_i=U_{R_i,i}$
and $H_i=\partial_{R_i} U_i$. Use subscript $\mathbf R$ for
integrals with these individual barriers. In the next estimates
one can also use
$R_-/2\le R_i\le2R_+$, by starting with a sufficiently large
lower threshold and keeping the margin on $|d_i|/R_i$.

\begin{lemma}\label{hc:stretch}
The compact estimates of Proposition~\ref{hc:main}(1) and
Corollary~\ref{hc:pins} hold with the individual radii and with
$R_+$ as argument of the polynomial bounds and thresholds.
In the pin version require $|M_i-Y_i|\le3R_i/8$.
For a log insertion at an edge in any subset of the other
constraints, restriction to the induced ball of radius $D$
at that edge costs at most
\begin{equation}\label{hc:stretched}
        P(R_+)\exp\{-cD^{1/4}/P(R_+)\}.
\end{equation}
The same bound holds for restricting the expectation of
a local smooth observable of the class used above to its
$D$-neighborhood. These bounds include individual derivatives
through order six in the permitted parameters, in particular
in the radii and observation coordinates. Smoothness in
individual wall parameters requires the free-row hypotheses
as above. The factor $\lambda^{1/2}$ in comparing curved
and linear integrals applies to derivatives in offsets,
normals, tilts and radii, keeping the wall curvatures fixed.
For this factor use the geometric mean with the crude
curvature bound. The spatial bounds for derivatives with
respect to individual wall curvatures are separate.
\end{lemma}

\begin{proof}
In \eqref{hc:radial} and \eqref{hc:shift} use $R_+$ for the
length scale of the weights and in the definition of $\alpha$.
In the one-site barrier calculation use $R_i$ instead. If the
barrier at a shifted free site of $D$ is active, the decrease
of its radius is at least $c\alpha R_i$, even with
$|d_i|\le7R_i/16$. Thus \eqref{hc:weight} and all the interval,
moment and trace estimates hold with the indicated changes.
Radius derivatives are derivatives of the smooth weights only.

The conditioning and finite-difference argument after
\eqref{hc:cov} gave \eqref{hc:stretched} before conversion to
inverse powers. With the changes just made it applies verbatim
to the individual radii. Small independent radius changes
preserve $|d_i|\le 7R_i/16$ in the pin case.
\end{proof}

\subsection{Comparison on a finite patch and removal of the cutoff}

We give a finite-volume estimate also used in the next section.
Assume the free hypotheses with $|V|$ bounded by a fixed
polynomial in $R_-$. Write $b^*$ for the centering tilt of
the unrestricted linear law, $Z_*=Z(s,b^*)$, and take
$b=b^*+\xi$ with $\sigma\|\xi\|_2\le C$. Enlarge $B$ if needed.
For any two arrays of radii as above, if
$\lambda |V|(1+R_+)^2\le1$ as well as $\lambda\le1/P_0(R_+)$,
then, writing $\epsilon=C e^{-cR_-^2/\sigma^2}$,
\begin{equation}\label{hc:finite}
 \begin{aligned}
 |L_{\mathbf R}^\lambda(b)-L_{\mathbf R'}^\lambda(b)|
      &\le\epsilon,\\
 |L_{\mathbf R}^\lambda(b^*)-\log Z_*|
      &\le C\lambda |V|(1+R_+)^2+\epsilon .
 \end{aligned}
\end{equation}
The first estimate holds also for a first derivative in any
entry of $b$. Throughout this comparison $\epsilon$ denotes a
bound of the displayed form, allowing changes in $c,C$.

Indeed the event $A=\{|u_x-\sigma^2 b_x|\le R_-/2\ \forall x\}$
has probability at least $1-\epsilon$ under the centered law,
by the subgaussian bound and $R_-\ge C_B\sigma^2$. We absorb
the factor $|V|$ from the union bound by changing $c,C$.
Take $R_-$ sufficiently large for the prescribed volume polynomial
so that this probability is at least $1/2$. On $A$ both barriers
vanish and all linear constraints imply the curved ones.
Each compact integral is at least
$Z_*\mathbb E_*[\mathbf1_A e^{\xi\cdot u}]\ge c Z_*$ by
Cauchy--Schwarz and $\mathbb E_*e^{-\xi\cdot u}\le C$.
On the union of their supports the linear constraints hold
with offsets relaxed by $\delta=C\lambda(1+R_+)^2$. By
\eqref{lh:relax} at $b^*$ this costs a factor
$\exp(C |V|\delta)\le C$. The relaxed mean has norm $O(\sigma)$
by conditioning on the original event as in the proof of
Proposition~\ref{he:regular}. Thus
$\mathbb E_{\rm rel}e^{2\xi\cdot u}\le C$ and
$\mathbb P_{\rm rel}(A^c)\le\epsilon$ with changed constants.
The two integrands agree on $A$ and off $A$ their difference
in absolute integral is at most $C\epsilon^{1/2}Z_*$. This
proves the first bound after reducing $c$. For $\xi=0$ the lower factor $1-\epsilon$
and upper factor $\exp(C|V|\delta)$ prove the second.
For an individual tilt derivative use \eqref{lh:diff} with
step $\epsilon^{1/2}/(1+\sigma)$ and the crude second derivative
bounds, allowing a fixed enlargement of the bound on $\sigma\|\xi\|_2$.

\begin{lemma}\label{hc:radiustail}
Use the free graph and parameter hypotheses of
Proposition~\ref{hc:main}, including a fixed margin in the hypotheses.
Take $L$ larger than a sufficiently large polynomial in $R_+$
and bounded above by a fixed polynomial in $R_-$. Let $D$ be the
induced ball of radius $L$ about a site $i$.
Write $b_D^*$ for the minimizing tilt of the unrestricted linear
Gaussian integral on $D$ at the given $s,n$. Assume
\begin{equation}\label{hc:tiltmatch}
        |b_x-(b_D^*)_x|\le L^{-10}\sigma^{-2}
          \quad\text{on the ball of radius }L/2\text{ about }i.
\end{equation}
Then for $0\le\lambda\le1/P(L)$, with a sufficiently large
polynomial $P$,
\begin{equation}\label{hc:tailsmall}
 \left|\mathbb E_{\mathbf R}^\lambda H_i\right|
         \le C e^{-cR_-^2/\sigma^2}.
\end{equation}
This holds with the same form of bound for every individual
derivative through order five in $s,n,b,\mathbf R$. The derivatives
are taken before any substitution for the tilt. The same bounds
hold for the derivative in $R_i$ of the log integral with normalized
kernels, including the derivatives of this quantity just specified.
The conclusion also holds for the integral restricted to $D$.
\end{lemma}

\begin{proof}
For the value first restrict to $D$ by Lemma~\ref{hc:stretch},
paying at most the right side of \eqref{hc:tailsmall} by choice
of $L$. On the outer half of $D$ replace $b$ by $b_D^*$,
increasing the allowed fixed tilt bound by \eqref{he:pressure}
if necessary. This costs at most the same error, since both
expectations agree up to \eqref{hc:stretched} with the one on
the ball of radius $L/3$. In what follows, $b$ denotes this
modified tilt. Put $b^*=b_D^*$ and $\xi=b-b^*$. We have
$\sigma\|\xi\|_2\le C$ since $|D|\le C(1+L)^8$.

Vary only $R_i$ by a small step. By \eqref{hc:finite} the
change of the log integral is at most $Ce^{-cR_-^2/\sigma^2}$
even for a fixed small change, allowing radii in
$[R_-/2,2R_+]$. The second derivative is polynomially bounded,
so apply \eqref{lh:diff} to the change from the initial log
integral with step the square root of this exponential.
This gives \eqref{hc:tailsmall} since
$\partial_{R_i}L^\lambda_{\mathbf R}=-\mathbb E_{\mathbf R}^\lambda H_i$.

For the derivative assertion, the same argument permits twice the
right side of \eqref{hc:tiltmatch}. On $D$ all first derivatives of
$b_D^*$ are bounded by a fixed polynomial in $L$ by implicit
differentiation, Lemma~\ref{he:covariance} and
\eqref{he:derivatives}. The doubled condition therefore holds
in an inverse polynomial neighborhood of the stated data for
the fixed number of differentiated scalar coordinates. Apply
\eqref{lh:diff} with step a sufficiently small inverse polynomial
times the sixth root of the exponential bound, using the crude
sixth derivative estimates for the expectations. Finally the
log derivative of the unnormalized integral is
$-\mathbb E_{\mathbf R}^\lambda H_i$. The normalization adds
only the corresponding expectation for a single unconstrained
kernel, which has the same bounds directly from Gaussian tails.
\end{proof}

\paragraph{Proof of Proposition~\ref{hc:main}(2).}
Fix the unrestricted linear centering tilt and take all radii
equal to $R$. For each $i$ take $L=R^K$ with $K$ a sufficiently
large fixed integer. On the central half of its ball the tilt
differs from the centering tilt on that ball by at most
$\mathfrak e(L/3;\sigma)$ by Proposition~\ref{lh:main}.
This is less than $L^{-10}\sigma^{-2}$ for $K,C_B$ large.
Hence Lemma~\ref{hc:radiustail} at $\lambda=0$ gives
\begin{equation}\label{hc:Hsmall}
 |\partial_I\mathbb E_R H_i|\le Ce^{-c R^2/\sigma^2}
                                      \qquad (|I|\le 5).
\end{equation}
Here $\mathbb E_R$ refers to the compact linear law at the
fixed tilt. No differentiated tilt enters this estimate.

Use $\partial_R L_R^0=-\sum_i\mathbb E_R H_i$. For a nonempty
$I$ take the geometric mean of \eqref{hc:Hsmall} and
\eqref{hc:Hlocal} at power $2k+20$. The largest distance from
$i$ to the specified endpoints bounds half their diameter and
the distance to any one fixed endpoint. Thus the sum over $i$
costs only a constant after reserving the desired diameter power.
For $I$ empty use \eqref{hc:Hsmall} alone, paying $|V|$.
Integrating from $R$ to infinity gives \eqref{hc:value}--\eqref{hc:der}.
Indeed at fixed volume the differentiated integrals converge
to their Gaussian counterparts by domination on the affine
coarea planes. For $R\ge1$ every fixed derivative of the barrier
weight is bounded by a polynomial in $u$ uniformly in $R$
with other parameters fixed, since the exponential absorbs
every fixed power of the barrier. This completes the proof.

\section{Local comparison with a separately centered insertion}
\label{ga:section}

The pressure list of Corollary~\ref{lh:list} recenters after
each insertion. In the physical integral the observations stay
fixed, and the mean in a partially constrained graph may be far
from zero. We reconcile the two procedures by an exact local
redistribution of the log integral. Only contributions far from
pins will require small error bounds.

Here and below graph distances are measured in a fixed ambient
graph or metric with at most $C(1+r)^8$ sites in balls of radius
$r$. Keep this metric fixed upon deleting edges. For the analysis
on a patch, it suffices to have the bound on the patch with its
induced ambient metric. Every edge has length at most one in this
metric. Write $\mathfrak e(D;R)$ as in \eqref{lh:rate} with $R$ in
place of $\sigma$.

\begin{lemma}\label{ga:beta}
Under the hypotheses of Proposition~\ref{lh:main}, agreement of
two systems in a ball of radius $D$ gives a discrepancy at most
$\mathfrak e(D;\sigma)$ between the centering tilts at its center.
In particular the change of the centering tilt at $x$ when adding
one edge $e$ has this bound with $D=\operatorname{dist}(x,e)$.
\end{lemma}

\begin{proof}
The first assertion is \eqref{lh:rate}. For the second apply
it at radius $D/2$ and use the uniform tilt bound for $D\le2$.
\end{proof}

\subsection{Two exact splittings of the compact logarithm}

First work on a graph without pins. Use the free data $s,n,b$
of Proposition~\ref{hc:main}, the radii of
Lemma~\ref{hc:stretch}, and $\lambda=1/(\sqrt2\,t)\le1/P_0(R_+)$.
The offsets belong to a fixed compact subinterval of $(0,\infty)$
and the site tilts are bounded. Enlarge the latter bound, if needed,
to include all centering tilts by \eqref{he:pressure}.
A graph in this calculation may be any finite graph for which
the stated growth and rank estimates hold. In particular ordinary
induced patches with edges omitted are allowed. Let
\[
 C_i=\log\int_{|v|<R_i}
           \exp\{-|v|^2/(2\sigma^2)-h(|v|^2/R_i^2)\}\,dv.
\]
For a set of edges $H\subseteq E$ define
\[
 U(H,b)=\log Z_{\mathbf R}^\lambda(H,b)-\sum_{i\in V}C_i,
 \qquad \beta_H=\mathop{\rm argmin}_{b'} L(H,b'),
\]
where $Z_{\mathbf R}^\lambda$ is the unnormalized compact
integral of \eqref{hc:wall} with the individual radii and
$L(H,b')$ is the unrestricted linear log integral of
\eqref{he:partition}. All sites, including isolated ones, are
retained. Thus $\beta_\varnothing=0$ and
$U(\varnothing,b)=\tfrac12\sigma^2\sum_i |b_i|^2$.
For compatible data with $Y_i=M_i+\sigma^2 b_i$, the normalized
log of the observed hard-sphere integral equals
$U(E,b)-U(\varnothing,b)$.

For each $e\in E$ let $H$ denote its predecessors in a uniform
order of $E$. Write $H+e=H\cup\{e\}$. Define
\begin{align}
 J_e&=\mathbb E_{\rm ord}\big[U(H+e,b)-U(H,b)\big],
                                                      \label{ga:fixed}\\
 B_e&=\mathbb E_{\rm ord}
       \big[U(H+e,\beta_{H+e})-U(H,\beta_H)\big],
                                                      \label{ga:reopt}\\
 K_i&=(b_i-\beta_{E,i})\cdot\int_0^1
           \partial_{b_i}U(E,\beta_E+v(b-\beta_E))\,dv,
                                                      \label{ga:site}\\
 S_i&=K_i-\tfrac12\sigma^2|b_i|^2.                   \label{ga:mass}
\end{align}
In \eqref{ga:site} the derivative is in the tilt argument of $U$
at the indicated point. Telescoping twice gives
\begin{equation}\label{ga:zero}
 \sum_e J_e=\sum_e B_e+\sum_i S_i .
\end{equation}
Indeed the first sum equals $U(E,b)-U(\varnothing,b)$,
the second edge sum is $U(E,\beta_E)$, and the $K_i$ sum to
$U(E,b)-U(E,\beta_E)$. These formulas hold with every
edge mask, meaning any fixed subset of the allowed edges.
At the empty mask each $S_i$ vanishes separately, since
$\partial_{b_i}U(\varnothing,vb)=\sigma^2 v b_i$.
The $J_e$ are the insertions with the physical variables held
fixed, while the $B_e$ can be compared directly with the
separately optimized Gaussian pressure contributions.

A subscript $l$ on any of these functions means that we use its
formula on the induced ball of radius $l$ about its edge or site,
including both endpoints in an edge ball. Recompute all the
centering tilts on this ball. The following estimate concerns
values. In particular it does not require bounds on spatial
propagation of differentiated minimizing tilts.
\begin{lemma}\label{ga:loc}
Uniformly in the mask, each of $J_e,B_e,S_i$ differs from its
radius-$l$ version by at most $\mathfrak e(l;R_+)$.
On a ball of radius $Cl$ the radius-$l$ functions have individual
derivatives through order six in $s,n,b$ bounded by a polynomial
in $1+l+R_+$ under the angular hypotheses of
Proposition~\ref{he:regular} with fixed margin.
\end{lemma}

\begin{proof}
The assertion for $J_e$ is Lemma~\ref{hc:stretch}.
We explain first a useful comparison of derivatives in the tilt.
For the product with compact barriers,
\[
 \partial_{b_i} U(H,b)=
       \mathbb E_{H,b}[u_i+\sigma^2\nabla_{u_i} U_{R_i,i}].
\]
This local expectation has a polynomial bound, as do its first
partial derivatives in the tilt, by \eqref{hc:umoment} and
differentiation of the weights. It agrees with its restriction
to radius $l/8$ with error at most $\mathfrak e(l;R_+)$.
A change of the tilt by at most this error per site in that
smaller ball, and arbitrarily within the fixed bounds outside,
therefore has an effect of the same order. Use restriction first,
then interpolate on the smaller ball. Lemma~\ref{ga:beta}
gives the required agreement of the tilts for $K_i$, including
all the interpolation points in \eqref{ga:site}. This proves
the assertion for $S_i$.

For $B_e$ compare first with fixed predecessors and with the
induced relative order on the smaller system. Write the difference
under the expectation in \eqref{ga:reopt} as
\begin{align*}
 &U(H+e,\beta_{H+e})-U(H,\beta_{H+e})\\
 &\quad +\sum_i (\beta_{H+e,i}-\beta_{H,i})\cdot
    \int_0^1 \partial_{b_i}U(H,\beta_H+v(\beta_{H+e}-\beta_H))\,dv.
\end{align*}
For the first line restrict the compact insertion to radius $l/3$.
The full and smaller tilts agree there up to
$\mathfrak e(l;R_+)$ by Lemma~\ref{ga:beta}. Their interpolation
on this ball costs the same order as above. In the second line
the sites beyond radius $l/3$ cost this order altogether in each
system by the single-edge estimate of Lemma~\ref{ga:beta},
the polynomial moment bound and ball growth. At the remaining
sites compare the derivatives by restriction to radius $l/8$,
as just proved, and the tilt factors by Lemma~\ref{ga:beta}.
This proves the value assertion after averaging the orders.

Finally, on a graph of $O((1+l)^8)$ sites, derivatives through
order seven of each $\beta_H$ have polynomial bounds by
Proposition~\ref{he:regular}, implicit differentiation and
Lemma~\ref{he:covariance}. Each sum over an input coordinate
costs at most a polynomial in $l$. Combine this with the crude
seventh derivative bounds for the compact law to obtain the
assertion through order six, including for \eqref{ga:site}.
\end{proof}

\subsection{Redistribution on the carrier}

We give the local rule that permits use of \eqref{ga:zero} in
the presence of pins or exceptional regions. Only finite ordinary
patches are used in this rule. Fix an ambient graph of sites
and possible edges and any selected set of centers, where a center
is a site or an edge. For each selected center require its
radius-$l$ ball used for the formulas to have unpinned data as
above. When working on an induced subset take its actual balls,
including any missing edges in the metric only. Selection and
all ball conventions are fixed before taking the edge masks.
They need not be recomputed on a mask.

For every $H\subseteq E$ and each selected center define
\[
 D_{e,l}(H)=J_{e,l}(H)-B_{e,l}(H),\qquad
 D_{i,l}(H)=-S_{i,l}(H).
\]
Take these terms zero at unselected centers, and take an edge
term zero if the edge is absent from $H$. For any $e\in E$ put
\begin{equation}\label{ga:A}
 A_{e,l}=\mathbb E_{\rm ord}
   \sum_\alpha\big[D_{\alpha,l}(H+e)-D_{\alpha,l}(H)\big],
\end{equation}
where $H$ is again the set of predecessors of $e$, and
$\alpha$ ranges over all centers. The average in this formula
is an outer order average. Each $J,B$ inside it already uses
its own average. Only centers within $l+1$ of $e$ can contribute.
Thus the formula uses at most radius $2l+3$ and the selection
information of the contributing centers.
For any list $j_e,j_i$ of edge and site logs define
\begin{equation}\label{ga:shift}
 \widetilde j_e=j_e-D_{e,l}(E)+A_{e,l},
 \qquad \widetilde j_i=j_i-D_{i,l}(E).
\end{equation}

\begin{proposition}\label{ga:localidentity}
The change \eqref{ga:shift} preserves the sum of the list
exactly for every choice of selected centers. Suppose a ball
of radius $4l+10$ about $e$ has free data as above and all
centers within $l+1$ of $e$ are selected using these data.
Then
\begin{equation}\label{ga:Asmall}
                  |A_{e,l}|\le\mathfrak e(l;R_+).
\end{equation}
Under the rank and angular conditions with margin this also
holds for individual derivatives through order five in $s,n,b$.
The same conclusions hold at a boundary of a free induced
subgraph using the actual induced graph in the stated ball.
\end{proposition}

\begin{proof}
At the empty mask $D_{\alpha,l}=0$ for every center.
Summing \eqref{ga:A} in $e$ telescopes, so the total change
in \eqref{ga:shift} vanishes. This requires no assumption on
the unselected part.

For \eqref{ga:Asmall} fix $H$ and use the induced graph on the
ball of radius $4l+10$ about $e$. On this finite graph select
every center, and use the restrictions of $H$ and $H+e$.
The difference of the sums of the radius-$l$ terms $D_{\alpha,l}$
is precisely the difference inside \eqref{ga:A}. Indeed farther
centers do not see $e$, and closer centers have unchanged
radius-$l$ balls and data. With the untruncated formulas on
this finite graph the two sums are separately zero by
\eqref{ga:zero}. Lemma~\ref{ga:loc} bounds the truncation error
by $\mathfrak e(l;R_+)$ per center, and the polynomial number
of centers is absorbed by changing the constants. Finally the
crude sixth derivative bound of that lemma and \eqref{lh:diff}
prove the derivative conclusion with changed constants.
\end{proof}

As a consequence, if an edge log $j_e$ differs from the local
physical insertion $J_{e,l}$ by $\delta_e$, and the site logs
are zero, the shifted list on these interior centers is
\begin{equation}\label{ga:interior}
 \widetilde j_e=B_{e,l}+A_{e,l}+\delta_e,
 \qquad \widetilde j_i=K_{i,l}-\tfrac12\sigma^2|b_i|^2 .
\end{equation}
The identity is valid also when $j_e$ is only the bounded-range
part of an exact expansion. The other factors of the expansion
are unchanged. On the boundary of the selected region retain
\eqref{ga:shift} itself. The term $A_{e,l}$ need not be small
there. Restoring the original integral on a whole patch uses
the exact identity, with the same $D_{\alpha,l}$ on its common
interior. In particular a cut in the list must be made
\emph{after} the redistribution on each system.

\subsection{The common-radius terms and the Gaussian pressure}

Take $l$ dyadic and larger than a sufficiently large polynomial
in $R_+$, with $l$ bounded above by a fixed polynomial in $R_-$.
Take $t$ above a sufficiently large polynomial in $l$.
Write $B_{e,l}^{\rm c},K_{i,l}^{\rm c}$ for
\eqref{ga:reopt}--\eqref{ga:site} on their respective balls
when every radius equals $R_+$. Let $c_{e,l}$ be the centered
linear pressure contribution on the same edge ball, defined in
Corollary~\ref{lh:list}. Thus the sign convention is
$c_{e,l}=\mathbb E_{\rm ord}(\psi_H-\psi_{H+e})$.
Write $\beta^i$ for the centering tilt on the full induced
radius-$l$ ball at $i$, including all the specified edges there.

\begin{proposition}\label{ga:common}
Uniformly on the free data described above,
\begin{align}
 |B_{e,l}-B_{e,l}^{\rm c}|
  &\le C e^{-c R_-^2/\sigma^2},                         \label{ga:edgegrid}\\
 |B_{e,l}^{\rm c}+c_{e,l}|
  &\le P(l)/t+C e^{-c R_-^2/\sigma^2}.                   \label{ga:edgecurve}
\end{align}
Suppose in addition that
\begin{equation}\label{ga:match}
    |b_x-\beta^i_x|\le\varepsilon
       \quad\big(\operatorname{dist}(x,i)\le l/2\big),
  \qquad 0\le\varepsilon\le l^{-10}\sigma^{-2}.
\end{equation}
Then
\begin{align}
 |K_{i,l}-K_{i,l}^{\rm c}|
     &\le C e^{-c R_-^2/\sigma^2},                       \label{ga:sitegrid}\\
 |K_{i,l}^{\rm c}|
     &\le P(R_+) |b_i-\beta^i_i|.                       \label{ga:sitecurve}
\end{align}
All estimates except \eqref{ga:sitecurve} remain valid for
individual derivatives through order five in $s,n,b$ with
changed exponential constants and $P(l)/t$ replaced by
$P(l)t^{-1/6}$. To differentiate \eqref{ga:sitecurve} after
substitution one uses a uniform bound on an open set,
as specified below.
\end{proposition}

\begin{proof}
For $G=H,H+e$ the tilt $\beta_G$ centers the linear law on the
whole edge ball. It has at most $C(1+l)^8$ sites. Thus
$\lambda(1+l)^8(1+R_+)^2$ is small by the choice of $t$.
Apply \eqref{hc:finite} with $\xi=0$ to the two arrays of kernels
and then to the unrestricted Gaussian. The constants $\sum_i C_i$ cancel in
each insertion. Subtracting the two logs and averaging proves
\eqref{ga:edgegrid}--\eqref{ga:edgecurve}.

For the site term, replace each interpolated tilt
$\beta^i+v(b-\beta^i)$ outside the central half of the ball
by $\beta^i$. The change in $\partial_{b_i} U$ costs at most
\eqref{hc:stretched}, by restriction to the common radius-$l/3$
ball as in Lemma~\ref{ga:loc}. The remaining deviation $\xi$ from
$\beta^i$ satisfies $\|\xi\|_2\le C(1+l)^4\varepsilon$.
The two arrays now give derivatives differing by at most
$Ce^{-cR_-^2/\sigma^2}$ by the derivative assertion following
\eqref{hc:finite}. Integration in $v$ proves \eqref{ga:sitegrid}.
The moment bound on $\partial_{b_i}U$ gives \eqref{ga:sitecurve}
directly.

To transfer the first three small bounds to derivatives,
use \eqref{lh:diff} with step a sufficiently small inverse
polynomial times the sixth root of the value bound, which we may
take at most one. The crude sixth derivatives are polynomial
by Lemma~\ref{ga:loc} and Proposition~\ref{he:regular}.
In \eqref{ga:sitegrid} allow twice the threshold
$l^{-10}\sigma^{-2}$ in \eqref{ga:match} in the proof.
The required margin then holds in an inverse polynomial
neighborhood by implicit differentiation on the finite ball.
This proves the claims.
\end{proof}

For clarity, suppose a smooth choice of the local backgrounds
gives inputs $s,n,b$ depending on observations in a polynomial
number of coordinates. Suppose their individual derivatives
through order $1\le q\le6$ are polynomially bounded and the data
remain admissible on an inverse polynomial neighborhood.
If $|b_i-\beta^i_i|\le\zeta\le1$ throughout this neighborhood,
then \eqref{lh:diff} and \eqref{ga:sitecurve} give the bound
$P(l)\zeta^{1/q}$ for the individual derivatives of
$K_{i,l}^{\rm c}$ through order $q-1$, with the polynomial
enlarged to include all the stated losses. Use a step equal to
a sufficiently small inverse polynomial times $\zeta^{1/q}$.
When $\zeta=0$, use equality throughout the neighborhood.
The same argument applies to \eqref{ga:edgecurve} after
substitution.

\paragraph{Signs and one-site constants.}
On passing neighborhoods the desired regular \emph{negative}
log terms, apart from pressure and constants, are
\begin{equation}\label{ga:regular}
   -B_{e,l}^{\rm c},\qquad
   \frac{\sigma^2}{2}|b_i|^2-K_{i,l}^{\rm c}.
\end{equation}
Thus the corrections to the centered list $c_{e,l}$ and the
mass $|Y_i-M_i|^2/(2\sigma^2)$ are
$-B_{e,l}^{\rm c}-c_{e,l}$ and $-K_{i,l}^{\rm c}$.
In particular there is no Gaussian site subtraction from
$c_{e,l}$ in this convention.
Under \eqref{ga:match}, by \eqref{ga:interior}, \eqref{ga:Asmall}
and Proposition~\ref{ga:common}, the errors between the shifted
physical log list
and the negatives of \eqref{ga:regular} are at most
$Ce^{-cR_-^2/\sigma^2}$ plus any prior errors $|\delta_e|$.
This last bound on the effect of the grid is separate from
the algebraic curvature error.

\paragraph{Use on a comparison patch.}
We record two consequences of this convention.
First take an auxiliary compact law with prescribed offsets and
normals, tilt $\beta_E$, and with outside factor
$\exp(-\sum_i|d_i|^2/(2\sigma^2))$ multiplying the unnormalized
weight divided by the kernel normalizers. Here $d_i$ denotes
an arbitrary vector in the outside factor alone. The compact
barrier center stays at $\sigma^2\beta_{E,i}$. Select every center
using the actual induced neighborhoods. Before the shift
its no-edge log terms are
$\sigma^2|\beta_{E,i}|^2/2-|d_i|^2/(2\sigma^2)$.
After \eqref{ga:shift} they are
$K_{i,l}-|d_i|^2/(2\sigma^2)$, with $K_{i,l}$ evaluated at
the restriction of $\beta_E$. Lemma~\ref{ga:beta} and
\eqref{ga:site} bound this $K_{i,l}$ by
$\mathfrak e(l;R_+)$. By \eqref{ga:interior} and
Proposition~\ref{ga:common} the shifted lists satisfy
\begin{align}
 -\widetilde j_e
  &=c_{e,l}+O(P(l)/t+e^{-cR_-^2/\sigma^2}),\notag\\
 -\widetilde j_i
  &=|d_i|^2/(2\sigma^2)+O(e^{-cR_-^2/\sigma^2}).
                                                        \label{ga:aux}
\end{align}
For this assertion one only needs the growth and rank assumptions
in balls of radius $10l$ for the local formulas, the centering
tilt estimate there, and compact locality for $j_e$ with respect
to balls of radius $l$ in the chosen metric.
The comparison graphs in the proof of \eqref{ga:Asmall} have
radius at most $4l+10$. The bound of Lemma~\ref{ga:beta} requires
the volume hypothesis only within its comparison ball by the proof
of Proposition~\ref{lh:main}.

Second, in an actual conditional law one can omit all centers
within $3l+10$ of pins from the selection and use \eqref{ga:shift}
elsewhere. This applies with any additional locally specified
exclusions. When two such calculations agree on an interior
neighborhood, all their shifts there agree exactly. If the
local independent parameters instead differ by at most
$\delta$ on the neighborhood, the changes to the shifts there
are at most $P(l)\delta$, provided the selections agree and
the interpolating data are admissible. Indeed these shifts use
only the finite-ball formulas with the polynomial derivative
bounds of Lemma~\ref{ga:loc}. These conclusions concern the
changes to the list. One still compares the original compact
insertions by Lemma~\ref{hc:stretch}. This permits the actual and
auxiliary integrals to be compared across a common regular shell
while keeping the exact sums on the two respective interiors.

\section{An intrinsic grid and feasible conditional positions}\label{gr:sec}

Pieces of the same color must be far apart. At each stage,
arbitrary positions in the supports of the later kernels must
leave strict slack for the earlier pieces. To achieve both,
we assign disjoint pieces of overlapping lattice polytopes to
the colors, but move particles using each full polytope.

\subsection{A displacement supported on a polytope}

In an ordinary $E_8$ chart let $\mathcal R$ denote the 240 roots,
and let $\mathcal R_+$ contain one from each antipodal pair.
Use the graph joining sites whose difference is a root. The
zonotope
\[
 Z=\sum_{r\in\mathcal R_+}[-r,r]
\]
is the Minkowski sum of the indicated segments. It is independent
of the choices of signs and invariant under all lattice isometries
fixing zero. For an integer $L\ge 1$ and a lattice site $a$, set
\[
 B_a=E_8\cap(a+2LZ),\qquad
 w_a(y)=\mathbf1_{B_a}(y)\frac{a-y}{L}.
\]
There is a fixed $D\ge 1$ such that $B_a$ contains the graph ball
of radius $2L$ about $a$, lies in the graph ball of radius $DL$,
and $|w_a|\le D$. Indeed $Z$ contains all the roots, and graph
distance is bounded by a constant times Euclidean distance on
lattice sites by expansion in a fixed basis of roots.

\begin{lemma}\label{gr:field}
For $e=y-x\in\mathcal R$ and $n=e/\sqrt2$ one has
\[
 n\cdot(w_a(y)-w_a(x))\ge
 \begin{cases}
  1 &\text{if exactly one endpoint belongs to }B_a,\\
  -\sqrt2/L &\text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
Reflecting in $e^\perp$ preserves the roots by integrality of
the lattice and therefore preserves $Z$. Every nonempty fiber
of $2LZ$ parallel to $e$ has the form
$u+[-s,s]e$, with $u\perp e$ and $s\ge2L$. The lower bound
on $s$ follows by separating the summand $2L[-e,e]$.
If $x\notin B_a$ and $y\in B_a$, the coefficient of $e$
in $y-a$ is at most $1-2L$. Thus
$n\cdot w_a(y)\ge\sqrt2(2L-1)/L$. Reversal proves the exit
case. When both sites are inside, the difference equals $-e/L$.
\end{proof}

Thus the fields add at a shared boundary even if several blocks
overlap and have different face normals.

\subsection{Construction and coverage}\label{gr:construction}

Consider a finite graph of bounded degree with a specified set of
exceptions. Write $\rho(x)$ for the radius of an ordinary lattice
chart around $x$ avoiding the exceptions. By an ordinary chart
we mean a graph ball identified with the corresponding ball of
$E_8$, with its regular cells and their reference coordinates,
such that changes of chart in the interior are lattice isometries.
Only fixed multiples of $L$ are tested. At each vertex take
independent uniform labels, one for each round, before choosing
observations or kernel radii.

\begin{proposition}\label{gr:grid}
There is a fixed number $m$ of colors. For any fixed positive
integer $J$, all sufficiently large $L$, and any positive integer
$T$ of rounds, there is a covariant rule with dependence radius
$C_J(T+1)L$ producing centers $a$, their full blocks $B_a$,
colors $i(a)\in\{1,\ldots,m\}$, assigned pieces $P_a$, and a
residual set $U$. It has the following properties.
\begin{enumerate}
\item The nonempty pieces and $U$ partition the vertices.
A piece lies in its full block. Each full block has diameter
at most $2DL$ and contains at most $CL^8$ sites. Different full
blocks of one color have distance at least $2L$.
\item Join centers if their full blocks intersect or are at graph
distance one. This graph has bounded degree, and the blocks within
$J$ steps of any center, together with their nearest neighbors,
fit in one ordinary chart. These data use a bounded number of
relative centers in a lattice ball of radius $C_JL$.
\item For a fixed $A_J$ there are failure events $F_x$ such that
\[
 U\subset\{x:\rho(x)<(A_J+10)L\}\cup\{x:F_x\}.
\]
For prescribed $x_1,\ldots,x_b$ with $\rho(x_i)\ge(A_J+10)L$
and pairwise distances exceeding $C_J(T+1)L$,
\[
 \mathbb P\left(\bigcap_{i=1}^b F_{x_i}\right)\le e^{-cTb}.
\]
The number of colors, the degree bound, and the bound on the
size of a piece are independent of $J,T,L$ apart from the
displayed factor $L^8$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $K=2D+5$. Choose $A_J$ larger than
$10(J+2)(K+10)$. A vertex with $\rho(x)\ge A_JL$ is eligible
to propose. In each round each eligible vertex independently
proposes with probability $L^{-8}$, using fresh labels.
Accept a proposal if no other proposal of the round lies within
distance $KL$ and no previously accepted center lies within
distance $L$. Keep every accepted center. The centers are then
mutually more than $L$ apart. Each has at most a fixed number
$M$ of centers within distance $KL$, by packing the disjoint
balls of radius $\lfloor L/3\rfloor$ in its chart.
This uses the upper and lower bounds of constant multiples of
$r^8$ for the size of a lattice graph ball of radius $r\ge1$.

At acceptance give a center the least color unused by earlier
centers within distance $KL$. Simultaneous acceptances are
farther apart than $KL$, so $m=M+1$ colors suffice.
Full blocks of one color have distance at least $(K-2D)L>2L$.
The construction of a full block is unchanged under the choice
of chart by the invariance of $Z$. Define
\begin{equation}\label{gr:priority}
 P_a=B_a\setminus\bigcup_{i(a')<i(a)}B_{a'},\qquad
 U=\left(\bigcup_a B_a\right)^c .
\end{equation}
Keep empty pieces as labels with unit integral. An edge of the
graph of centers has length at most $2DL+1$ in the original graph.
The assertions about chart size and degree follow by the choice
of $A_J$ and the same packing estimate. In this chart the blocks
and the assigned pieces can be reconstructed from the relative
center vectors and colors, including a further layer of centers
for \eqref{gr:priority}. Each relative center in this list has
at most $C_J L^8$ choices once the chart at the first center is
given. In particular a fixed number of iterations of taking all
incident blocks gives a bounded number of pieces. No bound on
growth at arbitrary distances in the original graph is used.

Take $F_x$ to mean that there is no accepted center within $2L$
of $x$. Suppose $\rho(x)\ge(A_J+10)L$. Until a center is accepted
within $2L$, every site of the ball of radius $\lfloor L/3\rfloor$
about $x$ is eligible and farther than $L$ from earlier centers.
Given all past rounds the probability of a unique proposal there
and none elsewhere in the ball of radius $(K+1)L$ is at least
\[
 cL^8 L^{-8}(1-L^{-8})^{CL^8}\ge c'>0 .
\]
That proposal must be accepted. Hence $\mathbb P(F_x)\le e^{-c'T}$,
and the inner balls of the blocks give the asserted inclusion
for $U$. One round reads labels and earlier decisions within
$KL$ and checks eligibility in charts of radius $A_JL$.
Computing the pieces adds only $O(L)$ to the total range.
Choose $C_J$ so that the total dependence radius is at most
$C_J(T+1)L/2$. The separated events then use disjoint labels.
\end{proof}

\subsection{Permanent pins and the order of integration}

Orient the graph of centers from lower to higher color.
Every directed path has at most $m-1$ steps. First pin the
residual and all blocks meeting or at distance one from the
residual. Additional blocks may be pinned. Take the upward
closure of these choices, meaning all centers reachable by directed
paths from the selected centers. Pinning a block fixes its assigned
piece. The number of blocks pinned per starting block or residual
site is bounded by a constant, since the degree and $m$ are fixed.
The range of this extra rule is at most $C L$ given the initial
choices. This construction uses adjacency of the \emph{full} blocks.

At a stage $k$ temporarily pin all remaining pieces of colors
strictly larger than $k$. The pinned centers are again upward
closed. Call the other centers active. Two properties will be
used.
\begin{enumerate}
\item An active full block contains no pinned site. If a vertex
of the block belonged to a pinned piece of earlier color, its
owner would have forced the block to be pinned. A later color
cannot own such a vertex by \eqref{gr:priority}.
\item At a crossing edge from a pinned vertex $x$ to a free
vertex $y$, if $i$ is the color of the owner of $y$, then
the owner of $x$ has color $j>i$. Indeed the residual has
no free neighbor, and $j<i$ would force the owner of $y$
to be pinned. Equality is excluded by separation.
\end{enumerate}
Thus the active vertices form the union of the active full
blocks. These facts hold also for any other upward closed set
of pins containing the permanent pins.

One may omit any active vertices by deleting their incident
constraints, and delete any further constraints. Only edges
with at least one remaining free endpoint are imposed. For the
displacement below, first use \emph{all} active full blocks,
including those whose assigned pieces were omitted, then
restrict to the retained vertices. Thus a partial chart needs
the extra layer of full blocks meeting those vertices.

\subsection{Feasibility at all stages}\label{gr:feasibility}

Fix $a_0>0$ and $C_0\ge1$. Take radii
$R_1,\ldots,R_m$ with
\begin{equation}\label{gr:scales}
 R_i\ge K_0R_{i+1},\quad R_m\ge K_0 C_0(1+\sigma^2),
 \qquad L\ge K_0(1+R_1/a_0),
\end{equation}
where $K_0$ is a sufficiently large absolute constant. The radii
can in particular be fixed multiples of a common polynomial in
$\sigma$. Write $R(y)$ for the radius of the piece owning $y$.
Let $M$ be background positions in thermal units, with the
prescribed period shifts in edge differences. Assume
$|Y_y-M_y|\le C_0\sigma^2$ for the observations at free vertices
and incident pins, and $|X_x-Y_x|\le R(x)$ at these pins.
On each retained edge $xy$ suppose
\[
 |M_y-M_x|\ge\sqrt2\,t+a_0,\qquad
 n_{xy}=\frac{M_y-M_x}{|M_y-M_x|}.
\]
For each active block $B_b$ suppose there is an orthogonal
matrix $Q_b$ such that on every retained edge having at least one
endpoint in that block,
\begin{equation}\label{gr:angle}
 |n_{xy}-Q_b(y-x)/\sqrt2|\le\epsilon,
 \qquad \epsilon\le K_0^{-1}\min(1,a_0/R_1).
\end{equation}
The difference $y-x$ on the left is in the chart at $b$.
For instance these angle bounds hold if on the regular charts
all reference simplex gradients are within a fixed constant of
$(t+u)SO(8)$ for bounded $u$, and $t$ exceeds a sufficiently
large constant times $L(1+R_1/a_0)$. Adjacent rotations then
differ by $O(1/t)$ by evaluation on a common facet. The coned
cells have fixed shapes and bounded vertex stars, so following
a path of $O(L)$ lattice edges requires only $O(L)$ such
comparisons.

\begin{lemma}\label{gr:feasible}
Under these assumptions there are positions $\widetilde M$
equal to $X$ on the incident pins, with
\begin{align*}
 |\widetilde M_y-Y_y|&\le 3R(y)/8
 &&\text{on free vertices},\\
 |\widetilde M_y-\widetilde M_x|&\ge\sqrt2\,t+a_0/2
 &&\text{on all retained edges}.
\end{align*}
The choice can be made simultaneously on the entire active
set if the assumptions hold there. At stage $k$, free sites
move from $M$ by at most $R_k/4$ unless they belong to an
active full block at distance one
from a permanently pinned site.
\end{lemma}

\begin{proof}
For an active block $B_b$ of color $i$ put $r_b=R_i$ if it
has a vertex within one step of a permanently pinned site,
and $r_b=R_k$ otherwise. Thus $r_b\le R_i$. For a general
upward closed pin set one can simply take $r_b=R_i$ everywhere.
On free vertices set
\begin{equation}\label{gr:move}
 \widetilde M_y=M_y+\alpha\sum_{b\ {\rm active}}
                 r_b Q_b w_b(y)
\end{equation}
for a sufficiently small fixed $\alpha>0$. At most $m$ terms
are nonzero. Each of them has $r_b\le R(y)$ by the assignment
rule. Take $\alpha mD\le1/4$. This gives the required position
bounds, including the improvement away from permanent pins.

On an edge between free vertices, Lemma~\ref{gr:field} and
\eqref{gr:angle} give
\[
 n_{xy}\cdot(\widetilde M_y-\widetilde M_x)
 \ge |M_y-M_x|-2m\alpha R_1(\sqrt2/L+2D\epsilon).
\]
The loss is at most $a_0/2$ by \eqref{gr:scales} and
\eqref{gr:angle}. On a crossing step directed from a pin $x$
to a free site $y$, each contributing block contains $y$ and
excludes $x$. Thus every summand gives a projection at least
$\alpha r_b(1-D\epsilon)$. For the owner $b$ of $y$ we have $r_b\ge K_0 R(x)$. Indeed
for a permanent pin $r_b=R_i$ with $i<j$, while for a temporary
pin $r_b\ge R_k$ with $k<j$. Consequently
\[
 n_{xy}\cdot(\widetilde M_y-X_x)
 \ge |M_y-M_x|+\alpha K_0 R(x)(1-D\epsilon)
                -R(x)-C_0\sigma^2.
\]
This is at least $|M_y-M_x|$ for sufficiently large $K_0$.
The margins permit small fixed enlargements of the pin supports
and small fixed independent changes of the observations, by
increasing $K_0$ once. No consistency between matrices chosen
in different blocks is required beyond \eqref{gr:angle}.
\end{proof}

\section{Successive integration of a bounded number of colors}
\label{dc:section}

The stretched exponential error for an insertion on a ball
does not absorb a cost exponential in the ball's volume.
We instead integrate one color at a time, following the block
decimation idea of Bertini, Cirillo and Olivieri \cite{dc:BCO}.
After the first integration the effective logs are signed sums.
The key step is to identify their one-piece normalizers, up to
small errors, with ratios of ordinary integrals on larger
collections of pieces.

Use the grid of Proposition~\ref{gr:grid} of length $l=L$,
with permanent pins as in Section~\ref{gr:sec}. The piece graph
joins centers of intersecting or adjacent \emph{full} blocks.
Keep it fixed under omissions of pieces or contacts. Integrals
use the \emph{assigned} pieces. There are $m$ colors and fixed
degree bound $d$. Pieces of one color are at distance at least
$2l$ in the original graph. Take $J>10(1+m)4^m$ in the grid
construction.

Assume Lemma~\ref{gr:feasible} and the size conditions of
Lemma~\ref{hc:stretch} for the pin version with slack $a_0/2$,
in particular $t\ge P_0(R_+)$ with $R_+=R_1$, $R_-=R_m$.
Normalize all free kernels. Choose $l$ above a sufficiently
large polynomial in $R_+$ that \eqref{hc:stretched} at $l/2$,
including the polynomial factors below, is bounded by
$\exp(-c l^{1/8})$. The volume growth bound is needed only
on the grid charts.

\begin{proposition}\label{dc:block}
At any positions of permanent pins in the prescribed supports,
the log integral over the remaining sites, imposing contacts
with at least one free endpoint, is the sum of bounded-range
contributions and an absolutely convergent connected expansion.
The bounded-range list has a bounded number of terms per piece.
Each term uses a bounded number of neighboring layers of the
piece graph. Its value and individual observation derivatives
through order six are bounded by a polynomial in $l$, and these
quantities are continuous in the pin positions. Derivatives
are taken at fixed piece assignments, contact mask and pin
positions.

Each connected term of order $p\ge1$ depends only on a
connected union of at most $Cp$ pieces and their incident pins.
Connectedness here is in the fixed piece graph.
For any particular piece the sum of the absolute bounds on the
order-$p$ terms reading it is at most $\exp(-cp l^{1/8})$.
There are at most $C^p$ types of such terms at a specified piece
and order. The same assertions hold for the difference on adding
one contact with a free endpoint. For this difference the
determining neighborhood of every nonzero term includes a
piece containing a free endpoint. No derivative of the connected
terms is asserted.
\end{proposition}

\begin{proof}
Fix any mask of present constraints. Write $\mathcal C_k$ for
the free pieces of color $k$ and $\mathcal C_{<k},\mathcal C_{>k}$
for the corresponding unions. For $D$ contained in a prefix
of free colors and $W$ in the strict suffix, define $F(D\mid W)$
as the log integral over $D$ with normalized kernels, internal
contacts, and contacts to $W$ and permanent pins. Positions on
$W$ are arbitrary in their kernel supports. Omit other pieces
and all contacts between fixed positions. Thus $F(\varnothing
\mid W)=0$. Write $W+a$ for adding a fixed piece $a$.

For $a\in\mathcal C_j$ put
\[
 R_j'=4^j,\qquad
 D_a=\{b\in\mathcal C_{<j}:
                     \operatorname{dist}_{\rm pieces}(a,b)\le R_j'\}.
\]
If earlier pieces have been omitted, intersect this domain with
the pieces still in use, keeping distances in the fixed piece
graph. For $W\subseteq\mathcal C_{>k}$ put
\begin{equation}\label{dc:leading}
 \mathcal L_k(W)=
 \sum_{j\le k}\sum_{a\in\mathcal C_j}
       \{F(D_a\cup\{a\}\mid W)-F(D_a\mid W)\}.
\end{equation}
Sum only over included pieces. Each log integral uses $O(l^8)$
sites in one chart. It lies between $-P(l)$ and zero, by
integrating in fixed small balls about the strictly feasible
positions of Lemma~\ref{gr:feasible}, where all barriers vanish.
Corollary~\ref{hc:pins} and Lemma~\ref{hc:stretch} give the
derivative bounds and continuity.

We prove inductively for the integral on colors through $k$,
with $W$ fixed, an exact representation
\begin{equation}\label{dc:stage}
  e^{F(\mathcal C_{\le k}\mid W)}
    =\exp\{\mathcal L_k(W)\}
             \mathbb E_{\nu_{\le k}}\exp\Big\{\sum_\gamma r_\gamma\Big\}.
\end{equation}
Here $\nu_{\le k}$ draws colors in descending order, with pieces
of each color independent given the later colors. Each probability
kernel depends only on later variables in a bounded piece
neighborhood and the incident permanent pins. There are boundedly
many $r_\gamma$ per piece, of bounded range in the piece graph
and size at most $e^{-c l^{1/8}}$. The induction allows arbitrary
omissions and choices of $W$. Stage zero is immediate.

\paragraph{Separating the current color.}
Given the positions on color $k$ and $W$, apply the stage $k-1$
formula with fixed pieces $W\cup\mathcal C_k$. For each constituent
$F(D\mid W\cup\mathcal C_k)$ of \eqref{dc:leading} use
\begin{align}
 F(D\mid W\cup\mathcal C_k)
 &= F(D\mid W)+\sum_{a\in\mathcal C_k}
       \{F(D\mid W+a)-F(D\mid W)\}+r_D .               \label{dc:split}
\end{align}
Only pieces touching $D$ can affect this formula. Their number
is bounded. To estimate the remainder insert contacts to successive
pieces, and within a piece insert them one by one.
For each such contact compare its log increment with and
without the contacts to the preceding pieces of that color.
The systems agree to distance at least $l/2$ around the insertion
because distinct pieces of color $k$ have distance at least $2l$.
The increments are within \eqref{hc:stretched} of the same
local increment. The ambient metric can use the chart with
omitted vertices retained for distances only. There are at most
$Cl^8$ contacts. Summing gives $|r_D|\le e^{-c l^{1/8}}$,
uniformly in all fixed coordinates. Include this as a new
factor with the sign of its summand in \eqref{dc:leading}.

\paragraph{The current normalizers.}
Write $w_a(x_a\mid W)$ for the product on piece $a$ of its
kernels, internal constraints and contacts to $W$ and permanent
pins. There are no contacts to other pieces of color $k$ in
this weight. Put
\[
 P_a(x_a\mid W)=\mathcal L_{k-1}(W+a)-\mathcal L_{k-1}(W),
 \qquad N_a(W)=\int w_a(x_a\mid W)e^{P_a(x_a\mid W)}\,dx_a .
\]
Only terms within distance $R_{k-1}'+1$ of $a$ contribute to
$P_a$, and each uses only a fixed number of neighboring layers.
The normalizer is finite and positive by feasibility and the
finite bounds on the log integrals. Use $N_a^{-1}w_a e^{P_a}$
as the probability density at $a$. All data in this kernel
are within $2R_{k-1}'+2$ layers of $a$. After \eqref{dc:split} the
constant log outside these kernels is
$\mathcal L_{k-1}(W)+\sum_{a\in\mathcal C_k}\log N_a(W)$.
All preceding random factors are retained, using their original
conditional probability kernels given these positions.

We claim
\begin{equation}\label{dc:normalizer}
 \log N_a(W)=F(D_a\cup\{a\}\mid W)-F(D_a\mid W)+r_a(W),
 \qquad |r_a(W)|\le e^{-c l^{1/8}} .
\end{equation}
To verify this, compute $P_a$ after restricting all earlier
colors to $D_a$. In either calculation a summand can change
on fixing $a$ only if its domain touches $a$. Its center $b$
is then at distance at most $1+R_{k-1}'$, so its entire unrestricted earlier domain
lies within distance $1+2R_{k-1}'\le R_k'$. Thus all terms that
can contribute are identical in the two calculations. For
$k=1$ the earlier list is empty. Apply induction on $D_a$
with fixed pieces $W+a$ and with fixed pieces $W$.
There are only a bounded number of earlier pieces there, so in
each of these two computations the absolute value of the log
expectation in \eqref{dc:stage} is bounded by
$Ce^{-c l^{1/8}}$ by the uniform estimates on the factors.
Subtraction gives
\[
  P_a(x_a\mid W)=F(D_a\mid W+a)-F(D_a\mid W)
                          +O(e^{-c l^{1/8}}).
\]
This holds pointwise throughout the support. Multiplying the
exponential by $w_a$ and integrating proves \eqref{dc:normalizer}.
Use the exact difference in \eqref{dc:normalizer} as $r_a$.
It depends only on the fixed neighborhood and on $W$. Together
with the signed remainders of \eqref{dc:split} this gives
\eqref{dc:stage}. Each earlier factor occurs once. The number
of colors is fixed, so constants in these bounds are uniform.

\paragraph{Connected terms.}
At the last stage set $v_\gamma=e^{r_\gamma}-1$.
Choose $\epsilon_l=e^{-c l^{1/8}}$ with $c$ decreased so
$|v_\gamma|\le\epsilon_l$. Generate each conditional draw from
an independent uniform variable at its piece, using the sampled
later positions as arguments. For each factor include those
later arguments, the arguments of their kernels and so on, for
at most $m$ steps. Take a whole ball in the piece graph containing
these dependencies and all labels of the defining integrals.
Its radius is bounded, since each step adds at most $2\cdot4^m+2$
layers. Use the same balls for every contact mask, including
labels for zero remainders. Families with disjoint balls now
depend on disjoint uniform variables. The graph of intersecting
balls has bounded degree, denoted again by $d$.

For $\nu=\nu_{\le m}$ and a subset $S$ of the factors
let $Z_S(z)=\mathbb E_\nu\prod_{\gamma\in S}(1+zv_\gamma)$.
For a fixed $\gamma\in S$ and a nonempty connected set
$T\subseteq S$ write $N[T]$ for its closed neighborhood in the
overlap graph. Expanding the product and grouping by the component
of $\gamma$ gives
\[
 Z_S=Z_{S\setminus\{\gamma\}}+
 \sum_{\substack{T\subseteq S\text{ connected}\\\gamma\in T}}
       z^{|T|}\mathbb E_\nu\left[\prod_{i\in T}v_i\right]
                                    Z_{S\setminus N[T]} .
\]
For $|z|\le c_d/\epsilon_l$ all ratios
$Z_S/Z_{S\setminus\{\gamma\}}$ differ from one by at most
$1/2$ by induction. In fact the ratio of the smaller partition
function in each summand to $Z_{S\setminus\{\gamma\}}$ is bounded by
$2^{(d+1)|T|}$ by deleting one factor at a time. The connected
sets through a root number at most $(d+2)^{2|T|}$ by tree traversal.
Choose $c_d$ small and sum a geometric series. Thus the analytic
logarithm normalized to vanish at zero satisfies $|\log Z_S(z)|\le C|S|$ on
that disk, by telescoping these ratios.

For each nonempty $S$ define
\[
  \Phi_{S,p}=[z^p]\sum_{U\subseteq S}(-1)^{|S\setminus U|}
                                          \log Z_U(z) .
\]
It vanishes for disconnected $S$ by factorization, and for
$p<|S|$ by the product expansion at zero, since every factor
must occur. Cauchy's estimate gives
$|\Phi_{S,p}|\le C|S|2^{|S|}(\epsilon_l/c_d)^p$.
For large $l$ the disk contains $z=1$. Summing by inclusion
and exclusion gives the exact identity
\[
 F(\mathcal C_{\le m}\mid\varnothing)
 =\mathcal L_m(\varnothing)
  +\sum_{p\ge1}\ \sum_{\substack{S\ {\rm connected}\\1\le|S|\le p}}
      \Phi_{S,p}.
\]
The logarithm at one is real by positivity on $[0,1]$.
Only boundedly many balls contain a prescribed piece, hence
at most $C^p$ connected sets of size through $p$ read it.
Each such set uses at most $Cp$ pieces, and summing the
coefficient bounds costs at most $C^p\epsilon_l^p$. For an
insertion difference use the same list of pieces and factors
with and without the edge. A term whose determining
region misses every free endpoint cancels, since all kernels
and integrals it uses are unchanged.
The remaining terms satisfy the same bounds after decreasing
$c$.
\end{proof}

\begin{corollary}\label{dc:insertion}
Let $j_e$ be the bounded-range part of the log insertion at $e$
averaged over a uniform order of the contacts with a free
endpoint. When the local data around $e$ are unpinned and
regular throughout a
sufficiently large fixed multiple of the grid length, $j_e$
agrees with the compact insertion $J_{e,l}$ of
\eqref{ga:fixed} on the unpinned radius-$l$ ball, to error
$Ce^{-c l^{1/8}}$. The error bound includes individual observation
derivatives through order five in a fixed open neighborhood of
the stated data with all margins retained.
\end{corollary}

\begin{proof}
Restrict to a bounded number of whole pieces surrounding $e$,
keeping all incident permanent pin constraints and deleting
outgoing free constraints. Take enough layers so that every
bounded-range summand of the insertion and the radius-$l$
ball about $e$ are unchanged in the given ambient chart.
For the latter ball one may include all pieces meeting a
slightly larger chart ball, a bounded number by center packing.
The relative order restricted to any subset is uniform.
The finite restricted system satisfies feasibility by deletion.
Restoring its connected terms in the insertion costs at most
$Ce^{-c l^{1/8}}$ by Proposition~\ref{dc:block}. Now restrict
the genuine insertion to its radius-$l$ ball by
Lemma~\ref{hc:stretch}. This proves the value bound.
Both approximations have polynomial bounds through six
individual observation derivatives. Indeed in the physical
$X$ coordinates only the kernels depend on the observations,
so the compact moment estimates apply without differentiating
any feasible background. Apply \eqref{lh:diff} with step a
small multiple of the sixth root of the value bound.
\end{proof}

\guide{Convex continuation and observations}

\section{A convex continuation in the cell gradients}\label{hx:section}

We extend the contact energy to independent matrices on the
simplices of each regular cell. The extension has bounded
Hessian. Where the contact law applies it includes a small
multiple of signed volume, constant under compatible variations
with fixed boundary data. This use of a null Lagrangian goes
back to lattice polyconvexity in Friesecke and Theil \cite{hx:FT}.
See also the discrete matching theorem of Conti, Dolzmann,
Kirchheim and M\"uller \cite[Theorem 4.2]{hx:CDKM} and its
continuum counterpart \cite[Lemma 2.2]{hx:NS}. Here the contact
law couples many cells. We first separate a scalar convex part
and then construct the continuation cell by cell.

\subsection{The variables of a cell}\label{hx:cell}

Use thermal units, with hard distance $\sqrt 2\,t$. Write $C$
for an original cell of the $E_8$ tessellation and $v_C$ for its
reference volume. In a cross polytope cone each facet to the
arithmetic mean of the vertices. Write $T$ for a simplex in
this subdivision or the original simplex for a simplex cell.
An array $G_C=(G_T)_{T\subset C}$ of independent real $8\times 8$
matrices has cell norm
\[
 |G_C|_C^2=v_C^{-1}\sum_{T\subset C}v_T |G_T|^2 .
\]
Thus the weights within a cross polytope are all $2^{-8}$.
In global estimates use the ordinary sum of squared matrix norms.
All comparisons between these conventions have absolute constants.

Within $C$, compatibility means that $G_T$ are gradients of
the affine interpolants of a single set of vertex values, using
the mean value at the added center. Let $\Pi_C$ be orthogonal
projection onto this subspace. Put
\[
 A_C=v_C^{-1}\sum_{T\subset C}v_TG_T,\qquad
 N_C=G_C-A_C,\qquad Z_C=(I-\Pi_C)G_C .
\]
A single matrix on a cell denotes its constant array. We use
$A_C(Y),N_C(Y),Z_C(Y)$ for the same operations on an increment.
For a simplex $G_C=A_C$.

Take the vertices of a cross polytope in orthonormal material axes
to be $\pm e_i$, and write their image values as $a_i\pm b_i$.
Set $w_i=a_i-\bar a$, where $\bar a=\frac18\sum_i a_i$.
A cone simplex is indexed by $\varepsilon\in\{-1,1\}^8$,
the signs of its facet vertices. The columns of the gradient
are $b_i+\varepsilon_i w_i$. Thus on compatible arrays $A_C$
has columns $b_i$, and $|N_C|_C^2=\sum_i|w_i|^2$.
Multilinearity in the columns gives
\begin{equation}\label{hx:cross}
  2^{-8}\sum_{\varepsilon}\det G_\varepsilon=\det A_C .
\end{equation}
Indeed each product containing at least one sign has mean zero.
Consequently the function
\begin{equation}\label{hx:det}
     \mathcal D_C(G_C)=v_C t^{-6}\det A_C
\end{equation}
equals $t^{-6}\sum_{T\subset C}v_T\det G_T$ on compatible arrays.
The differentials also agree on \emph{all} increments at a
constant array. For a compatible position map with prescribed
periods and boundary values the sum of the $\mathcal D_C$ is
constant under free variations. One can integrate the determinant
simplex by simplex using its oriented boundary formula. The
contributions from interior facets cancel, and the variation
has zero trace on the exterior boundary. Equivalently, on a
completed torus one may use the signed volume identity, keeping
the other simplices fixed.

Orient an original cell edge $e=ij$ of material vector $r_e$,
$|r_e|=\sqrt2$. Define $L_{Ce}G_C$ to be the difference from
$i$ to $j$ in the map with gradients $\Pi_C G_C$. Equivalently
read $(\Pi_CG_C)_T r_e$ on any incident simplex of that cell.
Put
\[
 s_{Ce}=|L_{Ce}G_C|-\sqrt2\,t,\qquad
 d_C=\min_{R\in SO(8)}|G_C-tR|_C .
\]
Use $n_{Ce}=L_{Ce}G_C/|L_{Ce}G_C|$ only when $L_{Ce}G_C\ne0$.
In particular $d_C^2=\operatorname{dist}^2(A_C,tSO(8))+|N_C|_C^2$.
In a sufficiently small relative neighborhood $d_C<\epsilon t$
the nearest rotation $R_C$ is unique and smooth by the polar
decomposition. Write
\[
 S_C(Y)^2=|\operatorname{sym}(R_C^t A_C(Y))|^2+|N_C(Y)|_C^2,
 \qquad K_C(Y)=|\operatorname{skew}(R_C^t A_C(Y))|.
\]
Their squares sum to $|Y_C|_C^2$.

\begin{lemma}\label{hx:projections}
In this neighborhood,
\begin{align}
 \sum_{e\subset C}|Ds_{Ce}[Y]|^2+|Z_C(Y)|_C^2
    &\ge c S_C(Y)^2-C(d_C/t)^2|Y_C|_C^2,\label{hx:projection}\\
 |s_{Ce}|&\le C d_C,\qquad
 |D^2s_{Ce}[Y,Y]|\le C t^{-1}|Y_C|_C^2 .\label{hx:second}
\end{align}
For small enough $\epsilon$ one also has
$d_C^2\le C(\sum_{e\subset C}s_{Ce}^2+|Z_C|_C^2)$.
\end{lemma}
\begin{proof}
First set $G_C=tI$ and consider a compatible increment.
For a simplex the vanishing of the edge projections says that
the symmetric part of the increment vanishes on the eight edges
from one vertex and all their pairwise differences as a quadratic
form. Polarization in this basis gives zero. For a cross polytope,
write the increment as above. For $i\ne j$ the four choices of signs
give the equations
\[
 (\varepsilon e_i-\delta e_j)\cdot
     (w_i-w_j+\varepsilon b_i-\delta b_j)=0
             \qquad(\varepsilon,\delta\in\{-1,1\}).
\]
The linear sign coefficients force all $w_i$ to be equal, hence zero.
The constant terms give $(b_i)_i+(b_j)_j=0$ and the mixed terms give
$(b_i)_j+(b_j)_i=0$. Thus $A_C(Y)$ is skew and $N_C(Y)=0$.
This proves the first estimate at the well by finite dimensionality,
including general arrays by the term $|Z_C(Y)|_C^2$.
Rotate back and use $n_{Ce}=R_Cr_e/\sqrt 2+O(d_C/t)$.
The remaining derivative bounds follow from the length formula.
Taylor expansion at $tR_C$ with increment $G_C-tR_C$ gives the
last claim, since this increment has $K_C=0$ and the length
remainders are $O(d_C^2/t)$.
\end{proof}

\subsection{The contact list and its angular dependence}

In the scalar construction $[a,b]$ is a fixed interval of
offsets. In expressions for $Q_{b,C}$ and later for a
reference gradient $bR$, $b$ instead denotes a spacing
of order $t$. No endpoint of the clipping interval varies
with that spacing.

We specify the scalar and angular data needed for the construction.
Fix nested intervals $[a',b']\subset(a,b)$ with $a>0$ and
$b_0\in(a',b')$. Write $P(\sigma)$ for bounds polynomial in
$1+\sigma$, where $\sigma\ge1$. Suppose that on the full lattice
we have a translation covariant list of $C^5$ functions
$f_J(s,n)$ of edge offsets in $[a,b]$ and unit edge normals near
their material directions $r_e/\sqrt 2$, invariant under a common
physical rotation. Their domains include a fixed angular
neighborhood of these directions after any one rotation on the
support. We use their natural covariance under material isometries.
Each term is assigned to a center, and reads within distance $l_J$
of it. Include the placement test in the range, with a fixed
enlargement if needed. Assume that for every fixed $p$,
\begin{equation}\label{hx:moment}
  \sup_x\sum_{J:\,\mathrm{center}(J)=x}
       (1+l_J)^p\|f_J\|_{C^5}\le P_p(\sigma),
\end{equation}
where the norm bounds individual partial derivatives including
order zero. Removing a common constant per site is allowed.
It suffices to impose this for finitely many sufficiently large
$p$. At ideal normals let $F$ denote the sum, interpreted through
its derivatives on finite perturbations. Suppose
\begin{equation}\label{hx:scalar}
          |\partial_e F|\le M_0,\qquad c I\le F''\le C I
\end{equation}
on $[a,b]^E$, with fixed constants. For the list of
Corollary~\ref{lh:list} these assumptions follow from that
corollary and Theorem~\ref{st:main}. Indeed periodically extend
successively larger portions of the offsets around the support
of a finite perturbation and use \eqref{st:hessian}. The tail in
the absolute Hessian row norm tends to zero by \eqref{hx:moment},
since a radius-$l$ ball has at most $C(1+l)^8$ vertices.
The first derivative bound holds with $M_0=1/a$ by the survival
function argument preceding \eqref{st:relax}. The same conclusions
apply to any list with the stated bounds and the same full sum.

Use a complex of bounded degree with ordinary lattice charts away
from its designated exceptional set. An ordinary chart includes
all the cells at the sites in its interior. Retain a finite-range
part of the list, $l_J\le L$, with $L$ sufficiently large,
polynomial in $1+\sigma$. Keep a term only when its center has
an ordinary chart of radius $20l_J$ or more. Call an edge active
when both endpoints have such charts to radius $1000L$.
At all inactive edges fix the scalar input to $b_0$.
Larger fixed multiples in the chart tests are harmless with a
corresponding change of the activity threshold. On the full
lattice all edges are active. The construction also works with
a shorter list truncated first at a sufficiently large polynomial
scale and a larger chart threshold.

Let $F_G$ be the retained sum at ideal normals as a function of
the active offsets, the subscript indicating the given complex.
Then
\begin{equation}\label{hx:transfer}
   |\partial_e F_G|\le M_0+1,\qquad
   (c/2)I\le F_G''\le(C+1)I .
\end{equation}
For a first derivative or one Hessian row, extend the offsets
in a chart and use \eqref{hx:moment} for discarded terms. To
transfer the quadratic form let $\phi_x(e)$ be
$(1-\operatorname{dist}(x,e)/(2L))_+$ normalized
so $\sum_x\phi_x(e)^2=1$. The unnormalized norm is comparable
to $L^4$. In a common chart the Lipschitz bound on the tent
gives
$\sum_x|\phi_x(e)-\phi_x(f)|^2\le
 C(1+\operatorname{dist}(e,f))^2/L^2$.
For distant pairs use the trivial bound. With $J=F_G''$ we have
\[
 \sum_x\langle\phi_x z,J\phi_x z\rangle-\langle z,Jz\rangle
 =-\tfrac12\sum_{e,f}J_{ef}z_ez_f
                 \sum_x(\phi_x(e)-\phi_x(f))^2 .
\]
The right side is bounded by $P(\sigma)L^{-2}\|z\|^2$ by the
absolute second row moments. Indeed at dyadic range $r\le L$
there are $O(r^8)$ possible centers reading a given active edge
and $O(r^8)$ inputs per term. Summing \eqref{hx:moment} with
$p>18$ gives this bound uniformly in $L$. Each localized form agrees with
a restriction of the full-lattice form up to the discarded tail,
by copying the offsets within $10L$ and extending arbitrarily.
Increasing $L$ proves \eqref{hx:transfer}.

Choose one incident cell for each edge independently and uniformly
among those present. In reading a term, all cell decisions for an
edge use this same choice. Denote an assignment by $\pi$.
For a term add the angular difference
\[
        f_J(s,n_\pi)-f_J(s,n_{\rm ideal})
\]
with a smooth cutoff. We describe it to make precise the estimates
when the input arrays are independent. Multiply by cutoffs of
$d_C^2/t^2$ for every cell used for an edge reading. They vanish
outside a tube $d_C\le\epsilon t$, with an inner tube on which
they equal one, as specified below. In a common material chart take
also smooth cutoffs of $|R_C-R_{C'}|^2/h^2$ over pairs of cells
read by this term, one for values at most $1/4$ and zero from
one on. If necessary use a further cutoff of
$d_C^2/(ht)^2$ with the same thresholds. Here $h$ is small
and $h^{-1}$ polynomial in $1+\sigma$. Thus the normals are
within $C h$ of a common rotation of the ideal directions, and
all expressions extend smoothly by zero. Write $A_\pi(s,G)$
for the sum of these cutoff differences. From \eqref{hx:moment},
for any fixed $\varepsilon_0>0$ we may choose $h$ with
\begin{equation}\label{hx:angle}
 \sup_e|\partial_{s_e}A_\pi|+
      \sup_e\sum_f|\partial_{s_e s_f}A_\pi|\le\varepsilon_0 .
\end{equation}
In fact the mean value theorem on unit directions and the rotation
invariance give the gain $C(1+l_J)^8 h$ in each of these scalar
derivatives. Derivatives of the cutoff itself involve no offsets.
An explicit matrix derivative costs $P(\sigma,\epsilon^{-1})/t$,
by the formulas for the polar factor and length on the tube.
More precisely, mixed derivatives up to total order five with $j$
explicit matrix differentiations have absolute row bounds
$P(\sigma,\epsilon^{-1})t^{-j}$, summing over the other indices.
The number of cutoff factors and the number of indices per term
are polynomial in $1+l_J$ and are covered by \eqref{hx:moment}.

Choose $0<\lambda<c/8$ and $\varepsilon_0<c/8$. The function
\begin{equation}\label{hx:B}
 B_\pi(s,G)= F_G(s)-\tfrac12\lambda
       \sum_{e\text{ active}}(s_e-b_0)^2+A_\pi(s,G)
\end{equation}
is convex in its scalar arguments and has scalar Hessian bounded
above by a fixed constant. Write $M_1$ for a fixed upper bound
on $|\partial_{s_e}B_\pi|$. Choose a smooth function
$k_0:\mathbb R\to[a,b]$ equal to the identity on $[a',b']$,
constant on each exterior half-line outside $[a,b]$, with
$0\le k_0'\le1$ first increasing to one and then decreasing to zero.
Take $W$ with $W=W'=0$ on $[a',b']$ and
$W''=M_1|k_0''|$. These choices can be made smooth by taking
the derivative transitions flat at their endpoints. Set
\[
                  U_s(s)=\lambda(s-b_0)^2/2+W(s).
\]
In particular $(U_s+q k_0)''\ge\lambda$ for every $|q|\le M_1$.

\subsection{A uniformly convex function that dominates the determinant
on a bounded set}\label{hx:background}

The scale of the determinant correction will be $\tau t^{-6}$,
where $0<\tau\le\tau_0$ and $\tau_0$ is a small fixed constant.
We need a quadratic bound at infinity. To this end fix a large
number $L_0>100$, independent of $\tau,t,\sigma$. Its size can
be chosen after fixing any required bound on the gradients in
physical units. Constants below may depend on $L_0$.
For one cell, temporarily use unscaled variables $F$, $A=A_C(F)$,
$N=N_C(F)$. Let $s_1,\ldots,s_8$ be the singular values of $A$.
Put
\[
 h_0(s)=(1-s^2)^2(1+3s^2),\qquad
 Q_*(F)=\tfrac18\sum_{i=1}^8\big(s_i^8+\epsilon_1 h_0(s_i)\big)
                       +|N|_C^2 .
\]
This is a polynomial in the entries, by taking traces of powers
of $A^tA$. For a sufficiently small fixed $\epsilon_1>0$ it is
uniformly convex. Indeed $h_0=1+s^2-5s^4+3s^6$, so the second
derivative of $s^8+\epsilon_1h_0(s)$ is strictly positive near
zero and bounded below by a positive constant away from zero
after choosing $\epsilon_1$ small. To see the matrix assertion
apply trace convexity to the symmetric matrix with off-diagonal
blocks $A,A^t$ and zero diagonal blocks. Its eigenvalues are the
pairs $\pm s_i$. For a convex scalar function, convexity of the
trace follows by diagonalizing a convex combination and applying
Jensen's inequality to each diagonal entry in this basis, then
in the eigenbases of the two summands. First subtract a small
positive multiple of $s^2$ from the scalar function to obtain
the strict quadratic bound.

By the arithmetic-geometric mean inequality,
$\frac18\sum_i s_i^8\ge |\det A|$. Also $h_0(s)\ge(s-1)^2$
for $s\ge0$. For negative determinant, approximating by a direct
rotation instead of an orthogonal matrix adds at most
$4\min_i s_i$ to the squared distance, by changing the sign on
a shortest singular axis. This extra cost is bounded by
$C(\sum_i(s_i-1)^2+|\det A|)$, separating $\min_i s_i\le1/2$
from its complement. Thus
\begin{equation}\label{hx:gap}
       Q_*(F)-\det A\ge c\min_R |F-R|_C^2 ,
\end{equation}
where $R$ ranges over direct rotations. Equality of the values
on the well gives equality of first derivatives there.

There is a smooth uniformly convex $Q$ with bounded Hessian,
equal to $Q_*$ on $|F|_C\le L_0$, and equal to a positive
multiple of $|F|_C^2$ plus a constant beyond $3L_0$.
For an explicit construction first multiply $Q_*$ by a smooth
radial cutoff equal to one up to $2L_0$ and zero beyond $3L_0$.
Add a sufficiently large multiple of a smooth convex nondecreasing
function of $r=|F|_C$, zero up to $L_0$ and equal to $r^2/2$
plus a constant from $2L_0$ on. To obtain this function take
a nonnegative smooth second derivative, zero up to $L_0$ and one
from $2L_0$ on, inserting a positive bump inside this interval
to give integral $2L_0$ up to $2L_0$. Integrate twice from zero.
On the annulus of the first cutoff this addition dominates the
bounded negative part of the Hessian.

For $b/t\in[1/2,2]$ define, writing $\ell=b/t$,
\begin{equation}\label{hx:q}
 Q_{b,C}(G_C)=v_C t^2\ell^8 Q(G_C/b).
\end{equation}
For all inputs its Hessian is between two fixed positive
multiples of the identity. On $|G_C|_C\le L_0t/2$ we have
\begin{equation}\label{hx:qgap}
 c\min_R |G_C-bR|_C^2\le Q_{b,C}(G_C)-\mathcal D_C(G_C)
                   \le C\min_R |G_C-bR|_C^2 .
\end{equation}
The upper bound follows by Taylor expansion from a nearest
rotation. The function and first derivative of $Q_{b,C}$ at
$bR$ agree with those of $\mathcal D_C$. For $|b-t|\le C_*$,
\begin{equation}\label{hx:qchange}
 \sup_{G_C}\|D^2(Q_{b,C}-Q_{t,C})(G_C)\|\le C/t .
\end{equation}
Indeed differentiating the rescaled Hessian only uses the
bounded Hessian and the third derivative on a compact set,
since the unscaled function is quadratic at infinity.

\subsection{Construction on independent gradients}

The continuation will have the form
\begin{equation}\label{hx:global}
 \mathcal U(G)=\sum_C D_{*,C}(G_C)+
          \mathbb E_\pi B_\pi((k_{\pi(e)e}(G_{\pi(e)}))_{e\text{ active}},G).
\end{equation}
Here $k_{Ce}$ are clipped scalar readings defined below.
Averages over the assignments are evaluated separately in each
term of the list. Thus the construction remains local.

\begin{proposition}\label{hx:extend}
Let $0<\tau\le\tau_0$ and let $t$ exceed a sufficiently large
polynomial in $1+\sigma+\tau^{-1}$. There is a choice in
\eqref{hx:global} for which
\begin{align}
 c\tau I\le \mathcal U''(G)&\le C I,\label{hx:ambient}\\
 \mathcal U''(G)[Y,Y]&\ge c\tau\|Y\|^2+
    c\sum_{C:\ d_C\le c_1\tau t} S_C(Y)^2
    +c\sum_{C:\ |G_C|_C\ge 20t}|Y_C|_C^2 .\label{hx:strong}
\end{align}
The constants are fixed. The stronger symmetric coefficient $c$
can be fixed before decreasing $\tau_0$. In the middle sum
one may use $\sum_{T\subset C}|\operatorname{sym}(R_C^tY_T)|^2$
instead, up to a fixed factor. The derivatives of orders two
through five have absolute row sums bounded by $P(\sigma)$,
including any fixed polynomial distance moment. A row sum of
a derivative tensor fixes one index and sums over all others.

On compatible inputs on full charts with active edges,
$d_C\le c_1\tau t$ and $s_{Ce}\in[a',b']$, the retained sum
agrees with the prescribed contact list at the actual lengths
and normals plus $\tau\sum_C\mathcal D_C$, provided the conditions
hold throughout the enlarged range balls of the terms, including
the facet chains between the incident cells. Agreement is termwise
after splitting the edge quadratic terms among the incident cells.
The construction respects the material and physical symmetries.
\end{proposition}

\begin{proof}
We first construct the diagonal functions. Write $\theta_{Ce}$
for the reciprocal of the number of incident cells of $e$,
the probability that $\pi(e)=C$. It is bounded below by a fixed
positive constant. In the inner tube use
\begin{equation}\label{hx:diag}
 D_{1,C}=\tau\mathcal D_C+v_C |Z_C|_C^2+
                   \sum_{e\subset C}\theta_{Ce}U_s(s_{Ce}).
\end{equation}
Reserve the nonnegative form
\begin{equation}\label{hx:reserve}
          \sum_{e\subset C}\theta_{Ce}W''(s_{Ce})|Ds_{Ce}[Y]|^2 .
\end{equation}
The Hessian of \eqref{hx:diag} after this subtraction is bounded
below by $c S_C(Y)^2+c\tau K_C(Y)^2$ on $d_C\le\epsilon t$,
for $\epsilon=c_2\tau$ with $c_2$ sufficiently small.
Indeed at $A_C=tR_C$ the second derivative of $\mathcal D_C$
in a direction with $R_C^t A_C(Y)=S+K$ symmetric plus skew is
\[
          v_C\big((\operatorname{tr}S)^2-|S|^2+|K|^2\big).
\]
The error in this formula in the tube is $O(\epsilon)|Y_C|_C^2$.
The terms involving second derivatives of length cost at most
$C(\epsilon+t^{-1})|Y_C|_C^2$ by \eqref{hx:second} and the linear
growth of $U_s'$. Use \eqref{hx:projection} with the positive
quadratic coefficient $\lambda$ and take $\tau_0$ small.
This proves the claimed lower bound.

We next construct an outer function $D_{0,C}$. With $F=G_C/t$,
$A=A_C(F)$ and $0<\delta=c_3\tau$, put
\[
       P_\delta(A)=\delta\left(\sqrt{\delta^2+|A^tA-I|^2}-\delta\right).
\]
Take a nonnegative smooth cutoff $\zeta(|F|_C)$ equal to one up to
five and zero from six on. Use a smooth convex nondecreasing
function $j$ of the radius, zero up to five and equal to $r^2/2$
plus a constant beyond ten as constructed above. Define
\begin{equation}\label{hx:outer}
 D_{0,C}=\tau Q_{t,C}(G_C)+v_Ct^2\left(
 |N_C(F)|_C^2+\zeta(|F|_C)P_\delta(A)+j(|F|_C)\right).
\end{equation}
This has bounded Hessian and Hessian lower bound $c\tau I$.
Indeed the outer function of $A^tA-I$ in $P_\delta$ has derivative
of norm at most $\delta$ and Hessian between zero and one.
Thus all negative terms after composition and cutoff are at most
$C\delta$ in operator norm and are absorbed by choosing $c_3$
small. When $|A^tA-I|\le\delta$, the Hessian in that argument is
at least $2^{-3/2}I$. Consequently throughout $d_C\le\epsilon t$
the outer function has the stronger lower bound
$c S_C(Y)^2+c\tau K_C(Y)^2$ as well, after taking $c_2$
sufficiently small compared with $c_3$. For this, the derivative
of $A^tA-I$ in an increment $B$ is
$2\operatorname{sym}(R_C^tB)+O(\epsilon)|B|$ near $R_C$.

Join $D_{1,C}$ and $D_{0,C}$ with a smooth cutoff $\chi(d_C)$,
one up to $e^{-J}\epsilon t$ and zero from $\epsilon t$ on,
using a fixed smooth function of $J^{-1}\log(d_C/(\epsilon t))$.
Set
\[
 D_{*,C}=\chi D_{1,C}+(1-\chi)D_{0,C},\qquad
 k_{Ce}=b_0+\chi\big(k_0(s_{Ce})-b_0\big).
\]
Use this same tube cutoff in the angular differences. We check
that $J$ can be a fixed large number independent of $\tau$.
On the transition, abbreviate $S=S_C(Y)$, $K=K_C(Y)$,
$d=d_C$ and take $t$ large enough that $d\ge1$ there. Then
\begin{align*}
 |D\chi[Y]|&\le C S/(Jd),&
 |D^2\chi[Y,Y]|&\le (C/J)(S^2/d^2+K^2/(td)).
\end{align*}
Indeed the increment of $d^2$ is twice the pairing with
$G_C-tR_C$, which annihilates skew directions in the nearest
frame. Its second derivative at the well is twice the squared
normal projection, with error $O(d/t)|Y_C|_C^2$ in the tube
by smoothness after scaling to $t=1$.
For $D_{1,C}-D_{0,C}$ the value and gradient are bounded by
$C(1+d^2)$ and $C(1+d)$, respectively. This follows by Taylor
expansion at $tR_C$, where the two determinant values and slopes
cancel. Its derivative on $Y$ is at most
$C(1+d)(S+(d/t)K)$ in absolute value. In fact each diagonal
function is invariant under physical rotations, and a constant
skew increment $R_C K'$ differs from
$t^{-1}R_C K'R_C^tG_C$ by at most $C(d/t)|K'|$.
The latter is an infinitesimal rotation. Hence the Hessian errors
in joining the functions cost at most
$C J^{-1}(S^2+(d/t)K^2)$. Choose $J$ large and fixed.
The preceding lower bounds survive with smaller constants,
still reserving \eqref{hx:reserve} multiplied by $\chi$.

Finally differentiate \eqref{hx:global}. The conjugated scalar
Hessian of $B_\pi$ is nonnegative with uniformly bounded norm.
For the terms multiplying its first scalar derivatives use
\[
 D^2 k_{Ce}=\chi k_0''(s_{Ce})Ds_{Ce}\otimes Ds_{Ce}
                                 +O((\tau t)^{-1}).
\]
The leading possible loss on averaging is precisely bounded by
the reserved form times $\chi$, since
$|\partial_e B_\pi|\le M_1$ and $\mathbb P(\pi(e)=C)=\theta_{Ce}$.
All explicit matrix derivatives in the remaining Hessian terms
cost $P(\sigma,\tau^{-1})/t$ by the angular construction. This
proves \eqref{hx:ambient} and \eqref{hx:strong}. The alternative
symmetric sum follows by splitting off the cell average.
For the higher derivatives, derivatives of order $k\ge2$ of the
scaled $P_\delta$ term cost at most $C_k(\delta t)^{2-k}$
in the bounded support. Each derivative on the transition
cutoff costs $C/(\tau t)$ and acts on the difference of the
two diagonal functions when estimating the total continuation.
The explicit angular derivative bounds with a positive power
of $1/t$ absorb the inverse powers of $\tau$. This gives the
stated row estimates by bounded incidence and \eqref{hx:moment}.

On compatible inputs the readings at each edge coincide and
$Z_C=0$. Lemma~\ref{hx:projections} gives $d_C\le C$ from
the prescribed length interval in the tube. In a full chart two
cells meeting along a facet have rotations differing by $O(1/t)$
because the gradients on the two adjacent simplices agree on the tangent
hyperplane, and direct rotations are determined with a bounded
Lipschitz constant by their restriction to this hyperplane.
Chains of $O(1+L)$ such steps in a lattice ball connect all cells
of a term, by the finite tessellation in a fundamental domain.
Thus for large enough $t$ all angular cutoffs equal one. The
clipped readings are the actual offsets and $W$ vanishes.
The quadratic terms of \eqref{hx:diag} sum over incident cells to
cancel the subtraction in \eqref{hx:B}. This proves agreement.
Every construction is invariant under the stated frame changes,
including the average over edge assignments.
\end{proof}

\subsection{A cell estimate for comparing two gradients}\label{hx:tangent}

Write $[f]_X(Y)=f(X+Y)-f(X)-Df(X)[Y]$ and
$\rho(v)=\min(|v|^2,|v|)$. In this subsection fix a cell and
suppress the index $C$. Fix $O=bR$, with $|b-t|\le C_*$ and
$R\in SO(8)$. Use
\[
   S_R(Y)^2=|\operatorname{sym}(R^t A(Y))|^2+|N(Y)|_C^2,
   \qquad h=|X-O|_C .
\]
For a choice of slopes $|q_e|\le M_1$, set
\begin{equation}\label{hx:tilted}
          P_q=D_*+\sum_{e\subset C}\theta_{Ce}q_e k_{Ce}.
\end{equation}
In particular the lower bounds on the diagonal Hessian in
Proposition~\ref{hx:extend} apply also to $P_q$ by the reserved
form argument. The next estimate keeps a specified convex function
inside the tangent remainder. This will allow the determinant
of a compatible mean to be subtracted after taking expectation.

\begin{lemma}\label{hx:remainder}
For fixed small $\varepsilon>0$ there exist $c,\gamma,\gamma_0>0$ such
that for $t$ sufficiently large polynomially in $1+\sigma+\tau^{-1}$,
\begin{align}
 [P_q]_X(Y)\ &\ge \tau[Q_b]_O(Y)-\varepsilon\tau |Y|_C^2
                   -C\tau\mathbf1_{\{h>\gamma\tau^2t\}}|Y|_C^2
                   +c\mathbf1_{\{|Y|_C\ge 200t\}}|Y|_C^2
                     \notag\\
 &\qquad +c\mathbf1_{\{h\le\gamma\tau^2t\}}
   \left(\rho(S_R(Y))+
      \mathbf1_{\{|Y|_C\le\gamma_0\tau t\}}S_R(Y)^2\right).
                                                     \label{hx:rem}
\end{align}
On $\{h\le\gamma\tau^2t,\ |Y|_C\le\gamma_0\tau t\}$,
one may also retain $c\sum_e|s_e(X+Y)-s_e(X)|^2$, decreasing
the other positive constants if needed.
\end{lemma}

\begin{proof}
At $O$ the function $Q_b-\mathcal D$ has zero value and
gradient, bounded Hessian and Hessian kernel containing the
tangent space of $bSO(8)$, by \eqref{hx:qgap}. Its third
derivatives have size $O(1/t)$ on a fixed relative tube.
Thus for $h,|Y|_C\le\gamma_0\tau t$ the Hessian of
$P_q-\tau Q_b$ along the segment, evaluated on $Y$, is bounded
below by
\[
       c S_R(Y)^2-C(1+h+|Y|_C)t^{-1}|Y|_C^2 .
\]
Here use the inner formula \eqref{hx:diag}, the clipping reserve
and Lemma~\ref{hx:projections}. The projection error in replacing
the polar rotation by $R$ costs a constant times
$((1+h+|Y|_C)/t)^2|Y|_C^2$. Take $\gamma_0$ small and integrate.
Indeed in this region
\[
 \sum_e |s_e(X+Y)-s_e(X)|^2
 \le C S_R(Y)^2+
     C\big((1+h+|Y|_C)/t\big)^2 |Y|_C^2 ,
\]
by integrating the projections onto the varying normals. The
second term fits in the $\varepsilon\tau |Y|_C^2$ allowance.

For all segments the Hessian of $P_q$ is nonnegative. When
$|Y|_C\ge200t$, at most $1/5$ of the unit parameter interval
can have $|X+sY|_C<20t$, since the intersection with that ball
has length at most $40t$. Thus the outer Hessian gives a fixed
multiple of $|Y|_C^2$ in the remainder. Since $Q_b$ has bounded
Hessian, this proves the assertion for $h>\gamma\tau^2t$, and
for very large increments after decreasing $\tau_0$.

For $h\le\gamma\tau^2t$ and $|Y|_C>\gamma_0\tau t$ use
the global value bound
\begin{equation}\label{hx:globalvalue}
              P_q(U)\ge \tau Q_t(U)-C .
\end{equation}
Indeed \eqref{hx:outer} implies the bound in the outer region.
In the tube \eqref{hx:diag} controls
$c d_C^2-C+\tau\mathcal D$ by Lemma~\ref{hx:projections}.
Use \eqref{hx:qgap} and small $\tau_0$. The clipped linear
terms are bounded. At $X$, the value and derivative of
$P_q-\tau Q_t$ are bounded by $C(1+h^2)$ and $C(1+h)$
by Taylor expansion from $tR$. Moving the base of
$[Q_t]_X(Y)$ to $O$ costs $Ch|Y|_C$, and replacing $Q_t$
by $Q_b$ in this remainder costs $C|Y|_C^2/t$ by
\eqref{hx:qchange}. Thus, writing $y=|Y|_C$,
\[
 [P_q]_X(Y)-\tau[Q_b]_O(Y)
          \ge -C(1+h^2+(1+h)y+\tau y^2/t).
\]
Take $\gamma=c_4\varepsilon\gamma_0$ with $c_4$ small, so
$h\le c_4\varepsilon\tau y$. Since $y>\gamma_0\tau t$
and $\tau^2t$ can be made arbitrarily large, these losses
and $c\rho(S_R(Y))\le cy$ fit into $\varepsilon\tau y^2$.
\end{proof}

We also record the version in which some of the edge potentials
are replaced by affine tangents in their length variables. The
large offset bound $H$ here may grow. We take $H\ge1$,
$\tau=c_*/H$ with $c_*$ sufficiently small and fixed, and $t$
above a sufficiently large polynomial in $1+\sigma+H$.

\begin{lemma}\label{hx:altered}
Suppose $V=X+Y$ is in the tube $d_C(V)\le C_0 H$ and $h\le K$,
where $1\le K\le H$. Put $\Delta s_e=s_e(V)-s_e(X)$.
If a remainder is bounded below by
\begin{equation}\label{hx:alteredinput}
 \tau[\mathcal D]_X(Y)+c_0\left(|Z(Y)|_C^2+
                     \sum_e\rho(\Delta s_e)\right)
       -C_0(1+K)t^{-1}|Y|_C^2
\end{equation}
then it is bounded below by
\begin{equation}\label{hx:alteredgain}
 \tau[Q_b]_O(Y)-\varepsilon\tau|Y|_C^2+
        c\left(\rho(S_R(Y))+\sum_e\rho(\Delta s_e)\right).
\end{equation}
Here $c_0,C_0$ are fixed. The last conclusion, less
$C(1+K)^2(1+d_C(V))$, still holds if the sum of $\rho$ terms
in \eqref{hx:alteredinput} is replaced by
$-C_0(1+K)(1+\sum_e |s_e(V)|)$.

Keep $d_C(V)\le C_0H$, allow arbitrary $h$, and suppose the remainder
has the form
\[
   \tau\mathcal D(V)+B-P_q(X)-DP_q(X)[Y],
             \qquad B\ge -C_0(1+H).
\]
Then \eqref{hx:alteredgain} holds less
$C_\varepsilon H(1+h^2)$. In this last assertion one can
include $c\mathbf1_{\{|Y|_C\ge200t\}}|Y|_C^2$ on the right.
\end{lemma}

\begin{proof}
In the first case, the norm remainder from a vector of length
at least $ct$ is bounded by $C|Y|_C^2/t$ for every increment.
Indeed use the Hessian bound for increments smaller than half
the initial length, and the triangle inequality otherwise.
Apply the projections at $O$ to obtain
\begin{align}
 S_R(Y)&\le C\left(\sum_e|\Delta s_e|+|Z(Y)|_C+
                          (h+|Y|_C)t^{-1}|Y|_C\right),\label{hx:projdelta}\\
 \rho(S_R(Y))&\le C\left(\sum_e\rho(\Delta s_e)+|Z(Y)|_C^2+
                       ((h/t)^2+t^{-1})|Y|_C^2\right).\notag
\end{align}
The second inequality uses $\rho(x+y)\le C(\rho(x)+\rho(y))$,
$\rho(x)\le x^2$ for the linear error and $\rho(x)\le |x|$
for the quadratic one.

For every fixed $\varepsilon'>0$ we have
\begin{equation}\label{hx:gapdelta}
 [Q_b]_O(Y)-[\mathcal D]_X(Y)
 \le C\left(\sum_e|\Delta s_e|^2+|Z(Y)|_C^2\right)
                             +\varepsilon' |Y|_C^2.
\end{equation}
To verify this, write $[Q_b]_O(Y)=[Q_b]_X(Y)+O(h|Y|_C)$
when needed, using the bounded Hessian. For $|Y|_C\le\delta t$
compare the Hessians along the two segments directly. At $O$
their difference is bounded above as a form by $C S_R^2$,
and the error in the forms is $O(\delta+h/t)$. Use
\eqref{hx:projdelta} and choose $\delta$ small. For
$|Y|_C>\delta t$, the value of $Q_b-\mathcal D$ at $V$ is
at most $C(\sum_e|\Delta s_e|^2+|Z(Y)|_C^2+h^2)$.
Indeed the last assertion of Lemma~\ref{hx:projections}
holds also about $bR$ with offsets measured from $\sqrt2\,b$.
Apply it to $V$ and use \eqref{hx:qgap}. The value and slope
at $X$ cost $O(h^2)$ and $O(h)$, respectively. The remaining
$O(h^2+h|Y|_C)$ is bounded by $\varepsilon'|Y|_C^2$ for large
$t$. This proves \eqref{hx:gapdelta} with $C$ independent of
$\varepsilon'$.

Since $|\Delta s_e|\le C H$, one has
$\tau|\Delta s_e|^2\le C c_*\rho(\Delta s_e)$. Taking $c_*$
small proves \eqref{hx:alteredgain}. For the variant with the
smaller input bound, restore the missing $\rho$ terms using
$|\Delta s_e|\le C(1+K+d_C(V))$ and pay the stated cost.

In the unrestricted case use
$\tau\mathcal D(V)\ge \tau Q_b(V)-C\tau(1+H)^2$ by
\eqref{hx:qgap}. The value and derivative of $P_q-\tau Q_b$
at $X$ are bounded by $C(1+h^2)$ and $C(1+h)$ even for large
$h$, by the bounded Hessian and the estimates at $O$. Move
the base of the $Q_b$ remainder as above. All errors including
the linear gains are bounded by
$\varepsilon\tau|Y|_C^2+C_\varepsilon H(1+h^2)$ using Young's
inequality. If $|Y|_C\ge200t$, then $h\ge |Y|_C/2$ since
$|V|_C\le 4t$, which pays for the final term.
\end{proof}

\subsection{Averaging the retained convex function}\label{hx:average}

Let $\mathcal C$ consist of regular cells with free variations
zero on the boundary. Complete the underlying complex as in
Lemma~\ref{ge:trunc}. Write $M$ for a compatible deterministic
gradient array whose complement off $\mathcal C$ has slopes bounded
by $B_0t$, for fixed $B_0$. Write $\mathcal D=\sum_{C\in\mathcal C}
\mathcal D_C$, and take nearest constant rotations on the
original cells,
\[
     O_C=bR_C,\qquad |M_C-O_C|_C=\min_R |M_C-bR|_C .
\]
Let $D$ be the gradient on free vertices. Define the affine
function and the resulting load on the vertices by
\begin{equation}\label{hx:jet}
 J_R(G)=\tau\sum_{T\in\mathcal C} v_Tt^{-6}
       \big(b^8+b^7\operatorname{tr}(R_T^tG_T-bI)\big),
 \qquad d=D^*J_R',\qquad R_T=R_{C(T)} .
\end{equation}
For simplicity $T\in\mathcal C$ means that $T$ belongs to a
cell of $\mathcal C$. In particular $J_R$ is exactly the
first-order Taylor polynomial of $\tau\mathcal D$ at $O$.
There is no assumption that $O$ is compatible.

\begin{proposition}\label{hx:mean}
Take $L_0$ sufficiently large, then $\tau_0$ sufficiently small,
depending only on the geometric bounds and $B_0$. One has
\begin{equation}\label{hx:d}
                     \|d\|\le C\tau\|M-O\|.
\end{equation}
Let $W_C$ be square-integrable random cell arrays and $w$
a square-integrable random vector on the free vertices, with
\[
 S=M-O,\qquad \mathbb EW=S+D\mathbb Ew.
\]
Suppose the cell remainders $B_C$ obey the following bounds
up to specified additive costs. Write $A_C$ here for an event
of probability at least $1-p$ on each cell, unrelated to the
notation for cell averages. On $A_C$ assume
\[
         B_C\ge\tau[Q_{b,C}]_{O_C}(W_C)
                         -\varepsilon\tau |W_C|_C^2.
\]
On its complement assume $B_C\ge c_0\tau |W_C|_C^2$.
Include on either event the additional lower bound term
\[
                   c_0\mathbf1_{\{|W_C|_C\ge200t\}}|W_C|_C^2 .
\]
For fixed $c_0>0$, $\varepsilon,p$ sufficiently small, and
$\tau\le c_*m$ with $c_*$ sufficiently small, one has
\begin{align}
 \sum_{C\in\mathcal C}\mathbb E B_C+
    \tfrac m4\mathbb E\|w\|^2+J_R(M)-\tau\mathcal D(M)
 &\ge c\tau\big(\mathbb E\|W\|^2+\|S\|^2\big)
                  +c m\mathbb E\|w\|^2 .\label{hx:meangain}
\end{align}
The same additive costs are to be subtracted on the right.
Any other gains in the hypotheses can be retained in full.
On a full torus with the compatible affine $O$ having the
prescribed periods, \eqref{hx:meangain} holds also for this
choice of $O$ regardless of the nearest-rotation condition.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{ge:trunc} to $M/t$ at a fixed large threshold
$K_0$ and multiply the truncated gradients back by $t$.
Write the resulting compatible array as $\widetilde M$.
Take $K_0$ large enough that all slopes entering the right
of \eqref{ge:truncbound} are in $\mathcal C$ and their cells
have $|M_C|_C\ge 1000t$. Thus, putting
$\mathcal L=\{C:|M_C|_C\ge1000t\}$,
\[
   \|\widetilde M-M\|^2_{\mathcal C}
       \le C\sum_{\mathcal L}|M_C|_C^2\le C\|S\|^2.
\]
For this, split changed slopes of $M$ at $cK_0t$, and use
the bound on their number for the smaller ones and for all
truncated slopes. By the signed volume identity
$D^*\mathcal D'(\widetilde M)=0$, since the exterior cells
are fixed under free variations. The Hessians of $\mathcal D_C$
are bounded at all points of the segments from $O_C$ to
$\widetilde M_C$. This gives \eqref{hx:d}.

Write $F_C(U)=[Q_{b,C}]_{O_C}(U)$. With
$\mu_C=\mathbb EW_C$, the tangent inequality at $\mu_C$
bounds the expectation on $A_C$ below by
\[
  F_C(\mu_C)-C p|\mu_C|_C^2
     -C\sqrt p\,|\mu_C|_C(\mathbb E|W_C-\mu_C|_C^2)^{1/2}
     +c\mathbb E\mathbf1_{A_C}|W_C-\mu_C|_C^2.
\]
Indeed $F_C(0)=DF_C(0)=0$ and its Hessian lies between
fixed positive multiples of the identity. On $A_C^c$ use
$|W_C|_C^2\ge\tfrac12|W_C-\mu_C|_C^2-|\mu_C|_C^2$.
Consequently both events together give, omitting the large
increment gain for the moment,
\[
 \mathbb E B_C\ge \tau F_C(\mu_C)+
     c\tau\mathbb E|W_C-\mu_C|_C^2-C(\varepsilon+p)\tau|\mu_C|_C^2 .
\]
In particular the rare event need not be independent of $W_C$.
For arbitrarily small fixed $\delta>0$ we may replace $\mu$ by
$S$ in the first term of the sum at cost
$\delta\tau\|S\|^2+C_\delta\tau\mathbb E\|w\|^2$ by bounded
Hessian, boundedness of $D$, and Young's inequality.

After this replacement the deterministic expression to estimate is
\[
        \tau\sum_{C\in\mathcal C}
                    \big(Q_{b,C}(M_C)-\mathcal D_C(M_C)\big).
\]
On unchanged cells take $L_0$ large compared with the truncated
bound and use \eqref{hx:qgap}. On changed cells use $Q_{b,C}\ge0$
and \eqref{ge:pin} with the cross-cell identity \eqref{hx:cross}.
The absolute value of the signed volume sum there, including the factor
$t^{-6}$, is bounded by $C\sum_{\mathcal L}|M_C|_C^2$.
The sum of $|S_C|_C^2$ there has the same bound by the count
of changed cells. Hence the deterministic expression is at least
\[
               c\tau\|S\|^2-C\tau\sum_{\mathcal L}|M_C|_C^2 .
\]
On each cell of $\mathcal L$ we have
\[
 |M_C|_C\le |O_C|_C+200t+
   \mathbb E\big(|W_C|_C\mathbf1_{\{|W_C|_C\ge200t\}}\big)
                          +|(D\mathbb Ew)_C|_C .
\]
The first two terms are less than $|M_C|_C/2$. Square, sum
and use the reserved large increment gain and the mass for the
remaining cost by choosing $\tau_0$ and $c_*$ small.
Now $\mathbb E\|W\|^2\le
C(\|S\|^2+\mathbb E\|w\|^2+\mathbb E\|W-\mu\|^2)$, so small
$\delta,\varepsilon,p$ give the result. In the compatible
affine case $d=0$ and $J_R(M)=\tau\mathcal D(M)$ by the
signed volume identity. Uniform convexity alone then suffices.
\end{proof}

For applying this proposition to an ordinary cell use
Lemma~\ref{hx:remainder} on $h\le\gamma\tau^2t$, and on the
complement use the global $c\tau$ Hessian bound of $P_q$
and the outer Hessian bound in the same proof. For an altered
cell Lemma~\ref{hx:altered} gives the asserted $Q_b$ bound
after charges. In its first case $|Y|_C\le10t$, so the extra
large increment requirement is empty. In its second case the
$Q_b$ bound also implies the weak bound on the exceptional
event, by decreasing $\varepsilon$.

\section{A local approximation to displacement minimization}
\label{le:section}

The convex continuation has bounded Hessian even on independent
matrices. We next preserve that property when replacing a
minimization by finitely many gradient steps. We include a
separate external load variable. It will be needed to compare
the iteration in a spatially varying frame with the physical
iteration.

\subsection{Quadratic part and definition}

Use the truncated list and $\mathcal U$ of \eqref{hx:global}.
Let $L$ denote an enlarged polynomial in $1+\sigma$ bounding all
ranges, including chart tests. Assume that each graph ball of
radius $r$ up to the propagation distance specified below
has at most $C(1+r)^8$ coordinates. Bounded degree and this
growth condition suffice here. Write $D$ for the operator from
displacement vectors on the free vertices to the simplex gradients
of their interpolants with zero variations at the pins. Its
incidence, row and column bounds are fixed. All adjoints are in
ordinary Euclidean coordinates.

By the outer formulas there is an operator $A$, block diagonal
on original cells and invariant under rotations within each cell
acting by common left multiplication, with
\begin{equation}\label{le:quad}
 \mathcal U(G)=\tfrac12\langle G,AG\rangle+\Phi(G),\qquad
      cI\le A\le CI,\qquad
      \|\Phi'(G)\|_\infty\le P(\sigma)t .
\end{equation}
Indeed for $|G_C|_C\ge 3L_0t$ the diagonal function
\eqref{hx:outer} equals a positive multiple of $|G_C|_C^2$
plus $v_C|N_C(G_C)|_C^2$ and a constant. The first coefficient
is bounded below independently of $\tau$ by the quadratic part
of $j$. Use the Hessian of this quadratic for $A$.
At smaller arguments the diagonal remainder and its derivative
are bounded by $Ct^2$ and $Ct$ by bounded Hessian and evaluation
at zero. All nondiagonal dependence has the bounds of
\eqref{hx:moment} and \eqref{hx:angle} after clipping. In
particular its first derivatives are bounded by $P(\sigma)$.
The absolute row bounds for derivatives of $\Phi$ of orders
two through five follow from Proposition~\ref{hx:extend}.

Use $m=\sigma^{-2}$ and $\log t\le \sigma$. We assume as before
that $t$ is above large polynomial thresholds in $1+\sigma+\tau^{-1}$.
Fix an accuracy exponent $\kappa>0$, a small absolute step
$\eta>0$, and define
\begin{align}
 k&=\lceil C_\kappa\sigma^2\log(2t\sigma)\rceil,\qquad
 B=mI+D^*AD,\notag\\
 J&=-\eta\sum_{h=0}^{k-1}(I-\eta B)^hD^*A,\qquad
 E=BJ+D^*A=(I-\eta B)^kD^*A .\label{le:start}
\end{align}
The matrix $J$ here is distinct from the affine functional $J_R$.
With $f$ an arbitrary vector on free vertices, use the objective
and updates
\begin{align}
 V_{R,f}(G,u)&=(\mathcal U-J_R)(G+Du)+\tfrac m2\|u\|^2
                                   -\langle EG,u\rangle+\langle f,u\rangle ,
                                                     \label{le:def}\\
 u_0&=JG,\qquad
 u_{j+1}=u_j-\eta\nabla_u V_{R,f}(G,u_j),\qquad 0\le j< k,\notag\\
 u_{R,f}(G)&=u_k,\qquad
 \mathcal V_{R,f}(G)=V_{R,f}(G,u_k),\qquad
 r_{R,f}(G)=\nabla_u V_{R,f}(G,u_k).\notag
\end{align}
The term involving $E$ cancels the initial residual for the
quadratic part in \eqref{le:quad}. It is included in the action
also when taking a bulk pressure.

Use $u_R,\mathcal V_R,r_R$ for $f=0$. Write $u_+,\mathcal H,r_+$
for the same scheme with both $J_R$ and $f$ omitted. All
initializations and matrices in \eqref{le:start} are identical
across these choices. Then, at the $d$ in \eqref{hx:jet},
\begin{equation}\label{le:shift}
      u_{R,d}(G)=u_+(G),\qquad
      \mathcal V_{R,d}(G)=\mathcal H(G)-J_R(G)
\end{equation}
at every input. This is exact by affinity in $G+Du$.
For a constant compatible $O$ we have $d=0$ by the signed
volume identity. The same identity says that for compatible
inputs the ordinary physical objective before the determinant
addition has value
\[
      \mathcal H(G)-\tau\mathcal D(G)
      =(\mathcal U-\tau\mathcal D)(G+Du_+(G))
             +\tfrac m2\|u_+(G)\|^2-\langle EG,u_+(G)\rangle .
\]
There is no such subtraction of a nonlinear determinant at
independent inputs.

On a full torus run the iteration on all vertices.
For $f=0$ and $f=d$, the forcing terms are in the image
of $D^*$ and have zero sum. The iterates thus have zero
average without using a nonlocal projection. The general
load is used only to take derivatives or interpolate between
these choices. The formulas also apply to the material
gradient with orthogonal transports in each simplex. In
material coordinates with $G_T=R_T(bI+X_T)$, put $u_i=R_i y_i$.
Conjugating the iteration gives precisely the version with
$D^R$ and the transports defined after \eqref{en:gdef}.
For the flat material rule use $D^0$, taking
identity rotations in each chart and the same conjugated
formulas. In particular the input for initialization is
$bI+X_T$. The matrices $A$ are covariant under the changes
of axes. This defines the rule even with material holonomy.

\subsection{Uniform estimates}

Use a common range bound $L_{\rm it}=C(k+1)L$ for each term
of the iteration, with $C$ sufficiently large also for the
finite number of derivative estimates below. This is the
propagation distance in the growth hypothesis, allowing
another fixed multiple for overlaps. Write
$\|\cdot\|_{\rm row}$ for the supremum of the absolute row
sums of a tensor as in Proposition~\ref{hx:extend}, using
the output as the fixed index and the supremum norm for
a vector.

\begin{proposition}\label{le:approx}
For sufficiently large $C_\kappa$ the mixed derivatives of
$u_{R,f}$ in $G,f$ through orders one to four have absolute row
bounds $P(\sigma)$ at every input. For $\|f\|_\infty\le C t$,
with any fixed such constant, and for the unshifted rule we have
\begin{align}
 \|E\|_{\rm row}+\|E^*\|_{\rm row}
 +\sum_{h=0}^3\|\partial_{G,f}^h r_{R,f}\|_{\rm row}
       &\le t^{-\kappa},\label{le:resid}\\
 \left\|\mathcal V_{R,f}''(G)-
     \big(K-KD(mI+D^*KD)^{-1}D^*K\big)\right\|
       &\le t^{-\kappa},\qquad
             K=\mathcal U''(G+Du_{R,f}(G)).\label{le:schur}
\end{align}
The second line is in operator norm with derivatives in $G$.
For $\tau\le1$ and any array $Y$ one has
\begin{align}
 c\inf_z\{\tau\|Y+Dz\|^2+m\|z\|^2\}
 &\le \mathcal V_{R,f}''(G)[Y,Y]\notag\\
 &\le C\inf_z\{\|Y+Dz\|^2+m\|z\|^2\}.\label{le:ell}
\end{align}
In the lower bound one may also include inside the infimum
the two strong sums in \eqref{hx:strong}, evaluated at
$G+Du_{R,f}(G)$ on the increment $Y+Dz$. The second and third
derivatives with respect to $G$ of the actions have absolute
row sums including every fixed polynomial distance weight
bounded by $P(\sigma)$. All these estimates hold for the
flat material rule as well.
\end{proposition}

\begin{proof}
Write $M(U)=mI+D^*\mathcal U''(U)D$. Both $M(U)$ and $B$ lie
between $mI$ and $C I$ uniformly. Choose $\eta<1/(2C)$.
A product of $j\le k$ factors of the form $I-\eta M(U)$,
$I-\eta B$ or averages of such factors has operator norm
at most $\omega^j$ for $\omega=1-\eta m$. The factors can
be evaluated at different inputs. The propagation radius
is at most $CjL$, so Cauchy--Schwarz and the ball growth
bound give absolute row and column sums at most
\begin{equation}\label{le:product}
                     C(1+jL)^4\omega^j .
\end{equation}
This gives row and column bounds $P(\sigma)$ for $J$ and
$P(\sigma)\omega^k$ for $E$, since $k\le C'_\kappa(1+\sigma)^3$.

For $K_j=\mathcal U''(G+Du_j)$ the directional derivative
in $(G,f)$ satisfies
\[
  \dot u_{j+1}=(I-\eta M(G+Du_j))\dot u_j
                  -\eta\big((D^*K_j-E)\dot G+\dot f\big).
\]
Expand the recurrence and use \eqref{le:product} on each
intervening product. This gives $P(\sigma)$ row bounds for the
first derivatives uniformly through step $k$. The derivatives
of orders two through four satisfy the same homogeneous
recurrence with forcing made from lower derivatives of $u_j$
and derivatives of $\mathcal U$ of orders two through five.
Absolute row bounds multiply on composing tensors, by summing
over the final inputs first. Thus the bounds follow inductively
by the derivative estimates in Proposition~\ref{hx:extend}.
For $r_j=\nabla_uV_{R,f}(G,u_j)$ the corresponding estimates
follow by direct differentiation.

By the initialization and the fundamental theorem of calculus,
\[
 r_0=D^*(\Phi'(G+DJG)-J_R')+f,\qquad
 r_{j+1}=T_jr_j,\qquad
 T_j=I-\eta\int_0^1 M(G+D(u_j-s\eta r_j))\,ds .
\]
Here $\|r_0\|_\infty\le P(\sigma)t$ uniformly, including
unbounded $G$. The derivatives of $T_j$ through order three
have row bounds $P(\sigma)$ by what was just proved. In
differentiating $T_{k-1}\cdots T_0r_0$ at most three matrix
factors are differentiated. Apply \eqref{le:product} to the
uninterrupted subproducts. Summing $O((1+k)^3)$ terms gives
the bound $P(\sigma)t\omega^{k-3}$ including order zero.
The polynomial factors depend at most polynomially on $C_\kappa$.
Since $\omega^k\le (2t\sigma)^{-\eta C_\kappa}$, this proves
\eqref{le:resid} with any fixed additional powers of $t,\sigma$
in the denominator by increasing $C_\kappa$.

For the Hessian put $u=u_k$, $r=r_k$, $M=mI+D^*KD$ and
$N=D^*K-E$. Differentiating the composed objective twice
in $G$ gives
\begin{align}
 \mathcal V_{R,f}''
   &=K+N^*u'+(u')^*N+(u')^*Mu'+\sum_i r_i u_i''\notag\\
   &=K-N^*M^{-1}N+(r')^*M^{-1}r'+\sum_i r_i u_i'' .
                                                  \label{le:hess}
\end{align}
Here $r'=N+Mu'$ and $i$ ranges over scalar coordinates.
A fixed input occurs in at most $P(\sigma)$ output rows by
propagation. Therefore the last sum is bounded in absolute
row norm by $P(\sigma)\|r\|_\infty$, and the operator norm
of $r'$ is bounded by $P(\sigma)\|r'\|_{\rm row}$.
Use \eqref{le:resid} with extra powers and
$\|M^{-1}\|\le\sigma^2$ to obtain \eqref{le:schur}, including
the replacement of $N$ by $D^*K$. The quadratic form there is
\[
       \inf_z\{\langle Y+Dz,K(Y+Dz)\rangle+m\|z\|^2\}.
\]
Use \eqref{hx:strong} and \eqref{hx:ambient}. The resulting
lower bound is at least $c\min(\tau,m)\|Y\|^2$ by boundedness
of $D$, so absorbs the operator error. This proves
\eqref{le:ell} with the indicated strong terms. Finally the
first line of \eqref{le:hess} and its derivative have absolute
row bounds $P(\sigma)$ by the iteration estimates and the same
output count. Finite propagation gives the weighted bounds.
\end{proof}

It is convenient to give every local term of the iteration
the same range $L_{\rm it}$ when discussing tails of the Hessian.
The bound on the total Hessian then holds also for the sum of
terms with range larger than $l$, multiplied by
$(1+L_{\rm it})^p(1+l)^{-p}$ for any fixed $p$. Cancellation of
unbounded first derivatives is only asserted for the total
Hessian. Individual terms at inputs with bounded moments are
estimated below.

\begin{corollary}\label{le:value}
Let $n$ count simplices and free vertices. For
$\|f\|_\infty\le Ct$, with the conventions of
Proposition~\ref{le:approx},
\begin{align}
 \left|\mathcal V_{R,f}(G)-
 \inf_z\left\{(\mathcal U-J_R)(G+Dz)
                   +\tfrac m2\|z\|^2+\langle f,z\rangle\right\}\right|
           \le t^{-\kappa}(n+\|G\|^2).
                                                      \label{le:values}
\end{align}
This holds also for the unshifted rule.
\end{corollary}
\begin{proof}
Strong convexity in the auxiliary variable bounds the gap
for the corrected objective by $\|r_{R,f}\|^2/(2m)$.
The corrected and uncorrected minimizers have norms at most
$P(\sigma)(t\sqrt n+\|G\|)$ by testing the minimizing equations
against the minimizers, using monotonicity from zero and the
upper Hessian bound. Indeed the derivative of $\mathcal U-J_R$
at zero has supremum norm $O(P(\sigma)t)$. Comparing the two
objectives costs at most $\|EG\|$ times that norm bound. Use
\eqref{le:resid} with extra powers. This estimate alone does
not allow one to discard a multiple of volume in the pressure.
\end{proof}

\subsection{Uniform bounds after subtracting the affine determinant}

In material coordinates define
\[
      G_T=R_T(bI+X_T),\qquad
      V_R(X)=\mathcal V_R(G),\qquad
      B_R(G)=u_R(G)+(\partial_f u_{R,f}(G)|_{f=0})^*r_R(G).
\]
Thus $B_R$ is the derivative of $\mathcal V_{R,f}$ in the load
at zero. Here and below the symbol $B_R$ in this section is a
vertex observable, distinct from the scalar functions $B_\pi$.
Use the local sum for $V_R$ obtained by grouping $J_R$ with
the diagonal terms at the moved input $G+Du_R(G)$ and including
the vertex terms $m|u_i|^2/2-(EG)_i\cdot u_i$. Split cell terms
equally among their original vertices if needed.

\begin{lemma}\label{le:torque}
Allow independent rotations $R_C$ on the original cells and
$|b-t|\le C_*$. Write
\[
     M_x=1+\max_{\operatorname{dist}(x,T)\le L_{\rm it}} |X_T|.
\]
For each center $x$, the sum of absolute values of its terms
in $V_R$, and all their derivatives of orders one through three
in $X,R,b$, summing over all derivative indices, is bounded by
$P(\sigma)M_x^C$. Derivatives in the rotations use unit skew
generators in local axes. The same estimate holds for $u_R$
at $x$ and through order two for $B_R$ at $x$. In addition,
\begin{equation}\label{le:growth}
       |u_{R,x}(G)|\le P(\sigma) M_x,\qquad
       |u_{+,x}(G)|\le P(\sigma)
             \left(1+\max_{\operatorname{dist}(x,C)\le L_{\rm it}}
                               d_C(G_C)\right)
\end{equation}
where the second bound is for compatible $G$ with full stars
at every free vertex. The same bounds per input as per center
hold on enlarging $L_{\rm it}$ by a fixed factor. Constants
here depend polynomially on $1+\sigma$ alone, after taking $t$
above polynomial thresholds as specified. The analogous
material formulas with flat transports satisfy these estimates.
\end{lemma}

\begin{proof}
First use independent variables $Y_T$ with
$G_T=bR_T+Y_T$, leaving $u$ independent. On cell $C$ write
$G+Du=R_C Z$, with
$Z_T=bI+R_C^t(Y_T+D_Tu)$. Positive derivatives of $Z$ through
order four in $R,b,Y,u$ cost at most $C(1+|Y_T|+|D_Tu|)$.
The diagonal function less the affine term at this argument
equals
\[
 D_{*,C}(Z)-\tau v_Ct^{-6}\left(b^8+
        b^7\operatorname{tr}\big(A_C(Z)-bI\big)\right).
\]
At $Z=bI$ its value and its $Z$-gradient are bounded by fixed
constants, by \eqref{hx:diag}. Its higher $Z$-derivatives through
order four are bounded globally by the construction. For explicit
$b$-derivatives at fixed $Z$ the potentially large terms in the
first derivative cancel, leaving a constant times
$\tau (b/t)^6\operatorname{tr}(A_C(Z)-bI)$. Further derivatives
are bounded by $C(1+|Z-bI|_C)$ as well. Taylor expansion from
$bI$ and the chain rule therefore give the desired polynomial
bounds for the independent variables with $1+|Y|+|Du|$ in
place of $M_x$.

On the support of a nondiagonal term the scalar readings and
tube cutoffs use $Z$ alone. Their derivatives are bounded
through order four by \eqref{hx:second}, smoothness after
rescaling and the factor $(\tau t)^{-1}$ for differentiating
the tube cutoff. Explicit angular dependence comes from unit
vectors $R_C L_{Ce} Z/|L_{Ce}Z|$ and from comparisons of the
polar factors $R_C R_C(Z)$ in the angular cutoff, where $R_C(Z)$
here means the polar rotation of $A_C(Z)$. On the relevant
supports the denominators are bounded below by $ct$ and the
rescaled polar factors have uniformly bounded derivatives.
A rotation derivative acts on a unit vector or an orthogonal
matrix, with at most polynomial costs in $1+\sigma$ from the
angular cutoffs. All expressions extend smoothly by zero where
required. Use \eqref{hx:moment} for the sum of the terms and
\eqref{le:resid} with extra powers for $EG$, even when
differentiated in the rotations. This proves the independent
variable estimates also for the other terms of the objective.
An independent $f$ near zero can be included using the linear
term in \eqref{le:def}.

At $G=O$, run the iteration also from zero. The initial residual
then has each component bounded by $P(\sigma)$ by the independent
variable estimates. Successive residuals obey the same product
law as before, so summing the steps using \eqref{le:product}
gives a displacement bounded by $P(\sigma)$. The difference
from the prescribed initialization at the last step is a
product of $k$ averaged iteration matrices applied to $JO$.
Its row bound costs $P(\sigma)t\omega^k$. Thus $u_R$ at this
base has the asserted bound. Use the derivative bound in
Proposition~\ref{le:approx} along $O+sY$ to obtain the first
estimate of \eqref{le:growth}.

For the second estimate, the residual from zero is
$D^*\mathcal U'(G)-EG$. At a free vertex where all incident
cells have $d_C(G_C)\le ct$ subtract the derivative of
$\tau\mathcal D$ in $D^*\mathcal U'(G)$, which is zero in sum
by compatibility. On these cells the diagonal difference
$D_{*,C}-\tau\mathcal D_C$ has bounded Hessian between the
nearest $tR$ and $G_C$ and bounded gradient at $tR$. Thus this
part costs at most $C(1+\max_C d_C)$ on the incident cells.
This argument is local to the free star, so the same bound
holds if entirely pinned cells have been reset arbitrarily
within distance $O(1)$ of the well. Only the cells incident
to a free vertex must come from the same position map.
Where some incident $d_C>ct$, use the crude bound
$C(t+\max_C d_C)$, now sufficient. The other first derivatives
are bounded by $P(\sigma)$ and $EG$ obeys the claimed bound by
\eqref{le:resid}. Sum the steps and compare initializations as
above, using $|G_C|_C\le C t+d_C$. This proves \eqref{le:growth}.

For the angular derivatives we detail how to retain locality.
Still taking $Y$ independent, include $f,R,b$ among the variables.
Crude derivative bounds for $u_j$ of order $i=1,2,3$ are
$P(\sigma)t^i$ in row norm, uniformly in $Y$. Indeed derivatives
of $bR$ and $J_R'$ of positive orders through three cost $Ct$,
and the differentiated recurrences in the proof of
Proposition~\ref{le:approx} apply with these extra factors.
The same product proof of \eqref{le:resid} now costs at most
$P(\sigma)t^4\omega^{k-3}$ through order three, still arbitrarily
small. At the last step differentiate
$\nabla_uV_{R,f}(G,u_{R,f}(G))=r_{R,f}(G)$, evaluating at $f=0$.
For each order $i$ this gives
\[
     M U_i=C_i,\qquad M=mI+D^*\mathcal U''(G+Du_R)D,
\]
where $U_i$ denotes the tensor of derivatives of $u_{R,f}(G)$.
The right side contains the derivatives of the residual just
bounded and terms made from the independent-variable derivatives
of the objective through order $i+1$ and $U_j$ with $j<i$.
Consequently the row at $x$ of $C_i$ has a bound by a polynomial
in $1+\sigma$ and the local maximum of $1+|Y_T|$, by induction
and the value bound. Use the exact identity
\[
 U_i=\eta\sum_{h=0}^{k-1}(I-\eta M)^h C_i+(I-\eta M)^kU_i .
\]
The second term is bounded by $P(\sigma)t^i\omega^k$ and
the first uses \eqref{le:product} with just $CkL$ more radius.
There are only three induction steps. This proves the estimates
for $u_R$ and its mixed derivatives, including one differentiation
in $f$ as needed in $B_R$. Substitute in the local sum for the
action, and in the formula for $B_R$, using bounded propagation
for the adjoint. Finally compose $Y_T=R_T X_T$, whose derivatives
cost at most $C(1+|X_T|)$. This gives the stated estimates.
Every step commutes with simultaneous physical rotations and
with changes of the material frames, including the corresponding
vector transformations on vertices. In the flat material rule
the same estimates hold directly in the local charts.
\end{proof}

In particular, bounds on all required moments of $X$ that are
polynomial in $1+\sigma$ suffice for the corresponding local
$L^p$ estimates, also with any fixed power of the range.
Use $M_x^p\le C_p(1+\sum_{T\text{ in the ball}}|X_T|^p)$.
The hypotheses on independent Hessians in
\eqref{ex:upper}--\eqref{ex:lower} and \eqref{un:q} follow from
Proposition~\ref{le:approx}. More explicitly, if
$|X_{T'}|\le t/P_*$ in the required neighborhood, where
$P_*$ is a sufficiently large polynomial in $1+\sigma+\tau^{-1}$,
\eqref{le:growth} puts the moved argument within
$c_1\tau t$ of $tR_C$ and its polar factor within
$c'\sqrt\tau$ of $R_C$ for sufficiently small $c'$. Thus we
can use $\operatorname{sym}(R_C^t(Y+Dz)_T)$ in the strong
sum, paying less than half of the weak lower bound. To obtain
\eqref{un:q} apply boundedness of $D$ in the resulting Schur
bound and spend a fixed multiple of $m$ in the lower constant.
The same test near pins uses only the available inputs.
In full homogeneous material charts, the unshifted rule at
any constant matrix $G$ has $u_+=0$ and $EG=0$. Indeed $D^*AG$ and
$D^*\mathcal U'(G)$ are translation invariant vectors of
zero sum there, by evaluating on a sufficiently large torus.
Hence $JG=0$ as well by \eqref{le:start}.

On a full torus with $R=I$, the parameter $b$ enters the
physical rule only through the input $G=bI+X$, with the
auxiliary choices held fixed. By \eqref{le:shift} at $d=0$,
for compatible periodic increments,
\[
 V_0(X)=\mathcal H(bI+X)-\tau N t^{-6}b^8,
 \qquad
 \partial_b V_0(X)=D_X V_0(X)[I] .
\]
For the derivative identity use $\sum_Tv_T\operatorname{tr}X_T=0$,
so the derivative of the affine term with respect to $b$ along
this path equals its matrix derivative in the direction $I$.
This yields the centering convention of \eqref{en:before}.

\subsection{Cancellation of the iteration residual at a changing base}
\label{le:cancel}

Let $G_0=O+DX$ be a comparison gradient in physical axes with
$\mathbb E X=0$ and $G$ a trial gradient with $\mathbb EG=M$.
Here $X$ is a vertex displacement. Assume that $G$ is compatible,
that $M$ has the prescribed periods and boundary values, and use
the cell rotations of Proposition~\ref{hx:mean}. Put
\[
   Z=G-G_0,\qquad u_0=u_R(G_0),\qquad w=z-u_0,\qquad W=Z+Dw ,
\]
where $z$ is the actual auxiliary field used in the trial. In
particular $\mathbb EW=M-O+D\mathbb Ew$. The notation $u_0$ in
this comparison denotes the final reference iterate. Modifications
to the ordinary trial iterate will be measured by
$\mathbb E\|z-u_+(G)\|_1$. Assume all compared moments are finite.

\begin{lemma}\label{le:cancelgain}
In the trial objective
\[
 \mathcal U(G+Dz)-\tau\mathcal D(G)
              +\tfrac m2\|z\|^2-\langle EG,z\rangle
\]
allow any modification of the first term for which its remainder
after subtracting the value at $G_0+Du_0$ and the matrix tangent
there on $W$ is bounded below by the sum of $B_C$ in
Proposition~\ref{hx:mean}, up to an error $\mathcal R$.
Then the expected trial objective less the expectation of
\[
       \mathcal V_R(G_0)+D_G\mathcal V_R(G_0)[Z]
\]
is bounded below by
\begin{align}
 &c\tau(\mathbb E\|W\|^2+\|M-O\|^2)+cm\mathbb E\|w\|^2
      -\mathbb E\mathcal R
      -t^{-\kappa}\mathbb E\|z-u_+(G)\|_1
      -C\tau\|\mathbb E B_R(G_0)\|^2 .\label{le:trial}
\end{align}
Any extra gains from the cell remainders are retained.
Arbitrarily small multiples of
$\tau\mathbb E\|W\|^2+m\mathbb E\|w\|^2$ in the error are allowed.
For a compatible affine $O$ on a full torus the last negative
term can be omitted. When $O$ is constant on a full torus but
has different periods, the same conclusion holds with the
extra term $J_R(M)-\tau\mathcal D(M)$ on the right.
\end{lemma}

\begin{proof}
Write the trial objective using $V_{R,d}(G,z)$ and
$J_R(G)-\tau\mathcal D(G)$, with \eqref{le:shift}. This is an
identity before any modifications. The expected latter term is
$J_R(M)-\tau\mathcal D(M)$ by fixed periods and boundary.
Subtract the matrix tangent stated in the lemma and temporarily
also subtract $\langle d,B_R(G_0)\rangle$. In addition to the
cell remainders the result is
\begin{align*}
  \tfrac m2\|w\|^2-\langle EZ,w\rangle+\langle d,w\rangle
    +\langle r_R(G_0), w-D_Gu_R(G_0)[Z]
                         -\partial_f u_{R,0}(G_0)[d]\rangle .
\end{align*}
This follows by the chain rule in the joint variables $G,f$.
Bounded incidence in \eqref{hx:jet} gives
$\|d\|_\infty\le C\tau t$, so the whole load segment lies
in the range of Proposition~\ref{le:approx}.
By \eqref{le:shift}, Taylor's
theorem and Proposition~\ref{le:approx},
\[
 \|u_+(G)-u_0-D_Gu_R(G_0)[Z]-\partial_f u_{R,0}(G_0)[d]\|_1
                       \le P(\sigma)(\|Z\|^2+\|d\|^2).
\]
Indeed a fixed input occurs in at most $P(\sigma)$ output
rows and each product of two scalar increments is bounded by
half the sum of their squares. Use \eqref{le:resid} with
extra powers, \eqref{hx:d}, and
$\|Z\|^2\le C(\|W\|^2+\|w\|^2)$. This absorbs the bilinear
error involving $E$ and the residual error apart from the
stated $\ell^1$ modification cost. The term $\langle d,w\rangle$
costs at most $m\|w\|^2/8+C m^{-1}\tau^2\|M-O\|^2$ by
\eqref{hx:d}. Apply Proposition~\ref{hx:mean}, reducing $c_*$
if necessary. Finally restore $\langle d,\mathbb E B_R(G_0)\rangle$
and use \eqref{hx:d} and Young's inequality with a small fraction
of the mean gain. When $O$ is compatible $d=0$. On a full torus a constant
$O$ still gives $d=0$ even for different periods. Use just the
uniform convexity of $Q_b$ in the averaging argument and leave
$J_R(M)-\tau\mathcal D(M)$ on the right in this case.
\end{proof}

The observable $B_R$ of Lemma~\ref{le:torque} has zero mean
in the homogeneous centered law on cubic lattice quotients.
Indeed the laws and all formulas are equivariant under the
lattice inversion around a site, a direct isometry in dimension
eight, and the output at that site changes sign.
Thus the local observable estimate in Section~\ref{un:sec}
applies with homogeneous expectation zero. Its term proportional
to the squared frame differences in \eqref{le:trial} is absorbed
by the mean gain for $t$ sufficiently large. Its pin cost is
at most a polynomial in $1+\sigma$ times the price of the pins.

\section{Observations and the cost of geometric marks}\label{sp:sec}

Work in the class of Proposition~\ref{pu:both}. We use $V$ for
physical volume and $\mathsf V$ for the vertex set, including
ghosts. From now on $X$ denotes the original positions in
\emph{thermal} units, with periods $t\Gamma$ and real exclusion
distance $\sqrt2\,t$. All local tests of Section~\ref{ca:sec}
are evaluated on $X/t$, including division of the period cochain
by $t$. Observe every vertex by adding an independent error of
normalized radial density $K_i$, supported in a ball of radius
$R_i\le R$ in thermal units. The radii can depend on independent
auxiliary data drawn before making the observations. Denote the
observed positions by $Y$. Impose the fundamental-domain
restriction of Section~\ref{ca:tests} on one $Y$ coordinate.
Indeed one can first impose it on the corresponding $X$ coordinate,
add errors in the Euclidean lifts and then translate both maps by
a common period to meet the new restriction. This piecewise
translation is invertible up to boundary choices and has volume
factor one.

Use a trial pressure $p$ in physical units. Write
$c_t=p-t+8\log t$, with $|c_t|\le C_*$, and take $t$ large enough
that $t/2\le p\le2t$. Recall $V_C$ from \eqref{ca:vol},
$\Delta_I$ from \eqref{ca:delta}, and let
$m_I$ be the number of ghosts of the component $I$. Put
\begin{align}
 p_t&=p/t^8,\qquad
 U_C(Y)=p_t(V_C(Y)-t^8 v_C)+c_t v_C
                       &&(C\text{ regular}),\notag\\
 U_I(Y)&=p\Delta_I(Y/t)+c_t\sum_{q\in V_{\rm r}(I)}a_A(q)
                         +8(\log t)m_I .\label{sp:constants}
\end{align}
Then with $n=|\mathsf V|$ and $N$ the number of real vertices,
\begin{equation}\label{sp:area}
 e^{tN-pV}t^{-8n}
  =\exp\left(-\sum_I U_I(Y)-\sum_{C\text{ regular}}U_C(Y)\right).
\end{equation}
This follows from \eqref{ca:deficit}, since $n=N+\sum_I m_I$ and
$\sum_C v_C+\sum_{I,q}a_A(q)=N$ in the indicated sums.
The power $t^{-8n}$ rescales the original positions, whereas the
observation kernels have mass one in thermal units. The identity
holds on folded maps as well.

\subsection{Marking cells and pinning vertices}

For a regular cell write $D_CY$ for its array of simplex gradients,
using the mean interpolation at the extra center, and abbreviate
$d_C(D_CY)$ of Section~\ref{hx:cell} to $d_C(Y)$. Fix
$H\ge C(1+R)$ with $H/t$ sufficiently small. At each such cell
insert $1=\chi_C(Y)+(1-\chi_C(Y))$, with a smooth cutoff of
$d_C(Y)^2/H^2$ equal to one on $[0,1]$ and zero on $[4,\infty)$.
It is smooth since its support lies in the tube of smooth polar
factor. Let $\mathcal A$ consist of the exceptional simplices
$\mathcal I$ and all regular cells taking the second summand,
and put
\[
              A_0=\bigcup_{C\in\mathcal A}\mathsf V(C).
\]
All distance enlargements in this section use the original graph,
without added centers. Set $K_P=\{C:\mathsf V(C)\subset P\}$
for $P\subset\mathsf V$.

\begin{lemma}\label{sp:mask}
For $l\ge1$ and any set $S\subset\mathsf V$,
$|B_l(S)|\le C(1+l)^8|S|$. There is a fixed $C_0$ such that
every vertex farther than $C_0(l+1)$ from $A_0$ has an ordinary
lattice chart through graph radius $l$ if $L\ge C_0(l+1)$, where
$L$ is the global size in \eqref{ge:vol}.
\end{lemma}
\begin{proof}
Use Proposition~\ref{pu:both} for volume growth, and
Lemma~\ref{ch:ball} with the singularities among the vertices of
$\mathcal I$. The distance comparison of Section~\ref{ch:sec}
includes the incident cells on decreasing the chart radius by
a fixed factor. In particular, the conclusions hold when tests
on observed positions are removed.
\end{proof}

Call $B_{l_*}(A_0)$ the compulsory pins. Choose $l_*$ sufficiently
large for the following purposes. First it includes the supports
$\mathcal P_I$ in Section~\ref{ca:components} and the complete
fixed searches required for the price argument below. Second,
for any $P\supset B_{l_*}(A_0)$ all edges of regular cells
outside $K_P$ are active in Section~\ref{hx:section}.
For this use the chart exclusions $A_0$ and take $l_*$ a large
constant times one plus the largest chart radius in the scalar
continuation. Indeed every corner of such a cell lies within two
steps of a vertex outside $P$. We always take the global size
large enough to allow these charts. In particular, $l_*$
can be fixed polynomially in $\sigma$ before choosing $H$.
If $A_0$ is empty there are no compulsory pins.

\subsection{The exact density}

Set $V_f=\mathsf V\setminus P$, and let $E_f$ be the edges with
at least one endpoint in $V_f$. They are all ordinary real edges.
Use fixed cochain shifts in all edge differences. Put
\begin{equation}\label{sp:like}
 Z_{E_f}(Y;X_P)=
 \int\prod_{i\in V_f} K_i(X_i-Y_i)\,dX_i
       \prod_{ij\in E_f}\mathbf1_{\{|X_j-X_i|\ge\sqrt2\,t\}} .
\end{equation}

\begin{proposition}\label{sp:splice}
Fix the carrier, periods, observation radii and one summand of
the geometric cutoff expansion. Choose $P$ containing the compulsory
pins. Integrating $X_{V_f}$ gives for this summand of
$e^{-pV} Z_{\mathbb T}(t)$ the density with respect to
$dX_P\,dY$, up to the automorphism divisor,
\begin{equation}\label{sp:density}
 J_P(X_P,Y_P)\,
 \prod_{C\notin K_P}\left(\chi_C(Y)e^{-U_C(Y)}\right)
                           Z_{E_f}(Y;X_P).
\end{equation}
Any further tests of $Y$ and $X_P$ may multiply this formula.
The retained weight satisfies
\begin{align}
 0\le J_P
 &\le \prod_{i\in P}K_i(X_i-Y_i)\notag\\
 &\quad{}\times\exp\left\{-ct|\mathcal I|-
        c\sum_{C\in K_P\setminus\mathcal I}d_C(Y)
                    +C(1+C_*+R)|P|\right\} .\label{sp:price}
\end{align}
Here and below $|\mathcal I|$ counts exceptional simplices.
The per-pin error is independent of $H$.
\end{proposition}

\begin{proof}
From Section~\ref{ca:tests} separate off all real root lower
bounds on edges, taking just one copy per edge. Include in this
list also the real lower bounds on the edges of exceptional
simplices with two real endpoints. For the other tests reason
as follows. Every center farther than a fixed $l_1$ from $A_0$
has an ordinary chart containing its searches, including enough
extra cells for the ordinary-patch argument after
Proposition~\ref{ca:embed}. Its tests hold automatically under
the remaining root inequalities on the support of all unmarked
cutoffs and kernels. Indeed there $d_C(X)\le2H+CR$ through the
entire required neighborhood. Division by $t$, and comparison
of rotations across facets as in that argument, give the fixed
tolerance for a common rotation. These statements apply to
searches using all the prescribed paths, since they lie inside
the chart and a closed cochain has zero periods there. Keep
the full tests at centers within $l_1$ of $A_0$, taking $l_*$
large enough that their supports lie in $P$. This convention
includes all checks on ghosts. Retain the indicators $J_I$ of
\eqref{ca:charge} and weights $w_I$ of Lemma~\ref{ca:localnorm}.

In $J_P$ put the tests just retained, the lower bounds on edges
with both ends in $P$, the kernels at $P$, and all cutoff factors
in $K_P$ (including $1-\chi_C$ at regular marks). Multiply by
$\exp(-\sum_I U_I-\sum_{C\in K_P\setminus\mathcal I}U_C)$.
This leaves precisely the other factors in \eqref{sp:density}
by \eqref{sp:area}. In particular, there is no remaining test
on nonneighboring pairs. The automatic-test assertion was needed
only for this identity, before any exterior cutoff was removed.

For the estimate we use just the support of $J_P$. On each
cell of $K_P$ the lifted $X$ positions have diameter at most
$Ct$. For exceptional cells and marked regular cells this
follows from the retained tests. For all other cells in $K_P$
it follows from the cutoffs and kernels. Changing $Y$ to $X$
in the two sums of $U$ therefore costs at most $CR$ per cell,
by multilinearity of signed volume and $p\le2t$. On every
regular cell in $K_P$ all its edge inequalities hold. The
marked ones satisfy the regular-cell matching test on $X/t$.
The other ones satisfy $d_C(X)\le2H+CR$. Thus in both cases
the local metric argument of Lemma~\ref{pk:rigidity} applies.
In particular
\[
      d_C(Y)\le CR+C t\,s_C(X/t),\qquad
             V_C(X/t)-v_C\ge c\,s_C(X/t).
\]
The second assertion here needs only proximity to a rigid
motion of this cell and the nonnegative edge excesses, as in
the last two paragraphs of that proof. Sum the volume terms
first on each $I$ together with the disjoint lists $\mathcal U_I$
of \eqref{ca:charge}. They give at least
$ct(|\mathcal I|+\sum_I\sum_{C\in\mathcal U_I}s_C(X/t))$ by the
retained indicators and $p\ge t/2$. Use the separate regular
bound on all other cells in $K_P$. The ghost logarithm in
\eqref{sp:constants} has favorable sign and $\prod_I w_I\le
C^{\sum_I m_I}$. Bounded incidence gives $|K_P|\le C|P|$, proving
\eqref{sp:price}. The remaining pin kernels integrate to one
in $X_P$ for fixed $Y$.
\end{proof}

\paragraph{Volume at other backgrounds.}
For any other position map $N$ with the same periods and
$N_P=Y_P$ we have exactly
\begin{equation}\label{sp:null}
 \sum_{C\notin K_P}\left(V_C(N)-V_C(Y)\right)=0 .
\end{equation}
If $|N_i-Y_i|\le CR$ only at the pins (in place of equality),
the absolute value of this sum times $p_t$ is at most $CR|P|$
on the support of $J_P$. Indeed the complete sum vanishes by
\eqref{ca:vol}, and the change on $K_P$ has the stated bound
by the same diameter estimate. The equality for free variations
also holds in a ball with fixed boundary trace by cancellation
on the interior facets.

\subsection{Pinned edge terms in the continuation}

Use $\mathcal U$ from \eqref{hx:global} on the regular cells,
including the regular cells in $K_P$. The list of edges for this
continuation is the union of their original edges, and assignments
are among incident regular cells. Edges incident only to pinned
cells can be treated this way even near an exceptional simplex.
No degree identity on these edges is needed. For the active
edges in the scalar list all incidences are ordinary.

Let $G_C=D_CY$ on $C\notin K_P$, and reset $G_C=(t+a)R_C$ on
regular cells of $K_P$, where $a$ is bounded and $R_C$ any
prescribed rotation. If $u$ vanishes at the pins, write
$V_M=G+Du$ as an array on the regular cells. For an edge
$e=ij$ of a cell outside $K_P$ let $s_e(Y)=|Y_j-Y_i|-\sqrt2\,t$.
Freeze the constant
\begin{equation}\label{sp:subtract}
 C_P^0=\sum_{C\in K_P\setminus\mathcal I}D_{*,C}(G_C)
     +\sum_{C\notin K_P}
        \ \sum_{\substack{e\subset C\\e\subset P}}
                       \theta_{Ce}U_s(s_e(Y)).
\end{equation}
In the second sum $e\subset P$ means both endpoints are pinned.
The constant is fixed along free variations.

Assume now that $V_M$ lies in the inner tube of \eqref{hx:diag}
off $K_P$. Then
\begin{align}
 \mathcal U(V_M)-C_P^0-\tau\sum_{C\notin K_P}\mathcal D_C(G_C)
 &=\sum_{e\in E_f} U_s(s_e(Y+u))\notag\\
 &\quad{}+\mathbb E_\pi B_\pi\big((k_{\pi(e)e}((V_M)_{\pi(e)}))_{
              e\ {\rm active}}, V_M\big). \label{sp:active}
\end{align}
Indeed $\mathcal D_C(V_M)=t^{-6}V_C(Y+u)$ on $C\notin K_P$
by \eqref{hx:det}, and their sum equals the sum at $G$ by
\eqref{sp:null}. Also $Z_C(V_M)=0$ in \eqref{hx:diag} by
cell compatibility. Every edge of $E_f$ has all its incidences
outside $K_P$, with weights summing to one. The pinned edges
there are unchanged. This proves the subtraction including all
mixed cells. One must add the physical pressure terms $U_C(Y)$
off $K_P$ when using this comparison in \eqref{sp:density}.

The last term of \eqref{sp:active} consists of bounded
interactions, including the clipped scalar corrections. By
\eqref{hx:moment}, clipping and Lemma~\ref{sp:mask}, the sum of
absolute values of the interactions reading a pin or a pinned
cell is at most $C_\sigma|P|$ with a polynomial $C_\sigma$
independent of $H$ and of $\tau^{-1}$. The angular cutoffs have
size at most one here. In contrast, the pinned edge terms of
\eqref{sp:subtract} could have size of order $H^2$ and their
cancellation uses equality. An edge with exactly one pinned
endpoint is still in $E_f$. The identity concerns values in
the inner tube only. In independent matrix variables one keeps
the full continued function with the determinant term, as in
Proposition~\ref{hx:extend}. Along the free compatible variations
the subtraction in \eqref{sp:active} is constant, so it does
not change the free minimization or the free gradient operator
in \eqref{le:def}. Changing pins requires computing these
constants again.

\section{Choosing a boundary with small strain}\label{am:sec}

Write $k=|\mathcal A|$. Assume first $k>0$. Fix $\ell_0,K\ge1$
polynomially in $\sigma$, before $H$, and take $\ell_0$ large
enough that the first set below contains all compulsory pins.
Use integer widths, rounding upwards as necessary. Set
\[
 P_j=B_{10j\ell_0}(A_0),\qquad
 Q_j=Hk+\sum_{C\in K_{P_j}\setminus\mathcal A}d_C(Y).
\]
Keep the raw constraints, kernels and geometric cutoffs throughout
the largest neighborhood used here. In particular each unmarked
cell there satisfies $d_C(Y)\le2H$.

\begin{lemma}\label{am:selection}
For $J$ polynomial in $1+\ell_0+K$, independent of $H$, write
$P^+=P_{J+1}$. There is some $1\le j\le J$ such that $P=P_j$
satisfies
\begin{align}
 \sum_{\substack{C\notin K_P\\
                    \operatorname{dist}(C,P)\le4\ell_0}}d_C(Y)
       &\le Q_j/K,\qquad
  |P|+|P^+|\le C(J+1)^8\ell_0^8 k .\label{am:good}
\end{align}
Distance from a cell is the minimum distance from a corner.
Apart from the pin kernels the negative log cost in
\eqref{sp:price} is at least
$c(t|\mathcal I|+Q_j)-C_\sigma k$ with $C_\sigma$ polynomial
independently of $H$, provided $R,C_*$ are fixed polynomially
before $H$.
\end{lemma}

\begin{proof}
By Lemma~\ref{sp:mask} the size bound holds for all $j$.
All cells in the sum are unmarked, and their corners lie
within $4\ell_0+2$ of $P_j$. The sum is therefore bounded by
$Q_{j+1}-Q_j$. Failure at every step would give
\[
     (1+1/K)^J Hk\le Q_{J+1}
            \le C(1+(J+1)^8\ell_0^8)Hk .
\]
Taking $J=\lceil C'(1+K+\ell_0)^3\rceil$ with $C'$ sufficiently
large contradicts this inequality. For the price use
$d_C(Y)>H$ on regular marks and $H\le t$ for exceptional simplices.
\end{proof}

The choice is needed only after taking absolute values, when
one can sum over these $J$ choices imposing \eqref{am:good}.
The indicators use only $Y$, and the exact integration keeps
the original positions throughout $P^+$. With no geometric
marks take $P=P^+=\varnothing$ and $Q_j=0$, with one choice.

\paragraph{Strain of a mean on the chosen collar.}
Here is a version for arbitrary joint laws supported on
\eqref{am:good} at a fixed $j$, with finite second moments.
For a regular cell in that collar let $G_C=D_CY$,
$M_C=\mathbb E G_C$, $b=t+a$ with bounded $a$, and let
$O_C=bR_C$ minimize $|M_C-bR|_C$ over $SO(8)$.
Then
\begin{equation}\label{am:mean}
 |M_C-O_C|_C
 \le C(1+\mathbb E d_C(Y))
          + C t^{-1}\mathbb E|G_C-O_C|_C^2 .
\end{equation}
In fact $|N_C(M_C)|_C\le\mathbb E d_C(Y)$ for the zero-mean
part of the array. Set $A=A_C(G_C)$ as in
Section~\ref{hx:cell}. By stationarity $S=R_C^t\mathbb E A-bI$
is symmetric. Hence
\[
  2b S=\mathbb E\left[A^tA-b^2 I
                -(A-bR_C)^t(A-bR_C)\right].
\]
Factor $A^tA-b^2I$ about a nearest $tR$ to $A$. Its norm is at
most $Ct(1+d_C(Y))$ since $d_C(Y)\le2H\ll t$.
The other product has norm at most $|G_C-O_C|_C^2$.
This proves \eqref{am:mean} even at nonunique minimizers.

For example, suppose $G-O=DZ+W-Dw$ there with
$\sup_C\mathbb E|D_CZ|_C^2\le C_\sigma$. Summing
\eqref{am:mean} against cell coefficients of norm at most
$C_\sigma$ costs at most
\[
 C'_\sigma k+C''_\sigma\mathbb E Q_j/K
             +(C''_\sigma/t)\mathbb E(\|W\|^2+\|w\|^2).
\]
Use bounded incidence and the size estimate in
\eqref{am:good} for the reference term and the constant term.
Only $C'_\sigma$ needs this size bound. In particular,
$C''_\sigma$ can be chosen before $K$ whenever the coefficient
bound is fixed before $K$. This last distinction permits absorbing
the collar cost into the geometric price independently of the
number of pins.

\section{Sparse selection and removal of exterior tests}
\label{sg:sec}

Let $V$ be any finite graph, let $H\ge1$, and let $B_x\in[0,1]$
be local tests indexed by a candidate set $U\subset V$. In the
indicator case the event $B_x=1$ is a trigger. The values can
depend on further labels and coordinates, which we hold fixed
for the identities. Separation always means graph distance
strictly greater than $H$. In this section alone $H$ is the
separation, denoted by $s$ in the application. For a separated
set $I$ and marks
$\tau_i\in[0,1]$ at its sites, put
\[
 m_x(I,\tau)=\min\big(\{\tau_i:i\in I,\
                       \operatorname{dist}(i,x)\le H\}\cup\{1\}\big).
\]
Lebesgue measure for the retained marks is denoted by $d\tau_I$.

\begin{lemma}\label{sg:gates}
There are two exact identities,
\begin{align}
 1&=\sum_{I\subset U\,\mathrm{separated}}
 \int \prod_{i\in I} B_i
       \prod_{x\in U\setminus I}\big(1-m_x(I,\tau) B_x\big)
                                      \,d\tau_I,\label{sg:cover}\\
 \prod_{x\in U}(1-B_x)
 &=\sum_{A\subset U\,\mathrm{separated}}(-1)^{|A|}
 \int \prod_{i\in A}B_i
      \prod_{x\in U\setminus A}\big(1-(1-m_x(A,\tau))B_x\big)
                                      \,d\tau_A.\label{sg:remove}
\end{align}
An integral over an empty list has its natural value.
The first identity keeps a factor $1-B_x$ at all sites outside
the $H$-neighborhood of $I$. The second has no tests at all
outside the $H$-neighborhood of $A$.
\end{lemma}

\begin{proof}
Use independent Bernoulli variables of success probabilities $B_x$
and independent continuous uniform priorities. Process successes by
increasing priority, keeping one if no earlier accepted site is at
distance at most $H$. The accepted set is $I$ precisely when its
members succeed and every other success has priority exceeding
the minimum in the display, with ties ignored. For a prescribed
$I$, fix the priorities at its sites before testing acceptance.
The other sites then contribute the independent factors
$1-m_x B_x$. Integration over the original uniform priorities
and summation over $I$ give \eqref{sg:cover}.

For \eqref{sg:remove} fix a priority order and write
$F(W)=\prod_{x\in W}(1-B_x)$. If $v$ is first in $W$, the recursion
\[
 F(W)=F(W\setminus\{v\})-B_v
       \prod_{x\in W\cap(B_H(v)\setminus\{v\})}(1-B_x)
                                  F(W\setminus B_H(v))
\]
uses $B_H(v)$ for the closed graph ball. Iteration gives one term
for each separated set $A$ where the second alternative was taken.
Indeed a prescribed separated $A$ is attainable for every order
by taking the second alternative precisely at its members. None
can be removed by an earlier such choice. Each unselected vertex
contributes $1-B_x$ exactly when an earlier chosen vertex lies
within $H$ of it. For this fixed term, given the priorities on
$A$, these events are independent over the other sites, with
probabilities $1-m_x(A,\tau)$. Averaging proves the formula.
\end{proof}

We use the identities in this order. Apply \eqref{sg:cover}
outside any prescribed exceptional neighborhoods. On its
support every site with $B_x=1$ lies within $H$ of a selected
site. Thus we can exclude any invalid conditional integration
by setting $B_x=1$ at the offending sites. Perform the
integration while the exterior factors are present. Keep the
cover factors on a fixed enlargement of the selected and
exceptional neighborhoods. Elsewhere extend the resulting
formulas from their passing set and apply \eqref{sg:remove}.
The exterior set must be fixed before this second expansion,
and its tests may use only variables still present.

For a fixed second selection the sign is $(-1)^{|A|}$ and
every other factor of \eqref{sg:remove} lies in $[0,1]$.
The priorities have unit volume. If the tests and candidate
decisions have range $h$, the second product reads only the
$(H+h)$-neighborhood of $A$. Thus no count exponential in
the volume of a ball occurs, and the local factors split
on disjoint determining neighborhoods.

\section{Which original coordinates to retain}
\label{rc:section}

We keep the original particles on a larger set than the one
used to charge geometric defects. This distinction and the
two sparse identities follow the hard-disk construction
\cite[Sections on exterior tests and retained coordinates]{disk}.
Here the grid pieces have a fixed finite number of colors,
using Section~\ref{gr:sec}, and the cells for geometric charges
are the original simplices and cross polytopes.

Draw the grid of Proposition~\ref{gr:grid} with length $l$ and
$T$ rounds. In deciding eligibility for this grid take only
vertices incident to exceptional simplices as exclusions. This
uses the carrier before drawing observations. Use the normalized
compact kernels with radius $R_i$ of the owner's color at
each site, and $R_-$ on the residual. Thus in the convention
with one $X$ vertex fixed in a fundamental domain we have, for
each $X$,
\[
 \int \prod_i K_i(X_i-Y_i)\,dY\,d\mathbb P_{\rm grid}=1 .
\]
We can then transfer the translation convention to $Y$ as
in Section~\ref{sp:sec}.

Let $P^+$ be the deterministic enlargement $P_{J+1}$ of
Lemma~\ref{am:selection}, empty if $A_0=\varnothing$. Thus
$P^+\subseteq B_W(A_0)$ for a polynomial $W$ fixed before $H$.
All selections use $P^+$. The price mask $P$ can be any of the
nested masks in that lemma. Let $h$ bound the range of the
observation tests. Take
\[
             s\ge C\big(1+h+(T+1)l\big),
\]
with $C$ sufficiently large for all fixed grid and chart
constants, including separation of the grid label sets.
Candidates lie outside $B_s(P^+)$. They have ordinary charts
through radius $cs$ by Lemma~\ref{sp:mask}, with $cs$
larger than all required initial chart radii. We can further
increase $s$ for the separation of observation witnesses.
For definiteness set a trigger to zero if its chart is absent.
Use the ball counts of Lemma~\ref{sp:mask} on every carrier.
\subsection{The two selections and the exact incidence rule}

On the candidate set $V\setminus B_s(P^+)$ separately use
\eqref{sg:cover} with separation $s$ for
\begin{enumerate}
\item the indicator $F_x$ of a grid failure, with selected set $I_g$,
\item the observation failure indicator $B_x$, with selected set $I_o$.
\end{enumerate}
The observation trigger equals one exactly when one of the
local regularity requirements in Section~\ref{ob:sec} fails.
It flags both endpoints of an offending edge or all corners of
an offending cell. It reads only $Y$ and the auxiliary data.
The two normalized selections are
pointwise identities, with no separation required between lists.

Let $J=I_g\cup I_o$ and set
\[
       V_*=B_{5s}(P^+)\ \cup\ B_{5s}(J).
\]
The constant $5$ can be increased for any prescribed fixed number
of extra layers. Select as permanent pins the residual sites in $V_*$ and all
blocks whose full translate meets $V_*$ or is adjacent to such
a residual site. Take the upward closure from Section~\ref{gr:sec},
including all requested blocks even if their assigned pieces are
empty. Denote the union of the resulting pinned pieces, including
the retained residual singletons, by $D_{\rm all}$ and put
$D=D_{\rm all}\setminus P$. The set $P$ need not itself
consist of whole pieces.

\begin{lemma}\label{rc:incidence}
On the support of the two cover selections,
\begin{equation}\label{rc:bounds}
 V_*\subseteq D_{\rm all}\subseteq B_{6s}(P^+)\cup B_{6s}(J),
 \qquad
 |D_{\rm all}|\le C(W+s)^8|A_0|+Cs^8(|I_g|+|I_o|).
\end{equation}
All observation failures with their determining balls of radius
$h$, and all residual vertices, lie in $B_{2s}(P^+\cup J)$.
In particular every free vertex and every pin with a free
neighbor obey the regular observation requirements.
If these requirements include those of Lemma~\ref{gr:feasible},
the common and conditional strict feasibility estimates hold
for every realization of the pin kernels. Thus no
additional test of a pin displacement or enlargement depending
on $X$ is needed.
\end{lemma}

\begin{proof}
Every mandatory observation failure outside $B_s(P^+)$ lies in
$B_s(I_o)$ since an uncovered trigger of value one gives a
zero factor. The same argument places all residual vertices
outside $B_s(P^+)$ in $B_s(I_g)$ by Proposition~\ref{gr:grid}.
The determining balls stated in the lemma therefore lie in
$B_{2s}(P^+)\cup B_{2s}(J)$. Every full block has diameter
at most $Cl$ and closure adds at most $m$ further steps in
the piece graph. This proves the inclusions in \eqref{rc:bounds}
and the size estimate follows by the volume bounds. A pin with
a free neighbor has distance at least $5s$ from the sources
and is owned by a block of higher color than the adjacent
free owner by the upward closure rule. Hence every required
$Cl$-ball at the interface lies outside $B_{2s}(P^+\cup J)$.
All intervening cells in these balls pass. This gives the
common rotations required in \eqref{gr:angle} even if the
assigned pieces are disconnected. The displacement at such a pin is bounded
by the radius of its own kernel, exactly as required in
Lemma~\ref{gr:feasible}. The unintegrated sites inside the
pinned region can carry arbitrary original constraints.
\end{proof}

If a larger collar is needed, use $B_{5w}(P^+)\cup B_{5w}(J)$
for any $w\ge s$ and replace $s$ by $w$ in \eqref{rc:bounds}.
The selection separation remains $s$.

\subsection{Separation of the geometric price}

We give the exact splitting for this choice of $D$, suppressing
fixed shifts in the edge differences. Put $F=V\setminus D_{\rm all}$
and write $E[D]$ for the edges with both ends in $D$ and
$E(D,P)$ for those with one end in each set. In
\eqref{sp:like} take $V_f=V\setminus P$ and allow the individual
kernels $K_i$. Its value is
\begin{align}
 \int\ &\prod_{i\in D} K_i(X_i-Y_i)\,dX_i
 \prod_{ij\in E[D]\cup E(D,P)}
               {\bf1}_{\{|X_j-X_i|\ge\sqrt 2\,t\}}\notag\\
 &\quad\cdot
 \int \prod_{i\in F}K_i(X_i-Y_i)\,dX_i
      \prod_{ij:\{i,j\}\cap F\ne\varnothing}
               {\bf1}_{\{|X_j-X_i|\ge\sqrt 2\,t\}} .
                                           \label{rc:split}
\end{align}
Here $X_D$ is integrated last. Every edge occurs exactly once
in \eqref{rc:split} or in $J_P$ of Proposition~\ref{sp:splice},
since no edge joins $P$ to $F$. The second integral is the
conditional integral of Proposition~\ref{dc:block}. Every contact
with a free endpoint is counted at the
integration of its earliest free endpoint color, including
the contacts to later pieces. Temporary deletions
in estimating the decimation leave this identity unchanged.

In taking absolute values we shall need the scalar tangent
on every edge of $E_f$. We therefore keep the $E(D,P)$
indicators through the comparison, as detailed below.

\subsection{Finite determining sets and removal of the outside tests}

For fixed first selections the pieces meeting $V_*$ and their
closure can be computed within $B_{7s}(P^+)\cup B_{7s}(J)$,
including the grid labels. Count residual sites as separate
singletons and include just those meeting $V_*$. On the cover
support these are all residual sites. Use the same local rule
even where a cover vanishes. In particular $D_{\rm all}$ never
requires a search for distant residual sites.

After conditional integration keep both covers on a fixed larger
neighborhood of $D_{\rm all}$ containing the comparison collars.
The remaining products consist of $1-F_x$ and $1-B_x$. Continue
the local integration formulas off their passing sets before
applying \eqref{sg:remove}, as specified in Section~\ref{io:sec}.
The two resulting signed lists $J_g,J_o$ leave $D_{\rm all}$
unchanged. Each new factor has modulus at most one and all are
supported in $B_{2s}(J_g\cup J_o)$. In particular they include
$\prod_{x\in J_g}F_x$ and $\prod_{x\in J_o}B_x$.
Since the retained neighborhood contains $V_*$, each of
$I_g\cup J_g$ and $I_o\cup J_o$ has separation $s$. The trigger
balls of radius $s/10$ therefore have multiplicity at most two.

If the other factors admit a nonnegative upper bound $U_*$ uniform
in grid labels, Proposition~\ref{gr:grid} gives
\[
 U_*\,\mathbb P(F_x=1\text{ for every }x\in I_g\cup J_g)
 \le U_*e^{-cT(|I_g|+|J_g|)} .
\]
This estimate uses the product law of the labels before observing
the particles. It needs no independence between grid failures and
observation tests. The priorities have unit volume, and
$D_{\rm all}$ is determined by labels and selections. There is
therefore no sum over its possible shapes.

\subsection{Integrating the remaining grid labels}

The leading regular density outside the comparison region is
independent of the grid. A bounded-range difference $q_i$ there
satisfying $|q_i|\le\epsilon<1$ contributes
a factor $1+v_i=\exp(q_i)$ with $|v_i|\le2\epsilon$.
For the connected log terms of Proposition~\ref{dc:block} make
the same expansion individually. At fixed labels the sum of
absolute values of nonconstant factors of order $p$ reading a
given piece is bounded by $2\exp(-c p l^{1/8})$ after decreasing
$c$. The distinguished insertion edge must meet the determining
union, adding at most $Cpl^8$ choices, absorbed in this bound.
Summing over $p$ gives absolute convergence on a finite carrier.

Index each connected term by its distinguished edge $e$, the set
$S$ in $\Phi_{S,p}$, and $p$. Take the difference with and without
$e$ and average over the relative order before exponentiating.
The average depends only on the determining pieces. No ordering
is recorded.

For recording a connected term attach independent continuous
priorities to all vertices. Use as root the lower-priority
free endpoint, or the only free endpoint of a crossing, and
record the edge. Recover the owner block there. Use the
connected union of determining neighborhoods of $S$ in the
fixed piece graph, including both endpoint blocks if free.
Take a breadth-first tree rooted at the first owner, breaking
ties by the priorities of the block centers. Include extra
fixed layers in the defining convention if needed for
connectedness. Encode the walk around the tree by its successive
block centers and colors, recording also which of the bounded
number of local factor labels at each center belong to $S$.
This includes empty pieces. Require that this be precisely the
tree and the walk reconstructed by the given choices. Thus
each occurrence has just one code off null sets of priorities.

There are $O(p)$ steps, each to a center within distance $Cl$
of the previous one. The initial center is within the same
distance of the root. Each step has at most $Cl^8$ choices
by Lemma~\ref{sp:mask}. Tree and label decisions add a bounded
factor per visit. A product chooses a set of codes without
repetition. No order variables are needed besides the priority
labels to break ties in coding.

A code reads labels within $Cp$ balls of radius $C(T+1)l$
about the recorded sites, enough to recover its pieces, their
bounded neighboring layers and the kernel radii. Set its weight
to zero if the incidence or priority checks fail. To verify the
pin status read the first selections within $7s$ and $A_0$
within $W+7s$, adding the widths of any comparison collars.
The union bound above controls the size of these neighborhoods.
The number of codes at fixed root and order is at most
$(Cl)^{Cp}$. Even when the labels vary with the code, its
individual uniform bound is $\exp(-cp l^{1/8})$ by
Proposition~\ref{dc:block}. Hence the sum of the suprema
has the same bound after decreasing $c$.

Integrate the labels on these determining neighborhoods and
those of the retained particles and sparse gates. Unused labels
have mass one. On disjoint sets of labels the integrations
factor by Fubini. In particular the grid may be removed from
the regular formula without introducing a cost per unmarked site.

\subsection{Keeping crossing contacts in an upper bound}

To keep the crossing contacts, put
\[
                   P'=\{x\in P:\operatorname{dist}(x,V\setminus P)=1\}.
\]
Use \eqref{sp:price} and integrate the remaining product kernels
on $P\setminus P'$ to one. In \eqref{rc:split} integrate the sites
of $P'$ as additional variables with their own normalized kernels.
Keep every indicator in $E(D,P)$ but introduce no edges between
sites of $P'$. This is an upper bound with the same geometric cost
as above, by Fubini. In particular the resulting artificial graph
has exactly one row for each side with at least one endpoint off
$P$. There is no row on a side whose diagonal contribution was
removed in \eqref{sp:subtract}. No pins in $P'$ are required to
satisfy a conditional feasibility property, since their only
contacts meet the retained raw region, not $F$.

A crossing edge has ordinary charts and all its incident cells
are unmarked. The mean $N_i$ of an added site satisfies
$|N_i-Y_i|\le R_+$. We restore $Y_i$ only after passing to a
scalar tangent with fixed, bounded slopes. Then each evaluated
offset changes by at most $R_+$. At fixed $z_e$ the remainder
$\rho(s_e-z_e)=\min(|s_e-z_e|^2,|s_e-z_e|)$ changes by
at most $2R_+$ by Lipschitz continuity.
The total cost is $O(R_+|P'|)$ by bounded incidence.
In Lemma~\ref{hp:coercive} all terms involving directions near
$P'$ are compared at bounded scalar arguments before this step.
Restoring the endpoint earlier in a quadratic term could cost
order $H R_+$ per site.

\section{The regular density and the observation checks}\label{ob:sec}

Choose a dyadic length $l$ for the truncation of the pressure
list of Corollary~\ref{lh:list}. We use the same length for
the grid. It can be a sufficiently large fixed power of $\sigma$
up to dyadic rounding. Indeed the radius ratios in
\eqref{gr:scales} may be fixed and all radii fixed multiples
of a common power of $\sigma$ greater than two. Take the
exponent of $l$ large enough for \eqref{ga:Asmall} and
\eqref{hc:stretched} at fixed fractions of $l$, with their
polynomial losses, to be at most $e^{-c R_-^2/\sigma^2}$
and $e^{-c l^{1/8}}$, respectively. The list truncation
error on ordinary charts is then smaller than any fixed inverse
power of $\sigma$, including derivatives through order five.
This follows by taking $k$ large in the bound
$C_k\sigma^{C(k+1)}(1+r)^{-k}$ after fixing the exponent
of $l$ larger than $C+2$. Counting centers, inputs and any
prescribed moments in the discarded tail uses a fixed further
power of $r$. The exponent of $l$ can also cover the transfer
of the scalar quadratic bounds. Use the continuation
\eqref{hx:global} with this list and, throughout the initial
calculation, use $\tau=c_*/H$ with $c_*>0$ sufficiently small.
The propagation radius of Section~\ref{le:section} has a
polynomial bound in $1+\sigma$ independently of $H$ since
$\log t\le\sigma$. Fix $\kappa\ge12$ there.

For observations in an ordinary chart use the physical rule
of \eqref{le:def} without price pins, putting $G=DY$,
$u=u_+(G)$, $M=Y+u$ and $V_M=G+Du$. We always use a chart
large enough to read this finite rule in its interior.
Write $s,n$ for the offsets and normals read at $V_M$.
Use $\mathcal H(G)$ with the determinant subtraction computed
at the moved input, namely
\[
      \mathcal H(G)-\tau\sum_C\mathcal D_C(V_M).
\]
At a cell in the positive tube this subtraction cancels
the determinant in \eqref{hx:diag}. On a compatible passing
neighborhood where the offsets are in the unclipped interval
and all angular cutoffs are one, the grouped edge and site
terms in the negative log are therefore
\begin{equation}\label{ob:leading}
      c_{e,l}(s,n),\qquad
      m|u_i|^2/2-(EG)_i\cdot u_i,\qquad m=\sigma^{-2}.
\end{equation}
Here $c_{e,l}$ includes all list increments through $l$, and
we have grouped the shares of the quadratic on the incident
cells with the subtraction in \eqref{hx:B}. Only the grouped
identity uses the nonlinear determinant subtraction. In the
convex comparison we use \eqref{le:shift} and \eqref{sp:null}.

\subsection{What is tested}

Take a closed interval $I_{\rm good}$ containing $\sqrt2[3/5,8/5]$
in its interior, with a slightly larger interval still strictly
inside $[a',b']$ in Section~\ref{hx:section}. At a vertex $i$
test the following conditions, including the incident original
cells and their original edges.
\begin{enumerate}
\item Each length at $M$ minus $\sqrt2\,t$ belongs to
$I_{\rm good}$. Each cell at $V_M$ is in the inner positive tube.
\item $|u_i|\le C_0\sigma^2$ and $d_C(Y)\le U$ for every
incident $C$, where $C_0$ is a sufficiently large fixed constant
and $U$ a fixed multiple of $1+\sigma^2$.
\end{enumerate}
Use the grid radii with \eqref{gr:scales} for this $C_0$ and a
fixed $0<a_0<\min I_{\rm good}$, and take $H>2U$. A patch of
passing checks satisfies Lemma~\ref{gr:feasible} wherever the
required neighborhoods are included. Indeed
Lemma~\ref{hx:projections} gives $d_C(M)\le C$, and propagation
across common facets gives \eqref{gr:angle} for $t$ large
enough in terms of the indicated polynomial scales.

It suffices to price a length exit inside a larger neighborhood
if all the geometric cutoffs there are retained. To see this,
suppose $d_C(Y)\le 2H$ and that all the indicated lengths pass
on such a neighborhood. By \eqref{le:growth},
$|u_i|\le P(\sigma)(1+H)\ll\tau t$ in the interior, so $V_M$
lies in the inner tube there. The length condition gives
$d_C(M)\le C$ as before. Propagation of rotations across
the polynomial range puts the angular cutoffs in their constant
regions. In the residual equation
\[
      -mu=D^*\mathcal U'(V_M)-EG-r_+(G)
\]
the sum of the determinant forces at the central sites is
zero by compatibility. A variation through $D$ sees identical
edge increments on all incident cells. The scalar slopes,
including the restored quadratic, are uniformly bounded by
\eqref{hx:transfer} and \eqref{hx:angle}. The normal derivatives
in matrix units cost $P(\sigma)/t$, and the other two terms
are negligible by \eqref{le:resid}. Hence $|u_i|\le C\sigma^2$
in the interior, which also gives $d_C(Y)\le C(1+\sigma^2)$.
The constants in these bounds are fixed before the grid radii.
This proves the assertion on choosing $C_0,U$ accordingly.
All required neighborhoods have polynomial radius fixed
independently of $H$. No such reduction is asserted on arbitrary
inputs after deleting the geometric cutoffs.

\subsection{Corrections with a common compact radius}

For the normalizations in \eqref{ga:regular} use $b_i=-mu_i$
as the site tilt. This $b_i$ is distinct from the scalar spacing
$b=t+a$. Define the corrections to \eqref{ob:leading} by
\begin{equation}\label{ob:correction}
 -B_{e,l}^{\rm c}-c_{e,l},\qquad
                    -K_{i,l}^{\rm c}+(EG)_i\cdot u_i .
\end{equation}
These are used on sufficiently large passing neighborhoods.
Their sum with \eqref{ob:leading} gives exactly
\eqref{ga:regular}. We next extend them to the independent
inputs used in the pressure estimate. The construction must
also respect the load change in \eqref{le:shift}.

\begin{lemma}\label{ob:tiny}
There are local extensions $Q_R(G,f)$ of the list
\eqref{ob:correction}, with $R$ denoting the cell rotations in
\eqref{le:def}. Their physical version $Q_+(G)$ agrees with
\eqref{ob:correction} on compatible passing neighborhoods
with no price pin in their enlarged determining sets, and
satisfies $Q_R(G,d)=Q_+(G)$ for the load in \eqref{le:shift}.
This physical rule is independent of the comparison rotations
and of the spacing of the reference.
The values and individual derivatives through order three
in $G,f$, uniformly for $\|f\|_\infty\le Ct$, are bounded by
\[
           C_N\sigma^{-N}+P(\sigma)t^{-1/6}
\]
for every fixed $N$, taking $t$ above fixed polynomial thresholds.
All the ranges and the polynomials in this assertion can be
chosen independently of $H$. At $f=0$ the rules have the
polynomial moment bounds of Lemma~\ref{le:torque} including
mixed derivatives in the rotations and load through order three.
\end{lemma}

\begin{proof}
Write $u=u_{R,f}(G)$, $r=r_{R,f}(G)$ and $V=G+Du$.
Use the assignments $\pi$ in Section~\ref{hx:section}.
Within a local formula choose one assignment consistently
for every use of a given edge, including its appearances
in a force. Let $F_\pi$ be the sum of the assigned list
$c_{e,l}(s,n)$ on the full neighborhood of interest, using the
actual assigned offsets and normals. In this formula there
is no determinant or incompatibility penalty. Use it only
where the offset and angular cutoffs of that list would all
give agreement. Thus it includes the entire edge quadratic
at the selected cell and its canceling subtraction. For
the site term in \eqref{ob:correction} use the assigned tilt
\begin{equation}\label{ob:tilt}
             b^\pi=D^*F_\pi'(V)-EG-r .
\end{equation}
Average each correction over assignments. At the physical
load the values of $u,r$ are exactly the unshifted ones.
On passing compatible data all assignments give the same
$D^*F_\pi'$ since a variation by $D$ has a common reading
at each edge. The derivative of $|Z_C|_C^2$ is zero there
and the sum of determinant derivatives vanishes. Consequently
$b^\pi=-mu$ by the residual equation. At general independent
inputs the omission of the determinant in \eqref{ob:tilt}
is important.

Use smooth product cutoffs in the enlarged neighborhood as
follows. Require the offsets of all the readings to lie in
the wider unclipped interval, the $d_C(V)$ to be bounded by
a sufficiently large fixed constant, and all polar rotations
to be within a small fixed fraction of the angular tolerance
of one another in the given axes. These tests use a fixed large
multiple of $l$ about the center to include all the terms
entering \eqref{ob:tilt} on the radius-$l$ ball. Require also
$|G_C|_C\le 10t$ on the enlarged iteration neighborhoods,
using cutoffs of $|G_C|_C^2/t^2$. Take the cutoffs one on
a slightly smaller domain still covering the compatible
passing neighborhoods, and allow inverse polynomial margins
beyond their supports. Distances to rotations are tested using
squares, on the domain of smooth polar factors. The assigned
lists and \eqref{ob:tilt} are only evaluated within this
enlargement. Set the correction zero at centers without
the required full charts. In a pinned comparison the full chart
requirement includes absence of price pins throughout the
enlarged determining set. If this fails, use zero on both sides
of \eqref{le:shift}, also in the material version. Thus all
sites needed for the adjoint in \eqref{ob:tilt} are free.
These conventions give a common
physical rule, since all input occurrences of $R,f$ are
through $u,r$, which coincide with $u_+,r_+$ at $f=d$.

Consider the centering tilt $\beta^i$ on the radius-$l$
ball at $i$ for the assigned data. Throughout the enlargement
we have
\begin{equation}\label{ob:matching}
 |b^\pi_x|\le C\quad(x\in B_l(i)),\qquad
 |b^\pi_x-\beta^i_x|
       \le C_N\sigma^{-N}+P(\sigma)/t\quad(x\in B_{l/2}(i)).
\end{equation}
For the first bound use the restored slope bounds
\eqref{hx:transfer} and \eqref{hx:angle}, with the explicit
normal derivatives costing $P(\sigma)/t$. For the second
bound, at fixed normals the centering tilt equals the adjoint
of the normal differences applied to the scalar gradient of
the negative centered log integral by \eqref{he:pressure}.
Under a variation by $D$ each assigned length has precisely
that derivative at the given input, even when the base
matrices are independent. In the central half the terms of
radius $<l/10$ entering the scalar gradient in
\eqref{ob:tilt} and those of the ball integral agree.
All longer terms cost $C_N\sigma^{-N}$ by
Corollary~\ref{lh:list}. Indeed summing over centers or
arguments at any radius uses at most fixed powers of that
radius. Finally use \eqref{le:resid} for $r$ and $EG$.
This proves \eqref{ob:matching} and in particular
\eqref{ga:match} for sufficiently large $\sigma,t$.

Apply \eqref{ga:edgecurve} and \eqref{ga:sitecurve} on this
enlarged domain. The additional product $(EG)_i\cdot u_i$
costs $P(\sigma)t^{2-\kappa}$ at most, since the initialization
and the objective give $|u_i|\le P(\sigma)t$ on these inputs
using \eqref{le:product} and the uniform bounds on the initial
residual. For ordinary derivatives through order four the crude
bounds on $u$ are polynomial in $\sigma$ by
Proposition~\ref{le:approx}. The same is true of $r$ by
direct differentiation through order four, and of $b^\pi$ by
the fifth derivative bounds on the assigned terms. Use the
finite-ball bounds in Lemma~\ref{ga:loc} and
Corollary~\ref{lh:list}. All coordinate derivatives through
order four of the corrections are thus polynomially bounded.
The enlarged domain provides inverse polynomial margins in
the input variables. Apply \eqref{lh:diff} with a step equal
to an inverse polynomial times the fourth root of the value
bound. At order three the resulting bound is a polynomial
times that fourth root. Since the value estimate has an
arbitrary inverse power of $\sigma$ plus $P(\sigma)/t$,
this suffices even after multiplication by the cutoffs
and averaging. For
the load allow a slightly larger fixed constant when taking
differences.

At $f=0$ apply Lemma~\ref{le:torque} with $u$ and the residual
as in its proof. Express the assigned force by differentiating
$F_\pi(V+Dv)$ once in a site variation $v$ at zero. The same
estimates on the independent variables apply through order four.
Indeed after rotating each cell back, the offset and $d_C^2$
tests read the rotated matrices, and explicit angles occur
only in the normal vectors and polar rotations. Their derivatives
have polynomial costs on the cutoff support. The cutoff in
$|G_C|_C^2/t^2$ has this property as well. Differentiating
the residual or $EG$ in the rotations can use the extra powers
in \eqref{le:resid}. Composition gives the claimed polynomial
bounds, with powers of the local maximum of the additive
increments as in Lemma~\ref{le:torque}. Summation over possible
inputs and centers costs a polynomial by the ranges. The
formulas are covariant under the changes of frame in that lemma.
\end{proof}

In particular we can add $Q_+(G)$ to the trial objective in
Lemma~\ref{le:cancelgain} and $Q_R(G,0)$ to the reference rule,
using the latter rule also in the matrix tangent. In
\eqref{le:trial} replace $B_R$ by
$B_R+\partial_f Q_R(\cdot,0)$. Indeed Taylor expansion at
$(G_0,0)$ in the joint increment $(Z,d)$ costs an arbitrarily
small inverse power of $\sigma$ times $\|Z\|^2+\|d\|^2$,
by Lemma~\ref{ob:tiny} and the row counts. This is absorbed
as there, and the load derivative adds exactly the observable
just stated. Its homogeneous mean vanishes by the lattice
inversion around each site. The angular and matrix estimates
needed for the observable follow through order two. On a full
torus with constant frame and compatible increments the load
is zero and the physical and reference corrections agree.
In particular their dependence on spacing then comes only
through the matrix argument.

\section{The identity before the first replacement}\label{io:sec}

We now specify the initial signed density on a fixed material torus.
The order of operations matters. We first integrate particles with
every hard constraint in force. We can then remove tests on the
observations by an algebraic identity, because the functions that
replace the conditional integrals will be defined even at failing
observations.

Use the regular action in Section~\ref{ob:sec}, including
the correction $Q_+$, and the constant and volume terms
of \eqref{sp:constants}. At an ordinary center use the
physical iteration without price pins. We describe below
which terms of this action survive near the retained particles.

\paragraph{Scales and structural tests.}
Use $P^+=P_{J+1}$ of Lemma~\ref{am:selection}, or the empty set
if $\mathcal A=\varnothing$. The width of $P_1$ exceeds a large
fixed multiple of the chart scales chosen before $H$, including
the scalar cutoff $l$ and the minimum radius of
Section~\ref{co:sec}. Take the matching width $L$ of
Section~\ref{hp:sec} large compared with the ranges of the
regular formulas, the grid and the sparse exit tests. Take the
separation $s$ of Section~\ref{rc:section} to be a sufficiently
large fixed multiple of $L$. Both $L$ and $s$ may depend
polynomially on $H$.

Use the structural assumptions ensuring Lemma~\ref{sp:mask}
throughout the signed terms. They concern only the discrete
carrier. In particular the grid labels and kernel radii can
be assigned before drawing the observations.

\paragraph{Conditional integration.}
Take $B_x$ to be the indicator that a check of
Section~\ref{ob:sec} fails at $x$ or an incident edge or cell.
The required charts exist at all candidates. Use $F_x$ for grid
failures. Apply \eqref{sg:cover} separately to the two families
as in Lemma~\ref{rc:incidence}. Use $P^+$ as the mask in
\eqref{sp:density} and \eqref{rc:split}. A smaller mask will be
chosen only for an upper bound. Write
\[
 F=V\setminus D_{\rm all},\qquad U_0=B_L(D_{\rm all}).
\]
Let $E_F$ consist of all edges meeting $F$, and $E_{\rm in}$
of the edges of $E_F$ meeting $U_0$.

At fixed retained positions apply Proposition~\ref{dc:block}
to each log insertion on $E_F$, averaging over a uniform
relative order. The no-edge integral is one by normalization
of the compact kernels. 
Write $j_e$ for its bounded-range part, with $j_i=0$
at sites $i\in F$, and $\Phi_\beta$ for its individual
connected contributions as indexed in Section~\ref{rc:section}.
Apply the redistribution \eqref{ga:shift} on the graph of
free contacts, selecting all centers in $F$ or $E_F$ at
distance greater than $3l+10$ from $D_{\rm all}$. In computing
the shifts use the actual variable radii, the regular inputs
$s,n$ at $M$ and $b_i=-mu_i$ in the free balls. The hypotheses
hold on the cover support. By Proposition~\ref{ga:localidentity}
the shifted terms have the same sum.

Keep $\widetilde j_e$ on $E_{\rm in}$ and $\widetilde j_i$
on $F\cap U_0$ with their full dependence on the retained data.
Elsewhere write
\begin{equation}\label{io:ordinary}
     \widetilde j_x=-\mathcal R_x+(\widetilde j_x+\mathcal R_x),
                  \qquad x=e\ \text{or}\ i.
\end{equation}
Here $\mathcal R_x$ are the regular grouped negative logs of
Section~\ref{ob:sec}, excluding the pressure and constant.
For a definition everywhere, allocate the diagonal
$D_{*,C}(V_M)-\tau\mathcal D_C(V_M)$ among original edges of $C$.
Give edge $e$ its share $\theta_{Ce}U_s(s_{Ce})$ in the
inner tube with the same smooth inner cutoff used in the
construction of $D_{*,C}$, extending this summand by zero,
and distribute the remaining value equally among the edges.
This remainder vanishes at compatible inner inputs. Include at
each edge also its scalar subtraction, its edge-centered list
and its correction. At each site include the mass and bilinear
terms and the site correction. Terms are assigned by center
even when they read across the division.

On the passing neighborhoods of all exterior centers,
$\mathcal R_x$ equals \eqref{ga:regular}. By
Corollary~\ref{dc:insertion}, \eqref{ga:interior} and
Proposition~\ref{ga:common} with \eqref{ob:matching},
the parentheses in \eqref{io:ordinary} have absolute
value at most $Ce^{-c\sigma^\nu}$ for a fixed $\nu>0$.
Consequently the second integral in \eqref{rc:split} equals
\begin{align*}
 &\exp\left\{\sum_{e\in E_{\rm in}}\widetilde j_e
       +\sum_{i\in F\cap U_0}\widetilde j_i
       -\sum_{e\in E_F\setminus E_{\rm in}}\mathcal R_e
       -\sum_{i\notin U_0}\mathcal R_i\right\}\\
 &\qquad{}\times
    \prod_{e\in E_F\setminus E_{\rm in}}(1+v_e)
    \prod_{i\notin U_0}(1+v_i)
    \prod_\beta(1+v_\beta),\\
 &v_x=e^{\widetilde j_x+\mathcal R_x}-1,\qquad
       v_\beta=e^{\Phi_\beta}-1 .
\end{align*}
The kernels of retained particles and contacts between them
remain in the other factors of \eqref{sp:density} and
\eqref{rc:split}.

\paragraph{Marks and continuation.}
Expand all three products, including connected terms meeting the
collar. Record each chosen nonconstant factor as a mark. Give
each $v_x$ order one and $v_\beta$ the order $p$ of its connected
term. By Proposition~\ref{dc:block} and the encoding of
Section~\ref{rc:section}, a mark of order $p$ reads a connected
union of at most $Cp$ balls of polynomial radius. At a fixed
root the absolute bound, summed over local types and
representatives of order $p$, is $\exp(-cp\sigma^\nu)$ after
decreasing $\nu$.

Use the local convention of Section~\ref{rc:section} to compute
$D_{\rm all}$ for fixed first selections even where a cover
vanishes. To evaluate a chosen factor, take its determining
pieces and a fixed number of extra layers. Check the piece
assignments, regular observations and interface conditions
there, including all incident permanent pins and their collars.
This includes checking that every required free site has
an owner and that all required incident layers agree with
the prescribed assignment, also for the single-site and
single-edge factors. Perform no such test for an absent factor.
Set the factor to zero if these local requirements fail.
Otherwise compute its coefficient on this union of free pieces,
omitting outgoing free constraints and keeping all incident pin
constraints. The extra layers leave every defining formula
unchanged, and a uniform order restricts to a uniform order.
Lemma~\ref{gr:feasible} supplies the feasible backgrounds
on the union. The same convention applies to $\widetilde j_e,\widetilde j_i$
in the retained collar, where a failed local check already
forces a retained gate to vanish. These rules require no feasibility
test elsewhere and no derivatives of a marked factor.

\paragraph{Removal of the exterior tests.}
Keep both cover products on $B_{20L}(D_{\rm all})$ and all
unmarked cell cutoffs with a corner there. The remaining
cover factors are exactly $1-F_x$ and $1-B_x$. In their
presence the remaining unmarked cell cutoffs may be dropped.
Indeed each such cell passes the observation checks, giving
$d_C(Y)\le U<H$, or the product vanishes. This step precedes
the removal of any cover factors.

Apply \eqref{sg:remove} separately to the two exterior products,
with the same separations as in the covers. Test the resulting
exits at the actual observations, which may now be arbitrarily
far from the geometric tube. Every gate has modulus at most one.
Average the retained labels as in Section~\ref{rc:section}.
Since $V_*$ lies in the retained region, Proposition~\ref{gr:grid}
applies jointly to both lists of grid witnesses.

\begin{proposition}\label{io:identity}
On each carrier, summing the signed terms just defined gives
the original observed density, with its original period
marking and automorphism divisor.
\end{proposition}
\begin{proof}
Fix the observations, the grid and coding labels, and the
first selections. The bound per root makes the absolute values
of the marked factors summable on this finite carrier. Sum
the two removal identities first, integrating their priorities.
If either the retained or the restored cover factors vanish,
the continuation is immaterial. Otherwise we are back on the
cover support. Restore the cutoffs and sum the three products
to recover the conditional integral. Integrate the retained
particles and sum the covers with their priorities by
\eqref{sg:cover}. Sum the geometric cutoffs cell by cell and
average the remaining labels to recover the claimed density.
One may first truncate the counts of vertices and period markings
when reversing the operations under the integral, then use the
absolute estimates below. The inverse operations retain no
imposed count cutoff. The geometric volume bound on admissible
carriers still applies.
\end{proof}

\section{Patch estimates without a global realization}\label{co:sec}

After \eqref{sg:remove} a signed configuration may have no
physical realization. We use balls in the ambient carrier
graph for pressure lists, including all missing vertices and
edges for measuring distance only. Always take the actual
induced variables and rows within the ball. Find an ordinary
chart through $10l+100$ at every center of the patch, including
the sites of $P'$ used for crossing contacts. This holds by
the choice of compulsory pins. Take the graph growth bound
from Lemma~\ref{sp:mask}. Thus the following estimates hold.

\begin{lemma}\label{co:compact}
For a compact law with a feasible background as in
Corollary~\ref{hc:pins}, with the variable radii of
Lemma~\ref{hc:stretch}, \eqref{hc:delete} holds and a log
insertion or a one-site expectation of a coordinate has
localization error bounded by \eqref{hc:stretched}.
Without pins the conclusions also hold for independent offsets
in a fixed positive slab, normals in the local angular domain
and uniformly bounded tilts as in Proposition~\ref{hc:main}.
\end{lemma}
\begin{proof}
No step in the proof of Lemma~\ref{hc:stretch} uses a
global lattice realization. Growth bounds the sum of the
deformation weights and the number of vertices and rows
in each test ball. Every retained row has range one in the
indicated metric. The argument with the weighted fields uses
only this property and the bounded incidence. For coordinates
of an actual position, subtract the common feasible background
before comparison. Free short-row rank in the unpinned system
uses only connected sets of at most nine edges, since disjoint
rows have orthogonal supports. The fixed margin is available
by propagation across the surrounding ordinary stars under
the stated angular hypothesis.
\end{proof}

\begin{lemma}\label{co:value}
Let $E$ be the rows on a patch $\Omega$ with positive slab
offsets and the local normal hypothesis. Use the unrestricted
Gaussian centering tilt $\beta_E$, and let $\psi_E$ be the
optimized Gaussian log integral. Write $\zeta_l$ for errors
bounded by $C_N\sigma^{-N}$ for every fixed $N$ with the
choice of $l$ in Section~\ref{ob:sec}. Then
\begin{equation}\label{co:gauge}
 \left|4|\Omega|\log(2\pi\sigma^2)-\psi_E-
                  \sum_{e\in E}c_{e,l}\right|
       \le |\Omega|\zeta_l .
\end{equation}
Give the auxiliary compact law of \eqref{ga:aux} at tilt
$\beta_E$ the shifted log list on this actual patch with
all centers selected. At curvature $1/(\sqrt2\,t)$ its terms
and coordinate means satisfy
\begin{align}
 -\widetilde j_e &=c_{e,l}+O(\delta_l),\qquad
 -\widetilde j_i=|d_i|^2/(2\sigma^2)+O(\delta_l),\qquad
       |\mathbb E u_i|\le C\delta_l,\label{co:point}\\
 \delta_l&=\zeta_l+P(\sigma)t^{-1/2}
                   +C e^{-cR_-^2/\sigma^2}.\notag
\end{align}
Here $u_i$ is the variable relative to the chosen background
in \eqref{hc:wall}. The outside factors involving $d_i$ have
no role in its distribution. The bounds include sites near
either boundary.
\end{lemma}
\begin{proof}
The proof of Proposition~\ref{lh:main} uses the same growth
hypothesis, together with the finite-row regularity checked
above. Hence \eqref{co:gauge} follows by summing the tail in
Corollary~\ref{lh:list} on the actual patch. In particular
the radius-$l$ terms need no correction at a boundary with
deleted rows. The two log estimates are exactly \eqref{ga:aux}.

For the mean at $i$, restrict first to the ball of radius $l$
and replace the tilt by the linear centering tilt on this
ball. To see that this costs $\zeta_l$, compare the two laws
on the ball of radius $l/3$ by Lemma~\ref{co:compact}.
The tilts there differ by $\mathfrak e(l;\sigma)$ by
Lemma~\ref{ga:beta}, and interpolating in them costs a
polynomial in $l,R_+$ by \eqref{hc:umoment}. At the ball
centering tilt the Gaussian mean is zero. On this ball use
the comparison in the proof of \eqref{hc:finite}. In units
of the original centered linear integral, the compact and
linear integrands agree inside the original polytope on
the inner kernel event. The linear mass omitted there costs
$Ce^{-cR_-^2/\sigma^2}$. Outside the polytope the compact
mass costs at most $P(l)/t$ by the relaxation bound, since
$(1+l)^8(1+R_+)^2/t\ll1$. These two estimates bound the
integral of the absolute difference. The second moment of $u_i$ under the sum of
these densities in the same units is at most $C\sigma^2$
by comparison with the relaxed Gaussian. Cauchy--Schwarz
proves the stated mean estimate.
\end{proof}

The local term estimates can therefore be used with arbitrary
weights of modulus at most one. The full sum
\eqref{co:gauge} will be used at positive-slab inputs only,
including at a finite number of secants when transferring
a tangent. The scalar and angular derivatives of truncation
tails there can also be bounded directly from
Corollary~\ref{lh:list}.

\paragraph{Volume terms on a replacement collar.}
For use in the integration of a regular filling we record how
to separate the determinant subtraction in
Section~\ref{io:sec}. Define a global displacement by using
the ordinary local iterate $u_+$ at every site with the
required chart, and zero elsewhere. On every cell outside
a fixed enlargement of the initial determining neighborhoods,
the entire subtracted volume term sums at that cell to
$-\tau t^{-6}V_C(Y+u_+)$, including all its edge allocations.
We can complete this sum on the rest of the carrier by
adding and subtracting the missing terms there. The completed
sum is exactly $-\tau t^{-6}\sum_C V_C(Y)$ by \eqref{ca:vol}.
All compensating terms are supported in the enlarged occupied
regions. For a partial allocation the same argument completes
the missing fractions before taking the sum. No estimate on
the size of a compensating term in isolation is needed.
The displacement at a site on an ordinary collar agrees for
either filling if the entire reading neighborhood lies in the
collar. In particular the completed moved volume in a ball
at fixed trace is constant under interior changes if the
trace of the moved map is held fixed. To fix this trace when
a conditional weight includes every term reading an open
vertex, take the separating cut outside the open region
by more than twice the propagation range. Include the additional
terms reading no open vertex and remove them again as trace
terms. The equality follows also by completing the outside
to a standard torus. This verifies the volume convention
in the regular denominator and in the paired exchange below.

\paragraph{Determining neighborhoods of initial occupations.}
One may fix a common radius $w$ polynomial in $1+\sigma+H$
after the choices of $s,L$. Take it larger than a fixed
multiple of $W+s+L$ and all the propagation and label ranges.
Use the union of these balls at the corners of $\mathcal A$,
at the four sparse lists, at selected single edge or site
factors, and along the recorded walks of the connected factors.
For graph balls one can include all incident cells, or enlarge
them by a fixed factor in the material metric. These neighborhoods
are specified without using the auxiliary labels themselves.
They contain the following sets.
\begin{enumerate}
\item By \eqref{rc:bounds} they contain every possible retained
coordinate, the masks and the whole retained comparison collar,
including all determining sets and the label sets for deciding
membership in that collar.
\item Each component factor $w_I J_I$ is contained in a connected
union of such neighborhoods by Section~\ref{ca:components}.
Each selected code and all the decisions of its nonzero value
are likewise contained in a connected union, by the tree
encoding. No extra decision is made at an absent code.
\item The candidate, separation and absence checks in the sparse
identities use only these neighborhoods. Indeed the exterior
products after \eqref{sg:remove} have factors one away from
the selected sites. The first identity is retained only in
the indicated collar.
\end{enumerate}
Thus disjoint components have disjoint label integrations and
use the ordinary rules outside their union. The determining
sets can include fixed additional enlargements for these
conventions. This adds at most a fixed number of centers per
site or per recorded step.

\guide{Comparison of filling integrals and pressure}

\section{Comparison of two fillings through a regular annulus}\label{ex:sec}

Only the annulus is common to the two fillings. Their vertex
counts and interior measures may differ. We compare the ratio
at prescribed exterior data to the ratio on a regular torus
(Proposition~\ref{ex:ratio}). The same annular test that controls
this comparison charges a failed exchange
(Proposition~\ref{ex:failure}). Both estimates need constants
independent of the weak curvature in rotation directions.

\subsection{Interpolation and hypotheses}

Use thermal coordinates and write $\Lambda=E_8$, of minimum
distance $\sqrt 2$. All numerical intervals of radii below can
be replaced by fixed nested intervals with the same strict
inclusions. In a lift, specify the annuli by the radial
intervals in units of $r$ given in the table
\[
 \begin{array}{c|c}
  U &[1.02,2.31]\\
  \Omega &(1.05,2.27)\\
  A' &[1.10,2.20]\\
  A &[1.18,1.58]\\
  \text{transition}&[1.30,1.46].
 \end{array}
\]
The center is the origin of the material coordinates. Write
$D$ for the gradients on simplices, coning each cross polytope
to its centroid and assigning the centroid the average of the
vertex values. In particular $D$ uses only lattice sites. We
use $T$ for a simplex, including one from the subdivision.
Sums over these simplices can include their volumes, which are
bounded above and below by positive constants. A sum over
simplices meeting a set can use a fixed extra layer to include
all vertices needed for interpolation. On this layer the
squared differences on lattice edges control the squared
gradients and conversely. This follows on each cell since both
seminorms vanish precisely on constant fields. Similarly, a sum
of squared vertex values is bounded by a constant times the
integral of the squared interpolant on the incident cells.

Here are the precise curvature hypotheses for the comparison.
Let $s$ denote a thermal lattice spacing with $t/2\le s\le 2t$,
$R\in SO(8)$ and $b\in\mathbb R^8$. The band variables are
displacements from $sRi+b$. The hypotheses below are for
the given tested spacing $s$. In the application $s=t+O(1)$.
Write $m=\sigma^{-2}$ and
$0<\tau\le 1$. Throughout the section $P$ denotes a bound
polynomial in $1+\sigma+\tau^{-1}$, and may increase between
occurrences. A fixed constant is independent of these parameters.
We take $t$ and $r$ sufficiently large, by powers of
$1+\sigma+\tau^{-1}$, and specify below any further lower bounds
on $r$.

For an exchange complete the common interactions on a regular
torus of systole at least a sufficiently large multiple of $r$.
No upper bound on its size is needed. Let $\mathcal H(G)$
be its action in independent simplex gradients, with
$G=sR+Dv$ on a compatible field. At every array $G$ of independent inputs we assume
that for $K=\mathcal H''(G)$
\begin{align}
 \langle F,KF\rangle&\le C\|F\|_2^2,
 \qquad \sup_T\sum_{T'}(1+\operatorname{dist}(T,T'))^{32}
                  |K_{TT'}|\le P,\label{ex:upper}\\
 \langle F,KF\rangle&\ge c\inf_z\left\{
    \sum_T\big(\tau |B_T|^2+\mathbf1_{\{T\in\mathcal D\}}
       |\operatorname{sym}(R^t B_T)|^2\big)+m\|z\|_2^2\right\},\label{ex:lower}
\end{align}
where $B=F+Dz$. Here and below the superscript $t$ on a matrix denotes transpose.
It suffices to include in $\mathcal D$ all simplices $T$ on
which $|G_{T'}-sR|\le t/P$ for $\operatorname{dist}(T,T')\le P$,
for one fixed polynomial. In particular one can obtain this
hypothesis from a local displacement minimization with a
polynomial Lipschitz bound, zero correction at the constant
gradient and the stronger symmetric bound in a neighborhood
of the well. Indeed choosing the neighborhood in the input
polynomially small keeps the output rotation within $c\sqrt\tau$
of $R$, and the change in the squared symmetric projection
costs at most half the weak lower bound, after a fixed reduction
of the strong coefficient. An error $o(\min(\tau,m))$ in operator
norm is harmless, by boundedness of $D$.

The paired change of energy in the exchange must agree up to
$O(1)$ with that computed from $\mathcal H$ after extension of
the two displacements by zero off $A$. This holds for common
interactions of diameter less than the distance from the
transition to either edge of $A$. Terms across the edges then
keep their two inputs or exchange them in full. Absolutely
bounded tails may be dropped if their total bound on terms
meeting the changed regions is $O(1)$. For example a tail
$O(r^{-10})$ per site suffices for $O(r^8)$ sites. A multiple
of the signed volume makes zero paired change, since the
oriented facet contributions of an interpolated simplex cancel
in the interior and the two boundary traces are preserved or
exchanged in full.

\subsection{A quadratic test}

Let $p=32$. For $x$ in the annulus let $s_x$ be
$(|x|/r-1.30)/.16$ clipped to $[0,1]$, and put
\[
 \theta_x=\frac{(1-s_x)^p}{(1-s_x)^p+s_x^p},\quad
 \rho_x=.16r\min(s_x,1-s_x),\qquad h_x=(1+\rho_x)/r .
\]
Fix primitive coordinates on $\Lambda$. Partition the sites
in $A$ into maximal half-open dyadic cubes $Q$ contained in
$A$, with side $l_Q\le\alpha\inf_{i\in Q}(1+\rho_i)$, always
allowing singletons. Here $\alpha$ is a small fixed positive
constant. Put $h_Q=\max_Q h_i$. Whenever $l_Q>1$ we have
$l_Q\asymp\alpha r h_Q$, and the $h_i$ are comparable on any
fixed enlargement used below. Indeed $\rho$ is Lipschitz, and
near the edges of $A$ it vanishes in a band of width comparable
to $r$. Apply maximality to the parent cube. We choose
$\alpha$ sufficiently small that on a fixed further enlargement
by a factor of ten, the same comparability holds for large cubes
and the enlarged cubes are still in $A$. Such enlargements have
bounded overlap independently of $\alpha$, since intersecting
enlargements have comparable side lengths. Norm equivalences
for the fixed lattice basis are understood in these choices.

Call a cube large if $l_Q\ge\sqrt r$. On each large $Q$, let
$P_Q$ be orthogonal projection, in the counting norm on $Q$,
onto fields of the form $M i+b$. For a field $u$ on the band put
\begin{equation}\label{ex:test}
 \mathcal B(u)=r^{-2}\sum_{Q\ {\rm large}} h_Q^{30}
                         \|P_Q u\|_2^2+
                        r^{-17}\sum_{i\in A}|u_i|^2 .
\end{equation}
The matrix of this form, denoted by $B_r$, satisfies
\begin{align}
  0\le B_r&\le C r^{-2}I, & \operatorname{Tr} B_r&\le C_\alpha r^{-2},
                                                 \label{ex:trace}\\
  \mathcal B((M i+b)_i)&\asymp r^6 |b|^2+r^8|M|^2 .
                                                 \label{ex:aff}
\end{align}
For the trace use the fixed ranks of $P_Q$, the bound
$C(r/l)^8$ on the number of cubes of a given side $l$, and
$r^8r^{-17}\le r^{-2}$. The affine estimate follows by restricting
to a subannulus in the middle of the transition with $h$
bounded below. Its cubes are large and reproduce affine fields.
The rescaled second moment matrix of the constant and coordinate
functions there is uniformly positive by integration on that
fixed subannulus.

Write $Q^+$ for the simplices meeting the concentric fivefold
enlargement of a large $Q$, with the extra layer for interpolation.
The second test will be
\begin{equation}\label{ex:quota}
        \sum_{T\in Q^+}|D_Tu|^2\le \epsilon^2 t^2 |Q|
                      \quad\text{on every large }Q .
\end{equation}
Here $\epsilon^{-1}$ is a sufficiently large polynomial in
$1+\sigma+\tau^{-1}$. We can allow any fixed multiplicative
change on the right by choosing $\epsilon$ smaller.

\subsection{A local Korn estimate}

Let $D_0$ be a dilation by $l$ of a fixed bounded connected
Lipschitz domain. Let $D_1\subset D_0$ have distance from
$\partial D_0$ greater than the interpolation range. Use all
simplices meeting $D_0$. For $0<q_T\le1$ put
$J=l^{-8}\sum_T q_T^{-4}$. Then
\begin{equation}\label{ex:korn}
 \inf_{b,\,L^t=-L}\sum_{i\in D_1}|f_i-b-RLi|^2
 \le C l^2 J^{1/4}\sum_T q_T
                    |\operatorname{sym}(R^tD_T f)|^2 .
\end{equation}
The skew matrix can be taken as the skew part of the average
of $R^t Df$ on $D_0$. To see this, apply Korn's inequality
with exponent $8/5$ to $R^t f-Li$, whose mean skew gradient
vanishes \cite[Theorem 1.5]{ex:JK}, and then Sobolev--Poincar\'e
into $L^2$ \cite{st:Adams}. The estimate is scale invariant before
H\"older's inequality, since $1/2=5/8-1/8$. The square of
the $L^{8/5}$ norm of a field $S$ is at most
$(\sum_T q_T^{-4})^{1/4}\sum_T q_T |S_T|^2$ up to the
fixed simplex volume bounds. Nodal norm comparison proves
\eqref{ex:korn}. We also use the ordinary $L^2$ Poincar\'e
inequality on enlarged cubes, with cost $C l^2$ and subtraction
of a constant only.

\subsection{The paired energy inequality}

\begin{proposition}\label{ex:energy}
Suppose the two input fields $u,v$ satisfy \eqref{ex:quota}
and $\mathcal B(u)+\mathcal B(v)\le M^2$, where
$M^2\le c_\alpha\epsilon^2 t^2 r^8$.
Interpolate by
\[
   z=(1-\theta)u+\theta v,\qquad w=\theta u+(1-\theta)v .
\]
Then, with $H(f)=\mathcal H(sR+Df)$,
\[
     H(z)+H(w)-H(u)-H(v)
                   \le C\big(\mathcal B(u)+\mathcal B(v)\big)
\]
with a fixed constant, for sufficiently small fixed $\alpha$.
\end{proposition}

\begin{proof}
Put $d=u-v$, $g=Dd$, $A_1=D(\theta d)$ and $A_2=g-A_1$,
extending $u,v$ by zero. The left side is the negative of the
integral over $[0,1]^2$ of
$\langle A_1,K A_2\rangle$ evaluated at
$G=sR+Dv+x A_1+y A_2$. We work at fixed $x,y$.

For each simplex $T$ choose one lattice vertex in its cell.
Subscripts $T$ on $h,\theta$ denote that vertex. Set
\[
 p_T=r^{-32}+(1-2r^{-32})\theta_T,\quad
 a_T=\sqrt{p_T(1-p_T)},\quad b_T=1-2p_T .
\]
Use the same formula at individual sites. Thus $a_T\asymp h_T^{16}$.
Write $J_1=A_1-pg$ with multiplication by $p_T$ understood,
$L_1=J_1/a$ and
\[
 W=r^{-2}\sum_{i\in A}h_i^{30}|d_i|^2,\qquad
 E=\langle ag,Kag\rangle,\qquad
 E_0=r^{-2}\sum_T h_T^{30}|g_T|^2 .
\]
We have $\|L_1\|_2^2\le C W$. Indeed the oscillation of
$\theta$ on a cell, including the discrepancy introduced by
$p_T$, is at most $C h_T^{31}/r$. The interpolation is local,
linear and annihilates constants. Across distance $l-1$ the
differences of $\sqrt p,\sqrt{1-p},a,b$ are bounded by
$C(l/r)(h_T+l/r)^{15}\le C l^{16}h_T^{15}/r$.
These bounds follow by differentiating the one-variable cutoff,
using the Lipschitz bound on $h$, and using that replacing
$\sqrt\theta$ by $\sqrt p$ is a contraction.

We claim that
\begin{equation}\label{ex:comm}
 \langle A_1,KA_2\rangle\ge 3E/4-CW-P E_0 .
\end{equation}
The expansion gives $\langle pg,K(1-p)g\rangle+
\langle J_1,Kbg\rangle-\langle J_1,KJ_1\rangle$.
By symmetry the first term differs from $E$ by
\[
 \frac12\sum_{T,T'}\langle g_T,K_{TT'}g_{T'}\rangle
 \big(\sqrt{p_T(1-p_{T'})}-\sqrt{p_{T'}(1-p_T)}\big)^2 .
\]
The increment bound at both ends and \eqref{ex:upper}
give an absolute bound $P E_0$. Moving $a$ and $b$ across
$K$ in the middle term gives $\langle bL_1,Kag\rangle$
up to $P\|L_1\|_2\sqrt{E_0}$ by the same row and column
sums. Cauchy--Schwarz for $K$ and its fixed upper bound
give \eqref{ex:comm} by Young's inequality.

The lower bound in \eqref{ex:lower} implies
$E\ge c\min(\tau,m)\|ag\|_2^2$. On $rh_T\ge D_*$,
the contribution to $E_0$ is at most $C D_*^{-2}\|ag\|_2^2$.
On the other simplices use boundedness and locality of $D$.
Choosing $D_*$ a sufficiently large polynomial and then $r$
large enough gives
\begin{equation}\label{ex:low}
        P E_0\le E/4+C r^{-17}\|d\|_2^2
\end{equation}
since $P D_*^{30}r^{-32}\le r^{-17}$.

We next check the strong symmetric bound on most of every large
cube. For the concentric fourfold enlargement $4Q$ of a large cube
use Poincar\'e with the mean on $Q$ as the subtracted constant.
It is controlled by $P_Qd$ since the projection reproduces
constants. Thus
\[
 \|d\|_{2,4Q}^2\le C r^2 h_Q^{-30}M^2+
                     C l_Q^2\sum_{T\in Q^+}|D_T d|^2 .
\]
On $3Q$ the product error in $D(\theta d)$ costs at most
$C h_Q^{62} r^{-2}\|d\|_{2,4Q}^2$ in squared norm. By
\eqref{ex:quota} the sum of $|G-sR|^2$ there is therefore
at most $C\epsilon^2 t^2 |Q|+C h_Q^{32} M^2$. Since
$h_Q^{32}/|Q|\le C_\alpha/r^8$, this bound is
$C\epsilon^2 t^2|Q|$. The polynomial neighborhoods in
\eqref{ex:lower} fit within that enlargement for all simplices
meeting the double cube. Counting incidences shows that all
but $P\epsilon^2 |Q|$ such simplices belong to $\mathcal D$.
Consequently for $q_T=1$ there and $q_T=\tau$ elsewhere
we have $l_Q^{-8}\sum q_T^{-4}\le C$ on the double cube by
the choice of $\epsilon$.

Take a minimizer $y_0$ in \eqref{ex:lower} with $F=ag$.
On a large cube apply \eqref{ex:korn} to
$f=d+y_0/a$, dividing at sites. The product rule and the
increment bound on $a$ give
\[
 |\operatorname{sym}(R^tD_T f)|
 \le C h_Q^{-16}\left(
 |\operatorname{sym}(R^t(a_Tg_T+D_T y_0))|
       +(rh_Q)^{-1}\sum_{i\text{ in the cell of }T}|y_{0,i}|\right).
\]
Since $P_Q$ is the best affine approximation, this gives
\begin{align*}
 \frac{h_Q^{30}}{r^2}\|(I-P_Q)d\|_{2,Q}^2
 &\le C\alpha^2\sum_{T\in Q^+}q_T
      |\operatorname{sym}(R^t(a_Tg_T+D_T y_0))|^2
      +\frac{C}{(rh_Q)^2}\sum_{i\in Q^+}|y_{0,i}|^2 .
\end{align*}
The last term includes the cost of subtracting $y_0/a$ without
projection. On the remaining cubes $h_Q\le C_\alpha r^{-1/2}$
so their entire contribution to $W$ is at most
$C_\alpha r^{-17}\|d\|_2^2$. Summing and using bounded overlap
gives
\[
 W\le C_\alpha\mathcal B(d)+C\alpha^2 E+C(rm)^{-1}E .
\]
The coefficient of $\alpha^2$ is independent of $\alpha$.
Use \eqref{ex:comm} and \eqref{ex:low}, first choosing
$\alpha$ small, then $r$ large. Integration proves the claim.
\end{proof}

\subsection{Cost of the exchange}

Take four integrals $Z_{ij}$, with an interior of type $i$ and
an exterior of type $j$, for $i,j\in\{0,1\}$. The measure is the
product of an interior measure, Lebesgue measure on the band
coordinates and an exterior measure. A fixed exterior is permitted.
Type $1$ is the given choice on the corresponding side.
Type $0$ is regular. In all four integrals the energy consists of
an interior term reading only the inner plateau in the band, an
exterior term reading only the outer plateau, and a common term
with the paired change described above. Extra errors bounded in
absolute value by a fixed constant are allowed. The common term
has at most quadratic growth at fixed volume. We use these
statements on nonnegative integrals. A restriction of $Z_{11}$
can include extra factors in $[0,1]$ supported on its indicated
event.

For $Z_{00}$ take the homogeneous regular torus, using the energy
$H$ of Proposition~\ref{ex:energy} and the additional term
\begin{equation}\label{ex:pin}
                 \tfrac12 r^6 |\overline v_F|^2 ,
\end{equation}
where $F$ is a remote exterior cube of side comparable to $r$
at distance $O(r)$ from $A$.
Include the same term for $Z_{10}$. Assume the action before this
pin is translation invariant in the site labels and invariant
under adding a constant to all the $v_i$. For the reference
lower bound \eqref{ex:lower} one uses the homogeneous $R$.
If $N$ denotes the number of vertices, the ratio of the pinned
integral to the integral on the Euclidean zero-average subspace
is
\begin{equation}\label{ex:pinvalue}
                       N^4(2\pi)^4 r^{-24}.
\end{equation}
Indeed the change from the orthonormal constant coordinate to
the common translation has Jacobian $N^4$, and integration of
that translation gives the remaining factor.

\begin{lemma}\label{ex:reg}
The normalized law for $Z_{00}$ has
$\mathbb E\mathcal B(v)\le C_\alpha$. With probability at
least $3/4$ it satisfies \eqref{ex:quota} and
$\mathcal B(v)\le C'_\alpha$.
\end{lemma}

\begin{proof}
First work on the zero-average subspace. By translation symmetry
each coordinate has mean zero. The weak part of \eqref{ex:lower}
implies a Hessian lower bound $c\min(m,\tau)D^*D$ on site
variations. Brascamp--Lieb \cite{st:BL}, also with linear tilts,
therefore gives subgaussian tails of scale $P$ for every unit
linear combination of gradient coordinates. In particular the
probability that a given simplex is outside $\mathcal D$ is
at most $\tau^4$ once $t$ is sufficiently large. For
\eqref{ex:quota}, a $1/2$-net of the unit sphere in the gradient
coordinates of $Q^+$ has cardinality at most $5^{C|Q|}$ by
volume comparison. The probability that the norm exceeds the
bound in \eqref{ex:quota} is at most
$2\exp(C|Q|-\epsilon^2 t^2|Q|/P)$. Since $|Q|\ge r^4$,
we may sum this over at most $C r^8$ cubes.

To remove the parameter dependence of the covariance on long
scales, assign $q_T=1$ on $\mathcal D$ and $q_T=\tau$ elsewhere.
Write $S=\operatorname{sym}(R^tD)$. On the full torus,
$\|Dh\|_2\le C\|Sh\|_2$ by periodic Korn. Indeed the
integral of $|\operatorname{sym}\nabla(R^th)|^2$ is half
that of $|\nabla h|^2$ plus half that of
$|\operatorname{div}(R^th)|^2$ by integration by parts and
approximation in $H^1$. Use the fixed bounds on simplex
volumes. If $f$ is supported on $A\cup F$ with sum zero,
then $|\langle f,h\rangle|\le Cr\|f\|_2\|Sh\|_2$.
In fact subtract the average on a cube of side $O(r)$
enclosing $A\cup F$ and use the ordinary Poincar\'e
inequality there with nodal norm comparison. Thus there is
a deterministic $U$ with $S^*U=f$ and
$\|U\|_2\le Cr\|f\|_2$ by finite-dimensional duality.
For any correction $z$, write
$\langle f,h\rangle=\langle U,S(h+z)\rangle-\langle f,z\rangle$.
Weighted Cauchy--Schwarz and \eqref{ex:lower} yield
\[
 \langle f,(D^*K D)^{-1} f\rangle
 \le C\sum_T q_T^{-1}|U_T|^2+C\sigma^2\|f\|_2^2 .
\]
The inverse acts on the zero-average space. Since
$\mathbb E q_T^{-1}\le 2$ and $r\ge\sigma$, the expected
right hand side is at most $Cr^2\|f\|_2^2$.
By Brascamp--Lieb this bounds the variance of the test $f$.
Apply this with
$f=g-\mathbf1_F\sum_i g_i/|F|$ for $g$ supported on $A$.
Then $\|f\|_2\le C\|g\|_2$ since $|A|\le C|F|$.
The pinned field is obtained by subtracting its average on
$F$ and adding an independent Gaussian of covariance
$r^{-6} I_8$. The added variance costs at most
$r^{-6}|A|\|g\|_2^2\le Cr^2\|g\|_2^2$. Thus the covariance
restricted to $A$ is at most $Cr^2I$ independently of the
size of the torus. Use \eqref{ex:trace} and
Markov's inequality to conclude.
\end{proof}

\begin{lemma}\label{ex:quantile}
Let two laws on $\mathbb R^n$ have densities, finite differential
entropy and finite second moments. They admit a coupling $(u,v)$
generated by $n$ independent uniforms, such that for any fixed
diagonal $\theta$ with entries in $[0,1]$ the field
$z=(I-\theta)u+\theta v$ has a density and finite entropy
and determines the uniforms almost surely. With
$w=\theta u+(I-\theta)v$,
\[
  \mathsf h(z)+\mathsf h(w)\ge \mathsf h(u)+\mathsf h(v).
\]
For $\theta=\lambda I$ one also has
$\mathsf h(z)\ge(1-\lambda)\mathsf h(u)+\lambda\mathsf h(v)$.
\end{lemma}
\begin{proof}
Use the triangular coupling of Knothe \cite{ex:Knothe,ex:BKM}.
In a common order generate scalar coordinates by successive
conditional quantiles with the same independent uniforms.
Given the previous uniforms, the next conditional input laws
have densities almost surely. Each quantile $q$ is strictly
increasing, possibly with jumps, and
$q'(s)=1/f(q(s))$ almost everywhere for the corresponding
density $f$. Indeed almost every quantile hits a point of
differentiability of the distribution function with positive
finite derivative, and $q$ is continuous almost everywhere.

A convex combination of the two quantiles is strictly increasing
with positive finite derivative almost everywhere. Its pushforward
of a uniform law has a density. To see this, cover the set of
positive derivatives by countably many sets where difference
quotients at distances below $1/k$ are bounded below by $1/k$
for some integer $k$. Subdivide each set into pieces of diameter
less than $1/k$. The inverse is Lipschitz on the image of each
piece, so the preimage of a null set has measure zero.
Strict increase recovers the uniforms successively from either
output, and the conditional output quantiles are precisely these
convex combinations.

For a scalar law the entropy is $\int_0^1\log q'(s)\,ds$.
Apply concavity of the logarithm conditionally, then the entropy
chain rule \cite[Chapter 8]{ex:CT}. Conditional entropies of the inputs are integrable
by the chain rule relative to a product Gaussian, using the
second moments. The same moments bound the positive entropy
contributions of the outputs, and concavity bounds the negative
ones. Summing gives both claims.
\end{proof}

\begin{proposition}\label{ex:ratio}
Suppose $0<Z_{00},Z_{01}<\infty$, and let $\mathcal C$ be an
event in the integral $Z_{11}$ on which $u$ satisfies
\eqref{ex:quota} and $\mathcal B(u)\le d^2$ in one fixed frame
$sR,b$, with $1+d^2\le c_\alpha \epsilon^2 t^2 r^8$ for
sufficiently small $c_\alpha$. Then
\begin{equation}\label{ex:comparison}
       \frac{Z_{11}(\mathcal C)}{Z_{01}}
          \le \exp\{C(1+d^2)\}\frac{Z_{10}}{Z_{00}} .
\end{equation}
A restriction in $\mathcal C$ involving only the interior
variables of type $1$ may be retained in $Z_{10}$.
\end{proposition}

\begin{proof}
It suffices to treat $Z_{11}(\mathcal C)>0$ and $Z_{10}<\infty$.
Use the normalized first input on $(1,1)$ and the second input
on $(0,0)$ conditioned on the event of Lemma~\ref{ex:reg}.
The latter restriction costs at most $\log(4/3)$ in log integral.
One may first truncate the first input to bounded coordinates
and bounded absolute energies, then exhaust. We explain the
measure convention. Convert both side measures to probabilities
by strictly positive densities, absorbing their logarithms in
the corresponding side energies. On the regular torus use
Gaussian side measures. All inputs then have finite entropies
and integrable energy terms after the indicated exhaustion,
using quadratic bounds on the regular law. These reductions
also apply to countable sums of sectors on a side.

Use Lemma~\ref{ex:quantile} for the band marginals, with
the weights $\theta_i$ of Proposition~\ref{ex:energy}
in every scalar component at site $i$. This gives the interpolants
$z,w$ and a common sequence of uniforms recoverable from
either. Their band entropies add to at least the sum of the two
input band entropies.
Conditional on the uniforms draw the two
pairs of sides independently with their respective input
conditional laws. Attach the interior of the second and the
exterior of the first to $z$, and the two remaining sides to $w$.
Given either output band, its two sides are conditionally
independent. The sum of their conditional entropies therefore
dominates the sum for the original pairs, by subadditivity.
All entropy identities here follow equivalently by using
relative entropy against a product probability with Gaussian
band coordinates, and then restoring the Gaussian terms,
which are integrable by the second moment bounds.

The output laws on $(0,1)$ and $(1,0)$ have the corresponding
side energies in the same sum as the inputs. The increase in
the sum of the common energies is bounded by $C(1+d^2)$ by
Proposition~\ref{ex:energy}. The variational upper bound on
entropy minus expected energy for each output is its log
integral. For each normalized input the same functional equals
the restricted log integral, or is larger in the presence of
factors in $[0,1]$. Subtracting proves \eqref{ex:comparison}
and then one removes the truncation by monotone convergence.
\end{proof}

\subsection{Smooth selection and discretization of the rigid motion}

For an observed position field $Y$ define
\begin{equation}\label{ex:fit}
       T_s(Y)=\min_{R\in SO(8),\ b\in\mathbb R^8}
                    \mathcal B((Y_i-sRi-b)_i).
\end{equation}
Test all lattice edges in $A'$ and the following additional
edges. Fix a retained collar vertex at radius $2r+O(1)$ as
anchor. Join every vertex of $A'$ to it by an edge path of
length $O(r)$ within a fixed extra layer, and include the edges
of these paths. Such paths follow
two radial segments and a spherical arc in $A'$ through the cells
meeting them, with boundedly many steps per unit of length.
Include all images under the direct lattice point group.
The tested graph is connected, has $O(r^8)$ edges and
lies strictly inside $\Omega$ for large $r$.

Take a smooth cutoff $g$ into $[0,1]$, one on $(-\infty,1]$
and zero on $[2,\infty)$. Use the product of $g(T_s/d^2)$,
the cutoffs $g(|Y_i-Y_j|^2/(tr)^2)$ on the tested edges, and
$g$ applied to the ratios in \eqref{ex:quota} at the minimizing
rotation. Average over changes of material frame
by the direct lattice point group if required. If also using
orientation reversing axes, pair each reversal with a fixed
physical reflection. All comparisons for this average can be
made separately in each frame.

These functions are smooth in the site increments when
$1\le d\le c_\alpha\epsilon t r^4$. In fact the matrix of the
quadratic form in \eqref{ex:test} is scalar in the physical
components. Subtract weighted means of $Y$ and the material
coordinate field $i$ in the corresponding scalar product,
using its orthogonal projection off the constants. Write $S$
for the resulting $8\times8$ Gram matrix of the material
coordinates and $C_Y$ for the cross Gram matrix of $Y$ with
those coordinates. Then $c r^8 I\le S\le C r^8 I$ by
\eqref{ex:aff}. When $T_s\le 3d^2$, for any minimizer $R$,
\[
                    |C_Y-s R S|\le C d r^4 .
\]
This is the Cauchy--Schwarz inequality in the same scalar
product. Thus $C_Y$ has positive determinant and least singular
value at least $ctr^8$. The unique maximizing rotation for
$\operatorname{tr}(R^t C_Y)$ is its orthogonal polar factor,
as follows by diagonalizing the positive factor. This proves
smoothness on the needed set. Taking the anchor as origin,
the edge tests and paths just specified bound every tested
position by $Ct r^2$. Derivatives of every fixed
order are bounded by a polynomial in $t,r,\epsilon^{-1}$.
For example the polar factor after division of $C_Y$ by
$tr^8$ is evaluated in a fixed compact subset of the nonsingular
matrices. The product rule at fixed order costs a polynomial
in the number of sites. Paths from the origin also give the
same bounds for derivatives in independent edge differences
by using those paths to define the arguments.

The translation of a minimizing motion is bounded by $Ct r^2$
in this gauge, by the formula for the weighted projection and
\eqref{ex:trace}--\eqref{ex:aff}. On the support of the test
or any of its derivatives use a net of mesh $c r^{-3}$ for
translations and $c/(tr^4)$ for rotations. There are at most
$(Ctr)^C$ choices, by a volume bound in a fixed-dimensional
space. A net point within these tolerances changes the fitted
field by at most $Cr^{-3}$ at each site and its gradients by
$Cr^{-4}$. It therefore preserves \eqref{ex:quota} up to a
fixed factor and gives $\mathcal B(u)\le C(1+d^2)$ by
\eqref{ex:trace}. Summing \eqref{ex:comparison} over the net
costs a factor at most $(Ctr)^C e^{C(1+d^2)}$ if the comparison
ratio is bounded uniformly over the chosen motions.

\subsection{Derivatives in the given trace}

Fix a positive integer $k$ and hold all measures and integration
coordinates fixed. Let $y$ be an exterior parameter, $Z_{01}(y)$
the regular denominator, and let $N(y)$ be the integral on
$(1,1)$ with an additional smooth factor $\chi$. First cancel
all terms in the two energies that depend only on the trace
and agree.

\begin{lemma}\label{ex:derivative}
Assume differentiation through order $k$ is locally dominated.
On the support of $\chi$ and its derivatives suppose the
hypotheses on $\mathcal C$ in Proposition~\ref{ex:ratio} hold,
and $\chi$, its derivatives, and all positive order derivatives
of the remaining energy in the numerator through order $k$ are
bounded by $B\ge1$. Require the corresponding derivatives of
the denominator energy to have $L^k$ norm at most $B$ under
its normalized law. Then for $|\gamma|\le k$,
\[
  |\partial_y^\gamma(N/Z_{01})|
      \le C_k B^{2k+1} e^{C(1+d^2)} Z_{10}/Z_{00}.
\]
The bound may be summed over a cover of the indicated support
by the net just described.
\end{lemma}

\begin{proof}
The product rule bounds the derivatives of $N$ by
$C_k B^{1+|\gamma|}Z_{11}(\mathcal C)$. H\"older gives
$|\partial^\gamma Z_{01}|\le C_k B^{|\gamma|}Z_{01}$.
Differentiating $Z_{01}\cdot Z_{01}^{-1}=1$ gives the same
relative estimate for the reciprocal. Apply
\eqref{ex:comparison}. One can majorize the differentiated
integrands by summing over a cover afterwards, so derivatives
never act on the partition into bins.
\end{proof}

In a regular denominator with prescribed trace on a region of
diameter $O(r)$ the moment bound follows from the weak lower
bound $c\min(m,\tau)D^*D$ and polynomial bounds on derivative
rows of orders two through $k$ and first derivatives at the
affine field. Here the variations vanish on the trace. Suppose
the trace relative to the affine field has size at most $B_0$.
Extend it by zero in the interior, at cost at most $Cr^4B_0$
in gradient norm. Strong convexity, applied to the derivative
at this extension and at the minimizer $v_*$, bounds
$\|Dv_*\|_2$ by a polynomial in $\sigma,\tau^{-1},r,t,B_0$.
Indeed the difference of the derivatives tested against the
difference of the fields controls $c\min(m,\tau)$ times the
squared gradient norm of that difference, while the derivative
at the minimizer on that difference vanishes. Integration by
parts against $v-v_*$ gives
\[
 c\min(m,\tau)\mathbb E\|D(v-v_*)\|_2^2
                   \le 8\,\#\{\text{integrated vertices}\}.
\]
The centered moments of any fixed order of a gradient coordinate
are bounded polynomially by Brascamp--Lieb with linear tilts.
Together these give the required polynomial $B$ for individual
trace derivatives or for parameter changes with polynomially
bounded derivatives. Quadratic confinement gives local
domination in the regular denominator. The corresponding
domination for the old interior requires a separate verification.

\subsection{Cost of rejecting an annulus}

The following formulation allows the spacings when a test is
made and when its failure is estimated to differ. It also
permits the tolerance $d$ to grow with the level. Write
$s_0$ for the reference spacing now used, $t/2\le s_0\le 2t$.
Use a deterministic rotation $R_T$ at every simplex of $U$.
Let $X$ be a centered fluctuation on a larger graph containing
this free chart, with pins or with translations removed. Its
density is proportional to the exponential of minus its
action on the full pinned or mean-zero space, respectively.
Suppose its action has the lower Hessian bound, for variations $f$,
\begin{equation}\label{ex:refweak}
 c\inf_z\left\{\tau\|D(f+z)\|_2^2+m\|z\|_2^2+
 \sum_{T\in U}\mathbf1_{\{T\in\mathcal D_0\}}
     |\operatorname{sym}(R_T^tD_T(f+z))|^2\right\},
\end{equation}
where $\mathbb P(T\notin\mathcal D_0)\le C\tau^4$ individually.
The infimum is over the full space of variations, with bounded
$D$. There is no independence hypothesis on these events.

Couple $X$ to an observed field $Y$ and a correction $w$.
Require $Z=Y-X+w$ to have single-valued coordinates in the
chart. Write
\begin{align}
 W_T&=D_T Z-s_0R_T,\notag\\
 E_U&=\sum_{T\in U}\left(\tau|W_T|^2+
         q_T|\operatorname{sym}(R_T^tW_T)|^2\right)
                      +m\sum_{i\in U}|w_i|^2,
                  \qquad \tau\le q_T\le1 .\label{ex:cost}
\end{align}
We require
\begin{equation}\label{ex:qtest}
 \mathbb P\left(E_U\le d^2,\quad
                  r^{-8}\sum_{T\in U}q_T^{-4}>C_1\right)\le1/8
\end{equation}
for a fixed $C_1$. For instance take $q_T=1$ unless a reference
exception of probability $O(\tau^4)$ occurs or
$|W_T|>t/P$. On $E_U\le d^2$ the latter accounts for at
most $P^2d^2/(\tau t^2)$ simplices. Markov's inequality then
gives \eqref{ex:qtest} for $d\le t r^4/P'$ with $P'$ a
sufficiently large polynomial.

\begin{proposition}\label{ex:failure}
Suppose the product of cutoffs in a fixed frame is strictly
below one almost surely, with a spacing $s$ satisfying
$r^4|s-s_0|\le c_1 d$. For sufficiently large fixed $d_0$,
small fixed $c_1$, and one sufficiently large polynomial $P_*$,
assume
\[
   d_0\le d,\qquad t,r\ge P_*,\qquad d\le \min(t r^4,r)/P_* .
\]
Then $\mathbb E E_U\ge c d^2$ with a fixed $c>0$.
For several such tests this bound adds, charging each local
term at most as often as the overlap of the corresponding
annuli.
\end{proposition}

\begin{proof}
We may assume that $E_U\le d^2$ is possible. For each
realization of this event choose $R$ minimizing
$\int_\Omega|DZ-s_0R|^2$. The geometric rigidity theorem
\cite[Theorem 3.1]{en:FJM}, applied on the fixed annulus after rescaling,
gives
\begin{equation}\label{ex:align}
 \int_\Omega \big(|DZ-s_0R|^2+s_0^2|R_T-R|^2\big)
                             \le C E_U/\tau .
\end{equation}
Here $R_T$ is constant on each simplex. Take once and for
all a deterministic $R_0$ obtained this way from one realization
with $E_U\le d^2$. Then
\begin{equation}\label{ex:detrot}
   \int_\Omega |R_T-R_0|^2\le C d^2/(\tau t^2),\qquad
   |R-R_0|\le C d/(\sqrt\tau\,t r^4)
\end{equation}
for every realization in that event.

We first bound the reference field modulo a rigid motion.
Use the annulus $\Omega_0$ of radii $1.06r,2.26r$, so that
all simplices meeting it are in $\Omega$. Put $q_T^0=1$
on simplices in $\mathcal D_0$ with
$|R_T-R_0|\le\sqrt\tau$, and $q_T^0=\tau$ on the rest.
The integrals in \eqref{ex:detrot}, the simplex volume lower
bound and \eqref{ex:refweak} imply
\[
 \mathbb E\left[r^{-8}\sum_{T\text{ meeting }\Omega_0}
                  (q_T^0)^{-4}\right]
       \le C+C d^2/(\tau^6 t^2r^8)\le C .
\]
The Hessian in \eqref{ex:refweak} controls, in the infimum,
$\sum q_T^0|\operatorname{sym}(R_0^tD_T(f+z))|^2$
up to a fixed factor by the inequality for the difference of
the two projections. Let $P_0$ be orthogonal projection on
$A'$ onto the fields $b+R_0 L i$ with $L$ skew. Apply
\eqref{ex:korn} to $f+z$ on $\Omega_0,A'$ with these weights.
Adding back $z$ at cost $\|z\|_2^2$, and using $r\ge\sigma$,
shows that the squared norm of $(I-P_0)f|_{A'}$ is bounded
by the site Hessian on $f$ times
$Cr^2(1+(r^{-8}\sum(q_T^0)^{-4})^{1/4})$.
By duality and Brascamp--Lieb the covariance on the residual
coordinates is at most $Cr^2 I$. In particular, writing
$P_0 X=b_X+R_0L_X i$, we have
\begin{equation}\label{ex:xmoment}
   \mathbb E\mathcal B(X-b_X-R_0L_X i)\le C_\alpha,\qquad
   \mathbb E|L_X|^2\le P/r^8 .
\end{equation}
For the latter bound use ordinary Poincar\'e modulo constants
on $\Omega_0$ and the weak part of \eqref{ex:refweak} to get
covariance at most $P r^2 I$ after subtracting the mean on
$A'$. The squared norm of a rigid rotation there modulo
translations is comparable to $r^{10}|L_X|^2$, and its rank
is fixed.

By the weak bound and Brascamp--Lieb with linear tilts, unit
linear combinations of $DX$ are subgaussian on scale $P$ as
in Lemma~\ref{ex:reg}. Choose the fixed constants and polynomial
thresholds large enough that the next conditions hold jointly
with probability at least $3/4$.
\begin{enumerate}
\item The first quantity inside the expectation in
\eqref{ex:xmoment} is at most $C_\alpha$, and
$|L_X|\le P r^{-4}$.
\item Every collar edge increment of $X$ is at most $tr/8$.
On every $Q^+$ its gradients have squared sum at most
$\epsilon^2 t^2 |Q|/100$.
\end{enumerate}
This follows by Markov's inequality, the net estimate for cubes
in Lemma~\ref{ex:reg} and a union bound over at most $C r^8$
edges. We may also require the average inverse weight bound in
\eqref{ex:qtest} whenever $E_U\le d^2$, with joint probability
at least $5/8$.

Consider this event and suppose $E_U\le\eta d^2$, with
$0<\eta<1$ to be chosen. Put $f=Z-s_0Ri$.
The minimizing property of $R$ gives zero mean skew part of
$R^t Df$ on $\Omega$, by differentiating along rotations.
The pointwise identity
$\operatorname{sym}(R^tR_T-I)=-(R_T-R)^t(R_T-R)/2$
gives
\[
 |\operatorname{sym}(R^t D f)|
 \le |\operatorname{sym}(R_T^t W_T)|+
             |R_T-R|\,|W_T|+C t|R_T-R|^2 .
\]
Call the last two terms $e$. By \eqref{ex:align} and
$|R_T-R|\le C$, their sum satisfies
$\|e\|_1\le C E_U/(\tau t)$ and
$\|e\|_2\le C\sqrt{E_U/\tau}$. Hence
\[
   r^{-2}\|e\|_{8/5}^2
     \le r^{-2}\|e\|_1^{1/2}\|e\|_2^{3/2}
     \le C E_U\left(\frac{E_U}{\tau^5 t^2 r^8}\right)^{1/4}
     \le C E_U .
\]
This interpolation is useful for tolerances increasing with
$r$. For the first term use H\"older with $q_T$ as in
\eqref{ex:korn}. Applying Korn and Sobolev--Poincar\'e on
$\Omega$ itself, with no further skew correction, gives
\begin{equation}\label{ex:zfit}
    \inf_b r^{-2}\sum_{i\in A'}|Z_i-b-s_0R i|^2\le C E_U .
\end{equation}

We now fit $Y=Z+X-w$. Use the rotation
$R'=R\exp(L_X/s_0)$. Taylor's formula, \eqref{ex:detrot}
and the bound on $L_X$ show that
\[
 r^4 |s_0 R+R_0 L_X-sR'|
 \le C c_1 d+C r^4\big(|R-R_0|\,|L_X|+|L_X|^2/t\big)
 \le C c_1 d+P(1+d)/(t r^4).
\]
The contribution of $w$ to $\mathcal B^{1/2}$ is at most
$C\sigma\sqrt{E_U}/r$. From \eqref{ex:aff},
\eqref{ex:xmoment} on the chosen event and \eqref{ex:zfit}
we obtain
\[
 T_s(Y)^{1/2}\le C_\alpha+C\sqrt{E_U}
                      +C c_1d+P(1+d)/(t r^4).
\]
Choose $d_0$ large, $\eta,c_1$ small, and then $P_*$ large,
so this is at most $d$. If $R_*$ is the minimizing rotation
in \eqref{ex:fit}, \eqref{ex:aff} and the same comparison
with $R'$ give
$|sR_*-s_0R|\le C(d+P)r^{-4}$.

For the other two tests use the assumed size condition
\begin{equation}\label{ex:tolerance}
         d\le r/P_* .
\end{equation}
It suffices for all applications with $d=O(1+\sqrt{\log r})$
and a sufficiently large starting scale. By \eqref{ex:align},
the squared sum of $DZ-s_0 R$ on every $Q^+$ is at most
$C E_U/\tau$. The contribution of $Dw$ is at most $C E_U/m$.
Together with the control of $DX$ and $|Q|\ge r^4$, these
give \eqref{ex:quota} for $Y-sR_*i$ by enlarging $P_*$.
The same bounds on a single collar cell, together with
$|D_e X|\le tr/8$, show that all tested edge increments of
$Y$ are at most $tr$. Thus the product is one. Almost sure
failure forces $E_U>\eta d^2$ on an event of probability at
least $5/8$, proving the assertion.
\end{proof}

\section{Centered pressure on a punctured crystal}\label{en:section}

The mean gradients in a variational upper bound can have different
nearest rotations. Rotating the fluctuations separately at each
site introduces error terms proportional to the displacements.
Transience controls each displacement by the Dirichlet norm, so the
squared Hilbert--Schmidt norm of the error operator is bounded by
the sum of the squared changes of frame. We will also need the
cancellation of the first variation of pressure. This follows
from the symmetries of the two types of Delaunay cells.

We adapt the pressure comparison in \cite{disk} to punctured
eight-dimensional complexes. For related uses of the Langevin
dynamics and covariance formulas in gradient models, see
Armstrong and Wu \cite{en:AW} and Armstrong and Dario \cite{en:AD}.

Throughout this section $d=8$, the lattice has covolume one and
its roots have length $\sqrt2$. We use $C_\sigma$ for bounds
polynomial in $1+\sigma$, $\sigma\ge1$, whose degrees may increase
between uses. Constants $c,C$ without subscripts are independent
of $\sigma$. On arrays of matrices the inner product is the sum
of the Frobenius inner products, without volume weights.

\subsection{Geometry, coordinates and estimates}

The cells are the regular simplices and cross polytopes of the
Delaunay tessellation. In each cross polytope extend a vertex
function to its center by taking the arithmetic mean. Write $T$ for
a simplex of the resulting subdivision, $v_T$ for its reference
volume, $C(T)$ for its original cell and $D_T$ for the derivative of
affine interpolation. In one set of material axes
\begin{equation}\label{en:gdef}
 D_Tu=\sum_{i\in C(T)}u_i\otimes n_{Ti},\qquad
 \sum_i n_{Ti}=0,\qquad |n_{Ti}|\le C .
\end{equation}
Here and below $i\in C$ in a vertex sum refers to the original
vertices. The sum of $|D_Tu|^2$ over one cell is comparable to the
sum of squared differences on its original edges. This follows by
equivalence of two norms modulo constants on each of two fixed
finite dimensional spaces.

Here are the domain assumptions. The number of free sites is $N$.
Variations are zero at the pins $P$. Every free site has a full star,
and any missing incidence is at a pin. The chart changes on regular
parts are direct lattice isometries. Degrees are bounded and the
number of sites in a graph ball of radius $s\ge1$ is at most $Cs^d$.
At $x$ the free chart radius is at least
$c\min(L,\operatorname{dist}(x,P))$, with rounding down allowed.
All distances and covering numbers use the original carrier graph,
including edges between pins and the edges of exceptional cells.
A shortest path from a free vertex up to its first pin uses only
ordinary edges, whose differences are controlled by the gradient
norm. It suffices to have the chart
assertion for distances greater than a fixed constant. We assume
$N\le CL^d$, and in the pinned case that each component meets a pin.
In the case without pins we take a quotient by lattice translations
of shortest length comparable to $L$. Its periods therefore have
bounded aspect ratio. Use Euclidean measure on mean-zero variations
on this quotient. Equivalent assumptions hold for a box with its
boundary layer pinned.

For the carriers of Proposition~\ref{pu:both} the growth and
chart assumptions follow from Lemma~\ref{sp:mask} because the
pins include $A_0$. We work throughout with the graph metric,
even when the carrier has no prescribed physical realization.

Let $N_r(P)$ be the least number of graph balls of radius $r$
covering the pins. Set
\[
 \mathcal B=\sum_{1\le r\le L} N_r(P)+N L^{-d},
\]
where scales in sums are dyadic. We always take $L\ge1$.
Transport a material vector from site $i$ to the axes of $T$
by $P_{Ti}$. Choose site rotations $R_i$ and simplex rotations
$R_T$ mapping local material axes to physical ones. In the application all simplices of an original
cell share one rotation, chosen by weighted least squares with
weights $v_T$. In that convention an angle derivative at a simplex means its
share of the derivative at the cell, divided equally over its
simplices. At a pinned
vertex only the axes needed within its incident regular charts
are used. Write
\[
 (D^0v)_T=\sum_i P_{Ti}v_i\otimes n_{Ti},\qquad
 (D^Rv)_T=\sum_i R_T^t R_i v_i\otimes n_{Ti},\qquad
 \Omega=\sum_{T,i\in C(T)}\|R_T^t R_i-P_{Ti}\|^2 .
\]
Pinned incidences with no consistent frame may be charged a bounded
cost each. In a common chart $P_{Ti}=I$. The first operator is the
ordinary material gradient in every such chart. Globally it allows
rotational holonomy. For the second, $u_i=R_i v_i$ are ordinary
physical coordinates. We have $\|D^R v\|^2=\sum_T |D_Tu|^2$.
On a quotient without pins the mean-zero restriction for $D^R$ is
on $u$, for $D^0$ on $v$. When we compare a physical map of thermal
gradients $G_T$ to $bR_T$, $b=t+a$, with $a$ in a fixed compact
interval, we can use
\begin{equation}\label{en:omeg}
 \Omega\le C\left(|P|+b^{-2}\sum_T|G_T-bR_T|^2\right)
\end{equation}
for a compatible map, provided $R_T$ are nearest rotations to
$G_T/b$ or the least squares rotations on the original cells.
In a common chart, two adjacent gradients agree on the
tangent space of their common facet. On this space the two
rotations therefore differ by at most the sum of the residuals
$|G_T/b-R_T|$. The same bound up to a constant holds on the
normal since an oriented orthonormal frame determines its last
vector by cofactors. Join the cones of the full star by bounded
chains of adjacent simplices, choose one rotation for $R_i$
and sum with bounded overlap. The cost $C|P|$ is needed only for incidences
at pins.

\paragraph{The action.}
Use a scalar action $V_R(X)$ of independent matrix increments
$X_T$ in material frames. The subscript $0$ means the same rules
with a common rotation in each chart and the flat material
transports. No global choice of material frame is needed. The
following assumptions are used.
\begin{enumerate}
\item With $D=D^R$ or $D^0$ respectively, uniformly at every
input, the ambient Hessian has operator norm at most $C$ and
\begin{equation}\label{en:ell}
 c\mathcal J_D(w)\le V''[Dw,Dw]\le C\mathcal J_D(w),\qquad
 \mathcal J_D(w)=\inf_y
       \{\|D(w+y)\|_2^2+\sigma^{-2}\|y\|_2^2\}.
\end{equation}
Here $y$ obeys the same zero boundary conditions. In particular
$\mathcal J_D(w)\ge c\sigma^{-2}\|Dw\|_2^2$. The absolute row
and column sums of the ambient Hessian, with second spatial
moments, are bounded by $C_\sigma$.
\item The action is a sum of local terms assigned to sites.
They are copied in full charts, with decisions about placement
included in their ranges. An incidence can be assigned equally to
its original vertices. All formulas, including their assignment to centers and
range bands, are covariant under changes of material axes
and invariant under a common physical rotation.
At the flat profile this includes all direct lattice symmetries
acting simultaneously on material and target axes. A range $l\ge1$
means the inputs lie within distance $Cl$ of the assigned site.
For inputs with centered subgaussian entries of scale $C_\sigma$,
assume that the sums per center and per input of the $L^p$ norms
of the values and derivatives through order two, in matrix and
rotation variables, with all remaining indices summed, are bounded
by $C_{\sigma,p}$ even with weight $(1+l)^{200}$. Rotation
derivatives use unit skew generators in local axes. It suffices
to have these bounds for fixed finite $p$ as used below, and
also on segments between such inputs. If constants independent
of the input are separated first, omit them throughout the
pressure comparison and account for them exactly afterwards.
The bounds are uniform over the allowed rotation arrays,
including independent cell rotations on a common chart. The
rules need not have a common range.
\item On a domain with pins the list at a center within $Cl$ of a
pin can have separate boundary formulas. Only their bounds and
covariance within the available charts are required. Terms that
cannot be put in one chart there may be kept separately, with the
same bounds on values and matrix derivatives. The two lists away
from such terms use the same formulas, with the indicated rotations
inserted. The estimates also apply to full periodic lists with a
common constant rotation.
\end{enumerate}
For the uniform finite-size estimate we use the fixed constants
in \eqref{en:ell}. The other pressure and global stress estimates
allow polynomial losses in these constants, their reciprocals
and the ambient Hessian bound. We always apply the moment
hypotheses at the resulting polynomial scales.

Define
\[
 p_R(W)=\inf_h\log\int\exp\{-V_R(W+D^Rv)+h\cdot v\}\,dv ,
 \qquad S_{R,T}=\partial_{W_T}p_R(0) .
\]
Use the same definitions with subscript $0$ and $D^0$.
In particular a positive sign in $S$ means an increase of the log
integral. The derivative is with respect to an independent
increment. Let $\psi$ be the limiting centered log integral per
site on the homogeneous tori $E_8/mE_8$, and $\bar S_T$ the limit
of their stresses at a fixed simplex. Existence of these limits
is part of the proof.

\begin{proposition}\label{en:main}
Under the preceding assumptions,
\begin{align}
 \big|p_R(0)-N\psi+d\mathbf1_{\{P=\varnothing\}}\log L\big|
       &\le C_\sigma(\mathcal B+\Omega),\label{en:p}\\
 \sum_T|S_{R,T}-\bar S_T|^2
       &\le C_\sigma(\mathcal B+\Omega).\label{en:s}
\end{align}
In the second line one may assign any bounded homogeneous stress
at incomplete incidences. The translation mode
on a full torus is excluded in the Euclidean measure convention above.
\end{proposition}

We first treat the flat material law on a possibly punctured
domain. Then we compare the rotated and flat laws on the same
domain. In particular the costs of the two comparisons are additive.

\subsection{Transience and the cost of pins}\label{en:pins}

The optimizing tilt exists and is unique in the integration space.
Indeed quadratic upper and lower bounds on the potential give
coercivity of the log integral in $h$, and the covariance of $v$
is positive definite on that space. At the minimum $\mathbb E v=0$.
For any added quadratic form $B\ge0$, taken before centering,
the Brascamp--Lieb variance inequality \cite[Theorem 4.1]{st:BL} gives
\begin{equation}\label{en:bl}
 \operatorname{Cov}(v)\le
 (c\Delta(I+\sigma^2\Delta)^{-1}+B)^{-1},
 \qquad \Delta=D^*D .
\end{equation}
Here and below inverses use the indicated integration space.
The identity for the Schur complement follows by minimizing in
\eqref{en:ell}. The bound holds at every tilt. Integrating the
variance bound twice along linear tilts gives the same proxy for
subgaussian tails. The same variance inequality applied to smooth
functions uses the gradient in the displayed inverse metric. In
particular $Dv$ has subgaussian entries of scale $C_\sigma$, and
\begin{equation}\label{en:covf}
 \operatorname{Cov}(V'(Dv))\le C_\sigma I .
\end{equation}
Indeed the gradient of the test in direction $Y$ is $D^*V''Y$,
and $D\Delta^{-1}D^*$ is a projection. Differentiating the
infimum, the stress equals $-\mathbb E V'(Dv)$ at zero. More
generally
\begin{equation}\label{en:hess}
 p''(W)[Y,Y]=-\mathbb E V''[Y,Y]+
       \min_q\operatorname{Var}\big(V'[Y]-q\cdot v\big),
\end{equation}
where derivatives are at $W+Dv$. The centering equation gives the
normal equations of this least squares problem. In particular
$\|p''\|_{\rm op}\le C_\sigma$. Differentiation in finite dimension
follows by the quadratic bounds.

\begin{lemma}\label{en:transience}
With pins, or on the mean-zero space of a full flat torus, each
evaluation $v\mapsto v_i$ has norm at most $C$ in the norm
$\|Dv\|_2$. An average on a material cube of side $s$, minus an
average on a neighboring comparable cube in a common chart, has
norm at most $Cs^{1-d/2}$. This holds also for normalized weights
of absolute value at most $Cs^{-d}$ and for averages on fixed
proportions of a regular annulus of radius $s$. For $D^R$
use averages of the physical vectors $R_iv_i$, and for $D^0$
transport in the chart before averaging.
\end{lemma}
\begin{proof}
The second assertion follows by subtracting the mean on
a containing cube and applying Poincar\'e's inequality there.
Lattice cube inequalities follow by telescoping in a primitive
basis, whose steps are bounded paths of roots. Cubes may be
enlarged by a fixed number of layers. An annulus can be covered by
a fixed chain of overlapping boxes at scale $s$, with overlaps of
volume at least $cs^d$, giving the same estimate. In particular
a difference between an average at scale $l$ and one at scale
$s\ge l$ in nested boxes has norm at most $Cl^{1-d/2}$ by doubling.

In a pinned component follow a shortest path to the pins. At a
point at remaining distance $a$, take a ball of radius
$c_1\min(a,L)$ with $c_1$ small. Along the portion where the
remaining distance is in $[r,2r]$ for dyadic $r\le L$, a bounded
number of these balls suffices with a common larger chart for
consecutive balls. For remaining distances exceeding $L$, the
path has length at most $CL$, since the balls of radius $c_1L$
at sufficiently separated path points are disjoint, have at
least $cL^d$ sites and $N\le CL^d$. Compare the averages by
the second assertion and transport orthogonally along this chain.
At the start telescope from the site to the first average, and
at the end use the last bounded number of edges to a zero value.
The sum of the constants is bounded since
$\sum_{r\ge1} r^{1-d/2}<\infty$ on dyadic scales. On a full torus,
telescope to scale $cL$ and compare the last average to zero by
the periodic Poincar\'e inequality with constant $CL$ in norm.
For the latter one can use Fourier series since the shortest
nonzero frequency has size at least $c/L$ modulo the reciprocal
lattice. This follows also by covering the torus with boundedly
many overlapping cubes of side $cL$.
\end{proof}

Consequently site variances are at most $C(1+\sigma^2)$.
Differences of the averages in the lemma have variance bounded by
$C(s^{2-d}+\sigma^2s^{-d})$ by \eqref{en:bl}. For a full
mean-zero torus this bound holds for the average itself by
doubling to the top scale. It also holds for a region of diameter
$Cs$ with zero boundary in a chart, by extension by zero.
For general pins only differences of averages are used at this
scale. A single point pin can leave an appreciable common random
translation far from it.

Adding $k$ further zero pins in a pinned domain changes the
centered log integral by at most $C_\sigma k$, for a fixed action
restricted to these variables. For the lower comparison extend
the pinned optimizer by independent standard Gaussian vectors at
the $k$ sites. The linear term in a Taylor expansion has zero
expectation and the Hessian costs at most $Ck$. For the upper
comparison start with the less pinned optimizer and erase those
coordinates. Their conditional differential entropy is at most
$C_\sigma k$ by the site variance bound. The quadratic error again
costs at most $C_\sigma k$ and the first-order term has this bound
by Cauchy--Schwarz, \eqref{en:covf} and centering. These trials
use the elementary variational identity
\begin{equation}\label{en:var}
 \inf_h\log\int e^{-H(v)+h\cdot v}\,dv
   =\sup_{\mathbb E v=0}\{\mathsf h(v)-\mathbb E H(v)\}
\end{equation}
where $\mathsf h$ denotes differential entropy. It follows by
nonnegativity of relative entropy and equality at the optimizing
tilt. If pinned rules are changed in the same operation, the
additional cost is bounded by the sum of the expected absolute
changes under the corresponding centered trials. These include
the independent Gaussian extensions and the projections erasing
coordinates, which preserve the required subgaussian moment
bounds. For changes supported on
terms whose determining neighborhoods meet the new pins, this
cost is at most $C_\sigma k$ by the range assumption. On a closed
translation quotient changing from mean zero to one fixed site
first changes the Lebesgue volume by $N^{d/2}$. This follows by
projecting the hyperplane with that site fixed orthogonally to
the mean-zero subspace, with Jacobian $N^{-d/2}$.

\subsection{Averaging the fluctuations}

We compare the flat material laws on two domains that coincide on
a large chart. First we describe a family of masses. No averaging
step is allowed to cross a pin or to leave its chart.

Fix a large geometric constant $K$ and a last dyadic scale
$R$ comparable to $L$ but at most $L/K$. Use $R=1$ for bounded
$L$. At site $x$ let $s_x$ be the largest dyadic $s\le R$ with
$Ks\le\operatorname{dist}(x,P)$, with default value one. The
constant $K$ is chosen so that the ball of radius $100s$ is a
free chart when $1<s\le s_x$. On this chart let $H_s$ take the
average of the vectors in the ball of radius $s$ in the lattice,
transported to the axes at $x$. Use $H_1=I$. Set
\[
 (K_r v)_x=s^{-1}(H_s v)_x,\qquad s=\min(r,s_x).
\]
In one chart the rows of $H_s$ sum to one and have norm
$O(s^{-d/2})$. We interpolate from the standard Gaussian on all
free sites to the action plus $\|v\|^2/2$, multiplying $V_0$ by
$\lambda\in[0,1]$. We next use the full action and add
$\langle v,Bv\rangle/2$ with
\[
 B=(1-\lambda)K_r^*K_r+\lambda K_{2r}^*K_{2r},
 \qquad 1\le r<R,\quad 0\le\lambda\le1.
\]
At positive mass use all variables even on a full torus. Center
again at every stage. In the second interpolation the derivative
of the log integral is the expected sum of
\begin{equation}\label{en:g}
 g_x=\tfrac12\left(|(K_rv)_x|^2-|(K_{2r}v)_x|^2\right).
\end{equation}
It is zero at frozen rows $s_x<2r$. At the initial interpolation
take $r=1$ and use the negative of the terms assigned to $x$.

Group the rows with $s=\min(r,s_x)>1$ by nearest centers in a
maximal $s$-separated subset of their sites. Each group and its
averaging balls lie in a lattice box of side $Cs$. These enlarged
boxes have bounded overlap. At a common site their scales are
comparable, by the Lipschitz bound on the distance to the pins
and the large factor $K$, and at a fixed scale use packing in the
larger chart. Use individual sites at $s=1$. Subtracting the box
average, then applying Poincar\'e's inequality and the row norm
bound gives, on each such group $A$,
\[
 \sum_{x\in A}|v_x-(H_s v)_x|^2
       \le Cs^2\sum_{T\text{ meeting the box}} |D_T^0 v|^2 .
\]
The subtraction and differences here are in the common frame.
It follows that $r^{-2}\|v\|^2\le C(\|D^0v\|^2+\|K_rv\|^2)$
and $\|K_r\|\le C$. If $r\ge\sigma$, apply the same inequality
to $v+y$ and use $\|K_r y\|$ only in boxes with common scale
$r$. On a torus with common scale everywhere,
$\|K_r\|\le C/r$ and this gives
\begin{equation}\label{en:mass}
 c\left(\mathcal J_{D^0}(v)+r^{-2}\|v\|^2\right)
      \le V_0''[D^0v,D^0v]+\langle v,Bv\rangle .
\end{equation}
The inequality holds also for vectors supported well inside a
chart with common scales. On arbitrary domains it holds with
$c$ replaced by $1/C_\sigma$, by the earlier bound with
$\|D^0v\|^2$ in place of $\mathcal J_{D^0}(v)$. We can always
use this latter version for $r<\sigma$. At the initial
interpolation the identity mass itself suffices for a fixed
lower bound.

For common scales and $r\ge\sigma$ on flat tori the covariance is
therefore bounded by
\begin{equation}\label{en:cmass}
 C\big((\Delta+r^{-2}I)^{-1}+\sigma^2 I\big).
\end{equation}
A factor $C_\sigma$ suffices in general. This follows by the
spectral calculus and Brascamp--Lieb. In particular, writing
$\|\cdot\|_p$ for the $L^p$ norm under the law, we have for fixed
finite $p$
\begin{equation}\label{en:mom}
 \|(K_r v)_x\|_p+\|(K_{2r}v)_x\|_p\le C_{\sigma,p}r^{-d/2},
 \qquad \|(Bv)_x\|_p\le C_{\sigma,p}r^{-1-d/2}.
\end{equation}
The first estimate is used for active rows, the second in a
chart where both scales are common throughout a $10r$ enlargement.
Indeed the respective row norms there are $O(r^{-1-d/2})$ and
$O(r^{-2-d/2})$. On flat tori the constants for $r\ge\sigma$ are
independent of $\sigma$. Consequently
$\|\sum_{x\in Q}|g_x|\|_p\le C_{\sigma,p}$ for any subset
of a box of side $Cr$.

\paragraph{Local projections near pins.}
The following observation specifies which averages can be used
when a chart is surrounded by pinned or irregular regions. Let
$Q$ be a box of side $l$ in a larger box of side $O(r)$, with
$\sigma\le l\le Cr$ and a free chart containing both boxes and
the fixed enlargements used for Poincar\'e. Read all vectors in
this chart. Let $P_Q$ denote orthogonal projection onto the
affine fields on $Q$ and let
$A_r v=\sum_i a_i v_i$ be supported in the larger box, where
the matrices $a_i$ satisfy $\sum_i a_i=I$ and
$\sum_i|a_i|^2\le Cr^{-d}$. If the covariance of a centered field is bounded
by $C_0(\Delta^{-1}+\sigma^2 I)$, then
\begin{equation}\label{en:project}
                \mathbb E\|P_Q(v-A_rv)\|_{2,Q}^2\le C C_0 l^2.
\end{equation}
Under $C_0((\Delta+r^{-2}I)^{-1}+\sigma^2 I)$ the same bound
holds for $P_Q v$ itself. With the $\sigma^2 I$ term omitted,
both bounds hold down to unit scale.

Indeed pair with a unit row on $Q$. After subtracting the average
of $v$ on $Q$ the row has gradient dual norm $Cl$ by
Poincar\'e. Its coefficient on the average has size at most
$Cl^{d/2}$. By doubling and Lemma~\ref{en:transience} the
difference of this average and $A_r v$ has gradient dual norm
at most $Cl^{1-d/2}$. At the last scale use Cauchy--Schwarz
against the coefficient row, after subtracting the box mean.
For the positive mass version, the final average itself has
dual norm $Cr^{1-d/2}$ in the gradient plus mass norm. The
full test row has norm at most $1+C(l/r)^{d/2}$ in both versions,
so the remaining covariance term costs at most $C C_0\sigma^2$.
Sum over a fixed orthonormal basis of affine fields. The same
bounds for coupled differences follow by the triangle inequality.
Subtracting $A_rv$ in the massless pinned case removes the
common translation that can persist on a chart far from a
single pin.

\paragraph{Removing the final mass.}
With pins, the cost in log integral of removing the remaining
mass is at most
\begin{equation}\label{en:treecost}
 \tfrac12\log\det(I+C_\sigma K_R\Delta^{-1}K_R^*)
       \le C_\sigma\mathcal B .
\end{equation}
The first inequality follows by integrating \eqref{en:bl} for
the mass $\lambda K_R^*K_R$ and using
$\mathcal J_{D^0}\ge c\sigma^{-2}\Delta$ as quadratic forms.
For the second inequality take the preceding groups at $r=R$.
Their number is at most $C\mathcal B$, since at a scale $s<R$
their separated centers lie within $CKs$ of the pins and have
disjoint balls of volume at least $cs^d$. At the final scale
use $CN/R^d$.

Write $z_x=(H_s v)_x$, and $\bar z_A$ for their average in
the frame of the group $A$. Split $K_R$ into a within-group
difference and a group mean. The former has rows
$(z_x-\bar z_A)/s$ of norm at most $Cs^{-d/2}$ in the gradient
metric, by subtracting the box mean and using Poincar\'e's
inequality. Its contribution is bounded by its squared
Hilbert--Schmidt norm in this metric, at most $C$ per group.
Here we use
$\log\det(I+A+B)\le\log\det(I+A)+\operatorname{Tr}B$
for $A,B\ge0$, on the vertex space. The group mean contribution
is bounded by the one with a row
$Z_A v=s^{d/2-1}\bar z_A$ for each group, up to a constant
factor in the quadratic form.

Join groups containing adjacent sites, and join a group to a
common root if it meets a site adjacent to a pin. Choose a rooted
spanning tree. If $A'$ is the parent of $A$ replace the row
$Z_A$ by
\[
 Z_A-(s_A/s_{A'})^{d/2-1}P_{AA'} Z_{A'},
\]
using parallel transport in the common chart and leaving first
level rows unchanged. The scales of neighboring groups are
comparable and their boxes lie in a common larger chart. At unit
scales a single edge suffices, including the edge to a pin at
the first level. The new rows have gradient norm at most $C$
by Lemma~\ref{en:transience}. This triangular operation has
determinant one and bounded row norms. Apply it on both sides
of $I+C_\sigma Z\Delta^{-1}Z^*$ and use Hadamard's inequality.
This proves \eqref{en:treecost}.

On a full torus, the common last mass acts on normalized constant
vectors by $R^{-2} I$. Its log integral on this space is
$d\log R+(d/2)\log(2\pi)$ and its optimal tilt vanishes there.
On mean-zero variations the cost of removing the mass is bounded
by $CN/R^d$ if $R\ge\sigma$, with a polynomial constant for smaller
$R$. Indeed an average at scale $R$ has variance bounded by
$C(R^{2-d}+\sigma^2 R^{-d})$ under the massless law, and one
can use this law as a trial with mass, by \eqref{en:var}.

\subsection{Comparing two laws in a common chart}

Fix a simple-root basis for the primitive lattice coordinates.
For a box $Q_s$ of radius $s$ in these coordinates
let $J_s(w)$ denote the infimum in \eqref{en:ell} restricted to
vertices in $Q_s$ and simplices whose entire determining cell lies
in $Q_s$, with unrestricted $y$ there. Use the same notation
$J_U$ for a region $U$. This definition is superadditive on
disjoint regions. For $s\ge\sigma$, and for boxes or annuli of
scale $s$ with fixed relative thickness, we will use
\begin{equation}\label{en:j}
 \|Dw\|^2_{U^-}\le C\sigma^2 J_U(w),\qquad
 \|w-\bar w_U\|^2_U\le Cs^2 J_{U^+}(w).
\end{equation}
Here $U^-,U^+$ allow deletion or addition of a bounded number of
layers at the boundary in discrete Poincar\'e estimates. The
inequalities follow by writing $w=(w+y)-y$, applying the gradient
bound or Poincar\'e to $w+y$ and using the mass for $y$. For an annulus one may cover it by
the $2d$ overlapping side slabs, compare averages on the overlaps
and use rectangular Poincar\'e on each slab.

\begin{lemma}\label{en:local}
Suppose the two centered laws of the flat material action use a
common free chart of radius $nr$ around a box $Q$ of side $Cr$.
Use the same interpolation parameter in both laws. For the
averaging interpolation assume both mass scales are common
there, including the supports of the averaging rows needed
on $Q$. For any subset $A$ of $Q$,
\begin{equation}\label{en:dec}
 \left|\mathbb E\sum_{x\in A}g_x-
        \mathbb E'\sum_{x\in A}g_x\right|
       \le C_\sigma(1+n)^{-40}.
\end{equation}
This includes the initial interpolation at $r=1$.
On full flat tori, for $r$ above a polynomial threshold, the
constant on the right is absolute. In the massless comparison
of two flat laws in a common chart of radius $Cr$, there is
a coupling with difference $w$ satisfying, on an interior
box $Q_r$,
\begin{equation}\label{en:small}
 \mathbb E\|Dw\|^2_{Q_r}
       + r^{-2}\mathbb E\|w-\bar w_{Q_r}\|^2_{Q_r}
       \le C_\sigma .
\end{equation}
\end{lemma}

\begin{proof}
Couple the overdamped Langevin processes of the two laws by
identical Brownian increments on their common sites. The drift is
the negative gradient of the tilted energy and the noise has
covariance $2I$ per unit time. The gradients are globally Lipschitz
in finite dimension. Integration by parts gives the prescribed
invariant marginals \cite{en:Pav}. Time averages from these marginals are tight,
and a subsequential weak limit is invariant by the Feller property.
Use this stationary coupling. On a mean-zero quotient project the
noise and the drift orthogonally. For a cutoff $\chi$ in the chart
set $f=w$ in the massive case. In the massless case take
$f=w-\sum\chi_i^2 w_i/\sum\chi_i^2$. Then
\begin{equation}\label{en:stationary}
 \mathbb E\langle\chi^2 f,\nabla H(v)-\nabla H'(v')\rangle=0
\end{equation}
with $H,H'$ the energies before the linear tilts. Indeed use the
stationary differential of $\sum_i\chi_i^2|f_i|^2$. The difference
of the projected noises is spatially constant on the chart and
disappears after subtracting the weighted average. The derivative
of that average has zero pairing with $\chi^2 f$. The deterministic
tilts disappear by centering.

We record the details of localization to keep track of uniform
constants. Take $\chi=1$ on $Q_s$, zero outside $Q_{s+h}$, with
Lipschitz constant $C/h$ and $h$ larger than a polynomial
threshold. Assume $Q_{s+5h}$ is in the common chart. For the
action part of the drift difference the pairing in
\eqref{en:stationary} is with
\[
                 D^*(A Dw+\rho).
\]
Here $A$ has absolute second row moments
bounded by $C_\sigma$, and operator norm at most $C$. For $g$ supported in the cutoff,
$\langle Dg,ADg\rangle\ge c\mathcal J_D(g)$, except at the
initial stage where $A$ is nonnegative on gradients and the
identity mass suffices. Moreover
\begin{equation}\label{en:rho}
             \mathbb E\|\rho\|^2\le C_\sigma(s+h)^d h^{-200}
\end{equation}
on the required simplices. To see this, keep the first field intact and copy the
second field's increments to the first domain on $Q_{s+3h}$,
setting the copied array to zero outside that box. The force error in the interior involves terms of range
at least $ch$ and is bounded by the range hypothesis. The difference
of the forces on the first domain is obtained by integrating its
ambient Hessian on the segment. Compress this matrix to $Q_{s+2h}$.
This preserves the quadratic form on cutoff tests and can only
decrease the absolute row sums.
The omitted contribution to the force on $Q_{s+h}$ has $L^2$ norm
per output at most $C_\sigma h^{-150}$ by the $L^4$ range moments
of the individual terms and the uniform fourth moments of the
increments along the segment. All intermediate inputs satisfy
the subgaussian hypothesis by the triangle inequality. These
estimates apply also when the chart crosses an ordinary gluing
surface. A term whose placement or reading requires data outside
the chart has range at least $ch$ at the outputs being compared.
It is bounded on each side separately. There is no requirement
that the chart contain the largest interaction range.

The required commutator estimate, with $U$ the bounded
enlargement of the layers where $\chi$ changes, is
\begin{align}
 &\langle D(\chi f),A D(\chi f)\rangle
         -\langle D(\chi^2 f),A Dw\rangle \notag\\
 &\hspace{15mm}\le C h^{-2}\|f\|_U^2+
                      C_\sigma h^{-2}\|Dw\|^2_{Q_{s+3h}}.
                                                    \label{en:comm}
\end{align}
In fact let $p$ read $\chi$ at one corner of each cell. Write
$D(\chi f)=pDw+M$ and
$D(\chi^2 f)=p^2Dw+2pM+M_2$. From \eqref{en:gdef},
$\|M\|\le Ch^{-1}\|f\|_U$ and $\|M_2\|\le Ch^{-2}\|f\|_U$.
Expanding the difference gives a double commutator with two
factors $p_T-p_{T'}$, a single commutator paired with $M$,
the quadratic term in $M$, and the term containing $M_2$.
For pairs in the compression,
$|p_T-p_{T'}|\le C\operatorname{dist}(T,T')/h$ in the
carrier metric. A path of length $<ch$ stays in the enlarged
chart, and for longer paths the bound follows from $0\le p\le1$.
Thus the two commutator norms are at most $C_\sigma h^{-2}$ and
$C_\sigma h^{-1}$ respectively by the row moments. Use Young's
inequality with a fixed coefficient for $\|M\|^2$, and the fixed
upper bound on $A$ for its quadratic term. This proves
\eqref{en:comm}. The residual $\rho$ in the stationary identity
costs at most a quarter of the coercive term plus
$Ch^{-2}\|f\|_U^2+C_\sigma\|\rho\|^2$, since
$\|D(\chi^2 f)\|\le C\|D(\chi f)\|+Ch^{-1}\|f\|_U$.

First consider $r\le s\le2r$ and $h\le r$. In the massive
case treat $Bv-B'v'$ as a force, using \eqref{en:mom}. Its expected
pairing is bounded by
$h^{-2}\mathbb E\|w\|^2_{Q_{s+h}}+Ch^2/r^2$
for $r$ above a polynomial threshold on full tori. In other
cases allow $C_\sigma$ in the second term. The massless case
has no such force. Equations \eqref{en:j}--\eqref{en:comm} give
\begin{align}
 \mathbb E J_s(w)
 &\le Ch^{-2}\mathbb E\|f\|^2_{Q_{s+2h}}
       +C_\sigma h^{-2}\mathbb E J_{s+4h}(w)
       +C_\sigma r^d h^{-200}+C .                    \label{en:first}
\end{align}
In this and the next two estimates allow $C_\sigma$ for the
additive constants except when proving uniformity on full tori
above the threshold.

Partition $Q_{s+2h}$ into boxes of side comparable to
$l=\eta h$, for a small fixed $\eta>0$, with $l\ge\sigma$.
By \eqref{en:project} the average of $f$ on each box has second moment at most
$Cl^{2-d}$ in the common positive mass regime on full tori,
and at most $C_\sigma l^{2-d}$ in general. Use
\eqref{en:cmass} for positive mass and \eqref{en:bl} with
$A_r v=\sum\chi_i^2v_i/\sum\chi_i^2$ in the massless case.
Thus, by \eqref{en:j} with bounded overlaps,
\[
 h^{-2}\mathbb E\|f\|^2_{Q_{s+2h}}
 \le C_\eta (r/h)^d+C\eta^2\mathbb E J_{s+4h}(w).
\]
To sum the local energies restrict a single minimizing trial
from the larger box. The overlap is bounded independently of
$\eta$ when $\eta h$ exceeds the stencil width. Choose $\eta$
small, then a polynomial lower threshold $h_0$ large so that
the coefficient of $\mathbb E J_{s+4h}$ in
\eqref{en:first} is at most $2^{-2d-10}$ and
$C_\sigma h^{-200+d}\le1$. Apply \eqref{en:first} at
$h_j=r2^{-j}/20$, starting at $s=r$ and increasing $s$ by
$4h_j$ at each step down to $h_j<h_0$. The additive terms form
a convergent geometric sum. The terminal estimate
$\mathbb E J_{2r}\le C_\sigma r^d$ gives a contribution bounded
by a polynomial times $r^{-d-5}$ for large $r$. This proves
$\mathbb E J_r\le C_\sigma$. Apply this at a slightly enlarged
radius and use \eqref{en:j} to obtain \eqref{en:small}. With
polynomial ellipticity losses one takes $\eta^{-1}$ polynomial
first and then increases $h_0$, keeping the same contraction.
For the positive masses we also obtain
\begin{equation}\label{en:ar}
 \mathcal A(r):=\mathbb E\big[J_r(w)+r^{-2}\|w\|_{Q_r}^2\big]
       \le C_\sigma ,
\end{equation}
with absolute constant on full tori above a polynomial threshold,
by applying the average estimate once more on a slightly larger
box. Smaller $r$ are covered by direct moment bounds.

Now keep $r$ fixed, write $\mathcal A(s)$ with the same factor
$r^{-2}$, and take $h\ge C r$. The common mass matrix has
range $O(r)$ and bounded absolute second row moments. This follows
from the row norm $O(r^{-2-d/2})$ for $B$ and the $O(r^d)$
possible inputs. Its commutator cost is
$Ch^{-2}\|w\|_{Q_{s+2h}}^2$, by the double commutator identity
for multiplication by $\chi$. Using \eqref{en:mass} gives
\[
 \mathcal A(s)\le C_\sigma(r/h)^2\mathcal A(s+4h)
                     +C_\sigma(s+h)^d h^{-200}.
\]
For $r$ above a polynomial threshold on common-scale full tori
the first constant is absolute. Indeed the extra term from
\eqref{en:comm} is $C_\sigma h^{-2}\mathbb E J_{s+4h}$ and
$C_\sigma/r^2$ is then bounded. For the initial interpolation
the identity mass controls all gradients and the same inequality
holds for $r=1$ with polynomial constants.

Take $h=nr/(200\log(2+n))$. For $n$ above a polynomial
threshold the factor in front of $\mathcal A(s+4h)$ is at most
$n^{-1}$, and there are at least $c\log n$ iterations from the
box enlarged by the ranges of the averaging rows to $Q_{nr/2}$.
The terminal bound is $C_\sigma n^d$ by covering with boxes
as in \eqref{en:ar}, using the sum of their gradient and mass
energies. For an absolute constant at large scales, take the
cover with an overlapping partition of unity of Lipschitz
constant $C/r$ and glue the local minimizing $y$'s. In detail,
for weights $\lambda_j$ summing to one take
$y=\sum_j\lambda_j y_j$. The extra gradients are bounded in
squared norm by $Cr^{-2}\sum_j\|y_j\|^2$, which is bounded by
the sum of the local mass penalties when $r\ge\sigma$.
The residuals in the iteration are bounded by
$C_\sigma n^{-120}$ with a fixed constant for sufficiently large
$r$. Consequently the initial $\mathcal A$ is at most
$C_\sigma n^{-100}$. The same proof uses an absolute threshold
in $n$ on the large full tori at sufficiently large $r$.
For smaller $n$ use \eqref{en:mom} directly. Equation
\eqref{en:dec} now follows from \eqref{en:g}, Cauchy--Schwarz
and the operator norm $C/r$ of the common averaging rows. For
the initial interpolation use the first derivative moment
bounds on the segment between the two fields and discard terms
of range exceeding $cn$ using their weighted moments. Start
the decay estimate on the box of radius $cn$ with the extra
stencil layers, choosing $c$ small so the retained terms fit
and the enlarged box still leaves room for the iteration.
\end{proof}

Only homogeneous limits of local expectations are needed at
this point. We will obtain them by averaging the last comparison
over translates. Corollary~\ref{ta:stress} gives the pointwise
estimate for varying frames used later.

\subsection{The pressure of the material law}

At each fixed interpolation stage the expectation of $g_x$ on
$E_8/mE_8$ has a limit $\beta_{r,\lambda}$ by
\eqref{en:dec}. We include the first stage separately at $r=1$.
On full tori these expectations are independent of $x$, and
$|\beta_{r,\lambda}|\le C_\sigma r^{-d}$ by \eqref{en:mom}.
Consequently
\begin{equation}\label{en:psi}
 \psi=\tfrac d2\log(2\pi)+
           \sum_r\int_0^1\beta_{r,\lambda}\,d\lambda
\end{equation}
converges. The tail after a fixed scale is uniformly bounded
per vertex by $C_\sigma$ times that scale to the power $-d$.
The final mass comparison therefore identifies this number
with the thermodynamic limit.

For clarity we estimate the error on a general domain. Set
$\rho_x=\min(L,\operatorname{dist}(x,P))$ using $\rho_x=L$
when there are no pins. At scale $r$ the sites with
$\rho_x\le C_1r$ contribute at most
$C_\sigma r^{-d}\#\{x:\rho_x\le C_1r\}$ to the difference from
the homogeneous sum. For the other sites take groups around
maximal $r$-separated centers as before. A group with center $x$
has a free chart with common mass scales to distance $c\rho_x$.
The difference of its contributions is at most
$C_\sigma(1+\rho_x/r)^{-40}$ by \eqref{en:dec}. The disjoint
balls of radius $cr$ at those centers have volume at least $cr^d$
and $\rho$ comparable to its value at the center. At initial
stages there may also be terms assigned to pins at a total cost
$C_\sigma |P|$. The required sum is bounded by
\begin{equation}\label{en:budget}
 \sum_{r\le R}r^{-d}\sum_{x\ {\rm free}}(1+\rho_x/r)^{-40}
                    \le C\mathcal B .
\end{equation}
Indeed the dyadic sum for each site is at most
$C(1+\rho_x)^{-d}$. The number of sites with $\rho_x\le s<L$
is bounded by $Cs^d N_s(P)$ by volume growth. The sites at the
top scale cost at most $CN L^{-d}$. Summing the interpolations
and using \eqref{en:treecost} gives
\begin{equation}\label{en:flatp}
 |p_0(0)-N\psi+d\mathbf1_{\{P=\varnothing\}}\log L|
       \le C_\sigma\mathcal B .
\end{equation}

\begin{corollary}\label{en:flat}
On full flat tori of bounded aspect ratio with
$L$ above a sufficiently large polynomial in $1+\sigma$,
\[
                      p_0(0)=N\psi-d\log L+O(1)
\]
with a fixed error bound. Replacing the mean-zero constraint by
the energy $L^{d-2}|\sum_i a_i v_i|^2/2$, for any fixed real
weights with $\sum_i a_i=1$, gives $N\psi+O(1)$.
\end{corollary}
\begin{proof}
Choose $R\asymp L$ small enough that all steps use common scales.
At $r$ above the polynomial threshold the error per scale is at
most $C(L/r)^d(1+L/r)^{-40}$ by Lemma~\ref{en:local}.
Below the threshold the same bound with $C_\sigma$ suffices, by
increasing the polynomial lower bound on $L$. The tail of
\eqref{en:psi} multiplied by $N$ and the final nonconstant
mass cost are both bounded by absolute constants. For the last
assertion integrate the normalized constant vector. This gives
$(2\pi N/L^{d-2})^{d/2}$ independently of the mean-zero field.
Optimizing the tilt gives zero tilt on the constant mode after
allowing the induced shift of the other tilts. Since $N\asymp L^d$
this cancels the logarithmic term. In particular an unscaled
Gaussian pin on an average would leave the additional term
$d(d-2)(\log L)/2$.
\end{proof}

\subsection{Local moments of the material law}

We need three comparisons between the material law and the
homogeneous law. They concern, respectively, the gradient
$F_T=\partial_{X_T}V_0(D^0v)$, the explicit rotation derivatives
of the individual terms at fixed gradient input, and the matrices
of mixed moments
\begin{equation}\label{en:mix}
       \mathbb E\left[(F_T n_{Ti})v_i^t\right],
                \qquad i\in C(T),
\end{equation}
read in a common chart, with $n_{Ti}$ as in \eqref{en:gdef}.
First compare with a sufficiently large mean-zero homogeneous
torus. All entries are bounded by $C_\sigma$ by the local
hypotheses, Lemma~\ref{en:transience} and \eqref{en:bl}.
We will bound the sum of squared differences of expectations
by $C_\sigma\mathcal B$ and then take the homogeneous limit. For a term $J$ of range $l_J$ centered at $x$, let $d_{x,J,i}$
denote the difference of expectations of its rotation derivative
at input $i$. Then
\begin{equation}\label{en:rotlocal}
       \sum_x\left(\sum_{J,i}(1+l_J)^{20}|d_{x,J,i}|\right)^2
                    \le C_\sigma\mathcal B .
\end{equation}
This rotation estimate is for terms admitting the angular
derivatives in a common chart. For terms reaching beyond the common chart or missing from one
list use the sum of the two individual bounds, with a missing
term assigned zero.
The separate boundary terms for which no angular derivative
is assumed are charged directly by their value and matrix
derivative bounds in the comparison below.

To prove this, cover sites with $\rho_x$ comparable to $s$ by
boxes of side $c_1s$ with substantially larger free charts.
Choose maximal separated centers at that scale. There are at most
$C\mathcal B$ boxes in total by the count in \eqref{en:budget}.
At bounded scales the direct moment bounds suffice. For each
remaining box compare to a large homogeneous torus by the
massless coupling of \eqref{en:small}. For $F_T$ we have
\begin{equation}\label{en:gradcouple}
             \sum_{T\ {\rm in\ box}} \mathbb E|F_T-F'_T|^2
                           \le C_\sigma .
\end{equation}
Indeed compare on one domain, copying the other gradient in a
larger box and using the first input outside. The ambient Hessian
norm and \eqref{en:small} bound this change. The difference from
the other action inside the smaller box consists of long-range
terms and costs at most $C_\sigma s^{-100}$ per output in
$L^2$. For the rotation derivatives apply the first derivative
formula along the segment in the larger box to their expectations,
using Cauchy--Schwarz in probability. The matrix of coefficients
multiplying $(\mathbb E|Dw|^2)^{1/2}$ has bounded row and column
sums $C_\sigma$ even with the indicated range weight. Long
terms again cost $C_\sigma s^{-100}$ per site. This proves
\eqref{en:rotlocal}.

For \eqref{en:mix} the term containing $F-F'$ is bounded by
\eqref{en:gradcouple} and the site second moments. We explain
why the factor $w_i$ in the other term costs no power of $s$.
Write $f_i$ for one of the components of $F'_T n_{Ti}$, with
incidences counted with their bounded multiplicities. The
covariance of the array $f$ is bounded by $C_\sigma I$ by
\eqref{en:covf}. Let $b$ be the average of $w$ on a larger box.
Then $\mathbb E|b|^2\le C_\sigma$ and the vector of covariances
$\mathbb E[b(f_i-\mathbb E f_i)]$ has norm at most $C_\sigma$
by duality. Take a cutoff $\eta$ equal to one on the inner box
and zero outside the larger one, with Lipschitz constant $C/s$.
Then $\mathbb E\|D(\eta(w-b))\|^2\le C_\sigma$ by
\eqref{en:small}. For each scalar test $h$, Cauchy--Schwarz in
the Dirichlet metric gives
\begin{align*}
 \left|\sum_i h_i\mathbb E[(w_i-b)(f_i-\mathbb E f_i)]\right|
 &\le C_\sigma
 \left(\mathbb E\|\Delta_{\rm D}^{-1/2}
                 (h(f-\mathbb E f))\|^2\right)^{1/2}
 \le C_\sigma\|h\|_2 .
\end{align*}
Here $\Delta_{\rm D}$ is the zero-boundary operator on a slightly
larger lattice box. For repeated incidences sum them at their
common sites before applying the inverse. For the last inequality
insert the covariance bound into the trace, then use the bounded
diagonal of $\Delta_{\rm D}^{-1}$ from
Lemma~\ref{en:transience}. This proves the comparison on each box.

For two homogeneous tori with a common chart of side $Cs$, these
bounds give at most $C_\sigma$ for the sum of squared differences
on the inner box of side $s$. Each fixed output has at least
$cs^d$ translates there, with identical differences of expectations.
Thus the differences are $O(C_\sigma s^{-d/2})$. The same reasoning
applies to any fixed local observable of the gradients with the
first derivative moment bounds, by the segment argument above.
This proves existence of the homogeneous limits, including
\eqref{en:mix}, without a choice of subsequence. They inherit the
symmetries of the full lattice from $E_8/mE_8$. Passing to the
limit in the box comparisons, using Fatou's lemma for the lists,
proves \eqref{en:s} for the flat material law and
\eqref{en:rotlocal}.

\subsection{Changing the frames}

We now prove Proposition~\ref{en:main}. On a torus without pins
temporarily set one fluctuation to zero, keeping the action
unchanged. The log Jacobian is identical in the physical and
material laws. In \eqref{en:mix} this choice subtracts from $v_i$
the value at the temporary pin, with squared error summed over
incidences bounded by $C_\sigma$, by \eqref{en:covf} and
Lemma~\ref{en:transience}. This is covered by $\mathcal B$
since $N\asymp L^d$ in this case.

Use the coordinates $\xi=\Delta^{1/2}v$ with
$\Delta=(D^0)^*D^0$, and put
\[
 Q=D^0\Delta^{-1/2},\qquad
 H=D^R\Delta^{-1/2}=Q+J,\qquad H=U S,\qquad
 S=(H^*H)^{1/2}.
\]
Then $Q,U$ are isometries into the space of matrix arrays.
Throughout this proof $\|\cdot\|_{\rm HS}$ denotes the
Hilbert--Schmidt norm. From \eqref{en:gdef} and
Lemma~\ref{en:transience},
\begin{equation}\label{en:polar}
 \|J\|_{\rm HS}^2+\|JS^{-1}\|_{\rm HS}^2\le C\Omega .
\end{equation}
Indeed the rows evaluating $v_i$ in the two coordinate systems
$\xi$ and $S\xi$ have bounded norm, the second by applying the
site estimate to $D^R$. The coefficients multiplying these
evaluations in $J$ are the frame differences times $n_{Ti}$.
By nearest-isometry approximation in the singular value
decomposition, $\|S-I\|_{\rm HS}\le\|J\|_{\rm HS}$. Apply the same
argument to $QS^{-1}=U-JS^{-1}$ to bound $\|S^{-1}-I\|_{\rm HS}$
by $\|JS^{-1}\|_{\rm HS}$. In particular
\begin{equation}\label{en:polrest}
 \|U-Q\|_{\rm HS}^2+
          |\log\det S-\operatorname{Tr}(S-I)|\le C\Omega .
\end{equation}
For the logarithm use
$|\log s-s+1|\le C((s-1)^2+(s^{-1}-1)^2)$ for $s>0$.

Let $X$ be an array with centered subgaussian entries of scale
$C_\sigma$. The local rotation hypotheses imply
\begin{equation}\label{en:pert}
 \mathbb E\|V_R'(X)-V_0'(X)\|^2
                      \le C_\sigma(\Omega+\mathcal B).
\end{equation}
We give the details, including the first variation of the
values. Express a term of range $l$ assigned at $x$ in its local
chart, with the physical axes rotated by $R_x^t$. For each
rotation input $j$ (site or simplex) put
$B_{xj}=\operatorname{skew}(R_x^tR_j)$ in that chart, where
$\operatorname{skew}(M)=(M-M^t)/2$. Join $I$ to each relative
rotation by a shortest exponential arc. Its generator has norm
at most $C|I-R_x^tR_j|$ and differs from $B_{xj}$ by at most
$C|I-R_x^tR_j|^2$, by the real two-dimensional rotation blocks.
For every input the squared chord length is bounded by
\begin{equation}\label{en:path}
 C(1+l)\sum_{(T,i)\ {\rm in}\ B_{Cl}(x)}
                            |R_T^tR_i-P_{Ti}|^2 ,
\end{equation}
by following a chain of incidences. Constants in the ball
enlargement are fixed. Apply the fundamental theorem of calculus
to the first matrix derivatives and use the mixed derivative
bounds. Cauchy--Schwarz in the sum of contributions to each
output, with their derivative bounds as weights, followed by
\eqref{en:path}, proves \eqref{en:pert}. In summing the latter
bound each incidence can enter at most $C(1+l)^d$ centers for
terms in a dyadic range band $[l,2l)$. The range weights absorb
this power and the factor $1+l$. For terms within $Cl$ of pins there are at most
$C(1+l)^d|P|$ centers in a dyadic band. Thus even if none of
these terms can be matched, their total cost is bounded by
$C_\sigma |P|\sum_l(1+l)^{d-200}$. Among the remaining terms,
those of range $l\ge cL$ cost at most $C_\sigma N L^{-d}$. The same
reasoning, using Taylor expansion to order one for the value at
$X=Q\xi$ under the flat material law, gives
\begin{equation}\label{en:theta}
 \mathbb E_0[V_R(X)-V_0(X)]
       =\sum_{x,J,j} a_{x,J,j}:B_{xj}
                   +O(C_\sigma(\Omega+\mathcal B)),
\end{equation}
where $a_{x,J,j}$ is the homogeneous expectation of the explicit
rotation derivative of term $J$ at zero, represented by a skew
matrix. Here we can restrict the sum to terms with their entire
enlarged chart present. To replace domain expectations by the
homogeneous ones use \eqref{en:rotlocal}, \eqref{en:path} and
Cauchy--Schwarz. For instance the squared sum over $x$ of the
supremum of $(1+l)^{-20}|B_{xj}|$ at $x$ is bounded by
$C\Omega$ after summing over dyadic ranges.

We next check that the linear sum in \eqref{en:theta} is itself
$O(C_\sigma(\Omega+\mathcal B))$. A rotation input at a site $y$
uses the ordered pair $(x,y)$. For a common cell rotation first
split its derivative equally among its simplices. For a simplex input $T$ split its
coefficient equally over the original vertices $y$ of $C(T)$
and use
\[
 B_{xT}=B_{xy}+B_{yT}
        +O(|R_x-R_y|^2+|R_y-R_T|^2).
\]
This follows by multiplying the two relative rotations and
expanding about the identity. The quadratic errors are bounded
by \eqref{en:path}. In each range band the homogeneous coefficient
of $B_{xy}$ depends on $y-x$ in one chart. It is even in $y-x$,
since $-I$ preserves the lattice and acts trivially on skew
matrices by conjugation. The two ordered contributions cancel
since $B_{yx}=-B_{xy}$. For $B_{yT}$ the summed coefficient is a
fixed fraction of the sum over all centers and terms for $T$,
hence invariant under its stabilizer. For a regular simplex this
stabilizer contains the alternating group on its nine corners,
acting on the sum-zero subspace. For a cone of a cross polytope
it contains the alternating permutations of the eight facet
vertices in the signed coordinate axes of the cone. In both
cases the only invariant skew matrix is zero. Indeed the
off-diagonal entries in the permutation representation must be
equal by double transitivity, and in the simplex case one extends
by zero on the constant vector. These subgroups preserve $E_8$
since reflection in the perpendicular bisector of adjacent
corners is a root reflection followed by translation by an
integer multiple of that root. We use even products of these
affine reflections. The cancellations can be
performed in the full chart for each pair or simplex. A missing
counterpart in a band of scale $l$ forces the center within $Cl$
of a pin, or $l\ge cL$. The cost of all such omissions is at most
$C_\sigma\mathcal B$ by the range count. This proves
\begin{equation}\label{en:theta0}
          |\mathbb E_0[V_R(X)-V_0(X)]|
                         \le C_\sigma(\Omega+\mathcal B).
\end{equation}

\paragraph{An interpolation on one Euclidean space.}
After the changes of variables $\xi$ and $S\xi$ in the two
integrals, let $p_s$ be the centered log integral of
\[
 H_s(\xi)=(1-s)V_0(Q\xi)+sV_R(U\xi),\qquad
 g(\xi)=V_R(U\xi)-V_0(Q\xi),\qquad 0\le s\le1 .
\]
Both endpoints have Hessian between $c\sigma^{-2}I$ and $CI$
by \eqref{en:ell}, and so does the interpolation. The centered
variables have covariance at most $C_\sigma I$ and subgaussian
linear forms. Thus
\[
 p'_s=-\mathbb E_s g,\qquad
 p''_s=\min_q\operatorname{Var}_s(g-q\cdot\xi)
                 \le C_\sigma(\Omega+\mathcal B).
\]
Indeed choose $q=(U-Q)^*\mathbb E_s V'_0(Q\xi)$. Then
\begin{align*}
 \nabla g-q={}&(U-Q)^*(V'_0(Q\xi)-\mathbb E_s V'_0(Q\xi))\\
   &+U^*(V'_R(U\xi)-V'_R(Q\xi))
                  +U^*(V'_R(Q\xi)-V'_0(Q\xi)).
\end{align*}
The three terms have squared $L^2$ norm bounded by
$C_\sigma(\Omega+\mathcal B)$ by the covariance bound as in
\eqref{en:covf}, the ambient Hessian bound and
\eqref{en:pert}, respectively. Apply Brascamp--Lieb. The same
interpolation proves
\begin{equation}\label{en:stresspol}
 \|\mathbb E_1 V_R'(U\xi)-\mathbb E_0 V_0'(Q\xi)\|_2
                 \le C_\sigma\sqrt{\Omega+\mathcal B}.
\end{equation}
For the change of observable under the first law use the last
two estimates. The derivative of $\mathbb E_s V'_0(Q\xi)$ is a
covariance with the optimally detrended $g$, whose variance is
$p''_s$. Pair with any unit vector and use \eqref{en:covf}.
This proves \eqref{en:s}.

For the value comparison Taylor expansion at $s=0$, followed
by Taylor expansion in $U-Q$ in the argument of $V_R$, gives
\begin{align*}
 p_R(0)-p_0(0)
  &=-\log\det S-\mathbb E_0[V'_0(Q\xi):(U-Q)\xi]
                       +O(C_\sigma(\Omega+\mathcal B)).
\end{align*}
Here \eqref{en:theta0} handles the explicit rotation dependence
and \eqref{en:pert} allows the replacement of $V_R'$ by $V_0'$.
Centering and integration by parts give
$\mathbb E_0[Q^*V'_0(Q\xi)\xi^t]=I$. Consequently we can replace
$U-Q$ by $J$ and drop $-\log\det S$ at the cost of the same
error. Indeed $U-Q=J-U(S-I)$, the term with $Q(S-I)$ gives
$\operatorname{Tr}(S-I)$, and the one with $(U-Q)(S-I)$ costs
at most $C_\sigma\|U-Q\|_{\rm HS}\|S-I\|_{\rm HS}$ by
\eqref{en:covf} and the covariance bound on $\xi$. Use
\eqref{en:polrest}.

The remaining expression $\mathbb E_0[V'_0(Q\xi):J\xi]$ pairs
\eqref{en:mix} with $R_T^t R_i-I$ in each common chart.
The symmetric part of this difference is quadratic in its norm.
Replace the mixed moments by their homogeneous values at a cost
$C_\sigma\sqrt{\mathcal B\Omega}$ by the previous subsection.
For a cell $C$ use any common rotation $R_C$ from one of its
simplices. Split the skew part into the contributions of
$R_T^tR_C$ and $R_C^tR_i$ as in \eqref{en:theta}; the errors
are $O(C_\sigma\Omega)$. For each $T$ the sum of the homogeneous
skew coefficients over $i$ vanishes by the simplex or cone
stabilizer already used. For fixed $i$ the sum over $T\subset C$
vanishes by the cell stabilizer fixing $i$. In the simplex this
group acts by even permutations of the eight remaining vertices.
The differences from $i$ to these vertices form a basis, so
double transitivity again annihilates invariant alternating forms.
For a cross polytope it contains the changes of any two signs
among the seven axes other than the axis of $i$, obtained from
reflections with root normals. These sign changes annihilate
every skew coefficient. Cells meeting pins can be estimated
directly at a total cost $C_\sigma |P|$. This proves
$|p_R(0)-p_0(0)|\le C_\sigma(\Omega+\mathcal B)$.
Together with \eqref{en:flatp} it completes the proof of
Proposition~\ref{en:main}.

\subsection{The scalar calibration}\label{en:scalar}

Even in the homogeneous law we do not identify the stresses of
the two cell shapes individually. Only their action on a
compatible mean is needed. Let $k$ be the homogeneous
contraction per lattice site of $\bar S$ with the constant
matrix $I$. Thus
$k=N_0^{-1}\sum_T\bar S_T:I$ on a complete period with
$N_0$ sites, using the homogeneous limiting coefficients. If the
offset $a$ enters only through the shift of all reference
matrices by $aI$, this is $\psi'(a)$. Indeed \eqref{en:hess}
bounds the second derivatives per site by $C_\sigma$ and the
finite homogeneous pressures converge pointwise. The same
argument gives a Lipschitz derivative on the interval. The
identification for centered determinant terms is discussed below.

Let $G$ be the gradient of any compatible piecewise affine map
in the thermal coordinates, with the prescribed arithmetic
centers. Put $b=t+a>0$, $Z_T=R_T^tG_T-bI$, and let $R_T$ be
a nearest rotation to $G_T/b$ or the optimal common rotation of
its cell. We claim
\begin{equation}\label{en:cal}
 \left|\sum_T S_{R,T}:Z_T-\frac{k}{d}\sum_Tv_T
                    \operatorname{tr}Z_T\right|
       \le C_\sigma\big(\sqrt{\mathcal B}\,\|Z\|_2+
                                b^{-1}\|Z\|_2^2\big).
\end{equation}
Here site frames are chosen as in \eqref{en:omeg}, or the
action in physical variables is independent of those auxiliary
choices. By \eqref{en:s} and \eqref{en:omeg} it suffices to prove
the claim for $M_T=\bar S_T-(k/d)v_T I$. Each $M_T$ is symmetric
by the stabilizers used in \eqref{en:theta0}. On each original
cell $C$, choose a single fitted rotation $R_C$.
Replacing $Z_T$ by $R_C^tG_T-bI$ in the contraction with $M_T$
costs at most
\[
 C_\sigma\sum_{T\subset C}
       \big(b|R_T-R_C|^2+|R_T-R_C|\,|Z_T|\big)
      \le C_\sigma b^{-1}\sum_{T\subset C}|Z_T|^2 .
\]
For the last inequality use the same adjacent-simplex
estimate as in \eqref{en:omeg}, on one cell.

The resulting sum on $C$ is a linear functional of the vertex
displacements relative to the rotated reference cell. It is
invariant under the orientation-preserving lattice symmetries
fixing the cell setwise, acting on both the arguments and the
reference. For a simplex use the alternating group above. For
a cross polytope use even permutations and sign changes in
pairs about its center, generated by even products of the
affine reflections used in \eqref{en:theta0}. Each group is
transitive on the vertices, and the subgroup fixing one vertex
fixes only the radial line pointwise. Thus the coefficients
are radial and the functional is a scalar multiple of
\[
 \sum_{\{i,j\}\text{ edge of }C}
        (p_j-p_i)\cdot\big(R_C^t(Y_j-Y_i)-b(p_j-p_i)\big).
\]
Here $p_i$ are material coordinates and $Y_i$ the values of
the map in a common lift of the cell. The displayed functional
is invariant and nonzero on a dilation, which verifies the
proportionality. For each edge with complete star replace the
cell rotations in these expressions by a common rotation of
that star. The cost is again at most $C_\sigma b^{-1}\|Z\|^2$
in total, by the same symmetry of the rank-one matrix
$(p_j-p_i)\otimes(p_j-p_i)$ and bounded overlaps. The stars
at incomplete edges contribute at most $C_\sigma\sqrt{|P|}\|Z\|$
by the cell estimate, in addition to the quadratic cost.
The total coefficient of a complete edge is the same on all
edges since the direct lattice group is transitive on roots.
This last fact follows, for example, by successive root
reflections in the irreducible simply laced system $E_8$,
correcting the determinant by a reflection orthogonal to the
final root. The coefficient must vanish by testing a uniform
dilation on a full period, since $\sum_T v_T=N_0$ and $k$ was
chosen precisely to give zero contraction. This proves
\eqref{en:cal}.

\subsection{Subtracting the affine determinant term}\label{en:jet}

We spell out the centering convention when the regular energy
is obtained by adding a determinant and minimizing in an
auxiliary displacement. Let $U$ be the convex energy before
this minimization, including the term with determinant coefficient
$\lambda=\tau t^{2-d}$ in thermal units. For any array of
rotations use the affine function
\[
 J_R(G)=\lambda\sum_T v_T
          \big(b^d+b^{d-1}\operatorname{tr}(R_T^tG_T-bI)\big).
\]
Thus $J_R$ is the first Taylor polynomial of the determinant sum
at the independent base $bR$. In the centered comparison the
energy before minimization is
\begin{equation}\label{en:before}
       U_R(X)=(U-J_R)\big((R_T(bI+X_T))_T\big).
\end{equation}
For a common rotation on each original cell and the reading
\eqref{hx:det}, the determinant contribution on that cell is
$\lambda v_C(\det(bI+A_C(X))-b^d-b^{d-1}\operatorname{tr}A_C(X))$.
All its derivatives through order two grow at most polynomially in
$1+|X_T|$, uniformly in $t\ge1$, when $b/t$ stays bounded.

For exact minimization the centered action would be
\[
 V_R(X)=\inf_y\{U_R(X+D^Ry)+m\|y\|^2/2\},\qquad m=\sigma^{-2}.
\]
For the finite iteration one makes the subtraction in
\eqref{en:before} before taking the steps. On a full torus
with $R_T=I$, the gradient in $y$ of $J_R$ vanishes for all
inputs, by summation of the periodic gradients. Hence a scheme
using the minimizing equation with the same initialization
and residual correction before and after subtraction gives exactly
the unshifted value minus $J_R$. These identities concern fixed
auxiliary rules when varying $a$. If the physical regular action
is $\mathcal H$ before subtracting signed volume, then on the full
torus
\[
 V_0(Dv)=\mathcal H(bI+Dv)-\lambda N b^d.
\]
The contraction with the independent increment $I$ in this
formula differentiates the right hand side with respect to $a$
because the omitted affine term has derivative
$\lambda d N b^{d-1}$ in that direction. Thus the $k$ in
\eqref{en:cal} equals $\psi'(a)$ also in this convention.

On a pinned domain the affine term generally has a nonzero
derivative in the auxiliary displacement. The load identity
\eqref{le:shift} and Lemma~\ref{le:cancelgain} account for
this derivative in the variational comparison.

\section{Finite-size pressure with weak rotational curvature}
\label{wk:sec}

The estimates of Section~\ref{en:section} still apply with
polynomial losses when the curvature in the rotation directions
is small. Write $P$ for a polynomial bound in
$1+\sigma+\tau^{-1}$, allowed to change between uses. For a
homogeneous torus we need an absolute error in the log integral,
even as $\tau$ tends to zero. It suffices to improve the constants
at large averaging scales.

\begin{proposition}\label{wk:main}
In addition to the polynomial hypotheses of
Section~\ref{en:section}, assume that on full homogeneous
tori the ambient Hessian is bounded above by $CI$ with a
fixed constant. Assume also the lower bound \eqref{ex:lower}
in the common reference frame $R=I$, with the local sufficient
condition for membership in $\mathcal D$ given there. Both
bounds are required at arbitrary arrays of independent
simplex gradients, including the extensions used in
\eqref{en:rho}. Write $P_1$ for the polynomial in that
condition. If one works throughout in fixed axes on translation
quotients, only translation covariance of the list is needed.
In particular the result holds for any common shift from $bI$
to $bI+B$ for which the polynomial moment bounds and the
local criterion for strong curvature persist.
When $|B|\le t/(2P_1)$ one tests the fluctuations around the
shifted reference at tolerance $t/(2P_1)$ to meet the original
criterion at tolerance $t/P_1$. Then on
tori of bounded aspect ratio and systole comparable to $L$,
\[
   p_0(0)=N\psi-8\log L+O(1)
\]
with an absolute error once $L$ and $t$ exceed fixed polynomials
in $1+\sigma+\tau^{-1}$. The same conclusion without the
logarithmic term holds with the average pin of
Corollary~\ref{en:flat}.
\end{proposition}

The ambient hypotheses concern the convex action, including the
affine centering of the determinant in \eqref{le:shift}. The
affine term has zero Hessian. For the regular iteration these
estimates follow from \eqref{le:schur}--\eqref{le:ell},
\eqref{hx:strong} and the independent-input estimate of
Lemma~\ref{le:torque}, as explained after that lemma.
The Hessian errors of the corrections in Lemmas~\ref{ob:tiny}
and~\ref{sn:der} have operator norm $o(\min(m,\tau))$
by their row sums under the choices in
Section~\ref{pr:choices}. They leave both bounds in force
with adjusted fixed constants.

\subsection{Constant-coefficient tests}

Write $S=\operatorname{sym}D$. On a full regular torus
$\|Dw\|_2^2\le C\|Sw\|_2^2$ by periodic Korn. Indeed the
integral of the squared symmetric gradient of the interpolant
is half the integral of the squared gradient plus half the
integral of the squared divergence, by integration by parts
and periodic approximation in $H^1$. Use the bounds on simplex
volumes.

Consider any stage of the common-scale mass interpolation
in Section~\ref{en:section}, with $r\ge\sigma$. Put
$K_*v=(\sqrt{1-\lambda}K_rv,\sqrt\lambda K_{2r}v)$.
In the notation of that section the averaging rows use a
centrally symmetric lattice ball. In particular their unscaled
averages reproduce every affine field on a chart. At the
two endpoints one can omit the zero component of $K_*$. For
variations $v$ of the field and an auxiliary variable $y$ let
\[
           A(v,y)=(S(v+y),\sigma^{-1} y,K_*v).
\]
Write $q_T=1$ on $\mathcal D$ and $q_T=\tau$ elsewhere.
If $M$ is the Hessian of the site action including the mass,
\eqref{ex:lower} gives
\begin{equation}\label{wk:form}
 \langle v,Mv\rangle\ge c\inf_y
       \|\operatorname{diag}(q^{1/2},I,I) A(v,y)\|_2^2 .
\end{equation}
The weak part alone bounds the variance of each gradient
coordinate under every linear tilt by $P$ by Brascamp--Lieb.
Hence the centered gradients in the given law are subgaussian
at this scale. The local sufficient condition and a union
bound imply $\mathbb E q_T^{-1}\le C$ at each simplex, with
a fixed constant.

For a deterministic linear test $f$ on sites, choose
$z=(z_1,z_2,z_3)$ of least norm with
$A^*z=(f,0)$. Finite-dimensional duality gives
\[
 \|z\|_2^2
  =\sup_{v,y}\frac{|\langle f,v\rangle|^2}{\|A(v,y)\|_2^2}
  \le C\langle f,((\Delta+r^{-2}I)^{-1}+\sigma^2 I)f\rangle .
\]
The bound follows by the deterministic proof of \eqref{en:mass}
for the form $\inf_y\|A(v,y)\|^2$, using the periodic Korn
inequality. In particular the displayed constraint on $z$ is
solvable. By Cauchy--Schwarz in \eqref{wk:form},
\[
   \langle f,M^{-1}f\rangle
       \le C\left(\sum_T q_T^{-1}|z_{1,T}|^2
                               +\|z_2\|^2+\|z_3\|^2\right).
\]
Take the expectation with the same deterministic $z$.
Brascamp--Lieb now gives \eqref{en:cmass} with fixed constants.
The proof also works at zero mass on mean-zero fields with
$K_*$ omitted and $\Delta^{-1}$ taken on that subspace.
The moment bounds \eqref{en:mom} used below follow with fixed
constants for second moments. Higher fixed moments of linear
tests obey the same bounds in norm up to numerical factors
because their centered laws are log concave by Pr\'ekopa. The
one-dimensional bound follows by log concavity of either
tail and Chebyshev's inequality at twice the standard deviation.

Here is one consequence for a block $Q$ of side $l$ between
$\sigma$ and $C r$. For the orthogonal projection $P_Q$ onto
affine fields and a centered field $v$ we have
\begin{equation}\label{wk:project}
                    \mathbb E\|P_Qv\|_2^2\le C l^2 .
\end{equation}
Apply the positive mass version of \eqref{en:project} with
the covariance estimate just proved. The same estimate holds
for differences under any coupling.

\subsection{Localized comparison on two homogeneous tori}

We check the large-scale uniform version of \eqref{en:dec}.
We can restrict attention to the common mass interpolation
with $r$ above a sufficiently large polynomial threshold.
For $n$ larger than a polynomial in the parameters, polynomial
locality already gives the absolute estimate
$C(1+n)^{-30}$ by increasing that threshold on $n$. The
exponent $30$ will suffice in place of $40$. We therefore
suppose $n$ is at most a fixed polynomial, independent of $r$.
For bounded $n$ use the second moment estimates above.

Use the stationary coupling, $w$, cutoff and compressed
segment Hessian in the proof of Lemma~\ref{en:local}.
On the common set of simplices put $q_T=1$ when both
endpoint gradient fields have magnitude at most $t/P_1$
throughout the required $P_1$-neighborhood of $T$, and
$q_T=\tau$ otherwise, using half the tolerance for shifted
inputs. Use $\tau$ when the neighborhood leaves the chart.
These weights work simultaneously for every compression in
\eqref{en:rho}. Indeed a copied increment either agrees with
the second field or is zero, and the size test is convex.
The comparison therefore uses the same weights at all widths.
The segment form bounds a fixed multiple of the local restrictions of
\begin{equation}\label{wk:j}
 J^q_U(w)=\inf_y\left\{
   \sum_{T\subset U}\big(\tau|D_T(w+y)|^2+
                       q_T|S_T(w+y)|^2\big)
                 +\sigma^{-2}\sum_{i\in U}|y_i|^2\right\},
\end{equation}
where $S_Tg=\operatorname{sym}(D_Tg)$. The domain conventions
are those of \eqref{en:j}. The term $\tau|D_T(w+y)|^2$ in
\eqref{ex:lower} also pays for $\tau|S_T(w+y)|^2$ on the
exceptional simplices, up to a factor of two. Restrict the
trial $y$ in the infimum to $U$, keep only the internal terms
and then integrate this common lower bound along the segment. In particular
$\|Dw\|_{U^-}^2\le P J_U^q(w)$.

For any cube of side $l$ above a polynomial threshold with a
sufficiently enlarged common chart, the event
\begin{equation}\label{wk:good}
             l^{-8}\sum_{T\text{ in the double cube}}q_T^{-4}\le C
\end{equation}
has probability at least $1-Ce^{-cl^8}$. To prove it, count
the exceptions using the sum of the squared gradients of the
two fields in the triple cube. Each gradient of magnitude
above the testing threshold causes at most $P$ exceptions. If the sum is at most $P_2 l^8$, the
exceptional contribution to the left side of \eqref{wk:good}
is at most $C\tau^{-4}P P_1^2P_2/t^2$. The lower polynomial
threshold on $t$ makes this bounded. For $P_2$ sufficiently large polynomially, the
complement has the asserted probability by the sphere net
and linear tilt argument of Lemma~\ref{ex:reg}. This requires
no independence of the coupled fields.

On \eqref{wk:good}, applying \eqref{ex:korn} on the double
cube and then adding back the auxiliary variable gives
\begin{equation}\label{wk:block}
        \|(I-P_Q)w\|_{2,Q}^2\le C l^2 J_{3Q}^q(w) .
\end{equation}
Indeed $P_Q$ allows every rigid motion and
$\sigma^2\le l^2$. On the exceptional event the left side
in expectation with its indicator costs at most
$P l^8 e^{-cl^8/2}$ by Cauchy--Schwarz and the uniform
polynomial fourth moments of individual sites. The latter
follow by \eqref{en:cmass} or by the weaker polynomial
version, since the diagonal of $(\Delta+r^{-2}I)^{-1}$ is
bounded for full tori of size at least a fixed multiple of
$r$ by transience and the constant mode bound.

For $r\le s\le2r$, $h\le r$ above a polynomial threshold,
the stationary identity \eqref{en:stationary} and commutator
bound \eqref{en:comm} now give
\begin{align}
 \mathbb E J^q_{Q_s}(w)
 &\le Ch^{-2}\mathbb E\|w\|_{Q_{s+2h}}^2
  +P h^{-2}\mathbb E J^q_{Q_{s+4h}}(w)
                     +P r^8h^{-200}+C .\label{wk:first}
\end{align}
For clarity, the coefficient of $h^{-2}\|w\|^2$ in the
commutator uses only the fixed ambient upper bound. Terms
with $Dw$ cost $P h^{-2}J^q$ by the weak part. The force
error in \eqref{en:rho} is absorbed by that same weak part
and a polynomial times its squared norm. The mass force has
second moment per site at most $Cr^{-10}$, by
\eqref{en:mom}, so Young's inequality costs at most
$Ch^{-2}\mathbb E\|w\|^2+C h^2/r^2$ for it.
This proves \eqref{wk:first} with the stated constants.

Partition $Q_{s+2h}$ into boxes of side $l$ comparable to
$\eta h$, for a small fixed $\eta$. Rounding and a bounded
overlap of enlarged boxes do not affect the estimates.
By \eqref{wk:project}--\eqref{wk:block},
\[
 h^{-2}\mathbb E\|w\|_{Q_{s+2h}}^2
       \le C_\eta (r/h)^8+C\eta^2\mathbb E J^q_{Q_{s+4h}}(w)
\]
after increasing the polynomial threshold on $h$.
For the sum of local minima restrict a single trial in the
larger box and then minimize. In particular each error
$P l^8 e^{-cl^8/2}$ in the projection estimate costs a
bounded constant per small box. Choose $\eta$ small and the
threshold large to give coefficient at most $2^{-26}$ for
the next energy in \eqref{wk:first}. Iterate with
$h_j=r2^{-j}/20$ starting at $s=r$ and increasing $s$ by
$4h_j$ at each step. The additive terms are bounded by
$C_\eta(r/h_j)^8$, whose weighted sum converges. At the last
step the crude bound $P r^8$ contributes at most $P r^{-18}$.
Repeating the bound in a fixed enlargement and using
\eqref{wk:block} gives
\begin{equation}\label{wk:initial}
  \mathcal A_q(r)=
    \mathbb E\big[J^q_{Q_r}(w)+r^{-2}\|w\|_{Q_r}^2\big]\le C .
\end{equation}

We detail the mass lower bound in the next part of the
iteration, since it must also have a fixed constant. For
$h\ge Cr$ and $g=\chi w$, take the form before restriction
in \eqref{wk:j}, together with $\|K_*g\|^2$. At sites of
the support cover by cubes $Q$ of side $r$, and apply
\eqref{ex:korn} on enlarged cubes of side $C_2 r$ with
a sufficiently large numerical $C_2$. Use the event
\eqref{wk:good} there, with all enlargements inside the
copied part of the Hessian. At scale $a=r$ or $2r$, the
average $H_a$ in Section~\ref{en:section} reproduces affine
fields and has bounded local operator norm between these
boxes. Consequently for each successful cube
\[
 r^{-2}\|(I-H_a)(g+y)\|_{2,Q}^2
  \le C\sum_{T\text{ in the enlargement}}q_T|S_T(g+y)|^2 .
\]
This follows by subtracting the same fitted affine function
before and after averaging. Add back $y$ at cost controlled
by its mass, then sum with bounded overlap and the two
interpolation weights. On unsuccessful cubes retain instead
$r^{-2}\|g\|_{2,Q}^2$ as an error. Minimizing proves that
the full localized form and mass control $c r^{-2}\|g\|_2^2$
apart from this error. By \eqref{wk:good} its total expectation
is bounded by $P(nr)^8 e^{-cr^8}$. The constants are uniform
for the stated polynomial range of $n$.

Define $\mathcal A_q(s)$ as in \eqref{wk:initial} keeping
the coefficient $r^{-2}$ fixed. The large-scale part of
Lemma~\ref{en:local}, using this mass bound, gives
\[
 \mathcal A_q(s)\le C(r/h)^2\mathcal A_q(s+4h)
              +P(s+h)^8 h^{-200}+P(nr)^8 e^{-cr^8}.
\]
Indeed the coefficient $P h^{-2}$ multiplying the larger
energy is absorbed by $C(r/h)^2$ when $r^2\ge P$.
The terminal bound is $C n^8$ by a cover and
\eqref{wk:initial}. For the gluing of minimizing corrections
in this cover, the weighted terms in \eqref{wk:j} obey
the same Jensen bound as the unweighted terms. The error
from differentiating the partition is dominated by the
unweighted $Cr^{-2}\sum\|y_j\|^2$ and hence by the mass.
Use $h=nr/(200\log(2+n))$ for $n$ above an absolute constant.
As in Lemma~\ref{en:local}, at least $c\log(2+n)$ steps fit
and the coefficient is at most $n^{-1}$ for large $n$. The
product is then at most $\exp(-c(\log n)^2)$, which absorbs
the terminal bound even after multiplication by $n^{100}$. The
last error is smaller than $n^{-120}$ by the preliminary
polynomial upper bound on $n$ and the lower bound on $r$.
The middle error is also bounded by $C n^{-120}$. This gives
$\mathcal A_q(s)\le C n^{-100}$ at the starting box of side
a fixed multiple of $r$, increasing the constant for bounded
$n$. Cauchy--Schwarz for \eqref{en:g} now gives the desired
absolute bound $C(1+n)^{-30}$.

\begin{proof}[Proof of Proposition~\ref{wk:main}]
In the proof of Corollary~\ref{en:flat} use this locality
estimate at all scales above the polynomial threshold. The
sum there is bounded by $C\sum_{r\le L}(L/r)^{8-30}$ over
dyadic scales. Smaller scales contribute a polynomial times
a negative power of $L$. The final mass estimate on the
mean-zero space uses the zero-mass covariance above, and
the constant mode integral is unchanged. Thus the error
is bounded independently of $\sigma,\tau$ for sufficiently
large polynomial $L$, as asserted.
\end{proof}

\section{Dependence of the pressure errors on the weak curvature}
\label{un:sec}

The cost per pin must be fixed before the weak curvature
$\tau$ is chosen. We write $P_*$ for a polynomial bound in
$1+\sigma+\tau^{-1}$ and $C_\sigma$ for one in $1+\sigma$
alone. We take $t$ above a sufficiently large polynomial in
$1+\sigma+\tau^{-1}$. Our aim is to confine all losses involving
$\tau^{-1}$ to the variation of the frames at free sites.

Suppose that the hypotheses of Section~\ref{en:section} hold with
the polynomial losses $P_*$. Make the following additional
assumptions, in the material axes of each simplex.
\begin{enumerate}
\item At independent inputs the Hessian satisfies
\begin{equation}\label{un:q}
 V_R''(X)[Y,Y]\ge
     C_\sigma^{-1}\left(\tau\|Y\|^2+
             \sum_T q_T(X)|\operatorname{sym}Y_T|^2\right)
\end{equation}
and the same holds for $V_0$. We can take $q_T=1$ when all
increments in a neighborhood of radius $P_*$ are bounded by
$t/P_*$, and $q_T=\tau$ otherwise. Use $0<\tau\le1$. Here the
criterion applies also near the pins with the available inputs.
In the Schur bound of \eqref{ex:lower} one can obtain
\eqref{un:q} by writing $Y=(Y+Dz)-Dz$, using $\|Dz\|\le C\|z\|$
and multiplying by a fixed small multiple of $m=\sigma^{-2}$.
A moved rotation within $c\sqrt\tau$ of the prescribed one is
allowed, by taking $c$ small and spending part of the weak
quadratic bound.
\item The ambient upper bound and absolute second row moments
are bounded by $C_\sigma$. The local moment bounds hold with this
constant when each input entry has moments of the required
fixed orders bounded by $C_\sigma$. With input moment bounds
$P_*$ we allow the corresponding losses $P_*$. These hypotheses
involve the recentered action, as in \eqref{en:before}.
\end{enumerate}
Put $\Omega_f=\sum_{T,i\in C(T),\, i\text{ free}}
|R_T^tR_i-P_{Ti}|^2$, omitting all pinned incidences.
If site frames are used as parameters of local terms, choose
them consistently in regular charts or charge their discrepancies
at the pins as in Section~\ref{en:section}.

\begin{proposition}\label{un:main}
Under these assumptions \eqref{en:p} and \eqref{en:s} hold
with right hand side
\begin{equation}\label{un:cost}
                       C_\sigma\mathcal B+P_* \Omega_f.
\end{equation}
Consequently, when the cell rotations are fitted to the compatible
mean and the free site frames are fitted on the full stars as
in \eqref{en:omeg}, $\Omega_f$ in this expression may be replaced by
$Cb^{-2}\sum_T|G_T-bR_T|^2$ without a term proportional to the
number of pins.
\end{proposition}

\begin{proof}
We use three facts. The flat material gradient satisfies Korn's
inequality even with holonomy. In comparing two material laws,
a weighted bound on the symmetric gradient suffices for the
first moments used in the frame comparison. Finally one can
change the explicit angular arguments before changing the linear
gradient operator.

\paragraph{The material covariance.}
Write $D=D^0$ and $S=\operatorname{sym}D$. Then
$\|Dw\|\le C\|Sw\|$. Indeed the difference
$(\operatorname{tr}Dw)^2-\operatorname{tr}((Dw)^2)$ integrates
to zero with the simplex volume weights. Its integral is the
flux of $(\operatorname{div}w)w-(Dw)w$ for affine $w$ on a
simplex. On a facet this flux only uses the common trace and
the tangential derivatives, since the normal derivative terms
cancel. The fluxes cancel across free facets, also after a
simultaneous orthogonal change of axes in domain and target.
On the boundary the trace vanishes. This gives the usual
identity for the integral of $|\operatorname{sym}Dw|^2$, and
all simplex volumes are between fixed positive constants.

Consider any of the averaging stages of
Section~\ref{en:section}. At a given centered law the weak
lower bound under every tilt implies a subgaussian bound of
scale $P_*$ for all gradient entries. Thus for any fixed
$k,M>0$ needed below
\begin{equation}\label{un:rare}
     \sup_T \mathbb E q_T^{-k}\le 2,\qquad
     \sup_T \mathbb P(q_T<1)\le (1+\sigma+\tau^{-1})^{-M}.
\end{equation}
Indeed there are at most $P_*$ entries in the test, each with
failure probability at most $C\exp(-t^2/P_*)$. Increase the
polynomial lower bound on $t$ after fixing $k,M$. The same
bounds hold for the minimum weight from both fields of a
coupling by a union bound. The duality argument of
Section~\ref{wk:sec} now gives
\begin{equation}\label{un:cov}
       \operatorname{Cov}(v)\le C_\sigma(\Delta+B)^{-1}
\end{equation}
for arbitrary pins and adaptive averages. Explicitly, for a
linear form $f$ choose the minimum norm solution of
$S^*z_1+B^{1/2}z_2=f$ on the integration space. Then
$\|z\|^2\le C\langle f,(\Delta+B)^{-1}f\rangle$ by Korn.
Weighted Cauchy--Schwarz with \eqref{un:q}, the
Brascamp--Lieb inequality and \eqref{un:rare} prove
\eqref{un:cov}. More precisely, in the mass removal we can
keep coefficient one on $B$. For each solution the same
argument bounds the variance by
$C_\sigma\|z_1\|^2+\|z_2\|^2$, since the mass is deterministic.
Minimizing this weighted expression gives
$(C_\sigma^{-1}S^*S+B)^{-1}$ as a covariance bound, hence
$(c_\sigma\Delta+B)^{-1}$ by Korn, with $c_\sigma^{-1}$
polynomial in $1+\sigma$. In the initial interpolation use the identity
mass and drop the other nonnegative terms. Linear forms have
all fixed moments bounded in norm by constant multiples of
their standard deviation, by one-dimensional log concavity and
centering. Indeed Chebyshev at twice the standard deviation
and log concavity of either survival function give an
exponential tail. These bounds apply also to the intermediate
gradient inputs in local comparisons, by the triangle inequality.
In particular \eqref{en:mom} holds with $C_{\sigma,p}$,
and the final mass argument \eqref{en:treecost} is unchanged
by \eqref{un:cov}.

Normalize the covariance on the integration space and apply
the dimension-free Poincar\'e inequality for log-concave measures
\cite[Theorem 1.1]{st:BKL}, also proved in \cite{st:SZ}.
Transforming back and using \eqref{un:cov} gives
\begin{equation}\label{un:kls}
       \operatorname{Var}(f(v))
       \le C_\sigma\mathbb E\langle\nabla f,(\Delta+B)^{-1}
                                             \nabla f\rangle .
\end{equation}
Thus \eqref{en:covf} holds with the stated $C_\sigma$, as do
the corresponding $L^4$ norm estimates for centered linear
combinations of the force entries. For the latter apply
\eqref{un:kls} once more to the square and use the deterministic
ambient Hessian bound.

\paragraph{Local comparisons in the material law.}
We verify \eqref{en:dec} with exponent $30$ and constants
$C_\sigma$. We will also need, in the massless comparison, the
following substitute for \eqref{en:small}. In a coupling on
a sufficiently large common chart around $Q_r$, write
$w=v-v'$ and let $b_0$ be its average on $Q_{2r}$. For a
cutoff $\eta$ equal to one on $Q_r$ and supported in $Q_{1.9r}$
with Lipschitz constant $C/r$ we have
\begin{align}
  \mathbb E\sum_{T\subset Q_{2r}} q_T|\operatorname{sym}D_Tw|^2
       +r^{-2}\mathbb E\sum_{Q_{2r}}|w-b_0|^2
                      &\le C_\sigma, \label{un:weighted}\\
  \sum_T\|D_T(\eta(w-b_0))\|_{L^{4/3}}^2
                      &\le C_\sigma. \label{un:mixed}
\end{align}
For bounded $r$ both estimates follow directly from
\eqref{un:cov}. Otherwise every cell reading the cutoff lies
in $Q_{2r}$. Use weight one if all inputs to the first field's
local test pass and the second field passes on the part of that
test in the common chart. Use $\tau$ otherwise. In particular
these weights are fixed for the entire iteration. Outside each
copied box the second array is set to zero, so the same tests
suffice along every comparison segment, even when the test
radius exceeds the chart size. The union bound in \eqref{un:rare}
continues to apply.

Here are details explaining the uniformity in $\tau$.
For the massive comparison only $n$ up to a sufficiently large
polynomial in $1+\sigma+\tau^{-1}$ needs consideration. For
larger $n$, use \eqref{en:dec} with constant $P_*$ and exponent
$40$. For the massless assertion the box enlargement factor is
fixed. If $r$ is also bounded by a prescribed polynomial in these
parameters, use the stationary identity of Lemma~\ref{en:local}
under the full law. On the event that all the relevant weights
in the cutoff are one we gain a stronger lower bound. On a
compactly supported test $g=\chi f$ the lower bound in
\eqref{un:q} then controls $C_\sigma^{-1}\|Dg\|^2$ by the
flat Korn identity. This is applied to the compressed Hessian by
using the full test extended by zero. In taking expectations one
can use the same coercivity on the entire probability space at
the cost of the error
\[
 C_\sigma\mathbb E\big[\|Dg\|^2\mathbf1_{\{\text{some test fails}\}}\big].
\]
The number of sites in the cutoff and their fourth moments
are polynomially bounded, by \eqref{un:cov} and the site estimates
with mass or with the mean subtracted. Cauchy--Schwarz and
\eqref{un:rare} therefore make this error smaller than any
prescribed inverse polynomial. Choose that power to cover
the volume factors and the desired $n^{-30}$ bound. The proof
of \eqref{en:first} and its iteration now use
$\sum |Dw|^2$ in place of $J$ and only constants $C_\sigma$.
In particular the residual can be paired directly by Young's
inequality against the full gradient of the cutoff, whose
expected square is now controlled up to the same small error.
For positive masses use the deterministic estimate
$r^{-2}\|g\|^2\le C(\|Dg\|^2+\langle g,Bg\rangle)$ in the
second iteration. This proves the small-scale assertions,
including \eqref{un:weighted}. The polynomial limits on $n$ and $r$
in this argument are set before choosing the accuracy in
\eqref{un:rare}.

For $r$ above a sufficiently large polynomial, use the proof
of Section~\ref{wk:sec} in the common chart. We describe the
modifications that allow pins, a polynomial loss in $\sigma$
alone, and the massless comparison. For a cutoff equal to one on $Q_s$, the expected form controls
\[
 E_s(w)=\mathbb E\sum_{T\subset Q_s}
        \left(\tau|D_Tw|^2+q_T|\operatorname{sym}D_Tw|^2\right)
\]
with factor $C_\sigma^{-1}$. For positive masses \eqref{un:cov} and the deterministic
adaptive mass bound imply the positive mass hypothesis of
\eqref{en:project} with $C_0=C_\sigma$. For the massless
comparison use the other version with
$A_r v=\sum\chi_i^2 v_i/\sum\chi_i^2$. Thus on a small box
of side $l$ the affine projection of $f$ has expected squared
norm at most $C_\sigma l^2$ even on a punctured domain.
For the orthogonal complement use \eqref{wk:good} and
\eqref{wk:block} with no auxiliary variable. The bound for the
exceptional probability only uses the rough tilt covariance of
the gradient in the common chart and holds above the same type
of polynomial threshold. The error from the exceptional boxes
is bounded by $P_* r^8 e^{-cl^8}$ in the small-scale iteration
at side $l$. In the massless case the required site fourth
moments for this estimate follow from
Lemma~\ref{en:transience} and \eqref{un:cov}. In the massive
case use the averaging estimate for the last mean on a box of
side $r$, and telescope from that scale to a single site.

It follows from \eqref{en:comm}, just as in \eqref{wk:first},
for $r\le s\le 2r$, that
\[
 E_s(w)\le C_{\sigma,\eta}(r/h)^8+
   (C_\sigma\eta^2+P_*h^{-2}) E_{s+4h}(w)
\]
at the widths $h\le r/20$ above a sufficiently large
polynomial threshold. Here $l$ is comparable to $\eta h$.
In particular the term $P_*r^8h^{-200}$ and the exceptional
error are absorbed by the first term. In the commutator, converting $\|Dw\|^2$ to weighted energy
introduces $\tau^{-1}$ only in $P_* h^{-2}$. The term
involving $\|f\|^2$ keeps a coefficient $C_\sigma$ by the
upper Hessian bound. For the residual use the weak bound
and add $P_*\mathbb E\|\rho\|^2$ to the error. Choose $\eta^{-1}$ polynomial
in $1+\sigma$ and then the lower cutoff on $h$ so that the
coefficient of $E_{s+4h}$ is at most $2^{-26}$. Iterating
as in \eqref{wk:initial} and increasing the polynomial lower
threshold on $r$ absorbs the terminal cost. Repeat on a fixed enlargement to cover $Q_{2r}$.
The projection estimate and the complement bound at scale
comparable to $r$ now give \eqref{un:weighted}, since $b_0$
minimizes the squared error over all constants.
For positive masses the remaining large-scale iteration uses
the reproduction of affine fields by the common averaging
rows on the support, exactly as in Section~\ref{wk:sec}.
The resulting inequality for
$\mathcal A(s)=E_s(w)+r^{-2}\mathbb E\|w\|^2_{Q_s}$ is
\[
 \mathcal A(s)\le C_\sigma(r/h)^2\mathcal A(s+4h)
      +P_*(s+h)^8h^{-200}+P_*(nr)^8e^{-cr^8}.
\]
Only the common chart is involved. Its terminal bound is
$C_\sigma n^8$ by covering. Use the same widths as in
Lemma~\ref{en:local}. The coefficient is at most $n^{-1}$
for $n$ above a polynomial in $1+\sigma$ alone. Smaller $n$
use the moment bound directly. The error terms are at most
$C_\sigma n^{-120}$ after increasing the polynomial lower
threshold on $r$, since $n$ is within the fixed polynomial
range specified above. This proves \eqref{en:dec} in the
required form. Hence \eqref{en:flatp} is uniform in $\tau$.

\paragraph{Passing to the mixed norm.}
Put $f=\eta(w-b_0)$ and extend by zero in the common lattice.
The product estimate and \eqref{un:weighted} give
$\mathbb E\sum q_T|\operatorname{sym}D_T f|^2\le C_\sigma$.
By H\"older with $\mathbb E q_T^{-2}\le 2$ we get
\[
      \sum_T\|\operatorname{sym}D_T f\|_{L^{4/3}}^2\le C_\sigma.
\]
For the continuous piecewise affine interpolant on
$\mathbb R^8$, each entry of the gradient is a sum of second
order Riesz transforms of the entries of the symmetric
gradient. In fact for $e_{ij}=(\partial_i f_j+\partial_j f_i)/2$,
$\Delta_{\mathbb R^8} f_i=2\partial_j e_{ij}
-\partial_i\operatorname{tr}e$ with summation on $j$.
These transforms are bounded on
$L^2(\mathbb R^8;L^{4/3}(\mathbb P))$.
To see this first work with the dual space $L^4(\mathbb P)$.
The ordinary scalar $L^4$ bound and Fubini give strong type
$(4,4)$ in space. The Calder\'on--Zygmund
decomposition of the pointwise $L^4(\mathbb P)$ norm gives
weak type $(1,1)$ in space. Indeed on each bad cube subtract
its vector average, and use the integrable kernel difference
outside its tripling to bound the integral of the norm there
by the $L^1$ mass on the cube. The good part has norm at most
a fixed multiple of the level and uses the strong $(4,4)$
bound. Interpolating these distribution bounds gives strong
type $(2,2)$, and duality gives the asserted estimate. These
are the scalar kernel estimates and decomposition of
\cite{un:Stein}. One may first use simple functions and
then pass by density. Since the simplex volumes are bounded
above and below this proves \eqref{un:mixed}.

We check the three local comparisons preceding
\eqref{en:rotlocal}. For the gradient and the explicit angle
derivatives, integrate their first variation on the segment
of the two sets of inputs. Terms reading beyond the enlarged
box use their weighted tails as before. For common terms
use \eqref{un:mixed} and the $L^4$ bounds on their derivatives.
For a product with $v_i$ in \eqref{en:mix}, use the $L^8$
bounds on the derivative and on $v_i$ instead. The row and
column summations are unchanged. This proves the required
bounds on the expectations, without requiring the stronger
estimate \eqref{en:gradcouple} for the second moment.

For the remaining term $w_i f_i$ of \eqref{en:mix}, subtract
$b_0$ at cost controlled by \eqref{un:kls}. Test by $h$ as
in the proof of that comparison. Let $D_{\rm D}$ be the
Dirichlet gradient on the enlarged box and put
$M=D_{\rm D}\Delta_{\rm D}^{-1}$. The pairing with $w-b_0$
equals the pairing of $D_{\rm D}(\eta(w-b_0))$ with
$M(h(f-\mathbb E f))$. For each output $a$ the fourth moment
bound following \eqref{un:kls} gives
\[
 \|(M(h(f-\mathbb E f)))_a\|_{L^4}^2
        \le C_\sigma\sum_i |M_{ai}|^2 |h_i|^2 .
\]
The column norms of $M$ are bounded because
$M^*M=\Delta_{\rm D}^{-1}$ has bounded diagonal. H\"older and
\eqref{un:mixed} thus give $C_\sigma\|h\|_2$ for the pairing.
This establishes all the local comparisons with $C_\sigma$.

\paragraph{Separating the two perturbations.}
Use the polar notation of \eqref{en:polar}. That equation
and \eqref{en:polrest} hold with $\Omega_f$ in place of
$\Omega$ since pinned variables vanish. On a full torus a
temporary pin only removes some incidences from this bound.
First interpolate $V_0(Q\xi)$ to $V_R(Q\xi)$, keeping $Q$
fixed. The lower bound \eqref{un:q} still applies to each
intermediate potential, with the smaller of the two weights
and the same local size criterion. Consequently in the $\xi$
coordinates all these centered laws have covariance and
Poincar\'e constant bounded by $C_\sigma$ by the material
argument. This is the reason to change the explicit rotation
arguments first. Now \eqref{en:pert} holds with $C_\sigma$
and $\Omega_f+|P|$ in place of $\Omega$. The same is true of
\eqref{en:theta0}. Applying the centered interpolation with
$U=Q$ gives a cost $C_\sigma(\Omega_f+\mathcal B)$ in value
and in squared force discrepancy, by \eqref{un:kls}. In
particular writing $\mathbb E_\theta$ for expectation at
$V_R(Q\xi)$, we have
\begin{equation}\label{un:comparison}
 \|\mathbb E_\theta V'_R(Q\xi)-\mathbb E_0 V'_0(Q\xi)\|_2^2
              \le C_\sigma(\Omega_f+\mathcal B).
\end{equation}

Next change from $Q$ to $U$ with $V_R$ fixed. The weak bound
suffices in this step, since $\|U-Q\|_{\rm HS}^2\le C\Omega_f$.
The proof of \eqref{en:stresspol} gives an additional stress
difference of squared norm at most $P_*\Omega_f$, and the
pressure change including the log Jacobian equals
\[
 -\mathbb E_\theta[V'_R(Q\xi):J\xi]+O(P_*\Omega_f).
\]
To use the cancellation following \eqref{en:stresspol} it
remains to replace this expectation by the one with $V'_0$
in the original material law. At fixed law the change of the
observable costs $C_\sigma(\Omega_f+\mathcal B)$ by
\eqref{en:pert} and \eqref{en:polar}. In changing the law
keep the observable $V'_0(Q\xi):J\xi$. We may first subtract
any constant vector from $V'_0$ since all the laws have mean
zero. At each interpolation parameter subtract its current
expectation. The resulting observable has variance at most
$C_\sigma\Omega_f$ by \eqref{un:kls}. Indeed its gradient
consists of the centered force multiplied by $J^*$ and a
term bounded by $C_\sigma|J\xi|$. Both have expected squared
norm at most $C_\sigma\|J\|_{\rm HS}^2$ by the material
covariance bounds. The derivative in the interpolation is a
covariance with the optimally detrended energy difference,
whose variance is at most $C_\sigma(\Omega_f+\mathcal B)$
by the first step. Cauchy--Schwarz and integration give a cost
$C_\sigma(\Omega_f+\mathcal B)$. The cancellation
in the material law now costs at most
$C_\sigma(\Omega_f+\mathcal B)$ by the uniform local comparisons.
This proves \eqref{un:cost}. In \eqref{en:omeg} only full
stars at free vertices are used to estimate $\Omega_f$,
as claimed.
\end{proof}

The last interpolation also gives the following useful
exception estimate. With a choice of site rotations at the
free stars as in \eqref{en:omeg}, all but at most $P_*\Omega_f$
of the stress entries differ from the mean forces of the
explicitly rotated material law by at most one. The latter
forces are bounded by $C_\sigma$ everywhere by the local
moment hypothesis and \eqref{un:cov}. Moreover, for any fixed
finite list of required moments of the individual fluctuation
gradients, these too are bounded by $C_\sigma$ off at most
$P_*\Omega_f$ simplices. To see this, write
$T_0=\operatorname{sym}Q$, so that $T_0^*T_0\ge cI$ by
the material Korn inequality. For a linear test $l$ on $\xi$
in the $U$ coordinates choose $z=T_0(T_0^*T_0)^{-1}l$.
Then
\[
 l=(\operatorname{sym}U)^*z+
                       (\operatorname{sym}(Q-U))^*z .
\]
Apply weighted duality with \eqref{un:q} to the first part and
the weak lower bound to the second. The expected inverse
weights obey \eqref{un:rare} by the rough polynomial tilt
bound. Hence
\[
 \operatorname{Cov}(\xi)\le C_\sigma I+P_* A^* A,
 \qquad
 A=(\operatorname{sym}(Q-U))^* T_0(T_0^*T_0)^{-1},\qquad
 \|A\|_{\rm HS}^2\le C\Omega_f .
\]
Apply $U$ on the two sides and count diagonal entries of the
last term greater than one. The claimed moments follow by log
concavity of the linear images. For local tests of a fixed
polynomial range enlarge this exceptional set accordingly.
All these exceptional counts are multiples of $\Omega_f$.

\paragraph{Other local observables.}
\begin{corollary}\label{un:local}
Let $G_R(X)$ be an array with boundedly many entries per site or
simplex, expressed in the local axes and covariant under chart
changes. Use $G_0$ for the material version. Require the same
local term hypotheses and weighted moment bounds as for $V_R$
in this section through order one, including the bounds for the
lists at pins. Let $\bar G$ denote the homogeneous limiting mean.
Then
\begin{equation}\label{un:G}
 \big\|\mathbb E G_R(D^R v)-\bar G\big\|_2^2
                  \le C_\sigma\mathcal B+P_*\Omega_f .
\end{equation}
In particular if the output is a vector per site transforming
by the direct site symmetries, then $\bar G=0$.
\end{corollary}
\begin{proof}
At flat material inputs, \eqref{un:mixed} and the $L^4$ bounds
on the first derivatives give the same comparison as for the
mean forces on each box. Averaging over translates on two large
homogeneous tori gives convergence, exactly as for those forces.
Taking the limit and summing over the cover costs
$C_\sigma\mathcal B$ in squared norm.
For the explicit change $G_0(Q\xi)$ to $G_R(Q\xi)$ at fixed
law integrate the angle derivatives, as in \eqref{en:pert}.
The sum of squares is at most $C_\sigma(\Omega_f+\mathcal B)$.
At fixed observable consider the change of law in that same
first interpolation. For every unit linear combination of
the entries its variance is at most $C_\sigma$. Indeed apply
\eqref{un:kls}, using that the matrix of $L^2$ norms of its
individual input derivatives has row and column sums bounded
by $C_\sigma$ before forming the linear combination. The variance
of the optimally detrended change of energy was bounded above
by $C_\sigma(\Omega_f+\mathcal B)$. Cauchy--Schwarz and duality
thus give the same estimate in squared norm for this change.

For the second interpolation from $Q$ to $U$ these variance
bounds become $P_*$ and $P_*\Omega_f$, respectively, by the weak
Brascamp--Lieb inequality and \eqref{en:polrest}. The direct change
of arguments uses Cauchy--Schwarz on each term, then the same
row and column bounds with $P_*$. The sum of squares of the
$L^2$ norms of the changes in arguments is at most
$P_*\|U-Q\|_{\rm HS}^2\le P_*\Omega_f$. This proves \eqref{un:G}.
At a site the symmetry $-I_d$ acts by negation on a vector,
so its homogeneous mean is zero.
\end{proof}

\guide{Response and calibration of the lattice}

\section{A response estimate for the extended contact energy}
\label{re:section}

We estimate the change in the displacement across a single
bond when all observed positions vary. The dual problem applies
opposite forces to the endpoints of that bond. The key estimate
is that the energy of this response decreases by a fixed fraction
across each successive annulus, with faster decay beyond the
mass scale $\sigma$.

Use the torus $E_8/nE_8$ and the notation of
Section~\ref{st:sec}. Put $m=\sigma^{-2}$, $\sigma\ge1$,
$D$ equal to the full vector edge difference, $\Delta=D^*D$, and
$M=\Delta+mI$. We use this $M$ also in the change of variables
$x=M^{1/2}u$. This change from Section~\ref{st:sec} is permissible
by the comparison of the two difference forms there. In particular
$\mu$, the centered law in $x$ coordinates, has a bounded
Poincar\'e constant. Write $A=-P_m''(s)$ at any offsets
$s\in[a,b]^E$ for a fixed interval $0<a<b<\infty$. In this
section we use $\alpha,V$ for diagonal edge matrices satisfying
\[
  |\alpha_e|+V_e\le C_0,\qquad V_e\ge0,\qquad
                          V_e+\alpha_e^2\ge c_0>0 .
\]
The statement uses
\[
       K=B^*(\alpha A\alpha+V)B,\qquad
       S=\Delta(I+\sigma^2\Delta)^{-1}.
\]
For instance take $F=-P_m$ and form
\[
 F_0(h)=F((k(h_e))_e)+\sum_e W_0(h_e).
\]
At $s_e=k(h_e)\in[a,b]$ the Hessian of $F_0$ is $\alpha A\alpha+V$
with $\alpha_e=k'(h_e)$ and
$V_e=W_0''(h_e)+k''(h_e)\partial_e F(s)$.
The proposition applies whenever these entries obey the displayed
bounds.

\begin{proposition}\label{re:prop}
Fix an edge $ij$ and a unit vector $\xi$. Let $d$ be the pair of
opposite forces defined by $d\cdot v=\xi\cdot(v_j-v_i)$.
For all sufficiently large periodic sides $n$,
\begin{equation}\label{re:response}
 \|S^{-1/2}m(K+mI)^{-1}d\|_2\le C\sigma^{-\delta}.
\end{equation}
The threshold on $n$ and constants $\delta>0$, $C$ depend
only on $a,b,c_0,C_0$, uniformly in $\sigma$. We take
$S^{-1/2}$ on the complement of translations.
Consequently for a $C^2$ energy $U$ on displacements whose Hessians
have the form $K$, the minimizer $v(Y)$ of $U(v)+m|v-Y|^2/2$ satisfies
\[
  |d\cdot(v(Y)-v(Y'))|
        \le C\sigma^{-\delta}\|S^{1/2}(Y-Y')\|_2 .
\]
\end{proposition}

The last assertion follows by differentiating the stationarity
equation, using the derivative $m(K+mI)^{-1}$ at the minimizing
argument, and integrating along a segment. The translation part
of the input produces just the same constant shift of the
minimizer. For the first assertion we use a local representation
of $q^tAq$. It introduces an auxiliary field on configuration space
with a prescribed trace on each facet. Cutting off the lattice
displacement also changes these trace data. We will construct a
test field satisfying the new traces and control the cost of the
correction.

\subsection{An exact quadratic form with trace constraints}

Use $\partial$ for the gradient in $x$. For a field $W$ in physical
vertex coordinates put
\[
 \mathcal E(W)=\mathbb E\big[
    \|\partial D W\|^2+m\|\partial W\|^2+m|W|^2\big] ,
\]
with the Euclidean or Hilbert--Schmidt norm throughout. Denote its
polarization by $\mathcal E(W,H)$. The hard version of
\eqref{st:second} is
\begin{equation}\label{re:hard}
 q^tAq=\min\{\mathcal E(W):\mathbb EW=0,\ 
                      B_eW=q_e\text{ on }F_e\text{ for all }e\}.
\end{equation}
Here equality on a face means equality of Sobolev traces.
We work with $n$ large enough for Lemma~\ref{st:trace} with
the fixed accuracy selected in the proof of Theorem~\ref{st:main}.
The lower bound by this minimum follows from
\eqref{st:boundary}--\eqref{st:limit}, with $Z=M^{1/2}W$. For clarity, apply the soft covariance identity
\eqref{st:HS} directly in the new coordinates. In
\eqref{st:form} one now uses $L_e=B_eM^{-1/2}$ and $H=mM^{-1}$
for the present $M$. The square completion proving
\eqref{st:second} uses only the chain rule with these matrices,
independently of the normalization in \eqref{st:decomp}.
In particular the gradient cost is
$\|\partial(M^{1/2}W)\|^2=\|\partial D W\|^2+
m\|\partial W\|^2$, while the potential cost becomes $m|W|^2$.
For fixed $m>0$ the square root of the energy is equivalent to the norm on weighted
$W^{1,2}$. The trace conditions are closed by local trace
continuity on compact portions of the open facets. Nonemptiness
follows from the lift constructed next.

The endpoint fields in the upper stiffness proof of
Section~\ref{st:sec} have hard limits. In that construction,
before centering omit the cutoff $\theta(d/\rho)$ and set the
field to zero when the scalar $d=\max(d_i^e,d_j^e)$ vanishes. Center using $d_i/\mathbb E_\mu d_i$.
Write $Y^e$ for the resulting field in displacement coordinates.
It has mean zero, is supported at the endpoints, and satisfies
$B_fY^e=\mathbf1_{\{f=e\}}$ on $F_f$. These identities follow
from the formulas at points of a facet away from the other
hyperplanes. For $2<p<3$ we have
\begin{equation}\label{re:lift}
 |Y^e|\le C,\qquad \|\partial Y^e\|_{L^p(\mu)}\le C_p .
\end{equation}
Indeed, in a dyadic band $v\le d<2v\le1/2$ the uncentered field
and its derivatives are supported on $g_e\le2v$. There must
also be a different gap at most $2v$ at each endpoint.
The joint density bound before \eqref{st:path} gives probability
$O(v^3)$, whereas the derivative costs $O(1/v)$. This proves
convergence in $W^{1,p}(\mu)$ on removing the cutoff and gives
\eqref{re:lift}. For the soft fields the same estimates from
\eqref{st:triple} give uniform integrability of squared derivatives.
The soft and hard formulas agree in the limit almost everywhere
in the interior, and the probability of the exterior tends
to zero. Thus the soft energies without the penalty converge to
the hard energies for any fixed linear combination, also after
adding a smooth compactly supported field. More explicitly,
one can first restrict to $d$ bounded away from zero for all
fields in the combination. There the derivatives are uniformly
bounded and convergence follows from Gaussian domination on
the fixed torus. The omitted dyadic bands below $d_0$ contribute
$O(d_0^{3-p})$ to the $p$th moments of the uncentered derivatives.
The terms for centering are uniformly Lipschitz.
The norms of the two gradients in the different $x$ coordinates
are equivalent by the Fourier estimate in Section~\ref{st:sec}.
Write $Y(q)=\sum_e Y^e q_e$. Bounded incidence and Minkowski's inequality in
$L^{p/2}$ give
\[
 |Y(q)|\le C|q|,\qquad
 \|\partial Y(q)\|_{L^p(\mu)}\le C_p|q|
\]
for deterministic $q$. The field
$T(v)=v-Y(Bv)$ is tangent, meaning zero normal trace on all facets,
has mean $v$ and satisfies
\begin{equation}\label{re:mean}
                \mathcal E(T(v))\le C|M^{1/2}v|^2 .
\end{equation}
Indeed the constant field has energy $m|v|^2$, and
$\mathcal E(Y(Bv))\le C|Bv|^2\le C\|Dv\|^2$.

To prove the reverse bound in \eqref{re:hard}, decompose an
admissible field as $Y(q)+U$ with $U$ tangent. We give the
approximation argument since a trace condition alone on the
original polyhedron does not specify a competitor for the
penalized form.

First approximate $U$ by smooth compactly supported tangent fields
defined on the whole space, allowing a small error in the mean.
Truncate the magnitude by radial projection, then cut off at large
distance. On a bounded set the weight is equivalent to Lebesgue
measure. Remove all intersections of pairs of wall hyperplanes
with scalar cutoffs vanishing at distance $\epsilon^2$, equal to
one beyond $\epsilon$, and linear in the logarithm of the distance
in between. Each cutoff has squared gradient integral bounded by
$C\int_{\epsilon^2}^{\epsilon}dr/(r|\log\epsilon|^2)$, which
tends to zero since the intersections have codimension two.
The field is bounded, so this step converges in $W^{1,2}$.
Partition the remaining support into patches meeting at most one
wall. In a boundary patch extend the normal component of
$M^{1/2}U$ oddly and the tangential components evenly across the
wall in $x$ coordinates. Since the normal trace is zero, these
are Sobolev extensions \cite{st:Adams}. Symmetric mollification on
each patch preserves tangency. Choose supports small enough to
avoid all other hyperplanes and to lie on their feasible side.

For a fixed such approximation $U_j$, add the centered soft
fields for $q$ and use $Z=M^{1/2}(\widehat Y_\rho(q)+U_j)$ in
\eqref{st:second}, after correcting its mean as below.
The energy without the penalty converges to
$\mathcal E(Y(q)+U_j)$ by \eqref{re:lift} and the convergence
just proved. The penalty for $U_j$ alone is $O_j(\rho)$.
Indeed $|B_eU_j|\le C_j|g_e|$ on an exterior patch of the wall,
and its contribution is bounded by a constant times
$\rho^{-2}\int_0^\infty z^2 e^{-z^2/(2\rho^2)}\,dz$.
The soft fields already have vanishing penalty cost, so the
triangle inequality for the square root of the penalty applies.
Finally subtract at site $i$ the remaining physical mean times
$d_i^+/\mathbb E_{\mu_\rho}d_i^+$ as in
Section~\ref{st:sec}. This costs zero penalty, and the norm
of this correction vanishes as $\rho\downarrow0$ followed by
$j\to\infty$, since $\mathbb E_\mu U=0$. This proves
\eqref{re:hard}. Strict convexity gives uniqueness.

\subsection{The minimizing pair and a moment estimate}

Put $v=(K+mI)^{-1}d$, $q=\alpha Bv$ and let $W$ be the minimizer
in \eqref{re:hard}. The pair $(v,W)$ minimizes
\[
  \tfrac12\big(\mathcal E(W)+
            \langle V Bv,Bv\rangle +m|v|^2\big)-d\cdot v
\]
under the linear trace and centering constraints. This follows
by minimizing first in the field using \eqref{re:hard}. Thus
for every deterministic $z$ and every centered
field $H$ with trace $B_e H=\alpha_e B_e z$ on $F_e$, stationarity gives
\begin{equation}\label{re:stationary}
 \mathcal E(W,H)+\langle V Bv,Bz\rangle+m\langle v,z\rangle
                  =d\cdot z .
\end{equation}
By \eqref{st:hessian} and the inequalities on $\alpha,V$,
$K$ is comparable to $\Delta$. Testing by $(v,W)$ itself and
using $|d\cdot v|\le\|D v\|$ gives
\begin{equation}\label{re:energy}
  |M^{1/2}v|^2+\mathcal E(W)+
                    \mathbb E|M^{1/2}W|^2\le C .
\end{equation}
The last term uses the Poincar\'e inequality and centering. For each
edge apply \eqref{st:split} to the field expressed in the original
coordinates of Section~\ref{st:sec}, using the equivalence of the
two derivative norms. This gives
\begin{equation}\label{re:point}
      |q_e|^2\le C\mathbb E|\partial B_eW|^2 .
\end{equation}

The spatial cutoff below will be differentiated on a rare set
of configurations. We need a higher moment for $W$ there. Fix
$2<p<3$. Then
\begin{equation}\label{re:moment}
                  \mathbb E|M^{1/2}W|^p\le C_p .
\end{equation}
Indeed, write $U=W-Y(q)$, $Z=M^{1/2}U$, and
$h=\min(|Z|,N)^{p-2}$. Use $z=0$ and
$H=hU-T(\mathbb E hU)$ in \eqref{re:stationary}. This is an
admissible test by the chain rule for the Lipschitz radial map
$Z\mapsto hZ$. The recentering term costs $O(1)$ by
\eqref{re:mean} and $\mathbb E|Z|^{p-1}\le C$.
The derivative of this radial map lies between $hI$ and
$(p-1)hI$ almost everywhere. Thus the gradient part of
$\mathcal E(U,hU)$ controls $\mathbb E h\|\partial Z\|^2$,
and its mass part equals $m\mathbb E h|U|^2$. Apply Young's
inequality to $\mathcal E(Y(q),hU)$ and absorb half of each
of these terms to obtain
\[
 \mathbb E h\|\partial Z\|^2
 \le C+C\mathbb E h\big(\|M^{1/2}\partial Y(q)\|^2+m|Y(q)|^2\big)
 \le C+C(\mathbb E h|Z|^2)^{(p-2)/p}.
\]
Here we used \eqref{re:lift} and $h^{p/(p-2)}\le h|Z|^2$.
Apply the Poincar\'e inequality to $\sqrt h |Z|$, whose mean is
bounded by \eqref{re:energy}. Its derivative is bounded by
$C\sqrt h\|\partial Z\|$, so the last display bounds
$\mathbb E h |Z|^2$ uniformly in $N$. This proves \eqref{re:moment}.

\subsection{A cutoff and its exceptional set}

Choose a basis of simple roots for $E_8$ and use the maximum
norm in these coordinates centered at one endpoint of $d$.
Every basis step is a contact edge, and all edge steps have
maximum norm bounded by an absolute constant $b_*$. Let $Q_s$ be the corresponding cube of
radius $s$, using periodic distance. We take an integer $r$ large
enough and $8r<n/2$. Let $\eta$ be a spatial cutoff, zero in the
cube of radius $2r$, one outside radius $3r$, and with Lipschitz
constant $C/r$. Given the gaps, retain each edge of the induced graph on
$Q_{5r}$ independently, with probability $\pi(g_e)$. Here $\pi$
is smooth, takes values in $[0,1]$, equals one up to $\epsilon$
and vanishes from $2\epsilon$ on. For the random component
$\mathscr C_i$ of $i$ in this graph, set
\[
  \chi_i=\mathbb E_{\rm ret}\!\left[
            |\mathscr C_i|^{-1}\sum_{j\in\mathscr C_i}\eta_j
                         \,\middle|\, (g_e)_e\right]
\]
inside the cube and $\chi_i=1$ outside.
The component $C_i$ below uses all edges of gap at most $2\epsilon$
inside the cube. Then
\begin{equation}\label{re:cut}
     |\chi_i-\eta_i|+|\partial\chi_i|\le C|C_i|^2/r .
\end{equation}
Indeed differentiating the finite expectation with respect to
one retention probability gives the change when that edge is
toggled. Only $C|C_i|$ edges can contribute, each change is at
most $C|C_i|/r$, and $|\partial g_e|\le C$.
On a facet of an edge within the cube the two cutoffs $\chi$
at its endpoints are equal.

Here is a bound on the empirical sizes of components. Use instead
gaps at most $3\epsilon$, and call the resulting components $C_i^+$.
The maximum and sum below are over the cube of radius $5r$.
For any chosen $L<\infty$ and $\epsilon$ sufficiently small, there
is a fixed $J$ such that, outside probability $C_L r^{-L}$,
\begin{equation}\label{re:good}
    \max_i |C_i^+|\le J\log r,\qquad
                  \sum_i |C_i^+|^{16}\le Jr^8 .
\end{equation}
Indeed any specified forest of $k$ edges has probability at most
$(C\epsilon)^k$ of having all these gaps small by the forest
density estimate in the proof of \eqref{st:path}. There are at most
$C^l$ trees of $l$ sites at a root, by depth first traversal.
This gives the maximum bound. For dyadic $l\ge2$ the chance of
having $k$ distinct components of sizes in $[l,2l)$ is at most
\[
    \binom{Cr^8}{k}\exp(-c l k).
\]
Use one rooted tree on $l$ sites in each component and the forest
bound, choosing $\epsilon$ sufficiently small so that $c$ can be
large. Up to $l\le J\log r$ take $k=\lceil r^8 l^{-19}\rceil$.
Since $\binom{Cr^8}{k}\le (C' l^{19})^k$, each probability
is at most $e^{-c' r^8/l^{18}}$ for a sufficiently small fixed
$\epsilon$. Summing over $l$ gives at most $C_L r^{-L}$.
On the complementary event the contribution of this size band
to the sixteenth moment sum is at most
$r^8l^{-19}(2l)^{17}$. The dyadic sum is $O(r^8)$, as is the
contribution from isolated sites, proving \eqref{re:good} after
increasing $J$ if necessary.

We will need a smooth scalar $0\le\gamma\le1$ equal to one when
\eqref{re:good} holds, and vanishing if those bounds fail for
the components $C_i$. Use the probability of the bounds for
independent edge retention with probability one through
$2\epsilon$ and zero from $3\epsilon$ on. These intermediate
components contain $C_i$ and are contained in $C_i^+$.
Monotonicity of both size tests gives the asserted properties.
Then
$|\partial\gamma|\le C r^8$ by differentiating one edge at a
time. On $\{\gamma>0\}$ the cutoffs $\chi$ equal their plateau
values outside the annulus $3r/2<|i|<7r/2$, for sufficiently
large $r$. The derivatives vanish there as well. In
particular the truncation at the cube boundary creates no
failure of the common value property on facets where $\gamma>0$.

\subsection{The exterior energy inequality}

Measure the energy outside $Q_r$ by
\[
 E(r)=\sum_{|i|>r}m\big(|v_i|^2+
           \mathbb E(|W_i|^2+|\partial W_i|^2)\big)
 +\sum_{|e|>r}\big(|D_ev|^2+
           \mathbb E(|D_eW|^2+|\partial D_eW|^2)\big),
\]
where $|e|$ is the distance of the edge midpoint from the center.
The total energy is bounded by \eqref{re:energy}.
Let $A_r=\{i:r\le |i|\le4r\}$ be the cubical annulus and put
$G=E(r/2)-E(5r)$. We prove, for a fixed $K_1$ as large as desired,
\begin{align}
 E(5r)&\le C G+Cmr^2+C_{K_1}r^{-K_1},\label{re:hole}\\
 E(5r)&\le C G+C_{K_1}r^{-K_1}
       &&\text{if } r\ge\sigma.\label{re:largea}
\end{align}
Both inequalities are uniform in $n$ when the annuli fit
as specified above. Fix $L$ in \eqref{re:good} sufficiently large
in terms of $p,K_1$. In the first estimate denote annular averages
on $A_r$ by an overbar. In the second estimate use zero instead
of every overbar. Write $a_i=\eta_i^2$, $b_i=\chi_i^2$ and take
\[
      z_i=\bar v+a_i(v_i-\bar v),\qquad
      H_i^0=W_i-\gamma(1-b_i)(W_i-\bar W).
\]
Since $z$ is constant on the two force sites,
$d\cdot z=0$. The field $H^0$ has neither the required traces
nor the required mean in general. We bound the errors of cutting
off, correct the traces, then restore the mean by a tangent field.

\paragraph{Two estimates for the cutoff errors.}
Let $J_r$ be the union of sites and edges in the annulus of radii
$5r/4,15r/4$, including a fixed number of neighboring layers if
needed. For the estimates below let $P$ stand successively for
$v,W,\partial W$. Define the error size
\begin{equation}\label{re:err}
 R=\frac1{r^2}\sum_P\mathbb E\sum_{i\in A_r}
       (1+{\bf1}_{\{\gamma>0\}} |C_i|^4)|P_i-\bar P|^2 .
\end{equation}
Enlarging the weight by the sum of the same weights at neighboring
sites in $A_r$ is understood. In the first case $R\le CG$.
Indeed the discrete Sobolev--Poincar\'e inequality in dimension
eight gives
\[
 \left(\sum_{i\in A_r}|P_i-\bar P|^{8/3}\right)^{3/4}
                  \le C\sum_{e\subset A_r}|D_eP|^2 .
\]
For this estimate interpolate on the standard triangulation
of each primitive unit cube by ordering its coordinates.
The interpolated gradient on each simplex is controlled by the
differences along the successive primitive steps in that simplex.
The discrete and interpolated $L^{8/3}$ norms are comparable
by finite dimensionality on each simplex and bounded incidence.
Apply the $W^{1,2}$ embedding into $L^{8/3}$ and Poincar\'e on
the fixed cubical annulus \cite{st:Adams}, scaling back to $A_r$.
The critical exponent makes the displayed bound independent of
$r$. Replacing a continuous average by the lattice average costs
a fixed factor by Jensen's inequality. The vector estimate follows
by Minkowski for the sum of the squared components.

On $\{\gamma>0\}$ the sixteenth moment bound in \eqref{re:good}
holds for the $C_i$. Consequently the $\ell^4$ norm of the weights
in \eqref{re:err}, including the neighboring weights, is at most
$C r^2$ in every configuration. Applying H\"older with exponents
$4,4/3$ in the site sum cancels the $r^{-2}$ and proves $R\le CG$.
In the zero overbar
case the same proof adds at most
$Cr^{-2}\mathbb E\sum_{A_r}|P_i|^2$ to the bound, hence again
$R\le CG$ for $r\ge\sigma$. The maximum size estimate gives
the alternative bound
\begin{equation}\label{re:rmax}
                 R\le C(\log r)^4(\sigma/r)^2G
                    \qquad (r\ge\sigma).
\end{equation}

Write $\mathcal B$ for the exceptional event of \eqref{re:good}.
The following bounds explain all uses of its small probability.
On $Q_{4r}$ the $L^p(\mu)$ norms of
$\|D W\|$, $\sqrt m\|W\|$, and
$r^{-1}\|W-\bar W\|$ are bounded by \eqref{re:moment} and the
ordinary Poincar\'e inequality on that cube, using the average
on $A_r$. For zero overbar use $r\ge\sigma$ for the last term.
Thus any of these terms restricted to $\mathcal B$ has $L^2$ norm
at most $C r^{-L(1/2-1/p)}$. The same applies to the norm of
$\partial Y(q)$ by \eqref{re:lift}. The loss of any fixed power
of $r$, in particular that from $\partial\gamma$, is covered by
choosing $L$ large. Terms below estimated by this argument are
written $O(r^{-K_1})$, allowing $K_1$ to be increased before
applying the estimates.

\paragraph{Trace and mean corrections.}
Choose a designated endpoint $i$ of each edge $e=ij$. On $F_e$
we have $B_eH^0=(1-\gamma+\gamma b_i)q_e$. To correct the trace
set
\begin{align*}
 \lambda_e&=\alpha_e B_e z-(1-\gamma+\gamma b_i)q_e\\
       &=\alpha_e(a_j-a_i)n_e\cdot(v_j-\bar v)
          +\gamma(a_i-b_i)q_e+(1-\gamma)(a_i-1)q_e .
\end{align*}
These equalities use the chosen sign of $B_e$. Let
$H^1=\sum_e\lambda_e Y^e$ with pointwise coefficients.
The trace of $B_eH^1$ on $F_e$ is exactly $\lambda_e$ by
\eqref{re:lift} and the individual trace identities. The last
summand in $\lambda$ contributes $O(r^{-K_1})$ in the square root
of the energy and in $L^2$ by the exceptional event bounds. The
first two summands are supported in $J_r$. Their contributions are
bounded in the same norms by
\begin{equation}\label{re:cost}
 C\sqrt R+C r^{-1}\|q\|_{\ell^2(J_r)}+C r^{-K_1}
                   \le C\sqrt R+C r^{-1}\sqrt G+C r^{-K_1}.
\end{equation}
Indeed the first coefficient is bounded by
$Cr^{-1}|v_j-\bar v|$. For the second, apart from derivatives
of $\gamma$, its magnitude and derivative are bounded by
$Cr^{-1}|C_i|^2 |q_e|$. Each $|C_i|$ has uniformly bounded moments
of every fixed order by the tree bound, so H\"older with
\eqref{re:lift} bounds the derivative falling on $Y^e$.
Only boundedly many lifts meet any vertex.

Lastly let $h=\mathbb E(H^0+H^1)$, and put
$H=H^0+H^1-T(h)$. This is admissible. Since $W$ is centered,
\[
 \mathbb E H_i^0=\mathbb E\big[
    \{\gamma(b_i-a_i)+(1-\gamma)(1-a_i)\}(W_i-\bar W)\big].
\]
The first part has $\ell^2$ norm bounded by $C\sqrt R$ and
support in $J_r$ by \eqref{re:cut}. The second has norm
$O(r^{-K_1})$. As $T$ increases spatial support by at most one
edge step, the part of the correction supported on $J_r$ pairs
only with energy counted in $G$. This statement concerns the
output vertex of a field, irrespective of which $x$ coordinates
are differentiated. For the exceptional part use the total energy
bound. Thus \eqref{re:mean} and \eqref{re:cost} give
\begin{equation}\label{re:repair}
 |\mathcal E(W,H-H^0)|
       \le C\sqrt{G R}+Cr^{-1}G+C r^{-K_1}.
\end{equation}

\paragraph{Testing the stationarity equation.}
In \eqref{re:stationary} use \eqref{re:repair} to replace $H$
by $H^0$. Put $P=\partial W$ and $c_i=1-\gamma+\gamma b_i$.
The product rule gives, up to the order of tensor indices,
\begin{align*}
 \partial D_e H^0
   &= c_i D_e P+\gamma(b_j-b_i)(P_j-\bar P)\\
   &\quad -\partial\gamma\otimes D_e\big((1-b)(W-\bar W)\big)
        +\gamma D_e\big(\partial b\otimes(W-\bar W)\big).
\end{align*} The first term gives nonnegative
energy everywhere and full energy beyond $4r$, since $\gamma=0$
or both endpoints have $b=1$ there. Terms with
$\partial\gamma$ cost $O(r^{-K_1})$ by the exceptional event
bounds. To make the dependence explicit, $\partial\gamma=0$
off $\mathcal B$ since $\gamma=1$ there and $0\le\gamma\le1$.
The corresponding edge error has $L^2$ norm at most
\[
 C r^8\big\|{\bf1}_{\mathcal B}
        \|W-\bar W\|_{\ell^2(Q_{4r})}\big\|_{L^2(\mu)}
       \le C r^{9-L(1/2-1/p)} ,
\]
since where $\partial\gamma\ne0$ we have $\gamma>0$, and hence
$1-b$ is bounded by one and supported on $Q_{4r}$.
Pairing this error with $\partial D W$ uses only \eqref{re:energy}, avoiding a higher
moment of that derivative. The remaining terms cost $C\sqrt{G R}$, using
\eqref{re:cut} and the definition of $R$, since they meet only
$J_r$ and $|b_j-b_i|\le C(1+|C_i|^2+|C_j|^2)/r$ there.
For $\langle V Bv,Bz\rangle$ the analogous first term is
$a_i V_e |B_e v|^2$ and the error is at most $C\sqrt{G R}$.

The mass terms for $P=v,W,\partial W$ give their full contributions
outside $4r$. Since $p\cdot(p-c(p-b))\ge-|p-b|^2/4$ for $0\le c\le1$,
the part paired with a convex combination of $P_i$ and $\bar P$
is bounded from below on the inner cube by
$-C m\sum |P_i-\bar P|^2$ in the first case, hence by $-Cmr^2$
after expectation by \eqref{re:energy} and Poincar\'e. With zero
overbar this part is nonnegative. The extra terms in
$\partial H^0$ involve $\partial\gamma$ or
$\gamma\partial b_i\otimes(W_i-\bar W)$ and are estimated as
for the edge terms, using $m\le1$.

Combining these bounds gives outside $4r$ the sum of
$\mathcal E(W)$, $m|v|^2$ and $\langle V Bv,Bv\rangle$ bounded by
\begin{equation}\label{re:outside}
 C\sqrt{G R}+Cr^{-1}G+C r^{-K_1}
\end{equation}
with the extra $Cmr^2$ in the first case.
By the Poincar\'e inequality of \eqref{st:poincare}, the exterior
$\mathbb E|D W|^2$ obeys the same bound. By \eqref{re:point} and
$V_e+\alpha_e^2\ge c_0$, so does the exterior $|Bv|^2$.
To obtain the full differences of $v$ one may apply the global
comparison $\|D f\|\le C\|Bf\|$ to a cutoff of $v-\bar v$,
zero inside radius $4r+2b_*$ and equal to $v-\bar v$ beyond $5r-2b_*$.
The extra term is bounded by
$Cr^{-2}\sum_{4r\le |i|\le5r}|v_i-\bar v|^2$.
For an annular average this is bounded by $CG$, by Poincar\'e
on the larger annulus (with radii $r$ and $5r$). For zero overbar
the bound is $C(\sigma/r)^2G$, taking the varying part of the
cutoff at distance at least $2b_*$ from both boundaries. Equations
\eqref{re:hole} and \eqref{re:largea} follow.

For the faster decay required at large radii, \eqref{re:outside},
\eqref{re:rmax} and the exterior cutoff error $C(\sigma/r)^2G$
directly give
\begin{equation}\label{re:fast}
 E(5r)\le C(\log r)^2(\sigma/r)G+C r^{-K_1}
                       \qquad(r\ge\sigma).
\end{equation}
At small radii the subtraction of annular averages gave
\eqref{re:hole}. At large radii the mass controls the fields
directly, giving the improving factor $\sigma/r$ in
\eqref{re:fast}.

\subsection{Summing the exterior estimate}

Fix $p=5/2$ and $K_1=12$ in the preceding argument, and
choose $L,\epsilon,J$ accordingly. Rearrange \eqref{re:hole} to obtain
$E(5r)\le\theta E(r/2)+Cmr^2+Cr^{-K_1}$ with $\theta<1$.
Iteration over powers of ten, starting at a fixed large radius,
gives $E(R)\le C R^{-\nu}$ up to
$R\le \min(\sqrt\sigma,n/10)$ for a sufficiently small
$\nu>0$. Indeed $mr^2\le r^{-2}$ in this range. Decrease $\nu$
to be below one if necessary. If $n\le20\sqrt\sigma$, ordinary
Poincar\'e and $\sum_i v_i=0$ give $\|v\|_2\le C\sqrt\sigma$.
Otherwise take $R$ comparable to $\sqrt\sigma$, with annuli fitting,
and use Poincar\'e on $Q_{2R}$ relative to the average
on $Q_{2R}\setminus Q_R$. Thus
$\sum_{Q_R}|v_i|^2\le CR^2\|Dv\|^2+C\sum_{Q_{2R}\setminus Q_R}|v_i|^2$.
Using the mass bound outside $R$ gives
\begin{equation}\label{re:l2}
       \|v\|_2^2\le C R^2+C\sigma^2 E(R)
                         \le C\sigma^{2-\nu/2}.
\end{equation}
Here and below bounded $\sigma$ is covered by increasing constants.

For any fixed small $\omega>0$, beyond $r\ge C_\omega
\sigma^{1+\omega}$ the coefficient in \eqref{re:fast} is
arbitrarily small by increasing $C_\omega$. Iterating at powers
of ten gives the following bound with $k=8<K_1$ and
$R_*=C_\omega\sigma^{1+\omega}$. Choose $C_\omega$ so the
coefficient is at most $10^{-k}/2$ for $r\ge R_*$. Then
\[
      \|v\|_{\ell^2(\{|i|>2^jR_*\})}
                   \le C_k\sigma 2^{-kj/2}\qquad (j\ge0).
\]
Use the last available cube and monotonicity for the last bounded
number of scales. Interpolating by the geometric mean with
\eqref{re:l2} bounds the same norm by
$C_k\sigma^{1-\nu/8}2^{-kj/4}$.

For any mean-zero field $f$ on the torus, periodic Sobolev
and Poincar\'e give $\|f\|_{8/3}\le C\|Df\|_2$ with no dependence
on $n$, by the same interpolation as on the annulus.
Duality and H\"older's inequality on successive shells thus give
\begin{align*}
 \|\Delta^{-1/2}v\|_2
 &\le C\|v\|_{8/5}\\
 &\le C R_*\|v\|_2+
      C\sum_{j\ge0} 2^j R_*
              \|v\|_{\ell^2(\{|i|>2^jR_*\})}\\
 &\le C R_*\sigma^{1-\nu/8},
\end{align*}
where $k>4$. The volume factor for a shell is raised to the power
$5/8-1/2=1/8$. These estimates include the case where the
first cube already covers the torus.
Choose $0<\omega<\nu/8$. Since
$S^{-1}=\Delta^{-1}+\sigma^2 I$ on the mean-zero subspace,
this and \eqref{re:l2} prove \eqref{re:response}.

\subsection{Averaged Hessians}

\begin{corollary}\label{re:average}
The conclusion of Proposition~\ref{re:prop} holds also for the
closed convex hull of the admissible matrices $K$. In particular
one may take an averaged Hessian on any segment of the scalar
extension above. For $w=m(K+mI)^{-1}d$, the equivalent estimate is
$\|(B^*B)^{-1/2}w\|+\sigma\|w\|\le C\sigma^{-\delta}$.
\end{corollary}
\begin{proof}
For $K=\sum_j t_j K_j$ with $t_j>0$ and $\sum t_j=1$, introduce
one field $W_j$ per summand using its own centered law and trace
$\alpha^{(j)} Bv$. Here $v=(K+mI)^{-1}d$ is common to all.
In \eqref{re:stationary} sum the first two terms with weights
$t_j$, using one $H_j$ per field and the same $z$.
For each $j$ separately \eqref{re:energy} holds, since
$|M^{1/2}v|\le C$ by the averaged form bound and
$\mathcal E_j(W_j)\le C\|D v\|^2$. In the moment test take
$z=0$ and vary just one field. The resulting moment bounds
are uniform in $j$. Use the same deterministic cutoff for all
fields and their respective cluster cutoffs and repairs. Sum
the field parts in $E,G,R$ with weights $t_j$, counting the
deterministic terms only once. All the bounds through
\eqref{re:outside} add with these weights, by Cauchy--Schwarz
on the error terms. The exterior control of $Bv$ follows by
summing \eqref{re:point} and using
$\sum_j t_j(V_e^{(j)}+(\alpha_e^{(j)})^2)\ge c_0$.
The rest of the proof is unchanged. Take limits in the fixed
finite dimension. The last assertion follows from the periodic
difference form comparison.
\end{proof}

\section{Spacing and pressure of the regular crystal}
\label{ca:calibration}

Work in thermal units on $E_8/nE_8$, with $N=n^8$. Write
$\mathcal H$ for the regular action on independent gradients,
including the convexifying determinant coefficient $\tau t^{-6}$
in the continuation and the weak interactions with the sign
of energy. These rules are held fixed while the offset $a$ varies.
In particular $b$ in the comparison function $Q_{b,C}$ is not
a parameter of $\mathcal H$. Use
\[
 I=[3/5,8/5],\qquad b=t+a,\qquad m=\sigma^{-2},\qquad
 H_*(a,y)=\mathcal H(bI_d+Dy)-\tau t^{-6}N b^d ,
\]
where $I_d$ denotes the identity matrix and $d=8$.
Choose the contact intervals in Section~\ref{hx:section} so
$\sqrt2 I$ lies strictly inside the interval of agreement.
The symbol $\psi(a)$ denotes the limiting log integral per site
of $\exp(-H_*(a,y))$ on the zero-average space, in the
normalization of Section~\ref{en:jet}. Translation of material
sites makes the expectation of $y$ zero, so no tilt is needed.
Assume the regular estimates of Sections~\ref{en:section}
and~\ref{wk:sec}, including the local sufficient condition
for strong curvature. Take $\tau^{-1}$ bounded by a fixed
polynomial in $1+\sigma$, with $\tau$ sufficiently small.
The lower polynomial threshold on $t$ can depend on that bound,
and $\log t\le\sigma$. The weak interactions have total absolute size
$o(1)$ per site and Hessian operator norm $o(\min(m,\tau))$.
The scalar list is retained to error $o(1)$ per site as in
Section~\ref{pr:choices}. All estimates in this section
are uniform for these choices with their specified bounds.

We use the polytope $K_n(a)$ and the constants $\gamma_n,\gamma$
of Section~\ref{rf:sec}. Recall that $K_n(a)$ lies in the Euclidean
zero-average space and has polynomial radius, uniformly for $a\in I$.

\subsection{Comparison at a polynomial size}

Put $u_a=\sqrt2 a$ and define the negative centered log integral
relative to the free Gaussian by
\[
 F(s)=4N\log(2\pi\sigma^2)-P_m(s).
\]
Use the scalar continuation with the clipping function $k_0$,
quadratic coefficient $\lambda$, reference $b_0$ and function
$W$ from Section~\ref{hx:section},
\[
 F_0(s)=F(k_0(s))+
    \sum_e\left(W(s_e)+\tfrac\lambda2
           ((s_e-b_0)^2-(k_0(s_e)-b_0)^2)\right).
\]
Choose $M_1$ in $W''=M_1|k_0''|$ to bound
$|\partial_e F(k_0(s))-\lambda(k_0(s_e)-b_0)|$ as well.
This is possible uniformly by the one-edge slope bound
preceding \eqref{st:relax}.
The Hessian is $\alpha F''(k_0(s))\alpha+V$ with
$\alpha_e=k'_0(s_e)$ and diagonal
\[
 V_e=\lambda(1-\alpha_e^2)+W''(s_e)
       +k_0''(s_e)(\partial_e F(k_0(s))-\lambda(k_0(s_e)-b_0)).
\]
Thus $V_e\ge\lambda(1-\alpha_e^2)$ and the scalar Hessian
lies between fixed positive multiples of the identity by
Theorem~\ref{st:main}. It also satisfies the hypotheses of
Proposition~\ref{re:prop}. Define
\begin{equation}\label{ca:ideal}
 H_f(y)=\min_v\{F_0(u_a{\bf1}+Bv)+m\|v-y\|^2/2\},\qquad
 v_f(y)=\text{the minimizer}.
\end{equation}
The minimum on the mean-zero space agrees with the one on
all fields for mean-zero $y$. The Hessian of $H_f$ is between
fixed positive multiples of the Schur form
$S=\Delta(I+\sigma^2\Delta)^{-1}$ by \eqref{st:rigid},
where $\Delta$ can equivalently use full edge differences
or all simplex gradients. Also $v_f(0)=0$ by site translations.

\begin{lemma}\label{ca:value}
Uniformly for $a\in I$ as $\sigma\to\infty$,
\[
                 \psi(a)=\gamma+d\log a+o(1).
\]
\end{lemma}
\begin{proof}
Fix the scalar range and the iteration accuracy first, using
$\kappa\ge4$ in \eqref{le:resid}. Given the polynomial bound
on $\tau^{-1}$, choose $n=\lceil(1+\sigma)^A\rceil$ large
enough to contain all the stencils of the continuation and
iteration and to give $P_*/N=o(1)$ in \eqref{en:flatp}. This
choice precedes the final lower bound on $t$ because
$\log t\le\sigma$. We compare energies only on this torus.
Omitting weak interactions that fail its chart tests costs
$o(N)$. In the estimates below $P_*$ may include powers of
the chosen $n$, and we take $t$ so large that $P_*/t=o(1)$
for each of the finitely many bounds used.

Under either law with energy $H_*$ or $H_f$,
\begin{equation}\label{ca:compare}
             N^{-1}\mathbb E|H_*(a,y)-H_f(y)|=o(1).
\end{equation}
Both laws are centered by translation symmetry.
The Hessian lower bounds give subgaussian estimates for entries
of $Dy$ at a polynomial scale.
Hence, outside an event of probability at most
$CN\exp(-c\sigma^2)$, the maximum of these entries is at most
a fixed polynomial and $\|y\|$ is polynomial by periodic
Poincar\'e. In the exact minimizations of \eqref{ca:ideal}
and of the continuation $\mathcal U(bI_d+Dv)+m\|v-y\|^2/2$,
the minimizers have norm at most $\|y\|$. This follows by
monotonicity of the gradient of the convex first term and
its vanishing at zero. For such $v$ we are inside the inner
tube of \eqref{hx:diag}, including the angular cutoffs.
An edge with material vector $r$ has
\[
             |br+D_Tv\,r|-\sqrt2 t
                  =u_a+B_e v+O(P_*/t)
\]
and its unit vector differs from $r/\sqrt2$ by $O(P_*/t)$.
All edge readings coincide on compatible arrays. The projection
penalty vanishes, and the sum of the determinant terms is
exactly $\tau t^{-6}Nb^d$, independently of $v$. Hence the
scalar list of Corollary~\ref{lh:list}, the clipped expression
above and \eqref{hx:B}--\eqref{hx:diag} give a difference of at
most $N(o(1)+P_*/t)$ between the first terms after this
subtraction. Here clipping keeps the arguments of the local
list in the fixed interval. The remaining quadratic terms have
polynomially bounded slopes on the event in question. Testing
each minimum with the other minimizer bounds the difference
of their values by the same error.

To check the iteration error, put $G=bI_d+Dy$ and let
$u=u_+(G)$. In the objective without the linear term
$-\langle EG,u\rangle$, the residual at $u$ is $r_+(G)+EG$.
Its norm is at most $C\sqrt N\,t^{1-\kappa}$ by
\eqref{le:resid}. Strong convexity in $u$ bounds the excess
over the exact minimum by $CNm^{-1}t^{2-2\kappa}$, and bounds
the distance to its minimizer by $C\sqrt N\,m^{-1}t^{1-\kappa}$.
The minimizer has norm at most $\|y\|$, so restoring the
linear term costs at most $NP_* t^{1-\kappa}$. Both costs and
the weak list contribute $o(N)$. This proves the desired bound
on the indicated event. On its complement
use the polynomial bounds at zero, the vanishing first variations
in $y$ and the upper Hessian bounds, giving an absolute energy
bound $NP_*+C\|Dy\|^2$. Cauchy--Schwarz proves
\eqref{ca:compare} in full. Jensen's inequality in the two
laws shows that the log integrals differ by $o(N)$.

It remains to remove the scalar continuation. In dimension
$d_0=d(N-1)$ put
\[
 e^{-H(y)}=(2\pi\sigma^2)^{-d_0/2}
           \int_{K_n(a)}e^{-m\|x-y\|^2/2}\,dx .
\]
Since the independent translation Gaussian integrates to one,
the same formula with the full dimension and full constraint
set is valid on the mean-zero space. For every mean-zero $v$
with $s=u_a{\bf1}+Bv>0$, translating the full integral gives
\[
 H(y)=4N\log(2\pi\sigma^2)-\log Z_m(s,m(y-v))
                      +m\|v-y\|^2/2
       \le F(s)+m\|v-y\|^2/2 .
\]
Equality holds precisely when the centering tilt is $m(y-v)$.
Also $B^*F'(s)$ equals that tilt. Indeed the substitution $u'=u+h$ in the integral with offsets
$s+Bh$ gives derivative $-\eta\cdot h$ for $\log Z_m$ at
the optimal tilt $\eta$, since $\mathbb E u'=0$ at $h=0$.
The envelope identity gives $B^*F'(s)=\eta$. On the open set $\mathcal G$
where the offsets $u_a{\bf1}+Bv_f(y)$ belong to the interior
of the interval of agreement, the minimizing equation thus
gives $H=H_f$.

Denote the normalized laws of $H,H_f$ by $Q,Q_f$, and their
integrals by $Z,Z_f$. By Proposition~\ref{re:prop}
\begin{equation}\label{ca:response}
 L_e(y)=B_ev_f(y),\qquad
 \|S^{-1/2}\nabla L_e(y)\|\le C\sigma^{-\delta}.
\end{equation}
The expectation of $L_e$ under $Q_f$ vanishes by site
translations. Applying Brascamp--Lieb to $L_e^k$ gives
$\mathbb E_{Q_f}|L_e|^{2k}\le C_k\sigma^{-2k\delta}$ for
every fixed $k$. Indeed for $k\ge2$ use
$(\mathbb E L_e^k)^2\le\mathbb E L_e^2\,\mathbb E L_e^{2k-2}$
to close the induction. Since $N$ is polynomial and the
reference offsets have a fixed margin, $Q_f(\mathcal G^c)$
is smaller than any fixed inverse power of $\sigma$, choosing
$k$ after $A$ and the required power.

We must still rule out extra mass for $Q$ outside
$\mathcal G$. This law is the convolution of the uniform
law on $K_n(a)$ and a Gaussian. Its Poincar\'e constant is at most $C(n^2+\sigma^2)$
by \eqref{st:poincare} at zero mass, the Fourier comparison
and the variance decomposition for independent variables.
Here the uniform law is centered by site translations.
For $f=(dQ_f/dQ)^{1/2}$ we get
\[
 \operatorname{Var}_Q f\le C(n^2+\sigma^2)\,
  \mathbb E_{Q_f}\!\left[{\bf1}_{\mathcal G^c}
                \|\nabla H-\nabla H_f\|^2\right]=o(1).
\]
Both gradients have polynomial fourth moments under $Q_f$.
Use $\|\nabla H_f\|\le2m\|y\|$ and
$\|\nabla H\|\le m(\|y\|+\sup_{K_n(a)}\|x\|)$ with the
previously proved polynomial bounds. These estimates also
justify the test by truncation. Since $\mathbb E_Q f^2=1$
and $f\ge0$, this proves $\mathbb E_Q f=1-o(1)$ and
\[
 Q_f(\mathcal G)(1-\sqrt{Z_f/Z})^2
           =\int_{\mathcal G}(f-1)^2\,dQ=o(1).
\]
Consequently $Z_f/Z=1+o(1)$. Finally $Z=|K_n(a)|$ by
integrating in $y$, and $N^{-1}\log Z=\gamma_n+
d(1-1/N)\log a$. The result follows from Lemma~\ref{ca:gamma}.
\end{proof}

\subsection{Choice of pressure}

\begin{lemma}\label{ca:curv}
There are fixed $0<c<C<\infty$ such that, for sufficiently small
$\tau$, and $\sigma,t$ as above,
\[
       -C(h-a)\le\psi'(h)-\psi'(a)\le-c(h-a)
                              \qquad(a<h,\ a,h\in I).
\]
\end{lemma}
\begin{proof}
Consider the finite-torus log integral per site before the
signed volume is subtracted from the energy. The second derivative equals
a negative expectation of $\mathcal H''[I_d,I_d]$ plus a
variance, divided by $N$, hence is bounded below by $-C$.
Brascamp--Lieb in the displacements and completion of the square
bound it above by
\[
    -N^{-1}\mathbb E\inf_w
       \mathcal H''(bI_d+Dy)[I_d+Dw,I_d+Dw].
\]
Apply \eqref{ex:lower} and take $q_T=1$ on $\mathcal D$ and
$q_T=\tau$ elsewhere. By the crude subgaussian gradient bounds
$\mathbb E q_T^{-1}\le2$ uniformly. For every $w,z$ the trace of
$I_d+D(w+z)$ integrated with simplex volume weights equals $dN$.
Thus weighted Cauchy--Schwarz gives
\[
  \sum_T q_T|\operatorname{sym}(I_d+D_T(w+z))|^2
            \ge cN^2/\sum_T v_Tq_T^{-1}.
\]
Taking expectations gives a fixed multiple of $N$ from below
by Jensen's inequality. The second derivative of the correction
to the log integral per site is
$\tau d(d-1)t^{-6}b^6\le C\tau$, which we take smaller than half
this curvature bound. These derivative inequalities pass to the
limit by pointwise convergence. For example on the compact
interval both the first derivatives and their Lipschitz constants
are uniformly bounded by the estimates and the difference quotient
between endpoints. Every subsequential uniform limit of the
derivatives differentiates the limit.
\end{proof}

Choose the pressure and spacing by
\begin{equation}\label{ca:cal}
 p=\max_{h\in I}\frac{t-d\log t+\psi(h)}{(1+h/t)^d},\qquad
 b=t+a,\qquad
 \frac{\psi'(a)}{d}=\frac{p\,b^{d-1}}{t^d},
\end{equation}
where $a$ is the maximizing offset. In fact uniformly in $h$
the function maximized is
$t-d\log t+\gamma+d\log h-dh+o(1)$ by Lemma~\ref{ca:value}.
Thus the maximum is interior,
\[
 a=1+o(1),\qquad p=t-d\log t+\gamma-d+o(1).
\]
The slope identity follows by differentiation and this is the
coefficient in the stress formula \eqref{en:cal}.
Lemma~\ref{ca:curv} gives uniqueness and
\begin{equation}\label{ca:quadratic}
  -C(h-a)^2\le D_p(h):=t-d\log t+\psi(h)-p(1+h/t)^d
                                      \le-c(h-a)^2 .
\end{equation}
At any side $n$ above the polynomial threshold of
Proposition~\ref{wk:main} the corresponding finite log integral
with the activity, thermal Jacobian and volume charge included is
$ND_p(h)-d\log n+O(1)$ in the Euclidean zero-average convention,
or $ND_p(h)+O(1)$ with the average pin of
Corollary~\ref{en:flat}. The constants are absolute.
A change of the weak list by total supremum norm at most
$\epsilon$ per site changes $p$ by $O(\epsilon)$ and $a$ by
$O(\sqrt\epsilon)$, by the variational formula and
\eqref{ca:quadratic}. This last assertion concerns any two
admissible lists and requires no differentiability of their
parametrization.

\section{Contact tails and mean stress on a free chart}\label{ta:sec}

We need a bound on the width of the collar around the pins
that is polynomial in $1+\sigma$ alone. As in
Section~\ref{un:sec}, we distinguish such bounds $C_\sigma$
from bounds $P_*$ that may also depend polynomially on
$\tau^{-1}$. We obtain the required uniformity by removing
infinitesimal rigid displacements before comparing fluctuations
on the chart with those on a homogeneous torus.

Assume the hypotheses of Section~\ref{un:sec}. Write
$X_i=R_i v_i$ for the physical fluctuation in the centered
law at $W=0$ and put $H_o(X)=V_R((R_T^tD_TX)_T)$, omitting
the centering tilt. Use one rotation $R_C$ on each original
cell.

Use boxes $Q_s$ of radius $s$ in a simple-root basis about a
designated site in an ordinary free chart containing $Q_{16R}$.
Use physical axes with the common approximate rotation equal
to the identity there. Here $R$, an integer, will be a
sufficiently large fixed polynomial in $\sigma$.
We specify the local hypotheses and verify them below for
the regular rules. Assume the following estimates.
\begin{enumerate}
\item The second moments of the individual entries of $DX$
in $Q_{16R}$ are bounded by $C_\sigma$. At this random input the Hessian in the site variables satisfies
\[
 H_o''(X)[h,h]\ge c\inf_z\left\{
    \tau\|D(h+z)\|^2+m\|z\|^2+
    \mathbf1_{\mathcal G}\!
     \sum_{T\subset Q_{15R}}|\operatorname{sym}D_T(h+z)|^2\right\}
\]
for all variations $h$, with $\mathbb P(\mathcal G^c)
\le\exp(-t/P_*)$. Here $D$ uses the simplex gradients, and
$z$ obeys the variation boundary conditions. The strong term
uses the common axes throughout the chart.
\item On the auxiliary torus $\Lambda_R=E_8/(100R)E_8$ take
the clipped energy of \eqref{ca:ideal}. All boxes in the comparison fit with room
for the additional stencil layers. One may use the scalar
list truncated at the dyadic radius $l$ of
Section~\ref{ob:sec}, with the same clipping. We require its
Hessian to differ from the exact one by $O(\sigma^{-2})$ in
operator norm uniformly on the scalar domain. This follows
by summing the discarded first and second derivative bounds
in Corollary~\ref{lh:list}, including the second derivative
of the clipping map in the chain rule. We take $R$ large
enough that all retained stencils fit. All the uniform
ellipticity and row moment conclusions hold for the truncated
list by Corollary~\ref{lh:list}. The inverse comparison in
\eqref{ca:response} holds for it as well, decreasing $\delta$
if necessary. Indeed write $K=B^*F_0''B$ and let
$\widetilde K=K+B^*J B$ denote the corresponding truncated
matrix at the same offsets. With
$z=m(\widetilde K+mI)^{-1}f$, the resolvent error tested
against an edge force $d_e=B_e^*$ and input $f$ is
\[
   -\langle B(K+mI)^{-1}d_e,J Bz\rangle .
\]
The first factor is bounded by testing the equation, while
$\|Bz\|\le C\|S^{1/2}f\|$ by the minimum formula. This proves
the claim by $\|J\|\le C\sigma^{-2}$.
Write $y_f(x)=v_f(x)-x$, using the same minimization on all
fields, and as before $L_e(x)=B_ev_f(x)$. Constants in the
input translate $v_f$ and leave $y_f$ unchanged.
\item Write $\Pi_{12R}$ for the unweighted least squares fit
on $Q_{12R}$ by $i\mapsto A i+b$, with $A$ skew in Euclidean
material coordinates. Let $\mathcal C X$ on $\Lambda_R$ be a
cutoff of $X-\Pi_{12R}X$, equal to this field on $Q_{8R}$,
zero outside $Q_{12R}$ with cutoff Lipschitz constant $C/R$.
The local forces, before the tilts, satisfy
\begin{equation}\label{ta:drift}
 \|\partial_i H_o(X)-\partial_i H_f(\mathcal C X)-\beta_i\|_{L^2}
        \le R^{-24}, \qquad i\in Q_{5R},
\end{equation}
for some deterministic $\beta$. The flat derivative is evaluated
before substituting $\mathcal C X$. Let $U$ be a polynomial
in $1+\sigma$ exceeding $\sigma$ times the standard deviation
bound in the first hypothesis. Denote the event
$\max_{Q_{16R}}|DX|\le U$ by $\mathcal A$. On $\mathcal A$
require for each reported offset in $Q_1$
\begin{equation}\label{ta:reported}
 |\widehat s_{Ce}-u_a-L_e(\mathcal C X)|\le \delta_0/4,
                  \qquad u_a=\sqrt2 a ,
\end{equation}
with any prescribed fixed $\delta_0>0$.
\end{enumerate}

\begin{proposition}\label{ta:tails}
For $a\in I$ and sufficiently large $\sigma,t,R$ as above,
\[
  \mathbb P\big\{\max_{Q_{16R}}|DX|>U
            \ \text{or}\ |\widehat s_{Ce}-u_a|>\delta_0
                        \text{ for a report in }Q_1\big\}
               \le C\exp(-c\sigma^\delta)
\]
with a fixed $\delta>0$. One can take a union over polynomially many sites.
Choosing $\delta_0$ below the margin of $\sqrt2 I$ keeps
the reported offsets in the interval of agreement of the
scalar continuation except with this probability.
\end{proposition}

\subsection{Local tests annihilating rigid displacements}

In the comparison on boxes and on $\Lambda_R$, $D$ denotes
full vector differences on edges and $D_T$ denotes a simplex
gradient. The two norms are equivalent on a full lattice. On the event of the
strong chart bound, for every variation $h$,
\begin{equation}\label{ta:extend}
       \|S^{1/2}\mathcal C h\|^2\le C H_o''(X)[h,h].
\end{equation}
Indeed use the decomposition
$\mathcal C h=\mathcal C(h+z)-\mathcal C z$ in the minimum
formula for $S$. The second term costs at most $Cm\|z\|^2$
by boundedness of the least squares projection. To bound the
gradient of the first term, the Korn inequality on an
intermediate continuum box applied to the piecewise affine
interpolant of $p=h+z$ supplies a rigid displacement $r$ with
\[
 \|D(p-r)\|_{Q_{12R}}^2+R^{-2}\|p-r\|_{Q_{12R}}^2
          \le C\sum_{T\subset Q_{15R}}|\operatorname{sym}D_Tp|^2 .
\]
Take, for instance, the continuum box of radius $13R$ and
use norm equivalence on cells and scaling. This version of
Korn follows also by applying geometric rigidity to the identity
map plus $\epsilon p$, dividing by $\epsilon$ and taking the
limit. Replacing $r$ by $\Pi_{12R}p$ preserves the inequality
up to a constant, by projection and the inverse estimate on
affine functions. The product rule for differences then proves
\eqref{ta:extend}. The same argument on the complement gives
\eqref{ta:extend} with factor $C/\tau$.

Consequently any smooth test $f(\mathcal C X)$ with
$\|S^{-1/2}\nabla f\|\le L_0$ pointwise has
\begin{equation}\label{ta:mom}
 \|f(\mathcal C X)-\mathbb E f(\mathcal C X)\|_{L^p}
                    \le Cp L_0,\qquad 2\le p\le \sigma^2 .
\end{equation}
The inverse norm requires annihilation of constants.
Indeed the pointwise inverse metric bound for the derivative
uses the dual of \eqref{ta:extend}. Its square root has
$L^p$ norm at most $CL_0$ in this range since
$\tau^{-p/2}\exp(-t/P_*)\le1$ for sufficiently large $t$.
For $V=f-\mathbb E f$ apply Brascamp--Lieb to $|V|^{p/2}$
and H\"older to obtain
\[
 \|V\|_p^p\le \|V\|_{p/2}^p
                  +Cp^2L_0^2\|V\|_p^{p-2}.
\]
This implies $\|V\|_p^2\le\|V\|_{p/2}^2+Cp^2 L_0^2$.
Start with the centered variance bound and iterate. Integrability
and the tests follow by approximation using the weak quadratic
bound. For $f=L_e$, \eqref{ca:response} gives
$L_0=C\sigma^{-\delta}$. It remains to control its mean.

\subsection{Coupling to the ideal torus}

Use the stationary coupling of Lemma~\ref{en:local} with
$X'$ distributed according to $H_f$ on the mean-zero space
of $\Lambda_R$. Put
\[
 w=X-X',\quad y=y_f(\mathcal C X),\quad y'=y_f(X'),\quad
 z=y-y',\quad g=w+z,\qquad
 \widetilde g=\mathcal C X-X'+z .
\]
Here $w,g$ use the common chart only. For a cutoff $\chi$
there let $\Pi_\chi w$ be the best rigid displacement with
weights $\chi_i^2$. For cutoffs with a nonempty full-dimensional
inner box the fit is unique. The stationary identity gives
\begin{equation}\label{ta:stationary}
 \mathbb E\langle\chi^2(w-\Pi_\chi w),
                    \nabla H_o(X)-\nabla H_f(X')\rangle=0 .
\end{equation}
In fact the projected noises differ only by constants on the
chart. Differentiate the minimum weighted squared distance
to rigid displacements. Its derivative has zero pairing with
any rigid displacement, so the projected noises disappear,
and centering removes deterministic tilts.

For boxes $Q_s$ of radius at most $3R$ set
\[
 A(s)=\mathbb E\left(\inf_{A^t=-A}\sum_{ij\in E(Q_s)}
       |g_j-g_i-A(j-i)|^2+m\sum_{Q_s}|z_i|^2\right).
\]
For a subset $U$ use the notation $A(U)$ with both endpoints
of an edge required to lie in $U$. These quantities are
superadditive on disjoint sets. We have the crude bounds
\begin{equation}\label{ta:crude}
 A(3R)+\mathbb E\left(\|D(\mathcal C X)\|^2+
             \|DX'\|^2+\|y\|^2+\|y'\|^2\right)
                  \le C_\sigma R^8.
\end{equation}
For the first two gradients use the moment hypotheses, the
cutoff construction and the flat ellipticity bound with
Brascamp--Lieb. For the corrections, strong monotonicity of the minimization
equation with constant $m$ bounds $m\|y_f(x)\|$ by the
residual at zero correction. This residual is at most $C\|Bx\|$
by the scalar Hessian bound and vanishes at $x=0$.
Also $\mathbb E\|w-\Pi_\chi w\|_{Q_{3R}}^2\le C_\sigma R^{10}$
for cutoffs between zero and one, supported in $Q_{3R}$
and one on a box of comparable radius, by Poincar\'e and
norm equivalence on rigid displacements. For cutoffs on
smaller boxes of radii $s$ with comparable inner and outer
radii the same argument gives $C_\sigma s^{10}$ on their
supports.

For $R\le s\le2R$ take $\chi$ one on $Q_s$, zero outside
$Q_{s+h}$ with Lipschitz constant $C/h$,
$\sqrt R\le h\le R/4$. Also allow the same construction for
$\sqrt R\le h=s/4$ and $s\le R$. Write $J$ for the scalar
Hessian averaged on the segment between the two minimizing
offset arrays. Then
\[
 B^*JB\widetilde g=\nabla H_f(\mathcal C X)-\nabla H_f(X')
                         =-m z .
\]
Use \eqref{ta:drift} in \eqref{ta:stationary} and add the
identity from pairing the last equation with $\chi^2z$.
With $f=g-\Pi_\chi w$ this gives
\begin{equation}\label{ta:pair}
 \mathbb E\langle B(\chi^2 f),J B\widetilde g\rangle
      +m\mathbb E\|\chi z\|^2=O(C_\sigma R^{-15}).
\end{equation}
Indeed the force errors have $L^2$ norm at most $CR^{4-24}$
on the support, and the deterministic vectors drop out by
centering. In the periodic maximum norm of the primitive
coordinates truncate $J$ to distances $h/4$. The discarded
operator has norm at most $C_\sigma h^{-80}$ by the row and
column moments in Corollary~\ref{lh:list}. By \eqref{ta:crude}
the $L^2$ norms of $B(\chi^2 f)$ and $B\widetilde g$ are at
most $C_\sigma R^5$ and $C_\sigma R^4$, respectively. Thus
the induced error is at most $C_\sigma R^9h^{-80}$, absorbed
in \eqref{ta:pair} since $h\ge\sqrt R$. The truncated matrix
remains uniformly elliptic.

We have $Bf=B\widetilde g=Bg$ in $Q_{5R}$, since $B$
annihilates infinitesimal rigid displacements. Apply
\eqref{en:comm} with axial differences $B$ and the truncated
$J$ in \eqref{ta:pair}. Its proof uses only $Bg$ in the
commutator term and $\|Bg\|_{Q_{s+2h}}^2$ is bounded by
the first part of $A(s+2h)$ in expectation. The global
comparison \eqref{st:rigid} applied to $\chi f$ gives
\begin{equation}\label{ta:cacc}
 A(s)\le Ch^{-2}\mathbb E\|f\|_U^2+
         C_\sigma h^{-2} A(s+3h)+C_\sigma R^{-15},
\end{equation}
where $U$ is the transition region of $\chi$ enlarged by
one fixed stencil width. In the commutator term one can as
usual use zero extension of the gradient entries outside
$Q_{s+2h}$ since the truncated matrix uses only distances $h/4$.

First take $R\le s\le2R$. We claim that
\begin{equation}\label{ta:large}
                              A(R)\le C .
\end{equation}
Use the entire $Q_{s+2h}$ to bound the first term in
\eqref{ta:cacc}. On this box
\[
       \mathbb E\|Df\|^2\le C(1+\sigma^2/R^2) A(s+3h).
\]
Indeed fit a skew gradient to $Dg$ on the enlarged box
and choose the additive constant of the corresponding rigid
displacement $r$ to minimize $\|g-r\|$. Poincar\'e gives
$\mathbb E\|g-r\|^2\le CR^2 A(s+3h)$. By projection
$\|\chi(r-\Pi_\chi w)\|\le\|\chi(r-g+z)\|$, and the gradient
of an affine displacement on the larger box has norm bounded
by $CR^{-1}$ times its weighted norm on the smaller one.
This proves the assertion.

Partition into boxes of side comparable to $l=\eta h$
with $\eta>0$ a small fixed number. The average on such a box
of $w-\Pi_\chi w$ has variance at most
$C(l^{-6}+\sigma^2l^{-8})$. The row annihilates rigid
displacements, so on the first marginal we can evaluate it on
$\mathcal C X$. The average over the small box of $\Pi_\chi w$
has a matrix coefficient row of norm at most $CR^{-4}$ supported
on $Q_{3R}$ and reproduces constants. Indeed each member of a
weighted orthonormal basis for the rigid motions has sup norm
$CR^{-4}$ there, by rescaling the box. The dual norm calculation
in \eqref{en:project} thus bounds the squared $S$-dual norm
by $C(l^{-6}+\sigma^2l^{-8})$. Apply \eqref{ta:mom} on the
first marginal and the flat variance bound on the second.

Now estimate the within-box fluctuations of $f$ by Poincar\'e
on each small box, its means from $w-\Pi_\chi w$ by the variance
bound, and the means from $z$ by Jensen. Inserting these bounds
in \eqref{ta:cacc} gives
\[
 A(s)\le C_\eta (R/h)^8+
                (C\eta^2+C_\sigma/h^2)A(s+3h),
\]
using $\eta h\ge\sigma$. Choose $\eta$ small, then $R$ large
polynomially to make the last coefficient at most $2^{-26}$.
Iterate from $s=R$ with widths $h_j=R2^{-j}/12$, increasing
$s$ by $3h_j$ at each step until the next width would be less
than $\sqrt R$. The additive terms have a bounded geometric
sum, and the coefficient product is at most $CR^{-13}$ for
the crude bound \eqref{ta:crude}. This proves \eqref{ta:large}.

\subsection{Decay on the inner boxes}

We need the stronger conclusion
\begin{equation}\label{ta:hole}
                   A(\sqrt R)\le C R^{-\kappa}
\end{equation}
for some fixed $\kappa>0$. For $8\sqrt R\le u\le R$
use \eqref{ta:cacc} at $s=u/2$, $h=u/8$. Fix a small
constant $0<\theta<1/16$. Set $V=Q_u\setminus Q_{\theta u}$.
Take a rigid displacement $r_1$ fitting the gradient of $g$
on $V$, with its constant chosen by the mean there. By annular
Poincar\'e,
\[
 \mathbb E\|g-r_1\|_V^2\le C_\theta u^2 A(V).
\]
One can use the coordinate slabs of the box annulus with
comparable overlaps and the rectangular Poincar\'e inequality,
rounding the inner radius down. Let $r_2$ be the corresponding
fit for the full box. Then
$\mathbb E\|g-r_2\|^2_{Q_u}\le C u^2 A(u)$.
The affine difference $r_1-r_2$ has squared norm on $Q_u$
bounded by a fixed constant times its squared norm on
$Q_{3u/4}\setminus Q_{u/2}$. Consequently, using both fits,
\[
 \mathbb E\|r_1-r_2\|^2_{Q_u}
             \le C_\theta u^2 A(V)+C u^2 A(u).
\]
To compare the weighted fit of $w$ with $r_1$, choose a basis
of rigid displacements orthonormal for the weights $\chi^2$.
Each member has sup norm at most $C u^{-4}$. Pair the basis
with $w-r_1=g-r_1-z$. The contribution of $z$ to the sum
of squares is bounded by $\|z\|_{Q_u}^2$ and that of
$g-r_1$ on $V$ by $\|g-r_1\|_V^2$, up to fixed constants.
On $Q_{\theta u}$ the sum of squared pairings with $g-r_1$
is at most $C\theta^8\|g-r_1\|^2_{Q_u}$ by Cauchy--Schwarz.
Combining with the two fits and equivalence of norms on the
rigid subspace gives
\[
 u^{-2}\mathbb E\|f\|_U^2
 \le C_\theta A(V)+C(\theta^8+\sigma^2/u^2)A(u).
\]
Since $A(V)\le A(u)-A(\theta u)$, take $\theta$ small, then
$R$ large enough in \eqref{ta:cacc}. This gives
$A(\theta u)\le \rho A(u)+C_\sigma R^{-15}$ with a fixed
$\rho<1$. Iterate from \eqref{ta:large} until
$\sqrt R\le u<\sqrt R/\theta$. All the preceding steps
have $u\ge8\sqrt R$ since $\theta<1/16$.
Monotonicity then proves \eqref{ta:hole}, decreasing
$\kappa$ and enlarging the lower threshold on $R$.

For a central edge,
\[
 \mathbb E|L_e(\mathcal C X)-L_e(X')|^2
               \le A(\sqrt R),\qquad \mathbb E L_e(X')=0 .
\]
The first inequality uses $B\widetilde g=Bg$ and the second
identity uses translation invariance. Thus the mean is smaller
than $\delta_0/4$ in absolute value for large $R$. Apply
\eqref{ta:mom} with $p$ a sufficiently small multiple of
$\sigma^\delta$, decreasing $\delta$ to be at most one.
Markov's inequality gives the desired exponential bound.
Each raw increment has a centered log-concave distribution
and hence exponential tails on the scale of its standard
deviation. Thus $\mathbb P(\mathcal A^c)\le CR^8e^{-c\sigma}$
by a union bound. Equation \eqref{ta:reported}
proves Proposition~\ref{ta:tails}.

\subsection{Verification for the regular rule}

Use the iteration of Section~\ref{le:section} with $f=0$.
Take the finite scalar list first, to the operator accuracy
in the second hypothesis above, and use that same list in
the flat comparison. Take $R$ sufficiently large polynomially
in $\sigma$, so the propagation distance $L_{\rm it}$ and
the scalar range are much smaller than $\sqrt R$. Assume
any further weak regular terms in $H_o$ have total absolute
first derivative per input at most $R^{-40}$ and obey the
stated Hessian and moment requirements. A bound
$C_\sigma(\sigma^{-M}+t^{-\eta})$ suffices when $M$ can be
chosen after $R$, with fixed $\eta>0$ and the prefactor
polynomial fixed before $M$. Assume
$\max_{C\subset Q_{16R}}|R_C-I|\le\epsilon$, where
$\epsilon$ is sufficiently small inverse polynomially in
$1+\sigma+\tau^{-1}$.

Only the scalar and iteration stencils need to fit in this
chart. A regular correction $W_i$ from a previous change of
filling may read across its boundary, or be absent because
its own chart test fails. In either case the contribution to
the drift is bounded by the per-input first derivative bound
above, using the full list at the input. Its Hessian is absorbed
in the global weak lower bound. In the induction we use
\eqref{cl:hyp} only for the preceding levels. The sum over
them is bounded in Section~\ref{cl:sec}, with the range
weights included. Thus the collar width and the size test
for strong curvature can be fixed independently of the largest
earlier radius $R_i$.

Return to the simplex gradient operator $D$ of
Section~\ref{le:section} and put
$O_C=bR_C$, $G^0=O+DX$, $y_0=u_R(G^0)$.
By \eqref{le:growth}, on $\mathcal A$ the final iterate in
$Q_{8R}$ is bounded by $C_\sigma$. Without this restriction
its fixed moments there are bounded by $C_\sigma$ as well,
by the first hypothesis, log concavity and the polynomial
size of the propagation neighborhood. On the event
$\max_{Q_{16R}}|DX|\le t/P_*$ with a sufficiently large
polynomial denominator, \eqref{le:growth} puts the moved input
within $c_1\tau t$ of $tR_C$ throughout $Q_{15R}$.
Its polar rotations then differ from the common rotation by
at most $c'\sqrt\tau$ for sufficiently small $c'$. Apply
\eqref{le:ell} and \eqref{hx:strong}, spending half the weak
lower bound on this change of axes. The weak subgaussian
gradient bound and a union bound give failure probability
at most $\exp(-t/P_*)$ after increasing the polynomial in
this probability estimate.

Inside $Q_{7R}$ on $\mathcal A$ we have
\begin{align}
 m y_0+D^*(\mathcal U-J_R)'(O+D(X+y_0))
                              &=O(C_\sigma t^{-2}),\label{ta:res}\\
 \nabla H_o(X)+m y_0
                              &=O(C_\sigma t^{-2}+CR^{-40}).
                                                    \label{ta:force}
\end{align}
Indeed take the residual exponent in \eqref{le:resid} at least
four. The first line includes the error $EG^0$. In differentiating
the value the additional errors are $-D^*E^*y_0$ and
$D^*u_R'(G^0)^*r_R(G^0)$, as well as the weak terms. The same equations give fourth moment bounds $C_\sigma$
for individual observed forces. Use the moments on the
propagation neighborhoods for the iteration and the uniform
first derivative bound for the weak terms.

Extend $y_0$ by zero off $Q_{8R}$ to $\widetilde y_0$ on
$\Lambda_R$. For $Y=D(X+y_0)$ on the chart the axial
linearizations of all readings of an edge coincide, since
$Y$ is compatible. In the common axes,
\[
 |bR_Cr_e+L_{Ce}Y|-\sqrt2\,t
 =u_a+B_e(\mathcal C X+\widetilde y_0)
                  +O(C_\sigma(\epsilon+t^{-1})).
\]
The skew part subtracted by $\mathcal C$ has zero axial
difference. A length derivative differs from the axial one
by the same order, a normal derivative costs $O(1/t)$, and
the normals themselves differ from $n_e=r_e/\sqrt2$ by
$O(C_\sigma(\epsilon+t^{-1}))$. The scalar first derivatives
may thus be evaluated at the common linearized offsets and
the ideal normals at that cost with a polynomial factor, by
the absolute derivative sums in the finite list. All angular
cutoffs are in their agreement region. The projection penalty
has zero derivative since each array is compatible within its
cell. For the determinant subtract the affine jet before the
expansion. Replacing $R_C$ by $I$ in its residual derivative
now costs only $O(C_\sigma\epsilon)$ by the polynomial
expansion in $Y$. For $R_C=I$ the contribution under $D^*$
vanishes exactly in the interior by the signed volume identity
at $bI+Y$ and at $bI$. Summing the edge readings with weights
$\theta_{Ce}$ gives
\[
 D^*(\mathcal U-J_R)'(O+Y)
   =B^*F_0'(u_a{\bf1}+B(\mathcal C X+\widetilde y_0))
                               +O(C_\sigma(\epsilon+t^{-1}))
\]
on $Q_{7R}$. In this subsection $F_0$ denotes the chosen
finite list continuation.

Consequently the residual of $\widetilde y_0$ in the flat
equation is bounded by $C_\sigma(\epsilon+t^{-1})$ per site
of $Q_{7R}$. Its full norm is at most $C_\sigma R^4$ on
$\mathcal A$ by the cutoff bound and the scalar Hessian upper
bound, subtracting the zero-input equation. Apply
$(mI+B^*J B)^{-1}$ for the averaged Hessian between this
input and the true solution. Its operator blocks at distance
$l$ have norm at most $C_\sigma(1+l)^{-80}$. Indeed commute
the matrix with multiplication by distance to the row set
repeatedly up to order $80$. The commutators are bounded by
the corresponding absolute row and column moments. Commute
the identity of the matrix times its inverse and use
$\|(mI+B^*JB)^{-1}\|\le m^{-1}$ to prove the same bounds
for the inverse by induction. Restrict to rows in the first
set and divide the distant columns by the corresponding powers
of their distances. Thus
\begin{equation}\label{ta:verify}
 \|y_0-y_f(\mathcal C X)\|_{Q_{5R}}
         \le C_\sigma R^4(\epsilon+t^{-1}+R^{-80}).
\end{equation}
Choose $R$ polynomially large in $1+\sigma$ first to make
$C_\sigma R^{-76}\le R^{-30}/2$. Only then decrease
$\epsilon$ and increase the threshold on $t$ so the entire
right side is at most $R^{-30}$. Equation \eqref{ta:force}
gives \eqref{ta:drift} on $\mathcal A$ with $\beta=0$.
On $\mathcal A^c$ the $L^2$ error is bounded by a polynomial
in $1+\sigma$ times $\mathbb P(\mathcal A^c)^{1/4}$ by the
fourth moments and $\|y_f(x)\|\le C_\sigma\|Bx\|$. The displayed length estimate gives
\eqref{ta:reported} for the lengths of $O+D(X+y_0)$ with
room for any further error at most $\delta_0/8$.

\begin{corollary}\label{ta:stress}
Fix $\epsilon_1>0$, possibly a prescribed inverse polynomial
in $1+\sigma$. Use the regular rule hypotheses above, taking
$R$ sufficiently large for this accuracy before specifying
the weak force error. Take a collar of polynomial width
$C_\sigma$ about the pins, and $L$ larger than another such
polynomial.
Outside the collar,
\[
       |S_{R,T}-\bar S_T|\le\epsilon_1
\]
and Proposition~\ref{ta:tails} applies, apart from at most
$P_*\Omega_f$ exceptional simplices.
\end{corollary}
\begin{proof}
First work in a chart satisfying the hypotheses. For a unit
independent increment $M$ supported at one simplex of a central
cell $C$ in material axes,
let $\ell_{Ce}M=n_e\cdot L_{Ce}M$. The directional derivative
of the action before the sign change defining $S_{R,T}$ is,
up to $O(C_\sigma(\epsilon+t^{-1})+CR^{-25})$ in expectation,
the expectation of
\begin{align*}
 &\sum_{e\subset C}\theta_{Ce}\,\ell_{Ce}M\,
      \partial_e F_0(u_a{\bf1}+Bv_f(\mathcal C X))\\
 &\quad+\tau v_C(b/t)^6\Big(
    \operatorname{tr}A_C(M)\operatorname{tr}A_C(Y)
            -\operatorname{tr}(A_C(M) A_C(Y))\Big).
\end{align*}
Indeed repeat the local replacement preceding \eqref{ta:verify}
before applying the divergence. The projection penalty still
has zero gradient. Each reading of an edge has the same
linearized offset on the compatible increment $Y$. In the
independent derivative it is read from $C$ with probability
$\theta_{Ce}$. The constant cofactor cancels by $J_R$.
The displayed second line is the bilinear form of the
determinant at $bI$ after replacing $R_C^tY$ by $Y$ at cost
$C_\sigma\epsilon$. Higher terms cost $C_\sigma/t$ by the
moment bounds. Replacing the finite-iteration
correction in the offsets uses \eqref{ta:verify} and the row
bounds of the scalar Hessian. The remaining errors are as in
\eqref{ta:force}, and all replacements on the raw event hold
in expectation by the complementary tail estimates.

With $y'=y_f(X')$, $\mathbb E DX=0$ and $\mathbb E y'=0$,
the latter by translation invariance and the zero-sum equation.
Hence the second line contributes at most
$C_\sigma(R^{-\kappa/2}+R^{-25})$ by \eqref{ta:verify}
and the mass term of \eqref{ta:hole}. The first line may use
$X'$ in place of $\mathcal C X$ at cost $C_\sigma R^{-\kappa/2}$
by the same estimate on the axial differences throughout the
finite range. Repeat the comparison for a central cell of a
homogeneous torus of any sufficiently large size, using the
same auxiliary torus of side $100R$. Its gradient moments
are bounded by $C_\sigma$ by \eqref{un:cov}. The common formula
in terms of $X'$ cancels upon taking the difference. Choose
$R$ sufficiently large polynomially and take the homogeneous
limit to obtain the assertion.

To specify the collar, take width $C R$ in the original graph
and $L\ge C R$ with $C$ large enough in Lemma~\ref{sp:mask}
to cover $Q_{16R}$ and the fixed stencil layers. This works
also at an ordinary gluing surface, since the chart is on the
current carrier and the pins include all exceptional corners.
All constants used to choose $R$ above are fixed before
$\tau^{-1}$. The angular tolerance and the threshold on $t$
are chosen separately afterwards.
Failure of the common angular tolerance on a chart requires
at least $c\epsilon^2/R$ in the sum defining $\Omega_f$ on
that chart, since a path of length $CR$ compares the two
rotations through site frames. Summing over centers with
overlap at most $CR^8$ gives the stated exception count.
The exception estimate after Proposition~\ref{un:main} gives
the same count for the second moment requirement, enlarged
to the whole chart by polynomial growth.
\end{proof}

\guide{Absolute estimates for the signed density}

\section{Localizing scalar tangents and axial responses}
\label{hs:section}

Use the edge distance in the line graph of a fixed ambient
graph. For an edge set $B$ let $B_L$ be its closed
$L$-neighborhood in this metric, restricted to the edges used
as variables. Distances may be measured before edge deletion.

\subsection{Interpolating the point of tangency}

Let $F$ be a twice continuously differentiable function of
scalar edge readings and $T(r;y)=F(r)+\nabla F(r)\cdot(y-r)$.
Assume at the arguments in question that
\begin{equation}\label{hs:ell}
 cI\le F''\le CI,\qquad
 \sup_e\sum_f |F''_{ef}|\le Q,\qquad
   F''_{ef}=0\quad\text{for }\operatorname{dist}(e,f)>L_0,
\end{equation}
where $Q,L_0\ge1$.

\begin{lemma}\label{hs:cut}
Given an even integer $k\ge4$, for $L\ge C_{k,c}\sqrt Q\,L_0$
there is a diagonal matrix $0\le d\le I$, zero on $B$ and
identity off $B_L$, such that
\[
 T(r+d(y-r);y)\ge T(r;y)
       -C_{k,c}Q^{k/2}(L_0/L)^k\sum_{e\in B_L}|r_e-y_e|^2 .
\]
It suffices to have \eqref{hs:ell} on the segment joining
the two points of tangency. The evaluation $y$ itself need
not be in the domain.
\end{lemma}

\begin{proof}
Set $x_e=\min(1,\operatorname{dist}(e,B)/L)$ and
$d_e=x_e^k/(x_e^k+(1-x_e)^k)$, taking $d=I$ for $B$ empty.
Write $h=y-r$, $a=I-ud$, $J=F''(r+udh)$ for $0\le u\le1$.
The derivative of $T(r+udh;y)$ with respect to $u$ is
\[
 \langle ah,Jdh\rangle
  =\langle\sqrt{ad}\,h,J\sqrt{ad}\,h\rangle
    +\tfrac12\sum_{e,f}J_{ef}h_eh_f
                  (\sqrt{a_ed_f}-\sqrt{a_fd_e})^2 .
\]
The functions $\sqrt d$ and $\sqrt{1-d}$ of $x$ have
derivatives bounded in modulus by $C_k x^{k/2-1}$. Moreover
$z\mapsto\sqrt{1-u+uz^2}$ is $1$-Lipschitz on $[0,1]$, so
the squared difference is bounded by a constant times the
squared increments of the two square roots just estimated.
On pairs with $J_{ef}\ne0$ one has $|x_e-x_f|\le L_0/L$.
Thus, writing $\eta=L_0/L$, the squared difference is at
most $C_k\eta^2(x_e+\eta)^{k-2}$ and likewise with $f$ in
place of $e$. Use $x_e^k\le d_e$, symmetry and
$2|h_e h_f|\le h_e^2+h_f^2$ to bound the second term by
\[
 C_k Q\sum_e h_e^2
          \big((L_0/L)^2 d_e^{1-2/k}+(L_0/L)^k\big).
\]
The integral of the first term is at least
$(c/2)\sum_e d_e h_e^2$. It absorbs the full loss on $d_e=1$
under the stated choice of $L$. Elsewhere use Young's inequality
to absorb the variable part with a remaining coefficient at
most $C_{k,c}Q^{k/2}(L_0/L)^k$.
\end{proof}

\subsection{A force representation for one scalar observation}

Use a full torus $E_8/nE_8$ and let $A$ denote the
operator of normal differences in the ideal unit directions,
called $B$ in Section~\ref{st:sec}. For a given $s_*=\sqrt2 a$
let $F_0$ be the clipped scalar energy of \eqref{ca:ideal},
using the finite list at radius $l$ in place of the full one.
Assume $l$ a sufficiently large fixed power of $1+\sigma$, and
the torus large enough to contain the balls of the full retained
terms. On the observation $X$ define
\begin{equation}\label{hs:ref}
 M_0(X)=\mathop{\rm argmin}_M
 \left\{ F_0(s_*{\bf1}+AM)+\tfrac m2\|M-X\|^2\right\},
 \qquad S(X)=s_*{\bf1}+AM_0(X).
\end{equation}
The mass gives uniqueness. Adding a constant vector to $X$
leaves $S(X)$ unchanged. The scalar Hessian satisfies \eqref{hs:ell}
with $L_0=Cl$ and $Q$ polynomial in $1+\sigma$, by
\eqref{hx:transfer}, the clipping construction, and the
absolute row bounds. For the Hessian $J$ at any scalar input
we have
\begin{equation}\label{hs:finite}
       \|J-J_{\rm exact}\|_{2\to2}\le C_N\sigma^{-N}
                   \qquad\text{for every fixed } N ,
\end{equation}
where the exact Hessian uses the full list at the same input.
Indeed use the tails of Corollary~\ref{lh:list} with the
first derivative tail also, since the diagonal part uses
the second derivative of the clipping map. In that corollary
the power of $\sigma$ is affine in the decay exponent, so the
lower bound on the power defining $l$ can be fixed before $N$.

For an edge $e$ and its unit vector $\mathbf e_e$ in the scalar
edge space let
\[
      w_e=(I+\sigma^2A^*J A)^{-1}A^*\mathbf e_e .
\]
By Proposition~\ref{re:prop} there is a fixed $\gamma>0$ with
\begin{equation}\label{hs:gain}
     \|(A^*A)^{-1/2} w_e\|_2+\sigma\|w_e\|_2
                                     \le C\sigma^{-\gamma}.
\end{equation}
Here the inverse acts on the complement of translations.
For completeness, the exact Hessian has the form
$\alpha A_0\alpha+V$ required for that proposition by the
calculation at \eqref{ca:ideal}, where $A_0$ is the exact
unclipped centered Hessian. The equivalence to the stated
norm uses \eqref{st:rigid}. For the perturbation let
$w=(I+\sigma^2 A^*J A)^{-1}A^*p$. Pairing with $w$ gives
$\sigma\|w\|+\sigma^2\|Aw\|\le C\|p\|$,
and $w=A^*(p-\sigma^2 JAw)$ bounds the inverse norm by
$C\|p\|$. Use the resolvent identity with
$p=\sigma^2(J_{\rm exact}-J)Aw_{e,{\rm exact}}$ and
\eqref{hs:finite}. This proves the bound. For observations
$X,Y$ write $w_e$ also for the integral of these vectors
with $J=F_0''(S((1-u)X+uY))$ over $0\le u\le1$.
Implicit differentiation in \eqref{hs:ref} gives
\begin{equation}\label{hs:test}
                   S_e(Y)-S_e(X)=\langle w_e,Y-X\rangle .
\end{equation}

\begin{lemma}\label{hs:rep}
Suppose $l'\ge C(1+\sigma)^4L_0$ and the torus has shortest
period at least $10 l'$. For each such averaged $w_e$ there is
an edge field $p_e$ with $w_e=A^*p_e$ and
\begin{align}
 \|p_e\|+\sigma\|w_e\|&\le C\sigma^{-\gamma},\label{hs:localized}\\
 \|\mathbf1_{\{\operatorname{dist}(\cdot,e)>s\}}p_e\|+
   \sigma\|\mathbf1_{\{\operatorname{dist}(\cdot,e)>s\}}w_e\|
     &\le C(1+\sigma)^2 e^{-c s/((1+\sigma)^2 L_0)}
                                  \qquad(s\ge l').\label{hs:fast}
\end{align}
\end{lemma}

\begin{proof}
Work first at a single input. The field
$p^0=\mathbf e_e-\sigma^2JAw_e$ satisfies $A^*p^0=w_e$.
It obeys the tail bound even for $s\ge0$.
Indeed $T=I+\sigma^2 A^*J A$ satisfies
$I\le T\le\Lambda I$, $\Lambda=C(1+\sigma)^2$, and has
range $C L_0$. In
\[
 T^{-1}=\Lambda^{-1}\sum_{j\ge0}(I-T/\Lambda)^j
\]
the terms with $j<c s/L_0$ vanish between sets at distance
$s$. The tail has operator norm at most $C e^{-cs/(\Lambda L_0)}$. The additional factors $JA$
cost a fixed enlargement by $CL_0$, covered by changing $C$.
This inverse bound works also for an averaged Hessian.

Use nested primitive coordinate boxes $Q_j$ centered at an
endpoint of $e$, of radii $jr$ for $j=1,2,3,4$, with
$r=\lceil (1+\sigma)^4L_0\rceil$. The fixed factor in the
lower bound on $l'$ places the boxes strictly inside distance
$l'$. Let $E_j$ denote the internal edges of $Q_j$, and let
$A_4$ be the normal differences on $E_4$ with free values
on $Q_4$. Regard $\mathbf1_{E_1}p^0$ as a vector on $E_4$.
Replace this part by its orthogonal projection onto
$\operatorname{ran} A_4$, retaining the entire remainder of
$p^0$ including on $E_4\setminus E_1$. The discarded vector
lies in $\ker A_4^*$, so this procedure preserves the vertex
force. The remainder retained has norm at most
$C\sigma^{-\gamma}$ by the exponential bound.

To control the projection, any displacement $h$ on $Q_4$
admits an extension $\widetilde h$ to the torus that agrees
on $Q_1$ up to a rigid infinitesimal displacement and satisfies
$\|A\widetilde h\|\le C\|A_4 h\|$. In fact on a continuum box
of radius $5r/2$ the symmetric gradient of the interpolant
is controlled in squared integral by $\|A_4h\|^2$. This follows
from Lemma~\ref{hx:projections} at $tI$ and summing
the cells, all of which lie in $Q_4$. For the interpolant
$v$ apply geometric rigidity
\cite[Theorem 3.1]{en:FJM} to $x+\epsilon v(x)$ on the box,
with a constant independent of $r$ by rescaling. The rotation
$R_\epsilon$ satisfies $|R_\epsilon-I|=O_v(\epsilon)$.
Along a subsequence $(R_\epsilon-I)/\epsilon$ tends to a
skew matrix $B$. Dividing the estimate by $\epsilon$ and
passing to the limit gives
$\|\nabla v-B\|_2\le C\|\operatorname{sym}\nabla v\|_2$,
since $\epsilon^{-1}\operatorname{dist}(I+\epsilon\nabla v,SO(8))$
converges to $|\operatorname{sym}\nabla v|$ and is dominated
by $|\nabla v|$. By Poincar\'e and equivalence of the integrated and
nodal norms on cells, after subtracting one rigid displacement
we have
\[
    \sum_{ij\in E_2}|h_i-h_j|^2+r^{-2}\sum_{i\in Q_2}|h_i|^2
                                                \le C\|A_4 h\|^2 .
\]
Multiply by a cutoff equal to one on $Q_1$, vanishing before
the boundary of $Q_2$, with increments bounded by $C/r$.
Extending by zero proves the claimed extension estimate.
The extra space between the two inner boxes and the outer
box avoids any rigidity assertion on cells cut by the boundary.

Consequently
\[
 |\langle\mathbf1_{E_1}p^0,A_4 h\rangle|
 \le |\langle w_e,\widetilde h\rangle|
      +\|\mathbf1_{E_1^c}p^0\|\|A\widetilde h\|
 \le C\sigma^{-\gamma}\|A_4 h\|
\]
by \eqref{hs:gain}. This proves the projection bound by duality.
All modifications are within distance $l'$, so the tail bound
persists. Integrating these representatives along the observation
segment completes the proof.
\end{proof}

On a torus of side $500l'$ the errors from cutting these tests
at distance $l'$ against any polynomially bounded inputs decay
faster than any fixed inverse polynomial in $\sigma$, for
fixed polynomial choices of $l'$ and $H$ with the required
lower bound on $l'$. This follows directly from
\eqref{hs:fast}, since $l'/((1+\sigma)^2L_0)\ge c(1+\sigma)^2$.

\section{A local upper bound for integrated contact defects}
\label{hp:sec}

The patch has two boundaries. At its artificial outer boundary
we shift the observation centers to match a locally centered
auxiliary law. At the geometric pins we keep every crossing
contact until the scalar tangent has bounded slopes. These
two steps give the matrix estimate of Proposition~\ref{hp:point}.
Lemma~\ref{hp:convert} applies it to the signed expansion.

Use thermal coordinates, $m=\sigma^{-2}$ and the kernel radii
of Section~\ref{rc:section}, with $R=R_+$ and $H\ge C R$.
Let $V,E_{\rm all}$ be the carrier vertices and edges.
Use a price mask $P$ (possibly empty) and set
\[
 \begin{aligned}
 P'&=\{x\in P:\operatorname{dist}(x,V\setminus P)=1\},\\
 E_f&=\{ij\in E_{\rm all}:\{i,j\}\not\subset P\},\qquad
 E_{PP}=E_{\rm all}\setminus E_f .
 \end{aligned}
\]
The patch graph has vertices $(V\setminus P)\cup P'$ and edges $E_f$.
Here $D$ denotes the entire retained interior in this graph,
including $P'$. Thus in the application it is
$D_{\rm all}\setminus(P\setminus P')$. No site of $P'$ is
adjacent to the exterior of $D$ in the patch graph. Write
$D_r$ for its closed graph $r$-neighborhood and put
\[
                   U=D_{3L},\qquad \Omega=D_{10L}.
\]
All short list formulas use ambient balls as in
Section~\ref{co:sec}. The distance from a site outside $D$
to $D$ in the patch graph is also its ambient distance to
$D_{\rm all}$, since the first site reached in $D_{\rm all}$
must belong to $D\setminus P'$. In particular this distance
changes by at most one along any patch edge. Use induced edges
at the artificial outer boundary. A component
lying entirely in $\Omega$ has no such boundary. In conditional
integrals we call all sites of $D$ pins, but only $P$ is fixed
for the displacement variations in the matrix comparison.

Let $l$ be the finite scalar range of Section~\ref{ob:sec}.
At each site of $\Omega$ we use an ordinary chart through $Cl$,
including the short chart required by Section~\ref{co:sec}.
At the outer interface and on the exterior part of the patch
we require charts through $CL$. The matching width $L$ is
large compared with $l$ and the iteration radius, and small
compared with the global torus size. Write $P_j=P_j(\sigma,R,H)$
for polynomial bounds and $P(\sigma)$ for bounds independent
of $H$. Let $\zeta_l$ bound the scalar truncation errors and
the per-center localization errors of Lemma~\ref{co:compact},
\eqref{co:point} and \eqref{co:gauge} at radius comparable to $l$
with $\lambda=0$. Take $l$ a sufficiently large power of $\sigma$.
Then $\zeta_l=O_N(\sigma^{-N})$ for every fixed $N$, by using
a sufficiently high order for each $N$ in the estimates of
Sections~\ref{co:sec} and~\ref{ob:sec}.
For any required fixed $j$ our local errors are bounded by
\begin{equation}\label{hp:err}
 \mathcal E=|\Omega|\,\epsilon_j,\qquad
 \epsilon_j=P_j\big(L^{-j}+t^{-1/2}
                            +e^{-cR_-^2/\sigma^2}+\zeta_l\big).
\end{equation}
The polynomial has no dependence on $L,t$. Take $L$ sufficiently
large polynomially in the other cutoffs, then $t$ sufficiently
large polynomially, in particular $t\ge L^4$. We may use larger
spatial powers and decrease $c$ in deriving \eqref{hp:err}.
Costs at missing contacts will be recorded separately.

\subsection{Calibrating an artificial boundary}

Use a background $M$ for observations $Y$ and put $d_i=Y_i-M_i$.
On $\Omega\setminus D$ and its incident pins assume
$|d_i|\le C_0\sigma^2\le R_-/100$. Assume regular background offsets on all edges
with an endpoint outside $D$ in $\Omega$, namely
\[
 M_j-M_i=(\sqrt2\,t+q_e)n_e,\qquad a\le q_e\le b .
\]
Here and below additive period shifts are understood in differences.
On interior edges use fictitious $q_e\in[a,b]$ and unit normals
$n_e$ obeying the local angular condition in
Section~\ref{hc:sec}. These may be the clipped offsets and actual
directions of the background. On all edges of $\Omega$ assume
$||Y_j-Y_i|-\sqrt2\,t|\le C H$ and $|d_i|\le P_j$.
Let $b^\Omega$ be the centering tilt of the linear law on
$\Omega$ with parameters $q,n$. On the outer part
$\Omega\setminus D_{2L}$ suppose
\begin{equation}\label{hp:tilt}
 |m d_i-b_i^\Omega|
 \le P_j\left(t^{-1}+(1+\operatorname{dist}
           (i,\Omega^c))^{-j}+L^{-j}+\zeta_l\right).
\end{equation}
Assume $|m d_i|\le C$ there. The estimate follows, for example,
when $md$ agrees locally with the corresponding larger-graph
tilt, by Proposition~\ref{lh:main}. Distance to an empty
complement is infinite.

For the actual patch use the original compact kernel
$\exp(-m|X_i-Y_i|^2/2-h(|X_i-Y_i|^2/R_i^2))$
at sites in $D_{6L}$. Farther out replace its center by
$\widehat Y_i=M_i+\sigma^2 b_i^\Omega$, and multiply it by
\begin{equation}\label{hp:comp}
          \exp\{m(|\widehat Y_i-M_i|^2-|d_i|^2)/2\}.
\end{equation}
Impose the original curved hard constraints throughout $\Omega$.
Call the resulting integral $Z_{\rm a}^\Omega$, allowing an
additional nonnegative weight $W_{\rm pin}(X_D)\le1$ on the pins.
Assume the permanent boundary geometry of
Lemma~\ref{gr:feasible}, so the exterior conditional
law admits its strictly feasible background for all choices
of pins on their kernel supports. The variable-radius version
of Section~\ref{hc:sec} is used here as in Section~\ref{dc:section}.
The only changes of observations are in the outer shell, at
distance larger than the grid neighborhoods from the boundary
pins. Take $C_0$ in the observation checks also larger than the
uniform bound in \eqref{he:pressure} on this slab. Then
$|\widehat Y_i-M_i|\le C_0\sigma^2$ and the same feasible
positions near the pins still work. The weight $W_{\rm pin}$
can couple all sites of $D$.

For the comparison integral $Z_{\rm c}^\Omega$, use the auxiliary
wall formula \eqref{hc:wall} everywhere with the parameters $q,n$
and $\lambda=1/(\sqrt2\,t)$ in variables $u=X-M$. Use tilt $b_i^\Omega$
and compact center $\sigma^2b_i^\Omega$ in these variables at
every vertex, with outside factor $\exp(-m|d_i|^2/2)$.
This comparison has no restrictions from $W_{\rm pin}$. For specificity
divide both integrands by the same product of compact kernel
normalizers, and set
\[
 F^\Omega(q,n)=4|\Omega|\log(2\pi\sigma^2)
                      -\inf_b\log Z_{\rm lin}^\Omega(q,n,b)
\]
with $Z_{\rm lin}^\Omega$ the unnormalized integral of
Section~\ref{lh:sec}. The log difference between the Gaussian
and compact kernel normalizers is bounded by
$C|\Omega|\exp(-cR_-^2/\sigma^2)$. The
shifted estimates \eqref{co:point} and \eqref{co:gauge},
after summing over all centers, give
\begin{equation}\label{hp:compvalue}
 -\log Z_{\rm c}^\Omega
    = F^\Omega(q,n)+\tfrac m2\sum_{\Omega}|d_i|^2+O(\mathcal E).
\end{equation}
The same convention is used for the Gaussian constant throughout.

In the actual integral keep $X_D$ fixed and give the conditional
integral over $\Omega\setminus D$ its genuine ordered
log-insertion list with every edge meeting that free set.
Use the uniform average of relative orders, and include all
one-site no-edge log integrals and scalar factors
\eqref{hp:comp}. At a pin include the log of its normalized
kernel before integration. Apply \eqref{ga:shift} on the
conditional graph, selecting all free centers of distance
greater than $3l+10$ from $D$. The shift inputs there are
$q,n$ and the site tilt
\[
   b_i^{\rm a}=
   \begin{cases}
       m d_i,& i\in D_{6L},\\
       b_i^\Omega,& i\notin D_{6L}.
   \end{cases}
\]
In the auxiliary system use the genuine insertion list on
the unpinned graph, with all site logs and outside factors
included. Use \eqref{ga:shift} with every center selected at
tilt $b^\Omega$. Both shifts use their own induced graph
through the boundary of $\Omega$. In each shifted list split
the edge terms equally between their endpoints, including
fixed endpoints in the conditional case. Write $l_i^{\rm a}(X_D)$
and $l_i^{\rm c}$ for the resulting site lists.
Let $W_*(X_D)$ be $W_{\rm pin}$ times the indicators on
edges with both endpoints in $D$.

\begin{lemma}\label{hp:ratio}
The lists satisfy
\[
 \log\frac{Z_{\rm a}^\Omega}{Z_{\rm c}^\Omega}
 =\log\int W_*(X_D)
       \exp\left\{\sum_{i\in U}
                (l_i^{\rm a}(X_D)-l_i^{\rm c})\right\}\,dX_D
                  +O(\mathcal E),
\]
whenever the actual patch integral is positive. The comparison
integral is always positive, and if $Z_{\rm a}^\Omega=0$ the
displayed pin integral also vanishes. For positive actual
mass let $N_i$ denote the mean of $X_i$ in the normalized
actual patch integral. Then on
$\Omega\setminus U$,
\begin{equation}\label{hp:mean}
 |N_i-M_i|\le
 P_j\left(L^{-j}+\zeta_l+t^{-1/2}+e^{-cR_-^2/\sigma^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Fix any admissible pins. In the radius-$(5l+30)$ ball at a site outside $U$
there are no pins. Both lists select every center there and
use the same walls relative to $M$. The tilts differ by at most
\[
                    P_j(L^{-j}+t^{-1}+\zeta_l).
\]
Indeed unchanged sites there lie outside $D_{2L}$ and at
distance at least $4L$ from $\Omega^c$, so \eqref{hp:tilt}
applies. At changed sites the kernels agree exactly in
the two descriptions by \eqref{hp:comp}. At a site with
the original center the unshifted one-site logs are zero
and $\sigma^2|b_i^\Omega|^2/2-m|d_i|^2/2$ respectively,
with difference bounded by the same order.

Apply Lemma~\ref{co:compact} to restrict the unshifted
insertion increments at incident edges to their radius-$l$
balls with the same relative order. The actual law has the
required feasible positions by Lemma~\ref{gr:feasible},
using the allowed margin also at the changed centers since
$|\sigma^2 b_i^\Omega|\le R_-/100$. The auxiliary law uses
positive offsets on the whole graph. On the balls interpolate
the tilts and corresponding centers, at polynomial cost per
parameter by \eqref{hc:umoment}. There are $O(l^8)$ parameters.
The additional redistribution terms differ by the same
order by Lemma~\ref{ga:loc} and the finite sum in
\eqref{ga:A}. Thus the sum outside $U$ costs $O(\mathcal E)$
uniformly in the pins. The two full sums are unchanged by the
respective shifts, so exponentiation and integration give
the stated ratio.

For the conditional mean outside $U$ the same restriction
and interpolation compare with the unconditioned auxiliary
mean, using \eqref{hc:umoment} for the derivative of the
normalized expectation. By \eqref{co:point} that auxiliary
mean of $X_i-M_i$ is $O(\epsilon_j)$. Integrating the uniform
estimate over the accepted pins gives \eqref{hp:mean}.
\end{proof}

\subsection{The actual mean}

For the actual patch of positive mass define
\[
 s_e=|N_j-N_i|-\sqrt2\,t,\quad \nu_e=(N_j-N_i)/|N_j-N_i|,\quad
 \bar s_e=s_e+C R^2/t .
\]
Then $-C R^2/t\le s_e\le C H$, and $C$ in $\bar s_e$ can be
chosen to give strictly positive entries. In checking the
local angular condition, extend $N$ by $Y$
at missing vertices of the surrounding ordinary stars.
Only the ordinary stars traversed by the tested edges are
needed. Assume $d_C(Y)\le CH$ there in thermal units, using
the actual observations even when the continuation resets
a cell.
Then $d_C(N)\le CH$ as well, since each mean differs from
its observation by at most $C R$, including in the shifted
shell. Propagation across the stars puts the normals in the
required angular domain for large $t$. One has
\begin{equation}\label{hp:actual}
 -\log Z_{\rm a}^\Omega
 \ge F^\Omega(\bar s,\nu)+\tfrac m2\sum_\Omega|N_i-Y_i|^2
                                          -O(\mathcal E).
\end{equation}
Indeed $|X_i-N_i|\le 2R$ by compactness of the individual kernel.
Taylor expansion of the length in the actual hard constraint
gives $s_e+\nu_e\cdot((X_j-N_j)-(X_i-N_i))\ge-C R^2/t$.
Taking expectations proves the lower slack bound. Let
$\mu$ denote the actual law of $X-N$. The supporting
polyhedron with offsets $\bar s$ contains a ball about zero,
so its Gaussian tilt exists by coercivity at this finite
volume. Comparing $\mu$ to that centered law by nonnegativity
of relative entropy gives
\[
  \mathsf h(\mu)-\tfrac m2\mathbb E|X-N|^2
      \le 4|\Omega|\log(2\pi\sigma^2)-F^\Omega(\bar s,\nu) .
\]
Here $\mathsf h$ denotes differential entropy. The tilt pairs
to zero, and the log of every barrier factor and of
$W_{\rm pin}$ is nonpositive. Replacing the Gaussian
normalizers by the compact ones costs $O(\mathcal E)$.
The remaining quadratic cost of the mean differs from the
one in \eqref{hp:actual} by
$m\sum_{i\notin D_{6L}}(Y_i-\widehat Y_i)\cdot(N_i-M_i)$
by expansion of the squares and \eqref{hp:comp}.
This is $O(\mathcal E)$ by \eqref{hp:mean}.

\subsection{The scalar comparison on the patch and its collar}
\label{hp:scalar}

We specify the auxiliary offsets and normals and compare the
two patch integrals using convexity. A site fixed when forming
the conditional integral need not be fixed in this comparison.
Displacement variations vanish only on the price mask $P$,
and every crossing contact from $P'$ is kept in the scalar law.

Let $\mathcal C$ be the regular cells, including the regular cells
of $K_P$. Use the independent gradient scheme of
Section~\ref{le:section} on these cells with $D$ denoting the
gradient when applied to displacements. It acts on variations
vanishing on $P$. The set denoted by $D$ in patch subscripts is
the retained set, including $P'$. For $C\notin K_P$ take
$G_C=D_CY$ and for $C\in K_P\cap\mathcal C$ reset $G_C$ to
$b R_C$, where $b=t+a$ is the calibrated spacing and $R_C$ is
any prescribed rotation. These last inputs are the same in all
profiles. The values at the pinned vertices in the actual map
are unchanged. Write
\[
 u_Y=u_+(G),\quad V_M=G+Du_Y,\quad M=Y+u_Y,\qquad d_i=-u_{Y,i}.
\]
Here and throughout set the displacements equal to zero on $P$.
Each $e\in E_f$ has common readings from all its incident cells
at $V_M$. With $s_e(V_M)=|M_j-M_i|-\sqrt2\,t$, take
\[
            q_e=k_0(s_e(V_M)),\qquad
            n_e=(M_j-M_i)/|M_j-M_i|
\]
on the patch edges, using the prescribed lifts. Fix a closed
interval $I$ containing $I_{\rm good}$ in its interior and
contained with a margin in $(a',b')$ from
Section~\ref{hx:section}. We write $[a_{\rm lo},a_{\rm hi}]$
for the larger interval $[a,b]$ of that section when both
notations are in use.

We require the retained geometric bounds $d_C(Y)\le2H$ in
the patch and the needed buffers off $K_P$, also on the
unmarked part of the mask adjacent to the free vertices, and
the passing checks on the exterior of the retained set and its
incident pins. Take the compulsory width large compared with the
short chart radii. For the moment use that $|u_{Y,i}|$ in this
patch is bounded by a polynomial in $1+\sigma+H$, and that on the
exterior of $D$ and at its incident pins the passing checks
apply to $M,Y-M$. These conditions are used in the conversion
from the initial expansion. Thus at the affected cells $V_M$
is in the inner tube of \eqref{hx:diag} for $t$ sufficiently
large polynomially. In the ordinary neighborhoods not meeting
the price mask the short angular cutoffs equal one. Indeed the
relative rotation error in adjacent cells is at most the
polynomial distortion divided by $t$ by agreement on their
common facet. At cells of the patch meeting $P$ the argument
about the normal directions uses the actual values $Y$ in the
unmarked neighbors even on $K_P$. No angular assertion across a
reset is needed for the continued energy.

\paragraph{Checking the outer tilt.}
In $\Omega\setminus D_{2L}$ the residual equation gives
\[
       m d=D^*\mathcal U'(V_M)-EG-r_+(G).
\]
The last two terms cost $P(\sigma)t^{1-\kappa}$ per site by
\eqref{le:resid}, since the local inputs have norm $O(t)$.
The determinant force cancels at interior sites of this ordinary
region by the facet formula, and the incompatibility terms have
zero derivative. Each length derivative on a site variation
equals the normal difference with row $A_e$ at the chosen normal,
regardless of the incident cell selected. The diagonal quadratic
and its subtraction therefore cancel after summing the incidences.
Explicit derivatives through the normal vectors cost
$P(\sigma)/t$ by Corollary~\ref{lh:list}. The remaining force
is $A^*$ applied to the scalar derivative of the finite
negative log list. By \eqref{he:pressure} this is the centering
tilt when the list is replaced by the exact centered negative log
integral on the patch. The cost of this replacement at $i$
is at most
\[
     P_j(1+\operatorname{dist}(i,\Omega^c))^{-j}+\zeta_l .
\]
Indeed terms shorter than both $l$ and a sufficiently small
fraction of the indicated distance are identical, including all
their incidences at $i$. Sum the remaining tails of the two lists
by Corollary~\ref{lh:list} and the patch extension used for
\eqref{co:gauge}. At bounded distances use the individual
bounds. This verifies \eqref{hp:tilt}.

\paragraph{The diagonal and determinant subtractions.}
Use the notation
\begin{equation}\label{hp:g}
 j(v)=U_s(v)=\tfrac\lambda2(v-b_0)^2+W(v),\qquad
           g(v)=j(v)-\tfrac\lambda2(k_0(v)-b_0)^2
\end{equation}
from Section~\ref{hx:section}. The letter $\lambda$ here denotes
the scalar quadratic coefficient. In particular $g$ vanishes
on $[a',b']$. Use $C_P^0$ of \eqref{sp:subtract} and put
\begin{align}
 C_{\rm sub}
  &=C_P^0-\tau\sum_{C\in K_P\cap\mathcal C}\mathcal D_C(G_C)
              +\sum_{\substack{e\in E_f\\e\text{ meeting }D}}
                             g(s_e(V_M)),\label{hp:pinpart}\\
 H_1(Y)
  &=\mathcal H(G)-C_{\rm sub}
                   -\log(Z_{\rm a}^\Omega/Z_{\rm c}^\Omega).
                                                        \label{hp:insert}
\end{align}
The unshifted function $\mathcal H$ here is that of
Section~\ref{le:section}, before adding the corrections
\eqref{ob:correction} or any later terms. With the present
convention the energy excluding the physical pressure and these
corrections is compared to
$H_1(Y)-\tau\sum_{C\in\mathcal C}\mathcal D_C(G_C)$.
The reset determinant is thus added and subtracted exactly.
Also
$\sum_{\mathcal C}\mathcal D_C(G_C)=
\sum_{\mathcal C}\mathcal D_C((G+Du)_C)$
for all $u$ vanishing on $P$ by \eqref{sp:null}. For each
edge with both ends pinned incident to a cell outside $K_P$,
the corresponding $j$ term in this cell is subtracted in
full by \eqref{sp:subtract}. The corresponding scalar interaction
is bounded after clipping. No cost of order $H^2$ is needed
for a pinned edge.

\paragraph{The profile for the tangent comparison.}
Use the actual mean $N$ of the positive patch integral. Put
\[
 u_{1,i}=
 \begin{cases}
     N_i-Y_i,& i\in D_{5L}\setminus P,\\
     u_{Y,i},&\text{otherwise},
 \end{cases}
                    \qquad V_1=G+Du_1 .
\]
Thus $u_1=0$ on $P$, including $P'$. At the affected nonreset
cells $d_C(V_1)\le C H$, by the support of the observation
kernels and the passing bounds near the outer division. In the
matching region beyond $D_{3L}$ the actual mean obeys
\eqref{hp:mean}. In particular the difference of $V_1,V_M$
costs at most $C\epsilon_j$ per cell there with the margins
below, including cells crossing $D_{5L}$.

Measure distances of edges in the original line graph. Use
only active edges as scalar variables and let $B$ consist of
all active edges of $E_{PP}$ and the edges in $E_f$ meeting
$D_{4L}$. Define $B_L$ to be its closed $L$-neighborhood
among active edges. Then
\[
  B_L\setminus B\subseteq E_f,\qquad
  |B_L|\le C(|P|+|\Omega|).
\]
Indeed a path exiting the patch graph through a deleted edge
must first touch $P'\subset D$. In particular an edge of
$B_L\setminus B$ lies between $D_{4L}$ and $D_{5L+2}$.
Its lengths at $V_1$ minus $\sqrt2\,t$ lie in $I$, by the
passing checks and \eqref{hp:mean}. Let $\mathcal B$ consist
of the regular cells incident to $B_L$ with two extra layers.
Every such cell is in the inner tube at $V_1$.

For a fixed assignment $\pi$ of incident cells to edges let
$q_{1,e}=k_{\pi(e)e}(V_{1,\pi(e)})$. Write $y_e$ for the
unclipped length offset $s_{\pi(e)e}(V_{1,\pi(e)})$ on $B_L$
and for $q_{1,e}$ elsewhere. Take $z_e\in I$ on $B_L$, with
$z_e=q_{1,e}$ elsewhere. Both $z,y$ can depend on $\pi$.
Let $T_\pi(z;y)$ be the tangent of $B_\pi(\cdot,V_1)$ at
$z$ evaluated at $y$ in the scalar variables, and put
$T_j(v;w)=j(v)+j'(v)(w-v)$. Set
\[
 \begin{aligned}
 D_{\rm out}(V_1)&=\sum_{C\in\mathcal C} D_{*,C}(V_{1,C})
    -\sum_{C\in\mathcal C}\sum_{e\subset C,\ e\in B_L}
                         \theta_{Ce}j(s_{Ce}(V_{1,C})),\\
 \mathcal C_P&=C_\sigma\left(|P|+
       \sum_{\substack{C\notin K_P\\\mathsf V(C)\cap P\ne\varnothing}}
                                                     d_C(Y)\right).
 \end{aligned}
\]
The coefficient $C_\sigma$ is polynomial independently of $H$
and the factor $K$ in Lemma~\ref{am:selection}. Here
$\mathsf V(C)$ denotes the corner set of $C$. Use
$\rho(u)=\min(u^2,|u|)$.

\begin{lemma}\label{hp:coercive}
With these choices the following holds for a fixed $c_1>0$.
\begin{align}
 H_1(Y)&\ge \tfrac m2\|u_1\|^2-\langle EG,u_1\rangle
                     +D_{\rm out}(V_1)-O(\mathcal E+\mathcal C_P)
                                                   \notag\\
 &\quad+\mathbb E_\pi\left[T_\pi(z;y)+
         \sum_{e\in B_L}
              \left(T_j(z_e;y_e)+c_1\rho(y_e-z_e)\right)\right].
                                               \label{hp:localtan}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{hp:compvalue} and \eqref{hp:actual} the contribution
of the log ratio with its minus sign in \eqref{hp:insert} is at
least
\[
 F^\Omega(\bar s,\nu)-F^\Omega(q,n)
 +\frac m2\sum_{i\in\Omega}(|N_i-Y_i|^2-|u_{Y,i}|^2)
 -O(\mathcal E).
\]
The new mass term follows by adding the original mass, using
\eqref{hp:mean} outside $D_{5L}$ and dropping the extra
nonnegative terms on $P'$. Replacing $u_Y$ by $u_1$ in the
bilinear term costs at most $P_j|\Omega|t^{1-\kappa}$ by
\eqref{le:resid} and the size of the local inputs.

Choose a large fixed $A>a_{\rm hi}+1$ as specified below. For
patch edges put $v=\min(\bar s,A)$ and use $\widetilde z=z$ on
$B_L$ and $\widetilde z=q$ elsewhere. These latter inputs
$\widetilde z$ all lie in $I$ since edges outside $B_L$ pass.
For sufficiently small fixed $\xi>0$ the segment from
$\widetilde z$ to $v_\xi=\widetilde z+\xi(v-\widetilde z)$
lies in $[a',b']$. At fixed normals and fixed tilt the Gaussian weight times the
indicator of all the half spaces is jointly log concave in the
displacements and offsets. Pr\'ekopa's theorem
\cite[Theorem 6]{st:Prekopa} and the supremum over tilts of
the negative log therefore give convexity of $F^\Omega$ in
its scalar arguments.
Using also \eqref{he:pressure} at the positive arguments gives
\begin{align*}
 F^\Omega(\bar s,\nu)-F^\Omega(q,n)
 &\ge (1-\xi^{-1})F^\Omega(\widetilde z,\nu)
           +\xi^{-1}F^\Omega(v_\xi,\nu)-F^\Omega(q,n)\\
 &\qquad-\sum_{\bar s_e>A}\log(\bar s_e/A).
\end{align*}
Indeed the secant bound uses convexity on the segment from
$\widetilde z$ to $v$. Going from $v$ to $\bar s$, increase one
offset at a time from $A$ and integrate the lower derivative
bound $-1/s$ at that coordinate $s$. The other offsets can be
arbitrarily close to zero in this step. Only the three
bounded slab inputs in the display will be used in the list
estimates.

Put
\[
 A_\pi^{\rm patch}(x)=B_\pi(x,V_1)+\tfrac\lambda2
                          \sum_{e\in B_L}(x_e-b_0)^2,\qquad
 h_e=
 \begin{cases}
   v_e-z_e,&e\in B_L\cap E_f,\\
   0,&\text{otherwise}.
 \end{cases}
\]
The cancellations in the next identity use the same assignment
on both sides. After averaging they give
\begin{align}
 &\mathcal U(V_M)-C_{\rm sub}
     +(1-\xi^{-1})\mathbb E_\pi F^\Omega(\widetilde z,\nu)
       +\xi^{-1}\mathbb E_\pi F^\Omega(v_\xi,\nu)
                                      -F^\Omega(q,n)\notag\\
 &\quad=D_{\rm out}(V_1)+
       \mathbb E_\pi\left[(1-\xi^{-1}) A_\pi^{\rm patch}(z)
                          +\xi^{-1}A_\pi^{\rm patch}(z+\xi h)\right]
                     +O(\mathcal E+\mathcal C_P).
                                                    \label{hp:combine}
\end{align}
We verify \eqref{hp:combine} in three steps. All scalar
list estimates in this verification use bounded inputs.

\emph{Diagonal terms.} On every cell where $V_M$ and $V_1$ differ, the two
diagonal functions have the inner formula \eqref{hx:diag},
without the incompatibility penalty. The aggregate change of their
determinant terms is zero as observed above. In particular the
determinant terms in the matching shell do not require a bound on
their individual differences. At a reset cell the subtraction
in \eqref{hp:pinpart} removes only its bounded $j$ terms, keeping
its determinant. At a cell off $K_P$ the terms for $E_{PP}$ in
\eqref{sp:subtract} remove exactly their original shares, and
every such edge is active and belongs to $B_L$. For
$e\in E_f\cap B_L$ all shares have the same offset
$v_e^M=s_e(V_M)$ and sum to give $j(v_e^M)$. Hence
\[
 j(v_e^M)-\mathbf1_{\{e\text{ meets }D\}}g(v_e^M)
             -\tfrac\lambda2(q_e-b_0)^2=0 .
\]
Here the last term is the subtraction in $B_\pi$. The identity
holds also off $D$ since $g$ vanishes on the passing interval.
The corresponding $j$ terms at $V_1$ are absent from
$D_{\rm out}$. At $E_f$ edges outside $B_L$ where inputs change,
the transition is in the passing shell. There the changes of
the $j$ terms and scalar subtractions are bounded by a fixed
multiple of $\epsilon_j$ per edge by \eqref{hp:mean}. All other
exterior diagonal terms are kept unchanged, without any size
test. The inactive edges are on reset cells only, and all
remaining discrepancies of these bounded diagonal terms cost
at most $C|P|$.

\emph{The two boundaries.} Replace the three patch values on
the left of \eqref{hp:combine} by finite lists using
\eqref{co:gauge}.
At centers beyond $D_{6L}$ the three lists can first be made
identical, at cost $O(\mathcal E)$, by \eqref{hp:mean},
the $O(R^2/t)$ change in length and the absolute derivative
bounds of Corollary~\ref{lh:list}. In particular, they use the
same induced neighborhoods at the artificial boundary. These
terms cancel since the coefficients sum to zero. Near the inner
boundary, terms with a determining neighborhood meeting $P$,
and the corresponding additional or missing terms of the
full list, have total absolute value at most $C_\sigma|P|$.
Indeed their number per pin is polynomial in the short range
$l$ by \eqref{ge:vol}, and their scalar inputs are on the
bounded slab. This accounts also for arbitrary angular
cutoffs near the reset cells. The coefficients $1/\xi$ are
fixed here.

\emph{The common interior.} Every remaining changed list term
is in a full ordinary chart.
At $V_M$ its scalar and angular inputs are $q,n$, so its value
cancels the corresponding term of $-F^\Omega(q,n)$. At $V_1$
the normals agree with $\nu$ away from the matching shell and
the slots at $P'$ already charged. On that shell their
differences cost $O(\mathcal E)$ altogether by \eqref{hp:mean}.
The scalar inputs of the two remaining lists are $z,z+\xi h$,
up to this same error. Indeed on $B_L\cap E_f$ the inputs
agree by definition. On all affected edges outside $B_L$,
$q_{1,e}=q_e+O(\epsilon_j)$ and
$v_e=q_e+O(\epsilon_j+R^2/t)$. The trial inputs at $V_M$ and
$V_1$ away from the inner boundary are compatible and independent
of the assignment. The points $z,z+\xi h$ can depend on $\pi$.
The list estimates above are uniform on the scalar slab, so
we use them at each such pair before averaging. The angular
cutoffs are one. The quadratic addition in $A_\pi^{\rm patch}$ cancels
its scalar subtraction on $B_L$. This verifies
\eqref{hp:combine}.

By \eqref{hx:transfer}, \eqref{hx:B} and \eqref{hx:angle},
$A_\pi^{\rm patch}$ has a fixed positive lower Hessian bound in the
scalar variables. Thus the assigned combination on the right
of \eqref{hp:combine} is at least
\[
 A_\pi^{\rm patch}(z)+(A_\pi^{\rm patch})'(z)\cdot h+c\xi\|h\|^2 .
\]
Since $W=W'=0$ on $I$, the affine part is exactly
$T_\pi(z;z+h)+\sum_{e\in B_L}T_j(z_e;z_e+h_e)$.

For $e\in B_L\cap E_f$ we have
$-\partial_e A_\pi^{\rm patch}(z)\ge c_3>0$ uniformly. To see this,
extend the scalar data in the interaction neighborhood of the
edge to a sufficiently large regular quotient, with ideal
normals. Write $\Delta>0$ for the distance of $I$ to the
boundary of $[a_{\rm lo},a_{\rm hi}]$, and $c_{\rm st}>0$ for
the lower bound in \eqref{st:hessian}. Increase the coordinate
of $e$ by $\Delta/2$. At the increased value the negative derivative of the
exact centered negative log is nonnegative by
\eqref{he:pressure}. Integrating the lower Hessian bound of
\eqref{st:hessian} back to $z_e$ gives the bound
$c_{\rm st}\Delta/2$ there. The active chart allows copying the entire finite
row. The only errors are the derivative tail of
Corollary~\ref{lh:list} and the angular perturbation
\eqref{hx:angle}. Require each to be at most
$c_{\rm st}\Delta/8$, so we can take $c_3=c_{\rm st}\Delta/4$.
This fixes the required accuracies before choosing $A$.
The subtraction and addition
of the quadratic at $e$ cancel.

Now take $A\ge 2/c_3$ in addition to the earlier requirement.
All edges with $\bar s_e>A$ belong to $B_L$. In replacing the
evaluated offsets $v_e$ by $\bar s_e$, the gain over the cost of
the logarithmic term is at least
\[
        c_3(\bar s_e-A)-\log(\bar s_e/A)
                     \ge (c_3/2)(\bar s_e-A).
\]
Together with $c\xi\|h\|^2$ this retains a fixed multiple of
$\sum_{B_L\cap E_f}\rho(\bar s_e-z_e)$, since $\rho$ is
$2$-Lipschitz and $\rho(h)\le h^2$.

Finally all affine slopes are bounded on the slab by
\eqref{hx:transfer} and \eqref{hx:angle}. Removing the additive
$C R^2/t$ in the evaluated offsets and restoring the sites of
$P'$ from their actual means to $Y$ costs at most
$O(\mathcal E)+C_\sigma |P|$ by compact support,
\eqref{hp:mean} and the same Lipschitz bound for $\rho$. At
the remaining edges of $B_L$, both ends are pinned. Complete
the affine terms and the gain by changing the evaluated
offset from $z_e$ to $y_e$. This costs at most $C(1+|y_e|)$
per edge. On a reset its length offset is $\sqrt2\,a$.
Otherwise the reading is a pinned length of $Y$ and
$|y_e|\le C d_C(Y)$ in the selected incident cell. This is
exactly covered by $\mathcal C_P$ and proves \eqref{hp:localtan}.
\end{proof}

\subsection{The tangent in the independent gradients}\label{hp:matrix}

We pass from the scalar inequality to an estimate comparing
the integrated log weight with the tangent of a single smooth
action. The background position $M=Y+u_Y$ of the preceding
subsections is distinct from the mean gradient in
Proposition~\ref{hx:mean}. In this subsection we write
$\bar G=\mathbb E G$ for the latter. The expectation is under
any coupling of the trial data to a centered physical displacement
$X$ on the free vertices. Use
\[
 \begin{gathered}
  O_C=bR_C,\qquad G_0=O+DX,\qquad u_0=u_R(G_0),\qquad
  V_0=G_0+Du_0,\\
  Z=G-G_0,\qquad w=u_1-u_0,\qquad
  W=V_1-V_0=Z+Dw,\qquad h_C=|V_{0,C}-O_C|_C .
 \end{gathered}
\]
Use the frames of Proposition~\ref{hx:mean} on cells outside
$K_P$, and the common reset $O_C$ on the regular cells of
$K_P$. In applying that proposition one uses only cells outside
$K_P$ and completes the mean by its actual pinned data on the
complement. Indeed $W_C=0$ on every reset cell,
$J_R(G_C)=\tau\mathcal D_C(G_C)$ there in the cellwise notation,
and its vertices have no variation. The hypotheses on the
completion and the bounded pinned gradients are as in that
proposition. On a full torus without pins the constant frame
version is also allowed.

Write $s_{i,Ce}=s_{Ce}(V_i)$ for $i=0,1$. Fix a closed interval
$I_1$ inside the interior of $I$, containing all the calibrated
values $s_*=\sqrt2 a$ in its interior with a fixed margin.
Take the altered cells $\mathcal B$ to be those incident to
$B_L$, allowing a further two layers with the same geometric
bounds. In particular $d_C(V_1)\le CH$ on the altered cells.
Choose a polynomial $K_*$ in $1+\sigma$ before $H$ and take
$H\ge K_*$. With the cell set fixed by the trial data, evaluate
at the comparison input the cost
\begin{equation}\label{hp:loss}
 \mathcal R_0=C_\sigma H\sum_{C\in\mathcal B}
    (1+h_C^2)\mathbf1_{\{h_C>K_*\ \text{or some }s_{0,Ce}\notin I_1\}} .
\end{equation}
Here $C_\sigma$ is polynomial in $1+\sigma$ independently of
$H$, of the matching width $L$, and of any later mask factors.
Define
\[
 \begin{aligned}
 S_{R,C}(W_C)^2&=
       |\operatorname{sym}(R_C^t A_C(W_C))|^2+|N_C(W_C)|_C^2 ,\\
 \mathcal G&=\{C\notin\mathcal B:
                            h_C+|W_C|_C\le t/P_*\},
 \end{aligned}
\]
where $P_*$ is a sufficiently large polynomial in
$1+\sigma+H$ and $\rho(x)=\min(|x|^2,|x|)$.
The $H_1$ below uses the leading action only. Additional small
terms can be included as described after the proof.

\begin{proposition}\label{hp:point}
Assume the hypotheses of \eqref{hp:localtan} and that
$\mathbb P(h_C>\gamma_0'\tau^2t)\le p$ on each ordinary cell,
for sufficiently small fixed $\gamma_0',p>0$. Here
$\tau=c_*/H\ll m$, and $c_*>0$ is sufficiently small. Take $t$
above the indicated polynomial thresholds and take finite moments
as needed for Lemma~\ref{le:cancelgain}. Then
\begin{align}
 &\mathbb E\left[H_1(Y)-\tau\sum_{C\text{ regular}}\mathcal D_C(G_C)
                    -\mathcal V_R(G_0)-D_G\mathcal V_R(G_0)[Z]\right]
                    \notag\\
 &\quad\ge c\tau\|\bar G-O\|^2+
              c\,\mathbb E(\tau\|W\|^2+m\|w\|^2)\notag\\
 &\qquad +c\,\mathbb E\left[
      \sum_{C:\,h_C\le K_*}\rho(S_{R,C}(W_C))
        +\sum_{C\in\mathcal G} S_{R,C}(W_C)^2\right]\notag\\
 &\qquad -C\tau\|\mathbb E B_R(G_0)\|^2
             -\mathbb E\big(\mathcal R_0+C(\mathcal E+\mathcal C_P)\big).
                                                    \label{hp:main}
\end{align}
On a full torus with constant frame, omit the cost of $B_R$,
and add $J_R(\bar G)-\tau\mathcal D(\bar G)$ on the right if
the periods differ. The bounds preceding the averaging step
retain a fixed positive multiple of
\[
        \sum_C\sum_{e\subset C}\rho(s_{1,Ce}-s_{0,Ce})
\]
over the cells in $\mathcal G$ and the altered cells with
$h_C\le K_*$. They can be used together with a fixed fraction
of the quadratic gains to obtain \eqref{hp:gain} below.
\end{proposition}

\begin{proof}
For a fixed assignment $\pi$ use
$q_{i,e}=k_{\pi(e)e}(V_i)$ on active edges. Let $r_e$ be
$q_{0,e}$ projected to $I_1$ on $B_L$ and leave $r_e=q_{0,e}$
elsewhere. Use $z=r+d(y-r)$ in \eqref{hp:localtan} with the
matrix $d$ of Lemma~\ref{hs:cut}. On $B$ the value is $r$,
on $B_L\setminus B$ both readings are in $I$, and off $B_L$
we have $z=y=q_1$. At fixed $V_1$ the function $B_\pi(\cdot,V_1)$
has \eqref{hs:ell} on its cube by \eqref{hx:transfer},
\eqref{hx:B} and \eqref{hx:angle}, with $L_0=Cl$ and $Q$
polynomial in $\sigma$. This follows also for the lower bound
by the strict inequalities in the choices of $\lambda$ and
$\varepsilon_0$. Thus its tangent at $z$ is bounded below by
its tangent at $r$ up to $O(\mathcal E+\mathcal C_P)$.
Indeed $|y_e|\le C H$ on $B_L$ and $|B_L|\le C(|\Omega|+|P|)$.
Use a sufficiently high even power for \eqref{hp:err}, and
take $L$ large enough to remove any $H$ factor on $|P|$.
No condition on $y_e$ being in the cube is needed on $B$.

Changing $r$ to $q_0$ in this tangent costs at most
$C_\sigma H$ for each changed reading, by differentiating
the tangent and using the absolute Hessian row bound.
A change is possible only for a reading whose cell contributes
to \eqref{hp:loss}, since $h_C\le K_*$ puts the cell in the
inner tube. Expand the explicit matrix dependence from $V_0$.
We obtain the lower bound
\begin{align*}
 B_\pi(q_0,V_0)+\partial_V B_\pi(q_0,V_0)[W]
                   +\partial_q B_\pi(q_0,V_0)\cdot(y-q_0)
\end{align*}
up to the preceding costs, the cost \eqref{hp:loss} and
$o(\tau)\|W\|^2$ as $t$ exceeds the polynomial thresholds.
To see this, the absolute row and column bounds for the
mixed and second explicit matrix derivatives are at most
$P(\sigma,\tau^{-1})/t$ by the angular construction.
Off $B_L$ and for unchanged unclipped initial readings on
$B_L$ the differences $|y_e-q_{0,e}|$ are bounded by
$C|W_{\pi(e)}|_{\pi(e)}$. At remaining readings on $B_L$
use the bound
\[
     |y_e-q_{0,e}|\le C|W_{\pi(e)}|_{\pi(e)}
                                    +C(1+h_{\pi(e)}).
\]
It follows from the norm inequality at the two actual lengths
and boundedness of the clipped readings. Cauchy--Schwarz and
Young's inequality give the asserted costs, without an error
per site anywhere outside the altered cells.

For active $e$ put
\[
 \beta_{Ce}=\mathbb E_\pi\big[
   \partial_{q_e}B_\pi(q_0,V_0)\mid\pi(e)=C\big],
 \qquad
 y_{Ce}=\begin{cases}
       s_{1,Ce},&e\in B_L,\\
       k_{Ce}(V_{1,C}),&e\notin B_L .
       \end{cases}
\]
Use $\beta_{Ce}=0$ at inactive edges. Then $|\beta_{Ce}|\le M_1$.
In the chain rule for $\mathcal U$ the entire scalar linear
contribution after subtracting the matrix tangent is
\[
 \sum_{C,e\ {\rm active}}\theta_{Ce}\beta_{Ce}
  \big(y_{Ce}-k_{Ce}(V_{0,C})-D k_{Ce}(V_{0,C})[W_C]\big),
\]
where the sum runs over incident pairs with active edge.
Indeed, conditional on $\pi(e)=C$ the parenthesis is fixed.
Combining this sum with the diagonal terms in \eqref{hp:localtan}
after subtracting their value and derivative at $V_0$ gives
exactly the remainder of $P_\beta$ in \eqref{hx:tilted} on
each unaltered cell.
The explicit matrix derivative was included above. Apply
Lemma~\ref{hx:remainder} and the paragraph after
Proposition~\ref{hx:mean}. This gives its two event bounds
with the large increment gain and all the indicated additional
gains on these cells. In particular the indicator threshold
of Lemma~\ref{hx:remainder} can be chosen to be
$\gamma_0'\tau^2t$, larger than $K_*$ for sufficiently large $t$.

On an altered cell write the initial and final readings as
$v_0=s_{0,Ce}$, $v_1=s_{1,Ce}$. Suppose first that $h_C\le K_*$
and every initial reading belongs to $I_1$. Both $V_{0,C}$
and $V_{1,C}$ lie in the inner tube. The arrays are compatible
within the cell, even for the comparison input since $O_C$ is
constant on it. On an edge in $B_L$ selected from $C$ we have
$y_e=v_1$, $r_e=v_0$, $z_e=v_0+d_e(v_1-v_0)$. The two points
of tangency lie in $I$. The diagonal tangent evaluates to
\[
 U_s(v_0)+U_s'(v_0)(v_1-v_0)
             +\tfrac\lambda2d_e(2-d_e)(v_1-v_0)^2 ,
\]
where $U_s$ was defined after \eqref{hx:B}.
The last term and the gain $c_1\rho((1-d_e)(v_1-v_0))$
in \eqref{hp:localtan} give at least $c\rho(v_1-v_0)$,
by splitting at $d_e=1/2$. The scalar linear term averaged
conditionally adds $\beta_{Ce}(v_1-v_0)$. Off $B_L$ the
unmodified function $U_s(v)+\beta_{Ce} k_0(v)$ has second
derivative at least $\lambda$ everywhere, and gives the
same gain. Each side contributes with the fixed positive
weight $\theta_{Ce}$. Replacing $v_1-v_0$ by its matrix
linearization in the linear terms costs $C|W_C|_C^2/t$
since the initial slopes are bounded. This uses the norm
remainder from a vector of length at least $ct$, for arbitrary
increments. The determinant and the squared projection on
incompatible arrays have their ordinary remainders. Thus we
have \eqref{hx:alteredinput} and hence \eqref{hx:alteredgain}.

If $h_C\le K_*$ but an initial length is outside $I_1$, the
initial slopes in length coordinates are at most $C(1+K_*)$
and the initial value after removing the determinant is at most
$C(1+K_*^2)$. The cost of each final diagonal tangent and its
conditional scalar term is bounded below by $-C(1+|v_1|)$,
and an unmodified diagonal is bounded below by a fixed
negative constant. For the initial matrix slope use the same
linearization with error $C(1+K_*)|W_C|_C^2/t$. Since
$|v_1-v_0|\le C(1+K_*+d_C(V_1))$, the remaining
loss, including restoration of the missing $\rho$ terms,
is at most $C(1+K_*)^2(1+d_C(V_1))$. Apply
Lemma~\ref{hx:altered} with these costs, covered by
\eqref{hp:loss}. For $h_C>K_*$ the endpoint contribution apart
from the determinant is still bounded below by $-C(1+H)$.
Use the unrestricted case of Lemma~\ref{hx:altered}, which
also gives the required large increment gain. The resulting
charge is exactly of the form \eqref{hp:loss}.

These cell estimates meet the hypotheses of
Lemma~\ref{le:cancelgain}, with $z$ there equal to $u_1$ here.
The modification from $u_Y$ to $u_1$ has support in $\Omega$
and norm per site at most polynomial in $\sigma,R,H$ by compact
support and the patch hypotheses. Thus its residual cost is
$O(\mathcal E)$ by the choice of $\kappa$. Use that lemma,
retaining the additional cell gains and absorbing the small
matrix derivative error. This proves \eqref{hp:main}.
\end{proof}

\paragraph{A smaller cost at the geometric collar.}
On any specified subset of the altered cells with $h_C\le K_*$
the charge in \eqref{hp:loss} may be replaced by
\begin{equation}\label{hp:localprice}
      C_\sigma\left(1+
        \sum_{\substack{C'\notin K_P\\
                  \operatorname{dist}(C,C')\le Cl}}d_{C'}(G)\right)
\end{equation}
per such cell. Only retained actual gradients occur in this
sum. To verify the claim, when changing the scalar tangent
from $r$ to $q_0$ the row of a changed reading sees only
evaluations in the indicated neighborhood. Those off $B_L$
are bounded. Those in $B_L$ on the interior use lengths at
a mean whose endpoints differ from the observations by at
most $C R$ or have been restored to the prescribed pinned
values. In the matching band use \eqref{hp:mean} and the
passing bounds. Reset lengths are bounded constants.
Thus each evaluation is at most $C(1+R+d_{C'}(G))$ in
absolute value off the reset. This also bounds $d_C(V_1)$,
by boundedness of the interpolation gradient and the same
endpoint estimates, using \eqref{hx:projections} in the passing
band. The proof for $h_C\le K_*$ above uses only this bound
and the initial polynomial bounds. The mixed derivative estimate
uses $1+h_C$, with no $H$ loss on the designated cells.
This proves \eqref{hp:localprice}. The overlap on summing over
a short collar is polynomial in $\sigma$ independently of $H$.

\paragraph{Additional regular terms.}
The joint expansion after Lemma~\ref{ob:tiny} applies unchanged
to \eqref{hp:main}, with $\partial_fQ_R(G_0,0)$ added to
$B_R(G_0)$. Other weak terms depending only on the gradients
enter by ordinary Taylor expansion. These comparisons use the
same terms in the trial and reference. Omitted terms must
first be restored at their absolute bounds.

\subsection{Paying for disjoint observation failures}\label{hp:tests}

Set $K_*$ as above and let $l'$ be sufficiently large
polynomially in $1+\sigma+H$, containing the radii of all
retained scalar and iteration terms with a large fixed margin,
and satisfying Lemma~\ref{hs:rep}. We may take all the chart
radii here in a common lattice metric, changing the numerical
constants by fixed factors for equivalent metrics. The following
statement allows unrestricted trial observations, as needed
for the second signed expansion.

\begin{lemma}\label{hp:exit}
Suppose there are $k$ disjoint ordinary free charts of radius
$300l'$, each centered at a failed observation test of
Section~\ref{ob:sec}, or at a specified edge whose actual
background length minus $\sqrt2\,t$ differs from $s_*$ by at
least $\delta>0$. Use $\delta$ small and fixed, less than the
margin of calibrated values in $I_{\rm good}$. A chart is
exceptional for the reference if some entry of $DX$ in simplex
coordinates, some $|u_{0,i}|$ or some $h_C$ there exceeds $K_*$
in norm, or if some reading $|s_{0,Ce}-s_*|>\delta/3$ at a
possible identifying edge in the central determining neighborhood.
The latter test may use the entire chart. Write $k^*$ for the
number of exceptional charts. One may retain on the right of
\eqref{hp:main} the additional gain
\begin{equation}\label{hp:gain}
                    c\sigma^\gamma\,\mathbb E(k-k^*)
\end{equation}
using the exponent of \eqref{hs:gain} and reducing the other
positive coefficients by fixed factors. This holds for $t$
sufficiently large polynomially also in $l'$. The choices of
the charts and identifying edges may depend on the trial data.
\end{lemma}

\begin{proof}
Reserve fixed fractions of the expectations of
$\tau\|W\|^2+m\|w\|^2$ and the edge gains in
Proposition~\ref{hp:point}. We bound the corresponding
integrands pointwise, without conditioning the averaging
argument on a successful reference test. Discard exceptional charts.
Any remaining chart containing a cell or site with
\[
         |W_C|_C>\sqrt{\sigma^\gamma/\tau}
       \quad\text{or}\quad |w_i|>\sigma^{1+\gamma/2}
\]
already pays the desired cost. On all other charts we have
polynomial bounds in $1+\sigma+H$ for
$d_C(V_1),|u_1|,d_C(G)$ on removing the outermost layer, by
$V_1=V_0+W$, $u_1=u_0+w$ and $G=V_1-Du_1$.
These bounds do not involve $l'$. On the interior,
\eqref{le:growth} also bounds $u_Y$ by a polynomial, hence
$d_C(V_M)$ as well. That estimate uses only compatibility
on the propagation neighborhood, available throughout the
smaller chart.

If every length of $V_M$ passes in the fixed enlarged
determining neighborhood of an observation, then that observation
passes. In fact the polynomial bound puts the moved input
in the inner tube, and passing offsets give $d_C(V_M)\le C$
by Lemma~\ref{hx:projections}. The argument at
\eqref{ob:leading} and the subsequent observation checks now
applies with the preceding polynomial bound in place of $2H$.
The angular cutoffs are one by propagation across shared
facets. Determinant forces cancel on site variations, leaving
bounded axial slopes and explicit normal derivatives of size
$P(\sigma)/t$ in the residual equation. The equation therefore
gives $|u_Y|\le C\sigma^2$ and the required bound for $d_C(G)$.
Thus there is a genuine length exit with tolerance $\delta$
on a central edge $e$. Recenter there, preserving an ordinary
radius-$100l'$ chart and the disjointness. Write $K$ for one
polynomial bound in $1+\sigma+H$, independent of $l'$, for all
the quantities just estimated.

Choose a nearest rotation $Q$ to $V_1/b$ on a central cell.
The array $V_1$ is compatible in the chart. Propagating across
common facets and using the bounds for $W,h_C,Du_Y,Du_1$
gives throughout the radius-$80l'$ chart
\begin{align}
 &|V_{1,C}-bQ|_C+|V_{0,C}-bQ|_C+b|R_C-Q|
              +|G_C-bQ|_C+|V_{M,C}-bQ|_C
                                      \le C l' K .\label{hp:align}
\end{align}
For the propagation, two neighboring simplex gradients agree on
the common tangent hyperplane. The fitted direct rotations
consequently differ by at most $C K/t$. A path of $O(l')$
such steps suffices on the ordinary chart.

Use the periodic comparison torus of side $500l'$ with the
same scalar list in ideal directions. For nonintegral parameters
round up the side and radii. Transplant through radius $50l'$
the vertex arrays
\[
          X'_i=Q^t X_i,\qquad Y'_i=Q^tY_i-b\,i ,
\]
using $i$ for the material position and taking physical lifts of
$Y$. Subtract the central values and use zero outside for each.
Their absolute values are at most $C(l')^2 K$ by
\eqref{hp:align}. Transplant also $Q^tu_0,Q^tu_Y,Q^tu_1$
without subtracting constants, with the same zero extension.
Write $S$ for \eqref{hs:ref}. At $e$ we have
\begin{align}
 |S_e(X')-s_{0,Ce}|+|S_e(Y')-s_e(V_M)|
   \le P_j(\sigma,K)(l')^{-j}+P(\sigma,K,l')/t
                                                   \label{hp:compare}
\end{align}
for each incident cell, and for arbitrarily large fixed $j$.

We justify this estimate by inserting the transplanted corrections
$Q^tu_0,Q^tu_Y$ into the two ideal minimizing equations.
In the radius-$20l'$ ball, for each edge $f$ read from an incident
cell $C$, the ideal readings are
\[
    s_*+A_f(X'+Q^tu_0),\qquad s_*+A_f(Y'+Q^tu_Y).
\]
They differ from $s_{0,Cf},s_f(V_M)$ by at most
$C(l' K)^2/t$, by expanding the lengths about $bQ$.
For the first expansion there is also $b(R_C-Q)$ in the matrix
increment, whose ideal axial projection is bounded by
$C b|R_C-Q|^2$ since $Q^tR_C$ is orthogonal. All actual normals
differ from the corresponding ideal ones in the frame $Q$ by
$O(l' K/t)$. The angular cutoffs are one there and the explicit
matrix derivatives of the angular terms cost $P(\sigma)/t$.
The derivative of each length on a site variation is a normal
difference. Thus the axial forces agree up to
$P(\sigma,K,l')/t$ by the derivative row bounds and the bounded
derivatives of the clipping map. This applies to each choice
of incident cell before averaging. The weighted diagonal terms
recover one copy per edge. The term $|Z_C|_C^2$ has zero derivative
in each compatible direction.

For $V_M$ the determinant variation sums to zero. For $V_0$
one must use the subtraction \emph{before} the iteration.
At an interior site its remaining force is the adjoint gradient
applied to
\[
       \tau\big(\mathcal D'(O+D(X+u_0))-\mathcal D'(O)\big).
\]
Expanding the difference at the constant $bQ$, the leading term
$\tau D^*\mathcal D''(bQ)D(X+u_0)$ is zero at that site.
Indeed differentiate the signed-volume cancellation for the
test variation supported at the site, extending $X+u_0$
from its star in the chart. The remainder costs at most
$C\tau(l' K)^2/t$ by \eqref{hp:align} and the third derivative
of the scaled determinant on the bounded relative tube.
This proves the needed force comparison. The actual stationarity
errors are bounded by $P(\sigma)t^{1-\kappa}$ per site on the
inner ball by \eqref{le:resid} including $EG$. We choose
$\kappa$ large.

Outside that ball the residuals in the ideal equations are
bounded by $P(\sigma,K)(1+l')^C$ from the bounds on transplanted
arrays and bounded Hessian. For either observation $T=X',Y'$
let $u'$ be its transplanted
correction and let $r'$ be its residual in the ideal minimizing
equation. Then
\[
 M_0(T)-T-u'=-(mI+A^*JA)^{-1}r',
\]
where $J$ is a scalar Hessian averaged on the segment between
the two evaluated offset arrays. The inverse has norm at most
$\sigma^2$, and its part connecting the exterior to $e$ has
norm at most $C\sigma^2\exp(-cl'/((1+\sigma)^2L_0))$
by the Neumann series in Lemma~\ref{hs:rep}. The torus has
$O((l')^8)$ sites. These bounds give \eqref{hp:compare}. We may take $l'$ a sufficiently
large power of $1+\sigma+H$ so that both the exponential tail
and the first term there have the required smallness uniformly.

Apply \eqref{hs:test} and Lemma~\ref{hs:rep} to $X',Y'$.
Add the transplanted $Q^t(u_1-u_0)$ to $Y'-X'$ before applying
$A^*p_e=w_e$, subtracting its pairing with $w_e$ afterward.
Cut the two tests to radius $l'$ using \eqref{hs:fast}. The
linearized readings for the difference with the correction
added are $s_{1,C'f}-s_{0,C'f}$ up to $C(l'K)^2/t$ as above.
Consequently, with any fixed choice $C(f)$ of incident cells
for the readings,
\begin{align}
 s_e(V_M)-s_{0,Ce}
 &=\sum_{f\in B_{l'}(e)}(p_e)_f
           (s_{1,C(f)f}-s_{0,C(f)f})
      -\sum_{i\in B_{l'}(e)}(Qw_e)_i\cdot w_i+\epsilon_e ,
                                                   \label{hp:read}
\end{align}
where $|\epsilon_e|\le\delta/6$. Here the first ball is on edges
and the second on vertices. Indeed all transplanted entries
are polynomially bounded, and all pointwise linearization errors
cost a polynomial in $\sigma,K,l'$ divided by $t$ after summing.
Choose $l'$ large, then $t$ sufficiently large polynomially.
The left side has modulus at least $2\delta/3$.

Multiply \eqref{hp:read} by $\alpha\sigma^\gamma$ with the
sign of its left side, for a sufficiently small fixed
$\alpha>0$. Sum over the remaining $k'$ charts. Each resulting
edge test has norm at most $C\alpha$, and their sum has
supremum norm at most $C\alpha$ by disjointness. All its readings
enjoy the retained side gains, since $h_C\le K_*$ and on the
ordinary unaltered cells the increments are bounded by the
fixed polynomial $K\ll t/P_*$. For $|v|\le c/2$ the inequality
$c\rho(x)\ge vx-C_c v^2$ shows that the side gains cover the
edge pairings at cost $C\alpha^2 k'$. The vertex tests have
total squared norm at most $C\alpha^2\sigma^{-2}k'$ by
\eqref{hs:localized} and are covered by a fixed fraction
of the mass term at the same cost. The resulting gain is
at least $\alpha\delta\sigma^\gamma k'/2-C\alpha^2 k'$.
Reduce $\alpha$ if necessary, include the charts with large
increments already paid, and take expectations. This proves
\eqref{hp:gain}.
\end{proof}

\subsection{Conversion of a signed summand on the retained collar}
\label{hp:conversion}

We record the precise interpretation of \eqref{hp:insert}
for the summands of Section~\ref{io:sec}. This also allows
the exterior of the collar to be infeasible after
\eqref{sg:remove}. Keep the notation of the patch graph above. In particular
$D=(D_{\rm all}\setminus P)\cup P'$ throughout the proof,
including when $P=\varnothing$. Recall that the sites of $P'$
have their original normalized kernels with no mutual contacts.
When $D=\varnothing$ and $P=\varnothing$ all patch costs and
altered regions are empty, and the ordinary action comparison
uses only the unaltered diagonal and scalar estimates. If
$P$ fills the carrier there are just the pin price and bounded
reset costs. We give an integral in zero variables mass one.

\begin{lemma}\label{hp:convert}
Fix the sparse selections, grid labels and priorities. Use
\eqref{sp:price} on $P$ and extract the absolute estimate of
each selected small factor once. Set aside the geometric prices
and the factors $\exp(-U_C(Y))$ off $K_P$. Keep the triggers,
passing gates and cutoff restrictions from Section~\ref{io:sec},
including the observation tests from the second selection.
Let $A(Y)$ be the remaining nonnegative weight after integration
of the original coordinates. Wherever it is positive,
\begin{align}
 -\log A(Y)\ \ge\ &
   H_1(Y)-\tau\sum_{C\in\mathcal C}\mathcal D_C(G_C)+Q_+(G)
       \notag\\
 &\hspace{5mm}-C_\sigma|\mathcal A|-
             o(1)(|I_o|+|I_g|).
                                                   \label{hp:sumcost}
\end{align}
Here $H_1$ uses \eqref{hp:pinpart}--\eqref{hp:insert},
including the subtraction on edges with both ends pinned,
and $Q_+$ is the correction of Lemma~\ref{ob:tiny}.
The bound is uniform in the reset rotations, while $A(Y)$
is defined before choosing them. The polynomial $C_\sigma$
is independent of $H$. The $o(1)$ can be any prescribed
inverse power of $\sigma$ with the corresponding scale choices.
The further costs $\mathcal C_P$ and $\mathcal R_0$ enter only
when we apply Proposition~\ref{hp:point}.
\end{lemma}

\begin{proof}
After \eqref{sp:price} the integration over $P\setminus P'$
costs at most one. All sites of $D$ are inside the original
retained set. There is no edge from $P'$ to the previously
integrated region $F=V\setminus D_{\rm all}$. Thus the
remaining original-particle integration is on $D$ with
the kernels there and the contacts having both ends in $D$
in the indicated graph. In particular we do not drop the
contacts from $P'$ to $D\setminus P'$. Any further raw restrictions of
modulus at most one may be retained or dropped. The only
conditional log insertions are on sides with at least one
endpoint in $F$.

We first justify passage from a bounded-range insertion to a
genuine conditional insertion. Every free vertex of the collar
and every pin with a free neighbor there passes both tests.
Indeed on the retained part, at a candidate outside the
$s$-neighborhood of the selected sites the corresponding factor
is $1-B_x$ or $1-F_x$. The other sites, together with the
omitted candidates near $P^+$, are inside the inner part of
$D_{\rm all}$ by \eqref{rc:bounds}. The same observations hold
for the extra layers needed for determining the pieces at the
division, since the gates are retained through $20L$.
In particular the regular hypotheses in this argument are
local consequences of the surviving factors.

The input bounds of the artificial patch hold also in the
raw interior. On all its nonreset cells the retained cutoff
gives $d_C(Y)\le 2H$, so the iteration bound of
\eqref{le:growth} gives $|u_{Y,i}|\le P(\sigma)(1+H)$
there. In applying it near $P$ the reset inputs have distance
$O(1)$ from $tSO(8)$ and the iteration varies only free
vertices. The same bound follows by starting the comparison
iteration of Lemma~\ref{le:torque} at zero. For edges of $E_f$
the readings of $V_M$ agree on all their incident cells
and the fictitious offsets $q$ are clipped to the slab.
There is no such agreement requirement on edges with both
ends in $P$, which use \eqref{sp:subtract}. The normals
meet the local angular condition even at $P'$. The surrounding
unmarked material there has ordinary charts, and propagation
on those cells gives angular error $P(\sigma)(1+H)/t$
on a fixed number of steps. For this check one can use the
unreset $Y$ in the adjacent frozen cells. Likewise the
mean $N$ has the required local angular condition by compact
support. In the exterior of $D$ and at incident pins the
passing checks give the stronger bounds on $M$ and $Y-M$.
Choose $I$ containing the passing interval strictly inside
it, and use the calibrated offset. The scalar
range and the propagation range are much shorter than $L$,
so the stationarity argument for \eqref{hp:tilt} applies
through the required outer shell.

Take all free pieces whose full blocks meet the $12L$-neighborhood
of $D$ and discard outgoing free constraints, keeping the original
contacts to $D$. Use the original assignments of pieces and
radii. This union stays within the retained collar since
$L\gg l$. Lemma~\ref{gr:feasible} supplies the common
feasible shifts and the shifts for all conditional stages
on this union. Its construction needs only the local geometry
of the pieces and their incident pins. At the outer cut the
shifts may simply be restricted from the construction on an
extra layer of the same regular data, since the crossing
constraints are deleted. In particular no information on the
feasibility of the signed exterior is needed. Every bounded-range
insertion reading the $3L$-neighborhood has its original
determining pieces and hence its original value on this union.
By Proposition~\ref{dc:block} it differs from the full averaged
log insertion on this union by at most $Ce^{-c l^{1/8}}$,
uniformly in the retained particle values. This estimate concerns
the omitted log series, independently of which of its exponential
factors were selected earlier. None of those factors is reinserted
in the density.

The full insertion agrees with the conditional one on $\Omega$
with the changed outer centers to accuracy $P_j(R_+)L^{-j}$.
Indeed restrict both to the same ball of radius $cL$ at the
inserted edge, using Lemma~\ref{co:compact} with the same relative
order. The centers in this ball are unchanged. For this use,
the edge being inserted has an endpoint in $F$, thus at distance
at least $5s$ from $A_0$ when geometric sources occur. One may
take $s$ larger than a sufficiently large fixed multiple of $L$
or use the enlarged inner region allowed after
Lemma~\ref{rc:incidence}. The width of the whole-piece
neighborhoods may be increased by fixed factors to cover chart
tests. The compact estimates at the artificial boundary use
the same common shifts, since the changed centers there have
the stated displacement margin and are far from all pin contacts.
This proves the required insertion comparison at every affected
edge with a free endpoint, including the pin contacts.

The changes \eqref{ga:shift} made in Section~\ref{io:sec}
agree exactly with those in Lemma~\ref{hp:ratio} here,
including the changes near the rim of the selected centers.
Indeed every contact in question sees the same distance
to the retained set for selecting centers. Every contributing
ball in \eqref{ga:A} lies inside the unchanged part $D_{6L}$.
The shifted terms use the same data $q=s(V_M)$, $n$ and
$b^{\rm a}=md$ on the necessary free neighborhoods. The
iteration there is unchanged by the price pins or the reset,
since the distance to $P^+$ is large. All edges held fixed
within $D$ are outside the selected free balls and thus give
zero change. This comparison uses equality of the finite shift
formulas even where the individual shifts may be large.

Give a site weight $\mathbf1_U(i)$ and an edge weight
$\theta_e=(\mathbf1_U(i)+\mathbf1_U(j))/2$, distinct from
the incident-cell shares $\theta_{Ce}$. The radius-$L$
division of \eqref{io:ordinary} lies inside $U$ with a margin
and every unexpanded term has weight one. For the part of
weight $\theta_e$ or $\mathbf1_U(i)$ already using the regular
grouped logs, returning to the shifted bounded-range terms
costs the error bound following \eqref{io:ordinary}, by the
passing checks in this collar. For the complementary weight
keep the regular density. At greater distances this uses
the full unrestricted action without any passing identity.

With the normalized pin kernels included once, the weighted
conditional insertions now give the integral
\[
 A_U=\int W_*(X_D)\exp\Big(\sum_{i\in U}l_i^{\rm a}(X_D)\Big)\,dX_D .
\]
In particular, up to the uniform log errors just estimated,
\[
 -\log A(Y)\ge -\log A_U+
   \sum_{e\in E_f}(1-\theta_e)\mathcal R_e+
   \sum_{i\in V\setminus(P\cup U)}\mathcal R_i .
\]
Only edges with nonzero coefficient are read in this display.
Every edge meeting $D$ has both endpoints in $U$, hence it
has coefficient zero. At positive mass Lemma~\ref{hp:ratio} gives
\[
 -\log A_U=-\log(Z_{\rm a}^\Omega/Z_{\rm c}^\Omega)
                              -\sum_{i\in U}l_i^{\rm c}
                              +O(\mathcal E).
\]
All preceding insertion errors were uniform before integration.
By \eqref{co:point} the auxiliary sum with the minus sign is
\[
    \sum_{e\subset\Omega}\theta_e c_{e,l}(q,n)
                +\frac m2\sum_{i\in U}|u_{Y,i}|^2
                +O(\mathcal E).
\]
The edge terms use the induced graph, and the site formula
allows large $|u_{Y,i}|$, with $u_{Y,i}=0$ on $P'$.
The change to the assigned lists near the inner boundary
costs at most $C_\sigma|P|$ by their bounded values on
the clipped slab and the chart ranges. As in \eqref{sp:active},
on an $E_f$ edge combining all diagonal shares with its scalar
subtraction gives the additional $g$ of \eqref{hp:g}.
It vanishes on every changed edge not incident to $D$.
The $g$ on edges incident to $D$ are subtracted in full since
they have weight one. On fully pinned edges and cells use
\eqref{sp:subtract} before this grouping. The bilinear term
of \eqref{le:def} can be restored on the changed region at
negligible cost by \eqref{le:resid}, and the corrections of
\eqref{ob:correction} can be restored there at their suprema.
In the pinned comparison use zero for a correction whenever
its enlarged determining set meets $P$, as specified in the
proof of Lemma~\ref{ob:tiny}. This affects at most
$P(\sigma)|P|$ centers within the retained region and the
omitted unpinned corrections obey the same supremum bound.

In this grouping the whole nonreset volume subtraction is
$-\tau\sum_{C\notin K_P}\mathcal D_C(V_M)$, equal to that
at $G$ by \eqref{sp:null}. Indeed the exterior terms, even
when far outside the inner tube, use the entire grouped
diagonal difference specified in Section~\ref{io:sec}.
Untouched terms already agree with the full formula because
their iteration neighborhoods cannot see the reset. With the
reset convention of \eqref{hp:pinpart}, this is exactly
$H_1(Y)-\tau\sum_{C\in\mathcal C}\mathcal D_C(G_C)$ in
\eqref{hp:insert}, plus the corrections $Q_+(G)$, up to the
stated costs. Here $\mathcal C$ includes the regular cells of
$K_P$. The reset contributions to the two subtractions cancel.

Finally by Lemma~\ref{sp:mask} the number of changed centers,
including all shells, is at most
\[
           C(W+s+L)^8\big(|\mathcal A|+|I_o|+|I_g|\big).
\]
This is a union bound irrespective of the length of a connected
chain of marks. Choose $s$ a sufficiently large fixed multiple
of $L$, and $L\ge W$. In \eqref{hp:err} choose the spatial power
larger than eight and increase $L$ polynomially to absorb
any prescribed further fixed power of $\sigma$. At the fixed
polynomial $l$ the scalar list errors are smaller than every
fixed inverse power. For the restored corrections use
$C_N\sigma^{-N}+P(\sigma)t^{-1/6}$ per center, choosing $N$
after the width. Increase the polynomial lower bound on $t$
last, including this loss as well as $t^{-1/2}$ in \eqref{hp:err}.
The remaining cost $C_\sigma|P|$ has the
bound in \eqref{hp:sumcost} independently of $H$ by
Lemma~\ref{am:selection}. The physical factors and the
choices defining $A$ have used no reset rotations. Thus the
same marginal can be used to choose the rotations from its
mean before applying the comparison.
\end{proof}

\section{Integrating a sector at fixed discrete data}\label{fx:sec}

The pressure comparison has two error budgets. A polynomial in
$\sigma$ per geometric mark is affordable only if its coefficients
are fixed before choosing $H$ and $\tau=c_*/H$. With no geometric
marks, even one such cost could exceed the gain for a single
failed observation. We obtain an absolute error by using one
affine reference when the mean strain is small.

\subsection{Setting and estimate}

Fix a carrier of period scale $L$ as in Proposition~\ref{pu:both},
with $L$ above the polynomial thresholds below. Normalize
by $\exp(-pV)$ using the calibration \eqref{ca:cal} for the
regular list available at the start of the step. Use
$\log t\le\sigma$, $H$ a sufficiently large fixed power of
$\sigma$, and $\tau=c_*/H\ll m=\sigma^{-2}$ with $c_*$ small.
Bounds $C_\sigma$ are polynomial in $1+\sigma$ independently
of $H$ and of the later annular tolerances. Bounds $P_*$
may depend polynomially also on $H$.

Use weak rules with their energy signs and with placement
independent of the initial labels. Assume the per-input bounds
of Sections~\ref{en:section} and~\ref{un:sec}, through order
three with the indicated range weights and angle derivatives.
For added weak lists these bounds and the per-center suprema
can be made smaller than any prescribed inverse power of
$\sigma$ needed below. As there, use moment bounds in centered
variables where specified. For the initial weak correction
use Lemma~\ref{ob:tiny}, with smallness in $G,f$ derivatives
and polynomial moment bounds for angular derivatives.

Let $k$ be the number of geometric marks. If $k>0$ fix one
of the price masks $P=P_j$ from Lemma~\ref{am:selection} and
fix its observations, keeping \eqref{am:good}. If $k=0$ use
$P=\varnothing$ and $Q_j=0$. Denote by $K_P$ the cells
reserved for the pin price, by $\mathscr C$ the remaining
ordinary cells, and by $N$ the number of free vertices.
Fix also the four sparse witness sets $I_o,J_o,I_g,J_g$ for
observations and the grid, and the selected initial small factors.
Write $N'$ for the total witness count plus the sum of orders
of the latter factors. Use the initial rules with their absolute
upper bounds, retaining all triggers. Let $A_{\rm add}$
bound the sum of log moduli from surviving
marks, the cost of restoring bounded exceptional terms and
any other bounded log weights. Thus a surviving mark of order
$q$ at level $i$ contributes $-.90q m_i$ under \eqref{cl:hyp}.

On disjoint ordinary annular bands away from the entire
initial occupied regions impose the numerical failures of
Proposition~\ref{ex:failure}, with its hypotheses on the scales
and on the test spacings relative to $b=t+a$ calibrated by
\eqref{ca:cal}. A scalar upper bound $\exp(-c d_\alpha^2)$
may replace a failure at tolerance $d_\alpha$. Denote the
whole list, including these alternatives, by $\mathfrak J$.
Bounded overlap with a fixed bound is sufficient.

\begin{proposition}\label{fx:integral}
Under these conditions, with $t$ sufficiently large as specified,
let $\mathcal Z$ be the nonnegative upper integral over the
remaining observations, original variables and auxiliary labels,
using the Euclidean mean-zero convention for $k=0$. There are
fixed $c,\delta>0$ for which
\begin{align}
 \log\mathcal Z\le A_{\rm add}
  &-c\left(t|\mathcal I|+Hk+Q_j+t\mathcal E+
                 \sigma^\delta N'+\sum_{\alpha\in\mathfrak J}d_\alpha^2\right)
                   \notag\\
  &+C_\sigma\left(k+\sum_{\ell\le C L}N_\ell(P)\right)+C .
                                                    \label{fx:fixed}
\end{align}
Here $\mathcal I$ is the list of exceptional simplices and
$\ell$ ranges over dyadic radii. With $\bar Y$ a compatible
mean of the observations at the fixed pin values we use
\[
 \mathcal E=\sum_T\operatorname{dist}^2
                (D_T\bar Y/t,(b/t)SO(8)),
\]
including all the pinned and exceptional cells. This gives
the map and the estimate required in \eqref{fo:fixed} after
allowing the stated translation and exceptional-term costs there.
The estimate holds also for a measurable restriction of positive
mass, with its own mean. For the zero integral no mean is needed.
\end{proposition}

\paragraph{Order of the choices.}
After fixing the short ranges in Section~\ref{ob:sec}, choose
the threshold $K_*$ in \eqref{hp:loss} polynomially in $\sigma$.
Use the nonexceptional variance bounds $C_\sigma$ from
Section~\ref{un:sec} and \eqref{le:growth}. Next choose the
chart radius for Proposition~\ref{ta:tails} and
Corollary~\ref{ta:stress}, then $\ell_0$ in
Lemma~\ref{am:selection} larger than fixed multiples of these
ranges. Take $K$ there large compared with the coefficients of
the linear collar costs below. All these choices precede $H$.
Take $H$ large compared with the resulting costs per geometric
mark. The matching widths and witness separations may depend
polynomially on $1+\sigma+H$. Finally enlarge the polynomial
thresholds on $t,L$. See Section~\ref{pr:choices}.

\subsection{The variational comparison}

First truncate the free observations to bounded sets, fixing
or removing the common translation. One may further truncate
the marginal density from above. This ensures finite entropy
for the trial law of positive mass. We remove the truncations
at the end.

At nonempty masks use \eqref{sp:price}, retaining
the indicated support bounds on $K_P$ and \eqref{am:good}.
In addition to a fixed fraction of $c(t|\mathcal I|+Q_j)$
keep a fixed fraction of
$c\sum_{C\in K_P\setminus\mathcal I}d_C(Y)$, at total cost
$C_\sigma k$. The unmarked cutoffs still give $d_C(Y)\le2H$
in the designated collar. On all pinned
simplices $|D_TY|\le Ct$. On these entirely pinned cells the
gradients of the trial and its mean coincide. For mixed cells
we will use \eqref{am:mean}.
For a pinned regular cell the contribution to $t\mathcal E$
is at most $C(1+d_C(Y))^2/t\le C(1+d_C(Y))$, by testing
the nearest $tR$. Each exceptional simplex costs at most $Ct$.
These costs use a fixed fraction of the retained pin prices,
up to $C_\sigma k$. We only use cutoffs retained in the density.

Passing from $P^+$ to $P$ regroups \eqref{sp:density}. On
$P^+\setminus P$ the kernels and contacts rejoin
\eqref{rc:split}. The cells in $K_{P^+}\setminus K_P$ give
their unmarked cutoffs and volume factors. The special tests
are supported on compulsory pins.

The grid selections $I_g,J_g$ are jointly separated by
Section~\ref{rc:section}. Condition the grid law on these
failures, extracting $\exp(-cT(|I_g|+|J_g|))$ by
Proposition~\ref{gr:grid}, where $T$ counts rounds.
A null event gives zero integral. Include the independent
normalized priorities. This gives a label law $\lambda$
independent of the free observations. Apply
Lemma~\ref{hp:convert} at fixed labels, integrating the
remaining pin kernels exactly once and keeping crossing
contacts, triggers, matching checks and numerical failures.
Reserve the small-factor savings once, by order.

Let $p_1$ be the unnormalized marginal on $(Y,\text{labels})$
of the restricted integral and $p_2$ its unrestricted upper
bound, also unnormalized and defined before choosing reset
rotations. Use $\log p_1\le\log p_2$ in the variational
inequality. The trial keeps its own mean. In contrast, $u_1$
in Section~\ref{hp:matrix} uses the mean under the patch integral
$Z_{\rm a}^\Omega$ in $p_2$, independent of the restriction.

Normalize the trial density relative to $dY\,d\lambda$. The free
coordinates of $Y$ are in the pinned affine space or in the
mean-zero affine space with the prescribed periods. Write
$\bar Y$ for its mean, including the fixed pin values. In
the following estimates $X$ denotes the centered \emph{reference
fluctuation}, no longer an original particle coordinate. Put
$G=DY$ on $\mathscr C$, $M=\mathbb EG$ and
\[
 E_2=\sum_{C\in\mathscr C}\min_{R\in SO(8)}|M_C-bR|_C^2 .
\]
Here and below $E_2$ is defined by these minima, even when
we later choose a common affine reference.
The part of $t^2\mathcal E$ on $\mathscr C$ is at most
$C E_2$. Use $O_C=bR_C$ minimizing this cell norm, except
when we specify a common reference on a full torus. Put the
same reset $G_C=M_C=O_C$ on all regular cells of $K_P$,
where the rotations can be chosen arbitrarily. All inserted
affine determinant terms use these bases. Let $X$ have the
tilted centered law of
\[
 H_o(X)=\mathcal V_R(G_0)+\text{weak energy at }G_0,
 \qquad G_0=O+DX ,
\]
as in Sections~\ref{en:jet} and~\ref{le:section}, with
$\mathcal P_0=p_R(0)$. We use $\mathcal V_R$ including the
weak energy in the rest of this section. For later regular terms
use the same placement in the trial and reference. Resetting a cell can
change an actual weak term with an input there. Charge twice
the supremum of every such term, at most
$C|P|\sum_i(1+R_i)^8 e^{-.90m_i}=o(|P|)$ by \eqref{ge:vol}
and Section~\ref{pr:choices}. For the initial weak term use
the pin convention of Lemma~\ref{ob:tiny} and the costs of
Lemma~\ref{hp:convert}.

In common orthonormal coordinates couple $X$ and $Y-\bar Y$
by Lemma~\ref{ex:quantile}. Then sample the labels conditionally
on $Y$ from the trial law. For $0\le u\le1$ put
$X_u=X+u(Y-\bar Y-X)$. All these fields are centered. Write $\mathsf h$ for
differential entropy on the variation space. The
variational inequality against the tilted reference gives
\[
 u(\mathsf h(Y)-\mathsf h(X))\le\mathsf h(X_u)-\mathsf h(X)
 \le\mathbb E\left[\mathcal V_R(O+DX_u)-\mathcal V_R(G_0)\right].
\]
The first inequality is the scalar-weight assertion of the lemma.
The tilt contributes zero by centering. Divide by $u$ and let
$u\downarrow0$, using bounded Hessian and second moments, to get
\begin{equation}\label{fx:entropy}
 \mathsf h(Y)-\mathsf h(X)
    \le \mathbb E D_G\mathcal V_R(G_0)[D(Y-\bar Y-X)] .
\end{equation}
In zero free dimensions this bound reads $0\le0$.

The trial log integral is at most $\mathsf h(Y)$ minus the
expected trial negative log density, since the conditional
entropy of the labels relative to $\lambda$ is nonpositive.
This last fact follows by Jensen's inequality for $x\log x$.
We use the integrated contact comparison of Section~\ref{le:cancel}
and \eqref{hp:main}. Put
\[
 Z=G-G_0,\quad u_0=u_R(G_0),\qquad
 w=z-u_0,\quad W=Z+Dw,\qquad V_0=G_0+Du_0 ,
\]
where $z=u_1$ is the correction of Section~\ref{hp:scalar}.
All corrections vanish at pins. In particular
\[
       G-O=DX+W-Dw,\qquad
       \mathbb EW=M-O+D\mathbb Ew .
\]
There is no centering assumption on $w$.
Since $Z=D(Y-\bar Y-X)+(M-O)$, \eqref{fx:entropy} cancels
the random part of the tangent on $Z$. The remaining
contribution to the log integral is
$-\mathbb E D_G\mathcal V_R(G_0)[M-O]$, giving the positive
stress sign in \eqref{fx:linear} below.
Use $Q_R(G_0,0)$ and replace $B_R$ by
$B_R+\partial_f Q_R(\cdot,0)$ as after Lemma~\ref{ob:tiny}.
The enlarged observable satisfies Corollary~\ref{un:local}.
Other weak rules use the same physical formula on both sides.
Their Taylor errors are absorbed since $\|Z\|^2\le
C(\|W\|^2+\|w\|^2)$ and their Hessians are $o(\tau)$. We have
$\mathsf h(X)-\mathbb E\mathcal V_R(G_0)=\mathcal P_0$.
Thus the terms left from the reference value and tangent,
including the pressure constants away from $K_P$, are
\begin{equation}\label{fx:linear}
 \mathcal P_0+
 \sum_{T\subset\mathscr C}S_{R,T}:R_{C(T)}^t(M_T-O_T)
      -\sum_{C\in\mathscr C}U_C(\bar Y).
\end{equation}
Here we used \eqref{sp:null}, since the volume charge can
be evaluated at the trial mean. All determinant terms with
coefficient $\tau$ are already accounted for in
\eqref{le:trial}. On reset cells the subtracted constant
includes the determinant value at $O_C$, and the matching
affine subtraction at that same input gives this value
as well. The remaining bounded constants on such cells cost
$C_\sigma k$. On mixed cells the both-pinned edge values
use the cancellation in \eqref{sp:subtract} before the
contact tangent is applied.

We list the positive costs still available after forming
\eqref{fx:linear}. They enter the upper bound with a minus sign.
In addition to the selected contact tests of \eqref{hp:gain},
the bounds \eqref{hp:main} and \eqref{le:trial} give fixed
positive multiples of
\begin{align}
 &\tau E_2+
       \mathbb E\left(\tau\|W\|^2+m\|w\|^2\right),\label{fx:weak}\\
 &\mathbb E\sum_C{\bf1}_{\{h_C\le K_*\}}
       \rho(S_{R,C}(W_C)),\qquad
         \rho(s)=\min(s^2,s),\label{fx:strong}\\
 &\mathbb E\sum_{\substack{C\notin\mathcal B\\
                            h_C+|W_C|_C\le t/P_*}}
                 \sum_{T\subset C}|\operatorname{sym}(R_C^t W_T)|^2 .
                                                         \label{fx:bands}
\end{align}
Use $h_C=|V_{0,C}-O_C|_C$ and
$S_{R,C}(W_C)^2=|\operatorname{sym}(R_C^t A_C(W_C))|^2+
 |N_C(W_C)|_C^2$. The set $\mathcal B$ here consists of altered
cells, in distinction from the covering budget $\mathcal B$
of Section~\ref{en:section}. For \eqref{fx:bands} use
$\sum_{T\subset C}|\operatorname{sym}(R_C^tW_T)|^2
\le C S_{R,C}(W_C)^2$ by splitting off the cell average.
In \eqref{fx:strong} it suffices
to keep the ordinary cells outside the short pin collar.
Below we account for the errors, including the determinant
term for a common affine frame with differing periods. Split
each gain into a fixed number of positive fractions.

\subsection{Pressure and stress in the presence of geometric errors}

Use cellwise minimizing frames when $k>0$ or $E_2>H^2$. Set
\[
 \mathfrak b=\sum_{\ell\le C L}N_\ell(P)+N/L^8 .
\]
The regular domain and the pin convention satisfy the chart
and star hypotheses of Section~\ref{en:section}, by
Lemma~\ref{sp:mask} and the full ordinary stars at the free
vertices. The covering numbers use the entire original
carrier graph, with all pin--pin edges retained for the
metric. Thus at most $C s^8 N_s(P)$ free vertices lie
within distance $s\ge1$ of the pins, by covering $P$ at
scale $s$ and doubling the radii. Every component meets a pin when
there are pins, by connectedness of the original graph. With
no pins the carrier is a lattice quotient of bounded shape,
as detailed below. On each full star use the fitted site frame
from \eqref{en:omeg}, giving $\Omega_f\le C E_2/t^2$.
By Proposition~\ref{un:main} and Corollary~\ref{un:local},
\begin{align}
 \mathcal P_0-N\psi(a)&\le C_\sigma\mathfrak b+P_* E_2/t^2,
       \notag\\
 \sum_{T\subset\mathscr C}|S_{R,T}-\bar S_T|^2+
     \|\mathbb E B_R(G_0)\|^2
       &\le C_\sigma\mathfrak b+P_* E_2/t^2 .\label{fx:sum}
\end{align}
The last observable has zero homogeneous mean by site inversion.
This pays its cost in \eqref{le:trial}. All error terms
$P_*E_2/t^2$ with the finitely many polynomial factors needed
below are paid by an arbitrarily small fraction of \eqref{fx:weak}
for sufficiently large $t$.

Use \eqref{sp:constants} and \eqref{ca:cal}. The pressure
contribution at $bI$ per unit material volume equals
$c_t+p_t(b^8-t^8)=\psi(a)$, and the coefficient of the
trace increment is $p_t b^7=\psi'(a)/8$, with $p_t=p/t^8$.
We have
\[
             \left|\sum_{C\in\mathscr C}v_C-N\right|
                               \le C|P|.
\]
Indeed assigning equal shares to the vertices of each cell
gives one unit at each free vertex by fullness and the unit
lattice covolume, and at most a bounded share at any pin.
Apply \eqref{ge:rem} to $\bar Y/t$, using as bounded comparison
matrices $(b/t)R_C$, with all cells of $K_P$ in the bounded
part. The truncation level in Proposition~\ref{ge:det} is
a fixed constant here, since these comparisons and the scaled
pinned gradients are bounded. It is independent of the
geometric threshold $H$. This gives
\begin{align}
 \Big|\sum_{C\in\mathscr C} U_C(\bar Y)-N\psi(a)
       -\frac{\psi'(a)}8\sum_{T\subset\mathscr C}v_T
          \operatorname{tr}(R_C^t M_T-bI)\Big|
                         \le C|P|+C E_2/t .\label{fx:det}
\end{align}
Here $C=C(T)$ when indexed through a simplex. In particular
no pointwise bound on the unpinned slopes is used for the
determinant remainder.

The edge decomposition in the proof of \eqref{en:cal},
applied just to the homogeneous stresses, yields
\begin{align}
 &\left|\sum_{T\subset\mathscr C}
   (\bar S_T-\tfrac18\psi'(a)v_T I):(R_C^t M_T-bI)\right|
       \notag\\
 &\hspace{18mm}\le C_\sigma E_2/t+
    C_\sigma\sum_{C\in\mathscr C:\,\operatorname{dist}(C,P)\le C}
                              |M_C-O_C|_C .\label{fx:edge}
\end{align}
Indeed retain the absolute values at incomplete edge stars
instead of applying Cauchy--Schwarz to their sum. Include
also any change of homogeneous coefficients at incomplete
incidences in the last sum. Using
$C_\sigma\sqrt{|P|}\sqrt{E_2}$ and absorbing against
$\tau E_2$ would cost $C_\sigma H|P|$. We retain the linear
collar sum for \eqref{am:mean}.

Write $b_C'$ for the cell functional with coefficients
$S_{R,T}-\bar S_T$ in the rotated axes. Its norm uses
the dual of the weighted cell norm. By \eqref{fx:sum} the
sum of its squared norms is bounded by
$C_\sigma\mathfrak b+P_* E_2/t^2$. Moreover all these norms,
and all moments of any required fixed order of the individual
reference gradients, have bounds $P_*$ everywhere by the weak
ellipticity and Lemma~\ref{le:torque}. Outside a deterministic
exceptional list of at most $P_* E_2/t^2$ cells, the same
bounds hold with $C_\sigma$, by the exception estimate after
Proposition~\ref{un:main}. Enlarge this list by all polynomial
neighborhoods needed for the reference moment checks. Outside
the $\ell_0$ collar of $P$, include also the exceptions from
Corollary~\ref{ta:stress} with a sufficiently small fixed
accuracy $\epsilon_1$. The count still has the same form,
allowing larger $P_*$. In particular, off the collar and the
exceptional list $|b_C'|\le\epsilon_1$.

For the exceptional list $\mathcal X$, including its terms
in \eqref{fx:edge}, the cost is at most
\[
 \sum_{C\in\mathcal X}(|b'_C|+C_\sigma)|M_C-O_C|_C
 \le \xi\tau E_2+C_\xi\tau^{-1}P_*|\mathcal X|
 \le \xi\tau E_2+P_* E_2/t^2 .
\]
Here $\xi>0$ can be arbitrarily small and the last $P_*$
absorbs $\tau^{-1}$.
On the nonexceptional part of
the $\ell_0$ collar the stress pairing and the last sum of
\eqref{fx:edge} together cost at most
\begin{equation}\label{fx:collar}
 C'_\sigma k+C''_\sigma Q_j/K+
       (C''_\sigma/t)\mathbb E(\|W\|^2+\|w\|^2)
\end{equation}
by \eqref{am:mean}, applied to $G-O=DX+W-Dw$. Here
$C''_\sigma$ is fixed independently of the choice of $K$.
The price $Q_j$ is fixed by $Y_P$.

For the remaining pairings let $\mathscr S_C$ project the
cell array onto the complement of the constant infinitesimal
rotation increments $R_CA$, $A^t=-A$. Thus
$|\mathscr S_C W|_C=S_{R,C}(W_C)$.
Stationarity of the minimizing rotation gives
$\mathscr S_C(M-O)=M-O$. Therefore it suffices to estimate
$|b_C'|\mathbb E S_{R,C}(W_C)$ and
$|b_C'|\mathbb E|D_Cw|_C$. The latter uses a small fraction of
the mass in \eqref{fx:weak} and
$C\sigma^2\sum_C|b_C'|^2$. On $h_C\le K_*$ use
\[
 |b_C'|s\le \xi\rho(s)+C_\xi |b_C'|^2,\quad s\ge0,
                          \qquad |b_C'|\le\epsilon_1\le\xi,
\]
with $\xi$ sufficiently small for \eqref{fx:strong}. For
$h_C>K_*$ use a small fraction of the weak quadratic cost and
$C\tau^{-1}|b_C'|^2\mathbb P(h_C>K_*)$. This probability is
$o(\tau)$ by \eqref{le:growth}, the log-concave tails of the
nonexceptional linear increments and the polynomial number
of local readings. Thus the squared norm bound in \eqref{fx:sum}
pays all remaining terms.

Combining with \eqref{fx:det} bounds \eqref{fx:linear}, after
small fractions of the available gains, by
$C_\sigma(k+\mathfrak b)+C''_\sigma Q_j/K$.
When $k>0$ this has the required form. When $k=0$ we have
only $C_\sigma N/L^8\le C_\sigma$ left, which is absorbed by
a small part of $\tau E_2$ since here $E_2>H^2$ and $H$ was
taken large compared with this polynomial.

\subsection{A torus without pins}

With no geometric marks the carrier is a translation quotient
$E_8/\Lambda$. Indeed the complete flat universal cover develops
isometrically onto $\mathbb R^8$ by lifting segments and their
homotopies. Since the deck group is abelian, each deck isometry
has invariant displacement norm, bounded by compactness of
the quotient. It must be a translation.
The marking maps $\Lambda$ isomorphically onto the physical
periods $\Gamma$. A walk along a primitive root basis costs
$O(|v|)$ steps for a period $v\in\Lambda$, giving
$|v|\ge c L$ for $v\ne0$ by \eqref{ge:period}. The linear
map carrying $\Lambda$ onto $\Gamma$ has bounded norm by the
same walk bound and rational approximation. Its determinant
$V/N$ is bounded below by \eqref{ge:vol}, so its inverse
carries the physical period basis to a material basis of
bounded shape.

We give a finite-size estimate on the \emph{average} stress
for any such homogeneous torus with a common rotation $R$,
in its material axes. With all rule parameters fixed, let
$P_\Lambda(B)=\log\int\exp(-V_0(B+Dy))\,dy$ on the
mean-zero space, keeping the affine subtraction fixed at $bI$.
For $|B|\le1$ it is centered by translations. Then for a
limiting function $P_\infty$,
\begin{align}
 P_\Lambda(B)&=N P_\infty(B)-8\log L+O(1),\notag\\
 \left|N^{-1}\nabla P_\Lambda(0)-\tfrac18\psi'(a) I\right|
                                           &\le C N^{-1/2}.
                                                 \label{fx:flat}
\end{align}
The constant in $O(1)$ is absolute. Apply
Proposition~\ref{wk:main} in fixed axes. For $|B|\le1$
the moment hypotheses persist by \eqref{le:growth} and
the derivative bounds, and the local sufficient test for
strong curvature only needs a factor two in the threshold.
For scalar shifts $B=hI$ with $a+h$ in the calibration
interval, the affine subtraction gives
\[
 P_\infty(hI)=\psi(a+h)
      +\tau t^{-6}\big(b^8+8b^7h-(b+h)^8\big).
\]
Indeed the sum of periodic gradients vanishes with the
simplex volume weights. The last term is $O(\tau h^2)$.

The second derivatives of $N^{-1}P_\Lambda$ lie between
$-CI$ and zero by the ambient upper bound and convexity,
or by the differentiated formula with Brascamp--Lieb.
Consequently $P_\infty$ has Lipschitz first derivatives with
the same bound on the interior. On the quotients $E_8/m E_8$
the derivative at zero is invariant by conjugation under
the direct lattice symmetries. It is scalar, already by the
diagonal sign changes in pairs and the even coordinate
permutations. Its contraction with $I$ is $\psi'(a)$
by the displayed scalar-shift formula. Use
difference quotients of step $N^{-1/2}$ in the first line
to obtain the second line of \eqref{fx:flat}.

Now suppose $k=0$, $E_2\le H^2$. Write $F$ for the linear
map carrying the material periods to $t\Gamma$, and choose
$R$ with $bR$ nearest to $F$. The lifts have
$Y_i=Fi+v_i$ with periodic $v$. In particular
$\sum v_T M_T=NF$ and $\sum_C V_C(\bar Y)=N\det F$,
by periodicity of the variation and the signed volume identity.
Geometric rigidity \cite[Theorem 3.1]{en:FJM} gives,
with $B=R^tF-bI$,
\begin{equation}\label{fx:FJM}
       \sum_T |M_T-bR|^2+N|B|^2\le C E_2,\qquad |B|\le1.
\end{equation}
The rigidity constant is uniform. One may apply the theorem
on a ball of radius $CL$ covering a fundamental parallelepiped,
using the lifted affine-periodic mean, since the enlarged
ball uses only boundedly many periods. Test the deviation
of $F$ by the weighted mean gradient and then use the
minimizing property of $R$. The last bound follows by the
lower threshold on $L$, and $B$ is symmetric by stationarity.

Use $O_C=bR$ throughout. The load $d$ in \eqref{hx:d}
vanishes, so there is no $B_R$ cost. The different periods
of this affine reference give the extra term in
Proposition~\ref{hp:point}, namely
\[
 J_R(M)-\tau\mathcal D(M)
   =\tau N t^{-6}
      (b^8+b^7\operatorname{tr} B-\det(bI+B))
      \ge -C\tau N|B|^2 .
\]
The gain $\tau\|M-O\|^2$ still controls $\tau E_2$ by
the definition of $E_2$.

The stress pairing in \eqref{fx:linear} now tests only
the affine increment $B$. In fact each simplex type is
summed over its translates with a common coefficient, and
the gradients of any periodic variation sum to zero in each
such family. By \eqref{fx:flat}, \eqref{ca:cal} and Taylor
expansion of $\det(bI+B)$, \eqref{fx:linear} is bounded by
\[
  -8\log L+C+C\sqrt N |B|+C N|B|^2/t .
\]
Thus it is enough to obtain a fixed positive multiple of
$N|B|^2$ in the gains. This will also absorb the error
$C\tau N|B|^2$ just computed.

Let $A_s$ be the quantity in \eqref{fx:strong} and
$A_w=\mathbb E\|W\|^2$. On this homogeneous reference
every gradient has variance at most $C_\sigma$ by
\eqref{un:cov}. Thus $\mathbb P(h_C>K_*)\le \epsilon\tau$
at each cell for arbitrary fixed $\epsilon>0$ and sufficiently
large $\sigma$. From the affine-periodic identity for $W$
we have
\[
 B=N^{-1}\sum_C v_C\,\mathbb E
                        \operatorname{sym}(R^t A_C(W_C)).
\]
Split at $h_C=K_*$, and on the good part at $S_{R,C}=1$.
Cauchy--Schwarz gives
\[
       |B|\le C\big((A_s/N)^{1/2}+A_s/N+
                              (\epsilon\tau A_w/N)^{1/2}\big).
\]
When $A_s\ge N$ use $|B|\le1$, and otherwise square the
last inequality. This yields
$N|B|^2\le C(A_s+\epsilon\tau A_w)$. Fixed fractions of
\eqref{fx:weak} and \eqref{fx:strong} pay the desired cost.
Here the sign of the determinant remainder at a nonscalar
affine increment need not be known. We have proved the
required pressure estimate with an absolute error and with
fixed fractions of every other gain still available.

\subsection{Altered cells and observation failures}

Return to both cases. In the common affine case there is
no geometric collar or deterministic exceptional list.
Otherwise use the deterministic exceptions following
\eqref{fx:edge}. On a nonexceptional propagation neighborhood
the individual $DX$ entries have centered log-concave tails
at scale $C_\sigma$. In particular by \eqref{le:growth} the
probability that $h_C$, $|u_{0,i}|$ or a specified reference
gradient there exceeds $K_*$ is at most
$C\exp(-c\sigma^{\delta_1})$ with fixed $\delta_1>0$.
The same is true with fixed polynomial moment weights, by
Cauchy--Schwarz. This argument also works near pins, with the
available inputs and their stated moment bounds.

Use the linear collar alternative of \eqref{hp:localprice}
on altered cells within the $\ell_0$ collar with $h_C\le K_*$.
Together with the mixed-edge charge $\mathcal C_P$ in
\eqref{hp:main} this costs at most
\[
                       C'_\sigma k+C''_\sigma Q_j/K .
\]
Indeed the strain terms on nonreset cells in that comparison
lie within the $4\ell_0$ collar after the scalar range is
included. Each is used at most $C_\sigma$ times by polynomial
volume growth over the scalar range. Thus only the constant
term uses the size estimate for the number of pins and the
coefficient $C''_\sigma$ is fixed before $K$. Taking $K$
large enough pays both this charge proportional to $Q_j/K$
and the one in \eqref{fx:collar} from a small fraction of the
price in Lemma~\ref{am:selection}.

Every remaining altered-cell loss $\mathcal R_0$ of the
contact comparison has the indicated bound of the form
$C_\sigma H(1+h_C^2)$ at a cell, multiplied outside the
collar by the indicator of $h_C>K_*$ or of some reference
offset outside $I_1$. Inside the collar, after the preceding
linear alternative, only $h_C>K_*$ is needed. The altered
region and all identifying neighborhoods can be included in
a deterministic union of at most $P_*(k+N')$ cells. This is
true even if the actual patch depends on the labels, by the
retained-region bounds of Section~\ref{rc:section} and the
size bound used in \eqref{hp:sumcost}. Use the unreduced
polynomial cost on the deterministic exceptions. Its total
expectation is $P_* E_2/t^2$ by the rough moment bounds.
Elsewhere apply Proposition~\ref{ta:tails} to every relevant
reading outside the collar. Choose $\delta_0$ small enough
for the fixed margin inside $I_1$ and the reference tests
in \eqref{hp:gain}. The local hypotheses were verified in
Section~\ref{ta:sec}, with the weak force errors bounded by
Lemma~\ref{ob:tiny} and the stated weak-list assumptions.
Thus all remaining expected losses sum to $o(1)(k+N')$ by
Cauchy--Schwarz. The same small error allowance, in addition
to $C_\sigma k$, covers the conversion errors in
\eqref{hp:sumcost}. Any residual modification cost of
\eqref{le:trial} is negligible as well, since
$z-u_+(G)$ vanishes off the altered neighborhoods and is
bounded there by $P_*$ by the kernel, collar and iteration
bounds. Here $\mathcal E$ in \eqref{hp:main} is included in the
patch costs. In \eqref{fx:fixed} it denotes the strain of
the mean.

For each witness in $I_o\cup J_o$ take its full comparison
chart with the required extra margins. The two lists together
are separated, as for the grid, and the charts are disjoint
and outside the collar. At most $P_* E_2/t^2$ charts can
intersect the deterministic exceptions. On all the others,
the expected number failing any of the reference requirements
is $o(1)(|I_o|+|J_o|)$ by the same tail estimates and union
bounds. Use deterministic enlarged neighborhoods including
all choices of the failed reading. The trial proxy can be
unrestricted at a removal witness, as in \eqref{hp:gain}.
A fixed fraction of that gain thus pays $c\sigma^\gamma$
per observation witness in expectation up to
$P_* E_2/t^2$. The alternatives using large $|W_C|$ or
large $|w_i|$ spend only a fixed fraction of \eqref{fx:weak}
by disjointness. Together with the grid probability and the
reserved per-order small factor bounds we get
$c\sigma^\delta N'$ for some fixed $\delta>0$, decreasing
the exponent as necessary.

\subsection{Numerical failures and conclusion}

On each tested ordinary annulus, $Y-X+w$ has gradient
$bR_C+W_T$ in the sense of \eqref{ex:cost}. The reference
satisfies \eqref{ex:refweak} by \eqref{le:ell} and its
strong part, with the weak corrections absorbed. The
individual exceptional probabilities there are $O(\tau^4)$
by the crude subgaussian bound for $DX$ at scale $P_*$
together with \eqref{le:growth}. Take $q_T=1$ on the
cells in \eqref{fx:bands} and $q_T=\tau$ elsewhere.
Use the extra layer allowed in Section~\ref{ex:sec} to include
all simplices of any cell meeting the test annulus $U$, and
its original vertices. This pays the entire cell norm of
$W_C$ in \eqref{ex:cost}. The inclusion preserves bounded
overlap by the margins in the numerical tests. All tested
cells are outside the altered regions. We check
\eqref{ex:qtest} even when the tolerances increase without
bound. On $E_U\le d_\alpha^2$ at most
$C P_*^2 d_\alpha^2/(\tau t^2)$ simplices can have
$|W_C|_C>t/(2P_*)$. Their contribution to the normalized
inverse fourth moment is at most
\[
       C P_*^2 d_\alpha^2/(\tau^5 t^2 r_\alpha^8).
\]
This is small by the threshold on $d_\alpha$ in
Proposition~\ref{ex:failure} with its polynomial sufficiently
large. At every simplex the probability of
$h_C>t/(2P_*)$ is $o(\tau^4)$ by the same subgaussian
bound. The expected normalized contribution from these
events is thus $o(1)$, proving the requirement by Markov's
inequality. The trial retains every numerical trigger, so
the corresponding product of cutoffs is strictly below one
almost surely. Proposition~\ref{ex:failure} gives
$\mathbb E E_U\ge c d_\alpha^2$ for that annulus.
By bounded overlap, $\sum_U\mathbb E E_U$ is bounded by a
fixed multiple of \eqref{fx:weak} and \eqref{fx:bands}.
Use a small fixed fraction of these gains and include the
scalar alternatives directly.

Combining all estimates leaves a fixed multiple of
$\tau E_2$ and of
$\mathbb E(\tau\|W\|^2+m\|w\|^2)$. Since $\tau\gg1/t$,
the first of these and the pin estimates pay
$ct\mathcal E$. Reserve $cHk$ from the mask price
$Q_j\ge Hk$. This proves \eqref{fx:fixed} for the bounded
truncations. In particular they have uniformly bounded mass
for fixed data. If the full mass is positive, their log masses
are bounded below along increasing truncations eventually.
The unused second-moment gain and
$G-O=DX+W-Dw$ then give a uniform bound on their second
moments of the free gradients, using the weak estimates
for $DX$ and bounded $O$. At fixed data this bounds the
second moments of all free coordinates by the pinned or
mean-zero Poincar\'e inequality, after subtracting any fixed
compatible lift with the indicated periods and boundary.
The truncated means thus converge to the full mean by
uniform integrability, and \eqref{fx:fixed} passes to the
limit. Exactly the same argument starts from any restriction
of positive mass. This completes the proof of
Proposition~\ref{fx:integral}.

\guide{Successive changes of filling}

\section{Signed integration by replacing interiors}
\label{sn:sec}

A forward step removes selected interiors and samples regular
fillings at their traces. The inverse sum recovers the output
density as an identity of signed measures. We divide only by
the regular conditional integral and by rejection probabilities,
both strictly positive. The analytic input is the single-interior
bound \eqref{sn:insert}, proved in Proposition~\ref{cl:insertion}
using only earlier levels.

\subsection{The data at a step}

Take the scales of \eqref{fo:scales}. Write
$r=r_j$, $R=R_j$ at step $j$, with $R\gg r$,
$r\gg 100 R_{j-1}$ for $j>0$ and $r_0$ sufficiently large.
Use the intrinsic metric $\rho$ and the admissible carriers of
Proposition~\ref{pu:transfer}, including their period markings.
Take $L\ge C_*R$ with $C_*$ sufficiently large. We keep the
physical coordinates of the observations $Y$ in thermal units.
The carrier sums, collar identifications and changes of lifts
have the measure convention of Section~\ref{ca:sumsec}. There
is no requirement of a physical embedding of $Y$.

The identity uses three locality conditions.
\begin{enumerate}
\item Each recorded object has a connected occupied set
containing every argument needed to check its admissibility
and evaluate its weight. Occupy all exceptional vertices.
If several recorded centers form one object use the union
of their neighborhoods.
\item Outside the occupied sets the initial weight consists of
ordinary terms of range at most $w\ll r_0$. Include in each
reading set its center, its placement test and the arguments
of any site constants or pressure terms, even for a constant
value.
\item Choose occupied sets before integrating coordinates and
numerical labels. A structurally possible object can have
weight zero. Its absence imposes no additional test.
\end{enumerate}
Tests sharing a label must belong to the same component.
Unused labels integrate to one, so terms on disjoint components
still factor after integration by Fubini.

For the initial identity of Proposition~\ref{io:identity}, use
the determining neighborhoods given at the end of
Section~\ref{co:sec}. Take as centers the vertices of $A_0$,
the selections $I_g,I_o,J_g,J_o$ and the recorded sites of
the nonconstant factors. Use one center per order-one site or
edge factor and at most $Cp$ per connected occurrence of order
$p$ by Section~\ref{rc:section}. Occupy the graph balls of
radius $w$ about these centers. Repetitions count once in the
union. They count with multiplicity in the number of cores in
Section~\ref{fo:sec}.

Take $w$ larger than fixed multiples of the initial ranges
and their required sums. Consecutive steps in a code are then
within $w/10$ of each other, and exceptional component searches
lie in the connected union of the balls at their cells.
The identity uses the deterministic $P^+$ in
Section~\ref{am:sec}. No smaller mask chosen to bound the
integral enters the recording. By \eqref{rc:bounds} the
retained region and its comparison collar, including their
membership tests, lie in these neighborhoods. The removal
identities read only $B_{2s}(J_g\cup J_o)$ with the initial
separation $s$. No grid or hard tests on observations remain
in the regular exterior.

For later marks use intrinsic balls, including all vertices
of cells meeting the closed ball. The resulting vertex set is
connected by following paths from the center through intersecting
cells. This enlargement adds at most a bounded distance.

Write $G_{<l}$ for a carrier $G$ with its current observations,
the initial data, and just the selected marks born strictly
before $l$. The density $\omega_j$ at the start of step $j$
has the following form.
\begin{enumerate}
\item Start with the initial factors on the current carrier.
\item For every $l<j$ add a log term $W_l$ at every vertex
having an ordinary complete chart of radius $20R_l$,
regardless of occupation. This is a smooth function of the
observed increments, identical in ordinary charts. Also add
a sum $E_l$ of bounded log terms, one per vertex, evaluated on
$G_{<l}$. Such a term uses a neighborhood of radius $30R_l$
and vanishes when the center has a complete chart of radius
$20R_l$ free of occupied vertices of this prefix.
\item Multiply by $L_l(G_{<l})$, the rejection product defined
below, and by the signed weights of the selected connected
marks born at $l$, evaluated on $G_{<l}$. An absent mark gives
the factor one.
\end{enumerate}
Earlier rejection products are evaluated on prefixes of
the current data. They multiply the old interior weight.
A common pressure normalization cancels since the signed
volume on the interior side is fixed by its trace.

\subsection{Frames and choices}

Use the frames of Section~\ref{pu:transfersec}. Thus an ordinary
annulus $[r,R]$ bounds on its inside a topological ball of
internal diameter at most $20r$. Their union is an embedded
ball. The set $D$ of occupied vertices therein is nonempty,
lies inside the inner sphere at distance at least $r/4$ from
it, and has diameter at most $\eta_s r$. Use ordinary
annular coordinates preserving the reference orientation with
lattice origin and take frames modulo
the direct lattice point group. All annular readings can use
the incident cells through a fixed additional layer, by
requiring the chart with this buffer. One can equivalently
use tests at the indicated radii decreased by a bounded
amount for readings at the outer edge. This only affects
fixed strict margins in the distances below.

A class consists of all the frames for one $D$. The occupied
vertices within distance $R-r$ of any member of $D$ are
precisely $D$, since any path to the outside traverses the
annulus. Thus two such sets coincide or have distance at least
$R-r$. Each class has at most $C r^8$ frames by the count in
Section~\ref{pu:transfersec}. The whole class and its tests can
be read within distance $R+C r$ of any member of $D$, for
a fixed $C$. Indeed the ball test on the inner side can
explore from its boundary up to the allowed diameter, rejecting
on overflow. The annular chart itself is read along radial
segments from the inner boundary, and the possible initial
coordinates in the count use only the indicated ball.
Increasing $K_*$ in \eqref{fo:scales} makes all the fixed costs
$Cr$ in this argument at most $.01R$.

For a frame $f$ use a number $\chi_f\in[0,1]$ given by the
smooth test of Section~\ref{ex:sec}, at spacing $s_j$ and
tolerance $d_j$. It reads only the ordinary band between
radii $r$ and $3r$, with room at the inner end. These choices
of $s_j,d_j$ are held fixed throughout this step. More
precisely $\chi_f$ averages the product of cutoffs over the
direct lattice point group. In an upper bound for rejections
expand $1-\chi_f$ as the same average of one minus a single
product. This gives the fixed-frame hypothesis of
Proposition~\ref{ex:failure} whenever the corresponding
factor has positive weight. The extra average has mass one.
If a class has $n_D$ frames, use independent alternatives across classes,
with weights
\begin{equation}\label{sn:weight}
   s_f=(1-e^{-\rho_* m_j})\chi_f/n_D,\qquad
   L(D)=1-\sum_{f\text{ for }D}s_f,\qquad
   L_j(G)=\prod_D L(D).
\end{equation}
Here $\rho_*>0$ is the small fixed rejection parameter
denoted by $\rho$ in \eqref{fo:fail}. One alternative is
rejection, of probability $L(D)\in[e^{-\rho_*m_j},1]$.
The others are acceptances of the indicated frame. In
particular all tests equaling one gives rejection probability
$e^{-\rho_*m_j}$. The frame average uses no preferred axis,
location or ordering.

For each acceptance cut through the ordinary band at radius
$2r$, retaining the trace on a bounded-width collar as in
Section~\ref{ca:sumsec}. One may use the level surface of
the interpolated squared radius described there. The cut
location and collar rule are fixed in material coordinates.
Delete the open interior, including its marks, and insert
the standard unoccupied ball. The cuts are separated by at
least $R-Cr$, and by Proposition~\ref{pu:transfer} the new
carrier is admissible. Its observations on each open ball
are drawn with the regular density
\begin{equation}\label{sn:new}
                  w_{0,v}(Y_v)/Z_{0,v},\qquad
         Z_{0,v}=\int w_{0,v}(Y_v)\,dY_v ,
\end{equation}
independently between balls, given the retained data.
Here $v$ is the new lattice center and $Y_v$ denotes the
whole filling in \eqref{sn:new}. The weight includes all
regular terms reading an open vertex, even if centered outside
the cut, including constants attached to replaced cells.
The negative log of the regular weight includes $-W_l$ for
$l<j$. Its reading sets are contained in the cut and the
ordinary retained collar of width at most $C(w+R_{j-1})$,
with $R_{-1}=0$. This is a sufficiently small fixed fraction
of $r$ by our choices of $r_0$ and $B/M$. The
denominator is positive and finite when the regular Hessian
bounds \eqref{ex:upper}--\eqref{ex:lower} hold. Complete the
trace to an ordinary torus and use variations zero outside
the cut. The determinant contributes a trace constant, while
the other terms have Hessian at least
$c\min(\tau,\sigma^{-2})D^*D$ on those variations. The
Dirichlet quadratic form is positive definite.

The choices and the regular draws form a probability kernel
applied to the input by linearity. In particular they preserve
the signed total integral whenever it is absolutely defined.

\subsection{Inverse choices and their locality}

Let $H$ be a possible output before adding new marks.
Call a vertex $v$ a slot if there is a complete ordinary
chart centered at $v$ to radius $.95R$ with no occupied
vertex. Let $V_H$ be this finite set and join two of its
vertices if their $\rho$ distance in $H$ is at most $10R$.
There are at most $C R^8$ neighbors, by \eqref{ge:vol}
and metric comparison.

At a slot first allow the following single old interior.
It has the prescribed boundary identification through the
collar of the cut, all initial data and all earlier selected
marks therein, with a designated frame on the inner side.
Test the cut requirements including the nonempty set of
occupied vertices and the clear annulus up to $.8R$. Check all
structural tests of its contents. In particular each
recorded object has its entire connected occupied set inside
the cut, including the neighborhoods that determine its value.
The common empty collar is wider than the radii of those
neighborhoods at all earlier levels. Impose also the
local check for an inverse in Proposition~\ref{pu:transfer},
on the indicated ordinary collar, before any extension
test of a frame to radius $R$. This use of the check on a
truncated collar is legitimate by continuing it on a large
ordinary comparison torus. The collar through $.8R$ contains
the entire determining neighborhood of radius $A_2 K_j r_j$
in that proposition. In particular a legitimate interior has
at most $C r^8$ vertices, by the comparison class volume bound
and the internal diameter condition. Sum over isomorphism
classes relative to the collar identification.

For $I\subset V_H$ first require pairwise distances
greater than $.9R$ in $H$. Insert the old interiors $X_v$, $v\in I$,
forming $G$. Require that each designated frame extends
to a full admissible frame there, that its class is distinct
from the other designated classes, and that the designated
cuts identify the prescribed output. Write $J_I$ for the
indicator of these conditions. When $J_I=1$ put
\begin{equation}\label{sn:D}
     D_I=\frac{\prod_{D\text{ in }G\text{ not accepted}} L(D)}
                       {L_j(H)} .
\end{equation}
Use zero integrand when $J_I=0$.

\begin{lemma}\label{sn:near}
These inverse choices include every simultaneous forward
choice. For any legal joint inverse,
\begin{equation}\label{sn:loss}
             0<D_I\le\exp(C\rho_* m_j |I|).
\end{equation}
The joint indicator, acceptance weights and ratio $D_I$
factor over the connected components of $I$ in the slot
graph. The decisions for a component read only its inserted
contents and neighborhoods of its vertices of radius $16R$
in $H$.
\end{lemma}

\begin{proof}
Distinct accepted cuts in the input are at distance at
least $R-Cr$. A path between new centers has an exterior
segment between successive distinct cut boundaries. This
segment retains its old length, greater than $.9R$. The
ordinary annulus to $.95R$ at each cut is unaffected by
the others, since a point of a second cut is within $Cr$
of its own occupied set. This gives all required slots and
the separation test. The designated inner frame extends
uniquely through the matched collar when an extension exists.
The membership tests use precisely Proposition~\ref{pu:transfer},
whose simultaneous statement applies also in the inverse
direction once $J_I=1$. In particular no test of a later
deterministic graph needs to be evaluated separately inside
the integral.

We detail the effect of the changing intrinsic distance.
For a joint inverse with initial separation, a path between
successive distinct cut boundaries has an exterior part
of length at least $.9R-5r$. A path of length at most
$R+Cr$ therefore has at most one transition between distinct
cuts, since $2(.9R-5r)>R+Cr$. Its
portion inside any one cut, from first entrance to last
exit before a different cut, can be replaced in the other
filling by a path of length $C'r$, by the diameter assumptions.
The same observation applies to the two endpoints by joining
to the center or to a chosen representative of the inserted
occupied set. Thus all the searches for the full frames
and all competing representatives of an inserted set can
be made in $H$ and the old interiors within distance $2R$
of the corresponding slot. This includes the verification
of the clear annulus itself. Two inserted sets cannot belong
to one class by separation and the diameter bound.

The occupied vertices outside all cuts coincide before and
after the inverse. For any such vertex the query for its
full class, if any, is unchanged unless a selected slot is
within distance $2R$ in $H$. Indeed a search of radius
$R+Cr$ must first encounter a cut boundary to change.
Where a change is possible the same path argument shows
that its answer depends only on slots within $2R$ of the
query in $H$. On a legal inverse any class of $G$ outside
the accepted ones is made of exterior occupied vertices.
Represent a class by its set of these vertices, giving
absent classes factor one. If a representative is needed
for comparing two lists one may fix an arbitrary common
ordering of the exterior vertices and take the least member
of each set. All these choices of representative affect
neither product. The slots that can affect one such factor
form a clique. The tests at inserted sets and all possibly
changed exterior rejections therefore factor over the
connected components specified in the statement. If a
component is illegal the joint indicator is zero. All queries
of the resulting factors, including testing occupancy from
earlier centers and verifying the distance bounds, fit in
the indicated $16R$ neighborhoods. In particular queries for
a full class need no information about acceptance decisions
at other classes.

Only changed denominator rejections can increase $D_I$.
Representatives of distinct classes in $H$ are separated
by at least $R-r$. By \eqref{ge:vol} at most a fixed number
can lie within $2R$ of a slot, by placing disjoint balls of
radius $R/4$ about them. Each denominator contributes at most
$e^{\rho_*m_j}$. This proves \eqref{sn:loss}.
\end{proof}

\subsection{The identity}

Let $w_{1,v}(X_v)$ consist of the old factors affected by a
single inverse, including all terms meeting the open cut and
all absorbed marks, but before any choices at level $j$.
The retained coordinates are arguments of these factors.
In $dX_v$ include the measure over the old contents and the
sum over all boundary-matched interiors with their designated
frames in the single-interior domain above.

For $|w_{1,v}|^+$ take absolute values
of initial marked factors before integrating labels and
auxiliary variables. Retain all scalar regular terms and
earlier rejections. For a selected mark of order $k$ born at
$l<j$ use $e^{-.90 k m_l}$ and for an exceptional log term use
its absolute upper bound on its structural support, zero
elsewhere. Let $\widehat\chi_v$ be the indicator of the enlarged
test in the single designated frame. Use the conditions of
\eqref{ex:fit} and the edge and quota conditions there, with
all the normalized upper thresholds increased from $2$ to
$3$ and with the finite union over any point group choices.
This includes the support of the numerical test and all its
derivatives. If necessary use the sufficiently small fractional
tolerance in \eqref{ex:quota} decreased initially to allow
these fixed margins. Whenever we use this majorant, we assume
the indicated bounds on all earlier marks and exceptional terms.
At $j=0$ there are none. The one-interior estimate needed is
\begin{equation}\label{sn:insert}
            \frac{1}{Z_{0,v}}\int |w_{1,v}(X_v)|^+
                         \widehat\chi_v(X_v)\,dX_v
                     \le e^{-m_j} .
\end{equation}
The estimate is uniform in the retained data, before any
extension of a frame beyond $.8R$, count of competing frames
or level-$j$ rejection. Choose $\rho_*$ so small that
$C\rho_*\le .01$ in \eqref{sn:loss}.

\begin{proposition}\label{sn:identity}
In the carrier and observation measure of
Section~\ref{ca:sumsec}, the density immediately after the
step, before adding new marks, is
\begin{equation}\label{sn:Xi}
      \omega_j(H)L_j(H)\,\Xi(V_H),\qquad
        \Xi(A)=\sum_{I\subset A} a(I),
\end{equation}
where $a(\varnothing)=1$ and
\begin{equation}\label{sn:activity}
      a(I)=\int J_I D_I\prod_{v\in I}
                 \left[s_{f_v}\frac{w_{1,v}(X_v)}{Z_{0,v}}\,
                                                          dX_v\right] .
\end{equation}
Set $a(I)=0$ if the initial separation fails. The activity
is the product over connected components of $I$ in the slot
graph. Under \eqref{sn:insert} its integral of the absolute
majorant is bounded by $b_j^{|I|}$, where
$b_j=e^{-.99m_j}$.
\end{proposition}

\begin{proof}
For a registered set of cuts one has factorizations
\[
    \omega_j(G)=\omega_{\mathrm{ext}}\prod_{v\in I}w_{1,v}(X_v),
    \qquad
    \omega_j(H)=\omega_{\mathrm{ext}}\prod_{v\in I}w_{0,v}(Y_v).
\]
Indeed any selected earlier mark lies entirely inside or
entirely outside by connectedness and the clear collar. Its
determining set is on that same side. Distances used for
its small constituent balls are unchanged, since each ball
is verified by paths of length $O(R_l)\ll r$ from its
recorded center. The same argument applies to initial
components. Earlier rejection products are read on the
appropriate prefixes. Each earlier class uses a currently
occupied vertex, from which all its tests and competing
frames have reach $R_l+C r_l\ll r$. This statement also
applies to classes present on only one of the two carriers.
The earlier exceptional terms near the cut vanish on both
sides because the collar is complete and empty in every
prefix. Every regular term affected by the change has its
corresponding reading in the interior weight, including its
constant and signed volume parts, and no such term touches
two cuts. The collar thus also ensures that the ordinary
chart requirements needed by the initial factors remain valid.
These facts prove the factorizations. They hold even at
zeros of any old marked weight.

Multiply the first factorization by the draw densities
\eqref{sn:new} and the weights of accepted and rejected
choices. Factoring out the second factorization and
$L_j(H)$ is then the algebraic identity
\eqref{sn:Xi}--\eqref{sn:activity}. Only $Z_{0,v}$ and
$L_j(H)$ have been divided out. In the change of measure
the forward history records the same unordered designated
cuts and frame identifications as the inverse. There is
no additional factor for the point group because the
boundary matching fixes the extension through the ordinary
collar, with simultaneous changes of axes identified on
both sides. The stabilizer counting and exterior period
conventions in Section~\ref{ca:sumsec} therefore apply.
Each open interior uses ordinary product Lebesgue measure
on both sides.

The factors for individual old interiors are unaffected by
other insertions because every crossing term stays within the
common retained collar. Lemma~\ref{sn:near} gives the component
factorization including $D_I$. An offending pair for initial
separation is in a single component. Finally bound $s_{f_v}$
by $\widehat\chi_v$, apply \eqref{sn:loss}, and enlarge the
domain to the product of single-interior domains. This
proves the majorant estimate by \eqref{sn:insert}.
The local inverse integrals are consequently absolutely
defined. Globally one may first apply the probability kernel
to an absolutely integrable signed input, using its total
variation to justify the change of variables and integration.
The absolute convergence needed after introducing the new
marks is a separate estimate.
\end{proof}

\subsection{The connected expansion}
We use the following version of the cluster expansion for the sum
in \eqref{sn:Xi}, a gas of incompatible connected sets
\cite{eg:KP}. On the finite graph of potential insertions
let $a(I)$ be a product of activities $a(C)$ over the
connected components $C$ of $I$, with $a(\varnothing)=1$.
Put $\Xi(A)=\sum_{I\subset A}a(I)$.
\begin{lemma}\label{eg:connected}
Suppose the maximum degree is at most $D-1$,
$D\ge2$, and $\|a(C)\|\le b^{|C|}$ in a complex commutative
unital Banach algebra with submultiplicative norm and unit
of norm one. If $C_0Db<1$ for a sufficiently large numerical
constant, then
\begin{align}
  \Xi(A)&=\exp\sum_{\varnothing\ne B\subset A}\Phi_B,\notag\\
  \Phi_B&=\sum_{U\subset B}(-1)^{|B|-|U|}\log\Xi(U),\qquad
                \|\Phi_B\|\le (C_0 D b)^{|B|}. \label{eg:mob}
\end{align}
The logarithms are continued from zero activity and
$\Phi_B=0$ for disconnected $B$.
\end{lemma}
\begin{proof}
Use a formal variable for each connected set with weight
$\delta^{|C|}$, where $\delta=c_0/D$. In the sum norm of
the weighted absolute power series, write
$R_x(A)=\Xi(A)/\Xi(A\setminus\{x\})$. We show that
$\|R_x(A)-1\|\le1/(4D)$. The component containing $x$
gives
\[
 R_x(A)-1=\sum_{C\subset A:\, C\text{ connected},\ x\in C}
         a(C)\frac{\Xi(A\setminus N[C])}{\Xi(A\setminus\{x\})},
\]
where $N[C]$ is the closed neighborhood. The ratio in a
summand is a product of at most $D|C|$ inverse ratios on
smaller sets. The inductive bound gives a product norm at
most $e^{|C|/2}$. The number of choices of $C$ of size $k$
through $x$ is at most $(4D)^{k-1}$, using a rooted plane
spanning tree and a choice of neighbor at each step.
Thus $\sum_{k\ge1}(4D)^{k-1}\delta^k e^{k/2}\le1/(4D)$
for small $c_0$. This proves the claim. Summing logarithms of
successive ratios gives a series of norm at most $|A|$.
In the alternating sum in \eqref{eg:mob}, only monomials
whose union is all of $B$ remain, since the coefficient of
a monomial depends only on the graph on that union. In
particular, even with repetitions its weighted order is
at least $|B|$. The series has norm at most $2^{|B|}|B|$
at $\delta$, and substitution at $b<\delta$ multiplies
that bound by at most $(b/\delta)^{|B|}$. On a disconnected
set the logarithm splits additively, so the alternating
sum vanishes. Inversion of the alternating sum proves the
identity.
\end{proof}

\subsection{The regular term and the new marks}

Use Lemma~\ref{eg:connected} on the finite slot graph.
For a singleton put
$\Phi_{\{v\}}=\log(1+a(\{v\}))$, zero if there is no slot.
When $v$ has an ordinary chart of radius $20R$ free of
occupied vertices this is a universal function of the
retained data there. Indeed all tests for the designated
frame and its class use only the indicated patch and the old
interior. No exterior rejection can change, so $D_{\{v\}}=1$.
By Proposition~\ref{pu:transfer} the test of the old
carrier on this patch is also independent of how it is
continued, or of its ambient periods. Thus the function
can be evaluated on a hypothetical empty regular patch
continued to any large ordinary comparison torus with
allowed marking. The patch and the cut have zero periods.

Define $W_j$ to be this function on all complete centers
of radius $20R$, even in the presence of marks. With value
zero for a missing regular term define
\begin{equation}\label{sn:E}
          E_j(H)=\sum_v(\Phi_{\{v\}}(H)-W_j(v;H)).
\end{equation}
The summands are bounded in absolute value by $C b_j$ and
have the required support by Lemma~\ref{sn:near}.
For a connected set $A$ of $k\ge2$ distinct slots give the
two alternatives
\begin{equation}\label{sn:T}
                         1,\qquad T_A=e^{\Phi_A}-1 .
\end{equation}
The second is a selected mark, retained as a possible choice
even if its numerical weight is zero. Use as occupied region
the union over the slots of their balls of radius $30R$
with the incident layers described above. These balls make
a connected region of diameter at most $C kR$ since adjacent
slots have distance at most $10R$. Indeed one can use a
shortest path between neighboring centers. By
\eqref{eg:mob} the tests and weights use only subsets of $A$.
All their queries fit inside the union by
Lemma~\ref{sn:near}, including the checks of adjacency and
of the existence of the indicated slots. In checking occupancy
on an earlier prefix one only needs to read the presence of
selected centers within $30R_l+O(1)$ of the queried vertex,
not evaluate the value of the earlier mark to which that
center belongs. Thus the determining set convention is
preserved even for marks with many widely separated centers.
There are at most $(C R)^{C k}$ connected choices of $A$
of order $k$ through a given slot by the degree bound and
the tree count in Lemma~\ref{eg:connected}.

For $m_j$ sufficiently large compared with $1+\log R$ we have
\begin{equation}\label{sn:tag}
                           |T_A|\le e^{-.90 k m_j}.
\end{equation}
Indeed the logarithm is at most $(C R^8 b_j)^k$ in absolute
value and the exponential minus one costs at most twice this.
By increasing the lower bound on $m_j/(1+\log R)$ one can
allow any prescribed fixed polynomial loss per slot here.
For the corresponding estimate with Fourier sources see
Lemma~\ref{eg:transfer}. Its bound on
the number of earlier roots reading a changed argument follows
from \eqref{ge:vol} and the ranges $30R_l\ll r$ of the
earlier singleton corrections. Equations
\eqref{sn:E}--\eqref{sn:T} and the exponential identity
\eqref{eg:mob} recover exactly the input form of the next
step.

\subsection{Smoothness of the regular term}\label{sn:smooth}

\begin{lemma}\label{sn:der}
Assume \eqref{sn:insert} with the smooth tests and enlarged
margins above. Suppose the earlier regular action
satisfies \eqref{ex:upper}--\eqref{ex:lower}, with polynomial
bounds on the sums of the absolute values of derivatives
through order three of the crossing terms on polynomially
bounded collar gradients. Assume also the polynomial derivative
row bounds of orders two and three and the polynomial first
derivative bound at the affine field for the regular denominator
as in Section~\ref{ex:sec}, after removing the signed determinant.
Then
\[
                \|W_j\|_{C^3}\le (C t R_j)^C e^{-m_j}.
\]
One can use individual thermal differences or extend the
function to independent simplex gradients, at the cost of
a polynomial included in the stated estimate.
\end{lemma}

\begin{proof}
Evaluate the singleton on the hypothetical empty patch.
The single acceptance weight is at most $\widehat\chi_v$.
No exterior rejection changes, giving
$|a(\{v\})|\le e^{-m_j}$. The structural tests, including
the number of competing frames, are independent of all
observation coordinates. Earlier rejections, earlier
exceptional terms and the old interior marks stay strictly
inside the cut, with all their determining arguments. In
particular this includes the initial raw restrictions and
the arguments of integrated labels. The only dependence
on exterior coordinates is through the numerical cutoff
and ordinary terms crossing the cut. Use the retained anchor
of Section~\ref{ex:sec} as origin, translating all integration
coordinates with it. Differentiate the remaining trace coordinates
in this gauge.

Every crossing argument lies among the tested edges of
$A'$ in Section~\ref{ex:sec}, by the choice of ratios.
The edge bound gives gradients bounded by $Ctr$ there.
The cutoff and its derivatives have polynomial bounds by
the analysis following \eqref{ex:fit}. Derivatives of the crossing
energy through order three are polynomially bounded by
assumption and the determinant formula. This also holds for
partial sums. Thus each differentiated exponential is bounded
by the undifferentiated weight times a polynomial in $t,r$.

For local domination fix a trace and vary it over a sufficiently
small neighborhood. Any nonzero integrand or derivative in
this neighborhood lies in the enlarged cutoff at the fixed
trace. Indeed the edge bounds control all tested positions
in this gauge by $Ctr^2$ using paths of length $O(r)$ in
the regular collar. The strict margin in the test and
continuity on this compact set give the assertion. At fixed
$t,r$ the change in crossing energy is uniformly bounded on
this support. Hence a finite multiple of the absolute
integrand of \eqref{sn:insert} at the fixed trace dominates
the neighboring integrands and their derivatives. For the
\emph{size} of the derivatives we use \eqref{sn:insert} at
the evaluation point itself. Writing $N_v$ for the signed
numerator, this gives
\[
  |\partial^\gamma N_v|\le
  (Ctr)^C\int |w_{1,v}|^+\widehat\chi_v\,dX_v
  \le (Ctr)^C e^{-m_j} Z_{0,v},\qquad |\gamma|\le3 .
\]

For the denominator only retained coordinates read by
terms meeting the open cut are needed. Where the cutoff
or any of its derivatives contributes these coordinates
have the preceding $Ctr^2$ bound. Complete the trace on
an ordinary torus with the affine positions elsewhere.
The added terms are independent of open variables and
cancel from the normalized law. Their derivatives and
those of the signed determinant, which is a trace term,
have polynomial bounds. The regular estimate following
Lemma~\ref{ex:derivative} now gives polynomial bounds for
all relative derivatives of the denominator through order
three. If the edge restrictions exclude the trace with a
strict margin, the numerator vanishes locally. Differentiating
the quotient and then $\log(1+a(\{v\}))$ proves the asserted
bound on positions. The function is invariant under simultaneous
translations and direct rotations of the physical coordinates.
Indeed on the hypothetical patch perform the same change of
variables in both integrals, including the old interior lifts.
All incidence tests are material, the numerical tests and
ordinary weights have these symmetries, and the inserted ball
has zero periods. This proves the symmetry inductively.

To extend to independent simplex gradients fix the anchor of
Section~\ref{ex:sec} as root and use the specified paths
of length $O(r)$ to every required site. Read each material
edge increment using the gradient of one incident simplex. Sum along each path to
assign a position to its endpoint. Evaluating the rule on
these positions agrees on compatible arrays by translation
invariance, and the linear substitutions cost only a
polynomial. Average the extensions over the finite direct
point group used in defining the slots. This preserves
all the stated estimates.
\end{proof}

\subsection{Carrying observables through a replacement}\label{eg:sec}

We want to measure the Fourier amplitudes of the observed positions
of the original particles.
A change of filling can move particles or change their number,
and an intermediate term can have either sign. We therefore keep
the observables in the integral throughout the calculation.

Let $\Pi$ be the physical period lattice. For a finite list
of frequencies $h\in\Pi^*$ write
\[
 B_h=\sum_{v\ {\rm real}}\exp(2\pi\mathrm i h\cdot Y_v/t).
\]
In particular $B_0$ counts real particles. Use independent
complex variables $z_h$, including separate variables for
opposite frequencies. Multiply the integrand by
\begin{equation}\label{eg:input}
                  \exp\Big(\sum_h z_h B_h\Big).
\end{equation}
Proposition~\ref{io:identity} preserves this multiplier.
Keep the origin fixed when changing a filling, using the
common exterior lifts. Adding periods to the lifts has no
effect. The tests and the probability kernels drawing the new
fillings are unchanged.

By \eqref{ge:vol} and the range convention after \eqref{sn:tag},
a number $\mathsf D_j=C(1+R_j)^8$ bounds the following quantities at
step $j$, on increasing the fixed constant $C$.
It bounds the degree plus one in the slot graph, the number
of sites of either filling changed by one insertion, and the
number of earlier singleton rules that can read a change,
counted separately at each earlier level. These bounds also
hold on a hypothetical ordinary patch. The only summability
condition we need for the observables is
\begin{equation}\label{eg:parameters}
  \sum_{j\ge0} \mathsf D_j^{20} e^{-.92m_j}\le e^{-c m_0}.
\end{equation}
It follows from \eqref{fo:mass} by choosing $P_0$ and then
$\sigma$ sufficiently large.

\begin{lemma}\label{eg:transfer}
Suppose the bounds for the inverse integrals in
Proposition~\ref{sn:identity} hold at each step with the
older internal marks replaced by their numerical majorants.
After step $j$ the multiplier apart from the selected marks is
\begin{equation}\label{eg:output}
 \exp\left(\sum_h z_h B_h+\sum_{i=0}^j\sum_v U_{i,v}(z)\right),
\end{equation}
where $B_h$ is now evaluated on the output. For
$\|z\|_1=\sum_h|z_h|<1/\mathsf D_i$ the functions $U_{i,v}$ are
analytic, vanish at zero and have absolute value at most
$e^{-.92m_i}$. Their determining regions are those of the
singleton terms at level $i$. A selected mark of order $k$
born there is analytic on the same ball, with absolute value
at most $e^{-.90km_i}$. All bounds are independent of the
length of the frequency list. Evaluation at zero gives the
scalar calculation.
\end{lemma}

\begin{proof}
Induct in $j$, starting with \eqref{eg:input}. Work on the
ball $\|z\|_1<1/\mathsf D_j$. In each inverse integral factor out
\eqref{eg:output} with the earlier terms evaluated on the
new configuration. Leave unchanged marks as separate factors.
An inserted component of $k$ slots now receives the exponential
of the difference between the old and new exponents. These
differences add over separate components by Lemma~\ref{sn:near}.
Internal marks enter with their analytic weights, with no
division by their scalar values.

The linear part of the change from the particle sums is bounded
by $C k\mathsf D_j\|z\|_1$. For $i<j$, Schwarz's lemma on the complex
line through $z$ gives
\[
              |U_{i,v}(z)|\le \mathsf D_i e^{-.92m_i}\|z\|_1 .
\]
Hence the sum of the changes to all earlier terms is bounded by
$Ck\mathsf D_j\|z\|_1\sum_{i<j} \mathsf D_i e^{-.92m_i}\le Ck$.
This includes terms based just outside the changed region.
Thus the activity of this component is bounded by
$(e^C e^{-.99m_j})^k$. The scalar integral majorant justifies
analytic integration by domination. Only absolute values
are used when transferring an interior to a comparison torus,
so the frequencies need not be characters on that torus.

Apply Lemma~\ref{eg:connected} with the supremum norm on
bounded analytic functions on this ball. At a slot $v$ set
\[
 U_{j,v}(z)=\Phi_{\{v\}}(z)-\Phi_{\{v\}}(0)
\]
and put $U_{j,v}=0$ elsewhere. The scalar value is split
as in \eqref{sn:E}. The analytic difference only needs the
locality of Lemma~\ref{sn:near}. For larger connected sets use \eqref{sn:T}. By \eqref{eg:mob}
the logarithm for $k$ slots is bounded by
$(C \mathsf D_j e^{-.99m_j})^k$. This gives both stated bounds,
allowing an extra factor $C \mathsf D_j$ for the singleton choices.
Here any fixed power of $\mathsf D_j$ used in these
comparisons costs an arbitrarily small fixed fraction of
$m_j$ in the logarithm by Section~\ref{pr:choices}.
This proves the induction.
\end{proof}

The construction commutes with setting any variables to zero.
In particular a linear coefficient does not depend on which
other frequencies were included. Conjugating and replacing
each frequency by its negative conjugates the coefficients.

\section{Counting surviving defects at increasing ratios of radii}
\label{fo:sec}

At a fixed integration stage build a forest from the current
carrier and its surviving marks. Its edges record proximity
of occupied sets. Earlier fillings in the inverse sums need
no encoding here. Each surviving tree must pay the final
weight $m_J$ through the prices of its marks or rejected
annuli. Lemma~\ref{fo:budget} makes this accounting precise.
All constants are uniform in the number of levels.

\subsection{The distance scales and the occupied sets}

Use graph distance on vertices. By doubling and the metric
comparison of Section~\ref{ch:sec}, the corresponding covering
numbers agree up to fixed factors with those for intrinsic
distance. Set
\begin{align}
 K_i&=K_*(1+i)^{D_0},\qquad
 R_i=M K_i r_i,\qquad r_{i+1}=B K_i r_i,\label{fo:scales}\\
 w_i&=\log(R_{i+1}/R_i)=\log(BK_{i+1}),\qquad
 u_i=\log(R_i/R_0),\qquad m_i=m_0+P_0 u_i .
                                                        \label{fo:mass}
\end{align}
Take fixed large $M$ and then $B$ sufficiently large compared with
$M$ and all the other constants in the geometric tests. We can take
the constants and radii integral. The number $P_0$ is fixed later.
Here $D_0$ plays the role of $D$ in Proposition~\ref{ge:pass}.
In particular $w_i\ge1$ increases, $w_{i+1}\le 2w_i$ on increasing
$K_*$ if necessary, and
\begin{equation}\label{fo:small}
  \lim_{m_0\to\infty}\sup_i\frac{w_i}{m_i}=0,\qquad
  \frac{w_i}{m_i}\le \frac{C}{P_0 i}\quad(i\ge1).
\end{equation}
For the latter bound use $w_{\lfloor i/2\rfloor}\ge c w_i$.

The carrier obeys the conclusions of Sections~\ref{ge:sec}
and~\ref{ch:sec}. Through level $J-1$ suppose $L\ge C_* R_i$
for a sufficiently large fixed $C_*$. For the terminal estimates
use in addition
\begin{equation}\label{fo:size}
                          c_*R_J\le L\le C^* R_J ,
\end{equation}
with $c_*$ sufficiently large as in Section~\ref{pu:sec} and
$C^*$ fixed. We need this last condition only
when comparing to $L$ or summing all the way to the diameter.
In this section $N$ counts the initial recorded centers, with
multiplicity. Their graph balls of radius $w\ll r_0$ are the
initial cores. They may overlap. The union is the initial
occupied set and contains all exceptional vertices. If a surviving mark is
born at level $l$ and has order $q\ge2$, its support is a connected
occupied set covered by $q$ balls of radius $C_0 R_l$ centered
at its slots. The centers belong to the support, and are joined by
a tree of steps of length at most $C_0 R_l$. Enlarge $C_0$ to
include all its determining neighborhoods. Write $H_l$ for the
total order and $g_l$ for the number of these marks, so that
$2g_l\le H_l$. Put
\[
                  D=N+\sum_{l<J}H_l .
\]
Let $S_i$ be the union of the cores and the supports of surviving
marks born strictly before $i$. Thus $S_i\subseteq S_{i+1}$.

Let $p_i$ count the tested classes on $S_i$ at level $i$.
We use two consequences of the frame conditions, with $a>0$
small and $A$ large, both fixed.
\begin{enumerate}
\item A nonempty subset of $S_i$ of diameter at most $a r_i$,
at distance greater than $A R_i$ from the rest of $S_i$, gives
one class. Distinct such subsets give distinct classes.
\item At one level distinct classes have mutual distances at
least $cR_i$. The numerical band of any frame of a class, with
all its incident cells and a fixed number of extra layers, is
within $Cr_i$ of each vertex of the class and has distance at
least $cr_i$ from all of $S_i$.
\end{enumerate}
For the first assertion apply Propositions~\ref{pu:both}
and~\ref{ch:ann}. In the latter the inner scale
$1+\operatorname{diam}_\rho$ is at most $1+Ca r_i$
and the isolation scale is at least $\min(cA R_i,L)$.
Take $a$ small, $A$ and $C_*$ large and $r_0$ large enough
that the chart covers $[r_i,R_i]$ with buffers and that
$Ca<\eta_s$. The origin can be
a lattice vertex. To check the numerical constants of
Section~\ref{pu:transfersec}, choose the radial discrepancy in
Lemma~\ref{ch:one} sufficiently small that the aligned radii
at scale $r_i$ differ from the distance to a cluster vertex by
at most $.01r_i$. Use the collar homeomorphism in
Proposition~\ref{ch:ann}. It gives the inner ball containing the
radius $.9r_i$ neighborhood of the vertex and contained in its
radius $1.1r_i$ neighborhood. Points outside radius $.8r_i$ in
the ball connect in the chart to a sphere of radius $.7r_i$
by paths of length less than $r_i$, then to that vertex by paths
of length less than $r_i$ on the inside. Other points can use
shortest paths directly. Thus the internal diameter is less
than $20r_i$ and clearance is at least $r_i/4$ for all the
occupied vertices of the cluster.
The second assertion follows from crossing the clear annulus and
the diameter and clearance conditions in the test. In particular
the numerical bands are disjoint at all the levels simultaneously,
for any selection of one frame per class. At one level this follows
by separation, taking $K_*$ large. Between levels $i<j$ a vertex
of the earlier class belongs to $S_j$, and $C r_i< c r_j$.
Thus a bound uniform in all frame selections also controls the
product of frame averages.

\subsection{A forest and a weighted count}

Start with one component for each core. At level $i$ join all
old components whose occupied sets come within $A R_i$ of each
other, retaining all previous joins. Realize each group of joins
by a spanning tree on the previously distinct components. Write
$e_i$ for the total number of new tree edges. Add the $g_i$
new marks as separate components after the joins. Let $n_i$ be
the number just before level $i$ and $n_J$ the final number.
Thus
\begin{equation}\label{fo:rec}
       n_0=N,\qquad n_{i+1}=n_i-e_i+g_i,\qquad
       n_J+\sum_{i<J}e_i=N+\sum_{i<J}g_i\le D .
\end{equation}

\begin{lemma}\label{fo:count}
For every $0\le s<J$,
\begin{align}
 \sum_{s\le i<J}w_i n_i
 &\le \sum_{s\le i<J}w_i p_i+
         C\sum_{s\le i<J}w_i(e_i+H_i) \notag\\
 &\quad +\frac{C w_s}{r_s}
                 \left(Nw+\sum_{l<s}R_l(e_l+H_l)\right).
                                                     \label{fo:countb}
\end{align}
\end{lemma}

\begin{proof}
At most $2e_i$ components participate in the new joins. Every
other component of diameter at most $ar_i$ gives a test. The
sum of diameters of all old components is at most
\[
              2Nw+C\sum_{l<i}R_l(e_l+H_l).
\]
Indeed along a simple path in a tree of joins an object is visited
at most once, and its diameter is at most $2w$ for a core or
$C q R_l$ for a mark. A link made at level $l$ costs at most
$A R_l$ in length. Consequently
\[
  n_i\le p_i+2e_i+C r_i^{-1}
                       \left(Nw+\sum_{l<i}R_l(e_l+H_l)\right).
\]
Since $\sum_{i\ge j}w_i/r_i\le Cw_j/r_j$ and
$R_l/r_{l+1}=M/B$, summing gives \eqref{fo:countb}.
\end{proof}

\begin{lemma}\label{fo:budget}
For each fixed $\epsilon>0$ and $m_0$ sufficiently large,
\begin{equation}\label{fo:cost}
 m_J n_J+(1-\epsilon)\sum_{i<J}m_{i+1}e_i
 \le (1+\epsilon)m_0 N+
       (\tfrac12+\epsilon)\sum_{i<J}m_i H_i+
                 P_0\sum_{i<J} w_i p_i .
\end{equation}
\end{lemma}
\begin{proof}
Multiplication of \eqref{fo:rec} by $m_{i+1}$ gives the identity
\[
 m_J n_J+\sum_{i<J}m_{i+1}e_i
   =m_0 N+\sum_{i<J}m_{i+1}g_i+P_0\sum_{i<J}w_i n_i .
\]
Use $2g_i\le H_i$ and Lemma~\ref{fo:count} with $s=0$ if
$J>0$. Apart from the displayed test cost, the additional costs
beyond $m_0 N+\tfrac12\sum m_iH_i$ are bounded by
$CP_0(w_0 N+\sum w_i(e_i+H_i))$. Apply \eqref{fo:small}.
\end{proof}

\subsection{Covering and pin costs}

Use $N_l(Z)$ for the least number of graph balls of radius $l$
covering a vertex set $Z$. In sums over $l$ take dyadic radii
$l\ge1$. Write $Z$ for all the core centers and the slot centers
of the surviving marks, and put
\[
                   T_s=\sum_{s\le i<J}w_i p_i,\qquad T=T_0 .
\]

\begin{lemma}\label{fo:cover}
Under \eqref{fo:size}, with $C_1$ fixed,
\begin{equation}\label{fo:covb}
 \sum_{l\le C_1 L}N_l(Z)
   \le C\left(\log(2+R_0)D+
          \sum_{i<J}(u_i+w_i)H_i+
                        \sum_{i<J}w_i e_i +T\right).
\end{equation}
A fixed number of extra layers at the centers can be included.
At each $l$ one can also include all supports of marks born at
levels with $10 C_0 R_i\le l$.
\end{lemma}
\begin{proof}
Below $R_0$ use individual centers. In $R_i<l\le R_{i+1}$,
use the forest just before level $i+1$. Replace each earlier
mark by its tree of centers. At each join link of level $j\le i$
choose centers whose balls covered its two endpoints. Their
separation is at most $C R_j$. Thus we have $n_{i+1}$ trees of
total length at most $C\sum_{j\le i}R_j(e_j+H_j)$, counting
graph steps along shortest paths. A tree of length $b$ can
be covered by $1+Cb/l$ balls of radius $l/2$, by traversing it
in both directions. The later-born centers cost at most
$\sum_{j>i} H_j$ further balls. The remaining radius suffices for
the extra supports. The same construction below $R_0$ permits
fixed layers using bounded degree for the first few scales.

There are at most $Cw_i$ dyadic radii in the interval, with
sum of reciprocals at most $C/R_i$. Thus the length terms cost
at most $C\sum_j(e_j+H_j)$ after summation. The later-born
centers cost at most $C\sum_j u_j H_j$. Also
$n_{i+1}\le n_i+H_i$, so Lemma~\ref{fo:count} controls the
tree counts as asserted. Above $R_J$ only a fixed number of
additional scales remain. Each costs at most $C D$.
\end{proof}

The pin coefficients can grow polynomially with $\sigma$.
We pay for small covers per geometric defect, and for large
covers by raising the numerical tolerance at late levels.
The link term in \eqref{fo:cost} is needed for the latter bound.

\begin{lemma}\label{fo:pins}
Let $P$ be a set of at most $C_\sigma k$ vertices in the initial
cores, where $C_\sigma$ is polynomial in $1+\sigma$. Suppose
$\log(2+R_0)\le \sigma$ and $m_0\ge 1$. For every
$M_\sigma\ge1$ polynomial in $1+\sigma$ and fixed $\xi>0$,
there are polynomials $M'_\sigma,M''_\sigma$ and an index $s$
bounded by a polynomial in $1+\sigma$, such that
\begin{align}
 M_\sigma\sum_{l\le C_1 L}N_l(P)
 &\le M''_\sigma k+M'_\sigma T_s \notag\\
 &\quad+\xi\left(m_0 N+\sum_{i<J}m_i(H_i+e_i)\right).
                                                    \label{fo:pinb}
\end{align}
Use \eqref{fo:size}. One can choose $M'_\sigma$ first, increase
$s$ by any polynomial amount, then fix $M''_\sigma$. The three
choices are independent of parameters other than $\sigma$ that
are absent from $C_\sigma,M_\sigma$.
\end{lemma}

\begin{proof}
For $l\le R_s$ use $|P|$ at each radius, at cost at most
$C M_\sigma C_\sigma k(1+\sigma+s w_s)$. Above $R_J$ the
bounded number of additional radii can be treated the same way.
It remains to consider $J>s$ and $R_s<l\le R_J$. Use the
traversal in Lemma~\ref{fo:cover}, with no later-born centers
needed. The initial radius $w$ is smaller than $l/2$. The length
cost before multiplication by $M_\sigma$ is bounded by
\[
     C\sum_{s\le i<J}(e_i+H_i)
                 +C\sum_{i<s}(R_i/R_s)(e_i+H_i).
\]
By \eqref{fo:countb} the entire cost on these large scales is
therefore at most
\[
 C M_\sigma\left(T_s+\sum_{s\le i<J}w_i(e_i+H_i)
          +\frac{w_s}{r_s}\Big(Nw+\sum_{i<s}R_i(e_i+H_i)\Big)\right).
\]
For $i\ge s$ use $w_i/m_i\le C/(P_0s)$. For $s/2\le i<s$
use $w_s/m_i\le C/(P_0s)$ and $R_i/r_s\le M/B$. For
$i<s/2$, the factor $R_i/r_s$ is exponentially small in $s$,
as is $w/r_s$. These estimates give the indicated choices.
\end{proof}

\subsection{Recording the thermal coordinates of the pins}

Fix an oriented carrier and its period map. Use one choice of period
cochain as in \eqref{ca:inc}, with physical periods $\Gamma$.
For $P\ne\varnothing$ choose one pin by a fixed ordering and
translate it into the fundamental parallelepiped of $t\Gamma$.
All other thermal pin values are arbitrary vectors in $\mathbb R^8$.
Partition physical coordinate space into half-open unit cubes.
For each pin record the cube of its thermal value divided by $t$
in this lift. This records the required windings as well.
Suppose a compatible physical map $M_v$ equals the pin value
divided by $t$ there. For some $1/2\le a\le 2$ put
\begin{equation}\label{fo:E}
        \mathcal E=\sum_T
             \operatorname{dist}^2(D_T M,aSO(8)),
\end{equation}
including the exceptional simplices. Define the lifts and gradients
with the chosen cochain.

\begin{lemma}\label{fo:code}
Given a marked set $S$ including $P$ and all exceptional vertices,
the carrier, $S$, the period map, $P$ and the pin cubes can be
recorded in a prefix code of length at most
\[
       C\left(\log(2+L)+\sum_{l\le C_1 L}N_l(S)+\mathcal E\right)
\]
for a fixed sufficiently large $C_1$. The bound holds for every
compatible map producing the pin data, including every such
conditional mean.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{agc:count} without relative windings, and
indicate the pins among the marks. This costs an additional
$C|S|\le C N_1(S)$ bits. Choose an ordering and the period cochain
on the decoded representative. Only the pin cubes remain.
When $P\ne\varnothing$, select nested maximal $2^j$-separated
subsets $P_j$ of $P$ by successive extension from large scales
down, using the given ordering. Start above the diameter with
the pin chosen for the fundamental-domain convention and end
with $P_0=P$. The cost of the first
cube is $O(\log(2+L))$ bits. For each $x\in P_j\setminus P_{j+1}$
choose a nearest $y\in P_{j+1}$ and a shortest path $\gamma$ from
$y$ to $x$, of length at most $2^{j+1}$. The constructions use
fixed tie rules. At each level all such paths have bounded overlap
by separation of their $x$ endpoints and doubling. Write $c_v\in
\mathbb Z^8$ for a pin cube index. Given $c_y$, it suffices to record
\[
                c_x-c_y+\left\lfloor\sum_{e\in\gamma}
                                        \omega_e\right\rfloor .
\]
The floor is taken coordinatewise. Its use permits an arbitrary
period cochain without bounds on its individual values.

Choose one incident interpolating simplex $T(e)$ for each edge,
and let $d_e$ be its distance term in \eqref{fo:E} before squaring.
The norm of the recorded vector is at most
$C(1+\sum_{e\in\gamma}(1+d_e))$, by summing the increments
of the map along $\gamma$. Record each signed integer by its
sign, the unary length of its magnitude in binary, and those
binary digits. For the path at level $j$ this costs at most
\[
          C(1+j)+C2^{-j}\sum_{e\in\gamma}d_e^2
\]
bits, by taking logarithms after dividing by $2^j$.
Summation of the second term costs $C\mathcal E$ by bounded
overlap, bounded incidence and geometric summation. The first
terms cost at most
\[
 C\sum_{j\ge0}(1+j)(|P_j|-|P_{j+1}|)
  \le C\sum_{2^j\le C_1L}|P_j|
  \le C\sum_{l\le C_1L}N_l(S).
\]
The first inequality follows by telescoping up to the chosen top
level, and the second by doubling. All numbers to be read are
specified by the previously decoded fields. The encoder needs
no part of the map away from the pins.
For empty $P$ omit the pin data.
\end{proof}

\subsection{Summation of the absolute bound}

Use the counts $k,N'$ of Proposition~\ref{fx:integral}
for the geometric defects and additional initial choices,
respectively. As there, count each selected connected occurrence
by its order. We require
\[
 N\le C(k+N'),\qquad
 N=0\ \Longleftrightarrow\ k+N'=0,\qquad
 |P|\le C_\sigma k .
\]
The pins are in the initial cores. For the counting use exceptional
vertices among the initial centers, or include all exceptional
vertices at bounded distance from those centers. Additional initial
colors and local incidences there have cost at most $C_\sigma k$.
At a prescribed initial center the additional initial choices
have code length $C q\log(2+t+R_0)$ per occurrence of order
$q$, including connected steps and all discrete labels. Continuous
priority variables and other normalized labels are integrated
with their indicated laws. In this description a step of length
at most a fixed power of $R_0$ only needs $C\log(2+R_0)$ bits,
by \eqref{ge:vol}.

Let $m_0=\sigma^{\epsilon_0}$, $0<\epsilon_0<\delta$, where $\delta$
is the positive exponent in the initial bound below. All initial
parameters including $t$ and $R_0$ can be fixed powers of $\sigma$
so
\begin{equation}\label{fo:log}
            \log(2+t+R_0)=o(m_0).
\end{equation}
Here $H$ without an index is the large price per geometric defect.
Fix the signed mark weights in absolute value at most
$e^{-.90 q m_i}$ for order $q\ge2$ and the regular and exceptional
log corrections at level $i$ bounded by $e^{-.90m_i}$, using the
required derivative norms for the regular terms.

At fixed carrier, discrete choices and pin values, average
independently in each class over its frames and the finite
point group in the numerical test. For each frame and choice
of axes split its rejection probability into two terms
\begin{equation}\label{fo:fail}
           e^{-\rho m_i}+(1-e^{-\rho m_i})(1-\chi_i),
                    \qquad \rho>0\text{ fixed},
\end{equation}
where $\chi_i$ is a single product of numerical cutoffs.
For each choice of alternatives the required bound on the
log of the nonnegative integral is
\begin{align}
  &-c\left(t\mathcal E+H k+\sigma^\delta N'
                                 +\sum_{i<J}d_i^2 p_i\right)
            -.90\sum_{i<J}m_i H_i \notag\\
  &\qquad+C_\sigma\left(k+\sum_{l\le C_1 L}N_l(P)\right)
               +C(D+\sum_{i<J}p_i)+C\log(2+t+L).
                                                   \label{fo:fixed}
\end{align}
Here $\mathcal E$ belongs to a compatible map agreeing at the
pins. It may depend on all these choices. The coefficients
$C_\sigma$ are polynomial in $1+\sigma$ independently of
$H,t$ and the late tolerance below.

To obtain \eqref{fo:fixed} from \eqref{fx:fixed}, use the
disjointness of the bands and the spacing and tolerance checks
at the end of this section. The constant $c$ is independent of
the tolerances. We detail the remaining charges.

By \eqref{ge:vol} there are $O(L^8)$ vertices.
The number of centers at which the prefix does not have a clear
ordinary ball of radius $C_2R_i$ is at most $C D R_i^8$.
Indeed each such center is within $C R_i$ of $S_i$ by
Lemma~\ref{ch:ball}, as $L\ge C_*R_i$ for large enough $C_*$.
Use the initial and earlier mark balls. Thus exceptional log
terms supported at these centers cost at most
$C D\sum_i R_i^8e^{-.90m_i}=o(D)$, with $P_0$ sufficiently
large. The same estimate with $|P|$ in place of $D$ holds for
the restoration of bounded log terms meeting the pins. One can
use any prescribed fixed power of $R_i$ and $t$ in these sums by
\eqref{fo:mass} and \eqref{fo:log}. For the arbitrary common
translation with the mean-zero convention, its Jacobian for $n$
sites is $n^4$, and the thermal fundamental volume is $t^8 V$.
The Gaussian pin of \eqref{ex:pin}, if used instead, multiplies
the mean-zero integral by $n^4(2\pi)^4 r^{-24}$. At fixed nonempty
pin data the same Gaussian factor summed over common period
translations is bounded by a constant by the separation of the
thermal periods. Thus the translation costs fit the logarithmic
term in \eqref{fo:fixed}.

\begin{proposition}\label{fo:sum}
Assume \eqref{fo:fixed} and the counting hypotheses above.
Under \eqref{fo:size}, summing all sectors with $D>0$, with the
pin integrations and all the rejections, gives an absolute upper
bound
\[
                               e^{-1.15m_J}.
\]
This can include a prescribed fixed polynomial in
$1+t+\sigma+n+L$ and a fixed number of distinguished vertices,
cells and matched ordinary collars. Take $P_0$ sufficiently large
and fixed and use the tolerances
\begin{equation}\label{fo:d}
             d_i^2=
             \begin{cases}
               d^2 w_i,&i<s,\\
               (d')^2 w_i,&i\ge s,
             \end{cases}
\end{equation}
where $d$ is sufficiently large and fixed, and $d'\ge d$ and
$s$ can be chosen polynomially in $\sigma$ before $H$ and $t$.
One can require $\sup_i d_i^2/m_i=o(1)$ as $\sigma\to\infty$.
\end{proposition}
\begin{proof}
Use $S=Z\cup P$, with extra fixed layers if needed, in
Lemma~\ref{fo:code}. For $k>0$ record the index among the
polynomially many masks at cost $C_\sigma k$.
For each initial record or later mark assigned to a vertex of $S$,
use a list there with a stop symbol and unary orders. Record all
list headers, orders and levels before the tree data. For each
later mark record its birth level $i$ in unary and root it at
one of its slots, using a deterministic convention. Choose the
slot set by a rooted plane spanning tree of its near-neighbor
graph and neighbor indices there. The plane tree on $q$ vertices
takes $O(q)$ bits by recording its traversal. Given the earlier
levels, at most polynomially many neighbors in $R_i$ are available
at every step, by the distance bound on steps and \eqref{ge:vol}.
Decode these trees in increasing level order. Thus the additional
length for a later mark of order $q$ is $C q\log(2+R_i)$, including
the level since $i\le u_i$. No old filling variables are part of
this information. Choices of representatives or the order of
listing can be fixed by deterministic tie rules. At most $Cn$
choices of a cell frame are possible since the incidences have a
uniform bound. An ordinary collar identification is fixed by one
cell match by continuation. Thus distinguishing finitely many
roots and matches costs $C\log(2+L)$. The reciprocal automorphism
factors are at most one.

Fix one shortest code for each discrete record including
the pin cubes, with ties broken deterministically. If its length
is $b$, insert the weight $2^{-b}$ and charge $b\log 2$
in the exponent. The Kraft bound $\sum 2^{-b}\le1$ follows
from disjointness of the binary cylinders. The carrier and
pin part of the code obeys Lemma~\ref{fo:code} for \emph{every}
conditional mean realizing the record. Thus the strain term
is paid pointwise before integrating within the cubes or
averaging over frames, with no sum over means. The remaining
pin volumes are at most $(t^8)^{|P|}$, costing at most
$C_\sigma k$ because $\log t\le \sigma$. The extra cover cost
for $P$ in the code can be included by increasing the coefficient
in \eqref{fo:fixed}. The alternatives in \eqref{fo:fail} have
count at most $2^{\sum p_i}$. Polynomial factors in the statement
enlarge only a logarithmic term.

Consequently, in addition to the losses in the second line of
\eqref{fo:fixed} with possibly enlarged constants, the combined
loss is bounded by
\begin{align}
 C\mathcal E+C_\sigma k
 &+ C\log(2+t+R_0)(k+N'+\textstyle\sum H_i)\notag\\
 &+ C\left(T+\sum_{i<J}(u_i+w_i)H_i+
                              \sum_{i<J}w_i e_i\right).
                                                       \label{fo:extra}
\end{align}
This uses \eqref{fo:covb}. In particular, the coefficients of
$u_i H_i$, $w_i e_i$ and $T$ are independent of $P_0,d,d'$.
The exceptional counts and the initial lists are read on the
decoded carrier. No index for the frame being averaged is needed.

Multiply \eqref{fo:cost} by $1.30$ with $\epsilon=.01$ there.
It gives
\[
 1.30 m_J n_J+1.287\sum_{i<J}m_{i+1}e_i
    \le 1.313m_0 N+.663\sum_{i<J}m_i H_i+1.30 P_0 T .
\]
Use Lemma~\ref{fo:pins} with $\xi=.01$ for all costs with
the covering number of $P$, increasing $M_\sigma$ to include
the code.  For large enough $P_0$, followed
by large enough $\sigma$, the costs in \eqref{fo:fixed} and
\eqref{fo:extra} other than these pin covers that multiply
$H_i,e_i$ are at most
$.04\sum m_i(H_i+e_i)$ by \eqref{fo:small} and \eqref{fo:log}.
Also $C\log(2+t+L)\le .10 m_J$ uniformly in $J$ by
\eqref{fo:size} and $m_J=m_0+P_0u_J$. The total required
coefficient of $m_iH_i$ is therefore at
most $.663+.01+.04=.713<.90$. The coefficient $.01+.04$
of $m_ie_i$ is covered by $1.287m_{i+1}e_i$. The required test
contribution is bounded by
\[
                 (C+1.30 P_0)T+M'_\sigma T_s.
\]
Choose $d$ large enough for the first coefficient, then $d'$
large enough to include the second. Increase $s$ polynomially
so that $(d')^2/s\to0$, then fix $M''_\sigma$ as in
Lemma~\ref{fo:pins}. Formula \eqref{fo:small} proves the
last assertion of the proposition. Fix $H$ sufficiently large
polynomially to cover all costs per geometric defect, including
$M''_\sigma k$ and the part of $1.323m_0 N$ there. The remaining
initial charges are paid by $c\sigma^\delta N'$ since
$\epsilon_0<\delta$ in the choice of $m_0$. Increase $t$ if
necessary for the term $C\mathcal E$. The total bound per code
is now at most
\[
        2^{-b}\exp(-1.30m_J n_J+.10 m_J)
                      \le 2^{-b}e^{-1.15m_J},
\]
because $D>0$ implies $n_J\ge1$. Summing proves the proposition.
\end{proof}

\paragraph{Tolerances and changes of the spacing.}
With \eqref{fo:d}, $d_i^2=o(m_i)$ uniformly, so the first
alternative of \eqref{fo:fail} pays any fixed multiple of
$d_i^2$ for fixed $\rho>0$. At a numerical failure the bands
are disjoint as above. The hypotheses concerning $d_i$ in
Proposition~\ref{ex:failure} hold on taking $r_0$ sufficiently
large polynomially, since $d_i\le d'\sqrt{w_i}$, with $w_i$
growing logarithmically and $r_i\ge2^i r_0$. If the calibrated
spacing at stage $i$ differs from that at stage $J$ by
$C e^{-c m_i}$, the required accuracy follows from
$r_i^4e^{-c m_i}=o(1)$ uniformly in $i$ by taking $P_0$ sufficiently
large. Bounds of this form follow from any fixed positive
power of the sum of the weak norms beyond stage $i$, since
\[
 \sum_{l\ge i} t^a R_l^a e^{-.90m_l}
                  \le C e^{-.84m_i}
\]
for each required fixed $a$ by the same choices. In the
opposite direction, an exchange loss
$(1+t+R_i)^a e^{C(1+d_i^2)}$ has logarithm at most
$\zeta m_i$ for any required fixed $\zeta>0$ by taking $P_0$
sufficiently large for $a,\zeta$ first, and then making
the choices above. These statements use no fixed upper bound
on $R_i/r_i$.

\paragraph{Finite volumes at intermediate levels.}
At fixed $L\gg R_J$ we need only finiteness. By \eqref{ge:vol}
and Proposition~\ref{agc:count} there are finitely many carriers
and markings, hence finitely many choices of later marks on
their slot sets. Without \eqref{fo:size} the pin code still
costs at most $C_L+C\mathcal E$ and the pin cover at most
$C_{L,\sigma}$. The same prefix sum applies to the pin cubes
and the possibly infinite initial lists, by the initial gain
in \eqref{fo:fixed}. This includes the sector with no marks.
For truncations with this majorant use monotone convergence
on absolute values.

\section{Order of the choices and uniformity in the number of steps}
\label{pr:choices}

All parameters are independent of the terminal index $J$.
First choose the polynomial scales in $1+\sigma$ that enter
the pin price. Then fix $H$ and $\tau=c_*/H$, followed by
the longer matching ranges, $t$ and the initial replacement
radius $r_0$. Here and below polynomial bounds have fixed
exponents. Rounding lengths to integers or dyadic scales is
understood. We distinguish the following local notations.
\[
\begin{array}{ll}
 \text{scalar list range and grid size}&l\\
 \text{chart radius of Section~\ref{ta:sec}}&R_{\rm loc}\\
 \text{pin increment of Section~\ref{am:sec}}&10\ell_0\\
 \text{radius for \eqref{hp:gain}}&l'\\
 \text{matching width of Section~\ref{hp:sec}}&L_{\rm mat}\\
 \text{separation in Section~\ref{rc:section}}&s_{\rm sep}\\
 \text{index in \eqref{fo:d}}&s_{\rm del}\\
 \text{size of the physical torus}&L .
\end{array}
\]
The color radii in \eqref{gr:scales} are separate from the
sequence $R_i$ of \eqref{fo:scales}. Also the cutoff $K_*$
in \eqref{hp:loss} is distinct from the geometric constant
$K_*$ in \eqref{fo:scales}.

\paragraph{Fixed constants.}
Use the admissible intervals for the scalar continuation,
choosing $I_{\rm good}$ with $\sqrt2[3/5,8/5]$ strictly
inside it, then the slightly larger interior interval of
Section~\ref{hp:scalar}. With the margin $\Delta$ of $I$ and
the stiffness $c_{\rm st}$ there, require the angular error
in \eqref{hx:angle} and the finite-list derivative error each
to be at most $c_{\rm st}\Delta/8$, in addition to the
conditions of Section~\ref{hx:section}. Take $c_3=c_{\rm st}\Delta/4$,
then $A>\max(a_{\rm hi}+1,2/c_3)$ and $\xi>0$ small enough
for the compressed scalar segment to stay in $[a',b']$.
This fixes the gain $c_1$ of \eqref{hp:localtan} before
choosing $c_*$ in $\tau=c_*/H$ in Lemma~\ref{hx:altered}.
The angular cutoff width $h$ and the list radius $l$ can
achieve the required errors with $h^{-1},l$ polynomial in
$1+\sigma$ alone.

Use the geometric constants of Sections~\ref{ge:sec}, \ref{ch:sec}
and \ref{pu:sec}. In particular choose the power $D_0$ of
\eqref{fo:scales} large enough for the products in
Proposition~\ref{ge:pass} to converge, then the geometric
$K_*$ sufficiently large for the resulting bounds and
the ordinary charts. Increase $K_*$ for the separations
of Section~\ref{sn:sec}, and choose $M$, then $B$, as in
Proposition~\ref{pu:transfer}, with $B/M$ large enough also
for all the required range gaps. Choose the constants of
\eqref{fo:size}, including for the comparison torus of
Proposition~\ref{cl:insertion}. Take $\rho_*$ as specified
after \eqref{sn:insert}. The constants in the truncation of
gradients and in the continuation, including $L_0$ and the
small prefactor $c_*$ in $\tau=c_*/H$, can be fixed as in
Propositions~\ref{ge:det}, \ref{hx:extend} and \ref{hx:mean}.
With these constants fixed, choose $\alpha$ in
Section~\ref{ex:sec} and the enlargement factors for the fit
and quota. The constants in Propositions~\ref{ex:ratio}
and~\ref{ex:failure} are independent of the quota tolerance and
$H$. Their polynomial lower thresholds on $t,r$ will be
enforced later. Choose $P_0$ sufficiently large for all fixed
powers of the
replacement radii required below, including \eqref{eg:parameters}
for the sources. Then choose the early $d$ of
\eqref{fo:d} large enough for Proposition~\ref{ex:failure}
and the counting bound of Proposition~\ref{fo:sum}.

\paragraph{Short ranges and pin charges.}
After fixing the observation thresholds as after
\eqref{ob:leading}, take in \eqref{gr:scales} the smallest
radius $R_-=\sigma^3$ and consecutive radii
in fixed ratio $K_0$ sufficiently large. Take $l$ a sufficiently
large dyadic polynomial scale for \eqref{gr:scales},
\eqref{ga:Asmall} and \eqref{hc:stretched} at the required
fixed fractions of $l$, as in Section~\ref{ob:sec}. This
also gives the scalar list tail bounds to any prescribed
inverse power of $\sigma$, by increasing the order of the
estimate in Corollary~\ref{lh:list}. Take $T=\lceil\sigma\rceil$
grid rounds. For the iteration use $\kappa\ge12$ sufficiently
large for the fixed derivative orders and \eqref{le:resid}.
The upper bound $\log t\le\sigma$ gives a polynomial propagation
distance at this stage, without yet specifying the number of
steps in \eqref{le:start}.

Use the order following Proposition~\ref{fx:integral} for
the threshold $K_*$ in \eqref{hp:loss} and the raw bounds
of Section~\ref{ta:sec}. The requisite moment bounds on
nonexceptional inputs are polynomial independently of $H$.
Take $R_{\rm loc}$ sufficiently large polynomially for
Proposition~\ref{ta:tails} and Corollary~\ref{ta:stress},
including all the convergence estimates there with the
propagation radius smaller than $\sqrt{R_{\rm loc}}$.
A smaller angular tolerance depending inversely polynomially
on $1+\sigma+H$ is permitted, since its cost is confined to
the deterministic exceptional count in Section~\ref{fx:sec}.
The weak force errors at regular inputs will be taken at most
$R_{\rm loc}^{-40}$, together with the prescribed weighted
derivative errors.

Choose $\ell_0$ to cover large multiples of $R_{\rm loc}$
and the short ranges, including the compulsory pin width of
Section~\ref{sp:sec}. Fix $K$ in Lemma~\ref{am:selection}
large enough to pay the linear collar costs of
\eqref{hp:localprice} and \eqref{fx:collar}, then the number
of masks in that lemma. We have now fixed a polynomial upper
bound on the width $W$ of $P^+$ about $A_0$ and the costs
per mark and per pin cover in \eqref{fo:fixed}, independently
of $H$. In particular the cost proportional to $Q_j/K$ uses
coefficients
chosen before $K$, while the constant cost per pin may now
include powers of $K$.

\paragraph{Starting weights and late tolerances.}
A fixed $\delta>0$ in \eqref{fx:fixed} is obtained from the
power in \eqref{hp:gain}, the grid probability and the
small-factor bounds of Section~\ref{io:sec}, decreasing it
if necessary. Take $m_0=\sigma^{\epsilon_0}$ with
$0<\epsilon_0<\delta$. Apply Lemma~\ref{fo:pins} with the
coefficient of the pin covers, using $\log(2+R_0)\le\sigma$.
Choose $d'$ sufficiently large polynomially for the resulting
late costs as in Proposition~\ref{fo:sum}. Choose $s_{\rm del}$
a sufficiently large polynomial scale that
$(d')^2/s_{\rm del}=o(1)$. This fixes the remaining coefficient
$M''_\sigma$ per geometric mark. We may now take $H$ a
sufficiently large power of $\sigma$ to dominate these and
all other such coefficients, to meet the lower bounds of the
observation checks and calibration, and to have
$\tau=c_*/H=o(\sigma^{-2})$.

\paragraph{Larger widths and the activity.}
Now fix $\epsilon^{-1}$ in \eqref{ex:quota}, polynomially
large in $1+\sigma+H$. Use the initial Hessian row bound
plus one in \eqref{ex:upper}. The contribution of all
earlier regular corrections fits this allowance by the
uniform estimate below.

Choose the enlarged input bounds and $l'$ used to obtain
\eqref{hp:gain}. They may now be polynomial in $1+\sigma+H$.
Take $L_{\rm mat}$ sufficiently large polynomially in these
bounds, the iteration and scalar ranges, $W$ and $(T+1)l$.
Take $s_{\rm sep}$ a sufficiently large fixed multiple of
$L_{\rm mat}$, so that $c s_{\rm sep}$ covers all the
initial charts needed at candidates under Lemma~\ref{sp:mask}.
The number of affected sites per witness or geometric mark
is bounded by $C L_{\rm mat}^8$. Choose a spatial order
$j>8$ in \eqref{hp:err} and enlarge the matching width to
absorb the required fixed powers of $\sigma$ with
$L_{\rm mat}^{8-j}$. This uses that $P_j$ is independent of
the matching width. All losses of fixed polynomial order
multiplying scalar truncation errors or exponentially small
probabilities can be absorbed, as in Lemma~\ref{hp:convert}
and Section~\ref{fx:sec}. Fix the initial determining radius
$w$ after these choices as in Section~\ref{sn:sec}.

Choose $D_t$ sufficiently large that $t=\sigma^{D_t}$ exceeds
all remaining fixed polynomial thresholds in $\sigma$, including
the ones involving inverse powers of $\tau$, $L_{\rm mat}^4$,
and the estimates on failures in Section~\ref{fx:sec}.
In particular take $\tau^2t$ large compared with the
polynomial fluctuation scales used in Proposition~\ref{hx:mean}.
The errors of Lemma~\ref{ob:tiny} are bounded by
$C_N\sigma^{-N}+P(\sigma)t^{-1/6}$ at the stated derivative
orders. We need only finitely many orders of smallness, fixed
after choosing the widths above. Choose the initial replacement
radius $r_0$ last, a sufficiently large polynomial scale also
in terms of $t$, with $w/r_0$ small, for the finite-size
estimates and the tests and derivative bounds of
Sections~\ref{ex:sec} and \ref{sn:smooth}. In particular,
$d_i\le d'\sqrt{w_i}$ and $r_i\ge 2^i r_0$ ensure
\[
       d_i\le P_*^{-1}\min(r_i,t r_i^4)
\]
at all levels for the required polynomial $P_*$. Both bounds
$\log t\le\sigma$ and $\log(2+R_0)\le\sigma$ hold for sufficiently
large $\sigma$.

\paragraph{Uniform estimates.}
For any of the required polynomial losses, after these choices,
\[
 \log\big(C_\sigma (1+t)^a(1+R_i)^q\big)
                   \le C\log(2+\sigma)+q u_i .
\]
Here $a,q$ are fixed and $C_\sigma$ may include any of the
chosen polynomial scales. The powers of $R_i$ arise from
volume growth, the finite number of derivatives and range
moments in the hypotheses, frame counts and the source estimates.
None depends on the chosen powers of $\sigma$.
For a prescribed loss $\zeta m_i$ it suffices to choose
$P_0>2q/\zeta$ and then $\sigma$ large enough that
$C\log(2+\sigma)<\zeta m_0/2$. In particular the exponent
$D_t$ need not be known when choosing $P_0$. This estimate
also applies per unit of order in a connected mark. Since
$u_{i+1}-u_i\ge1$, the tail sums with the
remaining exponential bounds converge geometrically and all
the smallness requirements on previous regular rules hold
under \eqref{cl:hyp}. Finally
$\sup_i d_i^2/m_i=o(1)$ follows from \eqref{fo:small} and
the choice of $s_{\rm del}$. This proves the required
uniformity by setting $\sigma=t^{1/D_t}$ for every sufficiently
large real $t$. All parameters then stay fixed as $J$ increases.

\section{Closing the induction}
\label{cl:sec}

Use the scales of Section~\ref{fo:sec} on the carriers of
Section~\ref{pu:sec}, with $c_*$ in \eqref{fo:size} sufficiently
large. For the induction we impose
\begin{equation}\label{cl:hyp}
 \|W_i\|_{C^3}\le e^{-.90m_i},\qquad
 |E_{i,v}|\le e^{-.90m_i},\qquad
 \|T_\alpha\|\le e^{-.90 q m_i}
\end{equation}
for a connected mark $\alpha$ of order $q\ge2$ born at $i$.
Here $W_i$ is the regular log correction, $E_{i,v}$ the exceptional
log correction at $v$, and $T_\alpha$ the weight of a selected
mark. Keep the structural supports of the exceptional terms
and marks, also when passing to majorants. We use real scalar
values for the regular action and may use the analytic supremum norm of
Section~\ref{eg:sec} for the mark bound.

The induction uses two distinct sums. At the start of level
$j$ the entire density through $j-1$ is known. Apply
Proposition~\ref{fx:integral} and sum its bound \eqref{fo:fixed}
by Proposition~\ref{fo:sum} on the comparison torus with terminal
index $j$. This sum uses only rejections of levels $i<j$.
It contains no level-$j$ inverse weights. We will use its
bound to construct those weights. The sign of $W_i$ in the
regular energy is negative.

At level $j$ denote the pressure and thermal offset by
$\mathsf p_j,a_j$ and put $\ell_j=1+a_j/t$. Use the thermal
spacing $s_j=t+a_j$ in this step's numerical test. The earlier
$s_i$ remain fixed as we extend the list. If \eqref{cl:hyp}
holds for $i<j$, then for $i\le j$,
\begin{equation}\label{cl:offset}
          |a_i-a_j|+|\mathsf p_i-\mathsf p_j|^{1/2}
                               \le C e^{-.40m_i}.
\end{equation}
This follows by the stability following \eqref{ca:cal}, since
the sum of the discarded suprema per site is at most
$C e^{-.84m_i}$. The weighted sums of absolute derivatives
needed in the regular estimates are also bounded by the last
sum in Section~\ref{fo:sec}, after increasing $P_0$ for fixed
powers of $t$ and $R_i$. Thus the earlier annular tests have
the required accuracy at the new offset.

To verify the regular hypotheses of
Propositions~\ref{wk:main} and~\ref{fx:integral}, evaluate a
level-$i$ term at $R_T(bI+X_T)$. A unit rotation derivative
can introduce a factor $C(t+|X_T|)$. For at most three
derivatives the products of these factors have the required
moment bounds by H\"older's inequality. By \eqref{ge:vol}
there are at most $C(1+R_i)^8$ possible centers per input
and as many choices for each summed matrix or rotation index.
Thus even a range weight $(1+R_i)^{200}$ is covered by
summing $P_*(1+t)^3(1+R_i)^{232}e^{-.90m_i}$ with the
relevant polynomial moment bound $P_*$. In matrix variables
the Hessian row bound of the added list is
$o(\min(\tau,\sigma^{-2}))$ at every input. Thus
\eqref{ex:upper}--\eqref{ex:lower} follow from the initial
bounds after absorption in the weak curvature. Their local
test for strong curvature keeps its original range.

\begin{proposition}\label{cl:insertion}
With the choices of Proposition~\ref{fo:sum}, the estimates
\eqref{cl:hyp} through level $j-1$ imply \eqref{sn:insert} at
level $j$. This holds uniformly in the retained coordinates,
including for the hypothetical regular patch and with the
absolute majorants for earlier marks.
\end{proposition}

\begin{proof}
Fix the slot and its retained data and put $r=r_j$, $R=R_j$,
$s=t+a_j$. We work on thermal lifts with the common trace at
material radius $2r$. For the four integrals of
Proposition~\ref{ex:ratio}, label
the interior by $1$ for an old filling and $0$ for the regular
one, and the exterior by $1$ for the given trace and $0$ for
the comparison torus. Thus the desired ratio is $Z_{11}/Z_{01}$
with a restriction on $Z_{11}$ only.

The enlarged test in \eqref{sn:insert}
bounds the band quantities \eqref{ex:test} and \eqref{ex:quota}
in a fitted rigid motion, with fixed multipliers in the bounds.
Fix one
material frame and bin the fitted motion as after \eqref{ex:fit}.
Take the gauge relative to one collar vertex, fixed on the
retained side. The changes in the position fit and the gradients
in passing to a net point are $O(r^{-3})$ and $O(r^{-4})$,
respectively. Thus for the net motion $s Q v+b$ the displacement
field has $\mathcal B\le C(1+d_j^2)$ and satisfies the quota
up to a fixed factor. The number of bins is at most $(Ctr)^C$.
One may sum the bounds over the covering bins. No
differentiation of their boundaries is used.

\paragraph{The reference integral.}
Let $m$ be an integer comparable to $C_*'R$ with $C_*'$ a
sufficiently large fixed constant. Take a standard regular torus
with $n=m^8$ vertices, material periods $mE_8$ and physical
periods $m\ell_j Q E_8$. The reference positions are
$s Q v+b$. Use the Gaussian pin \eqref{ex:pin} on a cube of
side comparable to $r$ a fixed multiple of $r$ away from the cut,
on its exterior side. The common rotation $Q$ and translation
$b$ do not affect the integral. Include all the regular terms
up to level $j-1$, the activity and thermal measure, and the
normalization by $\mathsf p_j$. In the orthonormal mean-zero
convention the log integral before the Gaussian pin is
\[
      m^8\big(\psi(a_j)+t-8\log t-\mathsf p_j\ell_j^8\big)
                              -8\log m+O(1)=-8\log m+O(1)
\]
by Proposition~\ref{wk:main} and \eqref{ca:cal}. This is a
single specified marking, with the exterior chart fixed, so
no automorphism divisor is used. By \eqref{ex:pinvalue}, the
pinned regular integral in the notation of Section~\ref{ex:sec}
satisfies
\begin{equation}\label{cl:regular}
                  \log Z_{00}=24\log(m/r)+O(1)\ge -C .
\end{equation}
In particular the increasing ratio $R/r$ causes no loss in this
lower bound.

We use $\mathsf p_j$ throughout. By \eqref{sp:area} the pressure
coefficient in the log weight is minus the physical signed volume,
also on sectors whose counts differ. On a ball that volume is
fixed by its trace, by cancellation on interior facets in
the common lift. This applies to folded maps and cross-cell
interpolation. Hence earlier pressure choices leave no factors
in the inverse ratios or the conditional draws.

\paragraph{Transplanting one old interior.}
Take the absolute majorant in $Z_{11}$ and restrict to
one bin of the enlarged test. Use $Z_{01}=Z_{0,v}$.
In this pair omit from the outset all common exterior factors
reading no open vertices. This avoids dividing by an exterior
weight that might vanish.

For $Z_{10}$ insert the same old ball in place of the standard
one on the reference torus, with the same pin in its exterior.
By Proposition~\ref{pu:transfer}, part 3, the resulting carrier
lies in $\mathfrak C_{L',j}$ for this comparison scale $L'$.
Here the local deterministic tests of the old ball are important.
The old neighborhood through the determining radii of these
tests is unchanged, and after deterministic removal at level $j$
the carrier agrees with the flat reference torus. This concerns
only the material data. The positions in $Z_{10}$ need satisfy
no embedding constraint. Topologically, the change is along
an ordinary common collar and preserves the torus and its exterior
periods. The ball measures in both fillings are ordinary product
measures by the gluing rule of Section~\ref{ca:sumsec}.

The old ball carries nonempty occupation. All initial data and
all earlier selected marks internal to the insertion keep their
weights or majorants. Indeed the occupied regions are connected
for each required object and avoid the ordinary annulus between
radii $r$ and $2r$. Every earlier test has an occupied witness,
and the entire search through all competing frames has radius
at most $C R_{j-1}$ from this witness if $j>0$. In particular
no such search meets the seam, by $R_{j-1}/r=M/B$ and the
choice of $B$. The same argument applies to the neighborhoods
of the exceptional log terms, which vanish in the new exterior
and near the transition band. A term that reads more than one
part of a connected initial occurrence is still interior, as
its determining set is included in that occurrence's occupation.
All local periods inside the inserted ball are zero. There are
no occupied witnesses or new earlier rejections in the added
exterior. Thus the only terms reaching the transition are ordinary
ones.

This mixed torus has $D>0$, so Proposition~\ref{fo:sum}
for $J=j$ includes its absolute majorant. Use the Gaussian
pin convention there. With a geometric mask, sum over common
period translations before applying the bound at fixed pin
values. The sum of translates of the Gaussian weight is
uniformly bounded, independently of the lift of the pin cube.
Thus Lemma~\ref{fo:code} uses exactly the lift convention of
the conditional mean.

The multiplicity in this comparison is polynomial in $n,m,R$.
Indeed one can record a frame of a single cell at the seam
and its material coordinates, from which continuation determines
the collar and the attachment. The regular exterior is specified.
An automorphism fixing that cell frame fixes the entire complex
by continuation, so undoing a reciprocal divisor costs at most
a constant times the number of vertices. This number is
$O(m^8)$ by \eqref{ge:vol}. All marked choices and all integrated
contents are otherwise already counted. Consequently the
pressure-normalized integrals satisfy
\begin{equation}\label{cl:old}
                       Z_{10}\le e^{-1.15m_j}.
\end{equation}
Here the polynomial allowance in Proposition~\ref{fo:sum}
includes this multiplicity. There is no level-$j$ numerical
test in \eqref{cl:old}.

\paragraph{Exchange across the band.}
Use the sites of $A$ from Section~\ref{ex:sec} in the common
material coordinates, with a common lift. The four systems have product measures on the two sides
and these band coordinates.
Counting the interior data and integrating the old hidden
variables are part of the old interior measure. Include in the
common energy all interactions confined to the band. Every
other term meets at most one of the two sides, and can read
the band only in the corresponding plateau. Indeed all
previous regular rules have range at most $C R_{j-1}\ll r$,
and the initial ordinary terms have range much smaller than
$r_0$. Take these two bounds small enough also relative to
the gaps between the transition and the boundary of $A$.

To check the common energy growth bound, separate
the pressure volume of $Y$ and the determinant subtraction
computed on $Y+u_+$, using the volume convention at the end
of Section~\ref{co:sec}. Complete both signed volume sums,
extending the local iterate by zero where it is undefined
and including the exact compensating terms in the old interior.
For integrals with given exterior, take the cut for the moved
volume outside the open region by twice the propagation range.
The additional factors reading no open vertices are common
trace factors, so they can be included and canceled. The
moved trace at this cut is fixed. On the reference torus
both completed sums are fixed by the prescribed periods.
The resulting constants depend only on the exterior type.
The compensating terms at altered cells depend only on the
interior type and coordinates. On the common band we have the
unshifted iteration of Section~\ref{le:section}, including
the term with $E$ in \eqref{le:def}, and the small corrections.
These common terms have at most quadratic growth at fixed
volume, by \eqref{le:quad} and the derivative bounds on the
iterates. For the paired change of the common
energy extend both displacements by zero to the full regular
torus. All added interactions either stay fixed in the pair or
exchange their two inputs, so their total paired change vanishes.
This gives precisely the paired change required in
Proposition~\ref{ex:energy}. In particular no upper bound on
an eighth power of an arbitrary exterior displacement is needed.

Apply Proposition~\ref{ex:ratio} with the enlarged numerical
bounds. The allowed size of $d_j$ holds by \eqref{fo:d} and the
choice of $r_0$. The mixed system $Z_{10}$ has no numerical
restriction at the present step. For an unbounded union of old
interior data one may truncate the input first, leaving the
output bound \eqref{cl:old} unchanged, and then use monotone
convergence. Equations \eqref{ex:comparison}, \eqref{cl:regular}
and \eqref{cl:old} give, after summation over bins, the following
upper bound on the log of the left side of \eqref{sn:insert},
\[
              -1.15m_j+C(1+d_j^2)+C\log(2+t+R_j).
\]
The last two terms sum to at most $.10m_j$ by the uniform
bounds at the end of Section~\ref{fo:sec}. This leaves the
claimed $e^{-m_j}$ bound.
\end{proof}

\subsection{The induction}

Start with Proposition~\ref{io:identity}. Given the regular list
through $j-1$, \eqref{ca:cal} fixes $\mathsf p_j,a_j$
independently of later volumes. With \eqref{cl:offset} and
Proposition~\ref{cl:insertion} now available,
Proposition~\ref{sn:identity} gives the new terms.
Lemma~\ref{sn:der} and the uniform polynomial bounds of
Section~\ref{pr:choices} give the first inequality of
\eqref{cl:hyp}. The singleton difference \eqref{sn:E}
and \eqref{sn:tag} give the other two.

For clarity, the first list consists of the regular terms of \eqref{io:ordinary}
including the correction of Lemma~\ref{ob:tiny}. At each subsequent
step it is the last bound in \eqref{cl:hyp} at \emph{earlier}
levels that provides the term $-.90\sum_{i<j}m_i H_i$ in
\eqref{fo:fixed}. The exceptional logarithms are paid for there
by the middle bound in \eqref{cl:hyp}. By \eqref{fo:d} the scalar
cost of the tests in \eqref{fo:fail} fits in the same estimate.
The other cost requires an actual rejection and is summed by
Proposition~\ref{fo:sum}. This explains why the induction also
works with the absolute bounds of Lemma~\ref{eg:transfer} for all
internal marks. No derivative of a numerical test is taken here.

At fixed terminal volume the absolute convergence proved at the
end of Section~\ref{fo:sec} justifies the regroupings. In particular
the sum over orders of a mark at a given center and level $i$ is
bounded by $\sum_{q\ge2}(C R_i)^{Cq} e^{-.90qm_i}$. There are at
most $CV$ vertices at each step by Propositions~\ref{pu:both}
and~\ref{pu:transfer}. The additional exponent in \eqref{eg:output}
is uniformly bounded at fixed volume on a common smaller ball.
We may therefore apply each probability kernel, integrate and
take coefficients. A change in the normalizing pressure multiplies
all terms by the same scalar.

\guide{Periodic Gibbs measures}

\section{The shape of the surviving lattices}\label{eg:sectors}

Fix $t$ and use the list through level $J-1$. Put
$b=t+a_J$, $\ell_J=b/t$ and $\mathsf p=\mathsf p_J$.
We use physical tori with periods
\begin{equation}\label{eg:torus}
 \Pi_L=\lambda\Gamma_*,\qquad \Gamma_*\subset\Lambda,\qquad
 |\lambda-\ell_J|\le C_t L^{-4},\qquad L=V^{1/8}.
\end{equation}
Here $\Lambda=E_8$ and we impose \eqref{fo:size}.
By bounded shape we mean that the period basis matrix divided
by $L$ and its inverse have bounded norms. We use such bases
throughout. The freedom to vary $\lambda$ will be
useful when we prescribe the particle count. We normalize all
integrals by $e^{-\mathsf p V}$.

Write $W_{\rm f}$ for the scalar contribution of $D=0$ and
$dW^+$ for the absolute majorant of the other terms, using
the mark bounds of Lemma~\ref{eg:transfer}. The identity for
the original integral follows from \eqref{ca:sum},
\eqref{sp:area}, Proposition~\ref{io:identity} and the induction
just completed. Proposition~\ref{pu:both} includes every original
carrier. By Proposition~\ref{fo:sum} we have
\begin{equation}\label{eg:negligible}
 V^8\int_{D>0}dW^+\le e^{-1.15m_J},\qquad
 e^{-\mathsf p V} Z_{\mathbb T}(t)=W_{\rm f}+O(e^{-1.15m_J}V^{-8}).
\end{equation}

When $D=0$, all cells are ordinary, all sites are real and all
exceptional terms vanish. By the flat torus argument preceding
\eqref{fx:flat}, the carrier is $\Lambda/\Gamma$ and the marking
is an orientation preserving linear map $F$ with
$F\Gamma=\Pi_L$. Both $F$ and its inverse have bounded norms.
Let $n_F=[\Lambda:\Gamma]$ and put $n=n_F$ for the calculation
within a marking. Then $n\asymp V$. The positions in physical
units have the form
\begin{equation}\label{eg:flat}
     Y_v/t=\theta+Fv+y_v/t,\qquad \sum_v y_v=0 .
\end{equation}
The weight is positive. Before restoring the constant mode
and dividing by automorphisms its logarithm is
\begin{equation}\label{eg:affine}
 \mathcal L_\Gamma(F)
  =n(t-8\log t)+n(\tau t^2-\mathsf p)\det F
                  +\log\int e^{-\mathcal H(tF+Dy)}\,dy ,
\end{equation}
where integration is over periodic zero-average displacements,
and $\mathcal H$ is the regular action with the convexifying
determinant included. The term $n\tau t^2\det F$ cancels that
determinant, by the signed volume identity. With our Euclidean
measure on the zero-average space the constant mode contributes
$n^4 t^8 V$. The order of the automorphism group is at most
$Cn$ since a cell frame determines an automorphism.

\begin{proposition}\label{eg:homothety}
At fixed $t$, $c_t\le W_{\rm f}\le C_t V^C$. The total weight of
markings other than $F=\lambda Q$, $Q\in SO(8)$, is at most
$C_t e^{-c_t L^2}$. There are at most $CV^8$ markings.
\end{proposition}
\begin{proof}
The marking $\Gamma=\Gamma_*$, $F=\lambda I$ is admissible
by Section~\ref{pu:sec}. Its thermal offset differs from $a_J$
by $O_t(L^{-4})$. By \eqref{ca:quadratic} and \eqref{fx:flat}
its log weight in \eqref{eg:affine} is $-8\log L+O_t(1)$.
Restoring the constant mode and dividing by the group order
gives the lower bound.
There are at most $C V^8$ different regular markings, recording
the preimages under $F$ of a chosen basis of $\Pi_L$ of lengths
$O(L)$. These eight vectors are in $\Lambda$, have norms
$O(L)$, and determine $\Gamma$ and the period isomorphism.
The ordinary tessellation is fixed by these data.

We first discard large affine strains. Write $P$ for polynomial
bounds in $1+\sigma+\tau^{-1}$. We have
\begin{equation}\label{eg:coarse}
  \mathcal H(tF)\ \ge\
   n\tau t^2(\det F+c\operatorname{dist}(F,SO(8))^2)-nP .
\end{equation}
Indeed, take $L_0$ larger than twice the uniform bound on
$|F|$ in Section~\ref{hx:section} and use \eqref{hx:globalvalue}
at $q=0$ and \eqref{hx:qgap}. The clipped terms cost at most $nP$.
In the actual iteration \eqref{le:start}--\eqref{le:def},
$D^*A(tF)$ and $D^*\mathcal U'(tF)$ are translation invariant
site fields of zero sum. They therefore vanish, so $J(tF)$
and $E(tF)$ vanish and all iterates are zero, also at large
affine strains. The remaining corrections have the stated
value bound by Lemma~\ref{ob:tiny} and \eqref{cl:hyp}.

In the following argument all parameters of the rules, including
earlier spacings, remain fixed. The Hessian bounds
\eqref{ex:upper}--\eqref{ex:lower} hold by Section~\ref{cl:sec}.
In the local sufficient condition one can use $|G-bI|\le t/P_1$
on a polynomial neighborhood, with $P_1$ large. Indeed
bounded propagation and the derivative
row bound for $u_+$ put the moved input within $c_1\tau t$
of $tI$ there on the central cell, with polar rotation within
$c'\sqrt\tau$ of $I$. Here $P_1$ is a sufficiently large
polynomial in $1+\sigma+\tau^{-1}$, $|b-t|=O(1)$, and $c'$
can be arbitrarily small and fixed. Replacing that rotation
by $I$ costs at most $C(c')^2\tau |Y+Dz|^2$ after decreasing
the strong coefficient. The weak bound absorbs this cost.

For every $F$ the zero fluctuation is a stationary point in
$y$ by the same translation symmetry. The weak Hessian bound
gives a quadratic cost at least $P^{-1}\|Dy\|_2^2$. The
Gaussian integral of this bound is at most
$(C P)^{4n}$, up to a polynomial in $n$, by taking only
differences on a spanning tree and fixing one vertex instead
of the average. Indeed these differences are separate unit
Jacobian coordinates with the root fixed. Changing the
translation convention contributes at most $n^4$. It follows
from \eqref{eg:coarse} that for some fixed polynomial $P_1$
and any fixed polynomial $P_2$ we have
\[
 \mathcal L_\Gamma(F)\le
 n(P_1+C t)-c n\tau t^2\operatorname{dist}(F,SO(8))^2
 \le -n
\]
if $\operatorname{dist}(F,\ell_J SO(8))\ge 1/P_2$ and
$t$ is sufficiently large polynomially after fixing $P_2$.
Here the difference of the two distances is $O(t^{-1})$.

For the remaining $F$ use physical rotation to write
$tF=bI+B$ with $B$ symmetric and
$|B|=t\operatorname{dist}(F,\ell_J SO(8))$ by polar
decomposition. Set $F_u=(bI+uB)/t$ and
$g(u)=\mathcal L_\Gamma(F_u)$, $0\le u\le1$, using
\eqref{eg:affine} also at matrices not realizing the period
map. The calibrated flat value gives $g(0)=-8\log L+O(P)$.
By the second line of \eqref{fx:flat} the limiting stress
per site, after cancellation of the convexifying determinant,
is $\psi'(a_J)I/8$. This is canceled by the derivative
$\mathsf p b^7 I/t^8$ of the volume charge by \eqref{ca:cal}.
The error in \eqref{fx:flat} thus gives
\[
                     |g'(0)|\le P\sqrt n\,|B| .
\]

Write $K=\mathcal H''(tF_u+Dy)$ and use the expectation
at $u$. The second derivative of the logarithm of the
integral in \eqref{eg:affine} is at most
\[
      -\mathbb E \inf_w\langle B+Dw,K(B+Dw)\rangle .
\]
Indeed differentiate twice under the integral, justified by
the Gaussian bound and bounded Hessian. The positive variance
term for $\mathcal H'[B]$ is bounded by Brascamp--Lieb with
site Hessian $D^*K D$ on the mean-zero space. Completing the
square gives the displayed infimum. Here $B$ as an array is
the same matrix on every simplex.

To bound this infimum use \eqref{ex:lower}, with
$q_T=1$ on $\mathcal D$ and $\tau$ elsewhere. The fields
$Dy$ have mean zero and subgaussian tails of polynomial
scale, since the weak Hessian bound holds also under every
tilt. Choose $P_2$ sufficiently large that $|B|\le t/P_2$
uses at most half the tolerance in the local sufficient
condition. A union bound gives
$\sup_{T,u}\mathbb E q_T^{-1}\le C$. For every periodic
displacement $h$ we have $\sum_T v_T D_T h=0$ by integration,
where $v_T$ is the simplex volume. Since $\sum_T v_T=n$, 
Cauchy--Schwarz gives
\[
 \sum_T q_T |\operatorname{sym}(B+D_T h)|^2
          \ge \frac{n^2|B|^2}{\sum_T v_T^2 q_T^{-1}} .
\]
This holds also for $h=w+z$ in \eqref{ex:lower}, with
arbitrary auxiliary field $z$. Taking expectations and
using Jensen gives a fixed lower bound $c n|B|^2$ for
the expected infimum. The determinant term in $g''$ costs
at most $C(\tau+1/t)n|B|^2$. Thus for small $\tau$ and
large $t$, $g''\le-c n|B|^2$. Integration and completion
of the square give
\[
       \mathcal L_\Gamma(F)\le -8\log L+P-c n|B|^2 .
\]
Since $n\asymp L^8$, the cost for the indicated distance
greater than $L^{-3}$ is at least $c_t L^2$. The polynomial
counts and translation factors can be absorbed by decreasing
$c_t$, and the same estimates bound $W_{\rm f}$ from above.

Finally suppose $|F-\ell_J Q|\le L^{-3}$ for a rotation $Q$.
For a basis $v_i$ of $\Gamma_*$ with $|v_i|=O(L)$,
\[
      a_i=F^{-1}(\lambda v_i)=Q^{\mathsf T}v_i+O_t(L^{-2})
            \in\Lambda .
\]
More precisely $a_i\in\Gamma$. The two Gram matrices for $a_i$
and $v_i$ are integral and differ by $O_t(L^{-1})$. For large
$L$ they agree, so $F/\lambda$ is a rotation.
\end{proof}

By \eqref{cl:offset} there are limits $\mathsf p_\infty$ and
$\ell=\lim_J\ell_J=1+a_\infty/t$ with $a_\infty=1+o(1)$
as $t\to\infty$. Proposition~\ref{eg:homothety} and
\eqref{eg:negligible} imply
\[
           V^{-1}\log Z_{\mathbb T}(t)=\mathsf p_J+o_J(1).
\]
These tori give the ordinary pressure limit. Indeed tile their
fundamental parallelepipeds by fixed cubes leaving a strip
of relative volume tending to zero. For the upper bound drop
interactions across cubes and use the ideal gas bound on the
strip. For the lower bound shrink each cube by a fixed boundary
width, omit the strip and put no particles within distance two
of the parallelepiped boundary. Taking the cube side large gives
the pressure of Section~\ref{rf:sec}. Consequently
\[
                p(t)=\mathsf p_\infty .
\]
The more precise errors for the pressure and density were
proved in Theorem~\ref{rf:pressure} of Section~\ref{rf:sec}.

\section{From pair separations to a periodic Gibbs state}\label{ded:sec}

The orientation can be fixed by a slight shear of the period
cell. This leaves only a translation to determine. We detect it
by testing the differences of two particle positions, so second
moments suffice for the infinite-volume assertion.

\begin{theorem}\label{lc:site}
For every $0<\epsilon<1$ there are $\nu_1>0$ and $t_0<\infty$
such that at each $t\ge t_0$ the periodic lattice-ergodic
Gibbs law in Theorem~\ref{intro:order} can be chosen so that
\begin{equation}\label{lc:one}
 \mathbb P_\nu\big(\xi\cap B(v,t^{-1+\epsilon})=\varnothing\big)
         \ \le\ e^{-t^{\nu_1}}\qquad(v\in\ell\Lambda).
\end{equation}
Each ball contains at most one particle. In the Voronoi
cell of each site, the expected number of particles outside
the ball is at most $C e^{-t^{\nu_1}}$. For the intensity,
at every $b\in\Lambda^*$ and any fundamental cell $D$,
\begin{equation}\label{lc:fourier}
 \frac1{|D|}\operatorname{Re}\int_D
          e^{2\pi\mathrm i b\cdot x/\ell}\,d\rho_\nu(x)
  \ge \ell^{-8}\big(1-C |b|^2 t^{-2+2\epsilon}-C e^{-t^{\nu_1}}\big).
\end{equation}
In particular this choice has the period group and Fourier
conclusions of Theorem~\ref{intro:order} for any fixed basis
and accuracy once $t$ is sufficiently large.
\end{theorem}

\subsection{The moments after integration}

Use the tori \eqref{eg:torus}. Let $\mathbb E$ refer to the
original gas together with the observations in
Proposition~\ref{io:identity}. Write $\mathbb E_{\rm f}$ for
the probability measure on the sectors $D=0$, normalized by
$W_{\rm f}$. Use sources $z_h/V$ in \eqref{eg:input}, so that
differentiating generates moments of $B_h/V$. On the flat
sectors write the resulting expression \eqref{eg:output} as
\begin{equation}\label{lc:exp}
      \exp\Big(\sum_h z_h\widetilde B_h/V\Big)\exp U_{\ge2}(z),
      \qquad |\widetilde B_h-B_h|\le C V e^{-c m_0},
\end{equation}
where $U_{\ge2}$ starts at degree two. The $B_h$ on the right
are evaluated at the final positions \eqref{eg:flat}.
The linear bound follows by Schwarz's lemma, since at most $CV$
sites per level contribute and \eqref{eg:parameters} holds.
In particular $\widetilde B_{-h}=\overline{\widetilde B_h}$.

For any fixed $d\ge2$, each derivative of order $d$ at zero of
$U_{\ge2}$ is bounded by
\[
 C_d V\sum_{i<J} e^{-.92m_i}(\mathsf D_i/V)^d
               \le C_d V^{1-\min(d,20)} .
\]
Indeed use Cauchy's formula, restricting to the variables differentiated
and giving each radius $V/(2d\mathsf D_i)$ for the term at level $i$.
Use $\mathsf D_i\le CV$ for the powers beyond twenty. Thus every order
$k\ge2$ derivative of $\exp U_{\ge2}$ at zero is bounded by
\begin{equation}\label{lc:nonlinear}
           C_k V^{-\min(\lceil k/2\rceil,19)} .
\end{equation}
In the product rule either one factor has order at least twenty
or there are at most $\lfloor k/2\rfloor$ factors of positive
order, each costing $V^{1-d}$ at its own order $d$.

On $D>0$ the absolute integrals of any fixed-order derivatives,
divided by $W_{\rm f}$, are $o_J(V^{-8})$. In fact on a fixed
small ball in $\|z\|_1$ the normalized sources $z/V$ lie in
all the balls of Lemma~\ref{eg:transfer}. The particle sum in
the exponent is bounded there, and the remaining exponent has
modulus at most $C\|z\|_1\sum_i \mathsf D_i e^{-.92m_i}$, by Schwarz's
lemma. Use the mark majorants and Cauchy's formula in
\eqref{eg:negligible}. The ratio of the scalar partition function
with pressure removed to $W_{\rm f}$ is $1+o_J(V^{-8})$. These
bounds hold uniformly in all the frequencies.

\subsection{A test using pairs of particles}

Throughout this section set $r=t^{-1+\epsilon}$. In
Section~\ref{pr:choices} choose the fixed exponent $D_t$
large enough also that the largest observation radius in
thermal units is $o(t^\epsilon)$ and the covariance bound
$P=C/\min(\tau,\sigma^{-2})$
is at most $t^\epsilon$. This is possible because both are
fixed polynomials in $\sigma$ before choosing $D_t$.
With this choice $m_0$ is still a positive power of $t$.

Consider a torus with periods $\Pi\subset\mathcal L$,
where $\mathcal L=\lambda Q\Lambda$, $Q\in SO(8)$ and
$\lambda$ is near one. Write $n=V/\lambda^8$.
For the moment use physical observations $s_x=Y_x/t$.
Choose a fixed even smooth function $0\le\zeta\le1$,
one on $B(0,1/8)$ and supported in $B(0,1/4)$, and put
\[
 g_{\mathcal L}(z)=1-\sum_{a\in\mathcal L}\zeta((z-a)/r).
\]
The supports are disjoint for large $t$. Thus $g_{\mathcal L}$
takes values in $[0,1]$, vanishes within $r/8$ of the lattice,
and is one at distance at least $r/4$. Its Fourier coefficients
are
\[
 c_h=\mathbf1_{\{h=0\}}-\lambda^{-8} r^8\widehat\zeta(rh),
                  \qquad h\in\mathcal L^* .
\]
The sum of their absolute values is at most a fixed constant by
rapid decay and the uniform separation of $\mathcal L^*$.
With $B_h=\sum_x e^{2\pi\mathrm i h\cdot s_x}$ on the real
observations use the nonnegative test
\begin{align}
 D_{\mathcal L}
    &=(1-N/n)^2+n^{-2}\sum_{x,y}g_{\mathcal L}(s_x-s_y)\notag\\
    &=1-2\operatorname{Re} B_0/n+|B_0/n|^2
                           +\sum_h c_h|B_h/n|^2 .
                                            \label{lc:pair}
\end{align}
The pair test is insensitive to the translation of the
crystal. All its frequencies belong to $\Pi^*$.

In a regular sector use the last line of \eqref{lc:pair}
with $\widetilde B_h$ in place of $B_h$ and denote the
result by $D'_{\mathcal L}$. By \eqref{lc:exp}, this change
costs at most $C e^{-c m_0}$ pointwise, since $n\asymp V$.
Consequently, by \eqref{lc:nonlinear} and absolute summability,
\begin{equation}\label{lc:compare}
      \mathbb E D_{\mathcal L}
               =\mathbb E_{\rm f}D'_{\mathcal L}+O(V^{-1}).
\end{equation}

Suppose the sector matches, that is $F\Lambda=\mathcal L$.
Write $\mathbb E_F$ and $\mathbb P_F$ for its conditional
expectation and probability. It has $n$ sites. By \eqref{eg:flat} its uncorrected
test is at most
\[
               \frac2n\sum_v \mathbf1_{\{|y_v|>tr/16\}} .
\]
Translation symmetry gives $\mathbb E_F y_v=0$ in the sector.
The Hessian in $y$ dominates $P^{-1}D^*D$ on the mean-zero
space, on increasing $C$ in $P$. By Brascamp--Lieb
\cite{st:BL} and Lemma~\ref{en:transience}, each component
of $y_v$ has variance at most $CP$, also under any linear
tilt. For the diagonal bound one can also sum the multiplier
$C|k|^{-2}$ on dyadic shells. A shell of radius $s\ge c/L$
in the reciprocal cell contains at most $C(Ls)^8$ frequencies
and the sum is divided by $n\asymp L^8$.
Integrating the scalar variance bound twice in the tilt,
and using zero mean in the untilted law, gives
$\mathbb P_F(|y_v|>s)\le C e^{-c s^2/P}$. Consequently
\begin{equation}\label{lc:small}
  \mathbb E_F|D'_{\mathcal L}|\le
           C e^{-c m_0}+C e^{-c t^{2\epsilon}/P}
                  \le e^{-t^\kappa}
\end{equation}
for some fixed $\kappa>0$ and all sufficiently large $t$,
uniformly over matching sectors. Choose $\kappa$ small enough
that the same bound holds with $tr/32$ in place of $tr/16$.

\paragraph{Reading the test in the original gas.}
Put $a_t=\exp(-t^\kappa/2)$. If $D_{\mathcal L}\le a_t$, then
$N\ge (1-\sqrt{a_t})n$.
By averaging over the first particle in the pair sum there
is a translate of $\mathcal L/\Pi$ with all but at most
$2a_t n$ particles observed within $r/4$ of its points.
In fact take as translation the observation at a minimizing
first particle. The true positions are within $r/3$ of
these points for large $t$, since the observation error is
$o(r)$ in physical units. The assignments are injective by
the hard core. Thus for some translate at most
$3\sqrt{a_t}n$ of the sites lack a particle within $r/3$.

More generally, if true particles occupy the $r$-balls at a
fraction at least $1-\delta$ of the sites of any translated
grid, for $k\in\mathcal L^*$ and $|k|\le K$,
\begin{equation}\label{lc:sitesfourier}
 \left|V^{-1}\sum_{x\in\xi} e^{2\pi\mathrm i k\cdot x}\right|
    \ge 2(1-\delta)n/V-1-2\pi K r\,n/V .
\end{equation}
Indeed the matched particles have a common phase up to the
displayed displacement error, and the unmatched ones number at
most $V-(1-\delta)n$ by the packing theorem.

\subsection{Fixing the orientation}\label{ded:alternative}

Let $\Gamma\subset\Lambda$ have index $n$. If
$v\in\Lambda$ satisfies $v\cdot\Gamma\subset n\mathbb Z$ and
$\gcd(v\cdot v,n)=1$, then $\Gamma\subset Q\Lambda$ implies
$Q\Lambda=\Lambda$ for any rotation $Q$. In fact $v/n$ is in
$\Gamma^*$ and generates $\Gamma^*/\Gamma$, of order $n^2$
by covolumes. If $jv/n\in\Gamma$, pairing with $v$ gives
$n^2\mid j$. By self-duality every such $Q\Lambda$ lies in
$\Gamma^*$ and gives a subgroup of order $n$ in this cyclic
group. There is only one.

Fix a positively oriented basis $c_i$ of $\Lambda$, with
dual $c_i^*$. Choose an integer $m$ just above $c_* R_J$
in the range of \eqref{fo:size} and coprime to the fixed positive integer $|c_1^*|^2$, for example
by rounding up to an integer congruent to one modulo that number.
Let $\Gamma_m$ have the basis
\[
        m c_i-c_{i+1}\quad (1\le i<8),\qquad m c_8,
        \qquad   \Pi=\ell_J\Gamma_m .
\]
It has index $n=m^8$ in $\Lambda$ and bounded shape. Writing
$v=\sum_{i=1}^8 m^{i-1}c_i^*$, one has
\[
  \Gamma_m=\{x\in\Lambda:v\cdot x\equiv0\pmod n\},\qquad
              \gcd(v\cdot v,n)=1 .
\]
The first equality follows by testing the displayed generators
and using $v\cdot c_1=1$. The second follows by reduction modulo
$m$. Taking $\Gamma_*=\Gamma_m$ in \eqref{eg:torus}, we now
know by Proposition~\ref{eg:homothety} that all but an
exponentially small fraction of the flat weight matches the
same lattice $\mathcal L=\ell_J\Lambda$. By \eqref{lc:small}
and \eqref{lc:compare},
\[
          \limsup_{J\to\infty}\mathbb E D_{\mathcal L}
                    \le e^{-t^\kappa}.
\]
Thus $D_{\mathcal L}\le a_t$ with probability at least $1/2$
for all sufficiently large $t$ and then all large $J$.

Let $E_L$ be the event that at most $3\sqrt{a_t}\,n$ sites
of the \emph{untranslated} grid lack a true particle in their
closed $r/2$-balls. By uniform translation,
\begin{equation}\label{eg:prob}
                         \mathbb P_L(E_L)\ge c r^8 .
\end{equation}
Indeed, when a translate works at radius $r/3$, a ball of
translations of radius $r/6$ modulo $\mathcal L$ works at
radius $r/2$.

\subsection{Passing to a Gibbs law}

The argument works for any events $E_L$ of probability
$\exp[-o(V)]$ invariant under $F_L\Lambda\supset\Pi_L$, with
$F_L\to F$ invertible. Here $F_L=\ell_J I$. Write $\nu_L$
for the periodic extensions of the torus laws conditioned on
$E_L$. Pass to a subsequence converging locally weakly to $\nu$.
The space of locally finite counting measures with
hard-core separation is compact in the vague topology by the
uniform bounds on counts on bounded sets and the closed
separation condition. Translation acts continuously, so
$\nu$ is invariant under $F\Lambda$.

For a bounded cube $Q$ let $\gamma_Q$ be the hard-sphere
conditional kernel at activity $e^t$ and take a bounded
continuous local test $f$ of norm at most one. Choose
$q\ge c_Q V$ distinct translates by $F_L\Lambda$ in the
torus so that the supports of $f$, $Q$ and their interaction
neighborhoods in different translates are disjoint. This is
possible by a greedy selection since there are
$[F_L\Lambda:\Pi_L]\asymp V$ translates and each excludes
at most a fixed number, depending also on $f$. Conditional
on the exterior of these cubes in the unconditioned torus,
the fillings are independent. Each translated
$f-\gamma_Q f$ is then centered of range at most two.
The exponential bound for a centered bounded variable
\cite{eg:Hoeffding}, followed by Jensen under conditioning
on $E_L$, gives for every real $u$
\[
    uq\,\nu_L(f-\gamma_Q f)
       \le q u^2/2-\log\mathbb P_L(E_L).
\]
The conditional expectations for the torus agree with those
in the displayed local tests for large $L$, by injectivity
of the fixed neighborhoods. Dividing by $q$ and taking the
two signs of $u$ arbitrarily small proves
$\nu_L(f-\gamma_Q f)\to0$.

Use an exhausting sequence of cubes whose boundaries contain
no points almost surely under $\nu$, possible by local
finiteness. At such configurations $\gamma_Q f$ is continuous
for vague convergence. Indeed the interaction range is bounded,
the integrated vectors avoid the equality surfaces for almost
every choice of their coordinates, and the count of inserted
centers is bounded. Dominated convergence applies to numerator
and denominator, the latter at least one by the empty choice.
This proves $\nu\gamma_Q=\nu$ on the exhaustion since
continuous local tests determine measures. Consistency of
the kernels, by integrating first over smaller windows, gives
the same identity on every bounded Borel window. Multiplication
by exterior indicators gives the conditional Gibbs equations.

For later use, let $D$ be a half-open fundamental parallelepiped
and $D_M$ the union of the $M^8$ cells indexed by
$\{0,\ldots,M-1\}^8$ in its basis. The lattice averages of
each bounded local function converge almost surely and in $L^2$
to the conditional expectation on the lattice-invariant field
$\mathcal I$ by the pointwise ergodic theorem \cite{eg:Lin}.
These boxes are a tempered F\o lner sequence since their
difference sets have size at most $(2M)^8$.

For a bounded local function the limiting average has a tail
version. In computing the limsup one may omit all translates
whose supports meet any prescribed bounded set, changing only
a bounded number of summands. The same limsup therefore is
measurable outside each such set. Use these limits for a
countable family of continuous local tests spanning a dense
subspace in $L^2$ of every law, for example a countable
separating algebra on the compact configuration space.
Their limits generate $\mathcal I$ modulo null sets, by
applying conditional expectation to the dense span.
Disintegrate over these countably many limits. Almost every
component is Gibbs, by tail measurability, the equations along
an exhaustion, and the countable determining tests. It is
lattice invariant, since these limits are unchanged by lattice
shifts and the group is countable. In each such component
all the countably many averages have constant limits, so the
ergodic theorem proves ergodicity.

\begin{proof}[Proof of Theorem~\ref{lc:site}]
For the events in \eqref{eg:prob} the vacancy probability at
the origin is at most $3\sqrt{a_t}$ under $\nu_L$ by lattice
invariance. Hitting a closed ball is closed in the vague
topology. Hence this upper bound on vacancies passes to the
limit. Choose a lattice-ergodic component with vacancy
probability at most $6\sqrt{a_t}$. Decreasing $\nu_1$ gives
\eqref{lc:one}.

The Voronoi cell of the origin has radius $\ell$, and if
the ball contains a particle there is no other particle in
the cell since $\ell+r<\sqrt2$. The count is bounded by
a fixed constant even when the ball is empty. This proves
the expected count assertion. Use the Voronoi cell, assigning
ties by translation, and apply $1-\cos u\le u^2/2$ to the
particle in the ball. This gives \eqref{lc:fourier} and
proves the theorem.
\end{proof}

\subsection{Fourier averages and diffraction}

\begin{proof}[Proof of Theorem~\ref{intro:order}]
Take the component just constructed. Equation \eqref{lc:fourier}
gives \eqref{intro:fourier} for the fixed basis at large $t$.
At $k_j=b_j/\ell$, apply the ergodic theorem to the sum
of the character in one cell. Almost surely
\begin{equation}\label{eg:bohr}
        \lim_{M\to\infty}\frac1{|D_M|}
                  \sum_{x\in\xi\cap D_M}e^{2\pi\mathrm i k_j\cdot x}
                        =c_j,\qquad
          \operatorname{Re}c_j\ge1-\eta\quad (1\le j\le8)
\end{equation}
with deterministic $c_j$. For any fixed translation by $v$
the limit is multiplied by $e^{2\pi\mathrm i k_j\cdot v}$,
as a boundary strip contains only $O_v(M^7)$ particles.
Thus every period pairs integrally with each $k_j$, proving
that the period group is exactly $\ell\Lambda$. Translating
this law modulo its lattice gives uncountably many Gibbs laws.

On the same event of probability one the measures
\[
      \gamma_M=\frac1{|D_M|}
             \sum_{x,y\in\xi\cap D_M}\delta_{x-y}
\]
converge vaguely to a deterministic autocorrelation $\gamma$.
Indeed test against any continuous compactly supported function
$h$. One may sum over all $y\in\xi$ at a cost $O_h(M^{-1})$
by the boundary strip bound. Now use the lattice averages of
the bounded local function
$\sum_{x\in\xi\cap D}\sum_{y\in\xi}h(x-y)$.
A countable dense choice of $h$ suffices because all
$\gamma_M$ have uniformly bounded mass on every translate of
the unit cube, by separation. In particular the convergence
also holds on Schwartz functions. Taking Fourier transforms
gives distributional convergence of
\[
 I_M(d\omega)=\frac{1}{|D_M|}
    \left|\sum_{x\in\xi\cap D_M}e^{2\pi\mathrm i\omega\cdot x}\right|^2
                                                       d\omega
\]
to $\widehat\gamma$, which is a positive tempered measure.
Positivity implies the measure assertion by bounding each
compactly supported test by its supremum times a fixed
nonnegative cutoff on that compact set.

To estimate its atom at $k=k_j$, let $\phi$ be a smooth
nonnegative compactly supported density of integral one.
By Parseval,
\[
 \int |\widehat\phi(\omega-k)|^2 I_M(d\omega)
   =\frac1{|D_M|}\int
       \left|\sum_{x\in\xi\cap D_M}
                  e^{2\pi\mathrm i k\cdot x}\phi(y-x)\right|^2dy .
\]
The integrand on the right is supported in a set of volume
at most $|D_M|+O_\phi(M^7)$. Cauchy--Schwarz and
\eqref{eg:bohr} give a lower bound $|c_j|^2$ after passage
to the limit. Replace $\phi$ by $s^{-8}\phi(\cdot/s)$,
then send $s\to\infty$. The squared Fourier multiplier tends to
the indicator of $k$ and is bounded for $s\ge1$ by a fixed
rapidly decreasing function. This gives the claimed atom.

For completeness disintegrate $\nu$ over the exterior tail
field as in the usual extremal decomposition
\cite[Chapter 7]{eg:Georgii}. Almost every component $\mu$
is Gibbs by the identities for an exhaustion and a countable
determining family of continuous local tests. For each such test,
the reverse martingale theorem gives $\gamma_Q f\to\mu(f)$
almost surely in almost every component as $Q$ exhausts
space. Indeed the limit is the conditional expectation on
the tail, which is constant almost surely under each conditional
law outside a common null set. If a component is a nontrivial
convex combination of two Gibbs measures, both are absolutely
continuous with respect to it. Integrating these limits and
using the Gibbs equations for the two measures shows they
coincide on the determining family. This proves extremality.
The almost sure limits and diffraction assertion therefore
hold in almost every extremal component. The same translation
argument puts all its periods in $\ell\Lambda$.

Finally average the
lattice-ergodic law over a uniform shift in $D$. This gives
a Gibbs law invariant under all translations. An invariant
event has probability zero or one under almost every shifted
law by lattice ergodicity. These probabilities are constant
for almost every shift, since they agree almost everywhere
with each of their translates, and one may integrate over the
translating vector. This proves stationarity with ergodicity.
Each fixed shift leaves the limiting autocorrelation unchanged
by the same boundary estimate. Thus the atoms persist, even
though the phases of the Fourier averages change with the shift.
\end{proof}

\section{Typical configurations on a periodic box}\label{wh:sec}

For general periods several orientations can contribute. The
pair estimate is uniform in the orientation, but its error need
not be summable over all orientations at fixed $t$. We multiply
the test by a function of eight Fourier amplitudes to make the
sum convergent.

\begin{theorem}\label{wh:theorem}
Fix a reciprocal basis $b_i$, $\eta>0$, $0<\epsilon<1$ and
sufficiently large $t$. Consider any sequence of tori as in
\eqref{eg:torus} and \eqref{fo:size}, with $J\to\infty$.
With probability tending to one in the grand canonical gas
there is a rotation $Q$ with $\Gamma_*\subset Q\Lambda$ such
that some translate of $\lambda Q\Lambda/\Pi_L$ has a particle
within $r/3$ at all but at most $3\sqrt{a_t}\,n$ sites, where
$n=V/\lambda^8$, $r=t^{-1+\epsilon}$ and
$a_t=\exp(-t^\kappa/2)$ as in Section~\ref{ded:sec}.
For the same $Q$,
\begin{equation}\label{wh:goal}
 \min_{1\le i\le8}
 \left|V^{-1}\sum_{x\in\xi}e^{2\pi\mathrm i Q b_i\cdot x/\lambda}\right|
                    \ge 1-\eta .
\end{equation}
\end{theorem}

Choose one rotation for each distinct compatible lattice
$\mathcal L=\lambda Q\Lambda$ and use the tuple $k_i=Qb_i/\lambda$.
There are at most $CV^8$ tuples since each $k_i$ lies in
$\Pi_L^*$ and has length bounded by a fixed $K$. Put
\[
 A_{\mathcal L}=\prod_{i=1}^8|B_{k_i}/V|^2,\qquad
 A'_{\mathcal L}=\prod_{i=1}^8|\widetilde B_{k_i}/V|^2 .
\]
Use $D_{\mathcal L}$ and $D'_{\mathcal L}$ from \eqref{lc:pair}
and the paragraph following it. Unprimed quantities refer to
the observations of the original gas and primed quantities to
the flat sectors.

\begin{lemma}\label{wh:moment}
For continuous $f,g$ with $f$ zero in a neighborhood of zero,
\begin{equation}\label{wh:mom}
 \mathbb E\sum_{\mathcal L}f(A_{\mathcal L})g(D_{\mathcal L})
 =\mathbb E_{\rm f}\sum_{\mathcal L}f(A'_{\mathcal L})
                           g(D'_{\mathcal L})+o_J(1).
\end{equation}
\end{lemma}

\begin{proof}
First take $f(x)=x^q$, $q\ge20$, and $g(x)=x^l$, $l\ge0$,
with integer exponents. Expand the pair test on its Fourier
side. In terms of normalized particle sums the absolute sum
of the coefficients is at most $C_l$. For each monomial take
the derivatives in \eqref{lc:exp}, distinguishing repeated
occurrences if convenient. The leading term uses only linear
coefficients and gives precisely the primed monomial.

Suppose $k$ derivatives fall on the nonlinear factor. For
$k\ge17$ the contribution is $O_{q,l}(V^{-9})$ by
\eqref{lc:nonlinear}. For $2\le k\le16$, if every
$|\widetilde B_{k_i}/V|\ge V^{-1/4}$, each missing linear
factor from the tuple costs at most $V^{1/4}$ relative to
$(A'_{\mathcal L})^q$. The remaining factors from the pair
test are bounded. The error is thus at most
$C_{q,l}V^{-1/2}(A'_{\mathcal L})^q$. If one modulus is
smaller, at least $2q-k$ factors from that conjugate pair
remain. The bound is now
$C_{q,l}V^{-k/2-(2q-k)/4}\le C_{q,l}V^{-q/2}$.
These estimates are uniform in the extra frequencies.
By \eqref{eg:negligible} and the derivative bounds following
\eqref{lc:nonlinear}, summing over all lattices gives a total
error bounded by
\[
             o_J(1)+C_{q,l}V^{-1/2}
                   \mathbb E_{\rm f}\sum_{\mathcal L}(A'_{\mathcal L})^q .
\]

To bound the last expectation, first take $l=0$. In the
original gas, $|B_h|\le N\le V$. Moreover,
\begin{equation}\label{eg:bessel}
         \sum_{h\in\Pi_L^*,\ |h|\le K}|B_h/V|^2\le C_K .
\end{equation}
Indeed the observations have separation at least one. Sum
translates of a periodized smooth bump of integral one
supported in a ball of radius less than $1/3$ about the
observations. Take the radius small enough that its Fourier
transform has modulus at least $1/2$ on $|h|\le K$. The
supports are disjoint, so Parseval gives \eqref{eg:bessel}.
Thus $\sum_{\mathcal L} A_{\mathcal L}^q\le C_K^8$ by summing
over all tuples. Absorbing the $V^{-1/2}$ term proves the
uniform bound for the primed sum and hence the moment
identity for every $l$.

All four arguments in \eqref{wh:mom} range in a common compact
interval. Approximate $f(x)/x^{20}$, extended by zero, and
$g(x)$ uniformly there by polynomials. The bounds just proved
for the sums of twentieth powers control the approximation
error on both sides.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wh:theorem}]
Take continuous functions $0\le f,g\le1$, with $f=0$ up to
$1/4$ and $f=1$ from $1/2$ onwards, and with $g=1$ on
$[-a_t/2,a_t/2]$ and $g=0$ outside $(-a_t,a_t)$.

On a matching sector, majorize the indicator preceding
\eqref{lc:small} by a function of $y_v$ vanishing on
$|y_v|\le tr/32$ and of Lipschitz constant $C/(tr)$.
Twice its average has expectation at most $e^{-t^\kappa}$,
decreasing $\kappa$ if necessary. The variance is at most
$C P L^2/(nt^2r^2)=o_J(1)$ by Brascamp--Lieb, since the
mean-zero inverse lattice Laplacian has norm $O(L^2)$ on
bounded-shape tori. Thus with probability tending uniformly
to one, $|D'_{\mathcal L}|\le a_t/2$ and all but $a_t n$
sites have $|y_v|\le tr/16$. Since $k_i\cdot Fv$ is an
integer, \eqref{eg:flat} and \eqref{lc:exp} then give
\[
     |\widetilde B_{k_i}/V|
          \ge \lambda^{-8}(1-2a_t-C K r)-Ce^{-c m_0}.
\]
For sufficiently large fixed $t$ this gives $A'_{\mathcal L}\ge1/2$.
By Proposition~\ref{eg:homothety} almost all the flat weight
has a match. Hence the right side of \eqref{wh:mom} is at
least $1-o_J(1)$.

In the original gas at most one summand can be positive.
Indeed $D_{\mathcal L}<a_t$ gives a translated grid with
all but $3\sqrt{a_t}\,n$ sites matched within $r/3$ by true
particles. For a distinct compatible lattice at least one
reciprocal basis vector lies outside $\mathcal L^*$ by
equality of covolumes. Its character sums to zero on the
first grid by orthogonality on $\mathcal L/\Pi_L$. Missing
sites, unmatched particles and the displacements, including
the observation errors, bound its observed modulus divided by
$V$ by $C_K(\sqrt{a_t}+t^{-1}+r)$. Since all other moduli
divided by $V$ are at most one, the second tuple has $f=0$.
Thus by \eqref{wh:mom} with probability tending to one a grid
as claimed exists. Equation \eqref{lc:sitesfourier} gives
\eqref{wh:goal}.
\end{proof}

\section{Prescribing the density}\label{dy:sec}

We vary the activity while keeping the units and numerical
tests fixed through finitely many steps. The permissible
change of log activity at step $j$ will be of order $r_j^{-4}$.
At this scale the error in the pressure from all later steps
is smaller than the square of the change. This will let us
bound the curvature of the pressure without differentiating
the choice of any test.

\begin{theorem}\label{dy:density}
For sufficiently large $t$ the pressure is continuously
differentiable, and for $t_2>t_1$ in that range
\begin{equation}\label{dy:slope}
 c\left(\frac1{t_1}-\frac1{t_2}\right)
 \le p'(t_2)-p'(t_1)
 \le C\left(\frac1{t_1}-\frac1{t_2}\right)
\end{equation}
with fixed $0<c<C<\infty$. For the spacing factor $\ell$
obtained in Section~\ref{eg:sectors},
there is a fixed $\nu_0>0$ such that
\begin{equation}\label{dy:cell}
                |p'(t)-\ell^{-8}|\le \exp(-t^{\nu_0}).
\end{equation}
For every Gibbs law at activity $e^t$, the particle count per
unit volume in centered cubes of fixed orientation converges
almost surely and in mean to $p'(t)$. In particular, for fixed accuracy in
Theorem~\ref{intro:order}, its conclusions hold at each prescribed
density $\rho<1$ sufficiently close to one, with the activity
chosen to give this density.
\end{theorem}

\subsection{Keeping two parameters separate}

Fix $t$ large and all the choices in Section~\ref{pr:choices},
including the scales \eqref{fo:scales}--\eqref{fo:mass}. We allow
the extra fixed powers of $R_i$ specified below when choosing
$P_0$. In particular take $.80 P_0>8$. Retain $t$ as the
factor from physical to thermal lengths. Write $u$ for the
log activity, with $|u-t|\le1$, and $p$ without an argument
for a trial pressure. In \eqref{sp:constants} put
\[
                  c_t=p-u+8\log t .
\]
Then the left side of \eqref{sp:area} is $e^{uN-pV}t^{-8n}$.
All weights in the initial expansion apart from the terms of
\eqref{sp:constants} are unchanged. Indeed the constraints and
auxiliary laws are defined in terms of the fixed units, the grid,
the initial tests and the choices of local rules. The regular
terms of \eqref{io:ordinary} exclude the volume and constant
terms. We keep the same structural indices even for vanishing
factors. In particular the physical regular rule is independent
of the reference spacing as specified in Section~\ref{ob:sec}.
Changes of the trial mean, of comparison rotations or of a
reference torus affect only the estimates. The regular
singleton of Section~\ref{sn:smooth} is read on a patch with
zero periods, whose lift can be kept fixed throughout.

For a list of regular log corrections $W_l$ through $l<i$ let
$\psi_i(a,u)$ denote the limiting log integral per site of
Section~\ref{ca:calibration}, with these corrections included in
the exponent. Write
\begin{align}
 \lambda(a)&=1+a/t,\qquad I=[3/5,8/5],\notag\\
 \Phi_i(a,u)&=\lambda(a)^{-8}\big(u-8\log t+\psi_i(a,u)\big),
 \qquad
 \mathsf p_i(u)=\max_{a\in I}\Phi_i(a,u).\label{dy:cal}
\end{align}
Use $a_i(u)$ for the maximizing offset. The dependence of
$\psi_i$ on $u$ comes only from the regular corrections $W_l$,
each taken as a fixed function of the gradient arguments when
varying $a$. At $u=t$ the construction will coincide with the
one in Section~\ref{cl:sec}.

Suppose the scalar hypotheses \eqref{cl:hyp} hold for $l<i$.
The conclusions of Lemmas~\ref{ca:value} and~\ref{ca:curv}
apply uniformly. In particular $\psi_i$ and its first offset
derivative are bounded by a fixed constant. The latter follows
also from the endpoint difference and the two curvature bounds.
Thus $\Phi_i$ is strictly concave, with
\begin{equation}\label{dy:curv}
 -C(b-a)\le\partial_a\Phi_i(b,u)-\partial_a\Phi_i(a,u)
                        \le-c(b-a) \qquad(a<b,\ a,b\in I).
\end{equation}
Indeed the terms in the second derivative involving a derivative
of $\lambda^{-8}$ are $O(1/t)$, interpreting second derivatives
almost everywhere using the Lipschitz first derivatives. Uniformly
in the list and $u$, $a_i(u)=1+o_t(1)$ is interior and
$\mathsf p_i(u)=u-8\log t+\gamma-8+o_t(1)$. The slope identity
and \eqref{ca:quadratic} hold with the numerator in
\eqref{dy:cal}. The argument of \eqref{cl:offset} gives
\begin{equation}\label{dy:offset}
 |a_l(u)-a_i(u)|+|\mathsf p_l(u)-\mathsf p_i(u)|^{1/2}
                           \le C e^{-.40m_l}\qquad(l\le i).
\end{equation}

We specify the flexibility in the numerical tests. At step $l$
denote their thermal spacing by $s_l$. The scalar induction up
to and including step $i$ works if, for a sufficiently small
fixed $c_1>0$,
\begin{equation}\label{dy:room}
             r_l^4 |s_l-(t+a_l(u))|\le c_1 d_l/2
                                      \qquad(0\le l\le i).
\end{equation}
Here at each step the calibration uses the list already obtained.
To check this, for $l<i$ apply \eqref{dy:offset} and take
$r_l^4 C e^{-.40m_l}\le c_1 d_l/2$ by the choices of $P_0$
and $t$. This gives the precise spacing margin in
Proposition~\ref{ex:failure} at the current calibration, for
the failure costs of Proposition~\ref{fx:integral}. At the
current step take the motion in the enlarged test with spacing
$s_i$ and change only its spacing to $t+a_i(u)$ before using
the comparison torus in Proposition~\ref{cl:insertion}.
By \eqref{ex:aff} the increase in $\mathcal B^{1/2}$ is at
most $C r_i^4 |s_i-(t+a_i(u))|$. In \eqref{ex:quota} the
change in the square root of the average is at most
$C |s_i-(t+a_i(u))|$, absorbed by the fixed multipliers in
that comparison since $d_i\le\epsilon t r_i^4$ with the
requisite small prefactor. The edge tests concern the actual
positions. The discretization of the motion, the smoothness
estimates at \eqref{ex:fit}, and all counts retain their bounds.
In particular no derivative of a chosen motion with respect to
$s_i$ is required.

For this use of the scalar induction the pressure charge still
has $t/2\le \mathsf p_i(u)\le 2t$ and $|c_t|\le C_*$ with a
fixed $C_*$. These are the bounds used in the geometric price.
In the pressure and stress calculation of
Section~\ref{fx:sec}, both cancellations are exact. With
$b=t+a_i(u)$ and $p=\mathsf p_i(u)$, equation \eqref{dy:cal}
and stationarity at the maximum give
\[
 c_t+\frac{p}{t^8}(b^8-t^8)=\psi_i(a_i(u),u),
 \qquad \frac{p b^7}{t^8}=\frac18\partial_a\psi_i(a_i(u),u).
\]
The regular comparison log integral
\eqref{cl:regular} uses $u-8\log t$ instead of $t-8\log t$,
and so does the affine-sector formula \eqref{eg:affine}.
Their cancellations use exactly \eqref{dy:cal} and its slope
identity, and the large-deformation estimate in
Proposition~\ref{eg:homothety} needs only $|u|\le 2t$ for
the activity term. All thresholds for the lengths, observation
radii, regular derivatives and failure costs still refer to the
fixed $t$. Consequently, if \eqref{dy:room} is satisfied at all
levels, the pressure identification in Section~\ref{eg:sectors}
applies to the gas at log activity $u$. In conjunction with
\eqref{dy:offset} it gives
\begin{equation}\label{dy:approx}
                |p(u)-\mathsf p_i(u)|\le C e^{-.80m_i}.
\end{equation}

\subsection{Derivatives through the fixed tests}

For a twice differentiable scalar function at $u$ use
\[
   \mathcal J f=f(u)+z f'(u)+z^2 f''(u)/2
       \ \in\ \mathbb C[z]/(z^3)
\]
with the sum of the absolute coefficients as norm. This is a
unital Banach algebra with submultiplicative norm, and the map
$\mathcal J$ respects products. All coefficients here pertain
only to the change of activity. We do not include any sources
for observables.

\begin{lemma}\label{dy:fixed}
For a sufficiently small fixed $\delta_0>0$, suppose $j\ge1$,
$0<h\le 1$ and $r_j^4 h\le\delta_0$. On
$[t-h,t+h]$ use $s_i=t+a_i(t)$ at $i<j$. These steps are
admissible in \eqref{dy:room}, and their weights have continuous
derivatives in $u$ through order two with
\begin{align}
 \|\mathcal J T_\alpha\|&\le e^{-.90 k m_i},
      & \|\mathcal J E_{i,v}\|&\le e^{-.90m_i},\notag\\
 \|\mathcal J W_i\|+\sum_g\|\mathcal J\partial_g W_i\|
                    &\le e^{-.90m_i}. \label{dy:jets}
\end{align}
Here $\alpha$ has order $k$ and $g$ ranges over all scalar
entries in the extension to independent gradient arguments.
The bounds are pointwise and uniform. The maximizing offsets
satisfy
\begin{equation}\label{dy:motion}
          |a_i(u)-a_i(t)|\le C|u-t|/t\qquad(0\le i\le j).
\end{equation}
At each $u$ we can complete the construction with $s_i=t+a_i(u)$
for $i\ge j$. In particular \eqref{dy:approx} holds for $i=j$
throughout the interval.
\end{lemma}

\begin{proof}
Induct on $i=0,\ldots,j$. Assume \eqref{cl:hyp} and
\eqref{dy:jets} at all levels $l<i$ throughout $[t-h,t+h]$.

\paragraph{Response of the regular law.}
Using just this earlier list, we claim that $\psi_i$ has
Lipschitz continuous first derivatives on $I\times[t-h,t+h]$.
With $\varepsilon=e^{-c m_0}$ for a fixed small $c>0$,
\begin{align}
 |\partial_u\psi_i(a,u)|&\le\varepsilon,\notag\\
 |\partial_w\psi_i(a,u)-\partial_w\psi_i(a,v)|
      &\le\varepsilon |u-v|,\qquad w=a,u .
                                               \label{dy:psi}
\end{align}
In the second line $w=u$ denotes differentiation in the second
argument at both points.

To prove this use the standard material torus with $N=n^8$
sites, taking $n$ sufficiently large for the regular list
at fixed $i$. Denote its energy in the normalization of
Section~\ref{ca:calibration} by
\[
       H=\mathcal H_{i,u}((t+a)I_d+Dy)-\tau t^{-6}N(t+a)^8 .
\]
By \eqref{dy:jets} and the range summability, for a possibly
smaller exponential error $\varepsilon_1=e^{-c' m_0}$,
\begin{align*}
 |H_u|+|H_{uu}|+|H_{au}|&\le N\varepsilon_1,\\
 \|\partial_G H_u\|_2&\le \sqrt N\,\varepsilon_1,\qquad
 \|\partial_G H_a\|_2\le P\sqrt N .
\end{align*}
Here $\partial_G$ differentiates the dependence through
$G=(t+a)I_d+Dy$, and $P$ is polynomial in $t$ independently
of $i,n$. For example one simplex can be read by
$C(1+R_l)^8$ roots of the level $l$ regular rule, so its
entry in $\partial_G H_u$ is bounded by
$\sum_{l<i} C(1+R_l)^8 e^{-.90m_l}$. Summing in the direction
of the constant identity array gives the stated bound on
$H_{au}$. The estimate on $\partial_G H_a$ follows from
\eqref{ex:upper}.

For the finite log integral per site $\psi_{i,n}$,
\[
 \partial_w\partial_u\psi_{i,n}
       =N^{-1}\big(-\mathbb E H_{uw}
                    +\operatorname{Cov}(H_u,H_w)\big),
                       \qquad w=a,u .
\]
The differentiations are justified by the Gaussian bound
on the zero-average space, bounded Hessian and the preceding
derivative bounds. The site Hessian is at least
$P^{-1}D^*D$ on that space. Thus Brascamp--Lieb gives
$\operatorname{Var} H_w\le P\,\mathbb E\|\partial_G H_w\|_2^2$
because $D(D^*D)^{-1}D^*$ is an orthogonal projection.
Cauchy--Schwarz now gives \eqref{dy:psi} in finite volume
upon choosing $c<c'$ to absorb the polynomial factors.
Lemma~\ref{ca:curv} bounds the second derivative in $a$ on
both sides. Together these bounds give equicontinuity of
both first derivatives. The endpoint values at $u=t$ also
bound the first derivative in $a$. Since the log integrals
per site converge pointwise to $\psi_i$ on the rectangle,
integration along coordinate lines identifies every uniform
subsequential limit of the derivatives with the corresponding
derivative of $\psi_i$. This proves \eqref{dy:psi}.

It follows that
\[
 \partial_a\Phi_i(a,u)-\partial_a\Phi_i(a,t)
     =-\frac{8(u-t)}{t\lambda(a)^9}+O(\varepsilon|u-t|)
\]
uniformly in $a$. This applies also for $i=0$, when the
regular action is independent of $u$. Both maximizers are
interior, so \eqref{dy:curv} gives \eqref{dy:motion}.
This finishes the induction if $i=j$. Otherwise $r_i\le r_j$
and $d_i\ge1$, so taking $\delta_0$ small gives
\eqref{dy:room}. The scalar induction applies, giving
\eqref{sn:insert} with all earlier mark majorants and
\eqref{cl:hyp} at $i$.

\paragraph{Activity derivatives of the inverse sums.}
To prove \eqref{dy:jets} at $i$, write $P_i$ for
a polynomial bound $C(1+t)^{C'}(1+R_i)^C$. Its powers can
increase a finite number of times in this proof. The powers
of $R_i$ involve only the volume and derivative counts and
can be fixed before choosing the powers of $t$. There
are no derivatives of the tests, acceptance or rejection
weights with respect to $u$. This includes $J_I,D_I,s_{f_v}$
in \eqref{sn:activity}, since the choices of spacings are
fixed for the steps under consideration. The pressure used
to estimate the ratios can be held constant in taking
derivatives. In fact for every old filling and the given
trace the two pressure coefficients in the numerator and
the regular denominator agree, as shown in the proof of
Proposition~\ref{cl:insertion}. This is a pointwise identity
irrespective of the interior vertex counts. Thus at a given
$u$ we may use the calibrated pressure there and keep it
constant in a neighborhood when differentiating. This reasoning
applies at each earlier step as well.

In one interior the initial factors read by
\eqref{sn:activity} have, at fixed trial pressure, a single
factor $\exp(u N_{\rm loc})$ carrying their $u$ dependence.
In \eqref{sp:constants}, $N_{\rm loc}$ is the sum of $v_C$
over the affected regular cells plus the sum of $a_A(q)$
over the real vertices of the affected exceptional components.
It need not be an integer for an open filling.
Bounded incidence, \eqref{ge:vol} and
the single-interior size bound in Section~\ref{cl:sec} give
$|N_{\rm loc}|\le C(1+R_i)^8$. This applies before taking absolute
values or integrating auxiliary data. The same observation
holds in the regular denominator.

The exponent consisting of $u N_{\rm loc}$ and all affected earlier
regular and exceptional log corrections has first and second
$u$ derivatives bounded by $P_i$. Indeed at each earlier level
the number of affected roots is bounded by $C(1+R_i)^C$ and
$\sum_{l<i}e^{-.90m_l}$ is bounded. For such a real exponent
$F$,
\[
       \|\mathcal J e^F\|\le
       e^{F(u)}\left(1+|F'(u)|+\tfrac12|F''(u)|
                                      +\tfrac12|F'(u)|^2\right).
\]
Thus taking these derivatives costs at most a polynomial on
top of the scalar majorant, with the current regular terms
retained. For the product of earlier selected marks use
submultiplicativity and the first bound in \eqref{dy:jets}
at their birth levels. This costs exactly their allowed
numerical majorants, even if many such marks are present.
No division by any selected weight occurs. The structural
support convention in \eqref{sn:E} also persists throughout
the interval, since where the singleton is the universal
regular rule it agrees identically in $u$.

It follows that the integral of the coefficient norm of the
single-interior numerator with the enlarged test is at most
$P_i e^{-m_i} Z_{0,v}$ by \eqref{sn:insert}. For the regular
denominator the same reasoning gives
$|\partial_u^q Z_{0,v}|\le P_i Z_{0,v}$, $q=1,2$, so that
$\|\mathcal J(1/Z_{0,v})\|\le P_i/Z_{0,v}$. These
differentiations under the integrals are valid by domination.
With the trial pressure fixed, the change of the exponent
$F$ in a neighborhood of the given $u$ is bounded by a finite
constant at fixed step. Keep the same majorants for the old
marks and exceptional terms and the same enlarged test. This
gives an integrable bound from the scalar estimate at the
given $u$ and does not require an estimate on a differentiated
signed integral in terms of its signed value.

Applying \eqref{sn:loss} as in Proposition~\ref{sn:identity}
now bounds the coefficient norm of a connected activity on
$k$ slots by
\[
                         (P_i e^{-.99m_i})^k .
\]
In particular the connected expansion of
Lemma~\ref{eg:connected} applies in the coefficient algebra.
Its logarithms and exponentials are precisely those of the
twice differentiated functions, by multiplication of truncated
Taylor series and continuation at the scalar values. This can
also be seen by taking the finite ratios in the proof of that
lemma, each in a fixed disk about one avoiding zero. With
degree bounded polynomially in $R_i$, the bound on
$\|\mathcal J\Phi_B\|$ in \eqref{eg:mob} is at most
$e^{-.95|B|m_i}$ after the polynomial losses. Equations
\eqref{sn:E}--\eqref{sn:T} therefore give the required
bounds on the exceptional terms and marks, as well as the
zeroth spatial bound on the regular rule.

\paragraph{Mixed derivatives of the regular rule.}
Evaluate the singleton on the hypothetical empty patch of
Lemma~\ref{sn:der},
in its gauge with one retained vertex fixed. Only the numerical
cutoff and the crossing regular factors depend on the trace.
The number $N_{\rm loc}$ does not, and the trace derivatives of
the crossing exponent are bounded by $P_i$ on the enlarged
support. Their $u$ derivatives through order two obey the
same bound by \eqref{dy:jets} at earlier levels, since each
trace increment enters the simplex gradients linearly with
bounded coefficients. Differentiating the product once in the
trace and through order two in $u$ therefore still costs only
$P_i$ against the same numerator majorant with the enlarged
test. The neighborhood domination in Lemma~\ref{sn:der}
combines with the preceding one in $u$ by bounding the
change of the crossing exponent first, and then that of $F$.
For $Z_{0,v}$, on the contributing traces the absolute first
trace derivative of the regular exponent has polynomial
first moment in the conditional law, by the moment estimate
following Lemma~\ref{ex:derivative}. Its positive order $u$
derivatives are bounded by $P_i$ everywhere by the earlier
mixed bounds. Hence the corresponding mixed derivatives of
$Z_{0,v}$ divided by $Z_{0,v}$ remain polynomial. Domination
here follows also from the Gaussian bound in the open coordinates
after completing the trace as in Lemma~\ref{sn:der}. The
quotient, singleton logarithm, path extension and sum over
gradient components thus give a bound $P_i e^{-m_i}$ for the
left side of \eqref{dy:jets} concerning $W_i$.

All polynomial costs just used, including the degree and
gradient counts, have fixed powers independent of the earlier
steps. By Section~\ref{pr:choices} each can be absorbed in
the indicated exponent margins by taking $P_0$ sufficiently
large and then $t$ large. This proves the induction. For each
$u$ separately complete it using the new calibrations at
$i\ge j$. Condition \eqref{dy:room} then holds automatically
at those levels and \eqref{dy:offset} keeps all previous
tests within the required margins. This gives \eqref{dy:approx}
without differentiating any of the later steps.
\end{proof}

\subsection{Curvature of the optimized pressure}

Fix $j,h$ as in Lemma~\ref{dy:fixed}. We can use
\eqref{dy:psi} at $i=j$, with $\varepsilon=e^{-c m_0}$.
Put $a_*=a_j(t)$ for the remainder of this subsection. At
each fixed $a$,
\[
 \partial_u\Phi_j(a,t)=\lambda(a)^{-8}\big(1+O(\varepsilon)\big).
\]
By \eqref{dy:cal} and \eqref{dy:psi}, for $|q|\le h$,
\begin{align}
 \Phi_j(a_*,t+q)-\Phi_j(a_*,t)
     &=q\partial_u\Phi_j(a_*,t)+O(\varepsilon q^2),\notag\\
 \partial_a\Phi_j(a_*,t+q)
     &=-\frac{8 q}{t\lambda(a_*)^9}+O(\varepsilon |q|).
                                                   \label{dy:mixed}
\end{align}
The zero-order term in the second line vanishes by optimality.
We obtain with fixed positive constants
\begin{equation}\label{dy:bound}
 c q^2/t^2\le
  \mathsf p_j(t+q)-\mathsf p_j(t)-q\partial_u\Phi_j(a_*,t)
                          \le C q^2/t^2 .
\end{equation}
Indeed at $a_*+x\in I$ the increment from $\Phi_j(a_*,t+q)$
lies between
$x\partial_a\Phi_j(a_*,t+q)-C x^2$ and
$x\partial_a\Phi_j(a_*,t+q)-c x^2$ by \eqref{dy:curv}.
For the upper bound complete the square. For the lower
bound take $x=-c' q/t$ with $c'>0$ sufficiently small,
using the uniform interior margin of $a_*$. Since
$t^2\varepsilon=o_t(1)$, both errors in \eqref{dy:mixed}
are absorbed.

\begin{proof}[Proof of Theorem~\ref{dy:density}]
At fixed large $t$, for every sufficiently small $h>0$
choose the largest $j$ with $r_j^4 h\le\delta_0$.
Then $j\to\infty$ as $h\downarrow0$, and by \eqref{fo:scales}
\[
          h>\delta_0 r_{j+1}^{-4}
             =\delta_0(M/B)^4 R_j^{-4}.
\]
Thus $e^{-.80m_j}=o(h^2)$ at fixed $t$ by \eqref{fo:mass}
and $.80P_0>8$. Use the same list through $j-1$ with the
same tests for both signs of $q=\pm h$. By \eqref{dy:approx}
and \eqref{dy:bound},
\begin{equation}\label{dy:second}
 c h^2/t^2\le p(t+h)+p(t-h)-2p(t)\le C h^2/t^2
\end{equation}
for all sufficiently small $h$ at each such $t$.
Dividing by $h$ and using convexity of $p$ shows that its
one-sided derivatives agree. By \eqref{dy:approx} and
\eqref{dy:bound},
\[
 \frac{p(t+h)-p(t)}h=\lambda(a_j(t))^{-8}
               +O(\varepsilon+h/t^2+e^{-.80m_j}/h).
\]
Since $\lambda(a_j(t))\to\ell$, we obtain
$|p'(t)-\ell^{-8}|\le C\exp(-c m_0)$. Since
$m_0=\sigma^{\epsilon_0}=t^{\epsilon_0/D_t}$, this proves
\eqref{dy:cell} after decreasing the exponent.

For $0<c'<c$ the function $p(t)+c'\log t$ has strictly
positive centered second differences at all sufficiently
small steps about each point, by \eqref{dy:second} and
$\log(1-h^2/t^2)=-h^2/t^2+O(h^4/t^4)$. It is convex
on the whole high-activity interval. Otherwise on some
closed subinterval its difference from the endpoint chord
would have a positive interior maximum, contradicting those
second differences. Similarly $p(t)+C'\log t$ is concave
for $C'>C$. Monotonicity of the two derivatives in their
respective directions gives \eqref{dy:slope} and continuity
of $p'$.

Finally let $Q$ be a centered cube, and write $Z_\xi(t)$ for
its partition function with an admissible exterior $\xi$.
For any $\delta>0$ and $q>0$ the conditional probability that
$N_Q/|Q|\ge p'(t)+\delta$ is at most
\[
     \exp\big(-q|Q|(p'(t)+\delta)\big)
                            \frac{Z_\xi(t+q)}{Z_\xi(t)} .
\]
First choose $q$ small by differentiability, then use the
uniform pressure limit of Section~\ref{rf:sec}. The bound
is at most $\exp(-q\delta|Q|/2)$ for all sufficiently large
cubes and all $\xi$. A negative increment gives the lower
tail in the same way. Integrating the conditional bounds
gives summable probabilities along integer side lengths for
every Gibbs law. Almost sure convergence follows by
Borel--Cantelli and nesting. The hard exclusion bounds
the normalized counts uniformly for side lengths at least
one, giving convergence in mean as well.

By \eqref{dy:cell} and the spacing estimate, $p'(t)\to1$.
It is strictly increasing and continuous by \eqref{dy:slope}.
Thus every density sufficiently close to one from below
corresponds to a unique $t$ in the range of
Theorem~\ref{intro:order}, and the laws there have this
density. For the periodic law its mean number per fundamental
cell is $\ell^8 p'(t)$ by tiling, since boundary cells only
give an error of surface order. The conclusion concerns
Gibbs laws with prescribed limiting density.
\end{proof}

\section{Crystallization at a fixed particle count}\label{can:sec}

To condition the grand canonical gas on one count, we need
a pressure comparison with bounded error in the \emph{total}
log partition function. We prove this comparison for a family
of tori that includes the cubes treated below. We then choose
periods that force a single lattice while approaching a cube
in shape.

\begin{theorem}\label{can:theorem}
Fix a basis $b_1,\ldots,b_8$ of $\Lambda^*$, $\eta>0$ and
$0<\epsilon<1$. There is $\nu_1>0$ such that the following
holds for every $\rho<1$ sufficiently close to one.
Take $t$ with $p'(t)=\rho$ and $\ell$ as in
Theorem~\ref{dy:density}. For every sufficiently large
integer $k$ we can choose a flat torus
$\mathbb T_k=\mathbb R^8/\Pi_k$ of volume $V=k/\rho$,
with a period basis matrix $P_k$ and a spacing
$\widehat\ell_k$ satisfying
\[
 V^{-1/8}P_k\longrightarrow I_8,\qquad
 \widehat\ell_k=\ell+O_t(V^{-1/2}),\qquad
 \Pi_k\subset\widehat\ell_k\Lambda .
\]
Under the uniform canonical law on packings of $k$ particles,
with probability tending to one as $k\to\infty$,
\begin{equation}\label{can:goal}
 \min_{1\le i\le8}
   \left|V^{-1}\sum_{x\in\xi}e^{2\pi\mathrm i b_i\cdot x/
                \widehat\ell_k}\right|\ge1-\eta
\end{equation}
and some translate of $\widehat\ell_k\Lambda/\Pi_k$ has a
particle within $t^{-1+\epsilon}$ at a fraction at least
$1-e^{-t^{\nu_1}}$ of its sites. Both the torus and the
orientation are fixed before sampling. Conditioning on occupancy
near the untranslated grid and taking a subsequence gives
a periodic Gibbs law
satisfying \eqref{intro:fourier}.
\end{theorem}

\subsection{Intermediate sizes and varying activity}

Write $L=V^{1/8}$ and take a fixed sufficiently large $A$.
Use the largest $J$ with $A R_J\le L$, so that
\begin{equation}\label{can:size}
                     A R_J\le L<A R_{J+1}.
\end{equation}
The bound of Proposition~\ref{fo:sum} still holds, including
the prescribed polynomial losses. The geometric and analytic
estimates require only the lower bound. To check the counting
costs in Lemma~\ref{fo:cover} for $J\ge1$, extend the last
interval of dyadic radii from $R_{J-1}<l\le R_J$ through
$C_1L$ using the same last forest. The number of radii
is $O(1+w_{J-1}+w_J)=O(w_{J-1})$, and the sum of their
reciprocals is at most $C/R_{J-1}$. In Lemma~\ref{fo:pins}
the same extension works if $s<J$. If $s\ge J$ one may
charge every radius by $|P|$ through $C_1 A R_{s+1}$, giving
the polynomial cost $C M_\sigma C_\sigma k_{\rm g}
(1+\sigma+(s+1)w_s)$ for $k_{\rm g}$ geometric marks.
For $J=0$ the extra size ratio is fixed. Finally for $J\ge1$,
$\log L\le C+\log R_0+u_J+w_J$ with $w_J\le2u_J$.
Include these fixed factors in the choices of $P_0,d,d'$
and the cost per geometric mark in Section~\ref{pr:choices}.
The interior comparison tori of Section~\ref{cl:sec} are
unchanged. Since $R_{J+1}/R_J$ is polynomial in $J$,
$u_J\ge J$ and $.80P_0>8$, we have
\begin{equation}\label{can:tail}
                  V e^{-.80m_J}\longrightarrow0
                  \qquad (t\text{ fixed}).
\end{equation}

Take $h=V^{-1/2}=L^{-4}$. Since $R_J/r_J=M K_J\to\infty$,
Lemma~\ref{dy:fixed} applies with $j=J$. We can thus vary
$u$ in $[t-h,t+h]$ on the \emph{same physical torus},
with the same tests through step $J-1$.

\subsection{Number fluctuations on compatible tori}

Let $\Gamma_*\subset\Lambda$ be any sublattice of index $n$
with a basis of bounded aspect ratio. Consider a sequence
of tori of periods $\Pi=\widehat\ell\Gamma_*$ with
\begin{equation}\label{can:window}
  V=n\widehat\ell^8\to\infty,\qquad
  |\widehat\ell-\ell|=O_t(V^{-1/2}) .
\end{equation}
Here $c_t,C_t$ denote positive bounds which may also depend on
the shape bound and the constant in \eqref{can:window}.
Write $Z_V(u)$ for the grand
partition function on this torus, and $N$ for the random
count. We claim that
\begin{equation}\label{can:moment}
               \mathbb E_t (N-\rho V)^2\le C_t V .
\end{equation}

Put $\ell_J(u)=1+a_J(u)/t$. Uniformly for $|u-t|\le h$,
\begin{equation}\label{can:scale}
 |\widehat\ell-\ell_J(u)|\le C_t L^{-4}
\end{equation}
by \eqref{dy:motion}, \eqref{dy:offset} and \eqref{can:tail}.
Normalize the integral by $\exp(-V\mathsf p_J(u))$. In this
normalization the nonregular sectors have absolute bound
$e^{-1.15m_J}$. By \eqref{can:scale}, the Gram matrix argument
of Proposition~\ref{eg:homothety} leaves only markings
\[
             F=\widehat\ell Q,\qquad Q\in SO(8),\qquad
                         \Gamma_*\subset Q\Lambda ,
\]
up to a polynomial times $e^{-c_t L^2}$ in total weight.
Here we use the individual bounds in its proof before division
by $W_{\rm f}$. All exact markings have $n$ sites and lie
within the distance cutoff at every $u$. Their admissibility
is independent of $u$ because the carrier conditions depend
only on the material and period data, and tests requiring
occupied witnesses are absent. The flat carrier with marking
$F=\widehat\ell I_8$ is admissible by Section~\ref{pu:sec}.

Set $\widehat a=t(\widehat\ell-1)$, in the interior of $I$
for large $L$. After a physical rotation and before restoring
translations or dividing by automorphisms, the normalized
log weight of each exact marking is
\[
 V\big(\Phi_J(\widehat a,u)-\mathsf p_J(u)\big)
                    -8\log L+O_t(1)=-8\log L+O_t(1).
\]
Indeed the material quotients have uniformly bounded shape,
so Proposition~\ref{wk:main} applies in \eqref{eg:affine}
with activity term $n(u-8\log t)$. The quadratic loss is at
most $CV|\widehat a-a_J(u)|^2=O_t(1)$ by \eqref{dy:curv}
and \eqref{can:scale}.

The translation factor $n^4t^8V$ and each automorphism
divisor are identical at $t$ and $u$. In fact, writing $d(F)$
for the divisor and summing over the exact sectors, we have
\[
     e^{-V\mathsf p_J(u)}Z_V(u)
           \asymp_t n^4t^8 V L^{-8}\sum_F d(F)^{-1}.
\]
The identity marking alone gives a lower bound $c_t n^3$
because $d(\widehat\ell I_8)\le Cn$ and $L^8=V$.
This absorbs the absolute errors from the discarded sectors.
Comparing with $u=t$ therefore gives
\[
   Z_V(u)/Z_V(t)
          \le C_t\exp\big\{V(\mathsf p_J(u)-\mathsf p_J(t))\big\}.
\]
By \eqref{dy:approx}, \eqref{can:tail} and \eqref{dy:slope},
the exponent differs from $(u-t)V p'(t)$ by at most
$C V e^{-.80m_J}+C_t Vh^2=O_t(1)$. The two endpoints
give $\mathbb E_t\exp(\pm(N-\rho V)/\sqrt V)\le C_t$,
which proves \eqref{can:moment}.

\subsection{Conditioning on one count}

Suppose $k=\rho V$ is an integer in \eqref{can:window}.
We show that with probability tending to one under the
canonical law, for some $Q\in SO(8)$ with
$\Gamma_*\subset Q\Lambda$, a translate of
$\widehat\ell Q\Lambda/\Pi$ has the occupancy asserted in
Theorem~\ref{can:theorem}. The argument works with all
compatible orientations at once.

Use Theorem~\ref{wh:theorem} at $t$. Its hypotheses hold by
\eqref{can:size}, \eqref{can:scale} and the sector estimates
just proved, including the polynomial allowance in
Proposition~\ref{fo:sum}. Put $r=t^{-1+\epsilon}$ and
$a_t=\exp(-t^\kappa/2)$ as there. With grand canonical
probability tending to one, some such grid has at most
$3\sqrt{a_t}\,n$ sites without a particle within $r/3$.

Choose $\lfloor c_t V\rfloor$ balls of radius three at
mutual distance greater than two, with total particle
capacity at most $\sqrt{a_t}\,n$. This is possible with a
sufficiently small positive $c_t$ at fixed $t$. A maximal
family of centers separated by nine covers the torus by
balls of radius nine, and packing bounds the capacity of
each radius-three ball by a fixed constant. Given the
exterior of their union, the grand canonical fillings are
independent. In every ball the probabilities of no particle
and one particle are bounded below by $\alpha_t>0$ uniformly
over the exterior. Use the ideal gas upper bound for the
normalizer and allow a single particle in the concentric
unit ball.

Let $\mathcal E$ denote the exterior data. We claim that
\begin{equation}\label{can:atom}
 \sup_l\mathbb P_t(N=l\mid\mathcal E)\le C_t V^{-1/2},
 \qquad
 \mathbb P_t(N=k)\ge c_t V^{-1/2}.
\end{equation}
Decompose each conditional count law as a mixture of a fair
coin on $\{0,1\}$ with weight $2\alpha_t$ and a residual law,
decreasing $\alpha_t$ if needed. Use independent flags for
these choices. Given $\mathcal E$, the flags and the residual
counts, the total count has the law $B+\operatorname{Bin}(D,1/2)$
for known integers $B,D$. The binomial tail bound gives
$D\ge c_t V$ except with probability $e^{-c_t V}$ uniformly in
$\mathcal E$. The maximal atom bound gives the first
inequality of \eqref{can:atom}. For the second, $B+D/2$ is
a conditional mean of $N$. Thus by \eqref{can:moment} and
Jensen's inequality it lies within $C_t\sqrt V$ of $k$ with
probability at least $3/4$, on increasing $C_t$. On this event
with $D\ge c_t V$, the integer $k-B$ lies within a fixed
multiple of $\sqrt D$ of $D/2$. Stirling's formula bounds its
binomial probability below by $c_t V^{-1/2}$. Averaging gives
the second inequality.

After deleting the particles in the balls, the event that
\emph{some} compatible translated grid has at most
$4\sqrt{a_t}\,n$ vacant open $r/2$-neighborhoods depends only on
$\mathcal E$. Its failure probability is $o(1)$, since each
deleted particle can account for at most one site on the
successful grid. There are finitely many compatible rotations,
as $Q^{\mathsf T}$ must send a basis of $\Gamma_*$ to lattice
vectors of prescribed lengths. For open neighborhoods one can
test a countable dense set of translations. By the first
inequality of \eqref{can:atom}, the joint probability of
exterior failure and $N=k$ is $o(V^{-1/2})$. Divide by the
second inequality and restore the particles, which can only
increase occupancy. The law given $N=k$ is precisely the
uniform canonical law. This proves the site assertion,
decreasing $\nu_1$ so that $4\sqrt{a_t}\le e^{-t^{\nu_1}}$
for large $t$. Equation \eqref{lc:sitesfourier} gives the
Fourier conclusion for the same $Q$, since
$n/V=\widehat\ell^{-8}\to\ell^{-8}$, $\ell=1+O(t^{-1})$
and $r\to0$ as $t\to\infty$.

\subsection{Fixing the orientation}

\begin{lemma}\label{can:shape}
For each sufficiently large real $x$ there is a sublattice
$\Gamma_*\subset\Lambda$ with basis matrix
$x^{1/8}I_8+O(x^{1/16})$, index $n=x+O(\sqrt x)$ and
\begin{equation}\label{can:unique}
       \Gamma_*\subset Q\Lambda,\quad Q\in SO(8)
              \quad\Longrightarrow\quad Q\Lambda=\Lambda .
\end{equation}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{can:theorem} given Lemma~\ref{can:shape}]
For $V=k/\rho$ apply the lemma with $x=V/\ell^8$. Set
$\widehat\ell_k=(V/n)^{1/8}$ and $\Pi_k=\widehat\ell_k\Gamma_*$.
These tori satisfy \eqref{can:window}, and their rescaled
basis matrices converge to $I_8$. By \eqref{can:unique}
all compatible grids use $\widehat\ell_k\Lambda$.
Thus \eqref{lc:sitesfourier} applies to the prescribed
basis $b_i/\widehat\ell_k$ itself, giving \eqref{can:goal}.

To obtain a Gibbs limit, use the occupancy bound at radius
$r/2$ proved above. A uniform translation as in \eqref{eg:prob}
puts particles within $3r/4$ of all but $4\sqrt{a_t}\,n$
sites of the \emph{unshifted} grid with canonical probability
at least $c r^8$ for all large $k$. Indeed a whole ball of
translations of radius $r/4$ modulo $\widehat\ell_k\Lambda$
works for each successful configuration. By \eqref{can:atom}
the joint event of this occupancy and $N=k$ has grand
canonical probability at least $c_t V^{-1/2}$. Conditioning
on the joint event gives exactly the canonical law conditioned
on the occupancy. It is invariant under $\widehat\ell_k\Lambda$
and the entropy cost is $O_t(\log V)$. The argument following
\eqref{eg:prob} gives a periodic Gibbs limit. By invariance,
the closed ball of radius $3r/4$ at the origin is hit with
probability at least $1-4\sqrt{a_t}$ before passage to the
limit. The event is closed, so the bound persists in the limit.
The Voronoi cell estimate in the proof of
Theorem~\ref{lc:site} gives \eqref{intro:fourier}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{can:shape}]
We choose the first seven columns $B$ and the last column $u$
in $\Lambda$, with integral cofactor vector $v\in\Lambda$ so that
\[
        n=\det[B,u]=v\cdot u,\qquad \gcd(n,v\cdot v)=1 .
\]
The column lattice $\Gamma_*$ then has index $n$ for positive
determinant and satisfies $v\cdot\Gamma_*=n\mathbb Z$. Thus
the cyclic group criterion of Section~\ref{ded:alternative}
gives \eqref{can:unique}.

Use the standard coordinates of Section~\ref{pk:cells}.
Let $D$ be the largest multiple of four at most $x^{1/8}$,
$K$ an odd integer in $[\sqrt D,\sqrt D+2]$, and
$w=(2,1,1,1,K,1,1)^{\mathsf T}$. Write $S$ for the
seven-by-seven matrix with ones immediately above its diagonal
and zeroes elsewhere. Set
\[
             B=\begin{pmatrix}D I_7+S\\w^{\mathsf T}\end{pmatrix}.
\]
Its columns have even sums. Expanding the inverse of $D I_7+S$
as a finite series gives
\[
  v_8=D^7,\qquad (v_1,\ldots,v_7)=
           -\sum_{r=0}^6(-1)^rD^{6-r}w^{\mathsf T} S^r .
\]
Thus $v\equiv -2 e_7\bmod D$, so $v\in D_8$ and no odd
prime dividing $D$ divides $q=v\cdot v$. For
$u_0=D e_8+\tfrac12{\bf1}\in\Lambda$ the integer
$n_0=v\cdot u_0$ is odd, since $4\mid D$, and
$x-n_0=O(D^7)$.

By successive rounding choose a bounded $g\in 2\mathbb Z$
and $a,b,c\in16\mathbb Z$ of size $O(D)$ with
\[
 x-n_0=gD^7+aD^6+bD^5+cD^4+O(D^4).
\]
We can solve
\[
    \begin{pmatrix} w^{\mathsf T}\\w^{\mathsf T}S\\
                     w^{\mathsf T} S^2\end{pmatrix}z
                                      =(-a,b,-c)^{\mathsf T}
\]
with $z\in(2\mathbb Z)^7$ of norm $O(\sqrt D)$.
Indeed set $z_4=0$. The last three columns form $K I_3$
plus a bounded matrix. First solve over the reals with
these columns, rounding the answers to multiples of sixteen.
The residual belongs to $(16\mathbb Z)^3$ and is $O(K)$.
The first three columns have determinant eight, so the
adjugate formula gives even integer corrections of size $O(K)$
in these coordinates.

For $u'=u_0+(z,g)$ the determinant $n'=v\cdot u'$ is odd
and differs from $x$ by $O(D^4)$. Indeed the terms with
$r\ge3$ in the cofactor sum cost at most $C D^4$ since
$|w||z|\le C D$. Finally set
$h=(-2,-4,-8,16,0,0,0,0)^{\mathsf T}$. Then
$v\cdot h=32D^3$, since only $r=3$ contributes.
Use $u=u'+jh$ for $0\le j\le\sqrt D$. The determinant
$n=n'+32D^3j$ remains odd, and for each odd prime dividing
$q$ exactly one residue class of $j$ is forbidden by
coprimality. If there are $s$ such primes, then
$s!\le q=O(D^{14})$, so $2^s=D^{o(1)}$. Inclusion and
exclusion with the Chinese remainder theorem gives at least
$\sqrt D\,2^{-s}-O(2^s)>0$ admissible integers $j$.
Take the least one. All additions to $u_0$ have even
coordinates. Thus $u\in\Lambda$, $n=x+O(D^4)$ and
$[B,u]=D I_8+O(\sqrt D)$, as required.
\end{proof}

\subsection{Order on cubic tori}\label{can:cubesec}

\begin{corollary}\label{can:exact}
Fix the reciprocal basis, $\eta>0$, $0<\epsilon<1$ and
sufficiently large $t$ as in Theorem~\ref{can:theorem}.
Put $\rho=p'(t)$. For integers $m\to\infty$ take either
of the following cubic tori of side $L_m$.
\begin{enumerate}
\item For the grand canonical gas at activity $e^t$, take
$L_m=2m\ell$.
\item For the canonical gas take any sequence of integer counts
$k_m=\rho(2m\ell)^8+O(m^4)$ and set $L_m=(k_m/\rho)^{1/8}$.
In particular, nearest integers are allowed.
\end{enumerate}
Write $\widehat\ell=L_m/(2m)$, $\Pi=L_m\mathbb Z^8$
and $V=L_m^8$. With probability tending to one there is
$Q\in SO(8)$ with $2m\mathbb Z^8\subset Q\Lambda$ such that
\begin{equation}\label{can:event}
 \min_{1\le i\le 8}\left|V^{-1}\sum_{x\in\xi}
      e^{2\pi\mathrm i Qb_i\cdot x/\widehat\ell}\right|\ge1-\eta
\end{equation}
and at least a fraction $1-e^{-t^{\nu_1}}$ of the sites of
some translate of $\widehat\ell Q\Lambda/\Pi$ have a particle
within $t^{-1+\epsilon}$. Here the orientation may depend on
the configuration.
\end{corollary}

\begin{proof}
In both cases $\Gamma_*=2m\mathbb Z^8\subset\Lambda$ has
index $n=(2m)^8$. In the first case $\widehat\ell=\ell$.
In the second, $\widehat\ell^8=\ell^8+O_t(m^{-4})$, so
\eqref{can:window} again holds. Thus
Theorem~\ref{wh:theorem} applies at both volumes by
\eqref{can:size} and \eqref{can:scale}. For the canonical
case apply the conditioning argument above with $k_m=\rho V$.
It retains all compatible orientations. Equation
\eqref{lc:sitesfourier} gives \eqref{can:event} in both cases.
\end{proof}

\end{document}